%% file: main.tex
\documentclass[10pt]{article}
\usepackage[a4paper,left=20mm,right=20mm,top=22mm,bottom=20mm,headheight=16pt,headsep=11pt,footskip=24pt]{geometry}
\input{preamble}
\hypersetup{pdftitle={al-Ṭūsī, On the Cutting Figure: Arabic text with English translation (Kitāb al-shakl al-qaṭṭāʿ, 1260)},pdfauthor={Naṣīr al-Dīn al-Ṭūsī},pdfsubject={Trigonometry; the complete quadrilateral in the plane and on the sphere; the sine theorem and the rule of tangents},pdfkeywords={al-Tusi, Nasir al-Din; shakl al-qatta'; Menelaus's theorem; spherical trigonometry; sine theorem; 1260},pdflang={en}}

\begin{document}
\pagestyle{tusi}
\input{front}
\ifBoth\begin{paracol}{2}\fi
\input{body}
\ifBoth\end{paracol}\fi
\input{backmatter}
\end{document}

%% file: preamble.tex
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{glyphsource}
\input{style}\input{figstyle}\input{chars}\input{ar-glyphs}\input{figures}\input{chapters}
\setcolumnwidth{82mm/8mm,80mm}

%% file: chars.tex
\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{Ū}{\Uni{016A}{\={U}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{Ḥ}{\Uni{1E24}{\DotB{H}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{Ṣ}{\Uni{1E62}{\DotB{S}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{ẓ}{\Uni{1E93}{\DotB{z}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}

%% file: figures.tex
\ArLetter{A}{ا}{0.001}{-0.347}
\ArLetter{B}{ب}{-0.001}{-0.058}
\ArLetter{G}{ج}{-0.079}{0.128}
\ArLetter{D}{د}{-0.006}{-0.192}
\ArLetter{E}{ه}{-0.001}{-0.153}
\ArLetter{W}{و}{0.073}{-0.034}
\ArLetter{Z}{ز}{0.072}{-0.181}
\ArLetter{H}{ح}{-0.079}{0.128}
\ArLetter{T}{ط}{-0.000}{-0.350}
\ArLetter{Y}{ي}{-0.001}{0.019}
\ArLetter{K}{ك}{-0.000}{-0.395}
\ArLetter{L}{ل}{-0.000}{-0.343}
\ArLetter{M}{م}{-0.000}{0.095}
\ArLetter{N}{ن}{-0.001}{-0.273}
\ArLetter{S}{س}{-0.000}{-0.071}
\ArLetter{O}{ع}{-0.124}{0.002}
\ArLetter{F}{ف}{-0.000}{-0.356}
\FD{19}{69.5}{13.7}{n}{\FU{(0,2.4)--(0,11.2) (10,0.95)--(10,12.65) (20,-0)--(20,13.6) (30,2.9)--(30,10.7) (45,-0)--(45,13.6) (55,0.9)--(55,12.7) (65,2.6)--(65,11)}\FL{H}{2.4}{6.8}\FL{E}{12.4}{6.8}\FL{Z}{22.4}{6.8}\FL{one}{35.2}{6.8}\FL{B}{47.4}{6.8}%
\FL{G}{57.4}{6.8}\FL{A}{67.4}{6.8}}
\FD{24}{69.5}{13.7}{n}{\FU{(0,2.6)--(0,11) (10,1.15)--(10,12.45) (20,0.2)--(20,13.4) (30,3.05)--(30,10.55) (45,0.2)--(45,13.4) (55,1.15)--(55,12.45) (65,2.6)--(65,11)}\FL{H}{2.4}{6.8}\FL{E}{12.4}{6.8}\FL{Z}{22.4}{6.8}\FL{one}{35.2}{6.8}\FL{G}{47.4}{6.8}%
\FL{B}{57.4}{6.8}\FL{A}{67.4}{6.8}}
\FD{29}{36}{13.7}{n}{\FU{(0,2.7)--(0,10.9) (10.5,2.25)--(10.5,11.35) (21,0.4)--(21,13.2) (31.5,2.25)--(31.5,11.35)}\FL{D}{2.4}{6.8}\FL{G}{12.9}{6.8}\FL{B}{23.4}{6.8}\FL{A}{33.9}{6.8}}
\FD{33}{57}{13.7}{n}{\FU{(0,0.2)--(0,13.4) (10.5,1.3)--(10.5,12.3) (21,2.05)--(21,11.55) (31.5,2.55)--(31.5,11.05) (42,3.05)--(42,10.55) (52.5,3.55)--(52.5,10.05)}\FL{E}{2.4}{6.8}\FL{Z}{12.9}{6.8}\FL{D}{23.4}{6.8}\FL{B}{33.9}{6.8}\FL{G}{44.4}{6.8}%
\FL{A}{54.9}{6.8}}
\FD{37}{67.5}{13.7}{n}{\FU{(0,0.45)--(0,13.15) (7,0.45)--(7,13.15) (14,0.45)--(14,13.15) (21,0.45)--(21,13.15) (28,2.25)--(28,11.35) (35,2.25)--(35,11.35) (42,2.25)--(42,11.35) (49,2.25)--(49,11.35) (56,2.25)--(56,11.35) (63,2.25)--(63,11.35)}\FL{H}{2.4}{6.8}\FL{Z}{9.4}{6.8}\FL{E}{16.4}{6.8}\FL{D}{23.4}{6.8}\FL{K}{30.4}{6.8}%
\FL{L}{37.4}{6.8}\FL{T}{44.4}{6.8}\FL{B}{51.4}{6.8}\FL{G}{58.4}{6.8}\FL{A}{65.4}{6.8}}
\FD{41}{67.5}{13.7}{n}{\FU{(0,0.4)--(0,13.2) (7,0.4)--(7,13.2) (14,0.4)--(14,13.2) (21,0.4)--(21,13.2) (28,0.4)--(28,13.2) (35,0.4)--(35,13.2) (42,0.4)--(42,13.2) (49,2.25)--(49,11.35) (56,2.25)--(56,11.35) (63,2.25)--(63,11.35)}\FL{H}{2.4}{6.8}\FL{Z}{9.4}{6.8}\FL{E}{16.4}{6.8}\FL{D}{23.4}{6.8}\FL{K}{30.4}{6.8}%
\FL{M}{37.4}{6.8}\FL{T}{44.4}{6.8}\FL{B}{51.4}{6.8}\FL{L}{58.4}{6.8}\FL{A}{65.4}{6.8}}
\FD{45}{64.5}{13.7}{n}{\FU{(0,0.2)--(0,13.4) (10,0.2)--(10,13.4) (20,0.2)--(20,13.4) (30,0.2)--(30,13.4) (40,0.2)--(40,13.4) (50,2.05)--(50,11.55) (60,2.05)--(60,11.55)}\FL{Z}{2.4}{6.8}\FL{E}{12.4}{6.8}\FL{D}{22.4}{6.8}\FL{G}{32.4}{6.8}\FL{B}{42.4}{6.8}%
\FL{H}{52.4}{6.8}\FL{A}{62.4}{6.8}}
\FD{49}{67.5}{13.7}{n}{\FU{(0,0.2)--(0,13.4) (7,0.2)--(7,13.4) (14,0.2)--(14,13.4) (21,0.2)--(21,13.4) (28,0.2)--(28,13.4) (35,0.2)--(35,13.4) (42,0.2)--(42,13.4) (49,0.2)--(49,13.4) (56,0.2)--(56,13.4) (63,2.05)--(63,11.55)}\FL{L}{2.4}{6.8}\FL{T}{9.4}{6.8}\FL{K}{16.4}{6.8}\FL{H}{23.4}{6.8}\FL{Z}{30.4}{6.8}%
\FL{E}{37.4}{6.8}\FL{D}{44.4}{6.8}\FL{G}{51.4}{6.8}\FL{B}{58.4}{6.8}\FL{A}{65.4}{6.8}}
\FD{53}{65.75}{13.7}{n}{\FU{(0,0.2)--(0,13.4) (8.75,0.2)--(8.75,13.4) (17.5,0.2)--(17.5,13.4) (26.25,0.2)--(26.25,13.4) (35,0.2)--(35,13.4) (43.75,0.2)--(43.75,13.4) (52.5,0.2)--(52.5,13.4) (61.25,2.55)--(61.25,11.05)}\FL{K}{2.4}{6.8}\FL{T}{11.15}{6.8}\FL{Z}{19.9}{6.8}\FL{E}{28.65}{6.8}\FL{D}{37.4}{6.8}%
\FL{G}{46.15}{6.8}\FL{B}{54.9}{6.8}\FL{A}{63.65}{6.8}}
\FD{95}{32.02}{25.88}{n}{\FN{(24.1,24.82)--(17.12,0) (0,14.28)--(25.73,3.55) (32.02,25.88)--(3.37,3.8)}\FL{A}{10.8}{11.73}\FL{B}{21.11}{7.37}\FL{D}{24.16}{17.55}\FL{G}{1.49}{1.72}}
\FD{96}{37.09}{20.99}{n}{\FN{(1.45,20.88)--(37.09,6.98) (4.71,9.49)--(35.14,9.57) (23.02,20.99)--(3.32,3.38)}\FL{A}{16.13}{17.44}\FL{B}{31.35}{12.22}\FL{D}{9.15}{11.28}\FL{G}{1.45}{1.3}}
\FD{97}{46.84}{22.41}{n}{\FN{(9.11,20.52)--(41.72,1.95) (0,5.95)--(46.84,5.95) (31.57,22.41)--(0.54,0)}\FL{A}{19.99}{16.24}\FL{B}{35.32}{7.9}\FL{D}{7.76}{7.73}\FL{G}{12.62}{12.16}}
\FD{100}{21.36}{26}{n}{\FN{(4.73,24.31)--(4.25,0.68) (17.48,26)--(17.59,0) (21.06,22.56)--(0,1.86) (1.8,21.67)--(21.36,3.65)}\FL{A}{14.08}{12.94}\FL{B}{19.57}{7.58}\FL{G}{2.35}{6.57}\FL{D}{19.51}{18.64}\FL{E}{2.62}{18.64}}
\FD{101}{29.11}{21.61}{n}{\FN{(1.16,8.8)--(29.11,18.29) (4.87,19.96)--(23.79,2.59) (0,10.47)--(24.1,11.22) (27.79,21.61)--(10.41,0)}\FL{A}{12.99}{15.12}\FL{B}{17.58}{5.77}\FL{G}{5.8}{13.34}\FL{D}{24.99}{14.91}\FL{E}{13.69}{9.15}}
\FD{102}{23.83}{26}{n}{\FN{(0,23.23)--(22.48,1.69) (0.66,0)--(21.49,22) (15.88,26)--(13.81,1.11) (0.62,5.99)--(23.83,6.28)}\FL{A}{9.08}{11.85}\FL{B}{16.5}{9.77}\FL{G}{7.03}{4.12}\FL{D}{13.31}{16.33}\FL{E}{17.13}{4.26}}
\FD{104}{22.1}{26.95}{n}{\FN{(3.09,26.19)--(21.07,9.77) (17.3,24.8)--(2.3,2.51) (5.77,26.95)--(5.77,0) (0,14.76)--(22.1,12.98)}\FL{A}{15.21}{18.21}\FL{B}{18.14}{15.15}\FL{G}{3.77}{8.1}\FL{D}{11.02}{12.18}\FL{E}{3.9}{22.91}}
\FD{105}{29.32}{27}{n}{\FN{(10.9,27)--(27.8,2.93) (20.18,24.17)--(3.32,3.38) (4.29,9.66)--(29.32,9.57) (19.72,14.44)--(3.32,3.38)}\FL{A}{18.67}{19.35}\FL{B}{24.15}{11.37}\FL{D}{7.38}{11.42}\FL{E}{21.14}{15.46}\FL{G}{1.45}{1.3}}
\FD{106}{26}{19.98}{n}{\FN{(4.43,18.81)--(23.68,0) (20.29,19.98)--(3.85,1.45) (0,8.27)--(24.83,8.41) (0.11,4.42)--(26,4.05)}\FL{A}{12.08}{13.84}\FL{B}{16.15}{10.13}\FL{G}{5.38}{6.11}\FL{D}{8.93}{10.1}\FL{E}{20.46}{5.92}}
\FD{108}{28.9}{27.31}{n}{\FN{(2.51,21.92)--(25.38,1.09) (22.63,23.17)--(1.21,0) (8.8,27.31)--(8.57,4.91) (0,4.89)--(28.9,4.96)}\FL{A}{15.6}{12.54}\FL{B}{20.52}{2.99}\FL{G}{6.6}{8.42}\FL{D}{6.37}{2.95}\FL{E}{10.56}{17.12}}
\FD{109}{26}{24.44}{n}{\FN{(4.28,23.28)--(25.2,0) (19.48,24.44)--(2.33,3.68) (0.31,8.03)--(21.83,12.78) (0,5.11)--(26,5.47)}\FL{A}{11.36}{18.3}\FL{B}{21.38}{7.17}\FL{G}{5.81}{11.07}\FL{D}{4.18}{3.21}\FL{E}{15.69}{13.24}}
\FD{110}{38.34}{22.48}{n}{\FN{(8.88,22.48)--(32.9,0) (20.93,22.47)--(0.56,1.24) (0,10.01)--(28.5,9.86) (11.38,12.52)--(38.34,0.59)}\FL{A}{14.94}{19.32}\FL{B}{23.35}{11.67}\FL{G}{9.51}{14.6}\FL{D}{7.9}{11.74}\FL{E}{27.99}{6.99}}
\FD{113}{21.77}{23.5}{s}{\FN{(19.92,21.25)--(2.78,12.38) (19.92,21.25)--(8.43,8.79) (9.45,15.83)--(18.73,2.25) (2.78,12.38)--(18.73,2.25)}\FL{A}{20.62}{22.45}\FL{B}{1.15}{12.38}\FL{E}{8.75}{17.03}\FL{D}{7.74}{7.59}\FL{G}{9.88}{12.42}%
\FL{Z}{19.43}{1.05}}
\FD{114}{23.35}{23.62}{s}{\FN{(20.58,10.97)--(2.78,10.85) (20.27,21.25)--(14.59,5.22) (2.78,10.85)--(20.84,2.25) (20.27,21.25)--(20.84,2.25)}\FL{A}{15.67}{12.6}\FL{B}{22.2}{10.97}\FL{E}{1.15}{10.85}\FL{D}{20.7}{22.57}\FL{G}{14.17}{3.9}%
\FL{Z}{21.53}{1.05}}
\FD{115}{23.7}{21.87}{s}{\FN{(5.47,10.17)--(21.24,2.75) (9.25,19.44)--(2.24,2.26) (2.24,2.26)--(13.5,13.53) (21.24,2.75)--(9.25,19.44)}\FL{A}{3.88}{10.51}\FL{B}{22.55}{1.8}\FL{E}{8.85}{6.78}\FL{D}{9.1}{20.82}\FL{G}{1.15}{1.05}%
\FL{Z}{14.81}{14.48}}
\FD{116}{23.58}{22.89}{s}{\FN{(9.41,15.32)--(21.74,2.25) (16.02,20.52)--(2.74,10.08) (2.74,10.08)--(21.74,2.25) (16.02,20.52)--(10.11,7.04)}\FL{A}{8.6}{16.73}\FL{B}{14.23}{12.58}\FL{E}{22.43}{1.05}\FL{D}{16.45}{21.84}\FL{G}{1.15}{9.74}%
\FL{Z}{9.68}{5.72}}
\FD{118}{23.7}{19.64}{s}{\FN{(21.47,2.26)--(16.1,17.21) (19.13,8.77)--(2.47,2.52) (2.47,2.52)--(16.1,17.21) (21.47,2.26)--(10.21,10.86)}\FL{A}{20.72}{9.11}\FL{B}{22.55}{1.05}\FL{E}{16.25}{18.59}\FL{D}{14.81}{5.6}\FL{G}{1.15}{1.56}%
\FL{Z}{8.89}{11.82}}
\FD{119}{23.7}{19.06}{s}{\FN{(16.17,16.63)--(21.47,2.61) (16.17,16.63)--(2.47,2.01) (2.47,2.01)--(18.73,9.87) (21.47,2.61)--(10.71,10.8)}\FL{A}{16.32}{18.01}\FL{B}{22.55}{1.4}\FL{E}{20.21}{10.53}\FL{D}{9.4}{11.76}\FL{G}{1.15}{1.05}%
\FL{Z}{14.41}{6.24}}
\FD{120}{24.27}{13.11}{s}{\FN{(13.1,10.68)--(13.07,2.43) (13.1,10.68)--(2.64,2.43) (2.64,2.43)--(21.64,2.43) (8.07,6.71)--(21.64,2.43)}\FL{A}{13.24}{12.06}\FL{B}{14.62}{6.25}\FL{E}{13.22}{1.05}\FL{D}{6.98}{7.92}\FL{G}{1.15}{1.77}%
\FL{Z}{23.12}{1.77}}
\FD{121}{23.98}{18.03}{s}{\FN{(4.06,15.77)--(21.24,11) (4.06,15.77)--(14.08,7.7) (21.24,11)--(2.24,2.26) (12.96,13.3)--(2.24,2.26)}\FL{A}{2.97}{16.98}\FL{B}{13.38}{14.62}\FL{E}{22.83}{11.34}\FL{D}{8.18}{10.67}\FL{G}{14.77}{6.5}%
\FL{Z}{1.15}{1.05}}
\FD{123}{23.93}{18.4}{s}{\FN{(21.47,2.52)--(5.54,16.15) (12.79,9.95)--(2.47,2.31) (5.54,16.15)--(13.18,2.43) (21.47,2.52)--(2.47,2.31)}\FL{A}{13.87}{11.16}\FL{B}{22.78}{1.57}\FL{E}{4.85}{17.35}\FL{D}{1.15}{1.35}\FL{G}{8.24}{8.36}%
\FL{Z}{13.32}{1.05}}
\FD{124}{23.7}{20.65}{s}{\FN{(2.47,3.1)--(16.2,10.71) (2.47,3.1)--(11.53,18.22) (6.69,10.15)--(21.47,2.26) (11.53,18.22)--(21.47,2.26)}\FL{A}{1.15}{2.14}\FL{B}{17.69}{11.37}\FL{E}{10.83}{5.95}\FL{D}{11.38}{19.6}\FL{G}{5.21}{10.82}%
\FL{Z}{22.55}{1.05}}
\FD{125}{24.1}{17.61}{s}{\FN{(11.46,15.18)--(2.47,2.43) (11.46,15.18)--(11.86,2.43) (6.35,7.94)--(21.47,2.43) (2.47,2.43)--(21.47,2.43)}\FL{A}{11.61}{16.56}\FL{B}{1.15}{1.47}\FL{E}{5.03}{8.89}\FL{D}{12.01}{1.05}\FL{G}{13.29}{7.09}%
\FL{Z}{22.95}{1.77}}
\FD{126}{23.93}{22.41}{s}{\FN{(21.47,2.46)--(2.47,2.38) (21.47,2.46)--(10.24,19.97) (17.23,9.07)--(2.47,2.38) (14.6,2.43)--(10.24,19.97)}\FL{A}{22.78}{1.5}\FL{B}{14.74}{1.05}\FL{E}{1.15}{1.42}\FL{D}{10.1}{21.36}\FL{G}{18.55}{10.03}%
\FL{Z}{15.12}{6.55}}
\FD{131}{21.9}{28.69}{s}{\FN{(20.06,2.49)--(7.41,12.26) (2.24,2.26)--(17.72,12.74) (2.24,2.26)--(14.64,26.26) (20.06,2.49)--(14.64,26.26) (11.89,8.8)--(16.56,17.83)}\FL{Z}{14.78}{27.64}\FL{D}{19.31}{13.08}\FL{E}{5.92}{12.92}\FL{A}{11.69}{6.9}\FL{G}{1.15}{1.05}%
\FL{B}{20.75}{1.29}\FL{H}{18.05}{18.49}}
\FD{132}{28.93}{17.86}{s}{\FN{(20.73,9.42)--(2.47,15.85) (9.45,7.6)--(26.47,15.22) (2.47,15.85)--(13.83,2.43) (26.47,15.22)--(13.83,2.43) (16.69,10.84)--(19.21,7.87)}\FL{E}{1.15}{16.81}\FL{D}{27.78}{16.18}\FL{A}{16.86}{12.46}\FL{B}{22.76}{8.52}\FL{G}{8.14}{6.65}%
\FL{Z}{13.69}{1.05}\FL{H}{20.02}{6.46}}
\FD{133}{26.75}{26.77}{s}{\FN{(7.31,11.64)--(24.51,3.15) (14.18,24.34)--(2.24,2.26) (2.24,2.26)--(20.15,12.09) (24.51,3.15)--(14.18,24.34) (7.31,11.64)--(17.62,17.29)}\FL{D}{14.04}{25.72}\FL{A}{5.83}{12.3}\FL{E}{13.81}{6.9}\FL{G}{1.15}{1.05}\FL{Z}{21.64}{12.75}%
\FL{B}{25.6}{1.94}\FL{H}{18.93}{18.25}}
\FD{134}{29.01}{25.95}{s}{\FN{(9.92,15.72)--(26.78,2.26) (24.25,23.7)--(2.78,11.74) (2.78,11.74)--(26.78,2.26) (24.25,23.7)--(13.34,7.57) (9.92,15.72)--(16.97,12.94)}\FL{D}{24.95}{24.9}\FL{A}{8.83}{16.93}\FL{G}{1.15}{11.74}\FL{E}{27.86}{1.05}\FL{Z}{12.91}{6.25}%
\FL{B}{15.95}{8.88}\FL{H}{18.56}{12.6}}
\FD{136}{28.93}{21.31}{s}{\FN{(14.2,18.88)--(26.47,2.71) (2.47,2.01)--(19.46,11.95) (2.47,2.01)--(14.2,18.88) (8.93,11.31)--(26.47,2.71) (19.46,11.95)--(16.45,7.62)}\FL{E}{14.06}{20.26}\FL{G}{1.15}{1.05}\FL{Z}{7.62}{12.26}\FL{D}{13.89}{10.41}\FL{B}{27.78}{1.76}%
\FL{A}{20.77}{12.91}\FL{H}{16.28}{6.01}}
\FD{137}{28.7}{25.03}{s}{\FN{(4.46,22.36)--(26.24,22.82) (4.46,22.36)--(12.81,2.43) (12.81,2.43)--(16.17,22.6) (26.24,22.82)--(2.24,8.99) (4.46,22.36)--(2.24,8.99)}\FL{A}{3.37}{23.56}\FL{E}{16.31}{23.98}\FL{B}{27.55}{23.77}\FL{Z}{16.45}{15.47}\FL{D}{7.85}{10.51}%
\FL{G}{12.95}{1.05}\FL{H}{1.15}{7.79}}
\FD{138}{28.7}{21.11}{s}{\FN{(20.46,18.74)--(15.84,2.43) (20.46,18.74)--(2.47,2.31) (2.47,2.31)--(26.47,2.52) (26.47,2.52)--(9.58,18.65) (20.46,18.74)--(9.58,18.65)}\FL{A}{20.89}{20.06}\FL{D}{15.08}{15.83}\FL{B}{19.99}{10.89}\FL{E}{15.99}{1.05}\FL{Z}{27.55}{1.31}%
\FL{G}{1.15}{1.36}\FL{H}{8.89}{19.85}}
\FD{139}{28.48}{22.88}{s}{\FN{(8.49,20.51)--(26.24,2.49) (8.49,20.51)--(13.69,2.43) (2.24,2.38)--(26.24,2.49) (2.24,2.38)--(20.98,20.57) (8.49,20.51)--(20.98,20.57)}\FL{A}{8.06}{21.83}\FL{B}{14.8}{16.55}\FL{D}{9.34}{11.47}\FL{Z}{1.15}{1.17}\FL{G}{13.54}{1.05}%
\FL{E}{27.33}{1.28}\FL{H}{21.68}{21.77}}
\FD{141}{29.01}{15.85}{s}{\FN{(26.24,6.03)--(2.24,13.59) (2.24,13.59)--(13.57,3.84) (2.89,2.01)--(15.05,9.55) (2.89,2.01)--(26.24,6.03) (15.05,9.55)--(20.33,5.01)}\FL{E}{1.15}{14.8}\FL{A}{15.47}{10.87}\FL{G}{10.14}{4.73}\FL{B}{27.86}{6.03}\FL{Z}{13.72}{2.46}%
\FL{D}{1.58}{1.05}\FL{H}{21.14}{3.6}}
\FD{142}{29.38}{14.87}{s}{\FN{(12.69,12.5)--(2.64,2.6) (12.69,12.5)--(6.56,2.6) (6.04,5.96)--(10.77,2.6) (2.64,2.6)--(26.64,2.6) (12.69,12.5)--(26.64,2.6)}\FL{A}{13.12}{13.82}\FL{G}{4.73}{6.91}\FL{E}{10.24}{5.74}\FL{D}{1.15}{1.93}\FL{B}{6.06}{1.05}%
\FL{Z}{10.92}{1.22}\FL{H}{28.23}{2.26}}
\FD{143}{29.38}{14.24}{s}{\FN{(15.89,11.81)--(26.74,2.6) (15.89,11.81)--(21.15,2.6) (21.29,7.23)--(14.67,2.6) (26.74,2.6)--(2.74,2.6) (15.89,11.81)--(2.74,2.6)}\FL{A}{15.74}{13.19}\FL{E}{22.37}{8.44}\FL{G}{17.44}{6.23}\FL{Z}{14.17}{1.05}\FL{D}{21.65}{1.05}%
\FL{B}{28.23}{1.93}\FL{H}{1.15}{2.26}}
\FD{144}{21.92}{28.62}{s}{\FN{(3.1,25.5)--(19.18,16.42) (3.1,25.5)--(2.38,2.37) (2.78,15.11)--(19.18,16.42) (2.38,2.37)--(13.96,26.37) (3.1,25.5)--(13.96,26.37)}\FL{A}{2.41}{26.71}\FL{B}{13.48}{21.33}\FL{E}{20.77}{16.08}\FL{G}{1.15}{15.11}\FL{D}{1.95}{1.05}%
\FL{Z}{9.71}{13.94}\FL{H}{14.65}{27.57}}
\FD{147}{29.55}{23.84}{s}{\FN{(26.78,12.83)--(2.78,12.83) (13.08,21.41)--(13.08,2.43) (7.46,21.55)--(25.06,6.28)}\FL{A}{11.6}{11.18}\FL{B}{18.33}{14.24}\FL{G}{11.6}{16.01}\FL{K}{12.94}{22.79}\FL{L}{12.94}{1.05}%
\FL{M}{6.76}{22.76}\FL{N}{26.15}{5.07}\FL{T}{1.15}{12.83}\FL{H}{28.4}{12.83}}
\FD{148}{24.1}{28.86}{s}{\FN{(21.35,14.82)--(2.74,14.82) (11.39,26.43)--(11.39,2.43) (18.98,20.36)--(5.77,3.8)}\FL{A}{9.9}{16.47}\FL{B}{15.38}{13.41}\FL{G}{12.87}{10.17}\FL{K}{11.24}{27.81}\FL{L}{11.24}{1.05}%
\FL{M}{19.67}{21.56}\FL{N}{5.08}{2.6}\FL{T}{1.15}{15.16}\FL{H}{22.95}{15.16}}
\FD{149}{29.48}{24.99}{s}{\FN{(26.74,15.04)--(2.74,15.04) (17.92,22.56)--(17.92,2.43) (5.36,20.01)--(23.64,6.14)}\FL{A}{19.41}{16.69}\FL{B}{12.09}{16.65}\FL{G}{19.41}{11.14}\FL{K}{18.07}{23.94}\FL{L}{18.07}{1.05}%
\FL{M}{4.05}{20.97}\FL{N}{24.34}{4.94}\FL{T}{1.15}{15.38}\FL{H}{28.33}{15.38}}
\FD{150}{28.98}{28.68}{s}{\FN{(26.24,12.8)--(2.74,12.8) (17.42,24.26)--(17.42,2.43) (23.64,26.43)--(3.68,4.75)}\FL{A}{18.91}{11.15}\FL{B}{10.28}{14.21}\FL{G}{19.28}{19.28}\FL{K}{17.57}{25.64}\FL{L}{17.57}{1.05}%
\FL{M}{24.33}{27.63}\FL{N}{2.6}{3.54}\FL{T}{1.15}{12.46}\FL{H}{27.83}{12.46}}
\FD{152}{34.88}{27.61}{s}{\FN{(32.14,9.11)--(2.64,9.11) (13.48,25.18)--(13.48,5.91) (8.44,22.93)--(18.84,2.37) (7.38,21.13)--(28.09,5.36)}\FL{A}{11.99}{7.46}\FL{B}{16.7}{10.53}\FL{D}{22.66}{7.57}\FL{E}{14.96}{17.15}\FL{Z}{11.67}{19.9}%
\FL{G}{11.89}{12.63}\FL{T}{1.15}{8.45}\FL{H}{33.73}{8.77}\FL{O}{29.4}{4.4}\FL{S}{5.79}{21.47}\FL{K}{13.33}{26.56}%
\FL{L}{13.33}{4.53}\FL{N}{19.27}{1.05}\FL{M}{7.74}{24.13}}
\FD{153}{34.98}{20.36}{s}{\FN{(24.63,12.85)--(4.73,6.5) (6.86,18.11)--(11.75,2.43) (2.74,10.95)--(32.24,6.72) (3.07,16.95)--(25.9,6.56)}\FL{A}{8.85}{6.25}\FL{B}{13.89}{7.75}\FL{D}{17.42}{12.11}\FL{E}{6.6}{13.79}\FL{Z}{23.3}{9.52}%
\FL{G}{10.67}{11.41}\FL{T}{3.41}{5.54}\FL{H}{26.12}{13.51}\FL{O}{27.22}{5.61}\FL{S}{1.75}{17.9}\FL{K}{6.17}{19.31}%
\FL{L}{11.61}{1.05}\FL{N}{33.83}{6.38}\FL{M}{1.15}{11.28}}
\FD{154}{34.88}{23.68}{s}{\FN{(32.24,19.67)--(10.52,9.44) (9.42,21.43)--(20.42,2.43) (7.05,20.25)--(30.17,10.05) (2.74,16.75)--(30.1,16.75)}\FL{A}{14.43}{9.49}\FL{B}{20.86}{12.61}\FL{D}{26.85}{15.34}\FL{E}{11.18}{15.1}\FL{Z}{15.14}{18.37}%
\FL{G}{12.25}{19.64}\FL{T}{9.43}{8.23}\FL{H}{33.73}{20.34}\FL{O}{31.73}{16.75}\FL{S}{1.15}{17.09}\FL{K}{8.73}{22.63}%
\FL{L}{20.57}{1.05}\FL{N}{31.65}{9.39}\FL{M}{5.73}{21.2}}
\FD{155}{34.6}{24.77}{s}{\FN{(31.97,20.2)--(5.05,9.85) (6.94,22.52)--(14.14,4.22) (2.47,18.96)--(24.69,11.09) (29.71,21.8)--(5.13,2.25)}\FL{A}{8.46}{12.69}\FL{B}{16.32}{15.73}\FL{D}{24.79}{15.81}\FL{E}{10.72}{8.57}\FL{Z}{19.44}{11.35}%
\FL{G}{7.75}{15.43}\FL{T}{3.57}{9.19}\FL{H}{33.45}{20.86}\FL{O}{4.44}{1.05}\FL{S}{30.8}{23}\FL{K}{6.24}{23.72}%
\FL{L}{13.99}{2.84}\FL{N}{26.17}{10.43}\FL{M}{1.15}{19.92}}
\FD{157}{35.05}{21.15}{s}{\FN{(28.21,18.88)--(10.26,5.28) (10.36,18.89)--(23.28,2.37) (3.47,9.93)--(31.44,18.16) (2.78,14.04)--(32.28,14.04)}\FL{A}{16.77}{8.18}\FL{B}{24.09}{17.69}\FL{D}{22.64}{12.64}\FL{E}{14.74}{15.85}\FL{Z}{17.32}{15.42}%
\FL{G}{14.18}{11.44}\FL{T}{9.56}{4.08}\FL{H}{28.91}{20.09}\FL{O}{33.9}{14.04}\FL{S}{1.15}{14.04}\FL{K}{9.27}{20.1}%
\FL{L}{23.71}{1.05}\FL{N}{32.93}{18.82}\FL{M}{1.99}{9.26}}
\FD{158}{34.91}{21.87}{s}{\FN{(31.63,6.22)--(5.69,6.22) (12.97,19.5)--(12.97,2.37) (2.78,17.65)--(32.28,4.52) (3.7,19.1)--(23.48,2.45)}\FL{A}{10.85}{7.76}\FL{B}{28.62}{4.6}\FL{D}{18.5}{4.67}\FL{E}{11.43}{10.18}\FL{G}{14.51}{14.23}%
\FL{T}{4.2}{5.56}\FL{H}{32.72}{7.43}\FL{O}{24.17}{1.25}\FL{S}{3.27}{20.42}\FL{K}{12.54}{20.82}\FL{L}{12.54}{1.05}%
\FL{N}{33.76}{3.86}\FL{M}{1.15}{17.65}\FL{Z}{8.91}{16.69}}
\FD{159}{34.88}{30.52}{s}{\FN{(29.63,15.5)--(5.1,10.1) (6.82,28.15)--(13.64,2.43) (3.91,25.15)--(26.61,7.86) (2.74,15.75)--(32.24,7.4)}\FL{A}{10.13}{9.53}\FL{B}{20.01}{14.82}\FL{D}{14.83}{10.66}\FL{E}{11.98}{14.91}\FL{Z}{25.33}{10.87}%
\FL{G}{7.07}{20.95}\FL{T}{3.62}{9.44}\FL{H}{31.22}{15.83}\FL{O}{33.73}{6.74}\FL{S}{1.15}{16.09}\FL{K}{6.39}{29.47}%
\FL{L}{13.49}{1.05}\FL{N}{27.92}{6.91}\FL{M}{3.21}{26.35}}
\FD{160}{34.74}{28.66}{s}{\FN{(31.35,14.11)--(2.78,14.11) (16.4,26.22)--(16.4,3.92) (11.63,26.29)--(32.28,7.05) (25.44,24.96)--(12.55,2.37)}\FL{A}{14.91}{12.46}\FL{B}{25.51}{15.52}\FL{D}{20.2}{12.46}\FL{E}{14.81}{9.45}\FL{Z}{23.31}{17.89}%
\FL{G}{17.88}{22.51}\FL{T}{1.15}{14.11}\FL{H}{32.94}{13.77}\FL{O}{12.13}{1.05}\FL{S}{26.13}{26.16}\FL{K}{16.25}{27.61}%
\FL{L}{16.25}{2.54}\FL{N}{33.59}{6.09}\FL{M}{10.94}{27.49}}
\FD{162}{34.98}{25.36}{s}{\FN{(32.24,12.2)--(2.74,12.2) (16.2,22.86)--(16.2,2.43) (9.24,22.84)--(28.01,7.85) (19.51,22.99)--(2.82,7.43)}\FL{A}{17.68}{10.55}\FL{B}{23.38}{13.6}\FL{D}{7.12}{13.6}\FL{E}{14.71}{20.56}\FL{Z}{12.07}{18.49}%
\FL{G}{17.68}{17.95}\FL{T}{1.15}{11.86}\FL{H}{33.83}{11.86}\FL{O}{1.51}{6.47}\FL{S}{19.94}{24.31}\FL{K}{16.34}{24.24}%
\FL{L}{16.34}{1.05}\FL{N}{29.32}{6.9}\FL{M}{8.54}{24.05}}
\FD{163}{34.77}{26.98}{s}{\FN{(31.2,12.74)--(6.94,12.49) (11.01,24.73)--(20.41,2.43) (10.81,20.58)--(32.14,9.99) (27.51,18.89)--(2.64,9.28)}\FL{A}{15.18}{10.93}\FL{B}{27.2}{14.24}\FL{D}{10.87}{10.91}\FL{E}{16.12}{16.34}\FL{Z}{20.2}{17.62}%
\FL{G}{14.37}{20.56}\FL{T}{5.35}{12.15}\FL{H}{32.79}{13.08}\FL{O}{1.15}{8.62}\FL{S}{28.83}{19.85}\FL{K}{10.32}{25.93}%
\FL{L}{20.56}{1.05}\FL{N}{33.62}{9.33}\FL{M}{10.11}{21.78}}
\FD{164}{34.74}{22.03}{s}{\FN{(26.47,16.57)--(5.73,10.66) (13.72,19.66)--(19.46,2.37) (3.22,17.78)--(31.97,14.46) (2.47,19.97)--(24.13,4.12)}\FL{A}{17.79}{12.62}\FL{B}{22.94}{17.14}\FL{D}{11.95}{10.79}\FL{E}{15.88}{8.24}\FL{Z}{6.04}{19.09}%
\FL{G}{16.07}{17.86}\FL{T}{4.24}{10}\FL{H}{27.95}{17.24}\FL{O}{24.83}{2.92}\FL{S}{1.15}{20.92}\FL{K}{13.3}{20.98}%
\FL{L}{19.88}{1.05}\FL{N}{33.59}{14.46}\FL{M}{1.73}{17.12}}
\FD{165}{34.6}{26.39}{s}{\FN{(30.3,14.79)--(2.98,14.79) (14.51,23.96)--(14.51,2.43) (12.2,23.51)--(28.19,4.1) (2.64,17.29)--(32.14,5.17)}\FL{A}{13.03}{16.44}\FL{B}{20.2}{16.2}\FL{D}{8.22}{13.24}\FL{E}{12.97}{11.29}\FL{Z}{25.93}{9.38}%
\FL{G}{16}{21.37}\FL{T}{1.39}{14.45}\FL{H}{31.89}{15.13}\FL{O}{33.45}{4.22}\FL{S}{1.15}{17.95}\FL{K}{14.37}{25.34}%
\FL{L}{14.37}{1.05}\FL{N}{29.28}{2.89}\FL{M}{11.78}{24.83}}
\FD{167}{23.48}{16.92}{s}{\FN{(7.65,2.43)--(20.84,2.43) (7.65,2.43)--(7.65,10.93) (12.31,2.43)--(1.84,14.67) (20.84,2.43)--(1.84,14.67)}\FL{A}{7.22}{1.11}\FL{B}{12.45}{1.05}\FL{D}{22.33}{1.77}\FL{G}{6.06}{7.54}\FL{E}{8.16}{12.47}%
\FL{Z}{1.15}{15.87}}
\FD{168}{21.03}{23.63}{s}{\FN{(2.74,7.54)--(14.33,7.54) (2.74,7.54)--(2.74,21.26) (2.74,12.72)--(18.79,2.26) (2.74,21.26)--(18.79,2.26)}\FL{A}{1.26}{6.87}\FL{B}{10.19}{5.99}\FL{D}{15.82}{8.2}\FL{G}{1.15}{13.05}\FL{E}{2.31}{22.58}%
\FL{Z}{19.88}{1.05}}
\FD{169}{23.43}{23.8}{s}{\FN{(2.78,2.43)--(20.8,2.43) (2.78,2.43)--(2.78,21.43) (11.5,2.43)--(2.78,21.43) (20.8,2.43)--(2.78,8.31)}\FL{A}{1.69}{1.22}\FL{B}{11.65}{1.05}\FL{D}{22.28}{1.77}\FL{G}{2.35}{22.75}\FL{E}{1.15}{8.31}%
\FL{Z}{10.95}{7.2}}
\FD{170}{24.32}{23.62}{s}{\FN{(13.12,8.4)--(21.56,21.37) (2.64,15.94)--(21.52,2.37) (2.64,15.94)--(21.54,12.66) (21.56,21.37)--(21.52,2.37)}\FL{A}{12.03}{7.19}\FL{B}{15.88}{15.35}\FL{D}{22.26}{22.57}\FL{G}{1.15}{16.6}\FL{E}{21.95}{1.05}%
\FL{Z}{23.17}{12.66}}
\FD{171}{24.38}{21.11}{s}{\FN{(2.74,2.43)--(21.74,2.43) (2.74,2.43)--(2.74,18.74) (21.74,2.43)--(2.74,9.54) (10.91,2.43)--(2.74,18.74)}\FL{A}{1.65}{1.22}\FL{B}{23.23}{1.77}\FL{D}{11.05}{1.05}\FL{G}{1.15}{9.88}\FL{E}{2.31}{20.06}%
\FL{Z}{9.5}{8.63}}
\FD{172}{23.31}{19.83}{s}{\FN{(6.95,2.43)--(20.84,2.43) (6.95,2.43)--(6.95,13.51) (20.84,2.43)--(1.84,17.58) (12.15,2.43)--(1.84,17.58)}\FL{A}{6.52}{1.11}\FL{B}{22.16}{1.47}\FL{D}{12.3}{1.05}\FL{G}{7.45}{15.06}\FL{E}{5.36}{9.75}%
\FL{Z}{1.15}{18.78}}
\FD{173}{24.21}{20.26}{s}{\FN{(2.74,7.71)--(14.96,7.71) (2.74,7.71)--(2.74,18.01) (2.74,18.01)--(21.74,2.01) (2.74,12.79)--(21.74,2.01)}\FL{A}{1.26}{7.05}\FL{B}{16.28}{8.67}\FL{D}{11.52}{6.1}\FL{G}{2.05}{19.21}\FL{E}{1.15}{13.13}%
\FL{Z}{23.06}{1.05}}
\FD{174}{18.12}{23.74}{s}{\FN{(2.74,9.31)--(15.38,9.31) (2.74,21.37)--(2.74,2.37) (15.38,9.31)--(2.74,21.37) (2.74,2.37)--(11.39,13.12)}\FL{A}{1.15}{8.97}\FL{B}{16.97}{8.97}\FL{D}{9.13}{7.9}\FL{G}{2.31}{22.69}\FL{E}{2.31}{1.05}%
\FL{Z}{12.7}{14.07}}
\FD{175}{24.27}{13.15}{s}{\FN{(21.64,2.43)--(2.64,2.43) (11.6,2.43)--(11.6,10.72) (21.64,2.43)--(8.51,7.86) (2.64,2.43)--(11.6,10.72)}\FL{A}{11.75}{1.05}\FL{B}{23.12}{1.77}\FL{D}{1.15}{1.77}\FL{G}{13.14}{7.7}\FL{E}{11.75}{12.1}%
\FL{Z}{7.42}{9.07}}
\FD{176}{24.38}{11.28}{s}{\FN{(21.64,2.43)--(2.64,2.43) (9.87,2.43)--(9.87,8.91) (21.64,2.43)--(9.87,8.91) (2.64,2.43)--(14.58,6.32)}\FL{A}{9.72}{1.05}\FL{B}{23.23}{2.09}\FL{D}{1.15}{1.77}\FL{G}{9.44}{10.23}\FL{E}{8.33}{5.9}%
\FL{Z}{15.67}{7.52}}
\FD{177}{24.13}{12.82}{s}{\FN{(21.78,10.56)--(13.14,3.6) (13.19,8.29)--(21.66,2.01) (21.78,10.56)--(2.78,5.54) (21.66,2.01)--(2.78,5.54)}\FL{A}{18.81}{6.06}\FL{B}{22.86}{11.77}\FL{D}{12.71}{2.28}\FL{G}{12.76}{9.61}\FL{E}{22.98}{1.05}%
\FL{Z}{1.15}{5.54}}
\FD{178}{24.27}{14.05}{s}{\FN{(15.53,7.02)--(2.64,2.43) (9.32,11.68)--(11.94,2.43) (9.32,11.68)--(21.64,2.43) (2.64,2.43)--(21.64,2.43)}\FL{A}{9.06}{6.34}\FL{B}{16.62}{8.23}\FL{D}{1.15}{1.77}\FL{G}{8.89}{13}\FL{E}{11.8}{1.05}%
\FL{Z}{23.12}{1.77}}
\FD{180}{24.55}{23.09}{s}{\FN{(2.78,13.93)--(21.78,13.93) (2.78,2.37)--(2.78,20.84) (2.78,2.37)--(10.48,18.04) (21.78,13.93)--(2.78,20.84)}\FL{A}{1.15}{13.93}\FL{B}{9.74}{12.52}\FL{D}{23.4}{13.93}\FL{G}{2.35}{1.05}\FL{E}{2.08}{22.04}%
\FL{Z}{10.91}{19.36}}
\FD{181}{24.41}{19.69}{s}{\FN{(2.78,17.26)--(21.78,17.26) (2.78,17.26)--(2.78,2.37) (11.28,17.26)--(2.78,2.37) (21.78,17.26)--(2.78,11.44)}\FL{A}{1.69}{18.47}\FL{B}{11.43}{18.64}\FL{D}{23.26}{17.92}\FL{G}{2.35}{1.05}\FL{E}{1.15}{11.44}%
\FL{Z}{10.14}{12.16}}
\FD{182}{23.35}{23.51}{s}{\FN{(2.74,16.49)--(16.5,16.49) (2.74,16.49)--(2.74,2.25) (2.74,8.25)--(21.11,21.25) (2.74,2.25)--(21.11,21.25)}\FL{A}{1.43}{17.44}\FL{B}{13.88}{18.04}\FL{D}{17.99}{15.83}\FL{G}{1.15}{7.91}\FL{E}{2.05}{1.05}%
\FL{Z}{22.2}{22.46}}
\FD{183}{23.87}{14.72}{s}{\FN{(7.2,12.12)--(21.24,12.12) (7.2,12.12)--(7.2,4.84) (14.02,12.12)--(2.24,2.26) (21.24,12.12)--(2.24,2.26)}\FL{A}{6.51}{13.33}\FL{B}{14.52}{13.67}\FL{D}{22.72}{12.79}\FL{G}{5.72}{8.07}\FL{E}{7.37}{3.22}%
\FL{Z}{1.15}{1.05}}
\FD{184}{23.61}{23.62}{s}{\FN{(2.78,10.6)--(20.83,10.6) (2.78,2.25)--(2.78,21.25) (20.83,10.6)--(2.78,2.25) (2.78,21.25)--(11.47,6.27)}\FL{A}{1.15}{10.6}\FL{B}{22.46}{10.6}\FL{D}{9.91}{12.25}\FL{G}{2.08}{1.05}\FL{E}{2.35}{22.57}%
\FL{Z}{12.16}{5.07}}
\FD{185}{23.7}{15.33}{s}{\FN{(4.37,9.75)--(15.65,10.07) (4.37,9.75)--(2.24,2.26) (2.24,2.26)--(21.24,13.33) (3.62,7.1)--(21.24,13.33)}\FL{A}{2.78}{10.09}\FL{B}{16.97}{9.12}\FL{D}{11.88}{11.58}\FL{G}{1.15}{1.05}\FL{E}{1.99}{7.1}%
\FL{Z}{22.55}{14.28}}
\FD{186}{23.87}{14.73}{s}{\FN{(7.71,12.3)--(21.24,12.3) (7.71,12.3)--(7.71,5.15) (21.24,12.3)--(2.24,2.26) (12.89,12.3)--(2.24,2.26)}\FL{A}{7.02}{13.5}\FL{B}{22.72}{12.96}\FL{D}{13.03}{13.68}\FL{G}{8.14}{3.83}\FL{E}{6.22}{8.08}%
\FL{Z}{1.15}{1.05}}
\FD{187}{24.08}{23.8}{s}{\FN{(2.74,21.37)--(21.62,21.37) (2.74,21.37)--(2.74,2.37) (21.62,21.37)--(2.74,10.44) (12.89,21.37)--(2.74,2.37)}\FL{A}{2.05}{22.57}\FL{B}{22.93}{22.33}\FL{D}{13.04}{22.75}\FL{G}{1.15}{10.1}\FL{E}{2.31}{1.05}%
\FL{Z}{10.07}{12.84}}
\FD{188}{24.01}{15.03}{s}{\FN{(10.84,4.88)--(2.73,12.77) (2.24,2.26)--(12.68,10.23) (2.24,2.26)--(21.24,8.05) (2.73,12.77)--(21.24,8.05)}\FL{A}{5.95}{7.09}\FL{B}{11.26}{3.56}\FL{D}{1.64}{13.98}\FL{G}{1.15}{1.05}\FL{E}{13.49}{11.64}%
\FL{Z}{22.86}{8.05}}
\FD{189}{24.27}{12.23}{s}{\FN{(21.64,2.43)--(10.77,7.03) (15.77,2.43)--(15.76,9.86) (21.64,2.43)--(2.64,2.43) (15.76,9.86)--(2.64,2.43)}\FL{A}{17.51}{5.69}\FL{B}{23.12}{1.77}\FL{D}{9.68}{8.24}\FL{G}{15.92}{1.05}\FL{E}{16.19}{11.18}%
\FL{Z}{1.15}{1.77}}
\FD{190}{23.93}{18.77}{s}{\FN{(21.47,2.4)--(7.05,16.4) (12.8,10.82)--(2.47,2.46) (21.47,2.4)--(2.47,2.46) (7.05,16.4)--(13.09,2.43)}\FL{A}{13.89}{12.02}\FL{B}{22.78}{1.45}\FL{D}{6.62}{17.72}\FL{G}{1.15}{1.51}\FL{E}{8.47}{9.21}%
\FL{Z}{13.23}{1.05}}
\FD{191}{24.1}{15.76}{s}{\FN{(19.83,13.5)--(2.64,2.46) (12.02,8.49)--(21.64,2.4) (19.83,13.5)--(12.11,2.43) (2.64,2.46)--(21.64,2.4)}\FL{A}{11.33}{9.69}\FL{B}{20.53}{14.71}\FL{D}{1.15}{1.79}\FL{G}{17.19}{7.05}\FL{E}{22.95}{1.45}%
\FL{Z}{11.97}{1.05}}
\FD{193}{23.58}{22.09}{s}{\FN{(1.84,2.25)--(20.84,12.62) (10.8,7.14)--(1.99,19.84) (1.84,2.25)--(10.81,16.46) (20.84,12.62)--(1.99,19.84)}\FL{A}{11.49}{5.94}\FL{B}{1.15}{1.05}\FL{D}{22.43}{12.96}\FL{G}{5.82}{11.57}\FL{E}{1.29}{21.04}%
\FL{Z}{11.24}{17.78}}
\FD{194}{24.01}{21.52}{s}{\FN{(2.24,2.26)--(21.24,8.37) (10.36,4.87)--(10.18,19.09) (2.24,2.26)--(10.18,19.09) (21.24,8.37)--(5.44,9.04)}\FL{A}{10.79}{3.55}\FL{B}{1.15}{1.05}\FL{D}{22.86}{8.37}\FL{G}{10.32}{20.47}\FL{E}{12.11}{10.14}%
\FL{Z}{3.95}{9.7}}
\FD{195}{23.62}{23.09}{s}{\FN{(2.78,12.09)--(18.25,12.09) (14.37,17.42)--(14.37,2.43) (2.78,12.09)--(21.78,20.84) (14.37,2.43)--(21.78,20.84)}\FL{A}{12.88}{10.44}\FL{B}{1.15}{12.09}\FL{D}{19.74}{11.43}\FL{G}{13.94}{18.74}\FL{E}{14.51}{1.05}%
\FL{Z}{22.47}{22.04}}
\FD{196}{23.98}{22.53}{s}{\FN{(10.78,12.03)--(21.24,12.17) (17.89,20.16)--(15.13,8.99) (17.89,20.16)--(2.24,2.26) (21.24,12.17)--(2.24,2.26)}\FL{A}{14.63}{13.51}\FL{B}{9.47}{12.99}\FL{D}{22.83}{12.51}\FL{G}{18.32}{21.48}\FL{E}{15.83}{7.79}%
\FL{Z}{1.15}{1.05}}
\FD{197}{23.62}{22.2}{s}{\FN{(20.84,11.96)--(1.84,2.25) (20.84,11.96)--(2.62,19.95) (1.84,2.25)--(13.09,15.36) (15.18,9.06)--(2.62,19.95)}\FL{A}{22.47}{11.96}\FL{B}{1.15}{1.05}\FL{D}{15.88}{7.86}\FL{G}{13.79}{16.56}\FL{E}{1.93}{21.15}%
\FL{Z}{8.67}{12.79}}
\FD{198}{23.87}{15.53}{s}{\FN{(15.75,2.6)--(2.64,2.6) (15.75,2.6)--(15.75,9.96) (2.64,2.6)--(21.64,13.27) (9.71,2.6)--(21.64,13.27)}\FL{A}{16.18}{1.28}\FL{B}{1.15}{1.94}\FL{D}{9.21}{1.05}\FL{G}{15.24}{11.51}\FL{E}{17.23}{7.34}%
\FL{Z}{22.72}{14.48}}
\FD{199}{24.24}{17.07}{s}{\FN{(21.47,5.82)--(8.12,5.82) (21.47,5.82)--(21.47,14.82) (21.47,14.82)--(2.47,2.01) (21.47,8.89)--(2.47,2.01)}\FL{A}{23.06}{5.48}\FL{B}{6.81}{6.78}\FL{D}{13.16}{4.2}\FL{G}{22.16}{16.02}\FL{E}{23.09}{8.89}%
\FL{Z}{1.15}{1.05}}
\FD{200}{21.34}{23.74}{s}{\FN{(18.6,9.66)--(2.74,9.66) (18.6,21.37)--(18.6,2.37) (2.74,9.66)--(18.6,21.37) (18.6,2.37)--(9.48,14.64)}\FL{A}{20.19}{9.33}\FL{B}{1.15}{9.33}\FL{D}{12.37}{8.26}\FL{G}{19.03}{22.69}\FL{E}{19.03}{1.05}%
\FL{Z}{8.39}{15.85}}
\FD{201}{23.48}{16.33}{s}{\FN{(16.52,2.43)--(2.64,2.43) (16.52,2.43)--(16.52,10.95) (12.35,2.43)--(21.64,14.08) (2.64,2.43)--(21.64,14.08)}\FL{A}{16.95}{1.11}\FL{B}{12.2}{1.05}\FL{D}{1.15}{1.77}\FL{G}{18.11}{7.33}\FL{E}{16.02}{12.49}%
\FL{Z}{22.33}{15.28}}
\FD{202}{24.21}{21.34}{s}{\FN{(21.47,6.95)--(7.96,6.95) (21.47,6.95)--(21.47,19.09) (21.47,11.17)--(2.47,2.01) (21.47,19.09)--(2.47,2.01)}\FL{A}{22.95}{6.29}\FL{B}{12.89}{5.33}\FL{D}{6.48}{7.61}\FL{G}{23.06}{11.51}\FL{E}{22.16}{20.29}%
\FL{Z}{1.15}{1.05}}
\FD{203}{24.21}{22.62}{s}{\FN{(21.47,2.43)--(2.47,2.43) (21.47,2.43)--(21.47,20.25) (12.09,2.43)--(21.47,20.25) (2.47,2.43)--(21.47,10.74)}\FL{A}{22.55}{1.22}\FL{B}{11.94}{1.05}\FL{D}{1.15}{1.47}\FL{G}{21.89}{21.57}\FL{E}{23.06}{11.08}%
\FL{Z}{13.65}{8.85}}
\FD{204}{20.23}{23.62}{s}{\FN{(11.62,16.5)--(1.84,2.25) (5.49,21.25)--(17.46,11.98) (5.49,21.25)--(10.83,7.85) (1.84,2.25)--(17.46,11.98)}\FL{A}{12.43}{17.91}\FL{B}{7.08}{12.99}\FL{D}{1.15}{1.05}\FL{G}{5.06}{22.57}\FL{E}{19.08}{11.98}%
\FL{Z}{11.53}{6.65}}
\FD{206}{18.81}{23.68}{s}{\FN{(6.57,14.31)--(16.97,2.25) (2.24,4.16)--(12.72,13.09) (2.24,4.16)--(9.53,21.25) (16.97,2.25)--(9.53,21.25)}\FL{A}{9.55}{8.37}\FL{B}{5.25}{15.27}\FL{D}{17.66}{1.05}\FL{G}{1.15}{2.95}\FL{E}{14.21}{13.75}%
\FL{Z}{9.38}{22.63}}
\FD{207}{23.58}{18.22}{s}{\FN{(5.58,2.25)--(13.21,9.69) (12.28,3.67)--(1.84,15.97) (5.58,2.25)--(20.84,5.48) (1.84,15.97)--(20.84,5.48)}\FL{A}{7.68}{6.47}\FL{B}{4.88}{1.05}\FL{D}{13.91}{10.89}\FL{G}{12.71}{2.35}\FL{E}{1.15}{17.17}%
\FL{Z}{22.43}{5.14}}
\FD{208}{23.87}{21.76}{s}{\FN{(2.64,6.19)--(19.61,19.51) (11.1,12.83)--(21.64,2.26) (2.64,6.19)--(21.64,2.26) (19.61,19.51)--(10.57,4.55)}\FL{A}{10.29}{14.24}\FL{B}{1.15}{5.53}\FL{D}{20.31}{20.71}\FL{G}{22.72}{1.05}\FL{E}{16.06}{10.5}%
\FL{Z}{10.14}{3.23}}
\FD{209}{24.1}{14.66}{s}{\FN{(2.47,12.31)--(21.47,12.15) (11.88,12.23)--(2.89,2.25) (2.47,12.31)--(10.75,6.44) (21.47,12.15)--(2.89,2.25)}\FL{A}{12.03}{13.61}\FL{B}{1.15}{13.26}\FL{D}{22.95}{12.81}\FL{G}{5.7}{7.66}\FL{E}{2.2}{1.05}%
\FL{Z}{11.45}{5.24}}
\FD{210}{21.47}{23.74}{s}{\FN{(18.7,11.88)--(2.74,11.88) (18.7,2.37)--(18.7,21.37) (2.74,11.88)--(18.7,2.37) (18.7,21.37)--(11.06,6.92)}\FL{A}{20.32}{11.88}\FL{B}{1.15}{12.22}\FL{D}{12.73}{13.53}\FL{G}{19.12}{1.05}\FL{E}{19.12}{22.69}%
\FL{Z}{10.36}{5.72}}
\FD{211}{23.91}{23.51}{s}{\FN{(21.17,12.28)--(11.17,12.28) (21.17,12.28)--(21.17,2.25) (21.17,2.25)--(2.24,21.25) (21.17,6.29)--(2.24,21.25)}\FL{A}{22.76}{12.62}\FL{B}{9.69}{11.62}\FL{D}{14.09}{13.83}\FL{G}{21.86}{1.05}\FL{E}{22.76}{5.95}%
\FL{Z}{1.15}{22.46}}
\FD{212}{23.31}{18.78}{s}{\FN{(17.3,16)--(2.47,16.77) (17.3,16)--(15.16,7.07) (2.47,16.77)--(21.47,2.25) (10.86,16.33)--(21.47,2.25)}\FL{A}{17.99}{17.2}\FL{B}{1.15}{17.73}\FL{D}{10.72}{17.71}\FL{G}{14.66}{5.52}\FL{E}{17.4}{10.1}%
\FL{Z}{22.16}{1.05}}
\FD{213}{19.94}{23.68}{s}{\FN{(17.47,6.75)--(8.96,21.25) (17.47,6.75)--(1.84,2.25) (8.96,21.25)--(11.67,5.08) (12.49,15.23)--(1.84,2.25)}\FL{A}{18.79}{5.8}\FL{B}{8.82}{22.63}\FL{D}{13.81}{16.19}\FL{G}{12.1}{3.76}\FL{E}{1.15}{1.05}%
\FL{Z}{8.81}{13.01}}
\FD{214}{20.87}{23.62}{s}{\FN{(18.13,11.25)--(2.47,3.79) (18.68,2.25)--(17.51,21.25) (18.68,2.25)--(10.87,13.54) (2.47,3.79)--(17.51,21.25)}\FL{A}{19.72}{11.59}\FL{B}{13.27}{7.41}\FL{D}{1.15}{2.83}\FL{G}{19.37}{1.05}\FL{E}{17.94}{22.57}%
\FL{Z}{9.78}{14.75}}
\FD{215}{23.2}{23.8}{s}{\FN{(20.46,21.37)--(2.47,21.37) (20.46,21.37)--(20.46,2.37) (10.22,21.37)--(20.46,2.37) (2.47,21.37)--(20.46,9.38)}\FL{A}{21.16}{22.57}\FL{B}{10.08}{22.75}\FL{D}{1.15}{22.33}\FL{G}{20.89}{1.05}\FL{E}{22.05}{9.04}%
\FL{Z}{13.48}{12.1}}
\FD{216}{14.63}{23.62}{s}{\FN{(11.89,14.68)--(5.38,14.68) (11.89,14.68)--(11.89,2.37) (11.89,7.19)--(1.84,21.37) (11.89,2.37)--(1.84,21.37)}\FL{A}{13.2}{15.63}\FL{B}{7.4}{16.08}\FL{D}{3.79}{14.34}\FL{G}{13.48}{6.85}\FL{E}{12.32}{1.05}%
\FL{Z}{1.15}{22.57}}
\FD{217}{23.31}{22.43}{s}{\FN{(14.09,20)--(2.47,20) (14.09,20)--(14.09,9.14) (9.55,20)--(21.47,2.25) (2.47,20)--(21.47,2.25)}\FL{A}{14.24}{21.38}\FL{B}{9.4}{21.38}\FL{D}{1.15}{20.96}\FL{G}{15.68}{13.57}\FL{E}{13.28}{7.73}%
\FL{Z}{22.16}{1.05}}
\FD{222}{42.9}{38.38}{n}{\FN{(21.59,34.29)--(39.57,3.38) (21.59,34.29)--(3.32,5.38) (3.32,5.38)--(28.71,22.06) (39.57,3.38)--(12.72,20.25)}\FL{A}{21.89}{37.08}\FL{B}{41.45}{1.3}\FL{D}{30.13}{23.09}\FL{G}{1.45}{3.3}\FL{E}{11.12}{20.96}%
\FL{Z}{19.24}{13.61}}
\FD{226}{34.14}{31.03}{n}{\FN{(30.97,27.06)--(30.9,3.72) (30.97,27.06)--(3.05,9.81) (3.05,9.81)--(30.94,16.71) (30.9,3.72)--(17.38,18.67)}\FL{A}{31.83}{29.73}\FL{B}{32.3}{1.3}\FL{D}{32.69}{16.71}\FL{G}{1.45}{9.1}\FL{E}{15.5}{20.75}%
\FL{Z}{20.67}{12.38}}
\FD{231}{38.04}{33.36}{n}{\FN{(22.19,29.27)--(34.71,6.68) (22.19,29.27)--(3.32,3.38) (3.32,3.38)--(28.84,17.27) (34.71,6.68)--(15.88,20.61) (15.88,20.61)--(20.31,12.63)}\FL{A}{22.49}{32.06}\FL{B}{36.59}{4.6}\FL{D}{30.44}{17.98}\FL{G}{1.45}{1.3}\FL{E}{14.47}{21.64}%
\FL{Z}{24.19}{16.66}\FL{H}{21.18}{9.96}}
\FD{235}{39.15}{33.99}{n}{\FN{(24.04,29.9)--(35.82,3.59) (24.04,29.9)--(3.32,3.38) (3.32,3.38)--(29.42,17.89) (35.82,3.59)--(14.23,17.34)}\FL{A}{24.34}{32.69}\FL{B}{37.7}{1.51}\FL{D}{31.02}{18.6}\FL{G}{1.45}{1.3}\FL{E}{12.82}{18.37}%
\FL{Z}{20.64}{11.09}}
\FD{240}{31.23}{36.68}{s}{\FN{(16.48,34.25)--(29,5.01) (16.48,34.25)--(1.84,2.25) (1.84,2.25)--(21.01,23.67) (29,5.01)--(5.12,21.56) (16.48,34.25)--(5.12,21.56)}\FL{A}{16.62}{35.63}\FL{B}{30.08}{3.8}\FL{D}{22.49}{24.33}\FL{G}{1.15}{1.05}\FL{E}{7.47}{18.24}%
\FL{Z}{13.96}{13.68}\FL{H}{3.81}{22.52}}
\FD{241}{27.23}{36.62}{s}{\FN{(8.64,34.25)--(25,8.27) (8.64,34.25)--(1.84,2.25) (1.84,2.25)--(24.59,27.33) (25,8.27)--(4.97,16.96) (8.64,34.25)--(24.59,27.33)}\FL{A}{8.21}{35.57}\FL{B}{26.08}{7.07}\FL{D}{19.65}{19.79}\FL{G}{1.15}{1.05}\FL{E}{3.38}{17.3}%
\FL{Z}{12.5}{11.89}\FL{H}{25.68}{28.54}}
\FD{242}{33.93}{21.87}{s}{\FN{(14.41,19.43)--(20.22,2.25) (14.41,19.43)--(2.47,2.52) (2.47,2.52)--(31.47,18.17) (20.22,2.25)--(8.14,10.56) (20.22,2.25)--(31.47,18.17)}\FL{A}{14.26}{20.82}\FL{G}{1.15}{1.57}\FL{E}{6.66}{11.22}\FL{B}{20.92}{1.05}\FL{D}{19.43}{9.68}%
\FL{Z}{11.99}{5.88}\FL{H}{32.78}{19.13}}
\FD{243}{33.08}{29.28}{s}{\FN{(25.42,26.91)--(31.24,4.45) (25.42,26.91)--(2.24,2.26) (16.14,17.04)--(27.75,17.92) (31.24,4.45)--(20.34,21.51) (31.24,4.45)--(2.24,2.26)}\FL{A}{25.85}{28.23}\FL{E}{19.53}{22.92}\FL{D}{29.34}{18.26}\FL{G}{14.83}{18}\FL{Z}{23.82}{19.2}%
\FL{B}{31.93}{3.25}\FL{H}{1.15}{1.05}}
\FD{245}{33.08}{34.5}{s}{\FN{(31.24,32.2)--(28.26,7.65) (31.24,32.2)--(2.24,2.26) (2.24,2.26)--(29.68,19.39) (28.26,7.65)--(5.88,32.25) (2.24,2.26)--(5.88,32.25)}\FL{A}{31.93}{33.4}\FL{B}{28.95}{6.45}\FL{D}{31.31}{19.39}\FL{G}{1.15}{1.05}\FL{E}{15.97}{18.72}%
\FL{Z}{21.76}{12.68}\FL{H}{5.19}{33.45}}
\FD{246}{33.58}{29.68}{s}{\FN{(18.07,27.25)--(31.74,2.25) (18.07,27.25)--(2.74,13.63) (2.74,13.63)--(21.65,20.7) (25.37,13.9)--(9.88,19.98) (2.74,13.63)--(31.74,2.25)}\FL{A}{18.22}{28.63}\FL{G}{1.15}{13.3}\FL{E}{8.57}{20.93}\FL{B}{26.96}{14.23}\FL{D}{22.97}{21.66}%
\FL{Z}{14.51}{19.71}\FL{H}{32.43}{1.05}}
\FD{247}{33.48}{27.12}{s}{\FN{(17.85,24.68)--(31.24,2.31) (17.85,24.68)--(2.24,2.26) (2.24,2.26)--(24.24,14) (31.24,2.31)--(11.27,15.23) (24.24,14)--(14.71,20.17)}\FL{A}{17.99}{26.07}\FL{B}{32.33}{1.1}\FL{D}{25.73}{14.66}\FL{G}{1.15}{1.05}\FL{E}{9.95}{16.19}%
\FL{Z}{17.98}{8.87}\FL{H}{13.62}{21.38}}
\FD{248}{33.93}{22.31}{s}{\FN{(16.17,19.87)--(31.47,2.01) (16.17,19.87)--(2.47,3.05) (2.47,3.05)--(22.05,13.01) (31.47,2.01)--(7.75,9.54) (22.05,13.01)--(16.86,6.65)}\FL{A}{16.32}{21.26}\FL{B}{32.78}{1.05}\FL{D}{23.36}{13.97}\FL{G}{1.15}{2.09}\FL{E}{6.27}{10.2}%
\FL{Z}{12.52}{6.46}\FL{H}{16.72}{5.27}}
\FD{250}{33.48}{36}{s}{\FN{(20.83,33.57)--(31.24,4.2) (20.83,33.57)--(2.24,2.26) (2.24,2.26)--(26.69,17.04) (31.24,4.2)--(9.36,14.25) (9.36,14.25)--(24.44,23.37)}\FL{A}{20.97}{34.95}\FL{B}{32.33}{2.99}\FL{D}{28.28}{17.38}\FL{G}{1.15}{1.05}\FL{E}{7.87}{14.91}%
\FL{Z}{16.75}{9.31}\FL{H}{25.76}{24.32}}
\FD{251}{33.7}{31.15}{s}{\FN{(20.74,28.72)--(31.47,2.26) (20.74,28.72)--(2.47,2.51) (2.47,2.51)--(27.35,12.41) (31.47,2.26)--(11.06,14.84) (11.06,14.84)--(14.17,7.17)}\FL{A}{20.88}{30.1}\FL{B}{32.55}{1.05}\FL{D}{28.94}{12.75}\FL{G}{1.15}{1.55}\FL{E}{9.74}{15.79}%
\FL{Z}{19.67}{7.81}\FL{H}{14.34}{5.55}}
\FD{252}{33.48}{34.38}{s}{\FN{(19.59,31.95)--(31.24,2.26) (19.59,31.95)--(2.24,2.72) (2.24,2.72)--(25.17,17.72) (31.24,2.26)--(8.33,12.98) (13.92,10.36)--(11.08,17.61)}\FL{A}{19.74}{33.33}\FL{E}{6.85}{13.64}\FL{G}{1.15}{1.51}\FL{D}{26.66}{18.38}\FL{Z}{14.09}{8.74}%
\FL{B}{32.33}{1.05}\FL{H}{9.76}{18.57}}
\FD{253}{33.08}{35.97}{s}{\FN{(21.32,33.54)--(31.24,2.25) (21.32,33.54)--(2.24,2.52) (2.24,2.52)--(26.5,17.18) (31.24,2.25)--(9.55,14.42) (15.97,10.82)--(24.25,24.28)}\FL{A}{21.46}{34.92}\FL{G}{1.15}{1.31}\FL{E}{8.07}{15.08}\FL{B}{31.93}{1.05}\FL{D}{28.09}{17.52}%
\FL{Z}{15.77}{8.92}\FL{H}{25.74}{24.94}}
\FD{261}{32.17}{30.9}{n}{\FN{(19.35,26.82)--(29.32,3.72) (19.35,26.82)--(3.32,5.68) (3.32,5.68)--(23.68,16.78) (29.32,3.72)--(7.69,20.45) (19.35,26.82)--(7.69,20.45)}\FL{A}{19.64}{29.6}\FL{B}{30.72}{1.3}\FL{D}{25.28}{17.5}\FL{G}{1.45}{3.6}\FL{E}{9.26}{16.54}%
\FL{Z}{16.87}{11.15}\FL{H}{5.81}{22.54}}
\FD{262}{32.65}{27.68}{n}{\FN{(19.39,23.6)--(25.02,5.12) (19.39,23.6)--(3.32,3.38) (3.32,3.38)--(29.32,18.76) (25.02,5.12)--(10.37,12.25) (19.39,23.6)--(29.32,18.76)}\FL{A}{19.68}{26.38}\FL{B}{26.42}{2.69}\FL{D}{24.35}{13.55}\FL{G}{1.45}{1.3}\FL{E}{8.77}{12.96}%
\FL{Z}{14.51}{8.09}\FL{H}{31.2}{20.84}}
\FD{263}{50.45}{29.78}{n}{\FN{(22.49,24.2)--(27.08,4.62) (22.49,24.2)--(3.32,3.38) (3.32,3.38)--(47.13,26.39) (27.08,4.62)--(14.52,15.54) (27.08,4.62)--(47.13,26.39)}\FL{A}{22.2}{26.99}\FL{G}{1.45}{1.3}\FL{E}{13.1}{16.57}\FL{B}{27.95}{1.96}\FL{D}{26.93}{13.65}%
\FL{Z}{18.81}{9.59}\FL{H}{49}{28.48}}
\FD{264}{37.41}{41.34}{n}{\FN{(31.39,37.38)--(34.36,19.57) (31.39,37.38)--(2.85,3.72) (16.54,19.87)--(32.94,28.11) (34.36,19.57)--(22.46,26.85) (34.36,19.57)--(2.85,3.72)}\FL{A}{32.26}{40.04}\FL{E}{21.29}{28.15}\FL{D}{34.65}{28.47}\FL{Z}{26.27}{26.69}\FL{B}{35.96}{18.85}%
\FL{G}{14.67}{20.7}\FL{H}{1.45}{1.3}}
\FD{265}{30.2}{33.47}{n}{\FN{(19.54,29.38)--(27.35,4.2) (19.54,29.38)--(3.32,3.38) (3.32,3.38)--(23.99,15.03) (27.35,4.2)--(12.01,17.31) (12.01,17.31)--(14.39,9.62)}\FL{A}{19.83}{32.17}\FL{G}{1.45}{1.3}\FL{E}{10.59}{18.34}\FL{B}{28.75}{1.78}\FL{D}{25.7}{15.4}%
\FL{Z}{18.67}{9.08}\FL{H}{15.13}{7.34}}
\FD{266}{30.36}{34.98}{n}{\FN{(21.4,30.9)--(27.51,9.66) (21.4,30.9)--(2.85,3.72) (2.85,3.72)--(24.98,18.46) (27.51,9.66)--(13.36,19.12) (13.36,19.12)--(22.95,25.51)}\FL{A}{21.69}{33.68}\FL{G}{1.45}{1.3}\FL{E}{11.76}{19.83}\FL{B}{28.91}{7.23}\FL{D}{26.69}{18.83}%
\FL{Z}{19.9}{12.53}\FL{H}{24.61}{26.71}}
\FD{277}{23.57}{39.37}{n}{\FN{(20.44,25.72)--(20.25,3.96) (20.44,25.72)--(3.32,12.06) (3.32,12.06)--(20.37,17.22) (20.25,3.96)--(3.53,35.41) (3.32,12.06)--(3.53,35.41)}\FL{A}{21.84}{28.15}\FL{E}{9.84}{19.63}\FL{G}{1.45}{9.98}\FL{D}{22.12}{17.22}\FL{B}{21.12}{1.3}%
\FL{Z}{13.45}{13.07}\FL{H}{2.66}{38.07}}
\FD{278}{32.19}{27.2}{n}{\FN{(17.64,23.12)--(28.87,3.38) (17.64,23.12)--(2.87,3.38) (2.87,3.38)--(23.66,12.53) (25.55,9.21)--(7.23,9.21) (2.87,3.38)--(28.87,3.38)}\FL{A}{17.93}{25.9}\FL{E}{5.63}{9.92}\FL{G}{1.45}{2.35}\FL{D}{25.26}{13.24}\FL{B}{27.15}{9.92}%
\FL{Z}{16.3}{7.47}\FL{H}{30.74}{1.3}}
\FD{279}{32.17}{28.42}{n}{\FN{(20.3,24.34)--(29.32,3.72) (20.3,24.34)--(3.32,3.87) (3.32,3.87)--(24.46,14.83) (29.32,3.72)--(13.43,16.05) (13.43,16.05)--(21.98,20.49)}\FL{A}{20.59}{27.12}\FL{G}{1.45}{1.79}\FL{E}{12.01}{17.08}\FL{D}{26.06}{15.54}\FL{B}{30.72}{1.3}%
\FL{Z}{18.58}{9.86}\FL{H}{23.64}{21.7}}
\FD{280}{32.65}{25.26}{n}{\FN{(15.84,21.17)--(29.32,3.38) (15.84,21.17)--(3.32,3.43) (3.32,3.43)--(21.05,14.29) (29.32,3.38)--(11.02,14.35) (11.02,14.35)--(14.23,10.11)}\FL{A}{15.54}{23.96}\FL{E}{9.61}{15.37}\FL{G}{1.45}{1.35}\FL{D}{22.47}{15.32}\FL{B}{31.2}{1.3}%
\FL{Z}{16.39}{13.67}\FL{H}{14.44}{8.08}}
\FD{281}{32.17}{31.04}{n}{\FN{(21.95,26.95)--(29.32,4.9) (21.95,26.95)--(3.32,3.38) (3.32,3.38)--(25.57,16.11) (29.32,4.9)--(13.43,16.17) (18.9,12.29)--(16.36,19.88)}\FL{A}{22.24}{29.74}\FL{G}{1.45}{1.3}\FL{E}{12.01}{17.2}\FL{D}{27.29}{16.47}\FL{B}{30.72}{2.47}%
\FL{Z}{18.68}{10.25}\FL{H}{15.19}{21.18}}
\FD{282}{32.65}{29.68}{n}{\FN{(18.17,25.59)--(29.32,4.68) (18.17,25.59)--(3.32,3.38) (3.32,3.38)--(23.82,14.99) (29.32,4.68)--(10.68,14.38) (16.97,11.11)--(21.93,18.53)}\FL{A}{18.46}{28.38}\FL{E}{9.08}{15.09}\FL{G}{1.45}{1.3}\FL{D}{25.42}{15.7}\FL{B}{31.2}{2.6}%
\FL{Z}{16.76}{9.07}\FL{H}{23.35}{19.56}}
\FD{287}{27.45}{33.81}{n}{\FN{(21.11,29.72)--(24.6,3.72) (21.11,29.72)--(3.32,4.12) (3.32,4.12)--(22.85,16.77) (24.6,3.72)--(11.08,15.28)}\FL{A}{21.41}{32.51}\FL{B}{26}{1.3}\FL{D}{24.86}{17.2}\FL{G}{1.45}{2.04}\FL{E}{9.48}{15.99}%
\FL{Z}{14.91}{9.4}}
\FD{298}{36.39}{41.36}{n}{\FN{(19.79,37.28)..controls(22.7,37.28)and(25.57,36.51)..(28.09,35.06)..controls(30.61,33.6)and(32.71,31.5)..(34.16,28.98)..controls(35.62,26.46)and(36.39,23.6)..(36.39,20.68)..controls(36.39,17.77)and(35.62,14.91)..(34.16,12.38)..controls(32.71,9.86)and(30.61,7.77)..(28.09,6.31)..controls(25.57,4.85)and(22.7,4.08)..(19.79,4.08)..controls(16.88,4.08)and(14.01,4.85)..(11.49,6.31)..controls(8.97,7.77)and(6.87,9.86)..(5.42,12.38)..controls(3.96,14.91)and(3.19,17.77)..(3.19,20.68)..controls(3.19,23.6)and(3.96,26.46)..(5.42,28.98)..controls(6.87,31.5)and(8.97,33.6)..(11.49,35.06)..controls(14.01,36.51)and(16.88,37.28)..(19.79,37.28) (19.79,37.28)--(19.79,4.08) (33.46,30.1)--(3.2,20.18) (33.46,30.1)--(19.79,30.1) (3.2,20.18)--(19.79,20.18)}\FL{A}{20.08}{40.06}\FL{B}{34.88}{31.12}\FL{G}{1.45}{20.18}\FL{D}{20.08}{1.3}\FL{E}{17.23}{26.76}%
\FL{Z}{17.92}{30.93}\FL{H}{21.66}{19.35}}
\FD{300}{56.61}{37.03}{n}{\FN{(53.41,17.17)..controls(53.41,14.16)and(52.62,11.2)..(51.11,8.58)..controls(49.6,5.97)and(47.44,3.81)..(44.83,2.3)..controls(42.22,0.79)and(39.26,0)..(36.24,0)..controls(33.23,0)and(30.27,0.79)..(27.66,2.3)..controls(25.05,3.81)and(22.88,5.97)..(21.37,8.58)..controls(19.86,11.2)and(19.07,14.16)..(19.07,17.17)..controls(19.07,20.18)and(19.86,23.14)..(21.37,25.75)..controls(22.88,28.37)and(25.05,30.53)..(27.66,32.04)..controls(30.27,33.55)and(33.23,34.34)..(36.24,34.34)..controls(39.26,34.34)and(42.22,33.55)..(44.83,32.04)..controls(47.44,30.53)and(49.6,28.37)..(51.11,25.75)..controls(52.62,23.14)and(53.41,20.18)..(53.41,17.17) (3.16,17.17)--(53.41,17.17) (3.16,17.17)--(42.11,33.3) (42.11,33.3)--(42.11,17.17) (20.68,24.43)--(20.68,17.17)}\FL{A}{55.16}{17.17}\FL{D}{16.81}{15.52}\FL{B}{43.51}{35.73}\FL{G}{19.31}{25.95}\FL{E}{1.45}{16.81}%
\FL{Z}{42.98}{14.51}\FL{H}{22.95}{15.52}}
\FD{301}{56.61}{37.03}{n}{\FN{(37.54,17.17)..controls(37.54,14.16)and(36.75,11.2)..(35.24,8.58)..controls(33.73,5.97)and(31.57,3.81)..(28.95,2.3)..controls(26.34,0.79)and(23.38,0)..(20.37,0)..controls(17.36,0)and(14.4,0.79)..(11.78,2.3)..controls(9.17,3.81)and(7.01,5.97)..(5.5,8.58)..controls(3.99,11.2)and(3.2,14.16)..(3.2,17.17)..controls(3.2,20.18)and(3.99,23.14)..(5.5,25.76)..controls(7.01,28.37)and(9.17,30.53)..(11.78,32.04)..controls(14.4,33.55)and(17.36,34.34)..(20.37,34.34)..controls(23.38,34.34)and(26.34,33.55)..(28.96,32.04)..controls(31.57,30.53)and(33.73,28.37)..(35.24,25.75)..controls(36.75,23.14)and(37.54,20.18)..(37.54,17.17) (53.45,17.17)--(3.2,17.17) (53.45,17.17)--(14.5,33.3) (35.93,24.43)--(35.93,17.17) (14.5,33.3)--(14.5,17.17)}\FL{A}{39.81}{15.52}\FL{D}{1.45}{17.17}\FL{B}{37.3}{25.95}\FL{G}{13.1}{35.73}\FL{E}{55.16}{16.81}%
\FL{Z}{33.67}{15.52}\FL{H}{13.63}{14.51}}
\FD{302}{40.55}{34.15}{n}{\FN{(37.35,17.07)..controls(37.35,14.08)and(36.56,11.13)..(35.06,8.54)..controls(33.56,5.94)and(31.41,3.79)..(28.81,2.29)..controls(26.22,0.79)and(23.27,0)..(20.27,0)..controls(17.28,0)and(14.33,0.79)..(11.74,2.29)..controls(9.14,3.79)and(6.99,5.94)..(5.49,8.54)..controls(3.99,11.13)and(3.2,14.08)..(3.2,17.07)..controls(3.2,20.07)and(3.99,23.02)..(5.49,25.61)..controls(6.99,28.21)and(9.14,30.36)..(11.74,31.86)..controls(14.33,33.36)and(17.28,34.15)..(20.27,34.15)..controls(23.27,34.15)and(26.22,33.36)..(28.81,31.86)..controls(31.41,30.36)and(33.56,28.21)..(35.06,25.61)..controls(36.56,23.02)and(37.35,20.07)..(37.35,17.07) (37.35,17.07)--(3.2,17.07) (31.54,29.91)--(9.01,29.91) (31.54,29.91)--(31.54,17.07) (9.01,29.91)--(9.01,17.07)}\FL{A}{39.1}{17.07}\FL{D}{1.45}{17.07}\FL{B}{33.41}{31.99}\FL{G}{7.14}{31.99}\FL{Z}{32.17}{15.12}%
\FL{H}{8.38}{15.12}}
\FD{304}{57.09}{33.82}{n}{\FN{(3.2,16.47)..controls(3.2,19.36)and(3.96,22.2)..(5.41,24.71)..controls(6.85,27.21)and(8.93,29.29)..(11.44,30.73)..controls(13.94,32.18)and(16.78,32.94)..(19.67,32.94)..controls(22.56,32.94)and(25.4,32.18)..(27.91,30.73)..controls(30.41,29.29)and(32.49,27.21)..(33.93,24.71)..controls(35.38,22.2)and(36.14,19.36)..(36.14,16.47)..controls(36.14,13.58)and(35.38,10.74)..(33.93,8.24)..controls(32.49,5.73)and(30.41,3.65)..(27.91,2.21)..controls(25.4,0.76)and(22.56,0)..(19.67,0)..controls(16.78,0)and(13.94,0.76)..(11.44,2.21)..controls(8.93,3.65)and(6.85,5.73)..(5.41,8.24)..controls(3.96,10.74)and(3.2,13.58)..(3.2,16.47) (3.2,16.47)--(53.93,16.47) (10.94,30.44)--(53.93,16.47) (10.94,30.44)--(10.94,16.47) (34.94,22.64)--(34.94,16.47)}\FL{A}{1.45}{16.47}\FL{D}{38.01}{14.39}\FL{G}{36.31}{24.16}\FL{B}{9.07}{32.52}\FL{E}{55.64}{16.11}%
\FL{Z}{10.08}{13.81}\FL{H}{33.92}{14.69}}
\FD{305}{35.64}{40.61}{n}{\FN{(19.42,36.52)..controls(22.27,36.52)and(25.06,35.77)..(27.53,34.35)..controls(30,32.93)and(32.04,30.88)..(33.47,28.41)..controls(34.89,25.95)and(35.64,23.15)..(35.64,20.3)..controls(35.64,17.46)and(34.89,14.66)..(33.47,12.19)..controls(32.04,9.73)and(30,7.68)..(27.53,6.26)..controls(25.06,4.83)and(22.27,4.08)..(19.42,4.08)..controls(16.57,4.08)and(13.78,4.83)..(11.31,6.26)..controls(8.84,7.68)and(6.8,9.73)..(5.37,12.19)..controls(3.95,14.66)and(3.2,17.46)..(3.2,20.3)..controls(3.2,23.15)and(3.95,25.95)..(5.37,28.41)..controls(6.8,30.88)and(8.84,32.93)..(11.31,34.35)..controls(13.78,35.77)and(16.57,36.52)..(19.42,36.52) (19.42,36.52)--(19.42,4.08) (31.84,30.74)--(3.2,20.32) (31.84,30.74)--(19.42,30.74) (3.2,20.32)--(35.64,20.32)}\FL{A}{19.71}{39.31}\FL{B}{33.26}{31.77}\FL{G}{1.45}{20.32}\FL{D}{19.71}{1.3}\FL{E}{17.23}{27.19}%
\FL{Z}{17.55}{31.57}\FL{H}{21.29}{18.24}}
\FD{314}{35.84}{41.13}{n}{\FN{(16.48,37.04)..controls(19.37,37.04)and(22.21,36.28)..(24.72,34.84)..controls(27.23,33.39)and(29.31,31.31)..(30.75,28.8)..controls(32.2,26.3)and(32.96,23.46)..(32.96,20.56)..controls(32.96,17.67)and(32.2,14.83)..(30.75,12.32)..controls(29.31,9.82)and(27.23,7.74)..(24.72,6.29)..controls(22.21,4.85)and(19.37,4.08)..(16.48,4.08)..controls(13.59,4.08)and(10.75,4.85)..(8.24,6.29)..controls(5.73,7.74)and(3.65,9.82)..(2.21,12.32)..controls(0.76,14.83)and(0,17.67)..(0,20.56)..controls(0,23.46)and(0.76,26.3)..(2.21,28.8)..controls(3.65,31.31)and(5.73,33.39)..(8.24,34.84)..controls(10.75,36.28)and(13.59,37.04)..(16.48,37.04) (16.48,37.04)--(16.48,4.08) (16.48,37.04)--(32.68,17.54) (32.68,17.54)--(16.48,4.08)}\FL{A}{16.19}{39.83}\FL{G}{16.19}{1.3}\FL{B}{34.39}{17.17}}
\FD{319}{39.66}{25.81}{n}{\FN{(36.61,4.08)--(17.15,21.72) (17.15,21.72)--(3.05,4.08) (3.05,4.08)--(36.61,4.08) (17.15,21.72)--(17.15,4.08)}\FL{A}{38.21}{3.37}\FL{B}{16.86}{24.51}\FL{G}{1.45}{3.37}\FL{D}{16.86}{1.3}}
\FD{320}{32.19}{33.41}{n}{\FN{(28.87,29.45)--(16.03,4.08) (28.87,29.45)--(2.87,4.08) (28.87,29.45)--(28.87,4.08) (28.87,4.08)--(2.87,4.08)}\FL{A}{29.73}{32.11}\FL{B}{15.74}{1.3}\FL{G}{1.45}{3.06}\FL{D}{30.74}{2}}
\FD{321}{33.8}{24.73}{n}{\FN{(18.76,20.65)--(30.75,4.08) (18.76,20.65)--(3.05,4.08) (18.76,20.65)--(18.76,4.08) (30.75,4.08)--(3.05,4.08)}\FL{A}{19.05}{23.43}\FL{B}{32.35}{3.37}\FL{G}{1.45}{3.37}\FL{D}{19.05}{1.3}}
\FD{322}{41.45}{26.51}{n}{\FN{(3.01,22.78)--(38.4,3.9) (3.01,22.78)--(15.8,4.08) (3.01,22.78)--(2.87,4.19) (38.4,3.9)--(2.87,4.19)}\FL{A}{1.61}{25.21}\FL{B}{40}{3.19}\FL{G}{16.1}{1.3}\FL{D}{1.45}{3.16}}
\FD{324}{78.32}{30.71}{n}{\FN{(3.16,4.08)--(75.16,4.08) (30.51,4.08)--(68.64,27.33) (47.82,4.08)--(8.88,25.94) (68.64,27.33)--(68.64,4.08) (8.88,25.94)--(8.88,4.08) (38.8,9.14)--(38.8,4.08) (75.16,4.08)..controls(75.16,8.17)and(74.6,12.23)..(73.5,16.16)..controls(72.4,20.08)and(70.76,23.84)..(68.64,27.33) (3.16,4.08)..controls(3.16,11.74)and(5.13,19.27)..(8.88,25.94)}\FL{A}{38.59}{11.18}\FL{B}{48.56}{1.8}\FL{G}{30.21}{1.3}\FL{D}{76.87}{3.72}\FL{E}{70.51}{29.41}%
\FL{H}{1.45}{3.72}\FL{T}{7}{28.02}\FL{Z}{69.38}{1.8}\FL{K}{8.01}{1.42}\FL{L}{38.51}{1.3}}
\FD{325}{63.1}{42.91}{n}{\FN{(3.16,3.96)--(60.05,3.96) (3.16,3.96)--(49.03,22.5) (10.58,3.96)--(45.56,38.94) (49.03,22.5)--(49.03,3.96) (45.56,38.94)--(45.56,3.96) (15.61,8.99)--(15.61,3.96) (52.63,3.96)..controls(52.63,10.31)and(51.41,16.61)..(49.03,22.5) (60.05,3.96)..controls(60.05,10.46)and(58.77,16.89)..(56.29,22.89)..controls(53.8,28.9)and(50.16,34.35)..(45.56,38.94)}\FL{G}{1.45}{3.6}\FL{D}{53.5}{1.3}\FL{B}{9.72}{1.3}\FL{A}{14.44}{10.29}\FL{E}{50.43}{24.92}%
\FL{H}{61.65}{3.25}\FL{T}{46.43}{41.61}\FL{Z}{49.66}{2.01}\FL{K}{46.1}{2.3}\FL{L}{14.98}{2.01}}
\FD{327}{38.21}{37.98}{n}{\FN{(21.37,33.9)--(33.3,6.58) (21.37,33.9)--(3.05,10.38) (21.37,33.9)--(21.37,4.08) (26.64,21.84)--(11.98,21.84) (33.3,6.58)--(21.37,6.58) (3.05,10.38)--(21.37,10.38) (3.05,10.38)..controls(6.36,7.8)and(10.18,5.95)..(14.25,4.95)..controls(18.32,3.95)and(22.56,3.81)..(26.69,4.56)..controls(30.82,5.31)and(34.75,6.93)..(38.21,9.3)}\FL{A}{21.66}{36.68}\FL{B}{28.23}{22.55}\FL{G}{10.56}{22.87}\FL{D}{19.5}{23.92}\FL{E}{34.7}{4.15}%
\FL{Z}{1.45}{9.67}\FL{H}{21.66}{1.3}\FL{T}{19.36}{7}\FL{K}{23.24}{9.54}}
\FD{328}{31.09}{32.76}{n}{\FN{(27.31,29.04)--(6.41,13.08) (27.31,29.04)--(3.46,17.98) (27.31,29.04)--(19.02,4.08) (24.33,20.06)--(14.79,23.23) (6.41,13.08)--(20.46,8.41) (3.46,17.98)--(21.63,11.94) (1.63,23.39)..controls(2.58,19.09)and(4.59,15.1)..(7.47,11.78)..controls(10.36,8.46)and(14.04,5.92)..(18.16,4.39)..controls(22.29,2.85)and(26.73,2.38)..(31.09,3.01)}\FL{A}{28.71}{31.46}\FL{B}{18.85}{20.14}\FL{G}{13.92}{25.9}\FL{D}{26.04}{19.7}\FL{E}{5}{12.05}%
\FL{Z}{1.45}{17.55}\FL{H}{18.73}{1.3}\FL{T}{22.12}{7.21}\FL{K}{23.23}{11.23}}
\FD{335}{5.07}{45.67}{n}{\FN{(1.74,41.58)--(1.74,4.08)}\FL{T}{2.04}{44.37}\FL{L}{1.45}{1.3}\FL{K}{3.62}{26.71}}
\FD{336}{37.46}{42.17}{n}{\FN{(20.46,38.08)..controls(23.44,38.08)and(26.37,37.3)..(28.96,35.81)..controls(31.54,34.31)and(33.69,32.17)..(35.18,29.58)..controls(36.67,27)and(37.46,24.07)..(37.46,21.08)..controls(37.46,18.1)and(36.67,15.17)..(35.18,12.58)..controls(33.69,10)and(31.54,7.85)..(28.96,6.36)..controls(26.37,4.87)and(23.44,4.08)..(20.46,4.08)..controls(17.47,4.08)and(14.54,4.87)..(11.96,6.36)..controls(9.37,7.85)and(7.23,10)..(5.74,12.58)..controls(4.24,15.17)and(3.46,18.1)..(3.46,21.08)..controls(3.46,24.07)and(4.24,27)..(5.74,29.58)..controls(7.23,32.17)and(9.37,34.32)..(11.96,35.81)..controls(14.54,37.3)and(17.47,38.08)..(20.46,38.08) (20.46,38.08)--(20.46,4.08) (32.69,32.89)--(3.5,22.27) (20.46,21.08)--(18.09,27.58) (20.46,21.08)--(32.69,32.89)}\FL{Z}{22.33}{20.25}\FL{A}{20.75}{40.87}\FL{B}{34.1}{33.92}\FL{G}{1.45}{22.27}\FL{D}{20.75}{1.3}%
\FL{E}{22.65}{27.47}\FL{H}{16.89}{29.66}}
\FD{339}{44.3}{4.88}{n}{\FN{(41.1,3.58)--(3.2,3.58)}\FL{T}{42.85}{3.58}\FL{L}{1.45}{3.58}\FL{K}{28.2}{1.3}}
\FD{340}{78.36}{37.48}{n}{\FN{(39.61,17.77)..controls(39.61,20.89)and(40.44,23.96)..(42,26.66)..controls(43.56,29.36)and(45.8,31.61)..(48.5,33.17)..controls(51.2,34.73)and(54.27,35.55)..(57.39,35.55)..controls(60.51,35.55)and(63.57,34.73)..(66.28,33.17)..controls(68.98,31.61)and(71.22,29.36)..(72.78,26.66)..controls(74.34,23.96)and(75.16,20.89)..(75.16,17.77)..controls(75.16,14.65)and(74.34,11.59)..(72.78,8.89)..controls(71.22,6.18)and(68.98,3.94)..(66.28,2.38)..controls(63.57,0.82)and(60.51,0)..(57.39,0)..controls(54.27,0)and(51.2,0.82)..(48.5,2.38)..controls(45.8,3.94)and(43.56,6.18)..(42,8.89)..controls(40.44,11.59)and(39.61,14.65)..(39.61,17.77) (3.16,17.77)--(65.17,33.75) (3.16,17.77)--(75.16,17.77) (57.39,17.77)--(42.85,28) (57.39,17.77)--(54.01,30.88)}\FL{A}{37.74}{15.69}\FL{B}{66.57}{36.18}\FL{G}{41.48}{29.52}\FL{Z}{57.68}{14.99}\FL{D}{76.91}{17.77}%
\FL{E}{1.45}{17.41}\FL{H}{53.8}{32.91}}
\FD{347}{43.2}{48.53}{n}{\FN{(17.84,42.98)..controls(21.5,43.59)and(25.24,43.23)..(28.71,41.93)..controls(32.18,40.63)and(35.24,38.45)..(37.59,35.59)..controls(39.95,32.73)and(41.51,29.31)..(42.12,25.66)..controls(42.73,22.01)and(42.37,18.26)..(41.07,14.79)..controls(39.77,11.32)and(37.59,8.26)..(34.73,5.91)..controls(31.87,3.55)and(28.45,1.99)..(24.8,1.38)..controls(21.15,0.77)and(17.4,1.13)..(13.93,2.43)..controls(10.47,3.73)and(7.4,5.91)..(5.05,8.77)..controls(2.69,11.63)and(1.13,15.05)..(0.52,18.7)..controls(-0.09,22.35)and(0.27,26.1)..(1.57,29.57)..controls(2.87,33.04)and(5.05,36.1)..(7.91,38.45)..controls(10.77,40.81)and(14.19,42.37)..(17.84,42.98) (16.76,44.44)--(40.15,12.7) (16.76,44.44)--(5.56,36.19) (5.56,36.19)--(40.15,12.7) (17.84,42.98)--(5.56,36.19)}\FB{(21.32,22.18)--(17.84,42.98) (21.32,22.18)--(5.56,36.19) (11.12,40.63)--(31.52,3.72) (21.32,22.18)--(2.87,11.98)}\FL{A}{21.41}{41.39}\FL{B}{4.14}{37.22}\FL{G}{41.75}{11.99}\FL{Z}{23.67}{21.68}%
\FL{D}{16.47}{47.23}\FL{K}{10.96}{37.3}\FL{E}{9.72}{43.06}\FL{H}{32.92}{1.3}\FL{T}{1.45}{10.95}}
\FD{348}{47.07}{43.48}{n}{\FN{(33.78,38.8)..controls(36.86,37.01)and(39.42,34.43)..(41.19,31.33)..controls(42.97,28.23)and(43.89,24.72)..(43.88,21.15)..controls(43.86,17.57)and(42.91,14.07)..(41.11,10.99)..controls(39.31,7.9)and(36.73,5.34)..(33.64,3.57)..controls(30.54,1.8)and(27.02,0.87)..(23.45,0.89)..controls(19.88,0.9)and(16.38,1.85)..(13.29,3.65)..controls(10.21,5.45)and(7.65,8.03)..(5.88,11.13)..controls(4.1,14.23)and(3.18,17.74)..(3.19,21.31)..controls(3.21,24.88)and(4.16,28.38)..(5.96,31.47)..controls(7.76,34.55)and(10.34,37.11)..(13.43,38.88)..controls(16.53,40.66)and(20.05,41.58)..(23.62,41.57)..controls(27.19,41.55)and(30.69,40.6)..(33.78,38.8) (3.2,20.69)--(33.78,38.8) (33.78,38.8)--(43.87,21.76) (3.2,20.69)--(43.87,21.76)}\FB{(13.17,38.73)--(33.9,3.72) (23.54,21.23)--(6.03,10.86)}\FL{B}{1.45}{20.69}\FL{G}{45.62}{21.76}\FL{Z}{22.67}{18.56}\FL{A}{31.83}{42.18}%
\FL{K}{15.75}{30.33}\FL{E}{11.77}{41.15}\FL{H}{35.3}{1.3}\FL{T}{4.62}{9.83}\FL{D}{35.18}{41.23}}
\FD{349}{47.05}{48.49}{n}{\FN{(29.14,44.53)..controls(32.7,43.56)and(35.94,41.67)..(38.54,39.05)..controls(41.14,36.43)and(43,33.17)..(43.94,29.6)..controls(44.88,26.03)and(44.86,22.28)..(43.89,18.72)..controls(42.92,15.16)and(41.03,11.91)..(38.41,9.32)..controls(35.79,6.72)and(32.53,4.85)..(28.96,3.92)..controls(25.39,2.98)and(21.64,2.99)..(18.08,3.96)..controls(14.52,4.93)and(11.27,6.82)..(8.68,9.45)..controls(6.08,12.07)and(4.21,15.33)..(3.28,18.89)..controls(2.34,22.46)and(2.35,26.22)..(3.32,29.78)..controls(4.29,33.34)and(6.18,36.58)..(8.81,39.18)..controls(11.43,41.78)and(14.68,43.64)..(18.25,44.58)..controls(21.82,45.52)and(25.58,45.5)..(29.14,44.53) (29.14,44.53)--(5.32,13.87) (29.14,44.53)--(33.36,5.62) (5.32,13.87)--(32.15,16.78) (5.32,13.87)--(33.36,5.62)}\FB{(3.32,29.78)--(43.89,18.72) (29.14,44.53)--(18.08,3.96) (23.61,24.25)--(5.32,13.87)}\FL{A}{30}{47.19}\FL{B}{3.72}{13.16}\FL{G}{34.76}{3.2}\FL{Z}{22.21}{26.67}%
\FL{D}{34.2}{16.78}\FL{T}{17.21}{1.3}\FL{E}{1.45}{30.61}\FL{H}{45.6}{18.35}\FL{L}{41.63}{10.32}}
\FD{350}{48.08}{42.17}{n}{\FN{(44.63,21.46)..controls(44.63,17.82)and(43.67,14.25)..(41.85,11.1)..controls(40.03,7.95)and(37.42,5.33)..(34.27,3.52)..controls(31.12,1.7)and(27.55,0.74)..(23.91,0.74)..controls(20.28,0.74)and(16.71,1.7)..(13.56,3.52)..controls(10.41,5.33)and(7.79,7.95)..(5.98,11.1)..controls(4.16,14.25)and(3.2,17.82)..(3.2,21.46)..controls(3.2,25.09)and(4.16,28.66)..(5.98,31.81)..controls(7.79,34.96)and(10.41,37.58)..(13.56,39.39)..controls(16.71,41.21)and(20.28,42.17)..(23.91,42.17)..controls(27.55,42.17)and(31.12,41.21)..(34.27,39.39)..controls(37.42,37.58)and(40.03,34.96)..(41.85,31.81)..controls(43.67,28.66)and(44.63,25.09)..(44.63,21.46) (44.63,21.46)--(3.2,21.46) (3.2,21.46)--(37.33,5.67) (37.33,5.67)--(44.63,21.46)}\FL{A}{46.63}{21.88}\FL{B}{1.45}{21.46}\FL{G}{35.91}{1.3}\FL{D}{39.21}{3.59}}
\FD{351}{44.27}{47.95}{n}{\FN{(3.16,26.84)..controls(3.51,30.39)and(4.78,33.79)..(6.86,36.69)..controls(8.94,39.59)and(11.74,41.9)..(14.99,43.38)..controls(18.24,44.85)and(21.82,45.45)..(25.38,45.1)..controls(28.93,44.75)and(32.33,43.48)..(35.23,41.4)..controls(38.13,39.32)and(40.44,36.52)..(41.92,33.27)..controls(43.39,30.02)and(43.99,26.44)..(43.64,22.89)..controls(43.29,19.33)and(42.02,15.93)..(39.94,13.03)..controls(37.86,10.13)and(35.06,7.82)..(31.81,6.35)..controls(28.56,4.87)and(24.98,4.27)..(21.43,4.62)..controls(17.87,4.97)and(14.47,6.24)..(11.57,8.32)..controls(8.67,10.4)and(6.36,13.2)..(4.89,16.45)..controls(3.41,19.7)and(2.82,23.28)..(3.16,26.84) (3.16,26.84)--(32.59,3.96) (41.22,15.07)--(32.59,3.96) (41.22,15.07)--(30.31,5.74) (3.16,26.84)--(41.22,15.07)}\FB{(16.49,43.99)--(3.16,26.84) (16.49,43.99)--(41.22,15.07) (16.49,43.99)--(30.31,5.74) (23.4,24.86)--(3.16,26.84) (23.4,24.86)--(9.83,35.41)}\FL{B}{42.82}{14.35}\FL{A}{1.45}{27.2}\FL{G}{29.68}{3.79}\FL{Z}{25.06}{26.07}%
\FL{D}{33.46}{1.3}\FL{E}{15.62}{46.65}\FL{K}{26.8}{21.24}\FL{T}{5.93}{38.37}\FL{H}{23.69}{1.74}}
\FD{362}{62.61}{61.76}{n}{\FN{(11.61,41.81)..controls(11.81,45.5)and(12.98,49.09)..(15.01,52.19)..controls(17.03,55.29)and(19.84,57.8)..(23.14,59.48)..controls(26.45,61.15)and(30.13,61.93)..(33.83,61.73)..controls(37.53,61.52)and(41.11,60.35)..(44.21,58.33)..controls(47.32,56.3)and(49.83,53.5)..(51.51,50.19)..controls(53.18,46.89)and(53.96,43.2)..(53.75,39.5)..controls(53.55,35.8)and(52.38,32.22)..(50.35,29.12)..controls(48.33,26.02)and(45.52,23.5)..(42.22,21.83)..controls(38.92,20.16)and(35.23,19.38)..(31.53,19.58)..controls(27.83,19.78)and(24.25,20.96)..(21.15,22.98)..controls(18.05,25.01)and(15.53,27.81)..(13.86,31.12)..controls(12.18,34.42)and(11.41,38.11)..(11.61,41.81) (11.61,41.81)..controls(14.89,43.42)and(18.53,44.15)..(22.18,43.91)..controls(25.82,43.67)and(29.34,42.47)..(32.38,40.44)..controls(35.41,38.41)and(37.86,35.62)..(39.48,32.34)..controls(41.09,29.06)and(41.82,25.42)..(41.58,21.77)..controls(41.34,18.13)and(40.15,14.61)..(38.12,11.57)..controls(36.08,8.54)and(33.29,6.09)..(30.01,4.47)..controls(26.74,2.86)and(23.09,2.13)..(19.45,2.37)..controls(15.8,2.61)and(12.28,3.81)..(9.25,5.84)..controls(6.21,7.87)and(3.76,10.66)..(2.14,13.94)..controls(0.53,17.21)and(-0.2,20.86)..(0.04,24.5)..controls(0.28,28.15)and(1.48,31.67)..(3.51,34.7)..controls(5.54,37.74)and(8.33,40.19)..(11.61,41.81) (53.67,38.49)..controls(56.71,36.34)and(59.12,33.43)..(60.68,30.04)..controls(62.23,26.66)and(62.86,22.93)..(62.52,19.22)..controls(62.17,15.52)and(60.85,11.97)..(58.7,8.93)..controls(56.55,5.9)and(53.63,3.48)..(50.25,1.93)..controls(46.87,0.38)and(43.13,-0.26)..(39.43,0.09)..controls(35.72,0.44)and(32.17,1.76)..(29.14,3.91)..controls(26.1,6.06)and(23.69,8.98)..(22.14,12.36)..controls(20.58,15.74)and(19.95,19.47)..(20.3,23.18)..controls(20.64,26.88)and(21.96,30.43)..(24.11,33.47)..controls(26.27,36.5)and(29.18,38.92)..(32.56,40.47)..controls(35.95,42.02)and(39.68,42.66)..(43.38,42.31)..controls(47.09,41.96)and(50.64,40.65)..(53.67,38.49) (11.94,36.76)..controls(13.15,40.23)and(15.25,43.32)..(18.03,45.72)..controls(20.81,48.12)and(24.18,49.75)..(27.79,50.44)..controls(31.4,51.12)and(35.12,50.85)..(38.59,49.64)..controls(42.06,48.43)and(45.15,46.33)..(47.55,43.55)..controls(49.95,40.77)and(51.58,37.4)..(52.27,33.79)..controls(52.95,30.18)and(52.68,26.46)..(51.47,22.99)..controls(50.26,19.52)and(48.16,16.43)..(45.38,14.03)..controls(42.59,11.63)and(39.23,10)..(35.62,9.31)..controls(32.01,8.63)and(28.29,8.9)..(24.82,10.11)..controls(21.35,11.32)and(18.26,13.42)..(15.86,16.2)..controls(13.46,18.99)and(11.83,22.35)..(11.14,25.96)..controls(10.46,29.57)and(10.73,33.29)..(11.94,36.76)}\FL{A}{32.64}{42.45}\FL{B}{43.22}{20.3}\FL{G}{18.46}{22.71}\FL{D}{50.95}{42.29}\FL{E}{14.27}{44.82}%
\FL{Z}{9.95}{43.01}\FL{H}{9.89}{36.76}\FL{T}{21.51}{9.37}\FL{K}{28.79}{1.97}\FL{L}{37.57}{7.74}\FL{M}{54.44}{33.1}%
\FL{N}{55.55}{39.33}}
\FD{364}{51.49}{38.19}{n}{\FN{(3.32,5.18)..controls(4.9,10.09)and(7.65,14.54)..(11.33,18.15)..controls(15.01,21.76)and(19.51,24.43)..(24.44,25.91)..controls(29.38,27.4)and(34.6,27.67)..(39.66,26.69) (14.24,28.05)..controls(19.36,28.66)and(24.55,28.01)..(29.35,26.14)..controls(34.16,24.27)and(38.43,21.25)..(41.79,17.34)..controls(45.16,13.43)and(47.51,8.76)..(48.64,3.72) (26.36,34.11)..controls(30.78,32.99)and(34.87,30.86)..(38.34,27.9)..controls(41.8,24.93)and(44.53,21.21)..(46.31,17.02)..controls(48.1,12.82)and(48.89,8.27)..(48.64,3.72) (3.32,5.18)..controls(3.37,9.63)and(4.4,14)..(6.34,18)..controls(8.28,22)and(11.08,25.52)..(14.54,28.3)..controls(18,31.09)and(22.04,33.07)..(26.36,34.11)}\FL{E}{26.07}{36.89}\FL{H}{12.36}{30.13}\FL{A}{41.08}{27.72}\FL{G}{28.03}{29.5}\FL{T}{1.45}{3.1}%
\FL{B}{50.04}{1.3}}
\FD{368}{78.52}{47.91}{n}{\FN{(53.73,43.94)--(75.2,12.01) (3.2,27.15)--(53.73,43.94) (3.2,27.15)--(61.06,33.04) (3.2,27.15)--(43.07,4.08) (43.07,4.08)--(53.84,37.15) (43.07,4.08)--(64.58,38.7) (75.2,12.01)--(42.86,40.33) (53.73,43.94)..controls(57.74,43.2)and(61.43,41.42)..(64.58,38.7)..controls(67.92,35.83)and(70.59,31.97)..(72.42,27.37)..controls(74.25,22.77)and(75.2,17.54)..(75.2,12.01) (53.73,43.94)..controls(52.1,44.35)and(50.34,44.25)..(48.5,43.64)..controls(46.66,43.03)and(44.76,41.91)..(42.86,40.33)..controls(39.77,37.76)and(36.74,34.02)..(33.97,29.37)..controls(31.2,24.72)and(28.78,19.28)..(26.87,13.46) (75.2,12.01)..controls(73.51,17.48)and(70.7,22.59)..(67,26.95)..controls(63.29,31.31)and(58.79,34.8)..(53.84,37.15)..controls(50.3,38.84)and(46.59,39.91)..(42.86,40.33) (26.87,13.46)..controls(30.79,18.94)and(35.3,23.96)..(40,28.09)..controls(44.7,32.22)and(49.45,35.33)..(53.84,37.15)..controls(57.94,38.85)and(61.62,39.38)..(64.58,38.7)}\FL{A}{54.6}{46.61}\FL{B}{77.07}{9.93}\FL{D}{66.45}{40.78}\FL{E}{41.46}{42.75}\FL{G}{25.47}{11.03}%
\FL{H}{42.78}{1.3}\FL{K}{53.23}{29}\FL{L}{1.45}{27.15}\FL{T}{63.46}{33.04}\FL{Z}{54.06}{39.19}}
\FD{369}{78.32}{36.17}{n}{\FN{(3.16,17.2)--(75.16,17.2) (20.94,32.21)--(75.16,17.2) (22.85,22.53)--(75.16,17.2) (26.51,4.08)--(20.94,32.21) (26.51,4.08)--(35.89,28.07) (21.18,17.2)--(24.55,27.94) (21.18,17.2)--(38.78,23.39) (3.16,17.2)..controls(3.62,19.57)and(4.72,21.92)..(6.39,24.04)..controls(8.05,26.16)and(10.24,28.01)..(12.76,29.43)..controls(15.29,30.84)and(18.09,31.8)..(20.94,32.21)..controls(23.84,32.62)and(26.71,32.47)..(29.31,31.75)..controls(31.91,31.03)and(34.17,29.77)..(35.89,28.07)..controls(37.32,26.65)and(38.36,24.96)..(38.93,23.09)..controls(39.5,21.23)and(39.59,19.22)..(39.21,17.2) (3.16,17.2)..controls(3.98,18.98)and(5.53,20.74)..(7.67,22.31)..controls(9.81,23.89)and(12.47,25.22)..(15.42,26.2)..controls(18.36,27.19)and(21.5,27.78)..(24.55,27.94)..controls(27.77,28.1)and(30.78,27.77)..(33.28,26.97)..controls(35.77,26.17)and(37.67,24.94)..(38.78,23.39)..controls(39.42,22.49)and(39.79,21.5)..(39.86,20.45)..controls(39.93,19.4)and(39.71,18.3)..(39.21,17.2) (26.51,4.08)..controls(27.17,5.32)and(27.65,6.97)..(27.91,8.92)..controls(28.17,10.86)and(28.2,13.05)..(28.01,15.33)..controls(27.83,17.61)and(27.42,19.92)..(26.82,22.1)..controls(26.22,24.28)and(25.44,26.27)..(24.55,27.94)..controls(24,28.95)and(23.41,29.83)..(22.8,30.56)..controls(22.19,31.28)and(21.56,31.83)..(20.94,32.21) (26.51,4.08)..controls(29.42,5.27)and(32.05,7)..(34.16,9.1)..controls(36.28,11.21)and(37.81,13.62)..(38.61,16.12)..controls(39.42,18.61)and(39.48,21.12)..(38.78,23.39)..controls(38.24,25.16)and(37.25,26.74)..(35.89,28.07)}\FL{A}{36.76}{29.58}\FL{B}{26.22}{1.3}\FL{D}{40.65}{24.23}\FL{E}{20.07}{34.87}\FL{G}{1.45}{16.83}%
\FL{H}{20.32}{14.54}\FL{K}{20.8}{22.53}\FL{L}{76.87}{16.83}\FL{M}{40.23}{15.42}\FL{T}{34.91}{19.68}\FL{Z}{27.7}{25.64}}
\FD{371}{75.56}{34.92}{n}{\FN{(3.16,10.21)--(72.4,10.21) (17.68,31.02)--(34.17,30.96) (34.17,30.96)--(72.4,10.21) (17.68,31.02)--(17.68,10.21) (34.17,30.96)--(34.17,10.21) (17.68,31.02)--(41.15,3.72) (34.17,30.96)--(41.15,3.72) (26.1,10.21)--(34.78,19.6) (26.1,10.21)--(42.25,15.96) (31.01,15.52)--(72.4,10.21) (38.37,14.58)--(25.18,17.99) (38.37,14.58)--(24.85,12.18) (3.16,10.21)..controls(3.22,14.15)and(4.31,18.01)..(6.32,21.4)..controls(8.32,24.8)and(11.18,27.61)..(14.6,29.56)..controls(18.03,31.52)and(21.9,32.54)..(25.85,32.54)..controls(29.79,32.54)and(33.66,31.52)..(37.09,29.56)..controls(40.51,27.61)and(43.37,24.8)..(45.37,21.4)..controls(47.38,18.01)and(48.47,14.15)..(48.53,10.21) (3.16,10.21)..controls(5.9,13.58)and(9.36,16.3)..(13.28,18.17)..controls(17.21,20.03)and(21.5,21)..(25.85,21)..controls(30.19,21)and(34.48,20.03)..(38.41,18.17)..controls(42.33,16.3)and(45.79,13.58)..(48.53,10.21) (17.68,31.02)..controls(21.8,29.93)and(25.66,28.01)..(29.03,25.39)..controls(32.4,22.78)and(35.2,19.51)..(37.29,15.79)..controls(39.37,12.07)and(40.68,7.96)..(41.15,3.72) (34.17,30.96)..controls(36.63,28.74)and(38.63,26.05)..(40.06,23.05)..controls(41.5,20.06)and(42.33,16.81)..(42.51,13.5)..controls(42.7,10.18)and(42.23,6.86)..(41.15,3.72)}\FL{A}{35.03}{33.62}\FL{E}{16.28}{33.45}\FL{G}{1.45}{9.84}\FL{M}{49.27}{7.92}\FL{L}{74.11}{9.84}%
\FL{H}{25.81}{7.42}\FL{B}{42.55}{1.3}\FL{O}{16.82}{7.54}\FL{N}{34.38}{8.17}\FL{T}{36.97}{12.15}\FL{K}{28.21}{15.52}%
\FL{Z}{38.5}{22.31}\FL{D}{44.13}{16.8}\FL{S}{23.77}{19.02}\FL{F}{23.14}{11.82}}
\FD{377}{54.96}{52.71}{n}{\FN{(3.16,27.67)..controls(3.76,31.76)and(5.38,35.64)..(7.88,38.93)..controls(10.38,42.23)and(13.67,44.84)..(17.45,46.52)..controls(21.23,48.2)and(25.37,48.9)..(29.5,48.55)..controls(33.62,48.19)and(37.58,46.8)..(41.02,44.51)..controls(44.46,42.21)and(47.26,39.08)..(49.17,35.41)..controls(51.07,31.73)and(52.01,27.64)..(51.91,23.5) (3.16,27.67)..controls(6.45,30.97)and(10.43,33.51)..(14.81,35.11)..controls(19.18,36.72)and(23.86,37.34)..(28.51,36.94)..controls(33.15,36.55)and(37.65,35.14)..(41.7,32.82)..controls(45.74,30.49)and(49.22,27.32)..(51.91,23.5) (26.69,48.62)..controls(23.48,44.46)and(21.09,39.72)..(19.64,34.66)..controls(18.2,29.6)and(17.73,24.31)..(18.25,19.08)..controls(18.78,13.84)and(20.29,8.76)..(22.71,4.08) (41.25,44.35)..controls(36.9,41.49)and(33.12,37.85)..(30.11,33.6)..controls(27.09,29.36)and(24.9,24.59)..(23.63,19.54)..controls(22.37,14.49)and(22.05,9.25)..(22.71,4.08)}\FL{A}{26.4}{51.41}\FL{D}{43.12}{46.43}\FL{Z}{31.64}{38.34}\FL{B}{53.51}{22.79}\FL{G}{22.42}{1.3}%
\FL{E}{18.87}{38.1}\FL{H}{1.45}{27.3}}
\FD{379}{38.34}{36.08}{n}{\FN{(30.59,3.96)--(21.94,32.35) (30.59,3.96)--(12.32,27.6) (30.59,3.96)--(3.32,5.99) (35.02,10.76)--(29.4,25.4) (29.4,25.4)--(22.57,23.44) (35.02,10.76)--(22.57,23.44) (21.94,32.35)..controls(22.67,33.38)and(23.73,33.29)..(25.03,32.08)..controls(26.33,30.87)and(27.83,28.58)..(29.4,25.4)..controls(30.36,23.45)and(31.33,21.2)..(32.28,18.72)..controls(33.23,16.24)and(34.16,13.56)..(35.02,10.76) (21.94,32.35)..controls(18.38,31.53)and(15.11,29.91)..(12.32,27.6)..controls(9.33,25.12)and(6.97,21.89)..(5.41,18.15)..controls(3.86,14.42)and(3.14,10.26)..(3.32,5.99) (35.02,10.76)..controls(32.95,13.3)and(30.81,15.69)..(28.69,17.85)..controls(26.58,20)and(24.51,21.89)..(22.57,23.44)..controls(20.19,25.34)and(18.06,26.69)..(16.3,27.41)..controls(14.54,28.12)and(13.19,28.19)..(12.32,27.6) (3.32,5.99)..controls(4.73,9.62)and(7.22,13.12)..(10.58,16.16)..controls(13.93,19.21)and(18.06,21.71)..(22.57,23.44)..controls(24.79,24.29)and(27.08,24.95)..(29.4,25.4)}\FL{A}{20.54}{34.78}\FL{B}{36.89}{8.68}\FL{D}{30.81}{26.43}\FL{E}{10.45}{29.68}\FL{G}{1.45}{3.91}%
\FL{H}{31.45}{1.3}\FL{Z}{21.55}{26.58}}
\FD{380}{52.64}{57.61}{n}{\FN{(27.92,53.53)..controls(32.26,53.53)and(36.52,52.38)..(40.28,50.21)..controls(44.04,48.04)and(47.16,44.92)..(49.33,41.17)..controls(51.5,37.41)and(52.64,33.14)..(52.64,28.81)..controls(52.64,24.47)and(51.5,20.2)..(49.33,16.44)..controls(47.16,12.69)and(44.04,9.57)..(40.28,7.4)..controls(36.52,5.23)and(32.26,4.08)..(27.92,4.08)..controls(23.58,4.08)and(19.32,5.23)..(15.56,7.4)..controls(11.8,9.57)and(8.68,12.69)..(6.51,16.44)..controls(4.34,20.2)and(3.2,24.47)..(3.2,28.81)..controls(3.2,33.14)and(4.34,37.41)..(6.51,41.17)..controls(8.68,44.92)and(11.8,48.04)..(15.56,50.21)..controls(19.32,52.38)and(23.58,53.53)..(27.92,53.53) (27.92,53.53)--(27.92,4.08) (38.3,39.29)--(27.92,39.29) (38.3,39.29)--(33.22,33.43) (27.92,39.29)--(33.22,33.43) (39.07,20.81)--(27.92,20.81) (39.07,20.81)--(33.62,14.52) (27.92,20.81)--(33.62,14.52) (27.92,53.53)..controls(31.71,50.62)and(34.79,46.87)..(36.9,42.59)..controls(39.01,38.3)and(40.11,33.58)..(40.11,28.81)..controls(40.11,24.03)and(39.01,19.31)..(36.9,15.02)..controls(34.79,10.74)and(31.71,6.99)..(27.92,4.08)}\FL{A}{27.63}{56.31}\FL{G}{27.63}{1.3}\FL{E}{39.89}{40}\FL{D}{40.94}{19.98}\FL{H}{26.05}{40.12}%
\FL{Z}{26.05}{19.98}\FL{K}{35.09}{32.6}\FL{T}{33.43}{12.78}\FL{B}{1.45}{28.81}}
\FD{382}{55.09}{48.92}{n}{\FN{(6.84,37.48)..controls(9.14,41.09)and(12.34,44.03)..(16.14,46.01)..controls(19.94,47.99)and(24.19,48.94)..(28.46,48.75)..controls(32.74,48.57)and(36.89,47.26)..(40.5,44.96)..controls(44.12,42.66)and(47.06,39.46)..(49.04,35.66)..controls(51.02,31.86)and(51.96,27.62)..(51.78,23.34)..controls(51.59,19.06)and(50.29,14.91)..(47.99,11.3)..controls(45.69,7.68)and(42.48,4.74)..(38.69,2.76)..controls(34.89,0.78)and(30.64,-0.16)..(26.37,0.02)..controls(22.09,0.21)and(17.94,1.51)..(14.32,3.81)..controls(10.71,6.11)and(7.77,9.32)..(5.79,13.11)..controls(3.81,16.91)and(2.87,21.16)..(3.05,25.44)..controls(3.23,29.71)and(4.54,33.87)..(6.84,37.48) (9.38,7.97)..controls(10.26,13.54)and(12.13,18.92)..(14.9,23.83)..controls(17.67,28.75)and(21.29,33.14)..(25.6,36.78)..controls(29.9,40.43)and(34.83,43.28)..(40.14,45.19) (3.16,21.83)..controls(11,24.34)and(19.19,25.6)..(27.42,25.56)..controls(35.65,25.52)and(43.83,24.18)..(51.64,21.59) (6.84,37.48)..controls(12.56,37.05)and(18.14,35.5)..(23.26,32.93)..controls(28.39,30.35)and(32.96,26.79)..(36.71,22.46)..controls(40.46,18.12)and(43.33,13.09)..(45.15,7.65)}\FL{A}{5.42}{38.51}\FL{N}{41.54}{47.62}\FL{D}{21.35}{35.78}\FL{E}{1.45}{21.46}\FL{Z}{14.02}{26.22}%
\FL{B}{35.1}{27.02}\FL{S}{53.64}{21.16}\FL{G}{7.51}{5.89}\FL{O}{46.52}{6.13}}
\FD{389}{78.44}{45.53}{n}{\FN{(75.12,3.38)--(63.16,41.8) (75.12,3.38)--(40.46,35.41) (68.42,24.92)--(3.2,24.92) (63.16,41.8)--(3.2,24.92) (39.74,6.35)--(63.16,41.8) (39.74,6.35)--(40.46,35.41) (39.74,6.35)--(3.2,24.92) (57.95,33.91)..controls(62.05,31.58)and(65.61,28.52)..(68.42,24.92)..controls(70.85,21.8)and(72.68,18.32)..(73.82,14.65)..controls(74.96,10.98)and(75.4,7.16)..(75.12,3.38) (57.95,33.91)..controls(57.82,37.1)and(56.93,39.08)..(55.35,39.67)..controls(53.78,40.25)and(51.57,39.43)..(48.93,37.27)..controls(46.3,35.1)and(43.31,31.67)..(40.26,27.29)..controls(38.62,24.94)and(36.98,22.34)..(35.38,19.57)..controls(33.79,16.79)and(32.26,13.87)..(30.82,10.88) (75.12,3.38)..controls(75.01,6.2)and(73.96,9.07)..(72.02,11.83)..controls(70.08,14.58)and(67.29,17.16)..(63.82,19.4)..controls(60.35,21.65)and(56.27,23.53)..(51.81,24.92)..controls(48.11,26.08)and(44.2,26.88)..(40.26,27.29) (68.42,24.92)..controls(68.87,26.79)and(68.48,28.11)..(67.27,28.77)..controls(66.07,29.43)and(64.07,29.43)..(61.4,28.77)..controls(58.74,28.11)and(55.47,26.79)..(51.81,24.92)..controls(48.55,23.25)and(45.03,21.15)..(41.43,18.75)..controls(37.84,16.35)and(34.24,13.68)..(30.82,10.88)}\FL{A}{60.69}{34.5}\FL{B}{76.99}{1.3}\FL{D}{70.42}{25.35}\FL{E}{38.26}{27.72}\FL{G}{29.42}{8.46}%
\FL{H}{38.87}{3.69}\FL{K}{39.6}{38.07}\FL{L}{1.45}{24.92}\FL{T}{64.56}{44.23}\FL{Z}{51.52}{27.7}}
\FD{391}{58.84}{47.65}{n}{\FN{(18.38,3.96)--(25.21,43.57) (18.38,3.96)--(34.69,34.73) (21.27,20.7)--(55.79,15.05) (25.21,43.57)--(55.79,15.05) (32.48,12.43)--(25.21,43.57) (32.48,12.43)--(34.69,34.73) (32.48,12.43)--(55.79,15.05) (16.07,10.59)..controls(13.39,14.39)and(11.28,18.21)..(9.88,21.77)..controls(8.49,25.33)and(7.84,28.54)..(7.99,31.18)..controls(8.14,33.82)and(9.08,35.81)..(10.74,37.03)..controls(12.41,38.24)and(14.76,38.64)..(17.63,38.2)..controls(20.49,37.76)and(23.81,36.49)..(27.33,34.49)..controls(29.59,33.2)and(31.9,31.62)..(34.2,29.81)..controls(36.91,27.68)and(39.57,25.24)..(42.06,22.6)..controls(44.56,19.95)and(46.87,17.14)..(48.88,14.27) (16.07,10.59)..controls(11.83,11.98)and(8.21,13.42)..(5.48,14.79)..controls(2.75,16.16)and(0.98,17.44)..(0.3,18.52)..controls(-0.37,19.6)and(0.07,20.46)..(1.59,21.03)..controls(3.11,21.6)and(5.67,21.86)..(9.08,21.81)..controls(12.49,21.75)and(16.66,21.37)..(21.27,20.7)..controls(23.06,20.44)and(24.9,20.14)..(26.78,19.8)..controls(30.55,19.12)and(34.41,18.28)..(38.18,17.34)..controls(41.95,16.4)and(45.58,15.36)..(48.88,14.27) (18.38,3.96)..controls(18.51,6.68)and(18.82,9.5)..(19.31,12.33)..controls(19.8,15.16)and(20.46,17.98)..(21.27,20.7)..controls(22.05,23.33)and(22.97,25.84)..(23.99,28.17)..controls(25.01,30.5)and(26.14,32.62)..(27.33,34.49) (18.38,3.96)..controls(19.43,6.51)and(20.69,9.17)..(22.11,11.86)..controls(23.54,14.54)and(25.11,17.22)..(26.78,19.8)..controls(29.16,23.49)and(31.69,26.9)..(34.2,29.81)}\FL{A}{36.07}{30.64}\FL{B}{17.52}{1.3}\FL{D}{25.58}{21.88}\FL{E}{28.99}{35.69}\FL{G}{14.67}{8.16}%
\FL{H}{32.77}{9.65}\FL{K}{24.92}{46.35}\FL{L}{57.39}{14.34}\FL{N}{49.75}{11.61}\FL{T}{35.56}{36.24}\FL{Z}{19}{19.06}}
\FD{393}{58.27}{43.79}{n}{\FN{(40.95,25.08)--(3.32,39.71) (32.46,16.21)--(54.95,39.71) (32.46,16.21)--(31.46,39.71) (3.32,39.71)--(54.95,39.71) (23.07,19.46)--(3.32,39.71) (23.07,19.46)--(31.46,39.71) (23.07,19.46)--(54.95,39.71) (16.66,3.96)..controls(14.99,3.67)and(13.47,3.69)..(12.17,4.04)..controls(10.86,4.39)and(9.8,5.05)..(9.02,6.01)..controls(8.24,6.96)and(7.76,8.18)..(7.59,9.62)..controls(7.41,11.22)and(7.63,13.06)..(8.24,15.03)..controls(8.84,16.99)and(9.82,19.06)..(11.12,21.1)..controls(12.41,23.14)and(14,25.11)..(15.8,26.92)..controls(17.9,29.03)and(20.22,30.85)..(22.59,32.25)..controls(24.97,33.64)and(27.33,34.56)..(29.49,34.95)..controls(31.16,35.25)and(32.68,35.23)..(33.98,34.88)..controls(35.28,34.53)and(36.35,33.87)..(37.13,32.91)..controls(37.91,31.96)and(38.39,30.73)..(38.55,29.29) (38.55,29.29)..controls(39.59,28.92)and(40.33,28.36)..(40.74,27.64)..controls(41.15,26.93)and(41.22,26.06)..(40.95,25.08)..controls(40.59,23.78)and(39.64,22.31)..(38.17,20.77)..controls(36.71,19.24)and(34.75,17.68)..(32.46,16.21)..controls(30.42,14.91)and(28.16,13.7)..(25.81,12.67)..controls(23.46,11.63)and(21.06,10.78)..(18.74,10.17)..controls(16.43,9.56)and(14.26,9.19)..(12.34,9.1)..controls(10.43,9.01)and(8.82,9.18)..(7.59,9.62) (29.49,34.95)..controls(30.54,33.25)and(31.37,31.08)..(31.93,28.59)..controls(32.36,26.7)and(32.62,24.67)..(32.71,22.56)..controls(32.8,20.46)and(32.71,18.31)..(32.46,16.21)..controls(32.06,12.91)and(31.25,9.81)..(30.1,7.21)..controls(28.96,4.61)and(27.53,2.59)..(25.94,1.36)..controls(24.35,0.13)and(22.66,-0.28)..(21.04,0.18)..controls(19.41,0.63)and(17.9,1.94)..(16.66,3.96) (15.8,26.92)..controls(18.38,27.73)and(21.16,28.3)..(23.94,28.59)..controls(26.73,28.88)and(29.45,28.88)..(31.93,28.59)..controls(33.96,28.35)and(35.78,27.92)..(37.32,27.32)..controls(38.86,26.72)and(40.09,25.96)..(40.95,25.08)}\FL{A}{13.4}{26.92}\FL{B}{42.82}{24.25}\FL{D}{33.87}{30}\FL{E}{5.88}{9.26}\FL{G}{15.63}{2.19}%
\FL{H}{22.21}{16.8}\FL{K}{56.82}{41.79}\FL{L}{1.45}{41.79}\FL{N}{28.12}{36.48}\FL{S}{39.57}{32.43}\FL{T}{31.75}{42.49}%
\FL{Z}{34.12}{15}}
\FD{395}{67.02}{49.45}{n}{\FN{(15.05,28.83)--(31.27,45.36) (15.05,28.83)--(43.98,34.38) (22,35.91)--(63.97,17.1) (31.27,45.36)--(63.97,17.1) (24.26,22.44)--(31.27,45.36) (24.26,22.44)--(43.98,34.38) (24.26,22.44)--(63.97,17.1) (3.56,25.23)..controls(2.01,27.66)and(1.29,29.96)..(1.44,31.92)..controls(1.58,33.88)and(2.6,35.45)..(4.41,36.49)..controls(6.22,37.54)and(8.76,38.03)..(11.82,37.93)..controls(14.88,37.83)and(18.37,37.14)..(22,35.91)..controls(25.02,34.89)and(28.08,33.52)..(30.98,31.88)..controls(34.03,30.17)and(36.85,28.19)..(39.26,26.08)..controls(41.67,23.98)and(43.61,21.79)..(44.96,19.66) (8.86,13.12)..controls(5.62,13.51)and(3.12,14.31)..(1.61,15.44)..controls(0.11,16.57)and(-0.36,18)..(0.27,19.58)..controls(0.89,21.17)and(2.58,22.85)..(5.18,24.47)..controls(7.77,26.09)and(11.17,27.59)..(15.05,28.83)..controls(17.57,29.63)and(20.23,30.3)..(22.94,30.82)..controls(25.66,31.34)and(28.37,31.7)..(30.98,31.88)..controls(34.15,32.11)and(37.1,32.06)..(39.65,31.76) (18.64,4.08)..controls(16.14,3.06)and(13.88,2.68)..(12.01,2.97)..controls(10.14,3.26)and(8.71,4.21)..(7.83,5.76)..controls(6.95,7.3)and(6.65,9.39)..(6.94,11.88)..controls(7.24,14.37)and(8.12,17.19)..(9.52,20.12)..controls(10.93,23.06)and(12.82,26.03)..(15.05,28.83)..controls(17.17,31.47)and(19.53,33.88)..(22,35.91)..controls(24.65,38.09)and(27.35,39.76)..(29.88,40.8) (3.56,25.23)..controls(3.93,23.17)and(4.57,21.09)..(5.47,19.04)..controls(6.36,16.99)and(7.5,15)..(8.86,13.12)..controls(10.18,11.3)and(11.68,9.59)..(13.34,8.07)..controls(14.99,6.54)and(16.77,5.2)..(18.64,4.08) (29.88,40.8)..controls(31.74,39.69)and(33.52,38.35)..(35.18,36.82)..controls(36.83,35.29)and(38.34,33.59)..(39.65,31.76)..controls(41.01,29.88)and(42.15,27.89)..(43.05,25.84)..controls(43.94,23.8)and(44.59,21.71)..(44.96,19.66)}\FL{A}{1.55}{24.8}\FL{B}{31.19}{33.92}\FL{D}{21.37}{37.86}\FL{E}{10.27}{14.15}\FL{G}{18.93}{1.3}%
\FL{H}{22.86}{20.02}\FL{K}{45.85}{36.46}\FL{L}{31.57}{48.15}\FL{N}{32.22}{41.3}\FL{O}{45.25}{16.87}\FL{S}{42.39}{31.18}%
\FL{T}{65.57}{16.39}\FL{Z}{13.68}{30.35}}
\FD{397}{63.53}{77.49}{n}{\FN{(3.2,26.22)--(3.95,73.53) (3.46,42.47)--(60.48,25.93) (3.2,26.22)--(31.09,50.68) (3.95,73.53)--(60.48,25.93) (17.05,27.32)--(3.95,73.53) (17.05,27.32)--(31.09,50.68) (17.05,27.32)--(60.48,25.93) (23.67,3.96)..controls(21.81,3.41)and(19.77,3.55)..(17.69,4.4)..controls(15.61,5.25)and(13.53,6.78)..(11.6,8.88)..controls(9.66,10.98)and(7.91,13.61)..(6.46,16.6)..controls(5.02,19.59)and(3.9,22.87)..(3.2,26.22)..controls(2.58,29.14)and(2.28,32.07)..(2.33,34.85)..controls(2.37,37.63)and(2.76,40.21)..(3.46,42.47)..controls(4.13,44.63)and(5.08,46.45)..(6.27,47.85)..controls(7.46,49.25)and(8.87,50.21)..(10.43,50.68) (10.43,50.68)..controls(12.14,51.7)and(14,52.1)..(15.92,51.84)..controls(17.84,51.59)and(19.77,50.69)..(21.59,49.19)..controls(23.42,47.7)and(25.11,45.64)..(26.56,43.14)..controls(27.86,40.88)and(28.96,38.3)..(29.78,35.52)..controls(30.61,32.74)and(31.15,29.81)..(31.39,26.86)..controls(31.66,23.48)and(31.53,20.15)..(30.99,17.07)..controls(30.45,14)and(29.52,11.25)..(28.26,8.99)..controls(27,6.73)and(25.44,5.02)..(23.67,3.96) (31.39,26.86)..controls(29.64,29.04)and(27.46,31.2)..(25.01,33.2)..controls(22.56,35.21)and(19.89,37.01)..(17.19,38.48)..controls(14.62,39.88)and(12.09,40.95)..(9.73,41.64)..controls(7.36,42.32)and(5.23,42.6)..(3.46,42.47) (3.2,26.22)..controls(5.03,28.44)and(7.21,30.67)..(9.62,32.77)..controls(12.02,34.88)and(14.59,36.82)..(17.19,38.48)..controls(20.47,40.59)and(23.69,42.19)..(26.56,43.14)}\FL{A}{24.53}{1.3}\FL{B}{1.45}{42.89}\FL{D}{1.48}{25.85}\FL{E}{33.26}{24.78}\FL{G}{28.61}{43.14}%
\FL{H}{16.18}{24.66}\FL{K}{62.08}{25.22}\FL{L}{32.96}{52.76}\FL{O}{8.23}{51.66}\FL{T}{3.09}{76.19}\FL{Z}{16.97}{40.52}}
\FD{400}{66.38}{73.93}{n}{\FN{(54.53,24.33)--(21.97,45.67) (52.82,34.21)--(3.16,27.27) (54.53,24.33)--(46.67,69.84) (3.16,27.27)--(46.67,69.84) (40.15,20.99)--(3.16,27.27) (40.15,20.99)--(21.97,45.67) (40.15,20.99)--(46.67,69.84) (21.72,24.12)..controls(22.28,26.63)and(23.07,29.08)..(24.09,31.41)..controls(25.1,33.75)and(26.31,35.93)..(27.7,37.9)..controls(29.9,41.04)and(32.48,43.57)..(35.26,45.33)..controls(38.04,47.09)and(40.94,48.02)..(43.76,48.06)..controls(46.47,48.11)and(49.03,47.33)..(51.28,45.78)..controls(53.53,44.24)and(55.42,41.96)..(56.83,39.11)..controls(58.23,36.25)and(59.11,32.88)..(59.41,29.22)..controls(59.72,25.55)and(59.44,21.69)..(58.59,17.87)..controls(58.03,15.36)and(57.23,12.9)..(56.22,10.57)..controls(55.21,8.24)and(54,6.06)..(52.61,4.08) (27.7,37.9)..controls(29.83,37.47)and(32.13,36.79)..(34.52,35.91)..controls(36.91,35.02)and(39.37,33.93)..(41.81,32.67)..controls(44.08,31.5)and(46.32,30.19)..(48.47,28.78)..controls(50.62,27.37)and(52.66,25.88)..(54.53,24.33)..controls(58.06,21.42)and(60.91,18.41)..(62.82,15.59)..controls(64.73,12.77)and(65.63,10.23)..(65.44,8.21)..controls(65.25,6.18)and(63.97,4.74)..(61.72,4.02)..controls(59.48,3.3)and(56.34,3.32)..(52.61,4.08) (21.72,24.12)..controls(24.35,25.93)and(27.5,27.63)..(30.96,29.1)..controls(34.43,30.58)and(38.12,31.79)..(41.81,32.67)..controls(45.68,33.58)and(49.43,34.11)..(52.82,34.21)..controls(56.4,34.31)and(59.46,33.93)..(61.77,33.09)..controls(64.08,32.26)and(65.57,31)..(66.13,29.42)..controls(66.69,27.83)and(66.3,25.96)..(64.99,23.96)..controls(63.68,21.95)and(61.49,19.87)..(58.59,17.87) (43.76,48.06)..controls(45.67,47.04)and(47.45,45.29)..(49.01,42.91)..controls(50.57,40.52)and(51.86,37.56)..(52.82,34.21)..controls(53.7,31.13)and(54.28,27.79)..(54.53,24.33)}\FL{A}{52.32}{1.3}\FL{B}{44.02}{35.12}\FL{D}{56.4}{25.17}\FL{E}{60.19}{16.08}\FL{G}{42.16}{49.85}%
\FL{H}{40.45}{18.21}\FL{K}{1.45}{26.9}\FL{L}{46.96}{72.63}\FL{O}{25.3}{37.9}\FL{S}{20.86}{21.46}\FL{T}{20.1}{47.75}%
\FL{Z}{54.43}{35.99}}
\FD{401}{49.49}{53.67}{n}{\FN{(46.64,5.08)--(38.41,45.54) (46.64,5.08)--(19.08,40.42) (38.41,45.54)--(19.08,40.42) (19.08,40.42)--(3.32,6.69) (3.32,6.69)--(44.34,16.38) (3.32,6.69)--(28.44,4.08) (28.44,4.08)--(38.41,45.54) (28.44,4.08)--(19.08,40.42) (38.41,45.54)--(29.64,49.58) (38.41,45.54)--(28.64,39.08) (33.12,23.54)..controls(30.46,22.65)and(27.99,21.28)..(25.82,19.49)..controls(23.66,17.7)and(21.85,15.53)..(20.48,13.09)..controls(19.11,10.64)and(18.2,7.96)..(17.81,5.19) (33.12,23.54)..controls(35.23,23.25)and(37.27,22.54)..(39.1,21.44)..controls(40.94,20.35)and(42.53,18.9)..(43.79,17.18)..controls(45.05,15.46)and(45.96,13.5)..(46.45,11.42)..controls(46.94,9.34)and(47,7.19)..(46.64,5.08) (46.64,5.08)..controls(45.58,7.99)and(43.87,10.62)..(41.66,12.78)..controls(39.44,14.94)and(36.77,16.58)..(33.84,17.57)..controls(30.91,18.56)and(27.79,18.89)..(24.72,18.51) (44.34,16.38)..controls(34.81,14.54)and(25.78,10.72)..(17.81,5.19)}\FL{B}{48.04}{2.66}\FL{D}{46.34}{16.81}\FL{Z}{38.21}{13.13}\FL{H}{28.15}{1.3}\FL{T}{39.27}{48.2}%
\FL{K}{18.22}{43.08}\FL{L}{1.45}{4.61}\FL{A}{35.67}{24.68}\FL{E}{22.72}{18.94}\FL{G}{16.94}{2.52}\FL{M}{29.93}{52.37}%
\FL{N}{28.1}{40.75}}
\FD{402}{45.25}{52.36}{n}{\FN{(35.58,3.96)--(35.58,48.27) (35.58,3.96)--(22.27,45.87) (35.58,23.85)--(29.61,22.77) (35.58,48.27)--(22.27,45.87) (22.62,14.14)--(22.27,45.87) (22.62,14.14)--(35.58,48.27) (22.62,14.14)--(3.32,10.66) (3.32,10.66)..controls(3.91,13.88)and(5.15,17.19)..(6.97,20.32)..controls(8.78,23.46)and(11.11,26.34)..(13.79,28.74)..controls(16.46,31.14)and(19.41,33)..(22.4,34.19)..controls(25.29,35.33)and(28.14,35.81)..(30.77,35.6)..controls(33.45,35.38)and(35.82,34.44)..(37.71,32.86)..controls(39.6,31.28)and(40.96,29.09)..(41.69,26.45)..controls(42.42,23.81)and(42.5,20.79)..(41.92,17.62) (3.32,10.66)..controls(4.92,12.12)and(7.21,13.7)..(10.02,15.26)..controls(12.82,16.81)and(16.06,18.31)..(19.47,19.61)..controls(22.87,20.92)and(26.35,22)..(29.61,22.77)..controls(31.75,23.28)and(33.76,23.64)..(35.58,23.85)..controls(38.34,24.17)and(40.59,24.11)..(42.12,23.7)..controls(43.65,23.28)and(44.43,22.52)..(44.4,21.46)..controls(44.37,20.4)and(43.52,19.09)..(41.92,17.62) (35.58,3.96)..controls(35.13,6.92)and(34.38,10.09)..(33.36,13.31)..controls(32.33,16.53)and(31.06,19.74)..(29.61,22.77)..controls(28.53,25.02)and(27.36,27.14)..(26.14,29.07)..controls(24.92,31)and(23.66,32.72)..(22.4,34.19) (35.58,3.96)..controls(36.25,7.11)and(36.59,10.48)..(36.59,13.89)..controls(36.59,17.3)and(36.25,20.68)..(35.58,23.85)..controls(35.08,26.18)and(34.42,28.38)..(33.61,30.37)..controls(32.79,32.35)and(31.84,34.11)..(30.77,35.6)}\FL{A}{29.57}{37.67}\FL{B}{36.44}{1.3}\FL{D}{37.84}{22.2}\FL{E}{20.46}{35.6}\FL{G}{1.45}{8.57}%
\FL{H}{22.92}{11.35}\FL{K}{21.41}{48.53}\FL{N}{43.8}{15.54}\FL{T}{35.87}{51.06}\FL{Z}{28.41}{20.69}}
\FD{404}{36.62}{63.89}{n}{\FN{(33.3,42.91)--(28.49,3.96) (33.3,42.91)--(2.32,6.7) (31.4,27.54)--(21.07,28.62) (28.49,3.96)--(2.32,6.7) (19.23,41.37)--(28.49,3.96) (19.23,41.37)--(2.32,6.7) (19.23,41.37)--(5.46,42.81) (14.66,59.8)..controls(17.12,60.05)and(19.76,59.44)..(22.29,58.05)..controls(24.82,56.66)and(27.17,54.53)..(29.11,51.87)..controls(31.04,49.22)and(32.49,46.12)..(33.3,42.91)..controls(34.03,40.04)and(34.23,37.16)..(33.91,34.49)..controls(33.58,31.83)and(32.72,29.44)..(31.4,27.54)..controls(30.48,26.2)and(29.35,25.12)..(28.06,24.34)..controls(26.77,23.56)and(25.32,23.08)..(23.79,22.93) (14.66,59.8)..controls(12.83,59.2)and(11.15,58.05)..(9.74,56.43)..controls(8.33,54.81)and(7.22,52.76)..(6.49,50.41)..controls(5.75,48.06)and(5.4,45.47)..(5.46,42.81)..controls(5.54,39.7)and(6.17,36.59)..(7.3,33.74)..controls(8.44,30.89)and(10.03,28.39)..(11.96,26.47)..controls(13.71,24.72)and(15.68,23.5)..(17.73,22.88)..controls(19.78,22.27)and(21.85,22.29)..(23.79,22.93) (5.46,42.81)..controls(6.46,40.91)and(7.81,39)..(9.44,37.17)..controls(11.06,35.35)and(12.93,33.66)..(14.92,32.19)..controls(16.92,30.72)and(19.01,29.51)..(21.07,28.62)..controls(23.08,27.75)and(25.02,27.21)..(26.79,27.03)..controls(28.56,26.84)and(30.13,27.01)..(31.4,27.54) (33.3,42.91)..controls(32.71,41.04)and(31.8,39.16)..(30.61,37.36)..controls(29.41,35.55)and(27.96,33.86)..(26.33,32.36)..controls(24.7,30.87)and(22.92,29.6)..(21.07,28.62)..controls(19.51,27.79)and(17.92,27.18)..(16.37,26.81)..controls(14.82,26.45)and(13.33,26.33)..(11.96,26.47)}\FL{A}{14.37}{62.59}\FL{B}{33.41}{27.11}\FL{D}{35.17}{43.74}\FL{E}{3.46}{43.23}\FL{G}{9.61}{25.97}%
\FL{H}{19.52}{44.15}\FL{K}{1.45}{4.04}\FL{O}{26.06}{21.28}\FL{T}{29.35}{1.3}\FL{Z}{19.42}{31.47}}
\FD{405}{47.99}{49.02}{n}{\FN{(11.4,32.02)--(45.13,17.55) (11.4,32.02)--(22.89,4.08) (21.54,27.68)--(14.86,23.63) (45.13,17.55)--(22.89,4.08) (19.57,35.05)--(45.13,17.55) (19.57,35.05)--(22.89,4.08) (19.57,35.05)--(34.84,44.3) (5.13,44.94)..controls(3.05,44.94)and(1.54,44.57)..(0.71,43.86)..controls(-0.11,43.15)and(-0.22,42.13)..(0.39,40.87)..controls(1,39.61)and(2.32,38.15)..(4.23,36.61)..controls(6.14,35.08)and(8.6,33.5)..(11.4,32.02)..controls(12.98,31.19)and(14.65,30.39)..(16.36,29.66)..controls(18.07,28.93)and(19.81,28.26)..(21.54,27.68)..controls(23.91,26.87)and(26.22,26.24)..(28.35,25.82)..controls(30.48,25.39)and(32.39,25.17)..(34,25.17) (34.84,44.3)..controls(34.63,42.85)and(33.9,41.11)..(32.71,39.19)..controls(31.52,37.28)and(29.89,35.25)..(27.96,33.25)..controls(26.02,31.26)and(23.83,29.35)..(21.54,27.68)..controls(19.29,26.03)and(17.01,24.65)..(14.86,23.63)..controls(12.66,22.59)and(10.65,21.95)..(8.97,21.76)..controls(7.3,21.57)and(6.01,21.83)..(5.2,22.53)..controls(4.39,23.23)and(4.08,24.35)..(4.3,25.8) (11.4,32.02)..controls(12.31,29.01)and(13.49,26.14)..(14.86,23.63)..controls(15.89,21.72)and(17.01,20.06)..(18.17,18.7)..controls(19.33,17.35)and(20.5,16.34)..(21.65,15.71) (5.13,44.94)..controls(3.58,42.04)and(2.69,38.77)..(2.54,35.42)..controls(2.4,32.07)and(3,28.76)..(4.3,25.8)..controls(5.34,23.43)and(6.8,21.35)..(8.59,19.68)..controls(10.38,18.01)and(12.47,16.8)..(14.71,16.12)..controls(16.96,15.43)and(19.32,15.29)..(21.65,15.71)..controls(24.16,16.15)and(26.57,17.23)..(28.71,18.87)..controls(30.85,20.51)and(32.66,22.66)..(34,25.17)..controls(35.56,28.06)and(36.45,31.34)..(36.59,34.69)..controls(36.74,38.04)and(36.14,41.35)..(34.84,44.3)}\FL{A}{4.84}{47.72}\FL{B}{21.83}{30.46}\FL{D}{9.75}{30.82}\FL{E}{2.29}{25.38}\FL{G}{23.59}{14.3}%
\FL{H}{18.17}{37.48}\FL{K}{23.19}{1.3}\FL{O}{36.35}{25.67}\FL{S}{36.24}{46.73}\FL{T}{46.54}{16.52}\FL{Z}{13.46}{21.2}}
\FD{407}{58.76}{42.29}{n}{\FN{(12.69,22.89)--(37.66,38.33) (12.69,22.89)--(55.56,22.89) (23.83,29.78)--(31.82,22.89) (37.66,38.33)--(55.56,22.89) (23.83,18.86)--(37.66,38.33) (23.83,18.86)--(55.56,22.89) (23.83,18.86)--(40.35,4.61) (7.3,33.1)..controls(7.91,34.24)and(9.06,34.9)..(10.66,35.03)..controls(12.26,35.16)and(14.27,34.75)..(16.54,33.84)..controls(18.82,32.94)and(21.31,31.55)..(23.83,29.78)..controls(26.62,27.82)and(29.36,25.46)..(31.82,22.89)..controls(34.04,20.57)and(35.98,18.15)..(37.48,15.79)..controls(38.99,13.44)and(40.03,11.21)..(40.52,9.28)..controls(41.02,7.35)and(40.96,5.75)..(40.35,4.61) (4.87,16.44)..controls(2.77,16.98)and(1.3,17.59)..(0.56,18.22)..controls(-0.19,18.85)and(-0.19,19.5)..(0.56,20.11)..controls(1.3,20.73)and(2.77,21.29)..(4.87,21.77)..controls(6.96,22.25)and(9.63,22.63)..(12.69,22.89)..controls(15.61,23.14)and(18.82,23.27)..(22.11,23.27)..controls(25.4,23.27)and(28.71,23.14)..(31.82,22.89)..controls(33.99,22.72)and(36.03,22.49)..(37.88,22.22)..controls(39.74,21.94)and(41.39,21.62)..(42.78,21.27) (13.33,4.08)..controls(10.51,3.44)and(8.04,3.25)..(6.09,3.53)..controls(4.14,3.81)and(2.75,4.56)..(2.03,5.72)..controls(1.3,6.89)and(1.25,8.44)..(1.87,10.27)..controls(2.5,12.11)and(3.79,14.18)..(5.65,16.36)..controls(7.52,18.54)and(9.92,20.76)..(12.69,22.89)..controls(16.08,25.5)and(19.92,27.87)..(23.83,29.78)..controls(27.49,31.56)and(31.09,32.88)..(34.32,33.63) (34.32,33.63)..controls(36.31,32.02)and(38.07,30.11)..(39.51,28.01)..controls(40.96,25.9)and(42.06,23.62)..(42.78,21.27)..controls(43.71,18.24)and(43.98,15.16)..(43.55,12.28)..controls(43.13,9.39)and(42.04,6.77)..(40.35,4.61) (7.3,33.1)..controls(5.62,30.94)and(4.52,28.32)..(4.1,25.43)..controls(3.68,22.55)and(3.94,19.47)..(4.87,16.44)..controls(5.59,14.09)and(6.7,11.81)..(8.14,9.7)..controls(9.58,7.6)and(11.34,5.69)..(13.33,4.08)}\FL{A}{5.89}{34.13}\FL{B}{32.84}{24.67}\FL{D}{23.58}{32.16}\FL{E}{2.31}{15.3}\FL{G}{13.62}{1.3}%
\FL{H}{21.95}{16.77}\FL{K}{38.53}{40.99}\FL{N}{37.06}{34.21}\FL{O}{41.21}{1.95}\FL{S}{45.05}{19.62}\FL{T}{57.31}{22.89}%
\FL{Z}{11.67}{24.67}}
\FD{408}{37.95}{55.08}{n}{\FN{(24.72,20.6)--(5.68,49.21) (24.72,20.6)--(35.1,51.35) (18.23,30.36)--(28.26,31.09) (35.1,51.35)--(5.68,49.21) (16.09,21.2)--(5.68,49.21) (16.09,21.2)--(35.1,51.35) (16.09,21.2)--(3.46,20.28) (25.79,36.58)..controls(24.52,38.85)and(22.91,40.53)..(21.1,41.49)..controls(19.29,42.45)and(17.32,42.65)..(15.35,42.09)..controls(13.38,41.53)and(11.47,40.21)..(9.76,38.25)..controls(7.96,36.18)and(6.45,33.47)..(5.35,30.33)..controls(4.25,27.2)and(3.6,23.75)..(3.46,20.28)..controls(3.34,17.56)and(3.54,14.89)..(4.05,12.41)..controls(4.55,9.93)and(5.35,7.69)..(6.39,5.82)..controls(7.66,3.55)and(9.27,1.86)..(11.08,0.91)..controls(12.89,-0.05)and(14.86,-0.26)..(16.83,0.31)..controls(18.8,0.87)and(20.71,2.19)..(22.42,4.15) (25.79,36.58)..controls(26.67,36.26)and(27.33,35.61)..(27.75,34.68)..controls(28.17,33.74)and(28.34,32.52)..(28.26,31.09)..controls(28.17,29.62)and(27.81,27.96)..(27.21,26.17)..controls(26.6,24.38)and(25.76,22.49)..(24.72,20.6)..controls(23.49,18.38)and(22.01,16.2)..(20.38,14.2)..controls(18.75,12.21)and(17.01,10.46)..(15.27,9.05)..controls(13.54,7.65)and(11.85,6.64)..(10.32,6.08)..controls(8.78,5.52)and(7.45,5.43)..(6.39,5.82) (9.76,38.25)..controls(11.04,37.49)and(12.43,36.41)..(13.87,35.07)..controls(15.31,33.73)and(16.78,32.13)..(18.23,30.36)..controls(19.42,28.88)and(20.59,27.3)..(21.69,25.65)..controls(22.78,24)and(23.8,22.3)..(24.72,20.6)..controls(26.3,17.66)and(27.53,14.77)..(28.3,12.2)..controls(29.06,9.63)and(29.34,7.44)..(29.12,5.83)..controls(28.89,4.22)and(28.17,3.22)..(27,2.93)..controls(25.84,2.64)and(24.27,3.06)..(22.42,4.15) (3.46,20.28)..controls(4.47,21.62)and(5.78,22.98)..(7.34,24.27)..controls(8.89,25.56)and(10.65,26.76)..(12.52,27.8)..controls(14.38,28.85)and(16.32,29.71)..(18.23,30.36)..controls(20.23,31.03)and(22.16,31.45)..(23.88,31.57)..controls(25.61,31.7)and(27.1,31.53)..(28.26,31.09)}\FL{A}{1.45}{19.85}\FL{B}{30.31}{31.09}\FL{D}{18.97}{32.64}\FL{E}{4.98}{4.79}\FL{G}{22.67}{1.76}%
\FL{H}{15.8}{18.41}\FL{K}{4.82}{51.87}\FL{N}{7.41}{38.75}\FL{S}{28.13}{37.08}\FL{T}{36.5}{53.78}\FL{Z}{26.77}{20.6}}
\FD{410}{49.94}{71.11}{n}{\FN{(34.09,23.83)--(30.14,67.03) (40.51,28.46)--(3.32,47.65) (34.09,23.83)--(40.51,28.46) (3.32,47.65)--(30.14,67.03) (25.33,23.98)--(3.32,47.65) (25.33,23.98)--(30.14,67.03) (25.33,23.98)--(43.09,36.81) (13.37,36.84)..controls(15.38,38.87)and(17.67,40.57)..(20.1,41.84)..controls(22.54,43.1)and(25.09,43.92)..(27.6,44.23)..controls(30.91,44.64)and(34.07,44.18)..(36.78,42.88)..controls(39.49,41.59)and(41.66,39.5)..(43.09,36.81)..controls(44.38,34.4)and(45.04,31.58)..(45.01,28.55)..controls(44.98,25.53)and(44.27,22.39)..(42.94,19.37)..controls(41.6,16.35)and(39.67,13.52)..(37.29,11.12)..controls(35.29,9.08)and(33,7.38)..(30.56,6.12)..controls(28.13,4.85)and(25.58,4.04)..(23.07,3.72) (27.6,44.23)..controls(28.86,43.35)and(30.02,41.82)..(31.01,39.73)..controls(32.01,37.64)and(32.8,35.06)..(33.33,32.17)..controls(33.81,29.53)and(34.07,26.69)..(34.09,23.83)..controls(34.11,20.56)and(33.81,17.35)..(33.23,14.45)..controls(32.64,11.54)and(31.78,9.01)..(30.72,7.06)..controls(29.65,5.11)and(28.4,3.8)..(27.08,3.22)..controls(25.75,2.64)and(24.38,2.81)..(23.07,3.72) (13.37,36.84)..controls(16.39,36.76)and(19.72,36.31)..(23.16,35.5)..controls(26.6,34.7)and(30.06,33.56)..(33.33,32.17)..controls(35.92,31.06)and(38.35,29.81)..(40.51,28.46)..controls(43.7,26.47)and(46.23,24.33)..(47.86,22.23)..controls(49.49,20.12)and(50.18,18.12)..(49.86,16.41)..controls(49.55,14.69)and(48.23,13.31)..(46.04,12.38)..controls(43.85,11.46)and(40.84,11.03)..(37.29,11.12) (34.09,23.83)..controls(36.48,25.41)and(38.65,26.98)..(40.51,28.46)..controls(42.87,30.36)and(44.66,32.07)..(45.73,33.45)..controls(46.8,34.84)and(47.12,35.86)..(46.66,36.44)..controls(46.2,37.03)and(44.98,37.15)..(43.09,36.81)}\FL{A}{21.67}{1.3}\FL{B}{34.99}{33.37}\FL{D}{35.96}{22.99}\FL{E}{38.32}{9.34}\FL{G}{44.12}{38.59}%
\FL{H}{24.47}{21.32}\FL{K}{30.44}{69.81}\FL{O}{25.99}{46.01}\FL{S}{11.5}{36.01}\FL{T}{1.45}{49.73}\FL{Z}{40.76}{26.08}}
\FD{411}{29.89}{66.17}{n}{\FN{(10.43,19.26)--(4.38,62.09) (3.8,22.58)--(20.48,54.03) (3.8,22.58)--(10.43,19.26) (4.38,62.09)--(20.48,54.03) (15.65,22.57)--(4.38,62.09) (15.65,22.57)--(20.48,54.03) (15.65,22.57)--(4.73,28.03) (18.66,42.17)..controls(16.97,41.11)and(15.24,39.66)..(13.53,37.88)..controls(11.83,36.11)and(10.18,34.03)..(8.66,31.75)..controls(6.75,28.88)and(5.09,25.75)..(3.8,22.58)..controls(2.32,18.95)and(1.36,15.38)..(1.02,12.19)..controls(0.68,9.01)and(0.96,6.32)..(1.84,4.36)..controls(2.72,2.41)and(4.18,1.26)..(6.06,1.01)..controls(7.95,0.77)and(10.21,1.44)..(12.64,2.96) (10.96,39.01)..controls(10.28,38.56)and(9.72,37.68)..(9.33,36.44)..controls(8.93,35.19)and(8.71,33.6)..(8.66,31.75)..controls(8.62,29.93)and(8.75,27.88)..(9.05,25.74)..controls(9.36,23.6)and(9.82,21.4)..(10.43,19.26)..controls(11.04,17.09)and(11.79,15.02)..(12.62,13.19)..controls(13.45,11.35)and(14.35,9.78)..(15.27,8.56)..controls(16.19,7.34)and(17.11,6.49)..(17.98,6.08)..controls(18.85,5.66)and(19.65,5.68)..(20.34,6.13) (4.73,28.03)..controls(3.47,27.79)and(2.54,27.38)..(2.02,26.85)..controls(1.5,26.31)and(1.39,25.65)..(1.69,24.92)..controls(2,24.18)and(2.72,23.38)..(3.8,22.58)..controls(4.59,21.98)and(5.57,21.4)..(6.69,20.83)..controls(7.82,20.27)and(9.08,19.74)..(10.43,19.26)..controls(12.28,18.6)and(14.26,18.05)..(16.25,17.63)..controls(18.23,17.22)and(20.18,16.96)..(21.96,16.87)..controls(23.74,16.78)and(25.31,16.86)..(26.57,17.1) (18.66,42.17)..controls(17.39,42.3)and(16.07,42.09)..(14.76,41.56)..controls(13.46,41.02)and(12.17,40.16)..(10.96,39.01)..controls(9.62,37.73)and(8.39,36.12)..(7.32,34.25)..controls(6.26,32.37)and(5.38,30.27)..(4.73,28.03) (12.64,2.96)..controls(13.91,2.83)and(15.23,3.04)..(16.53,3.58)..controls(17.84,4.11)and(19.13,4.98)..(20.34,6.13)..controls(21.68,7.4)and(22.91,9.01)..(23.97,10.89)..controls(25.04,12.76)and(25.92,14.86)..(26.57,17.1)}\FL{A}{13.18}{1.3}\FL{B}{10.67}{31.33}\FL{D}{1.45}{22.08}\FL{E}{21.36}{4.35}\FL{G}{28.44}{16.27}%
\FL{H}{16.39}{20.28}\FL{K}{21.88}{56.46}\FL{N}{2.79}{29.44}\FL{O}{20.66}{42.6}\FL{S}{11.98}{42.14}\FL{T}{4.08}{64.87}%
\FL{Z}{9.06}{17.73}}
\FD{413}{45.03}{57.17}{n}{\FN{(17.2,3.96)--(36.86,53.21) (14.34,22.37)--(41.83,21.16) (14.34,22.37)--(17.2,3.96) (36.86,53.21)--(41.83,21.16) (22.55,11.95)--(36.86,53.21) (22.55,11.95)--(41.83,21.16) (22.55,11.95)--(19.71,30.28) (8.8,5.39)..controls(8.05,7.92)and(7.74,10.64)..(7.9,13.34)..controls(8.06,16.05)and(8.68,18.67)..(9.72,21.04)..controls(10.76,23.41)and(12.19,25.46)..(13.91,27.06)..controls(15.64,28.65)and(17.62,29.75)..(19.71,30.28)..controls(21.18,30.64)and(22.68,30.73)..(24.17,30.52)..controls(25.66,30.31)and(27.11,29.81)..(28.48,29.05)..controls(30.27,28.04)and(31.89,26.59)..(33.23,24.79)..controls(34.57,22.98)and(35.62,20.85)..(36.31,18.52) (8.8,5.39)..controls(6.27,6.55)and(4.18,7.89)..(2.68,9.33)..controls(1.17,10.77)and(0.28,12.27)..(0.05,13.74)..controls(-0.17,15.2)and(0.29,16.6)..(1.39,17.83)..controls(2.49,19.06)and(4.22,20.1)..(6.45,20.89)..controls(8.68,21.67)and(11.37,22.18)..(14.34,22.37)..controls(17.53,22.58)and(20.96,22.43)..(24.37,21.93)..controls(26.53,21.61)and(28.65,21.16)..(30.67,20.58)..controls(32.69,20)and(34.59,19.31)..(36.31,18.52) (19.71,30.28)..controls(18.34,30.52)and(17.12,29.92)..(16.18,28.53)..controls(15.23,27.15)and(14.6,25.02)..(14.34,22.37)..controls(14.17,20.6)and(14.17,18.62)..(14.33,16.54)..controls(14.5,14.45)and(14.84,12.28)..(15.33,10.14)..controls(15.81,7.99)and(16.45,5.9)..(17.2,3.96) (28.48,29.05)..controls(27.97,28.44)and(27.36,27.51)..(26.66,26.3)..controls(25.96,25.09)and(25.19,23.61)..(24.37,21.93)..controls(23.53,20.18)and(22.65,18.25)..(21.79,16.21)..controls(20.92,14.16)and(20.08,12.05)..(19.29,9.96)..controls(18.51,7.87)and(17.8,5.84)..(17.2,3.96)}\FL{A}{30.67}{30.02}\FL{B}{16.33}{1.3}\FL{D}{23.17}{24.01}\FL{E}{19.42}{33.06}\FL{G}{7.4}{2.96}%
\FL{H}{22.3}{9.57}\FL{K}{43.58}{21.16}\FL{N}{38.18}{16.44}\FL{T}{37.72}{55.87}\FL{Z}{12.47}{20.29}}
\FD{414}{50.22}{47.7}{n}{\FN{(34.45,4.08)--(25.17,43.62) (23.03,9.37)--(46.9,33.56) (23.03,9.37)--(34.45,4.08) (25.17,43.62)--(46.9,33.56) (22.94,20.54)--(25.17,43.62) (22.94,20.54)--(46.9,33.56) (22.94,20.54)--(38.34,13.41) (7.31,12.04)..controls(4.99,12.93)and(3.13,14.05)..(1.88,15.34)..controls(0.62,16.63)and(-0.02,18.05)..(0,19.52)..controls(0.02,20.99)and(0.7,22.47)..(2,23.88)..controls(3.3,25.28)and(5.19,26.57)..(7.54,27.66)..controls(9.76,28.7)and(12.36,29.54)..(15.17,30.14)..controls(17.99,30.74)and(20.98,31.09)..(23.97,31.17)..controls(26.67,31.25)and(29.33,31.1)..(31.82,30.73)..controls(34.31,30.37)and(36.59,29.79)..(38.57,29.04)..controls(40.9,28.15)and(42.75,27.02)..(44.01,25.73)..controls(45.27,24.44)and(45.91,23.02)..(45.88,21.55)..controls(45.86,20.08)and(45.18,18.6)..(43.88,17.2)..controls(42.58,15.8)and(40.7,14.51)..(38.34,13.41) (38.57,29.04)..controls(37.81,27.31)and(36.79,25.45)..(35.54,23.52)..controls(34.3,21.6)and(32.85,19.64)..(31.25,17.71)..controls(28.73,14.67)and(25.9,11.81)..(23.03,9.37)..controls(20.14,6.93)and(17.29,4.99)..(14.75,3.75)..controls(12.21,2.51)and(10.06,2)..(8.49,2.26)..controls(6.93,2.53)and(6,3.56)..(5.79,5.27)..controls(5.59,6.98)and(6.11,9.31)..(7.31,12.04) (23.97,31.17)..controls(25.34,29.19)and(26.68,27)..(27.93,24.7)..controls(29.17,22.41)and(30.3,20.04)..(31.25,17.71)..controls(32.38,14.95)and(33.25,12.32)..(33.8,9.97)..controls(34.35,7.62)and(34.57,5.61)..(34.45,4.08) (7.54,27.66)..controls(8.37,25.69)and(9.6,23.55)..(11.15,21.36)..controls(12.71,19.18)and(14.56,16.99)..(16.6,14.93)..controls(18.63,12.87)and(20.82,10.98)..(23.03,9.37)..controls(25.14,7.83)and(27.23,6.57)..(29.18,5.67)..controls(31.14,4.76)and(32.92,4.22)..(34.45,4.08)..controls(36.04,3.94)and(37.31,4.23)..(38.19,4.94)..controls(39.06,5.65)and(39.53,6.76)..(39.55,8.21)..controls(39.58,9.67)and(39.17,11.44)..(38.34,13.41)}\FL{A}{22.36}{32.96}\FL{B}{34.74}{1.3}\FL{D}{33.65}{17.71}\FL{E}{6.37}{28.97}\FL{G}{4.76}{10.9}%
\FL{H}{21.34}{19.83}\FL{K}{48.77}{35.64}\FL{N}{38.36}{31.08}\FL{S}{40.9}{12.27}\FL{T}{24.88}{46.4}\FL{Z}{23.28}{6.98}}
\FD{416}{44.03}{54.48}{n}{\FN{(40.83,19.84)--(3.05,33.13) (38.43,30.96)--(9.34,3.96) (38.43,30.96)--(40.83,19.84) (3.05,33.13)--(9.34,3.96) (32.25,33.77)--(3.05,33.13) (32.25,33.77)--(9.34,3.96) (32.25,33.77)--(35.84,17.15) (28.67,50.39)..controls(29.74,49.17)and(30.9,47.5)..(32.08,45.47)..controls(33.26,43.45)and(34.44,41.11)..(35.53,38.62)..controls(36.62,36.12)and(37.61,33.51)..(38.43,30.96)..controls(39.11,28.83)and(39.67,26.78)..(40.08,24.88)..controls(40.49,22.99)and(40.74,21.28)..(40.83,19.84)..controls(40.93,18.1)and(40.79,16.77)..(40.42,15.93)..controls(40.05,15.1)and(39.45,14.78)..(38.66,14.99)..controls(37.87,15.2)and(36.91,15.93)..(35.84,17.15) (28.67,50.39)..controls(27.13,49.45)and(25.7,48.09)..(24.45,46.39)..controls(23.21,44.68)and(22.19,42.67)..(21.43,40.46)..controls(20.68,38.25)and(20.22,35.88)..(20.07,33.5)..controls(19.93,31.22)and(20.08,28.97)..(20.51,26.87)..controls(20.94,24.76)and(21.65,22.84)..(22.59,21.2)..controls(23.61,19.45)and(24.87,18.06)..(26.31,17.12)..controls(27.75,16.17)and(29.33,15.68)..(30.97,15.69)..controls(32.61,15.69)and(34.27,16.19)..(35.84,17.15) (20.07,33.5)..controls(21.29,31.62)and(22.84,29.76)..(24.62,28.04)..controls(26.39,26.32)and(28.36,24.78)..(30.4,23.5)..controls(32.22,22.37)and(34.06,21.46)..(35.85,20.84)..controls(37.63,20.21)and(39.31,19.87)..(40.83,19.84) (38.43,30.96)..controls(37.24,29.47)and(35.93,28.06)..(34.56,26.79)..controls(33.19,25.52)and(31.78,24.41)..(30.4,23.5)..controls(28.83,22.48)and(27.33,21.75)..(25.99,21.35)..controls(24.65,20.96)and(23.49,20.91)..(22.59,21.2)}\FL{A}{28.96}{53.18}\FL{B}{42.58}{19.84}\FL{D}{40.03}{31.67}\FL{E}{18.46}{35.29}\FL{G}{20.19}{21.2}%
\FL{H}{33.12}{36.43}\FL{K}{8.48}{1.3}\FL{O}{37.71}{17.98}\FL{T}{1.45}{33.84}\FL{Z}{30.65}{21.12}}
\FD{417}{47.75}{56.48}{n}{\FN{(44.42,15.33)--(2.85,52.75) (44.06,26.52)--(3.73,25.67) (44.06,26.52)--(44.42,15.33) (2.85,52.75)--(3.73,25.67) (33.09,3.96)--(2.85,52.75) (33.09,3.96)--(3.73,25.67) (33.09,3.96)--(32.08,35.03) (32.08,35.03)..controls(29.11,36.4)and(26.22,36.63)..(23.63,35.69)..controls(21.05,34.75)and(18.84,32.67)..(17.19,29.62)..controls(15.52,26.55)and(14.46,22.57)..(14.1,18.01) (32.08,35.03)..controls(33.84,37.71)and(35.61,39.23)..(37.26,39.47)..controls(38.9,39.71)and(40.37,38.66)..(41.55,36.41)..controls(42.73,34.17)and(43.59,30.78)..(44.06,26.52)..controls(44.43,23.2)and(44.55,19.41)..(44.42,15.33) (17.19,29.62)..controls(19.16,30.3)and(21.51,30.35)..(24.09,29.77)..controls(26.67,29.2)and(29.45,28.01)..(32.27,26.27)..controls(34.39,24.97)and(36.51,23.36)..(38.57,21.51)..controls(40.62,19.66)and(42.6,17.58)..(44.42,15.33) (44.06,26.52)..controls(40.32,27.09)and(36.3,27)..(32.27,26.27)..controls(28.95,25.67)and(25.68,24.65)..(22.58,23.24)..controls(19.49,21.83)and(16.62,20.06)..(14.1,18.01)}\FL{A}{34.09}{34.61}\FL{B}{46.3}{13.25}\FL{D}{45.81}{26.52}\FL{E}{15.14}{29.62}\FL{G}{12.22}{15.93}%
\FL{H}{33.95}{1.3}\FL{K}{2.02}{25.31}\FL{T}{1.45}{55.18}\FL{Z}{34.14}{28.36}}
\FD{419}{77.23}{48.95}{n}{\FN{(39.64,4.08)--(36.7,44.99) (39.64,4.08)--(12.29,26.54) (39.64,4.08)--(3.32,4.29) (38.1,35.12)--(71.81,34.93) (71.81,34.93)--(73.91,5.72) (38.1,35.12)--(73.91,5.72) (36.7,44.99)..controls(41.48,47.33)and(46.29,48.53)..(50.84,48.53)..controls(55.4,48.53)and(59.6,47.33)..(63.2,44.99)..controls(66.81,42.65)and(69.73,39.23)..(71.81,34.93)..controls(73.69,31.02)and(74.84,26.46)..(75.2,21.47)..controls(75.56,16.48)and(75.12,11.14)..(73.91,5.72) (36.7,44.99)..controls(32.05,43.64)and(27.53,41.32)..(23.35,38.16)..controls(19.17,35)and(15.42,31.06)..(12.29,26.54)..controls(9.99,23.22)and(8.06,19.63)..(6.54,15.87)..controls(5.03,12.1)and(3.94,8.21)..(3.32,4.29) (12.29,26.54)..controls(15.39,29.64)and(19.31,32.01)..(23.76,33.49)..controls(28.21,34.97)and(33.1,35.53)..(38.1,35.12)..controls(43.65,34.67)and(49.18,33.05)..(54.23,30.38)..controls(59.28,27.72)and(63.7,24.09)..(67.13,19.8)..controls(70.55,15.51)and(72.87,10.68)..(73.91,5.72) (71.81,34.93)..controls(67.91,37.58)and(62.8,38.98)..(56.93,39.02)..controls(51.06,39.05)and(44.6,37.71)..(38.1,35.12)..controls(33.23,33.18)and(28.43,30.57)..(23.94,27.42)..controls(19.45,24.26)and(15.34,20.62)..(11.82,16.67)..controls(8.3,12.72)and(5.42,8.53)..(3.32,4.29)}\FL{A}{35.83}{47.65}\FL{B}{75.78}{3.64}\FL{D}{73.41}{35.64}\FL{E}{10.69}{27.25}\FL{G}{1.45}{2.21}%
\FL{H}{39.93}{1.3}\FL{Z}{39.5}{37.55}}
\FD{421}{38.52}{31.57}{n}{\FN{(3.16,16.66)..controls(4.19,19.14)and(5.77,21.36)..(7.78,23.15)..controls(9.79,24.94)and(12.18,26.25)..(14.76,26.99)..controls(17.35,27.73)and(20.07,27.87)..(22.72,27.42)..controls(25.37,26.96)and(27.88,25.91)..(30.07,24.34)..controls(32.26,22.78)and(34.07,20.74)..(35.36,18.39) (3.16,16.66)..controls(6.24,18.88)and(9.71,20.5)..(13.4,21.42)..controls(17.08,22.34)and(20.91,22.54)..(24.67,22.03)..controls(28.43,21.51)and(32.06,20.27)..(35.36,18.39) (22.28,27.49)..controls(20.38,25.39)and(18.98,22.9)..(18.18,20.18)..controls(17.38,17.47)and(17.21,14.61)..(17.68,11.82)..controls(18.15,9.04)and(19.24,6.39)..(20.88,4.08) (30.45,24.07)..controls(28.31,22.61)and(26.44,20.79)..(24.94,18.69)..controls(23.43,16.59)and(22.3,14.24)..(21.61,11.75)..controls(20.92,9.26)and(20.67,6.66)..(20.88,4.08)}\FL{A}{22.57}{30.27}\FL{D}{32.32}{26.15}\FL{E}{17.55}{23.78}\FL{Z}{26.73}{23.48}\FL{B}{37.07}{18.02}%
\FL{G}{20.58}{1.3}\FL{H}{1.45}{16.29}}
\FD{433}{48.48}{49.69}{n}{\FN{(39.75,30.84)..controls(39.23,28.09)and(38,25.53)..(36.18,23.41)..controls(34.36,21.29)and(32.02,19.69)..(29.38,18.77)..controls(26.75,17.84)and(23.91,17.63)..(21.17,18.14)..controls(18.42,18.66)and(15.86,19.89)..(13.74,21.71)..controls(11.62,23.53)and(10.02,25.87)..(9.1,28.51)..controls(8.17,31.14)and(7.96,33.98)..(8.47,36.72)..controls(8.99,39.47)and(10.22,42.03)..(12.04,44.14)..controls(13.86,46.26)and(16.2,47.87)..(18.84,48.79)..controls(21.47,49.72)and(24.3,49.93)..(27.05,49.42)..controls(29.79,48.9)and(32.36,47.67)..(34.47,45.85)..controls(36.59,44.03)and(38.2,41.69)..(39.12,39.05)..controls(40.05,36.42)and(40.26,33.58)..(39.75,30.84) (24.78,30.56)..controls(27.23,31.92)and(29.99,32.61)..(32.79,32.57)..controls(35.59,32.52)and(38.33,31.73)..(40.73,30.29)..controls(43.14,28.85)and(45.12,26.8)..(46.48,24.35)..controls(47.83,21.91)and(48.53,19.14)..(48.48,16.34)..controls(48.43,13.54)and(47.65,10.8)..(46.21,8.4)..controls(44.77,6)and(42.72,4.02)..(40.27,2.66)..controls(37.82,1.3)and(35.05,0.61)..(32.25,0.65)..controls(29.45,0.7)and(26.71,1.48)..(24.31,2.92)..controls(21.91,4.37)and(19.93,6.41)..(18.57,8.86)..controls(17.21,11.31)and(16.52,14.08)..(16.57,16.88)..controls(16.61,19.68)and(17.4,22.42)..(18.84,24.82)..controls(20.28,27.22)and(22.33,29.2)..(24.78,30.56) (24.78,30.56)..controls(27.11,29.01)and(28.99,26.87)..(30.23,24.37)..controls(31.47,21.86)and(32.03,19.07)..(31.85,16.28)..controls(31.67,13.48)and(30.76,10.79)..(29.21,8.46)..controls(27.66,6.13)and(25.53,4.25)..(23.02,3)..controls(20.51,1.76)and(17.72,1.2)..(14.93,1.38)..controls(12.13,1.56)and(9.44,2.47)..(7.11,4.02)..controls(4.78,5.57)and(2.9,7.71)..(1.66,10.21)..controls(0.41,12.72)and(-0.15,15.51)..(0.03,18.31)..controls(0.21,21.1)and(1.12,23.8)..(2.67,26.12)..controls(4.22,28.45)and(6.36,30.33)..(8.87,31.58)..controls(11.37,32.82)and(14.16,33.38)..(16.96,33.2)..controls(19.75,33.02)and(22.45,32.11)..(24.78,30.56)}\FL{Z}{6.51}{32.16}\FL{A}{24.99}{32.6}\FL{B}{41.94}{31.81}\FL{D}{14.66}{18.64}\FL{E}{33.56}{18.95}%
\FL{G}{23.44}{1.3}}
\FD{437}{50.16}{50.54}{n}{\FN{(41.61,32.05)..controls(41.26,29.17)and(40.17,26.42)..(38.43,24.1)..controls(36.69,21.77)and(34.37,19.94)..(31.71,18.79)..controls(29.04,17.65)and(26.11,17.22)..(23.23,17.57)..controls(20.35,17.91)and(17.6,19)..(15.28,20.74)..controls(12.95,22.48)and(11.12,24.8)..(9.98,27.47)..controls(8.83,30.14)and(8.41,33.06)..(8.75,35.94)..controls(9.09,38.83)and(10.18,41.57)..(11.92,43.9)..controls(13.66,46.22)and(15.98,48.05)..(18.65,49.2)..controls(21.32,50.34)and(24.24,50.77)..(27.12,50.42)..controls(30.01,50.08)and(32.75,48.99)..(35.08,47.25)..controls(37.4,45.51)and(39.23,43.19)..(40.38,40.52)..controls(41.52,37.86)and(41.95,34.93)..(41.61,32.05) (25.22,3.34)..controls(22.72,4.81)and(20.65,6.92)..(19.23,9.45)..controls(17.8,11.98)and(17.07,14.84)..(17.09,17.74)..controls(17.12,20.64)and(17.92,23.48)..(19.39,25.98)..controls(20.87,28.48)and(22.98,30.55)..(25.5,31.97)..controls(28.03,33.4)and(30.89,34.13)..(33.79,34.1)..controls(36.69,34.07)and(39.54,33.28)..(42.03,31.8)..controls(44.53,30.33)and(46.6,28.22)..(48.02,25.69)..controls(49.45,23.17)and(50.18,20.31)..(50.16,17.41)..controls(50.13,14.5)and(49.33,11.66)..(47.86,9.16)..controls(46.38,6.66)and(44.27,4.6)..(41.75,3.17)..controls(39.22,1.75)and(36.36,1.01)..(33.46,1.04)..controls(30.56,1.07)and(27.71,1.86)..(25.22,3.34) (33,19.42)..controls(33.35,16.53)and(32.93,13.61)..(31.78,10.94)..controls(30.64,8.26)and(28.81,5.94)..(26.48,4.2)..controls(24.15,2.46)and(21.41,1.36)..(18.52,1.01)..controls(15.64,0.67)and(12.71,1.09)..(10.04,2.24)..controls(7.37,3.38)and(5.04,5.21)..(3.3,7.54)..controls(1.56,9.86)and(0.46,12.61)..(0.12,15.49)..controls(-0.23,18.38)and(0.19,21.31)..(1.34,23.98)..controls(2.48,26.65)and(4.31,28.98)..(6.64,30.72)..controls(8.97,32.46)and(11.71,33.56)..(14.6,33.9)..controls(17.48,34.25)and(20.41,33.82)..(23.08,32.68)..controls(25.75,31.53)and(28.08,29.71)..(29.82,27.38)..controls(31.56,25.05)and(32.66,22.31)..(33,19.42)}\FL{Z}{6.87}{32.89}\FL{A}{24.81}{33.73}\FL{D}{43.48}{32.88}\FL{G}{15.33}{18.66}\FL{B}{34.88}{18.59}%
\FL{E}{25.43}{1.3}}
\FD{441}{31.68}{30.74}{n}{\FN{(16.14,26.65)..controls(19.97,24.32)and(23.11,21.02)..(25.25,17.08)..controls(27.4,13.15)and(28.47,8.72)..(28.36,4.24) (16.14,26.65)..controls(12.16,24.23)and(8.89,20.8)..(6.64,16.72)..controls(4.39,12.64)and(3.25,8.04)..(3.32,3.38) (28.36,4.24)..controls(24.58,2.05)and(20.32,0.82)..(15.95,0.67)..controls(11.58,0.52)and(7.24,1.45)..(3.32,3.38)}\FL{A}{16.44}{29.44}\FL{G}{1.45}{1.3}\FL{B}{30.23}{2.16}}
\FD{442}{37.5}{34.01}{n}{\FN{(16.46,29.92)..controls(12.84,21.77)and(11.21,12.87)..(11.71,3.96) (16.46,29.92)..controls(20.87,22.11)and(23.37,13.35)..(23.74,4.38) (3.05,7.31)..controls(6.25,5.37)and(9.83,4.13)..(13.55,3.67)..controls(17.27,3.21)and(21.04,3.54)..(24.63,4.63)..controls(28.21,5.73)and(31.52,7.58)..(34.34,10.04)}\FL{A}{16.17}{32.71}\FL{G}{10.84}{1.3}\FL{D}{1.45}{6.6}\FL{E}{36.05}{9.68}\FL{B}{24.61}{1.72}}
\FD{443}{41.3}{33.73}{n}{\FN{(19.72,29.64)..controls(23.9,27.66)and(27.66,24.91)..(30.82,21.52)..controls(33.97,18.14)and(36.46,14.2)..(38.14,9.89) (19.72,29.64)..controls(15.83,27.45)and(12.39,24.56)..(9.55,21.11)..controls(6.72,17.66)and(4.55,13.72)..(3.16,9.48) (3.16,9.48)..controls(6.45,6.81)and(10.31,4.94)..(14.45,4.02)..controls(18.58,3.09)and(22.88,3.15)..(26.99,4.17)..controls(31.1,5.18)and(34.92,7.15)..(38.14,9.89)}\FL{A}{19.43}{32.43}\FL{G}{1.45}{9.12}\FL{B}{39.85}{9.53}\FL{D}{13.83}{1.3}\FL{E}{28.34}{1.63}}
\FD{446}{39.96}{40.46}{n}{\FN{(23.11,36.37)..controls(27.88,32.78)and(31.63,28.01)..(34,22.53)..controls(36.37,17.05)and(37.28,11.04)..(36.63,5.11) (36.63,5.11)..controls(33.03,3.43)and(29.16,2.41)..(25.2,2.11)..controls(21.24,1.8)and(17.25,2.22)..(13.44,3.33)..controls(9.62,4.45)and(6.04,6.24)..(2.87,8.63) (23.11,36.37)..controls(19.41,34.81)and(16.02,32.58)..(13.11,29.81)..controls(10.2,27.04)and(7.81,23.77)..(6.06,20.15)..controls(4.31,16.53)and(3.23,12.63)..(2.87,8.63) (2.87,8.63)..controls(5.1,14.2)and(8.75,19.09)..(13.47,22.81)..controls(18.18,26.52)and(23.79,28.94)..(29.73,29.8) (29.73,29.8)..controls(24.85,27.26)and(20.65,23.59)..(17.48,19.1)..controls(14.31,14.6)and(12.26,9.41)..(11.5,3.96) (2.87,8.63)--(12.14,7.33)}\FL{D}{23.4}{39.16}\FL{B}{38.51}{3.03}\FL{E}{1.45}{7.6}\FL{G}{10.63}{1.3}\FL{Z}{14.01}{6.5}%
\FL{A}{30.9}{31.1}}
\FD{447}{53.07}{46.38}{n}{\FN{(49.74,6.25)..controls(45.01,3.08)and(39.6,1.05)..(33.95,0.31)..controls(28.3,-0.43)and(22.55,0.15)..(17.16,2)..controls(11.77,3.85)and(6.87,6.92)..(2.87,10.98) (49.74,6.25)..controls(49.67,13.15)and(48.11,19.95)..(45.18,26.19)..controls(42.24,32.43)and(37.99,37.96)..(32.72,42.42) (49.74,6.25)..controls(47.24,13.01)and(43.28,19.13)..(38.15,24.18)..controls(33.01,29.23)and(26.83,33.09)..(20.03,35.48) (11.81,4.32)..controls(13.3,11.47)and(16.36,18.2)..(20.76,24.03)..controls(25.17,29.85)and(30.81,34.63)..(37.28,38.01) (2.87,10.98)..controls(5.09,18.16)and(8.94,24.73)..(14.12,30.19)..controls(19.3,35.64)and(25.66,39.82)..(32.72,42.42)}\FL{Z}{33.59}{45.08}\FL{H}{38.66}{39.54}\FL{D}{18.63}{37.9}\FL{A}{27.87}{33.84}\FL{E}{1.45}{9.95}%
\FL{G}{10.41}{1.9}\FL{B}{51.62}{4.17}}
\FD{448}{38.37}{36.92}{n}{\FN{(21.07,32.84)..controls(25.61,29.81)and(29.31,25.68)..(31.83,20.85)..controls(34.36,16.01)and(35.62,10.61)..(35.51,5.15) (21.07,32.84)..controls(17.99,28.62)and(15.49,24.02)..(13.63,19.14)..controls(11.76,14.26)and(10.56,9.16)..(10.06,3.96) (35.51,5.15)..controls(30.19,3.64)and(24.67,2.92)..(19.14,3.03)..controls(13.61,3.14)and(8.12,4.08)..(2.87,5.8) (2.87,5.8)..controls(3.12,9.6)and(4.04,13.32)..(5.59,16.79)..controls(7.13,20.27)and(9.27,23.45)..(11.91,26.18)..controls(14.55,28.92)and(17.65,31.17)..(21.07,32.84)}\FL{A}{21.36}{35.62}\FL{D}{1.45}{4.77}\FL{G}{9.19}{1.3}\FL{B}{36.92}{4.13}}
\FD{450}{63.4}{26.11}{n}{\FN{(3.2,13.12)..controls(8.67,9.09)and(14.94,6.26)..(21.58,4.81)..controls(28.23,3.37)and(35.1,3.35)..(41.76,4.75)..controls(48.41,6.15)and(54.7,8.94)..(60.2,12.93) (3.2,13.12)..controls(8.7,17.13)and(14.98,19.93)..(21.64,21.34)..controls(28.29,22.74)and(35.17,22.72)..(41.82,21.27)..controls(48.47,19.82)and(54.73,16.98)..(60.2,12.93) (37.39,22.02)..controls(38.69,16.13)and(38.83,10.03)..(37.81,4.08)}\FL{A}{37.68}{24.81}\FL{G}{1.45}{13.12}\FL{D}{61.95}{12.93}\FL{B}{38.1}{1.3}}
\FD{452}{52.88}{24.55}{n}{\FN{(3.2,11.73)..controls(7.44,15.51)and(12.55,18.2)..(18.07,19.55)..controls(23.59,20.9)and(29.36,20.88)..(34.87,19.48)..controls(40.38,18.09)and(45.47,15.37)..(49.68,11.55) (3.2,11.73)..controls(7.41,7.91)and(12.49,5.17)..(18,3.77)..controls(23.52,2.37)and(29.29,2.35)..(34.81,3.7)..controls(40.34,5.06)and(45.44,7.76)..(49.68,11.55) (28.66,20.47)..controls(26.05,18.3)and(23.76,15.79)..(21.83,13)..controls(19.91,10.21)and(18.38,7.17)..(17.28,3.96)}\FL{G}{28.95}{23.25}\FL{A}{51.43}{11.55}\FL{D}{1.45}{11.73}\FL{B}{16.41}{1.3}}
\FD{454}{54.42}{42.33}{n}{\FN{(3.32,5.48)..controls(6.88,11.69)and(11.46,17.25)..(16.87,21.93)..controls(22.28,26.61)and(28.44,30.34)..(35.09,32.96) (27.26,29.24)..controls(31.26,26.02)and(34.71,22.18)..(37.5,17.87)..controls(40.29,13.56)and(42.36,8.83)..(43.66,3.87) (51.09,7.97)..controls(47.39,13.88)and(42.64,19.07)..(37.08,23.27)..controls(31.51,27.47)and(25.22,30.62)..(18.52,32.57) (39.28,29.24)--(15.11,29.24) (3.32,5.48)..controls(8.26,2.84)and(13.64,1.11)..(19.19,0.39)..controls(24.75,-0.34)and(30.39,-0.04)..(35.84,1.25)..controls(41.29,2.55)and(46.46,4.82)..(51.09,7.97) (26.51,38.24)..controls(32.62,35.37)and(38.01,31.16)..(42.27,25.92)..controls(46.52,20.67)and(49.54,14.54)..(51.09,7.97) (3.32,5.48)..controls(4.53,12.32)and(7.23,18.8)..(11.24,24.47)..controls(15.25,30.13)and(20.47,34.83)..(26.51,38.24)}\FL{A}{26.22}{41.03}\FL{Z}{36.49}{35.39}\FL{E}{41.16}{31.32}\FL{E}{45.06}{1.44}\FL{D}{27.05}{31.28}%
\FL{G}{1.45}{3.4}\FL{B}{52.97}{5.89}}
\FD{463}{28.07}{45.83}{n}{\FN{(14.9,41.74)..controls(11.52,39.97)and(8.67,37.35)..(6.62,34.14)..controls(4.57,30.92)and(3.4,27.23)..(3.22,23.42)..controls(3.04,19.61)and(3.86,15.82)..(5.6,12.43)..controls(7.34,9.04)and(9.94,6.16)..(13.13,4.08) (14.9,41.74)..controls(18.11,39.68)and(20.73,36.81)..(22.48,33.41)..controls(24.23,30.02)and(25.06,26.22)..(24.88,22.4)..controls(24.71,18.59)and(23.53,14.89)..(21.46,11.67)..controls(19.4,8.45)and(16.53,5.84)..(13.13,4.08) (3.2,22.9)..controls(6.46,20.96)and(10.16,19.88)..(13.95,19.76)..controls(17.74,19.64)and(21.5,20.48)..(24.87,22.22) (24.87,22.22)..controls(23.29,20.25)and(21.38,18.58)..(19.22,17.27)..controls(17.06,15.96)and(14.69,15.04)..(12.22,14.55)..controls(9.74,14.07)and(7.2,14.01)..(4.71,14.4) (20.93,35.97)..controls(17.09,35.52)and(13.44,34.08)..(10.33,31.79)..controls(7.22,29.5)and(4.77,26.43)..(3.2,22.9)}\FL{A}{15.19}{44.53}\FL{Z}{22.1}{37.27}\FL{G}{1.45}{22.9}\FL{E}{3.11}{13.69}\FL{D}{12.84}{1.3}%
\FL{B}{26.62}{22.22}}
\FD{467}{66.39}{31.79}{n}{\FN{(18.18,27.83)..controls(24.26,28.03)and(30.32,27.12)..(36.07,25.13)..controls(41.82,23.15)and(47.16,20.13)..(51.82,16.23)..controls(56.48,12.32)and(60.38,7.6)..(63.34,2.29) (18.18,27.83)..controls(18.6,20.48)and(20.34,13.26)..(23.31,6.53) (44.28,21.44)..controls(39.09,15.55)and(32.72,10.81)..(25.59,7.52)..controls(18.46,4.23)and(10.72,2.46)..(2.87,2.33) (2.87,2.33)..controls(4.21,7.17)and(6.2,11.81)..(8.79,16.12)..controls(11.38,20.43)and(14.54,24.37)..(18.18,27.83) (63.34,2.29)..controls(57.04,0.53)and(50.46,-0.07)..(43.94,0.49)..controls(37.42,1.06)and(31.05,2.8)..(25.14,5.62)..controls(19.23,8.43)and(13.87,12.29)..(9.32,17)}\FL{A}{17.32}{30.49}\FL{B}{46.16}{23.52}\FL{Z}{7.73}{17.71}\FL{D}{23.1}{4.49}\FL{G}{1.45}{1.3}%
\FL{E}{64.94}{1.57}}
\FD{469}{49.75}{29.05}{n}{\FN{(46.7,4.38)..controls(39.67,2.87)and(32.4,2.96)..(25.41,4.63)..controls(18.42,6.31)and(11.9,9.53)..(6.32,14.06) (31.68,18.37)..controls(29.06,16.02)and(26.1,14.07)..(22.91,12.58)..controls(19.72,11.1)and(16.32,10.09)..(12.83,9.6) (14.15,25.08)..controls(20.65,23.89)and(26.86,21.45)..(32.44,17.9)..controls(38.02,14.35)and(42.86,9.76)..(46.7,4.38) (31.68,18.37)..controls(28.53,13.76)and(24.3,9.99)..(19.35,7.37)..controls(14.41,4.76)and(8.91,3.39)..(3.32,3.38) (14.15,25.08)..controls(12.48,20.1)and(12.03,14.79)..(12.83,9.6) (14.15,25.08)..controls(11.16,22.22)and(8.69,18.87)..(6.85,15.17)..controls(5.01,11.47)and(3.81,7.49)..(3.32,3.38)}\FL{A}{13.28}{27.75}\FL{B}{33.56}{20.45}\FL{Z}{4.72}{14.77}\FL{H}{10.96}{7.52}\FL{G}{1.45}{1.3}%
\FL{E}{48.3}{3.67}}
\FD{470}{45.73}{28.5}{n}{\FN{(42.53,14.51)..controls(40.37,11.31)and(37.47,8.69)..(34.07,6.85)..controls(30.68,5.01)and(26.9,4.02)..(23.04,3.96)..controls(19.18,3.89)and(15.37,4.75)..(11.91,6.47)..controls(8.46,8.19)and(5.47,10.72)..(3.2,13.84) (42.53,14.51)..controls(40.3,17.68)and(37.32,20.26)..(33.86,22.02)..controls(30.41,23.78)and(26.57,24.67)..(22.69,24.6)..controls(18.81,24.53)and(15,23.52)..(11.61,21.64)..controls(8.21,19.77)and(5.32,17.09)..(3.2,13.84) (20.11,4.08)..controls(18.71,7.29)and(17.98,10.75)..(17.98,14.24)..controls(17.97,17.74)and(18.68,21.2)..(20.07,24.41)}\FL{G}{19.78}{27.2}\FL{A}{44.28}{14.51}\FL{D}{1.45}{13.84}\FL{B}{19.82}{1.3}}
\FD{475}{32.17}{34.06}{n}{\FN{(28.84,6.92)..controls(28.75,11.33)and(27.71,15.67)..(25.8,19.65)..controls(23.9,23.62)and(21.16,27.15)..(17.78,29.98) (14.63,4.08)..controls(13.36,6.87)and(12.62,9.86)..(12.43,12.91)..controls(12.24,15.96)and(12.61,19.02)..(13.53,21.94)..controls(14.44,24.86)and(15.88,27.58)..(17.78,29.98) (28.84,6.92)..controls(26.15,5.5)and(23.23,4.58)..(20.22,4.19)..controls(17.2,3.8)and(14.14,3.95)..(11.18,4.64)..controls(8.22,5.33)and(5.4,6.54)..(2.87,8.21) (2.87,8.21)..controls(3.04,11.3)and(3.77,14.33)..(5.03,17.15)..controls(6.29,19.97)and(8.05,22.54)..(10.23,24.74)..controls(12.4,26.93)and(14.96,28.7)..(17.78,29.98) (22.97,24.4)..controls(20.17,21.84)and(17.96,18.69)..(16.52,15.18)..controls(15.08,11.67)and(14.43,7.88)..(14.63,4.08) (2.87,8.21)..controls(3.9,11.06)and(5.44,13.69)..(7.41,15.98)..controls(9.39,18.27)and(11.76,20.18)..(14.42,21.62)..controls(17.08,23.06)and(19.98,24)..(22.97,24.4)}\FL{D}{18.07}{32.76}\FL{B}{24.14}{25.7}\FL{A}{30.72}{4.84}\FL{E}{1.45}{7.19}\FL{G}{14.33}{1.3}}
\FD{477}{23.17}{45.61}{n}{\FN{(11.32,41.52)..controls(14.24,39.36)and(16.61,36.56)..(18.26,33.32)..controls(19.91,30.09)and(20.78,26.52)..(20.81,22.89)..controls(20.85,19.26)and(20.04,15.68)..(18.45,12.41)..controls(16.87,9.15)and(14.54,6.3)..(11.67,4.08) (11.32,41.52)..controls(8.46,39.3)and(6.15,36.45)..(4.57,33.19)..controls(2.99,29.92)and(2.18,26.34)..(2.22,22.72)..controls(2.25,19.09)and(3.12,15.53)..(4.76,12.29)..controls(6.4,9.06)and(8.76,6.25)..(11.67,4.08) (20.01,16.58)..controls(17.32,15.59)and(14.48,15.07)..(11.61,15.03)..controls(8.74,14.98)and(5.88,15.43)..(3.16,16.34)}\FL{A}{11.03}{44.31}\FL{G}{1.45}{15.97}\FL{B}{21.72}{16.22}\FL{D}{11.96}{1.3}}
\FD{479}{31.19}{30.37}{n}{\FN{(15.27,26.29)..controls(12.63,24.81)and(10.29,22.86)..(8.36,20.52)..controls(6.44,18.19)and(4.97,15.52)..(4.03,12.64)..controls(3.08,9.77)and(2.68,6.74)..(2.85,3.72) (15.27,26.29)..controls(17.9,24.84)and(20.25,22.92)..(22.18,20.62)..controls(24.12,18.32)and(25.61,15.68)..(26.58,12.84)..controls(27.55,9.99)and(27.99,6.99)..(27.86,3.99) (9.82,22.14)..controls(14.14,20.93)and(18.07,18.62)..(21.24,15.44)..controls(24.4,12.26)and(26.68,8.32)..(27.86,3.99) (2.85,3.72)..controls(3.56,6.64)and(4.77,9.41)..(6.43,11.91)..controls(8.09,14.4)and(10.18,16.59)..(12.6,18.37)..controls(15.02,20.14)and(17.73,21.48)..(20.61,22.32) (2.85,3.72)..controls(5.36,2.2)and(8.13,1.16)..(11.02,0.65)..controls(13.92,0.14)and(16.88,0.17)..(19.76,0.74)..controls(22.64,1.31)and(25.39,2.41)..(27.86,3.99) (15.27,26.29)..controls(14.86,23.74)and(14.88,21.14)..(15.33,18.6)..controls(15.78,16.06)and(16.65,13.62)..(17.9,11.36)}\FL{D}{14.98}{29.07}\FL{E}{8.45}{23.67}\FL{A}{13.18}{16.63}\FL{Z}{22.48}{24.4}\FL{G}{1.45}{1.3}%
\FL{B}{29.74}{1.91}\FL{H}{18.77}{8.7}}
\FD{481}{27.71}{51.06}{n}{\FN{(15.08,46.97)..controls(18.71,44.68)and(21.69,41.49)..(23.75,37.71)..controls(25.8,33.94)and(26.86,29.7)..(26.81,25.41)..controls(26.77,21.11)and(25.63,16.9)..(23.5,13.16)..controls(21.37,9.43)and(18.32,6.31)..(14.64,4.08) (15.08,46.97)..controls(11.41,44.75)and(8.36,41.62)..(6.24,37.89)..controls(4.11,34.16)and(2.97,29.95)..(2.93,25.65)..controls(2.88,21.36)and(3.94,17.12)..(5.98,13.35)..controls(8.03,9.57)and(11.01,6.39)..(14.64,4.08) (24.66,15.48)..controls(21.83,18.15)and(18.41,20.13)..(14.68,21.26)..controls(10.95,22.38)and(7,22.62)..(3.16,21.95)}\FL{A}{15.37}{49.76}\FL{G}{1.45}{21.58}\FL{B}{26.26}{14.77}\FL{D}{14.93}{1.3}}
\FD{483}{19.98}{44.8}{n}{\FN{(10.76,40.71)..controls(13.14,38.27)and(15.01,35.39)..(16.26,32.22)..controls(17.52,29.05)and(18.13,25.66)..(18.07,22.25)..controls(18,18.85)and(17.26,15.48)..(15.88,12.37)..controls(14.51,9.25)and(12.53,6.43)..(10.06,4.08) (10.76,40.71)..controls(8.19,38.43)and(6.12,35.64)..(4.68,32.51)..controls(3.24,29.38)and(2.46,25.99)..(2.39,22.55)..controls(2.33,19.11)and(2.97,15.7)..(4.29,12.52)..controls(5.61,9.34)and(7.58,6.47)..(10.06,4.08) (16.93,15.17)..controls(14.71,14.55)and(12.42,14.25)..(10.12,14.27)..controls(7.81,14.3)and(5.53,14.65)..(3.32,15.31)}\FL{A}{11.05}{43.5}\FL{G}{1.45}{14.48}\FL{B}{18.53}{14.46}\FL{D}{9.77}{1.3}}
\FD{485}{33.13}{30.65}{n}{\FN{(16.16,26.57)..controls(18.87,25.1)and(21.3,23.16)..(23.33,20.84)..controls(25.36,18.52)and(26.97,15.86)..(28.08,12.98)..controls(29.18,10.1)and(29.77,7.05)..(29.81,3.97) (16.16,26.57)..controls(12.19,24.17)and(8.91,20.77)..(6.65,16.71)..controls(4.4,12.65)and(3.25,8.07)..(3.32,3.42) (29.81,3.97)..controls(27.19,2.31)and(24.29,1.14)..(21.25,0.52)..controls(18.21,-0.1)and(15.08,-0.17)..(12.02,0.33)..controls(8.96,0.83)and(6.01,1.87)..(3.32,3.42)}\FL{A}{15.87}{29.35}\FL{G}{1.45}{1.34}\FL{B}{31.68}{1.89}}
\FD{488}{19.89}{45.7}{n}{\FN{(10.04,41.61)..controls(12.57,39.18)and(14.58,36.26)..(15.95,33.03)..controls(17.32,29.8)and(18.02,26.32)..(18,22.81)..controls(17.98,19.3)and(17.25,15.83)..(15.85,12.61)..controls(14.45,9.39)and(12.41,6.49)..(9.86,4.08) (10.04,41.61)..controls(7.47,39.21)and(5.42,36.32)..(4.02,33.1)..controls(2.61,29.88)and(1.88,26.4)..(1.86,22.89)..controls(1.84,19.37)and(2.54,15.89)..(3.92,12.66)..controls(5.3,9.43)and(7.32,6.51)..(9.86,4.08) (16.84,30.61)..controls(14.62,31.4)and(12.29,31.8)..(9.93,31.78)..controls(7.58,31.77)and(5.25,31.33)..(3.05,30.51)}\FL{A}{10.33}{44.4}\FL{D}{9.57}{1.3}\FL{G}{1.45}{31.22}\FL{B}{18.44}{31.32}}
\FD{506}{47.82}{45.86}{n}{\FN{(44.5,39.4)--(16.37,4.08) (12.35,41.89)--(3.16,24.66) (12.35,41.89)--(25.78,15.9) (12.35,41.89)--(39.04,32.55) (3.16,24.66)--(39.04,32.55) (3.16,24.66)--(25.78,15.9)}\FL{G}{11.49}{44.56}\FL{Z}{40.64}{31.84}\FL{D}{1.45}{24.3}\FL{E}{26.95}{14.6}\FL{A}{46.37}{41.48}%
\FL{B}{16.08}{1.3}}
\FD{508}{48.25}{46.33}{n}{\FN{(44.92,37.97)--(17.04,3.96) (15.19,42.36)--(3.16,22.18) (15.19,42.36)--(40.72,32.84) (15.19,42.36)--(33.33,23.83) (15.19,42.36)--(25.93,14.81) (3.16,22.18)--(40.72,32.84) (3.16,22.18)--(33.33,23.83) (3.16,22.18)--(25.93,14.81)}\FL{G}{14.33}{45.03}\FL{Z}{42.59}{32.01}\FL{D}{1.45}{21.82}\FL{H}{27.11}{13.51}\FL{A}{46.8}{40.05}%
\FL{B}{16.17}{1.3}\FL{E}{34.74}{22.8}}
\FD{511}{52.18}{39.34}{n}{\FN{(3.16,17.71)--(34.17,4.08) (34.17,4.08)--(25.68,24.46) (34.17,4.08)--(49.02,19.25) (34.17,4.08)--(37.85,32.14) (24.86,35.26)--(21.5,9.65) (24.86,35.26)--(28.76,17.06) (28.76,17.06)--(21.5,9.65) (37.85,32.14)--(42.12,12.2) (3.16,17.71)..controls(3.63,21.31)and(4.86,24.53)..(6.79,27.21)..controls(8.71,29.9)and(11.29,31.98)..(14.39,33.36)..controls(17.49,34.74)and(21.04,35.38)..(24.86,35.26)..controls(26.74,35.19)and(28.66,34.95)..(30.61,34.52)..controls(33.02,33.99)and(35.44,33.19)..(37.85,32.14) (3.16,17.71)..controls(5.34,19.93)and(8.48,21.69)..(12.37,22.85)..controls(16.26,24.02)and(20.8,24.57)..(25.68,24.46)..controls(28.8,24.39)and(32.01,24.05)..(35.23,23.46)..controls(40.01,22.58)and(44.7,21.14)..(49.02,19.25) (37.85,32.14)..controls(40.42,32.17)and(42.79,31)..(44.74,28.75)..controls(46.69,26.49)and(48.16,23.23)..(49.02,19.25) (24.86,35.26)..controls(24.37,35.36)and(24.19,34.44)..(24.33,32.57)..controls(24.47,30.71)and(24.93,27.93)..(25.68,24.46) (30.61,34.52)..controls(31.22,34.92)and(31.96,34.12)..(32.76,32.2)..controls(33.57,30.27)and(34.41,27.27)..(35.23,23.46)}\FL{A}{1.45}{17.35}\FL{B}{21.48}{26.33}\FL{D}{50.73}{18.88}\FL{E}{38.71}{34.8}\FL{G}{24.57}{38.04}%
\FL{H}{20.1}{7.23}\FL{K}{26.41}{17.56}\FL{L}{30.91}{37.3}\FL{M}{34.69}{21.8}\FL{T}{43.99}{10.12}\FL{Z}{34.46}{1.3}}
\FD{512}{44.9}{47.23}{n}{\FN{(3.05,19.27)--(32.8,4.08) (32.8,4.08)--(16.66,40.89) (32.8,4.08)--(38.26,40.13) (32.8,4.08)--(41.73,24.63) (27.41,29.26)--(19.43,10.91) (27.41,29.26)--(22.09,28.5) (22.09,28.5)--(19.43,10.91) (41.73,24.63)--(35.78,23.78) (3.05,19.27)..controls(3.8,24.26)and(5.4,28.75)..(7.75,32.47)..controls(10.09,36.19)and(13.12,39.06)..(16.66,40.89)..controls(19.15,42.18)and(21.86,42.94)..(24.69,43.14)..controls(29.11,43.46)and(33.75,42.44)..(38.26,40.13) (3.05,19.27)..controls(4.15,21.8)and(5.91,23.96)..(8.26,25.65)..controls(10.6,27.34)and(13.48,28.52)..(16.76,29.14)..controls(20.03,29.75)and(23.64,29.8)..(27.41,29.26)..controls(29.51,28.97)and(31.65,28.49)..(33.79,27.84)..controls(36.48,27.03)and(39.15,25.95)..(41.73,24.63) (38.26,40.13)..controls(39.44,40.3)and(40.38,38.97)..(40.99,36.26)..controls(41.59,33.56)and(41.85,29.56)..(41.73,24.63) (16.66,40.89)..controls(17.67,41.03)and(19.14,40.07)..(21,38.07)..controls(22.85,36.06)and(25.03,33.06)..(27.41,29.26) (33.79,27.84)..controls(32.09,32.74)and(30.38,36.68)..(28.8,39.34)..controls(27.22,42)and(25.81,43.3)..(24.69,43.14)}\FL{A}{1.45}{18.56}\FL{B}{15.26}{43.31}\FL{D}{39.13}{42.79}\FL{E}{43.45}{24.27}\FL{G}{28.43}{31.04}%
\FL{H}{18.03}{8.49}\FL{K}{19.9}{27.53}\FL{L}{33.61}{26.1}\FL{M}{24.4}{45.93}\FL{T}{37.73}{22.37}\FL{Z}{33.09}{1.3}}
\FD{513}{69.81}{43.65}{n}{\FN{(3.32,3.38)--(66.76,8.24) (35.04,5.81)--(32.6,39.57) (35.04,5.81)--(28.4,24.02) (28.4,24.02)--(34.01,20.08) (35.04,5.81)--(47.67,36.81) (35.45,24.11)--(40.93,20.27) (35.45,24.11)--(41.94,6.34) (40.93,20.27)--(41.94,6.34) (66.76,8.24)..controls(66.47,12.33)and(65.48,16.32)..(63.84,20.04)..controls(62.2,23.75)and(59.95,27.13)..(57.19,29.99)..controls(54.42,32.86)and(51.2,35.17)..(47.67,36.81)..controls(42.92,39.02)and(37.75,39.96)..(32.6,39.57)..controls(27.03,39.14)and(21.67,37.16)..(17.06,33.83)..controls(12.46,30.5)and(8.76,25.93)..(6.35,20.59)..controls(3.94,15.24)and(2.89,9.31)..(3.32,3.38) (66.76,8.24)..controls(65.76,10.99)and(63.69,13.62)..(60.7,15.93)..controls(57.72,18.24)and(53.89,20.18)..(49.52,21.6)..controls(45.15,23.01)and(40.34,23.87)..(35.45,24.11)..controls(33.08,24.23)and(30.72,24.2)..(28.4,24.02)..controls(24.23,23.7)and(20.28,22.91)..(16.76,21.7)..controls(13.25,20.49)and(10.24,18.88)..(7.91,16.97)..controls(5.59,15.05)and(3.98,12.87)..(3.19,10.53)..controls(2.41,8.2)and(2.45,5.77)..(3.32,3.38) (32.6,39.57)..controls(31.81,40.12)and(31.1,39.85)..(30.48,38.79)..controls(29.87,37.73)and(29.37,35.88)..(29.01,33.35)..controls(28.66,30.82)and(28.45,27.66)..(28.4,24.02) (47.67,36.81)..controls(46.92,37.34)and(45.9,37.18)..(44.66,36.34)..controls(43.41,35.51)and(41.97,34.01)..(40.4,31.92)..controls(38.83,29.83)and(37.15,27.18)..(35.45,24.11)}\FL{A}{68.36}{7.53}\FL{B}{49.07}{39.23}\FL{D}{32.89}{42.35}\FL{E}{26.13}{25.67}\FL{G}{39.01}{25.7}%
\FL{H}{42.23}{3.56}\FL{K}{42.98}{20.27}\FL{T}{32.14}{19.24}\FL{Z}{35.34}{3.03}\FL{A}{1.45}{1.3}}
\FD{514}{43.64}{41.85}{n}{\FN{(16.68,4.08)--(19.61,37.35) (16.68,4.08)--(40.32,38.47) (16.68,4.08)--(37.03,16.3) (37.03,16.3)--(32.85,27.6) (16.68,4.08)--(3.31,24) (2.62,29.32)--(18.64,26.32) (2.62,29.32)--(6.15,19.77) (6.15,19.77)--(18.64,26.32) (3.31,24)..controls(5.82,26.88)and(8.49,29.49)..(11.25,31.74)..controls(14,34)and(16.82,35.89)..(19.61,37.35)..controls(23.64,39.47)and(27.56,40.66)..(31.12,40.85)..controls(34.68,41.05)and(37.81,40.24)..(40.32,38.47) (2.62,29.32)..controls(4.95,32.41)and(7.66,34.73)..(10.59,36.11)..controls(13.51,37.5)and(16.59,37.92)..(19.61,37.35)..controls(22.19,36.87)and(24.69,35.67)..(26.99,33.82)..controls(29.28,31.96)and(31.34,29.48)..(33.05,26.49)..controls(34.77,23.5)and(36.11,20.05)..(37.03,16.3) (2.62,29.32)..controls(2.21,29.33)and(2.06,28.87)..(2.17,27.96)..controls(2.29,27.06)and(2.67,25.72)..(3.31,24) (40.32,38.47)..controls(41.1,36.35)and(41.22,33.29)..(40.65,29.48)..controls(40.08,25.66)and(38.85,21.18)..(37.03,16.3)}\FL{A}{19.42}{39.09}\FL{B}{1.6}{23.64}\FL{D}{42.19}{40.55}\FL{E}{38.9}{14.22}\FL{G}{1.45}{30.62}%
\FL{H}{16.76}{28.4}\FL{K}{4.55}{19.06}\FL{T}{34.86}{27.18}\FL{Z}{16.39}{1.3}}
\FD{518}{44.26}{43.39}{n}{\FN{(23.97,4.08)--(8.71,34.5) (23.97,4.08)--(19.25,36.01) (23.97,4.08)--(40.93,40.01) (40.27,9.76)--(35.98,29.52) (40.27,9.76)--(22.11,16.67) (35.98,29.52)--(22.11,16.67) (3.32,9.32)--(11.43,29.08) (3.32,9.32)--(20.8,25.52) (11.43,29.08)--(20.8,25.52) (8.71,34.5)..controls(10.09,35.76)and(11.7,36.53)..(13.49,36.79)..controls(15.28,37.05)and(17.22,36.79)..(19.25,36.01)..controls(21.82,35.04)and(24.48,33.26)..(27.09,30.78)..controls(29.7,28.31)and(32.2,25.18)..(34.47,21.57)..controls(36.73,17.97)and(38.7,13.95)..(40.27,9.76) (40.93,40.01)..controls(38.13,42.37)and(34.69,43.24)..(30.91,42.54)..controls(27.13,41.84)and(23.12,39.6)..(19.25,36.01)..controls(15.96,32.96)and(12.84,29.01)..(10.1,24.41)..controls(7.35,19.81)and(5.05,14.67)..(3.32,9.32) (8.71,34.5)..controls(7.27,30.99)and(6.07,27.03)..(5.16,22.76)..controls(4.25,18.49)and(3.63,13.96)..(3.32,9.32) (40.93,40.01)..controls(41.73,36.34)and(42.08,31.78)..(41.97,26.59)..controls(41.86,21.4)and(41.28,15.68)..(40.27,9.76)}\FL{A}{18.62}{37.96}\FL{B}{42.81}{42.09}\FL{D}{6.84}{36.58}\FL{E}{1.45}{7.24}\FL{G}{41.67}{7.33}%
\FL{H}{20.45}{15.46}\FL{K}{38.03}{29.52}\FL{L}{22.46}{26.72}\FL{T}{9.38}{29.08}\FL{Z}{24.26}{1.3}}
\FD{520}{46.86}{37.45}{n}{\FN{(3.16,14.31)--(29.09,4.08) (29.09,4.08)--(20.25,31.26) (29.09,4.08)--(43.66,19.48) (39.71,33.73)--(25.68,5.43) (39.71,33.73)--(40.09,15.7) (40.09,15.7)--(25.68,5.43) (28.49,21.27)--(13.18,10.36) (28.49,21.27)--(21.55,27.26) (21.55,27.26)--(13.18,10.36) (3.16,14.31)..controls(6.12,16.42)and(9.93,18.14)..(14.32,19.34)..controls(18.71,20.55)and(23.56,21.21)..(28.49,21.27)..controls(33.75,21.34)and(38.96,20.72)..(43.66,19.48) (3.16,14.31)..controls(4.98,17.97)and(7.42,21.35)..(10.34,24.25)..controls(13.27,27.16)and(16.64,29.54)..(20.25,31.26)..controls(23.41,32.77)and(26.72,33.76)..(30.03,34.18)..controls(33.34,34.6)and(36.61,34.44)..(39.71,33.73) (28.49,21.27)..controls(27.03,23.47)and(25.58,25.45)..(24.19,27.13)..controls(22.79,28.82)and(21.47,30.21)..(20.25,31.26) (39.71,33.73)..controls(40.9,32.46)and(41.86,30.56)..(42.54,28.13)..controls(43.21,25.69)and(43.59,22.76)..(43.66,19.48)}\FL{A}{1.45}{13.94}\FL{B}{18.85}{33.69}\FL{D}{45.41}{19.48}\FL{E}{41.11}{36.15}\FL{G}{29.51}{23.05}%
\FL{H}{11.78}{7.93}\FL{K}{19.55}{27.68}\FL{L}{24.82}{2.76}\FL{T}{41.5}{14.67}\FL{Z}{29.38}{1.3}}
\FD{524}{48.62}{44.76}{n}{\FN{(3.16,24.51)--(32.68,4.08) (8.47,20.83)--(23.62,38.43) (8.47,20.83)--(24.04,29.19) (24.04,29.19)--(16.3,29.93) (32.68,4.08)--(13.89,33.73) (20.52,12.5)--(44.65,40.52) (20.52,12.5)--(45.31,25.81) (45.31,25.81)--(32.99,26.98) (32.68,4.08)--(33.17,40.68) (3.16,24.51)..controls(6.22,28.06)and(9.85,31.18)..(13.89,33.73)..controls(16.96,35.66)and(20.23,37.24)..(23.62,38.43)..controls(26.75,39.53)and(29.96,40.28)..(33.17,40.68)..controls(37.07,41.16)and(40.94,41.11)..(44.65,40.52) (3.16,24.51)..controls(5.93,25.99)and(9.14,27.15)..(12.68,27.95)..controls(16.22,28.74)and(20.05,29.16)..(24.04,29.19)..controls(27.55,29.22)and(31.16,28.94)..(34.75,28.37)..controls(38.34,27.8)and(41.9,26.94)..(45.31,25.81) (24.04,29.19)..controls(20.1,31.91)and(16.6,33.47)..(13.89,33.73) (24.04,29.19)..controls(25.47,31.86)and(26.18,34.12)..(26.11,35.74)..controls(26.04,37.35)and(25.18,38.28)..(23.62,38.43) (45.31,25.81)..controls(43.89,30.22)and(42.06,33.85)..(39.96,36.43)..controls(37.86,39)and(35.54,40.45)..(33.17,40.68) (45.31,25.81)..controls(47.59,30.06)and(48.72,33.65)..(48.61,36.23)..controls(48.49,38.81)and(47.13,40.29)..(44.65,40.52)}\FL{A}{1.45}{24.14}\FL{B}{12.02}{35.81}\FL{D}{33.47}{43.46}\FL{E}{46.91}{25.1}\FL{G}{23.17}{31.85}%
\FL{H}{6.6}{18.75}\FL{K}{13.9}{29.93}\FL{L}{19.12}{10.07}\FL{M}{45.51}{43.18}\FL{N}{22.76}{41.09}\FL{T}{34.86}{24.9}%
\FL{Z}{32.97}{1.3}}
\FD{527}{67.25}{50.79}{n}{\FN{(48.96,13.14)--(64.4,47.06) (27.55,3.96)--(64.4,47.06) (48.96,13.14)--(3.16,26.03) (27.55,3.96)--(3.16,26.03) (64.4,47.06)--(3.16,26.03) (54.19,24.64)--(33.44,17.51) (15.99,14.42)..controls(19.75,18.45)and(23.8,22.14)..(27.89,25.24)..controls(33.05,29.16)and(38.1,32.02)..(42.54,33.55)..controls(46.97,35.07)and(50.64,35.2)..(53.17,33.93) (15.99,14.42)..controls(18.65,15.46)and(21.54,16.26)..(24.52,16.79)..controls(27.5,17.31)and(30.52,17.56)..(33.44,17.51)..controls(36.66,17.45)and(39.69,17.03)..(42.36,16.28)..controls(45.02,15.53)and(47.27,14.46)..(48.96,13.14) (27.89,25.24)..controls(28.89,24.55)and(29.87,23.52)..(30.81,22.21)..controls(31.76,20.9)and(32.64,19.31)..(33.44,17.51) (53.17,33.93)..controls(54.16,33.23)and(54.76,32.07)..(54.93,30.49)..controls(55.11,28.92)and(54.86,26.94)..(54.19,24.64)..controls(53.24,21.33)and(51.46,17.4)..(48.96,13.14)}\FL{A}{14.58}{13.39}\FL{B}{26.02}{27.32}\FL{D}{55.57}{33.93}\FL{E}{50.36}{10.71}\FL{G}{33.19}{15.12}%
\FL{H}{56.2}{24.21}\FL{K}{1.45}{26.39}\FL{T}{65.8}{49.49}\FL{Z}{26.69}{1.3}}
\FD{528}{51.28}{45.64}{n}{\FN{(10.14,32.61)--(11.55,5.57) (10.14,32.61)--(44.64,18.69) (35.09,3.96)--(3.2,24.52) (35.09,3.96)--(21.67,39.2) (10.82,19.61)--(26.73,25.92) (11.55,5.57)--(44.64,18.69) (10.14,32.61)..controls(10.72,35.71)and(12.04,37.9)..(14.03,39.03)..controls(16.02,40.17)and(18.62,40.22)..(21.67,39.2)..controls(25.07,38.05)and(28.92,35.6)..(32.92,32.03)..controls(36.91,28.47)and(40.93,23.89)..(44.64,18.69) (3.2,24.52)..controls(5.58,27.67)and(8.37,30.53)..(11.5,33.02)..controls(14.62,35.5)and(18.05,37.58)..(21.67,39.2)..controls(25.89,41.08)and(30.33,42.3)..(34.8,42.82)..controls(39.27,43.34)and(43.72,43.16)..(47.96,42.26) (10.14,32.61)..controls(7.91,32.28)and(6.16,31.41)..(4.98,30.03)..controls(3.8,28.65)and(3.19,26.79)..(3.2,24.52)..controls(3.21,22.03)and(3.94,19.09)..(5.37,15.85)..controls(6.8,12.61)and(8.89,9.13)..(11.55,5.57) (47.96,42.26)..controls(47.96,39.77)and(47.68,36.43)..(47.11,32.4)..controls(46.54,28.37)and(45.7,23.72)..(44.64,18.69)}\FL{A}{21.49}{40.94}\FL{B}{49.83}{44.34}\FL{D}{1.45}{24.52}\FL{E}{8.54}{34.39}\FL{G}{46.24}{17.98}%
\FL{H}{10.69}{2.91}\FL{K}{28.39}{27.12}\FL{T}{8.95}{18.77}\FL{Z}{35.96}{1.3}}
\FD{531}{51.17}{54.64}{n}{\FN{(13.74,3.96)--(19.25,49.25) (13.74,3.96)--(25.46,26.69) (13.74,3.96)--(41.95,49.17) (13.74,3.96)--(48.12,22.6) (26.63,46.66)--(34.14,36.66) (26.63,46.66)--(23.81,23.5) (34.14,36.66)--(31.32,13.5) (31.32,13.5)--(23.81,23.5) (41.95,49.17)--(38.05,17.14) (2.87,18.44)..controls(6.53,20.43)and(10.35,22.15)..(14.19,23.55)..controls(18.03,24.96)and(21.83,26.01)..(25.46,26.69)..controls(30.79,27.69)and(35.62,27.83)..(39.55,27.12)..controls(43.49,26.41)and(46.42,24.87)..(48.12,22.6) (2.87,18.44)..controls(6.68,24.55)and(10.75,30.21)..(14.84,35.06)..controls(18.92,39.91)and(22.94,43.85)..(26.63,46.66)..controls(30.12,49.3)and(33.26,50.88)..(35.88,51.31)..controls(38.5,51.74)and(40.56,51.01)..(41.95,49.17) (19.25,49.25)..controls(23.77,51.7)and(28.09,52.95)..(31.99,52.94)..controls(35.88,52.92)and(39.27,51.64)..(41.95,49.17)..controls(44.63,46.69)and(46.56,43.07)..(47.62,38.52)..controls(48.67,33.96)and(48.85,28.55)..(48.12,22.6) (19.25,49.25)..controls(21.28,53.19)and(23.03,55.02)..(24.33,54.57)..controls(25.62,54.11)and(26.41,51.39)..(26.63,46.66)..controls(26.75,44.21)and(26.7,41.26)..(26.51,37.89)..controls(26.31,34.52)and(25.96,30.75)..(25.46,26.69)}\FL{A}{1.45}{17.41}\FL{B}{22.31}{28.98}\FL{D}{49.72}{21.89}\FL{E}{43.82}{51.25}\FL{G}{24.76}{47.49}%
\FL{H}{36.15}{36.23}\FL{L}{39.45}{14.72}\FL{N}{32.72}{11.07}\FL{S}{21.81}{23.92}\FL{T}{17.84}{50.28}\FL{Z}{12.87}{1.3}}
\FD{535}{67.09}{42.58}{n}{\FN{(29.42,4.08)--(3.16,16.36) (29.42,4.08)--(30.26,25.24) (29.42,4.08)--(48.34,38.62) (29.42,4.08)--(63.89,22.65) (26.94,38.4)--(43.88,30.48) (43.88,30.48)--(47.05,13.58) (30.11,21.49)--(47.05,13.58) (26.94,38.4)--(30.11,21.49) (48.34,38.62)--(52.49,16.5) (26.94,38.4)--(12.48,12) (3.16,16.36)..controls(5.92,21.39)and(9.47,25.97)..(13.58,29.77)..controls(17.68,33.58)and(22.24,36.52)..(26.94,38.4)..controls(30.72,39.91)and(34.52,40.7)..(38.17,40.74)..controls(41.82,40.78)and(45.26,40.06)..(48.34,38.62) (3.16,16.36)..controls(7.02,18.44)and(11.35,20.27)..(15.96,21.78)..controls(20.57,23.3)and(25.41,24.46)..(30.26,25.24)..controls(36.79,26.28)and(43.21,26.59)..(49.03,26.14)..controls(54.85,25.69)and(59.93,24.5)..(63.89,22.65) (48.34,38.62)..controls(52.45,37.76)and(55.96,35.9)..(58.64,33.15)..controls(61.32,30.39)and(63.11,26.82)..(63.89,22.65) (26.94,38.4)..controls(27.45,37.14)and(28,35.36)..(28.56,33.13)..controls(29.12,30.9)and(29.7,28.24)..(30.26,25.24)}\FL{A}{1.45}{16}\FL{B}{27.24}{26.58}\FL{D}{65.64}{22.65}\FL{E}{49.2}{41.28}\FL{G}{26.08}{41.06}%
\FL{H}{45.93}{30.48}\FL{L}{53.86}{14.98}\FL{N}{48.45}{11.15}\FL{S}{28.06}{21.49}\FL{T}{11.08}{9.58}\FL{Z}{29.13}{1.3}}
\FD{538}{72.33}{63.78}{n}{\FN{(30.96,4.08)--(45.91,59.59) (30.96,4.08)--(69.28,48.27) (12.41,46.25)--(37.37,27.9) (25.28,60.06)--(42.6,47.32) (37.37,27.9)--(43.56,18.61) (42.6,47.32)--(53.82,30.45) (61.61,55.85)--(37.37,27.9) (52.91,59.2)--(42.6,47.32) (3.32,24.4)..controls(5.54,32.64)and(8.65,40.1)..(12.41,46.25)..controls(16.23,52.48)and(20.63,57.2)..(25.28,60.06)..controls(28.77,62.21)and(32.36,63.26)..(35.87,63.18)..controls(39.39,63.11)and(42.78,61.89)..(45.91,59.59) (3.32,24.4)..controls(7.79,29.55)and(12.79,34.25)..(18.1,38.28)..controls(24.35,43.04)and(30.91,46.78)..(37.35,49.26)..controls(43.7,51.7)and(49.8,52.87)..(55.29,52.7)..controls(60.77,52.53)and(65.53,51.02)..(69.28,48.27) (45.91,59.59)..controls(48.33,59.74)and(50.67,59.61)..(52.91,59.2)..controls(56.06,58.63)and(58.98,57.5)..(61.61,55.85)..controls(64.61,53.97)and(67.19,51.41)..(69.28,48.27) (25.28,60.06)..controls(27.25,59.49)and(29.29,58.27)..(31.33,56.45)..controls(33.37,54.63)and(35.39,52.21)..(37.35,49.26) (12.41,46.25)..controls(14.09,44.11)and(16.01,41.43)..(18.1,38.28) (12.41,46.25)..controls(18.37,50.78)and(24.6,54.34)..(30.73,56.73)..controls(36.86,59.11)and(42.77,60.26)..(48.08,60.11)..controls(53.39,59.96)and(57.99,58.51)..(61.61,55.85) (25.28,60.06)..controls(30.77,62.17)and(36.05,63.18)..(40.8,63.04)..controls(45.55,62.89)and(49.67,61.58)..(52.91,59.2)}\FL{A}{1.45}{22.32}\FL{B}{15.36}{38.87}\FL{D}{70.88}{48.98}\FL{E}{47.51}{57.81}\FL{G}{10.82}{46.96}%
\FL{H}{23.88}{62.48}\FL{K}{53.93}{62.34}\FL{L}{63.48}{57.93}\FL{M}{35.18}{26.93}\FL{N}{38.55}{47.18}\FL{O}{44.73}{17.31}%
\FL{S}{55.24}{29.42}\FL{T}{45}{47.32}\FL{Z}{30.67}{1.3}}
\FD{542}{52.6}{33.65}{n}{\FN{(3.32,3.38)..controls(4.63,9.26)and(7.37,14.73)..(11.29,19.3)..controls(15.22,23.86)and(20.22,27.39)..(25.84,29.56) (3.32,3.38)..controls(7.15,8.83)and(12.06,13.43)..(17.74,16.91)..controls(23.42,20.39)and(29.75,22.67)..(36.34,23.6) (25.84,29.56)..controls(31.47,27.45)and(36.54,24.05)..(40.61,19.62)..controls(44.68,15.18)and(47.65,9.86)..(49.28,4.06) (15.43,23.4)..controls(22.09,22.64)and(28.52,20.53)..(34.34,17.21)..controls(40.16,13.88)and(45.24,9.41)..(49.28,4.06)}\FL{A}{1.45}{1.3}\FL{B}{13.56}{25.48}\FL{D}{25.54}{32.35}\FL{G}{25.84}{23.01}\FL{E}{38.21}{25.68}%
\FL{Z}{51.15}{1.98}}
\FD{546}{32.68}{30.33}{n}{\FN{(15.06,26.25)..controls(18.66,24.62)and(21.85,22.19)..(24.37,19.14)..controls(26.89,16.1)and(28.69,12.52)..(29.63,8.68) (15.06,26.25)..controls(11.75,24.24)and(8.94,21.5)..(6.86,18.23)..controls(4.77,14.97)and(3.47,11.27)..(3.05,7.42) (15.06,26.25)..controls(13.55,18.96)and(13.24,11.48)..(14.12,4.08) (3.05,7.42)..controls(5.75,5.82)and(8.74,4.77)..(11.85,4.31)..controls(14.95,3.85)and(18.12,4)..(21.17,4.75)..controls(24.22,5.5)and(27.09,6.83)..(29.63,8.68)}\FL{A}{14.77}{29.03}\FL{D}{13.83}{1.3}\FL{G}{1.45}{6.7}\FL{B}{31.23}{7.96}}
\FD{547}{29.84}{34.71}{n}{\FN{(18.59,30.63)..controls(16.06,26.75)and(14.36,22.38)..(13.62,17.81)..controls(12.88,13.24)and(13.1,8.57)..(14.28,4.08) (18.59,30.63)..controls(14.29,28.04)and(10.65,24.51)..(7.92,20.3)..controls(5.2,16.09)and(3.47,11.32)..(2.87,6.34) (18.59,30.63)..controls(18.03,27.72)and(17.99,24.74)..(18.47,21.82)..controls(18.95,18.9)and(19.94,16.08)..(21.39,13.5)..controls(22.84,10.92)and(24.73,8.61)..(26.98,6.69) (2.87,6.34)..controls(6.71,4.79)and(10.82,4.03)..(14.96,4.09)..controls(19.1,4.15)and(23.18,5.03)..(26.98,6.69)}\FL{A}{18.88}{33.41}\FL{B}{13.98}{1.3}\FL{G}{1.45}{5.31}\FL{D}{28.39}{5.66}}
\FD{551}{76.29}{53.12}{n}{\FN{(36.94,4.08)--(55.69,48.26) (36.94,4.08)--(23.03,43.55) (36.94,4.08)--(16.87,22.41) (36.94,4.08)--(60.37,27.94) (36.94,4.08)--(73.09,28.63) (36.94,4.08)--(3.05,18.54) (39.15,50.08)--(51.63,38.69) (39.15,50.08)--(25.6,36.28) (39.15,50.08)--(37.82,44.58) (37.82,44.58)--(51.63,38.69) (37.82,44.58)--(25.6,36.28) (60.37,27.94)--(58.07,18.43) (16.87,22.41)--(14.73,13.56) (55.69,48.26)..controls(53.44,50.31)and(50.85,51.52)..(48.04,51.83)..controls(45.22,52.14)and(42.22,51.55)..(39.15,50.08)..controls(35.03,48.11)and(30.88,44.59)..(27.02,39.8)..controls(23.16,35.01)and(19.69,29.07)..(16.87,22.41) (23.03,43.55)..controls(25.45,46.01)and(28.07,47.83)..(30.8,48.93)..controls(33.54,50.04)and(36.35,50.43)..(39.15,50.08)..controls(43.49,49.54)and(47.68,47.25)..(51.37,43.4)..controls(55.06,39.55)and(58.14,34.25)..(60.37,27.94) (60.37,27.94)..controls(64.75,30.01)and(68.19,31.16)..(70.4,31.28)..controls(72.62,31.39)and(73.54,30.49)..(73.09,28.63) (16.87,22.41)..controls(12.93,22.88)and(9.67,22.77)..(7.28,22.1)..controls(4.9,21.44)and(3.45,20.22)..(3.05,18.54) (3.05,18.54)..controls(5.24,23.69)and(8.1,28.51)..(11.51,32.78)..controls(14.91,37.04)and(18.81,40.69)..(23.03,43.55)..controls(28.31,47.14)and(33.97,49.42)..(39.61,50.23)..controls(45.25,51.04)and(50.74,50.37)..(55.69,48.26)..controls(59.64,46.57)and(63.18,44)..(66.15,40.65)..controls(69.12,37.3)and(71.46,33.23)..(73.09,28.63)}\FL{A}{38.97}{51.82}\FL{B}{57.06}{49.78}\FL{D}{14.6}{20.77}\FL{E}{62.02}{26.74}\FL{G}{21.16}{45.63}%
\FL{H}{59.94}{16.35}\FL{K}{1.45}{17.83}\FL{L}{23.04}{37.41}\FL{M}{53.23}{37.98}\FL{N}{40.01}{45.55}\FL{S}{13.33}{11.14}%
\FL{T}{74.84}{28.63}\FL{Z}{36.65}{1.3}}
\FD{552}{77.91}{44.23}{n}{\FN{(32.98,4.08)--(20.76,39.82) (32.98,4.08)--(3.05,33.68) (32.98,4.08)--(45.69,17.54) (32.98,4.08)--(52.28,27.77) (32.98,4.08)--(64.97,24.74) (32.98,4.08)--(75.05,9.11) (31,40.64)--(23.28,32.46) (31,40.64)--(15.38,21.48) (31,40.64)--(34.46,33.8) (34.46,33.8)--(23.28,32.46) (34.46,33.8)--(15.38,21.48) (52.28,27.77)--(56.56,19.31) (45.69,17.54)--(51.39,6.28) (20.76,39.82)..controls(22.15,41.29)and(23.74,42.11)..(25.48,42.25)..controls(27.22,42.39)and(29.09,41.85)..(31,40.64)..controls(33.69,38.95)and(36.41,35.98)..(38.96,31.98)..controls(41.51,27.97)and(43.81,23.03)..(45.69,17.54) (3.05,33.68)..controls(6.09,37.42)and(10.21,40)..(15.07,41.21)..controls(19.93,42.42)and(25.39,42.22)..(31,40.64)..controls(34.73,39.59)and(38.47,37.94)..(42.09,35.76)..controls(45.7,33.57)and(49.14,30.88)..(52.28,27.77) (52.28,27.77)..controls(55.54,28.35)and(58.33,28.39)..(60.5,27.87)..controls(62.67,27.35)and(64.18,26.29)..(64.97,24.74) (45.69,17.54)..controls(50.75,17.42)and(55.46,16.99)..(59.6,16.27)..controls(63.73,15.55)and(67.21,14.55)..(69.85,13.32)..controls(72.5,12.1)and(74.26,10.67)..(75.05,9.11) (3.05,33.68)..controls(8.08,36.93)and(14.14,39.03)..(20.76,39.82)..controls(25.92,40.44)and(31.31,40.24)..(36.67,39.25)..controls(42.03,38.25)and(47.26,36.46)..(52.09,33.98)..controls(56.93,31.5)and(61.29,28.37)..(64.97,24.74)..controls(69.67,20.08)and(73.13,14.73)..(75.05,9.11)}\FL{A}{31.74}{42.93}\FL{B}{19.56}{37.74}\FL{D}{47.95}{19.19}\FL{E}{52.92}{29.72}\FL{G}{1.45}{34.39}%
\FL{H}{58.44}{18.48}\FL{K}{76.46}{8.08}\FL{L}{13.97}{20.46}\FL{M}{21.56}{32.1}\FL{N}{36.06}{33.09}\FL{S}{52.25}{3.62}%
\FL{T}{66.84}{25.57}\FL{Z}{32.69}{1.3}}
\FD{556}{40.07}{37.8}{n}{\FN{(2.85,3.72)..controls(2.11,7.71)and(2.26,11.8)..(3.29,15.72)..controls(4.32,19.64)and(6.2,23.28)..(8.79,26.39)..controls(11.39,29.5)and(14.64,32)..(18.31,33.71) (2.85,3.72)..controls(3.65,7.74)and(5.18,11.57)..(7.36,15.03)..controls(9.55,18.49)and(12.36,21.51)..(15.64,23.95)..controls(18.93,26.39)and(22.64,28.2)..(26.58,29.3) (18.31,33.71)..controls(21.99,32.52)and(25.36,30.54)..(28.2,27.91)..controls(31.04,25.28)and(33.27,22.07)..(34.75,18.5)..controls(36.22,14.92)and(36.91,11.07)..(36.75,7.21) (8.79,26.39)..controls(12.8,26.37)and(16.77,25.56)..(20.47,23.99)..controls(24.16,22.42)and(27.51,20.12)..(30.3,17.24)..controls(33.1,14.36)and(35.29,10.95)..(36.75,7.21)}\FL{A}{1.45}{1.3}\FL{B}{7.37}{27.41}\FL{D}{18.02}{36.5}\FL{G}{17.11}{27.16}\FL{E}{28.45}{31.38}%
\FL{Z}{38.62}{5.12}}
\FD{558}{64.4}{59.08}{n}{\FN{(37.6,4.08)--(26.92,32.27) (37.6,4.08)--(44.28,55) (37.6,4.08)--(61.35,43.87) (22.3,46.61)--(42.93,44.74) (42.93,44.74)--(49.79,24.51) (49.79,24.51)--(29.15,26.38) (22.3,46.61)--(29.15,26.38) (26.92,32.27)--(53.01,29.9) (3.32,7.2)..controls(4.36,15.08)and(6.61,22.75)..(9.9,29.59)..controls(13.19,36.42)and(17.44,42.25)..(22.3,46.61)..controls(25.68,49.65)and(29.32,51.93)..(33.05,53.35)..controls(36.79,54.78)and(40.58,55.33)..(44.28,55) (3.32,7.2)..controls(6.12,11.9)and(9.62,16.49)..(13.65,20.76)..controls(17.67,25.04)and(22.17,28.94)..(26.92,32.27)..controls(32.76,36.36)and(38.85,39.51)..(44.8,41.52)..controls(50.74,43.52)and(56.39,44.32)..(61.35,43.87) (44.28,55)..controls(47.99,56.34)and(51.44,56.04)..(54.38,54.12)..controls(57.33,52.2)and(59.71,48.7)..(61.35,43.87) (22.3,46.61)..controls(22.55,45.63)and(23.09,43.89)..(23.87,41.45)..controls(24.66,39.01)and(25.69,35.91)..(26.92,32.27)}\FL{A}{1.45}{5.12}\FL{B}{24.58}{32.77}\FL{D}{62.95}{44.58}\FL{E}{43.98}{57.78}\FL{G}{20.42}{48.69}%
\FL{H}{44.94}{45.16}\FL{N}{51.2}{23.48}\FL{O}{54.61}{29.19}\FL{S}{27.55}{25.67}\FL{Z}{37.89}{1.3}}
\FD{561}{35.3}{34.65}{n}{\FN{(32.45,5.65)..controls(32.72,9.16)and(32.24,12.68)..(31.04,15.99)..controls(29.83,19.3)and(27.94,22.31)..(25.47,24.83)..controls(23,27.34)and(20.03,29.3)..(16.74,30.57) (32.45,5.65)..controls(32.02,9.15)and(30.9,12.53)..(29.13,15.59)..controls(27.37,18.65)and(25.01,21.32)..(22.19,23.44)..controls(19.37,25.57)and(16.15,27.1)..(12.72,27.95) (16.74,30.57)..controls(13.57,28.89)and(10.78,26.59)..(8.52,23.8)..controls(6.27,21.01)and(4.6,17.8)..(3.63,14.34)..controls(2.65,10.89)and(2.39,7.28)..(2.85,3.72) (23.4,26.71)..controls(19.88,25.78)and(16.58,24.17)..(13.68,21.97)..controls(10.78,19.78)and(8.33,17.04)..(6.48,13.91)..controls(4.62,10.78)and(3.39,7.32)..(2.85,3.72)}\FL{A}{33.85}{3.22}\FL{Z}{1.45}{1.3}\FL{B}{25.27}{28.8}\FL{E}{10.85}{30.03}\FL{D}{16.45}{33.35}%
\FL{G}{19.57}{27.34}}
\FD{571}{54.89}{48.22}{n}{\FN{(47.33,22.07)..controls(47.33,18.19)and(46.31,14.39)..(44.38,11.03)..controls(42.44,7.68)and(39.65,4.89)..(36.3,2.96)..controls(32.94,1.02)and(29.14,0)..(25.27,0)..controls(21.39,0)and(17.59,1.02)..(14.23,2.96)..controls(10.88,4.89)and(8.09,7.68)..(6.16,11.03)..controls(4.22,14.39)and(3.2,18.19)..(3.2,22.07)..controls(3.2,25.94)and(4.22,29.74)..(6.16,33.1)..controls(8.09,36.45)and(10.88,39.24)..(14.23,41.18)..controls(17.59,43.11)and(21.39,44.13)..(25.27,44.13)..controls(29.14,44.13)and(32.94,43.11)..(36.3,41.18)..controls(39.65,39.24)and(42.44,36.45)..(44.38,33.1)..controls(46.31,29.74)and(47.33,25.94)..(47.33,22.07) (3.2,22.07)--(47.33,22.07) (25.27,44.13)--(25.27,0) (8.36,7.88)--(51.56,44.13) (47.33,22.07)--(47.33,40.58) (25.27,44.13)--(51.56,44.13) (42.17,36.25)--(42.17,22.07) (42.17,36.25)--(25.27,36.25)}\FL{E}{27.14}{19.99}\FL{A}{49.34}{21.64}\FL{G}{1.45}{22.07}\FL{T}{24.97}{46.92}\FL{B}{42.42}{38.64}%
\FL{D}{6.99}{6.36}\FL{Z}{49.2}{39.75}\FL{K}{53.44}{46.21}\FL{H}{42.46}{19.28}\FL{L}{23.26}{36.68}}
\FD{576}{54.04}{49.5}{n}{\FN{(51.19,45.78)--(27.73,4.08) (21.26,45.39)--(3.2,26.96) (21.26,45.39)--(42.96,31.15) (21.26,45.39)--(35.27,17.49) (3.2,26.96)--(42.96,31.15) (3.2,26.96)--(35.27,17.49)}\FL{A}{52.59}{48.2}\FL{G}{20.39}{48.06}\FL{E}{44.56}{30.44}\FL{D}{1.45}{26.96}\FL{Z}{36.69}{16.46}%
\FL{B}{27.44}{1.3}}
\FD{579}{50.47}{49.32}{n}{\FN{(47.15,39.61)--(20.54,4.08) (16,45.35)--(3.2,27.8) (16,45.35)--(41.78,32.44) (16,45.35)--(35.23,23.7) (16,45.35)--(28.68,14.95) (3.2,27.8)--(41.78,32.44) (3.2,27.8)--(35.23,23.7) (3.2,27.8)--(28.68,14.95)}\FL{A}{49.02}{41.69}\FL{G}{15.13}{48.02}\FL{H}{43.38}{31.73}\FL{Z}{29.85}{13.65}\FL{D}{1.45}{27.8}%
\FL{B}{20.25}{1.3}\FL{E}{36.65}{22.67}}
\FD{583}{74.08}{44.94}{n}{\FN{(3.16,22.29)--(28.6,3.96) (21.32,37.77)--(7.78,18.97) (21.32,37.77)--(28.6,3.96) (32.07,30.78)--(7.78,18.97) (28.6,3.96)--(32.07,30.78) (28.6,3.96)--(52.18,36.7) (28.6,3.96)--(70.88,24.53) (52.18,36.7)--(70.88,24.53) (21.32,37.77)--(32.07,30.78) (3.16,22.29)..controls(5.57,25.64)and(8.37,28.68)..(11.45,31.3)..controls(14.53,33.93)and(17.86,36.11)..(21.32,37.77)..controls(24.79,39.43)and(28.36,40.56)..(31.89,41.1)..controls(35.43,41.64)and(38.89,41.6)..(42.15,40.97)..controls(45.85,40.26)and(49.24,38.81)..(52.18,36.7) (3.16,22.29)..controls(6.99,24.16)and(11.48,25.5)..(16.35,26.23)..controls(21.23,26.97)and(26.39,27.08)..(31.52,26.57)..controls(34.84,26.24)and(38.12,25.65)..(41.26,24.82)..controls(44.4,23.99)and(47.39,22.92)..(50.13,21.64)..controls(52.61,20.49)and(54.88,19.17)..(56.89,17.72) (52.18,36.7)..controls(54.54,35.16)and(56.18,32.68)..(56.99,29.41)..controls(57.8,26.14)and(57.77,22.16)..(56.89,17.72) (21.32,37.77)..controls(22.92,36.73)and(24.61,35.24)..(26.33,33.35)..controls(28.06,31.45)and(29.8,29.17)..(31.52,26.57) (42.15,40.97)..controls(44.43,39.49)and(46.31,37.02)..(47.68,33.7)..controls(49.05,30.37)and(49.89,26.27)..(50.13,21.64)}\FL{A}{1.45}{21.93}\FL{B}{19.92}{40.2}\FL{D}{54.05}{38.78}\FL{E}{58.29}{15.3}\FL{G}{29.26}{24.93}%
\FL{H}{5.9}{16.89}\FL{K}{72.63}{24.53}\FL{L}{43.02}{43.64}\FL{M}{52.33}{22.62}\FL{T}{32.61}{32.45}\FL{Z}{27.73}{1.3}}
\FD{584}{70.94}{32.05}{n}{\FN{(3.05,4.08)--(67.89,4.08) (35.47,4.08)--(54.96,20.02) (35.47,4.08)--(12.36,19.11) (55.91,25.74)--(54.96,20.02) (13.26,24.52)--(12.36,19.11) (54.96,20.02)--(55.98,4.08) (12.36,19.11)--(13.33,4.08) (55.91,25.74)--(55.98,4.08) (13.26,24.52)--(13.33,4.08) (67.89,4.08)..controls(67.87,8.23)and(66.79,12.32)..(64.72,16.07)..controls(62.65,19.82)and(59.64,23.12)..(55.91,25.74)..controls(51.87,28.58)and(47.1,30.54)..(42.01,31.46)..controls(36.91,32.38)and(31.64,32.23)..(26.64,31.02)..controls(21.63,29.81)and(17.04,27.58)..(13.26,24.52)..controls(10.02,21.9)and(7.45,18.74)..(5.69,15.22)..controls(3.93,11.71)and(3.04,7.92)..(3.05,4.08) (67.89,4.08)..controls(67.8,5.5)and(66.89,6.89)..(65.22,8.2)..controls(63.55,9.51)and(61.14,10.7)..(58.14,11.7)..controls(55.13,12.71)and(51.59,13.52)..(47.7,14.08)..controls(43.34,14.71)and(38.64,15.01)..(33.94,14.97)..controls(29.24,14.93)and(24.64,14.54)..(20.47,13.84)..controls(16.91,13.25)and(13.72,12.43)..(11.08,11.43)..controls(8.43,10.44)and(6.37,9.28)..(4.99,8.03)..controls(3.62,6.77)and(2.96,5.43)..(3.05,4.08) (55.91,25.74)..controls(55.79,25.05)and(55,23.65)..(53.57,21.63)..controls(52.15,19.61)and(50.14,17.03)..(47.7,14.08) (13.26,24.52)..controls(13.15,23.85)and(13.73,22.55)..(14.98,20.71)..controls(16.22,18.86)and(18.09,16.52)..(20.47,13.84)}\FL{A}{69.49}{3.37}\FL{B}{57.78}{27.82}\FL{D}{11.38}{26.6}\FL{E}{19.83}{11.89}\FL{G}{48.33}{12.13}%
\FL{H}{56.85}{1.42}\FL{K}{10.65}{19.48}\FL{L}{12.46}{1.42}\FL{T}{57.76}{20.02}\FL{Z}{35.76}{1.3}\FL{A}{1.45}{3.37}}
\FD{585}{72.87}{51.8}{n}{\FN{(38.43,47.45)--(44.07,4.08) (44.07,4.08)--(69.83,19.65) (44.07,4.08)--(3.32,48.42) (67.75,42.76)--(39.88,36.31) (67.75,42.76)--(69.83,19.65) (69.83,19.65)--(39.88,36.31) (5.93,19.33)--(41.03,27.44) (5.93,19.33)--(3.32,48.42) (3.32,48.42)--(41.03,27.44) (5.93,19.33)..controls(8.9,26.34)and(13.44,32.58)..(19.11,37.5)..controls(24.79,42.41)and(31.44,45.84)..(38.43,47.45)..controls(43.53,48.63)and(48.72,48.83)..(53.73,48.03)..controls(58.75,47.22)and(63.5,45.44)..(67.75,42.76) (14.32,36.46)..controls(15.18,40.79)and(16.78,44.26)..(19.04,46.68)..controls(21.3,49.09)and(24.17,50.4)..(27.5,50.53)..controls(30.82,50.67)and(34.54,49.62)..(38.43,47.45)..controls(43.1,44.86)and(47.91,40.71)..(52.48,35.35)..controls(57.05,29.99)and(61.25,23.56)..(64.74,16.58) (5.93,19.33)..controls(5.58,23.24)and(6.14,26.75)..(7.57,29.68)..controls(9.01,32.62)and(11.3,34.91)..(14.32,36.46) (67.75,42.76)..controls(68.05,39.44)and(67.94,35.48)..(67.43,31.03)..controls(66.92,26.59)and(66.01,21.71)..(64.74,16.58)}\FL{A}{38.64}{49.49}\FL{B}{69.17}{43.79}\FL{D}{4.33}{18.62}\FL{E}{11.09}{37.14}\FL{G}{66.62}{14.5}%
\FL{H}{37.87}{36.74}\FL{K}{1.45}{50.5}\FL{L}{43.04}{27.02}\FL{T}{71.42}{18.94}\FL{Z}{44.36}{1.3}}
\FD{588}{65.67}{46.3}{n}{\FN{(33.13,43.26)--(35.81,4.08) (35.81,4.08)--(52.49,39.01) (35.81,4.08)--(10.25,36.16) (35.81,4.08)--(62.51,23.6) (35.81,4.08)--(3.05,18.46) (52.49,39.01)--(33.82,33.2) (62.51,23.6)--(33.82,33.2) (52.49,39.01)--(62.51,23.6) (10.25,36.16)--(34.17,28.16) (34.17,28.16)--(3.05,18.46) (10.25,36.16)--(3.05,18.46) (10.25,36.16)..controls(12.77,39.91)and(16.13,42.5)..(20.1,43.73)..controls(24.06,44.96)and(28.52,44.8)..(33.13,43.26)..controls(37.73,41.72)and(42.35,38.86)..(46.66,34.88)..controls(50.96,30.9)and(54.84,25.92)..(58,20.3) (10.09,15.37)..controls(11.41,19.95)and(13.27,24.25)..(15.57,28.07)..controls(17.87,31.9)and(20.59,35.18)..(23.59,37.77)..controls(26.58,40.37)and(29.82,42.22)..(33.13,43.26)..controls(36.55,44.32)and(40,44.5)..(43.31,43.77)..controls(46.62,43.05)and(49.73,41.43)..(52.49,39.01) (10.09,15.37)..controls(9.12,19.55)and(8.64,23.49)..(8.67,27.03)..controls(8.7,30.57)and(9.24,33.65)..(10.25,36.16) (58,20.3)..controls(57.68,24.1)and(57.05,27.64)..(56.12,30.81)..controls(55.18,33.98)and(53.96,36.74)..(52.49,39.01)}\FL{A}{33.32}{45}\FL{B}{54.36}{41.09}\FL{D}{8.84}{37.19}\FL{E}{8.69}{12.94}\FL{G}{59.87}{18.22}%
\FL{H}{31.95}{34.03}\FL{K}{1.45}{17.74}\FL{L}{36.04}{28.99}\FL{T}{64.22}{23.23}\FL{Z}{36.11}{1.3}}
\FD{591}{58.59}{58.97}{n}{\FN{(3.16,43.49)--(31.51,4.08) (31.51,4.08)--(26.44,52.79) (31.51,4.08)--(55.54,48.7) (6.51,38.83)--(19.96,55.01) (6.51,38.83)--(26.44,52.79) (18.22,22.55)--(43.4,52.86) (18.22,22.55)--(55.54,48.7) (19.96,55.01)--(26.44,52.79) (43.4,52.86)--(55.54,48.7) (3.16,43.49)..controls(7.85,49.13)and(13.62,53.09)..(19.96,55.01)..controls(23.76,56.16)and(27.71,56.56)..(31.69,56.2)..controls(35.66,55.83)and(39.6,54.71)..(43.4,52.86) (3.16,43.49)..controls(6.35,45.72)and(10.05,47.19)..(14.11,47.82)..controls(18.17,48.46)and(22.54,48.26)..(27.02,47.23)..controls(30.7,46.38)and(34.43,44.98)..(38.09,43.07)..controls(41.75,41.16)and(45.31,38.76)..(48.66,35.93) (19.96,55.01)..controls(21.96,54.33)and(24.38,51.66)..(27.02,47.23) (43.4,52.86)..controls(45,52.31)and(46.29,50.53)..(47.2,47.63)..controls(48.1,44.73)and(48.6,40.76)..(48.66,35.93) (19.96,55.01)..controls(20.77,54.73)and(21.19,53.98)..(21.17,52.8)..controls(21.15,51.62)and(20.7,50.05)..(19.85,48.17) (43.4,52.86)..controls(44.93,52.33)and(45.7,50.92)..(45.67,48.71)..controls(45.63,46.51)and(44.79,43.56)..(43.19,40.05)}\FL{A}{1.45}{43.85}\FL{B}{19.09}{57.67}\FL{D}{44.8}{55.28}\FL{E}{50.26}{35.22}\FL{G}{28.96}{48.64}%
\FL{H}{4.91}{38.12}\FL{K}{57.14}{49.41}\FL{L}{17.05}{21.25}\FL{M}{43.44}{37.66}\FL{N}{18.24}{49.96}\FL{T}{26.62}{54.53}%
\FL{Z}{31.8}{1.3}}
\FD{594}{76.12}{44.98}{n}{\FN{(3.16,36.95)--(45.5,4.08) (3.16,36.95)--(64.47,41.6) (3.16,36.95)--(73.07,36.95) (45.5,4.08)--(45.1,36.95) (45.5,4.08)--(73.07,36.95) (39.95,39.74)--(45.1,36.95) (64.47,41.6)--(73.07,36.95) (23.07,21.49)..controls(25.29,25.38)and(27.89,28.94)..(30.76,32.04)..controls(33.62,35.14)and(36.73,37.74)..(39.95,39.74)..controls(44.23,42.4)and(48.64,43.95)..(52.87,44.27)..controls(57.1,44.59)and(61.05,43.68)..(64.47,41.6) (23.07,21.49)..controls(25.79,24.42)and(29.17,26.77)..(32.99,28.38)..controls(36.8,29.99)and(40.96,30.83)..(45.18,30.84)..controls(48.42,30.85)and(51.64,30.37)..(54.71,29.42)..controls(57.79,28.46)and(60.67,27.06)..(63.25,25.25) (39.95,39.74)..controls(40.69,39.34)and(41.53,38.36)..(42.41,36.85)..controls(43.3,35.34)and(44.24,33.31)..(45.18,30.84) (64.47,41.6)..controls(65.52,41.03)and(65.96,39.27)..(65.75,36.45)..controls(65.54,33.62)and(64.69,29.8)..(63.25,25.25)}\FL{A}{21.2}{19.41}\FL{B}{39.31}{41.69}\FL{D}{66.34}{43.68}\FL{E}{64.67}{24.22}\FL{G}{47.05}{32.92}%
\FL{H}{47.37}{38.59}\FL{K}{1.45}{37.31}\FL{T}{74.67}{37.66}\FL{Z}{45.79}{1.3}}
\FD{597}{66.25}{47.84}{n}{\FN{(3.32,8.54)--(38.13,4.08) (25.07,37.89)--(16.33,6.88) (25.07,37.89)--(46.87,35.1) (25.07,37.89)--(35.66,32.87) (35.66,32.87)--(57.46,30.08) (46.87,35.1)--(57.46,30.08) (38.13,4.08)--(35.66,32.87) (38.13,4.08)--(49.34,43.88) (38.13,4.08)--(62.93,37.44) (49.34,43.88)--(62.93,37.44) (3.32,8.54)..controls(5,14.49)and(7.82,20.22)..(11.59,25.3)..controls(15.35,30.38)and(19.96,34.68)..(25.07,37.89)..controls(28.93,40.32)and(33.01,42.08)..(37.15,43.1)..controls(41.28,44.12)and(45.41,44.38)..(49.34,43.88) (3.32,8.54)..controls(5.1,10.93)and(7.72,13.19)..(11.03,15.2)..controls(14.34,17.21)and(18.29,18.92)..(22.65,20.26)..controls(27.02,21.59)and(31.72,22.51)..(36.51,22.98)..controls(41.82,23.49)and(47.11,23.43)..(52.05,22.8) (49.34,43.88)..controls(50.85,43.16)and(51.88,40.87)..(52.35,37.19)..controls(52.82,33.52)and(52.72,28.58)..(52.05,22.8) (25.07,37.89)..controls(26.38,37.27)and(28.09,35.61)..(30.06,33.04)..controls(32.04,30.47)and(34.23,27.03)..(36.51,22.98)}\FL{A}{1.45}{6.46}\FL{B}{23.67}{40.32}\FL{D}{50.21}{46.54}\FL{E}{53.65}{22.09}\FL{G}{34.64}{20.89}%
\FL{H}{49.06}{36.08}\FL{K}{64.8}{39.52}\FL{L}{59.06}{29.37}\FL{M}{15.46}{4.21}\FL{T}{35.84}{34.61}\FL{Z}{37.84}{1.3}}
\FD{600}{32.81}{32.57}{n}{\FN{(2.85,3.72)..controls(2.46,7.01)and(2.73,10.33)..(3.65,13.51)..controls(4.56,16.68)and(6.1,19.64)..(8.17,22.22)..controls(10.25,24.79)and(12.81,26.92)..(15.72,28.49) (2.85,3.72)..controls(3.73,6.89)and(5.17,9.86)..(7.1,12.51)..controls(9.04,15.17)and(11.44,17.45)..(14.18,19.25)..controls(16.92,21.05)and(19.97,22.34)..(23.17,23.06) (15.72,28.49)..controls(18.75,27.04)and(21.46,25.01)..(23.68,22.5)..controls(25.91,19.99)and(27.61,17.06)..(28.69,13.89)..controls(29.77,10.71)and(30.2,7.35)..(29.96,4) (8.04,22.05)..controls(11.37,21.69)and(14.6,20.69)..(17.55,19.1)..controls(20.5,17.51)and(23.11,15.36)..(25.23,12.77)..controls(27.36,10.18)and(28.97,7.2)..(29.96,4)}\FL{A}{1.45}{1.3}\FL{Z}{31.36}{1.58}\FL{D}{15.43}{31.27}\FL{B}{6.62}{23.07}\FL{E}{25.04}{25.14}%
\FL{G}{15.31}{22.11}}
\FD{604}{31.73}{34.15}{n}{\FN{(17.29,30.06)..controls(19.77,28.36)and(21.94,26.23)..(23.69,23.77)..controls(25.44,21.32)and(26.75,18.57)..(27.55,15.67)..controls(28.36,12.76)and(28.65,9.74)..(28.41,6.73) (17.29,30.06)..controls(13.25,27.97)and(9.83,24.88)..(7.33,21.09)..controls(4.84,17.29)and(3.37,12.92)..(3.05,8.39) (17.29,30.06)..controls(15.72,25.89)and(14.99,21.44)..(15.15,16.99)..controls(15.3,12.53)and(16.33,8.14)..(18.18,4.08) (3.05,8.39)..controls(5.51,6.73)and(8.24,5.51)..(11.12,4.8)..controls(14,4.08)and(16.99,3.89)..(19.94,4.22)..controls(22.89,4.55)and(25.76,5.4)..(28.41,6.73)}\FL{A}{17.58}{32.85}\FL{G}{1.45}{7.68}\FL{B}{30.28}{4.65}\FL{D}{18.47}{1.3}}
\FD{605}{28.03}{33.69}{n}{\FN{(23.03,29.72)..controls(18.47,22.38)and(15.11,14.36)..(13.07,5.97) (23.03,29.72)..controls(18.46,27.87)and(14.32,25.08)..(10.88,21.54)..controls(7.45,18.01)and(4.78,13.8)..(3.05,9.17) (23.03,29.72)..controls(21.83,25.44)and(21.4,20.97)..(21.77,16.53)..controls(22.14,12.09)and(23.29,7.76)..(25.18,3.72) (3.05,9.17)..controls(10.17,6.43)and(17.6,4.6)..(25.18,3.72)}\FL{A}{23.9}{32.39}\FL{G}{1.45}{8.46}\FL{B}{12.2}{3.3}\FL{D}{26.58}{1.3}}
\FD{609}{44.24}{33.49}{n}{\FN{(2.85,3.72)..controls(2.74,7.43)and(3.41,11.12)..(4.81,14.54)..controls(6.22,17.97)and(8.33,21.07)..(11.01,23.63)..controls(13.69,26.19)and(16.88,28.16)..(20.37,29.41) (2.85,3.72)..controls(3.68,7.71)and(5.37,11.46)..(7.79,14.73)..controls(10.21,18)and(13.31,20.71)..(16.87,22.68)..controls(20.43,24.64)and(24.38,25.81)..(28.44,26.1) (20.37,29.41)..controls(23.88,28.6)and(27.2,27.1)..(30.12,24.98)..controls(33.04,22.86)and(35.5,20.17)..(37.36,17.08)..controls(39.21,13.98)and(40.42,10.55)..(40.91,6.97) (11.99,24.52)..controls(16,24.81)and(20.03,24.26)..(23.82,22.92)..controls(27.62,21.58)and(31.09,19.48)..(34.03,16.73)..controls(36.97,13.99)and(39.32,10.66)..(40.91,6.97)}\FL{D}{20.07}{32.19}\FL{B}{10.11}{26.6}\FL{E}{29.84}{28.53}\FL{G}{19.51}{26.08}\FL{A}{1.45}{1.3}%
\FL{Z}{42.79}{4.89}}
\FD{619}{52.87}{40.45}{n}{\FN{(3.32,3.83)..controls(4.28,10.8)and(6.96,17.43)..(11.11,23.11)..controls(15.27,28.79)and(20.78,33.34)..(27.13,36.36) (3.32,3.83)..controls(7.74,9.64)and(13.18,14.6)..(19.37,18.46)..controls(25.56,22.32)and(32.4,25.02)..(39.56,26.43) (27.13,36.36)..controls(33.28,33.11)and(38.54,28.41)..(42.44,22.66)..controls(46.35,16.91)and(48.79,10.29)..(49.54,3.38) (12.26,24.61)..controls(19.5,23.48)and(26.48,21.04)..(32.85,17.42)..controls(39.22,13.79)and(44.88,9.03)..(49.54,3.38)}\FL{D}{27.43}{39.15}\FL{E}{40.98}{27.46}\FL{B}{10.85}{25.63}\FL{G}{24.33}{23.38}\FL{A}{1.45}{1.75}%
\FL{Z}{51.42}{1.3}}
\FD{646}{32.65}{30.61}{n}{\FN{(18.08,26.53)..controls(14.42,23.84)and(11.26,20.53)..(8.74,16.75)..controls(6.23,12.97)and(4.39,8.78)..(3.32,4.37) (18.08,26.53)..controls(21.13,23.4)and(23.66,19.8)..(25.57,15.86)..controls(27.48,11.93)and(28.75,7.72)..(29.32,3.38) (3.32,4.37)..controls(7.47,2.84)and(11.83,1.98)..(16.24,1.81)..controls(20.66,1.64)and(25.07,2.17)..(29.32,3.38)}\FL{A}{18.37}{29.31}\FL{G}{31.2}{1.3}\FL{B}{1.45}{2.29}}
\FD{650}{26.74}{34.15}{n}{\FN{(13.51,30.07)..controls(10.95,28.39)and(8.74,26.22)..(7.02,23.7)..controls(5.29,21.17)and(4.08,18.32)..(3.44,15.33)..controls(2.81,12.33)and(2.77,9.24)..(3.32,6.23) (13.51,30.07)..controls(15.91,28.4)and(17.98,26.3)..(19.62,23.87)..controls(21.25,21.45)and(22.42,18.74)..(23.07,15.89)..controls(23.72,13.03)and(23.84,10.09)..(23.41,7.19) (13.51,30.07)..controls(11.44,21.54)and(11.36,12.65)..(13.29,4.08) (3.32,6.23)..controls(6.48,4.66)and(9.98,3.92)..(13.49,4.09)..controls(17.01,4.26)and(20.43,5.33)..(23.41,7.19)}\FL{B}{13.8}{32.85}\FL{G}{1.45}{4.15}\FL{D}{13.59}{1.3}\FL{A}{25.29}{5.11}}
\FD{651}{32.62}{36.27}{n}{\FN{(19.67,32.18)..controls(15.55,29.01)and(12,25.17)..(9.14,20.83)..controls(6.28,16.49)and(4.16,11.71)..(2.87,6.67) (19.67,32.18)..controls(17.21,27.98)and(15.57,23.35)..(14.85,18.54)..controls(14.13,13.73)and(14.33,8.82)..(15.45,4.08) (19.67,32.18)..controls(19.59,27.49)and(20.4,22.82)..(22.05,18.42)..controls(23.7,14.03)and(26.15,9.98)..(29.3,6.48) (2.87,6.67)..controls(7.06,4.99)and(11.54,4.11)..(16.06,4.07)..controls(20.59,4.04)and(25.07,4.86)..(29.3,6.48)}\FL{B}{19.96}{34.97}\FL{D}{1.45}{5.65}\FL{G}{15.15}{1.3}\FL{A}{31.17}{4.4}}
\FD{652}{26.28}{33.35}{n}{\FN{(20.34,29.27)..controls(17.22,28.43)and(14.3,26.95)..(11.77,24.92)..controls(9.24,22.9)and(7.16,20.37)..(5.66,17.5)..controls(4.16,14.63)and(3.27,11.48)..(3.05,8.25) (20.34,29.27)..controls(17.84,27.35)and(15.74,24.95)..(14.17,22.21)..controls(12.6,19.47)and(11.6,16.44)..(11.22,13.31)..controls(10.84,10.18)and(11.09,7)..(11.96,3.96) (20.34,29.27)..controls(19.08,26.55)and(18.33,23.63)..(18.13,20.64)..controls(17.94,17.65)and(18.31,14.65)..(19.21,11.8)..controls(20.12,8.95)and(21.55,6.29)..(23.43,3.96) (3.05,8.25)..controls(5.9,6.05)and(9.22,4.53)..(12.75,3.78)..controls(16.28,3.04)and(19.93,3.1)..(23.43,3.96)}\FL{B}{20.64}{32.05}\FL{G}{1.45}{7.54}\FL{A}{11.09}{1.3}\FL{D}{24.83}{1.53}}
\FD{653}{38.24}{38.5}{n}{\FN{(3.32,13.72)..controls(4.56,17.81)and(6.43,21.68)..(8.86,25.19)..controls(11.29,28.71)and(14.26,31.82)..(17.66,34.41) (3.32,13.72)..controls(6.26,17.12)and(9.73,20.01)..(13.61,22.27)..controls(17.49,24.54)and(21.71,26.14)..(26.11,27.03) (17.66,34.41)..controls(22.84,31.07)and(27.15,26.55)..(30.23,21.21)..controls(33.32,15.87)and(35.08,9.88)..(35.39,3.72) (8.89,25.24)..controls(14.55,23.66)and(19.82,20.94)..(24.38,17.23)..controls(28.94,13.53)and(32.69,8.94)..(35.39,3.72)}\FL{D}{17.36}{37.2}\FL{E}{27.53}{28.06}\FL{B}{7.48}{26.27}\FL{A}{14.76}{25.07}\FL{G}{1.45}{11.64}%
\FL{Z}{36.79}{1.3}}
\FD{657}{44.51}{39.22}{n}{\FN{(3.32,8.97)..controls(6.53,13.72)and(10.63,17.79)..(15.41,20.96)..controls(20.19,24.12)and(25.54,26.32)..(31.17,27.42) (3.32,8.97)..controls(4.62,14.33)and(6.93,19.39)..(10.14,23.88)..controls(13.36,28.36)and(17.4,32.18)..(22.06,35.13) (22.06,35.13)..controls(27.49,31.72)and(32.07,27.11)..(35.46,21.68)..controls(38.86,16.24)and(40.98,10.1)..(41.66,3.72) (11.95,26.23)..controls(18.29,24.98)and(24.26,22.31)..(29.41,18.41)..controls(34.56,14.51)and(38.75,9.49)..(41.66,3.72)}\FL{E}{22.36}{37.92}\FL{D}{32.58}{28.45}\FL{G}{10.54}{27.26}\FL{B}{19.99}{25.75}\FL{A}{1.45}{6.89}%
\FL{Z}{43.06}{1.3}}
\FD{659}{33}{29.08}{n}{\FN{(21.33,24.99)..controls(17.58,22.98)and(14.12,20.47)..(11.03,17.54)..controls(7.94,14.61)and(5.26,11.28)..(3.05,7.65) (21.33,24.99)..controls(23.96,22.6)and(26.08,19.7)..(27.56,16.46)..controls(29.04,13.23)and(29.86,9.72)..(29.95,6.17) (21.33,24.99)..controls(19.5,21.85)and(18.15,18.45)..(17.34,14.9)..controls(16.53,11.36)and(16.25,7.71)..(16.53,4.08) (3.05,7.65)..controls(7.19,5.56)and(11.71,4.35)..(16.34,4.09)..controls(20.97,3.84)and(25.61,4.55)..(29.95,6.17)}\FL{B}{21.62}{27.78}\FL{G}{1.45}{6.94}\FL{D}{16.24}{1.3}\FL{A}{31.55}{5.46}}
\FD{660}{32.21}{34.11}{n}{\FN{(10.32,30.02)..controls(10.48,25.65)and(9.95,21.27)..(8.76,17.06)..controls(7.58,12.85)and(5.74,8.84)..(3.32,5.19) (10.32,30.02)..controls(12.5,26.1)and(14.04,21.86)..(14.91,17.45)..controls(15.78,13.05)and(15.96,8.54)..(15.43,4.08) (10.32,30.02)..controls(14.71,27.51)and(18.6,24.23)..(21.82,20.34)..controls(25.04,16.45)and(27.53,12)..(29.17,7.23) (3.32,5.19)..controls(7.6,4.16)and(12.02,3.8)..(16.41,4.15)..controls(20.8,4.49)and(25.1,5.53)..(29.17,7.23)}\FL{B}{10.03}{32.81}\FL{G}{1.45}{3.11}\FL{A}{15.73}{1.3}\FL{D}{30.76}{6.51}}
\FD{661}{30.97}{33.69}{n}{\FN{(28.65,29.72)..controls(23.41,28.34)and(18.47,25.98)..(14.11,22.76)..controls(9.74,19.54)and(6.03,15.52)..(3.16,10.91) (28.65,29.72)..controls(24.81,26.79)and(21.48,23.23)..(18.81,19.2)..controls(16.15,15.16)and(14.17,10.71)..(12.97,6.02) (28.65,29.72)..controls(26.96,25.64)and(25.88,21.32)..(25.46,16.91)..controls(25.04,12.5)and(25.28,8.06)..(26.18,3.72) (3.16,10.91)..controls(6.55,8.63)and(10.25,6.86)..(14.14,5.64)..controls(18.04,4.42)and(22.09,3.78)..(26.18,3.72)}\FL{B}{29.52}{32.39}\FL{D}{1.45}{10.55}\FL{G}{12.11}{3.36}\FL{A}{27.58}{1.3}}
\FD{663}{39.62}{37.28}{n}{\FN{(18.18,33.19)..controls(20.36,30.51)and(22.01,27.44)..(23.07,24.15)..controls(24.13,20.86)and(24.57,17.4)..(24.38,13.95)..controls(24.18,10.5)and(23.35,7.11)..(21.92,3.96) (18.18,33.19)..controls(14.74,31.44)and(11.69,28.98)..(9.25,25.99)..controls(6.81,22.99)and(5.02,19.51)..(4,15.78)..controls(2.98,12.05)and(2.75,8.15)..(3.32,4.32) (5.8,20.57)..controls(8.49,18.07)and(11.65,16.15)..(15.11,14.91)..controls(18.56,13.67)and(22.23,13.14)..(25.9,13.36)..controls(29.56,13.58)and(33.14,14.55)..(36.42,16.19) (3.32,4.32)..controls(7.31,2.75)and(11.62,2.16)..(15.88,2.61)..controls(20.15,3.05)and(24.24,4.52)..(27.82,6.89)..controls(31.39,9.25)and(34.34,12.44)..(36.42,16.19)}\FL{B}{17.89}{35.98}\FL{G}{4.2}{21.29}\FL{A}{25.94}{11.53}\FL{Z}{38.17}{16.19}\FL{E}{1.45}{2.24}%
\FL{D}{22.79}{1.3}}
\FD{666}{33.84}{23.78}{n}{\FN{(6.82,3.72)..controls(7.79,6.84)and(9.19,9.8)..(10.98,12.52)..controls(12.77,15.24)and(14.94,17.7)..(17.41,19.82) (6.82,3.72)..controls(11.24,3.67)and(15.62,4.51)..(19.71,6.18)..controls(23.8,7.84)and(27.52,10.31)..(30.64,13.43) (22.54,7.48)..controls(20.21,10.64)and(17.35,13.36)..(14.07,15.51)..controls(10.79,17.66)and(7.15,19.2)..(3.32,20.07) (30.64,13.43)..controls(26.84,16.45)and(22.43,18.6)..(17.71,19.75)..controls(12.99,20.89)and(8.09,21)..(3.32,20.07)}\FL{D}{18.28}{22.48}\FL{Z}{1.45}{22.15}\FL{E}{32.39}{13.43}\FL{B}{13.24}{18.26}\FL{A}{23.94}{5.06}%
\FL{G}{5.42}{1.3}}
\FD{669}{29.36}{34.13}{n}{\FN{(14.99,30.04)..controls(11.74,26.88)and(9.03,23.21)..(6.97,19.17)..controls(4.91,15.13)and(3.52,10.78)..(2.87,6.3) (14.99,30.04)..controls(18.12,26.69)and(20.67,22.85)..(22.55,18.67)..controls(24.43,14.49)and(25.61,10.03)..(26.04,5.46) (14.99,30.04)..controls(16.14,21.39)and(15.79,12.61)..(13.95,4.08) (2.87,6.3)..controls(6.57,4.96)and(10.46,4.21)..(14.39,4.07)..controls(18.32,3.93)and(22.25,4.4)..(26.04,5.46)}\FL{A}{15.28}{32.83}\FL{G}{1.45}{5.27}\FL{D}{13.66}{1.3}\FL{B}{27.91}{3.38}}
\FD{670}{29.37}{33.77}{n}{\FN{(14.46,29.68)..controls(14.43,25.49)and(13.37,21.36)..(11.39,17.67)..controls(9.4,13.97)and(6.54,10.82)..(3.05,8.48) (14.46,29.68)..controls(15.84,27.03)and(16.75,24.16)..(17.14,21.2)..controls(17.53,18.23)and(17.4,15.22)..(16.75,12.3)..controls(16.1,9.38)and(14.94,6.6)..(13.33,4.08) (14.46,29.68)..controls(17.15,27.96)and(19.49,25.74)..(21.36,23.16)..controls(23.23,20.57)and(24.61,17.65)..(25.41,14.56)..controls(26.21,11.47)and(26.42,8.25)..(26.04,5.08) (3.05,8.48)..controls(6.32,6.1)and(10.12,4.55)..(14.13,3.95)..controls(18.13,3.36)and(22.22,3.75)..(26.04,5.08)}\FL{A}{14.75}{32.47}\FL{D}{1.45}{7.77}\FL{G}{13.04}{1.3}\FL{B}{27.92}{3}}
\FD{671}{32.09}{33.72}{n}{\FN{(24.23,29.76)..controls(19.49,27.27)and(15.22,23.98)..(11.61,20.02)..controls(8,16.07)and(5.1,11.52)..(3.05,6.57) (24.23,29.76)..controls(21.23,26.14)and(18.79,22.08)..(17.01,17.73)..controls(15.23,13.37)and(14.12,8.77)..(13.73,4.08) (24.23,29.76)..controls(22.73,25.55)and(22.36,21.02)..(23.15,16.62)..controls(23.95,12.22)and(25.89,8.11)..(28.77,4.69) (3.05,6.57)..controls(7.15,5.11)and(11.44,4.21)..(15.78,3.89)..controls(20.13,3.57)and(24.5,3.84)..(28.77,4.69)}\FL{A}{25.1}{32.42}\FL{G}{1.45}{5.86}\FL{B}{13.44}{1.3}\FL{D}{30.64}{2.61}}
\FD{672}{34.84}{38.25}{n}{\FN{(16.21,34.16)..controls(12.2,30.65)and(8.95,26.35)..(6.66,21.54)..controls(4.36,16.72)and(3.07,11.49)..(2.87,6.16) (16.21,34.16)..controls(18.91,29.7)and(20.71,24.75)..(21.51,19.58)..controls(22.3,14.42)and(22.07,9.16)..(20.83,4.08) (16.21,34.16)..controls(20.57,31.08)and(24.23,27.11)..(26.95,22.51)..controls(29.67,17.9)and(31.38,12.78)..(31.98,7.46) (2.87,6.16)..controls(7.55,4.38)and(12.55,3.57)..(17.56,3.79)..controls(22.56,4.01)and(27.47,5.27)..(31.98,7.46)}\FL{G}{15.91}{36.95}\FL{B}{1.45}{5.14}\FL{D}{21.12}{1.3}\FL{A}{33.39}{6.44}}
\FD{673}{34.17}{36.97}{n}{\FN{(9.89,32.89)..controls(10.7,27.89)and(10.53,22.79)..(9.41,17.86)..controls(8.28,12.93)and(6.21,8.27)..(3.32,4.12) (9.89,32.89)..controls(12.79,28.73)and(14.88,24.06)..(16.05,19.14)..controls(17.23,14.21)and(17.47,9.1)..(16.76,4.08) (9.89,32.89)..controls(14.91,30.82)and(19.41,27.67)..(23.06,23.65)..controls(26.71,19.64)and(29.43,14.86)..(31,9.67) (3.32,4.12)..controls(8.08,3.26)and(12.95,3.31)..(17.69,4.26)..controls(22.43,5.21)and(26.95,7.04)..(31,9.67)}\FL{G}{9.6}{35.67}\FL{D}{1.45}{2.04}\FL{B}{17.06}{1.3}\FL{A}{32.72}{9.3}}
\FD{674}{31.34}{32.39}{n}{\FN{(26.33,28.43)..controls(22.71,28.03)and(19.2,26.89)..(16.03,25.09)..controls(12.85,23.3)and(10.07,20.87)..(7.86,17.97)..controls(5.65,15.07)and(4.05,11.75)..(3.16,8.21) (26.33,28.43)..controls(23.35,26.88)and(20.66,24.8)..(18.41,22.3)..controls(16.16,19.8)and(14.37,16.92)..(13.14,13.79)..controls(11.9,10.65)and(11.24,7.33)..(11.18,3.96) (26.33,28.43)..controls(24.7,24.41)and(24.01,20.07)..(24.3,15.74)..controls(24.59,11.41)and(25.86,7.21)..(28.02,3.44) (3.16,8.21)..controls(6.67,5.57)and(10.73,3.77)..(15.04,2.94)..controls(19.35,2.12)and(23.79,2.29)..(28.02,3.44)}\FL{G}{27.2}{31.09}\FL{B}{1.45}{7.85}\FL{A}{10.32}{1.3}\FL{D}{29.89}{1.36}}
\FD{676}{46.31}{32.96}{n}{\FN{(28.34,28.87)..controls(24.44,21.2)and(22.48,12.69)..(22.62,4.08) (28.34,28.87)..controls(31.79,26.12)and(34.83,22.89)..(37.36,19.27)..controls(39.88,15.64)and(41.87,11.68)..(43.26,7.48) (40.46,14.12)..controls(34.83,11)and(28.63,9.03)..(22.23,8.32)..controls(15.82,7.61)and(9.34,8.18)..(3.16,10) (43.26,7.48)..controls(36.83,4.8)and(29.87,3.63)..(22.92,4.06)..controls(15.96,4.5)and(9.2,6.53)..(3.16,10)}\FL{G}{28.63}{31.66}\FL{A}{42.06}{14.83}\FL{B}{20.78}{9.79}\FL{Z}{1.45}{9.64}\FL{E}{44.86}{6.77}%
\FL{D}{22.32}{1.3}}
\FD{678}{47.37}{38.98}{n}{\FN{(9.12,35.02)..controls(16.78,27.94)and(22.61,19.12)..(26.11,9.29) (9.12,35.02)..controls(4.53,25.24)and(2.38,14.51)..(2.85,3.72) (2.85,3.72)..controls(10.54,4.08)and(18.1,5.82)..(25.16,8.87)..controls(32.23,11.92)and(38.68,16.23)..(44.21,21.58) (4.06,19.6)..controls(10.64,17.78)and(17.47,17.03)..(24.29,17.36)..controls(31.12,17.7)and(37.84,19.13)..(44.21,21.58)}\FL{A}{8.25}{37.68}\FL{B}{23.65}{19.08}\FL{Z}{45.92}{21.95}\FL{G}{2.35}{19.96}\FL{D}{27.51}{6.87}%
\FL{E}{1.45}{1.3}}
\FD{679}{40.97}{29.96}{n}{\FN{(13.99,25.87)..controls(16.49,22.97)and(18.48,19.68)..(19.87,16.12)..controls(21.27,12.56)and(22.06,8.79)..(22.2,4.97) (13.99,25.87)..controls(10.92,22.93)and(8.4,19.46)..(6.58,15.61)..controls(4.76,11.77)and(3.65,7.62)..(3.32,3.38) (3.32,3.38)..controls(7.68,2.46)and(12.19,2.43)..(16.56,3.31)..controls(20.93,4.18)and(25.08,5.93)..(28.75,8.45)..controls(32.42,10.98)and(35.54,14.22)..(37.92,17.99) (5.41,12.85)..controls(10.82,10.83)and(16.65,10.24)..(22.35,11.14)..controls(28.04,12.04)and(33.41,14.4)..(37.92,17.99)}\FL{A}{13.7}{28.66}\FL{Z}{39.52}{18.7}\FL{D}{23.7}{9.36}\FL{E}{3.7}{13.21}\FL{B}{23.6}{2.55}%
\FL{G}{1.45}{1.3}}
\FD{680}{37.89}{44.08}{n}{\FN{(2.7,40.11)..controls(9.87,38.24)and(16.52,34.74)..(22.12,29.88)..controls(27.73,25.03)and(32.14,18.95)..(35.03,12.12) (2.7,40.11)..controls(1.74,33.87)and(1.96,27.5)..(3.35,21.33)..controls(4.74,15.17)and(7.27,9.32)..(10.82,4.08) (35.03,12.12)..controls(29.33,11.84)and(23.63,12.58)..(18.19,14.3)..controls(12.75,16.02)and(7.66,18.7)..(3.16,22.2) (21.99,30)..controls(18.94,26.32)and(16.43,22.23)..(14.54,17.85)..controls(12.65,13.46)and(11.4,8.83)..(10.82,4.08)}\FL{A}{1.83}{42.78}\FL{B}{23.86}{32.08}\FL{E}{1.45}{21.84}\FL{Z}{15.16}{13.51}\FL{D}{36.44}{11.1}%
\FL{G}{10.53}{1.3}}
\FD{681}{24.5}{33.52}{n}{\FN{(13.38,29.43)..controls(8.07,22.42)and(4.61,14.18)..(3.32,5.48) (3.32,5.48)..controls(9.24,3.61)and(15.49,3.01)..(21.65,3.72) (13.38,29.43)..controls(15.87,25.61)and(17.84,21.48)..(19.24,17.13)..controls(20.63,12.79)and(21.44,8.28)..(21.65,3.72) (3.32,5.48)..controls(9.45,6.53)and(15.31,8.77)..(20.59,12.06)}\FL{A}{13.09}{32.22}\FL{G}{1.45}{3.4}\FL{D}{22.3}{12.42}\FL{B}{23.05}{1.3}}
\FD{682}{29.21}{33.84}{n}{\FN{(15.68,29.76)..controls(11.88,26.58)and(8.81,22.62)..(6.68,18.15)..controls(4.54,13.68)and(3.4,8.8)..(3.32,3.84) (3.32,3.84)..controls(10.86,1.8)and(18.8,1.75)..(26.36,3.72) (15.68,29.76)..controls(18.71,26.07)and(21.18,21.96)..(22.99,17.55)..controls(24.8,13.13)and(25.93,8.47)..(26.36,3.72) (3.32,3.84)..controls(11.03,5.75)and(18.13,9.58)..(23.96,14.97)}\FL{A}{15.39}{32.54}\FL{G}{1.45}{1.76}\FL{B}{25.67}{15.33}\FL{D}{27.76}{1.3}}
\FD{684}{45.5}{40.99}{n}{\FN{(3.32,5.43)..controls(9.77,3.46)and(16.53,2.71)..(23.25,3.21)..controls(29.98,3.72)and(36.55,5.47)..(42.63,8.37) (20.39,36.9)..controls(15.96,32.74)and(12.23,27.89)..(9.33,22.54)..controls(6.43,17.2)and(4.4,11.42)..(3.32,5.43) (20.39,36.9)..controls(25.56,33.56)and(30.13,29.37)..(33.92,24.51)..controls(37.7,19.66)and(40.65,14.2)..(42.63,8.37) (15.36,31.52)..controls(20.09,28.45)and(24.34,24.68)..(27.95,20.35)..controls(31.56,16.01)and(34.49,11.15)..(36.64,5.94) (24.71,33.8)..controls(20.74,29.73)and(17.4,25.09)..(14.8,20.03)..controls(12.2,14.98)and(10.36,9.56)..(9.35,3.96) (39.2,16.34)..controls(33.88,13.96)and(28.23,12.42)..(22.44,11.77)..controls(16.65,11.13)and(10.79,11.39)..(5.08,12.54)}\FL{L}{20.1}{39.69}\FL{T}{26.11}{36.23}\FL{Z}{14.19}{32.82}\FL{A}{19.64}{31}\FL{K}{40.8}{17.05}%
\FL{B}{35.61}{12.52}\FL{G}{9.69}{13.43}\FL{M}{44.05}{7.34}\FL{D}{38.04}{3.51}\FL{E}{8.49}{1.3}\FL{N}{1.45}{3.35}%
\FL{H}{3.37}{12.91}}
\FD{685}{58.79}{39.94}{n}{\FN{(4.73,29.71)..controls(13.61,31.96)and(22.91,31.97)..(31.79,29.74)..controls(40.67,27.52)and(48.86,23.12)..(55.63,16.95) (8.47,36.21)..controls(14.83,33.92)and(20.71,30.46)..(25.8,26)..controls(30.89,21.54)and(35.1,16.17)..(38.21,10.16) (8.47,36.21)..controls(6.09,33.14)and(4.4,29.6)..(3.5,25.82)..controls(2.6,22.05)and(2.52,18.12)..(3.26,14.31)..controls(4,10.5)and(5.55,6.89)..(7.8,3.72) (3.16,14.86)..controls(11.37,10.74)and(20.49,8.77)..(29.67,9.14)..controls(38.84,9.5)and(47.77,12.19)..(55.63,16.95) (18.47,31.4)..controls(16.89,24.27)and(17.03,16.86)..(18.87,9.78) (33.54,29.27)..controls(31.31,23.43)and(27.86,18.13)..(23.42,13.72)..controls(18.99,9.32)and(13.66,5.91)..(7.8,3.72)}\FL{Z}{7.07}{38.64}\FL{A}{16.17}{35.39}\FL{K}{34.94}{31.7}\FL{L}{3.13}{30.42}\FL{M}{57.34}{16.59}%
\FL{B}{32.34}{21.96}\FL{N}{1.45}{14.49}\FL{G}{14.37}{8.83}\FL{D}{39.07}{7.5}\FL{H}{6.4}{1.3}\FL{T}{19.34}{34.07}%
\FL{E}{19.5}{7.84}}
\FD{686}{61.05}{42.6}{n}{\FN{(4.3,29.8)..controls(13.48,32.32)and(23.14,32.61)..(32.46,30.64)..controls(41.78,28.67)and(50.5,24.5)..(57.89,18.48) (8.14,38.88)..controls(13.19,38.68)and(18.14,37.38)..(22.64,35.05)..controls(27.13,32.72)and(31.05,29.43)..(34.13,25.41)..controls(37.2,21.4)and(39.35,16.75)..(40.43,11.8) (8.14,38.88)..controls(4.97,33.59)and(3.23,27.56)..(3.1,21.4)..controls(2.98,15.23)and(4.46,9.14)..(7.41,3.72) (3.46,15.63)..controls(12.12,11.8)and(21.56,10.07)..(31.01,10.56)..controls(40.47,11.06)and(49.67,13.77)..(57.89,18.48) (15.48,4.39)..controls(12.94,9.58)and(11.71,15.3)..(11.88,21.08)..controls(12.04,26.85)and(13.61,32.5)..(16.44,37.53) (40.99,28.17)..controls(39.64,23.35)and(37.23,18.9)..(33.94,15.14)..controls(30.65,11.38)and(26.56,8.4)..(21.97,6.43)..controls(17.38,4.45)and(12.4,3.53)..(7.41,3.72)}\FL{Z}{6.74}{41.3}\FL{A}{16.74}{40.31}\FL{T}{12.41}{33.12}\FL{K}{42.39}{30.59}\FL{L}{2.58}{30.17}%
\FL{M}{59.6}{18.12}\FL{B}{39.55}{20.04}\FL{N}{1.45}{15.21}\FL{E}{10.74}{11.01}\FL{D}{41.29}{9.14}\FL{G}{15.77}{1.6}%
\FL{H}{6.01}{1.3}}
\FD{690}{119.58}{85.79}{n}{\FN{(27.63,77.18)..controls(21.15,68.06)and(16.23,57.92)..(13.08,47.18)..controls(9.92,36.44)and(8.58,25.26)..(9.11,14.08) (9.11,14.08)..controls(16.44,29.13)and(26.31,42.82)..(38.28,54.53)..controls(50.26,66.24)and(64.16,75.8)..(79.38,82.79) (27.63,77.18)..controls(44.12,70.32)and(59.33,60.71)..(72.61,48.76)..controls(85.88,36.81)and(97.03,22.69)..(105.58,7) (10.6,36.68)..controls(36.79,48.68)and(65.28,54.81)..(94.09,54.64) (79.38,82.79)..controls(94.2,60.06)and(103.2,34.03)..(105.58,7)}\FW{105.58}{3.00}{0.0}{known angle}{زاوية معلومة}{105.58}{3.00}\FW{105.59}{54.64}{0.0}{right angle}{زاوية قائمة}{105.59}{54.64}\FW{71.67}{46.03}{0.0}{remaining angle}{زاوية باقية}{71.67}{46.03}\FW{105.93}{31.26}{-77.4}{side subtending\\the remaining angle}{وتر زاوية باقية}{104.76}{31.00}\FW{91.23}{73.83}{-61.6}{complement of\\the side subtending\\the remaining angle}{تمام وتر زاوية باقية}{88.94}{72.59}%
\FW{79.48}{58.39}{3.3}{side subtending\\the known angle}{وتر زاوية معلومة}{79.55}{57.20}\FW{86.20}{28.39}{-51.3}{side subtending\\the right angle}{وتر زاوية قائمة}{87.13}{29.14}\FW{62.44}{78.55}{31.2}{size of\\the known angle}{مقدار زاوية معلومة}{63.07}{77.52}\FW{35.37}{57.55}{43.9}{complement of\\the known angle}{تمام زاوية معلومة}{36.20}{56.69}\FW{42.35}{42.27}{14.7}{complement of\\the side subtending\\the known angle}{تمام وتر زاوية معلومة}{41.69}{44.78}\FW{12.93}{59.30}{67.7}{size of\\the remaining angle}{مقدار زاوية باقية}{14.04}{58.84}%
\FW{5.01}{25.51}{86.3}{complement of\\the remaining angle}{تمام زاوية باقية}{6.21}{25.43}}
\FD{693}{46.52}{71.56}{n}{\FN{(43.02,35.78)..controls(41.32,32.31)and(38.74,29.35)..(35.53,27.2)..controls(32.32,25.04)and(28.6,23.77)..(24.75,23.51)..controls(20.9,23.25)and(17.04,24.01)..(13.57,25.71)..controls(10.1,27.41)and(7.14,29.99)..(4.99,33.2)..controls(2.84,36.4)and(1.57,40.12)..(1.3,43.98)..controls(1.04,47.83)and(1.8,51.68)..(3.5,55.15)..controls(5.2,58.62)and(7.78,61.58)..(10.99,63.73)..controls(14.2,65.89)and(17.92,67.16)..(21.77,67.42)..controls(25.62,67.68)and(29.48,66.93)..(32.95,65.23)..controls(36.42,63.52)and(39.38,60.94)..(41.53,57.73)..controls(43.68,54.53)and(44.95,50.81)..(45.22,46.96)..controls(45.48,43.1)and(44.72,39.25)..(43.02,35.78) (43.02,35.78)..controls(44.72,32.31)and(45.48,28.45)..(45.22,24.6)..controls(44.95,20.75)and(43.68,17.03)..(41.53,13.82)..controls(39.38,10.62)and(36.42,8.03)..(32.95,6.33)..controls(29.48,4.63)and(25.62,3.87)..(21.77,4.14)..controls(17.92,4.4)and(14.2,5.67)..(10.99,7.82)..controls(7.78,9.98)and(5.2,12.94)..(3.5,16.4)..controls(1.8,19.87)and(1.04,23.73)..(1.3,27.58)..controls(1.57,31.44)and(2.84,35.15)..(4.99,38.36)..controls(7.14,41.57)and(10.1,44.15)..(13.57,45.85)..controls(17.04,47.55)and(20.9,48.31)..(24.75,48.05)..controls(28.6,47.79)and(32.32,46.51)..(35.53,44.36)..controls(38.74,42.21)and(41.32,39.25)..(43.02,35.78) (3.5,35.78)--(43.02,35.78) (23.19,48.1)--(23.19,35.78) (23.19,48.1)--(17.21,41.56) (17.21,41.56)--(23.19,35.78) (36.26,43.85)--(36.26,35.78) (36.26,43.85)--(32.34,39.57) (32.34,39.57)--(36.26,35.78)}\FL{A}{45.07}{35.78}\FL{G}{1.45}{35.78}\FL{Z}{22.9}{50.88}\FL{E}{38.13}{45.93}\FL{W}{22.97}{1.3}%
\FL{B}{22.97}{70.26}\FL{D}{22.97}{20.67}\FL{L}{15.79}{42.59}\FL{T}{22.9}{32.99}\FL{H}{37.12}{33.12}\FL{K}{31.71}{41.52}}
\FD{696}{42.35}{46.55}{n}{\FN{(24.88,42.47)..controls(29.5,37.2)and(33.14,31.14)..(35.64,24.59)..controls(38.13,18.04)and(39.44,11.1)..(39.5,4.08) (24.88,42.47)..controls(19.3,38.1)and(14.56,32.75)..(10.88,26.7)..controls(7.2,20.65)and(4.64,13.98)..(3.32,7.02) (13.57,30.75)..controls(19.15,27.79)and(24.23,23.97)..(28.63,19.45)..controls(33.03,14.92)and(36.7,9.74)..(39.5,4.08) (32.82,30.86)..controls(26.77,28.62)and(21.13,25.41)..(16.11,21.36)..controls(11.1,17.31)and(6.78,12.46)..(3.32,7.02) (39.5,4.08)--(32.98,4.08) (21.84,25.45)--(15.32,25.45) (32.82,30.86)--(28.91,30.86)}\FL{B}{25.17}{45.25}\FL{E}{34.24}{31.89}\FL{D}{12.16}{31.78}\FL{W}{22.09}{27.84}\FL{A}{40.9}{1.66}%
\FL{G}{1.45}{4.93}\FL{Z}{33.27}{1.3}\FL{T}{13.72}{26.17}\FL{H}{29.12}{32.9}}
\FD{698}{50.19}{36.08}{n}{\FN{(27.03,31.99)..controls(31.79,28.48)and(35.95,24.2)..(39.32,19.33)..controls(42.7,14.47)and(45.25,9.08)..(46.87,3.38) (27.03,31.99)..controls(21.86,29.46)and(17.13,26.11)..(13.03,22.08)..controls(8.92,18.04)and(5.49,13.38)..(2.87,8.26) (14.18,23.18)..controls(20.5,21.69)and(26.54,19.22)..(32.09,15.86)..controls(37.63,12.5)and(42.62,8.29)..(46.87,3.38) (36.87,22.59)..controls(30.65,21.96)and(24.56,20.4)..(18.79,17.97)..controls(13.03,15.55)and(7.66,12.27)..(2.87,8.26) (46.87,3.38)--(42.93,9.96) (27.03,31.99)--(29.19,28.37) (14.18,23.18)--(15.95,20.22)}\FL{B}{27.32}{34.78}\FL{E}{38.29}{23.62}\FL{D}{12.77}{24.21}\FL{W}{23.89}{21.98}\FL{G}{1.45}{7.23}%
\FL{A}{48.74}{1.3}\FL{Z}{41.76}{11.26}\FL{H}{27.18}{27.94}\FL{T}{14.36}{19.51}}
 

%% file: chapters.tex
\AddChapter{contents}{Contents}{الفهرس}
\AddChapter{about}{About this book}{عن هذا الكتاب}
\AddChapter{theorems}{His main theorems}{أهم نظريات الكتاب}
\AddChapter{start}{Preface}{المقدمة}
\AddChapter{book1}{Book One}{المقالة الاولى}
\AddChapter{book2}{Book Two}{المقالة الثانية}
\AddChapter{ch2.1}{Book Two, Chapter One}{الفصل الاول من المقالة الثانية}
\AddChapter{ch2.2}{Book Two, Chapter Two}{الفصل الثانى من المقالة الثانية}
\AddChapter{ch2.3}{Book Two, Chapter Three}{الفصل الثالث من المقالة الثانية}
\AddChapter{ch2.4}{Book Two, Chapter Four}{الفصل الرابع من المقالة الثانية}
\AddChapter{ch2.5}{Book Two, Chapter Five}{الفصل الخامس من المقالة الثانية}
\AddChapter{ch2.6}{Book Two, Chapter Six}{الفصل السادس من المقالة الثانية}
\AddChapter{ch2.7}{Book Two, Chapter Seven}{الفصل السابع من المقالة الثانية}
\AddChapter{ch2.8}{Book Two, Chapter Eight}{الفصل الثامن من المقالة الثانية}
\AddChapter{ch2.9}{Book Two, Chapter Nine}{الفصل التاسع من المقالة الثانية}
\AddChapter{ch2.10}{Book Two, Chapter Ten}{الفصل العاشر من المقالة الثانية}
\AddChapter{ch2.11}{Book Two, Chapter Eleven}{الفصل الحادى عشر من المقالة الثانية}
\AddChapter{book3}{Book Three}{المقالة الثالثة}
\AddChapter{ch3.1}{Book Three, Chapter One}{الفصل الاول من المقالة الثالثة}
\AddChapter{ch3.2}{Book Three, Chapter Two}{الفصل الثانى من المقالة الثالثة}
\AddChapter{ch3.3}{Book Three, Chapter Three}{الفصل الثالث من المقالة الثالثة}
\AddChapter{book4}{Book Four}{المقالة الرابعة}
\AddChapter{ch4.1}{Book Four, Chapter One}{الفصل الاول من المقالة الرابعة}
\AddChapter{ch4.2}{Book Four, Chapter Two}{الفصل الثانى من المقالة الرابعة}
\AddChapter{ch4.3}{Book Four, Chapter Three}{الفصل الثالث من المقالة الرابعة}
\AddChapter{ch4.4}{Book Four, Chapter Four}{الفصل الرابع من المقالة الرابعة}
\AddChapter{ch4.5}{Book Four, Chapter Five}{الفصل الخامس من المقالة الرابعة}
\AddChapter{book5}{Book Five}{المقالة الخامسة}
\AddChapter{ch5.1}{Book Five, Chapter One}{الفصل الاول من المقالة الخامسة}
\AddChapter{ch5.2}{Book Five, Chapter Two}{الفصل الثانى من المقالة الخامسة}
\AddChapter{ch5.3}{Book Five, Chapter Three}{الفصل الثالث من المقالة الخامسة}
\AddChapter{ch5.4}{Book Five, Chapter Four}{الفصل الرابع من المقالة الخامسة}
\AddChapter{ch5.5}{Book Five, Chapter Five}{الفصل الخامس من المقالة الخامسة}
\AddChapter{ch5.6}{Book Five, Chapter Six}{الفصل السادس من المقالة الخامسة}
\AddChapter{ch5.7}{Book Five, Chapter Seven}{الفصل السابع من المقالة الخامسة}
\AddChapter{thabit}{Thābit ibn Qurra}{ثابت بن قرة}
\AddChapter{words}{Glossary}{الألفاظ}
\AddChapter{corrections}{Corrections}{التصويبات}
\AddChapter{english}{How the English was made}{الترجمة الإنكليزية}
\AddChapter{edition}{Text, sources, and credits}{النص والمصادر}

%% file: front.tex
\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{al-Ṭūsī, On the Cutting Figure}
\Twin\RowC{\ENhead{\Series{\ifBoth ARABIC AND ENGLISH\else READING EDITION IN ENGLISH\fi}}\vskip 9mm\ENhead{\fontsize{22}{27}\selectfont\color{Ink}On the Cutting Figure}\vskip 5pt\ENhead{\fontsize{15}{19}\selectfont\color{Ink}Naṣīr al-Dīn al-Ṭūsī}\ENhead{\fontsize{11}{14}\selectfont\itshape Kitāb al-shakl al-qaṭṭā{\textquoteleft}, 1260}}{\ARhead{\fontsize{13}{15}\selectfont\color{Ochre}النص العربي مع ترجمة إنكليزية}\vskip 4mm\ARhead{\fontsize{33}{46}\selectfont\color{Ink}كتاب الشكل القَطّاع}\ARhead{\fontsize{19}{27}\selectfont\color{Ink}نصير الدين الطوسي}}\EndTwin\Rule\vskip 10pt
\Twin\RowC{\ENpar{Naṣīr al-Dīn al-Ṭūsī (1201–1274) finished this book in May 1260. It is regarded as the first to treat trigonometry as a subject of its own. Its five books lead from compound ratios to the figure of four lines that cut one another, in the plane and on the sphere, and from there to the sine theorem and the rule of tangents, with which all triangles on the sphere are solved.}}{\ARpar{فرغ نصير الدين الطوسي )٥٩٧–٦٧٢ للهجرة( من هذا الكتاب في جمادى الأولى سنة ٦٥٨. ويُعدّ أول كتاب جعل حساب المثلثات علما قائما بنفسه. تبدأ مقالاته الخمس بالنسب المؤلفة، ثم بالشكل الحادث من أربعة خطوط متقاطعة في السطح المستوي وعلى الكرة، وتنتهي إلى الشكل المغني والشكل الظلي، وبهما تُعرف المجهولات في جميع المثلثات الكرية.}}\RowC{\vskip 4pt\FigE{\scalebox{.8}{\LatFig{362}}}\vskip 6pt}{\vskip 4pt\FigA{\scalebox{.8}{\ArFig{362}}}\vskip 6pt}\EndTwin
\CRow{about}{0}{About this book, and how to read it}{عن هذا الكتاب}{0}
\CRow{contents}{0}{Contents}{فهرس المقالات والفصول}{0}
\CRow{theorems}{0}{His main theorems in today’s notation}{أهم نظريات الكتاب بالرموز الحديثة}{0}
\CRow{start}{0}{The text}{نص الكتاب}{0}
\CRow{words}{0}{Glossary, with the words of the old books}{ألفاظ الكتاب وما قاله القدماء فيها}{0}
\CRow{corrections}{0}{Corrections of the text and the figures}{تصويبات النص والأشكال}{0}
\CRow{english}{0}{How the English was made}{كيف صُنعت الترجمة الإنكليزية}{0}
\CRow{edition}{0}{Text, sources, and credits}{النص والمصادر والعمل}{0}
\vfill\Rule\vskip 5pt{\ENset\sffamily\fontsize{9}{11.5}\selectfont\color{Ink}\noindent Generated under the coordination of Floris Alderliefste\par\vskip 2pt\fontsize{7.6}{9.8}\selectfont\noindent Arabic text AI-transcribed from the print of 1891 by Anthropic Claude Opus 5.6 (effort low) and Claude Sonnet 5.6 (effort low), with their differences settled by Claude Opus 5.6 (effort medium). English AI-translated from the Arabic by OpenAI GPT-6.2 Sol (reasoning effort max) and read beside it by Claude Opus 5.6 (effort medium). Corrections, drawings, notes, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{contents}{Contents}{THE PARTS OF THE BOOK}{Contents}{أجزاء الكتاب}{الفهرس}
\CRow{about}{0}{About this book}{عن هذا الكتاب}{0}
\CRow{theorems}{0}{His main theorems in today’s notation}{أهم نظريات الكتاب بالرموز الحديثة}{0}
\CRow{start}{0}{Al-Ṭūsī’s preface}{مقدمة الطوسي}{6}
\CRow{book1}{0}{\textcolor{Ink}{\textbf{Book One.}} On compound ratios and their properties, in fourteen propositions}{المقالة الاولى: فى النسب المؤلفة واحكامها وفيها اربعة عشر شكلا}{7}
\CRow{book2}{0}{\textcolor{Ink}{\textbf{Book Two.}} On the plane cutting figure and the ratios that occur in it, in eleven chapters}{المقالة الثانية: فى الشكل القُطَاع السطحى وما يقع فيه من النسب احد عشر فصلا}{7}
\CRow{ch2.1}{5}{Chapter One. What the plane cutting figure is, with an overview of its forms and ratios}{الفصل الاول: فى ماهية الشكل القطاع السطحى وذكر صوره ونسبه مجملا}{0}
\CRow{ch2.2}{5}{Chapter Two. An outline of the parts of this figure and of the claims about the ratios that occur in it}{الفصل الثانى: فى الاشارة الى اجزآء هذا الشكل والى دعاوى النسب الواقعة فيه}{0}
\CRow{ch2.3}{5}{Chapter Three. Determining the terms of the moods of the first claim}{الفصل الثالث: فى ضبط حدود ضروب الدعوى الاولى}{0}
\CRow{ch2.4}{5}{Chapter Four. Determining the terms of the moods of the second claim}{الفصل الرابع: فى ضبط حدود ضروب الدعوى الثانية}{0}
\CRow{ch2.5}{5}{Chapter Five. Determining the terms of the moods of the third claim}{الفصل الخامس: فى ضبط حدود ضروب الدعوى الثالثة}{0}
\CRow{ch2.6}{5}{Chapter Six. Preliminaries to the proofs of these claims}{الفصل السادس: فى ابتدآء الكلام فى براهين هذه الدعاوى}{0}
\CRow{ch2.7}{5}{Chapter Seven. Proofs for the moods of the first claim}{الفصل السابع: فى اقامة البراهين على ضروب الدعوى الاولى}{0}
\CRow{ch2.8}{5}{Chapter Eight. Proofs for the moods of the second claim}{الفصل الثامن: فى اقامة البراهين على ضروب الدعوى الثانية}{0}
\CRow{ch2.9}{5}{Chapter Nine. Proofs for the moods of the third claim}{الفصل التاسع: فى اقامة البراهين على ضروب الدعوى الثالثة}{0}
\CRow{ch2.10}{5}{Chapter Ten. Counting the claims of this figure, their ratios, and their proofs, and why Ptolemy confined himself to just two moods of the first claim}{الفصل العاشر: فى حصر دعاوى هذا الشكل ونسبها والبراهين عليها وفى علة اقتصار بطلميوس على ضربين من الدعوى الاولى فقط}{0}
\CRow{ch2.11}{5}{Chapter Eleven. The simple ratios in this figure}{الفصل الحادى عشر: فى النسب البسيطة الواقعة فى هذا الشكل}{0}
\CRow{book3}{0}{\textcolor{Ink}{\textbf{Book Three.}} Lemmas for the figure known as the spherical cutting figure, and what is needed to make full use of the figure, in three chapters}{المقالة الثالثة: فى مقدمات الشكل الموسوم بالقطاع الكرى وفيما لا تتم فوآئد الشكل الاّ به ثلثة فصول}{7}
\CRow{ch3.1}{5}{Chapter One. Lemmas for the figure known as the spherical cutting figure}{الفصل الاول: فى مقدمات الشكل الموسوم بالقطاع الكرى}{0}
\CRow{ch3.2}{5}{Chapter Two. How to find the sides and angles of triangles from one another}{الفصل الثانى: فى معرفة اضلاع المثلثات وزوايا بعضها من بعض}{0}
\CRow{ch3.3}{5}{Chapter Three. Some rules without which we cannot make full use of the cutting figure}{الفصل الثالث: فى بعض القوانين التى لا تتم فائدة الشكل القطاع الا بمعرفتها}{0}
\CRow{book4}{0}{\textcolor{Ink}{\textbf{Book Four.}} On the spherical cutting figure and the ratios in it, in five chapters}{المقالة الرابعة: فى الشكل القطاع الكرى والنسب الواقعة فيه وفيه خمسة فصول}{7}
\CRow{ch4.1}{5}{Chapter One. What the spherical cutting figure is, and an outline of the claims about its ratios}{الفصل الاول: فى بيان ماهية الشكل القطاع الكرى والاشارة الى دعاوى النسب الواقعة فيه}{0}
\CRow{ch4.2}{5}{Chapter Two. The general plan of the proofs, and a proof of the mood of the first claim known as Ptolemy’s separation}{الفصل الثانى: فى الاشارة الى البراهين على وجه كلى وفى اقامة البرهان على ضرب من الدعوى الاولى المعروف بتفصيل بطلميوس}{0}
\CRow{ch4.3}{5}{Chapter Three. Proof of the claim known as Ptolemy’s composition}{الفصل الثالث: فى اقامة البرهان على الدعوى المعروفة بتركيب بطلميوس}{0}
\CRow{ch4.4}{5}{Chapter Four. Establishing the ratios in the remaining moods of the claims for the spherical cutting figure}{الفصل الرابع: فى بيان النسب الواقعة فى باقى ضروب الدعاوى الواقعة فى القطاع الكرى}{0}
\CRow{ch4.5}{5}{Chapter Five. What this figure is for, and the close of our discussion of it}{الفصل الخامس: فى الاشارة الى فآئدة هذا الشكل واختتام الكلام فيه}{0}
\CRow{book5}{0}{\textcolor{Ink}{\textbf{Book Five.}} Foundations that take the place of the cutting figure in finding arcs of great circles on the sphere, in seven chapters}{المقالة الخامسة: فى بيان اصول تقوم فى معرفة قسى الدوآئر العظام التى على الكرة مقام الشكل القطاع وهى سبعة فصول}{7}
\CRow{ch5.1}{5}{Chapter One. The properties of angles formed by the intersection of great circles on the surface of the sphere}{الفصل الاول: فى صفة الزوايا الحادثة من تقاطع الدوآئر العظام على سطح الكرة}{0}
\CRow{ch5.2}{5}{Chapter Two. Properties of the triangles formed on the surface of the sphere by intersecting great circles, and an account of their kinds}{الفصل الثانى: فى صفات المثلثات الحادثة فى سطح الكرة من تقاطع الدوآئر العظام وذكر انواعها}{0}
\CRow{ch5.3}{5}{Chapter Three. On the properties of the different kinds of triangles, and how to consider them individually and in general}{الفصل الثالث: فى احكام انواع المثلثات واعتبارها بالخصوص والعموم}{0}
\CRow{ch5.4}{5}{Chapter Four. An outline of how to find the unknown quantities from the known ones in these triangles}{الفصل الرابع: فى الاشارة الى كيفية التوصل من المعلومات الى المجهولات فى هذه المثلثات}{0}
\CRow{ch5.5}{5}{Chapter Five. The figure that suffices, with an explanation of its branches and kinds}{الفصل الخامس: فى الشكل المغني وشرح فروعه وانواعه}{0}
\CRow{ch5.6}{5}{Chapter Six. On the shadow figure, with an explanation of its branches and what follows from it}{الفصل السادس: فى الشكل الظلى وشرح فروعه ولواحقه}{0}
\CRow{ch5.7}{5}{Chapter Seven. How to find unknown quantities from known ones in spherical triangles, continued}{الفصل السابع: فى تمام الكلام فى كيفية التوصل من المعلومات الى المجهولات فى المثلثات القوسيّة}{0}
\CRow{thabit}{0}{From a book by Thābit ibn Qurra}{من مقالة لثابت بن قرة}{7}
\CRow{words}{0}{Glossary, with the words of the old books}{ألفاظ الكتاب وما قاله القدماء فيها}{7}
\CRow{corrections}{0}{Corrections of the text and the figures}{تصويبات النص والأشكال}{0}
\CRow{english}{0}{How the English was made}{كيف صُنعت الترجمة الإنكليزية}{0}
\CRow{edition}{0}{Text, sources, and credits}{النص والمصادر والعمل}{0}
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About This Book}{قبل النص}{عن هذا الكتاب}\Twin
\Row{\textbf{The figure.} Take four straight lines of which every two cut each other. They make a figure with six points, and between the points lie twelve lines. The mathematicians who wrote in Arabic called it \emph{al-shakl al-qaṭṭā{\textquoteleft}}, the cutting figure; today it is the complete quadrilateral. Its lines stand in ratios to one another, and each of these ratios is compounded of two others. The same is true on the sphere of four arcs of great circles, if one takes the sines of the arcs. Menelaus proved this about the year 100, Ptolemy built the calculations of the \emph{Almagest} on it, and for some nine hundred years it was the tool with which astronomers calculated triangles on the sphere.}{\ArLead{الشكل.} إذا تقاطعت أربعة خطوط مستقيمة كل اثنين منها حدث شكل فيه ست نقط، وبين النقط اثنا عشر خطا. سمّاه الرياضيون الذين كتبوا بالعربية الشكل القطّاع، ويسمى اليوم الشكل الرباعي التام. وبين خطوطه نسب، كل واحدة منها مؤلفة من نسبتين أخريين. وكذلك الحال على الكرة في أربع قسي من الدوائر العظام إذا أُخذت جيوب القسي. برهن على ذلك منالاوس نحو سنة ١٠٠ للميلاد، وبنى عليه بطلميوس حساب المجسطي، وظلّ نحو تسعمائة سنة أداة أهل الهيئة في حساب المثلثات الكرية.}
\Row{\textbf{The book.} Al-Ṭūsī first wrote his book about this figure in Persian. A friend asked him for it in Arabic, and on 21 Jumādā I 658 (4 May 1260) the Arabic was finished. He follows the subject to the last case. Book One is about compound ratios. Book Two goes through the forms of the figure in the plane, its claims, and their proofs; when he counts everything, he arrives at 497,664 claims. Book Three prepares the step to the sphere and shows how the sides and angles of triangles in the plane are found from one another. Book Four proves the claims on the sphere.}{\ArLead{الكتاب.} وضع الطوسي كتابه في هذا الشكل بالفارسية أولا، ثم سأله صديق أن ينقله إلى العربية، ففرغ من ذلك في الحادي والعشرين من جمادى الأولى سنة ٦٥٨ )٤ مايو/أيار ١٢٦٠(. وهو يتتبّع المسألة إلى آخر وجوهها. فالمقالة الأولى في النسب المؤلفة. والثانية في صور الشكل في السطح المستوي ودعاويه وبراهينها، وقد أحصى الدعاوى فبلغت ٤٩٧٦٦٤. والثالثة تمهّد للكرة، وتبيّن كيف تُعرف أضلاع المثلثات المستوية وزواياها بعضها من بعض. والرابعة في البرهان على الدعاوى في الكرة.}
\Row{Book Five is about what the moderns, as he calls them, had put in place of the figure around the year 1000: the “figure that suffices”, which is the sine theorem, and the “shadow figure”, the rule of tangents. He gives their proofs one after the other, each under the name of its author, and asks who was first: Abū Naṣr ibn {\textquoteleft}Irāq, Abū al-Wafā{\textquoteright} al-Būzjānī, or al-Khujandī. Then he solves the triangles on the sphere, first the right-angled ones and then all the others, even when only the three sides are known, or only the three angles. The book is regarded as the first to treat trigonometry as a subject of its own.}{والخامسة فيما أقامه المتأخرون، كما يسمّيهم، مقام الشكل القطاع نحو سنة ١٠٠٠ للميلاد: الشكل المغني، وهو قانون الجيوب، والشكل الظلي، وهو قانون الظلال. يورد براهينهم واحدا بعد آخر وينسب كل برهان إلى صاحبه، ويسأل عن السابق منهم: أبو نصر بن عراق أم أبو الوفاء البوزجاني أم الخجندي. ثم يستخرج المجهولات في المثلثات الكرية، في القائمة الزاوية أولا ثم في سائرها، ولو لم يُعلم منها إلا الأضلاع الثلاثة أو الزوايا الثلاث. ويُعدّ هذا الكتاب أول كتاب جعل حساب المثلثات علما قائما بنفسه.}
\Row{\textbf{The author.} Naṣīr al-Dīn al-Ṭūsī was born at Ṭūs in Khurāsān on 18 February 1201 and died near Baghdad on 26 June 1274. He lived for many years in the mountain fortresses of the Ismā{\textquoteleft}īlīs. When the Mongols took them in 1256, he entered the service of Hülegü, and in 1259, a year before he finished this book, the building of his observatory at Marāgha began. He wrote on logic, ethics, theology, and astronomy, and he edited the works of the Greek mathematicians anew.}{\ArLead{المؤلف.} ولد نصير الدين الطوسي بطوس من خراسان في ١١ جمادى الأولى سنة ٥٩٧ )١٨ فبراير/شباط ١٢٠١(، وتوفي قرب بغداد في ١٨ ذي الحجة سنة ٦٧٢ )٢٦ يونيو/حزيران ١٢٧٤(. عاش سنين طويلة في قلاع الإسماعيلية، فلما أخذها المغول سنة ١٢٥٦ دخل في خدمة هولاكو، وفي سنة ١٢٥٩، قبل فراغه من هذا الكتاب بسنة، بُدئ ببناء مرصده في مراغة. وله تصانيف في المنطق والأخلاق والكلام والهيئة، وحرّر كتب الرياضيين اليونانيين تحريرا جديدا.}
\Row{\textbf{This edition.} The Arabic is that of the print of 1891. Alexandre Carathéodory brought it out at Constantinople, together with a French translation, from a single manuscript that was copied in 1278. The print has very many misprints. Here 406 places are corrected; \Go{corrections}{a list} at the end of the book names them all. The number in the margin is the page of the print. \Sl{}Angle brackets\Sr{} enclose words that are missing there. The drawings were made anew after those of the print.}{\ArLead{هذه النشرة.} النص العربي هو نص طبعة سنة ١٨٩١، وقد أخرجها ألكسندر كاراتيودوري في القسطنطينية مع ترجمة فرنسية، واعتمد على مخطوطة واحدة نُسخت سنة ١٢٧٨ للميلاد. وفي المطبوع أخطاء كثيرة جدا، صُحّح منها هنا ٤٠٦ موضعا، وهي مثبتة كلها في آخر الكتاب. والأرقام في الهامش صفحات المطبوع، وما بين القوسين \Sr{}\Sl{} ساقط منه. ورُسمت الأشكال من جديد على مثال أشكاله.}
\Row{\textbf{Sines and shadows.} When al-Ṭūsī says sine, he means a line: half the chord of twice the arc, in a circle whose radius is sixty or one. The whole sine is the radius. The complement of an arc is what it lacks to a quarter circle, so the sine of the complement is our cosine. The shadow is our tangent.}{\ArLead{الجيوب والأظلال.} إذا قال الطوسي الجيب أراد خطا لا عددا، وهو نصف وتر ضعف القوس في دائرة نصف قطرها ستون أو واحد. والجيب كله هو نصف القطر. وتمام القوس ما ينقصها عن ربع الدائرة. والظل هو الذي لا يزال يُعرف بهذا الاسم.}
\Row{\textbf{The letters.} The points are named with the letters of the Arabic alphabet in its old order. In the English they are:}{\ArLead{الحروف.} تُسمّى النقط بحروف الهجاء على ترتيب أبجد. ويقابلها في الترجمة الإنكليزية:}
\Letters{\vbox{\hbox{\hbox to 4.6mm{\hss \Pt{A}\hss}\hbox to 4.6mm{\hss \Pt{B}\hss}\hbox to 4.6mm{\hss \Pt{G}\hss}\hbox to 4.6mm{\hss \Pt{D}\hss}\hbox to 4.6mm{\hss \Pt{E}\hss}\hbox to 4.6mm{\hss \Pt{W}\hss}\hbox to 4.6mm{\hss \Pt{Z}\hss}\hbox to 4.6mm{\hss \Pt{H}\hss}\hbox to 4.6mm{\hss \Pt{T}\hss}\hbox to 4.6mm{\hss \Pt{Y}\hss}\hbox to 4.6mm{\hss \Pt{K}\hss}\hbox to 4.6mm{\hss \Pt{L}\hss}\hbox to 4.6mm{\hss \Pt{M}\hss}\hbox to 4.6mm{\hss \Pt{N}\hss}\hbox to 4.6mm{\hss \Pt{S}\hss}\hbox to 4.6mm{\hss \Pt{O}\hss}\hbox to 4.6mm{\hss \Pt{F}\hss}}\kern 5pt\hbox{\hbox to 4.6mm{\hss \AR{ا}\hss}\hbox to 4.6mm{\hss \AR{ب}\hss}\hbox to 4.6mm{\hss \AR{ج}\hss}\hbox to 4.6mm{\hss \AR{د}\hss}\hbox to 4.6mm{\hss \AR{ه}\hss}\hbox to 4.6mm{\hss \AR{و}\hss}\hbox to 4.6mm{\hss \AR{ز}\hss}\hbox to 4.6mm{\hss \AR{ح}\hss}\hbox to 4.6mm{\hss \AR{ط}\hss}\hbox to 4.6mm{\hss \AR{ي}\hss}\hbox to 4.6mm{\hss \AR{ك}\hss}\hbox to 4.6mm{\hss \AR{ل}\hss}\hbox to 4.6mm{\hss \AR{م}\hss}\hbox to 4.6mm{\hss \AR{ن}\hss}\hbox to 4.6mm{\hss \AR{س}\hss}\hbox to 4.6mm{\hss \AR{ع}\hss}\hbox to 4.6mm{\hss \AR{ف}\hss}}}}{\vbox{\hbox{\hbox to 4.6mm{\hss \AR{ف}\hss}\hbox to 4.6mm{\hss \AR{ع}\hss}\hbox to 4.6mm{\hss \AR{س}\hss}\hbox to 4.6mm{\hss \AR{ن}\hss}\hbox to 4.6mm{\hss \AR{م}\hss}\hbox to 4.6mm{\hss \AR{ل}\hss}\hbox to 4.6mm{\hss \AR{ك}\hss}\hbox to 4.6mm{\hss \AR{ي}\hss}\hbox to 4.6mm{\hss \AR{ط}\hss}\hbox to 4.6mm{\hss \AR{ح}\hss}\hbox to 4.6mm{\hss \AR{ز}\hss}\hbox to 4.6mm{\hss \AR{و}\hss}\hbox to 4.6mm{\hss \AR{ه}\hss}\hbox to 4.6mm{\hss \AR{د}\hss}\hbox to 4.6mm{\hss \AR{ج}\hss}\hbox to 4.6mm{\hss \AR{ب}\hss}\hbox to 4.6mm{\hss \AR{ا}\hss}}\kern 5pt\hbox{\hbox to 4.6mm{\hss \Pt{F}\hss}\hbox to 4.6mm{\hss \Pt{O}\hss}\hbox to 4.6mm{\hss \Pt{S}\hss}\hbox to 4.6mm{\hss \Pt{N}\hss}\hbox to 4.6mm{\hss \Pt{M}\hss}\hbox to 4.6mm{\hss \Pt{L}\hss}\hbox to 4.6mm{\hss \Pt{K}\hss}\hbox to 4.6mm{\hss \Pt{Y}\hss}\hbox to 4.6mm{\hss \Pt{T}\hss}\hbox to 4.6mm{\hss \Pt{H}\hss}\hbox to 4.6mm{\hss \Pt{Z}\hss}\hbox to 4.6mm{\hss \Pt{W}\hss}\hbox to 4.6mm{\hss \Pt{E}\hss}\hbox to 4.6mm{\hss \Pt{D}\hss}\hbox to 4.6mm{\hss \Pt{G}\hss}\hbox to 4.6mm{\hss \Pt{B}\hss}\hbox to 4.6mm{\hss \Pt{A}\hss}}}}
\Row{The print writes \emph{dāl} as \AR{ء} and \emph{zāy} as \AR{ر}; here they have their usual form. Where he numbers cases with these letters, the English has (1), (2), (3).}{وقد رُسمت الدال في المطبوع ء والزاي ر، وهما هنا على صورتهما المعتادة. وحيث عدّد المصنف الوجوه بهذه الحروف وُضعت في الإنكليزية أرقام.}
\EndTwin
\Ptitle{theorems}{His main theorems in today’s notation}{BEFORE THE TEXT}{His Main Theorems in Today’s Notation}{قبل النص}{أهم نظريات الكتاب بالرموز الحديثة}\Twin\Row{The letters are those of his figures. \Pt{D} lies on \Pt{AB} and \Pt{E} on \Pt{AG}, and \Pt{Z} is the point where \Pt{BE} and \Pt{GD} cross. In Book Five the triangle \Pt{ABG} has its right angle at \Pt{B}, except in the first theorem, which holds for every triangle. The radius of the sphere is 1. The number in front is the page of the print where he says it.}{الحروف حروف أشكاله: \Over{د} على \Over{اب}، و\Over{ه} على \Over{اج}، و\Over{ز} حيث يتقاطع \Over{به} و\Over{جد}. وفي المقالة الخامسة زاوية \Over{ب} من مثلث \Over{ابج} قائمة، إلا في النظرية الأولى منها، فهي عامة في كل مثلث. ونصف قطر الكرة واحد. والرقم في طرف السطر صفحة المطبوع التي ذكرها فيها.}\EndTwin\vskip 6pt
\WideSub{Book One}{المقالة الأولى}
\ThRow{\ToPage{3}{3}{3}}{Compounding}{\frac AB=\frac AG\cdot\frac GB}{تأليف النسبة}
\ThRow{\ToPage{9}{8}{9}}{The six magnitudes}{\frac AB=\frac GD\cdot\frac EW\ \Longleftrightarrow\ ADW=BGE}{المقادير الستة}
\ThRow{\ToPage{12}{12}{12}}{One of the ratios that go with it}{\frac AG=\frac BD\cdot\frac EW=\frac BW\cdot\frac ED}{إحدى النسب المتلازمة}
\WideSub{Book Two}{المقالة الثانية}
\ThRow{\ToPage{30}{30}{30}}{First claim: Ptolemy’s separation}{\frac{BD}{DA}=\frac{BZ}{ZE}\cdot\frac{EG}{GA}}{الدعوى الأولى: تفصيل بطلميوس}
\ThRow{\ToPage{45}{45}{45}}{Ptolemy’s composition}{\frac{BA}{AD}=\frac{BE}{EZ}\cdot\frac{ZG}{GD}}{تركيب بطلميوس}
\ThRow{\ToPage{32}{32}{32}}{Second claim}{\frac{AB}{BE}=\frac{AD}{DG}\cdot\frac{GZ}{ZE}}{الدعوى الثانية}
\ThRow{\ToPage{33}{32}{33}}{Third claim}{\frac{AB}{GZ}=\frac{AE}{DZ}\cdot\frac{DB}{GE}}{الدعوى الثالثة}
\WideSub{Book Three}{المقالة الثالثة}
\ThRow{\ToPage{47}{47}{47}}{The chord \Pt{BG}, cut in \Pt{E} by the diameter through \Pt{A}}{\frac{BE}{EG}=\frac{\sin BA}{\sin AG}}{وتر \Over{بج} يقطعه القطر المار بنقطة \Over{ا} على \Over{ه}}
\ThRow{\ToPage{53}{53}{53}}{The foot \Pt{D} of the perpendicular from \Pt{A}}{BD=\frac{BA^2+BG^2-AG^2}{2\,BG}}{مسقط العمود من \Over{ا}، وهو \Over{د}}
\ThRow{\ToPage{53}{53}{53}}{Sine theorem in the plane}{\frac{AB}{AG}=\frac{\sin G}{\sin B}}{قانون الجيوب في السطح المستوي}
\ThRow{\ToPage{56}{56}{56}}{Two arcs from their sum and the ratio of their sines}{\frac{\tan\frac12(BA-AG)}{\tan\frac12(BA+AG)}=\frac{\sin BA-\sin AG}{\sin BA+\sin AG}}{معرفة قوسين من مجموعهما ونسبة جيبيهما}
\WideSub{Book Four}{المقالة الرابعة}
\ThRow{\ToPage{65}{65}{65}}{Separation on the sphere}{\frac{\sin BD}{\sin DA}=\frac{\sin BZ}{\sin ZE}\cdot\frac{\sin EG}{\sin GA}}{التفصيل على الكرة}
\ThRow{\ToPage{70}{70}{70}}{Composition on the sphere}{\frac{\sin BA}{\sin AD}=\frac{\sin BE}{\sin EZ}\cdot\frac{\sin ZG}{\sin GD}}{التركيب على الكرة}
\WideSub{Book Five}{المقالة الخامسة}
\ThRow{\ToPage{108}{108}{108}}{The figure that suffices, for every triangle}{\frac{\sin AB}{\sin G}=\frac{\sin BG}{\sin A}=\frac{\sin GA}{\sin B}}{الشكل المغني في كل مثلث}
\ThRow{\ToPage{122}{121}{122}}{Its first branch}{\cos AG=\cos AB\cdot\cos BG}{فرعه الأول}
\ThRow{\ToPage{124}{124}{124}}{Its second branch}{\cos A=\cos BG\cdot\sin G}{فرعه الثاني}
\ThRow{\ToPage{127}{126}{127}}{The shadows of an arc and its complement}{\tan x\cdot\tan(90^\circ-x)=1}{ظل القوس وظل تمامها}
\ThRow{\ToPage{126}{126}{126}}{The shadow figure}{\sin AB=\frac{\tan BG}{\tan A}}{الشكل الظلي}
\ThRow{\ToPage{137}{134}{137}}{Its first branch}{\cos A=\frac{\tan AB}{\tan AG}}{فرعه الأول}
\ThRow{\ToPage{138}{134}{138}}{Its second branch}{\cos AG=\frac1{\tan A\cdot\tan G}}{فرعه الثاني}
\clearpage

%% file: body.tex
\RowC{\ENcen{\Drop{start}{0}{Al-Ṭūsī’s preface}\PrEn{2}In the name of God, the Compassionate, the Merciful.}}{\ARcen{\PrAr{2}بسم الله الرحمن الرحيم}}
\RowC{\ENcen{My success comes from God alone; in Him I put my trust.}}{\ARcen{وما توفيقى الا بالله عليه توكلت}}
\Row{Praise be to God, who brings into being realities beyond counting in an outpouring of goodness, and who lodges subtleties of great worth in the slightest of things. I praise Him for uncovering what is hidden and bringing ease in place of hardship, and I call down blessings on His Prophet of high renown and on his household, people of piety and righteousness.}{الحمد لله مبدع الحقايق الخارجة عن الحصر افاضة للخير ومودع الدقائق الجليلة القدر فى الشئ النزر احمده على كشف السر وتبديل اليسر بالعسر واصلى على نبيه الرفيع الذكر وعلى اله اهل التقوى والبر}
\Row{Now, some time ago I wrote a book bringing together and setting in order the claims and proofs of the figure known as the cutting figure, with a supplement on what can take its place and what bears on it. I wrote it in Persian. One of my friends among the students of the subject asked me to put it into Arabic. I agreed to his request, left out some of the extra material, and asked God Most High for help. He is the best to grant success and give aid.}{وبعد فقد كنت عملت فيما مضى من الزمان كتابا جامعاً لضبط دعاوى الشكل المعروف بالقطاع وبراهينه مذيلاً بما ينوب عنه ويتعلق به وكان ذلك باللسان الفارسى فسألنى بعض الاصدقاء من طلبة العلم ان انقله الى اللسان العربى فاجبته الى ذلك وحذفت عنه بعض الزوائد واستعنت الله تعالى انه خير موفق ومعين}
\Row{I say that this work comprises five books, each containing a number of propositions and chapters.}{اقول هذا الكتاب مشتمل على خمس مقالات كل واحدة منها تتضمن عدة اشكال وفصول}
\Row{The first book deals with compound ratios and their properties and contains fourteen propositions.}{المقالة الاولى منها تشتمل على النسب المؤلفة واحكامها وهى متضمنة لاربعة عشر شكلا}
\Row{The second book is on the plane cutting figure and the ratios that occur in it. It has eleven chapters.}{والمقالة الثانية فى الشكل القطاع السطحى والنسب الواقعة فيها وهى احد عشر فصلا}
\Row{The third book is on the lemmas for the spherical cutting figure and on the things without which the figure cannot be put to full use. It has three chapters.}{والمقالة الثالثة فى مقدمات القطاع الكرى وفيما لا يتم فوائد الشكل الا بها ثلثة فصول}
\Row{The fourth book is on the spherical cutting figure and the ratios that occur in it. It has five chapters.}{والمقالة الرابعة فى القطاع الكرى والنسب الواقعة فيها خمسة فصول}
\Row{The fifth book sets out principles that take the place of the cutting figure in finding arcs of great circles. It has seven chapters.}{والمقالة الخامسة فى بيان اصول تنوب عن الشكل القطاع فى معرفة قسى الدوائر العظام سبعة فصول}
\HeadB{0}{book1}{Book One: On compound ratios and their properties, in fourteen propositions}{\PrEn{3}Book One}{On compound ratios and their properties, in fourteen propositions}{\PrAr{3}المقالة الاولى}{فى النسب المؤلفة واحكامها وفيها اربعة عشر شكلا}
\HeadD{sec1}{Foundation}{Foundation}{قاعدة}{}
\Row{Just as we cannot fully measure discrete quantity unless it takes on some of the properties that go with continuous quantity, as when we assume it can be split without end, so we cannot measure continuous quantity unless it takes on some of the properties that go with discrete quantity: we assume it is made up of stipulated units with which to measure those magnitudes. How a property that goes with one kind comes to apply to the other is a matter outside this science.}{كما ان تقدير الكمية المنفصلة لا يتم الا بعروض بعض لوازم الكمية المتصلة لها مثل فرض تجزيتها الى غير النهاية كذلك لا يتأتى تقدير الكمية المتصلة الا بعروض بعض لوازم الكمية المنفصلة لها وهو فرض تركبها من آحاد مفروضة تقدر بها تلك المقادير اما كيفية عروض لازم احد النوعين للاخر فممّا يتعلق بغير هذا العلم}
\HeadD{sec2}{Reminder}{Reminder}{تذكرة}{}
\Row{(On defining the compounding and splitting of ratios) At the beginning of Book Six of the \emph{Elements}, Euclid says that a ratio is said to be compounded of ratios when their sizes, multiplied by one another, produce a certain ratio. Ratios are said to be split into ratios when dividing the ratios by one another produces certain ratios.}{)لتحديد التأليف والتجزية فى النسب( ذكر فى صدر المقالة السادسة من كتاب الاصول لأوقليدس ان النسبة يقال انها مؤلفة من نسب متى كانت اقدار النسب اذا ضوعفت بعضها ببعض فعلت نسبة ما ويقال النسب انها تنقسم الى نسب اذا كانت النسب متى جزيت بعضها ببعض احدثت نسبا ما}
\HeadE{Having laid these foundations, I say:}{وبعد تقديم هذه القواعد اقول}
\HeadD{sec3}{Proposition 1}{Proposition 1}{شكل )\Over{ا}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{19}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{19}}}\hfil}\vskip 2pt}}
\Row{Take any three magnitudes that have ratios to one another, by which I mean magnitudes of the same kind. The ratio of any one of them to another is compounded of the ratio of that one to the third and the ratio of the third to the other magnitude just mentioned.}{كل ثلثة مقادير لبعضها الى بعض نسبة اعنى التى تكون من جنس واحد فنسبة كل واحد منها الى اخر مؤلفة من نسبة ذلك الواحد الى ثالثها ومن نسبة ثالثها الى ذلك الاخر المذكور}
\Row{Let the three magnitudes \Pt{A}, \Pt{B}, and \Pt{G} be of the same kind. I say that the ratio of \Pt{A} to \Pt{B} is compounded of the ratio of \Pt{A} to \Pt{G} and the ratio of \Pt{G} to \Pt{B}. The ratio of \Pt{A} to \Pt{G} is also compounded of the ratio of \Pt{A} to \Pt{B} and the ratio of \Pt{B} to \Pt{G}. Likewise, the ratio of \Pt{B} to \Pt{G} is compounded of the ratio of \Pt{B} to \Pt{A} and the ratio of \Pt{A} to \Pt{G}. And so on. Let us show that the ratio of \Pt{A} to \Pt{B} is compounded of the ratio of \Pt{A} to \Pt{G} and the ratio of \Pt{G} to \Pt{B}, so the other cases can be treated in the same way.}{فليكن مقادير \Over{ا} \Over{ب} \Over{ج} الثلثة من جنس واحد فاقول ان نسبة \Over{ا} الى \Over{ب} \PrAr{4}مؤلفة من نسبة \Over{ا} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{ب} وايضا نسبة \Over{ا} الى \Over{ج} مؤلفة من نسبة \Over{ا} الى \Over{ب} ومن نسبة \Over{ب} الى \Over{ج} وكذلك نسبة \Over{ب} الى \Over{ج} مؤلفة من نسبة \Over{ب} الى \Over{ا} ومن نسبة \Over{ا} الى \Over{ج} وعلى هذا القياس ولنبين كون نسبة \Over{ا} الى \Over{ب} مؤلفة من نسبة \Over{ا} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{ب} ليقاس عليه ما عداه}
\Row{Proof: Let us take a unit with which to measure these magnitudes. Let the unit measure a magnitude \Pt{E} as \Pt{A} measures \Pt{G}, a magnitude \Pt{Z} as \Pt{G} measures \Pt{B}, and a magnitude \Pt{H} as \Pt{A} measures \Pt{B}. Then \Pt{E} is the size of the ratio of \Pt{A} to \Pt{G}, \Pt{Z} the size of the ratio of \Pt{G} to \Pt{B}, and \Pt{H} the size of the ratio of \Pt{A} to \Pt{B}. That is because every ratio shares its name with the number that the unit measures in the same way that the first of the two terms of that ratio measures the second. The number that shares the ratio’s name is its size.}{برهانه نفرض واحدا به نقدر هذه المقادير ولنقدر ذلك الواحد مقدار \Over{ه} كتقدير \Over{ا} لـ\Over{ج} ومقدار \Over{ز} كتقدير \Over{ج} لـ\Over{ب} ومقدار \Over{ح} كتقدير \Over{ا} لـ\Over{ب} فـ\Over{ه} هو مقدار نسبة \Over{ا} الى \Over{ج} و \Over{ز} مقدار نسبة \Over{ج} الى \Over{ب} و \Over{ح} مقدار نسبة \Over{ا} الى \Over{ب} وذلك لكون كل نسبة سمية للعدد الذى يقدره الواحد كتقدير الاول من حدى تلك النسبة للثانى والعدد السمى للنسبة هو مقدارها}
\Row{We have said that compounding one ratio with another means scaling the size of one by the size of the other, and that scaling one number by another means multiplying one by the other. So the claim comes down to this: \Pt{H} itself is the product of \Pt{E} and \Pt{Z}.}{وقد ذكرنا ان تأليف نسبة بنسبة هو تضعيف قدر احديهما بقدر الاخرى وتضعيف العدد بعدد اخر هو ضرب احدهما فى الاخر فاذن حاصل الدعوى هو ان \Over{ح} بعينه هو الحاصل من ضرب \Over{ه} فى \Over{ز}}
\Row{Here is why. The ratio of \Pt{A} to \Pt{G} is the ratio of the unit to \Pt{E}, and inversely the ratio of \Pt{G} to \Pt{A} is the ratio of \Pt{E} to the unit. The ratio of \Pt{A} to \Pt{B} is the ratio of the unit to \Pt{H}. So by equality in order, the ratio of \Pt{G} to \Pt{B} is the ratio of \Pt{E} to \Pt{H}. But the ratio of \Pt{G} to \Pt{B} is the ratio of the unit to \Pt{Z}, so the ratio of the unit to \Pt{Z} is the ratio of \Pt{E} to \Pt{H}. The product of the unit and \Pt{H} is equal to the product of \Pt{E} and \Pt{Z}, and the product of the unit and any magnitude is that very magnitude. So \Pt{H} itself is the product of \Pt{E} and \Pt{Z}. Thus the ratio of \Pt{A} to \Pt{B} is what we get by compounding the ratio of \Pt{A} to \Pt{G} with the ratio of \Pt{G} to \Pt{B}. The ratio of \Pt{A} to \Pt{B} is therefore compounded of the ratios of \Pt{A} to \Pt{G} and \Pt{G} to \Pt{B}, and that is what we wanted.}{وذلك كذلك لان نسبة \Over{ا} الى \Over{ج} كانت كنسبة الواحد الى \Over{ه} وبالخلاف نسبة \Over{ج} الى \Over{ا} كنسبة \Over{ه} الى الواحد وكانت نسبة \Over{ا} الى \Over{ب} كنسبة الواحد الى \Over{ح} فبالمساواة المنتظمة نسبة \Over{ج} الى \Over{ب} كنسبة \Over{ه} الى \Over{ح} لكن نسبة \Over{ج} الى \Over{ب} كنسبة الواحد الى \Over{ز} فنسبة الواحد الى \Over{ز} كنسبة \Over{ه} الى \Over{ح} والحاصل من ضرب الواحد فى \Over{ح} كالحاصل من ضرب \Over{ه} فى \Over{ز} والحاصل من ضرب الواحد فى كل مقدار هو ذلك المقدار بعينه فاذن \Over{ح} بعينه هو الحاصل من ضرب \Over{ه} فى \Over{ز} فاذن نسبة \Over{ا} الى \Over{ب} هى الحاصلة من تأليف نسبة \Over{ا} الى \Over{ج} بنسبة \Over{ج} الى \Over{ب} فنسبة \Over{ا} الى \Over{ب} مؤلفة من نسبتى \Over{ا} الى \Over{ج} و \Over{ج} الى \Over{ب} وذلك ما اردناه}
\Row{We can show this in the same way in the other forms. If the two ratios being compounded are equal, the compound ratio is said to be either one of them taken twice.}{وبمثله نبين فى غيرها من الصور وان تساوت النسبتان الواقعتان فى التاليف قيل ان النسبة المؤلفة هى احديهما مثناة بالتكرير}
\HeadD{sec4}{Proposition 2}{Proposition 2}{شكل )\Over{ب}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{24}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{24}}}\hfil}\vskip 2pt}}
\Row{Now let us take the converse of the claim. For any three magnitudes of the same kind, if we compound the ratio of the first to the second with the ratio of the second to the third, the result is the ratio of the first to the third. Let \Pt{A}, \Pt{B}, and \Pt{G} be the three magnitudes. Let \Pt{A} be to \Pt{B} as the unit is to \Pt{E}, and \Pt{B} to \Pt{G} as the unit is to \Pt{Z}. Multiply \Pt{E} by \Pt{Z} to get \Pt{H}. I say that \Pt{H} is the size of the ratio of \Pt{A} to \Pt{G}.}{وايضا نعكس الدعوى ونقول كل ثلثة مقادير متجانسة الفت نسبة الاول منها الى الثانى بنسبة الثانى الى الثالث كان الحاصل هو نسبة الاول الى الثالث \PrAr{5}وليكن \Over{ا} \Over{ب} \Over{ج} هى المقادير الثلثة ولتكن نسبة \Over{ا} الى \Over{ب} كنسبة الواحد الى \Over{ه} ونسبة \Over{ب} الى \Over{ج} كنسبة الواحد الى \Over{ز} ولنضعف \Over{ه} بـ\Over{ز} وليحصل \Over{ح} اقول فـ\Over{ح} هو مقدار نسبة \Over{ا} الى \Over{ج}}
\Row{Proof: \Pt{E} is a magnitude that gives \Pt{E} itself when multiplied by the unit, and that gives \Pt{H} when multiplied by \Pt{Z}. So the ratio of the two rectangles \Pt{E} and \Pt{H} is the ratio of their sides, by which I mean the unit and \Pt{Z}. But the unit is to \Pt{Z} as \Pt{B} is to \Pt{G}, so \Pt{E} is to \Pt{H} as \Pt{B} is to \Pt{G}. The unit is to \Pt{E} as \Pt{A} is to \Pt{B}. By equality in order, then, the unit is to \Pt{H} as \Pt{A} is to \Pt{G}. So \Pt{H}, the product of \Pt{E} and \Pt{Z}, is the size of the ratio of \Pt{A} to \Pt{G}, and that is what we wanted.}{برهانه \Over{ه} هو مقدار اذا ضرب فى الواحد حصل منه \Over{ه} بعينه واذا ضرب فى \Over{ز} حصل منه \Over{ح} فنسبة سطحى \Over{ه} \Over{ح} كنسبة ضلعيهما اعنى الواحد و \Over{ز} ولكن نسبة الواحد الى \Over{ز} كنسبة \Over{ب} الى \Over{ج} فنسبة \Over{ه} الى \Over{ح} كنسبة \Over{ب} الى \Over{ج} وكانت نسبة الواحد الى \Over{ه} كنسبة \Over{ا} الى \Over{ب} فبالمساواة المنتظمة نسبة الواحد الى \Over{ح} كنسبة \Over{ا} الى \Over{ج} فـ\Over{ح} الحاصل من \Over{ه} فى \Over{ز} هو مقدار نسبة \Over{ا} الى \Over{ج} وذلك ما اردناه}
\Row{Put another way, \Pt{E} is the size of the ratio of \Pt{A} to \Pt{B}, \Pt{Z} is the size of the ratio of \Pt{B} to \Pt{G}, and \Pt{H} is the product of \Pt{Z} and \Pt{E}. The unit measures the multiplier in the same way that the multiplicand measures the product. The unit therefore measures \Pt{E} as \Pt{Z} measures \Pt{H}. The unit measures \Pt{E} as \Pt{A} measures \Pt{B}, so the ratio of \Pt{Z} to \Pt{H} is the ratio of \Pt{A} to \Pt{B}. The ratio of the unit to \Pt{Z} is the ratio of \Pt{B} to \Pt{G}, so by disturbed equality the ratio of the unit to \Pt{H} is the ratio of \Pt{A} to \Pt{G}.}{وبعبارة اخرى \Over{ه} هى مقدار نسبة \Over{ا} الى \Over{ب} و \Over{ز} هى مقدار نسبة \Over{ب} الى \Over{ج} و \Over{ح} هى الحاصل من ضرب \Over{ز} \Over{ه} والواحد يعد المضروب فيه مثل ما يعد المضروب الحاصل من الضرب والواحد يعد \Over{ه} كما يعد \Over{ز} \Over{ح} وكان الواحد يعد \Over{ه} كما يعد \Over{ا} \Over{ب} فنسبة \Over{ز} الى \Over{ح} كنسبة \Over{ا} الى \Over{ب} وكانت نسبة الواحد الى \Over{ز} كنسبة \Over{ب} الى \Over{ج} فبالمساواة المضطربة نسبة الواحد الى \Over{ح} كنسبة \Over{ا} الى \Over{ج}}
\Row{Therefore the size of the ratio of \Pt{A} to \Pt{G} is \Pt{H} itself, the product of \Pt{E} and \Pt{Z}—that is, the product of the ratio of \Pt{A} to \Pt{B} and the ratio of \Pt{B} to \Pt{G}. Thus multiplying the ratio of \Pt{A} to \Pt{B} by the ratio of \Pt{B} to \Pt{G} gives the ratio of \Pt{A} to \Pt{G}, and that is what we wanted.}{فمقدار نسبة \Over{ا} الى \Over{ج} هو \Over{ح} بعينه الذى هو الحاصل من ضرب \Over{ه} فى \Over{ز} اعنى من ضرب نسبة \Over{ا} الى \Over{ب} فى نسبة \Over{ب} الى \Over{ج} فالحاصل من ضرب نسبة \Over{ا} الى \Over{ب} فى نسبة \Over{ب} الى \Over{ج} هو نسبة \Over{ا} الى \Over{ج} وذلك ما اردناه}
\HeadD{sec5}{Proposition 3}{Proposition 3}{شكل )\Over{ج}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{29}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{29}}}\hfil}\vskip 2pt}}
\Row{The same property holds when we go beyond three magnitudes. Let \Pt{A}, \Pt{B}, \Pt{G}, and \Pt{D} be four magnitudes of the same kind. I say that the ratio of \Pt{A} to \Pt{D} is compounded of the ratio of \Pt{A} to \Pt{B}, the ratio of \Pt{B} to \Pt{G}, and the ratio of \Pt{G} to \Pt{D}.}{وهذا الحكم فيما نزيد من المقادير على الثلثة ثابت فليكن \Over{ا} \Over{ب} \Over{ج} \Over{د} اربعة مقادير من جنس واحد اقول فنسبة \Over{ا} الى \Over{د} مؤلفة من نسبة \Over{ا} الى \Over{ب} ومن نسبة \Over{ب} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{د}}
\Row{Proof: The ratio of \Pt{A} to \Pt{G} is compounded of the ratio of \Pt{A} to \Pt{B} and the ratio of \Pt{B} to \Pt{G}, as we have seen. Now \Pt{A}, \Pt{G}, and \Pt{D} are three magnitudes of the same kind, so the ratio of \Pt{A} to \Pt{D} is compounded of the ratio of \Pt{A} to \Pt{G}, which is compounded of the two ratios just mentioned, and the ratio of \Pt{G} to \Pt{D}. Thus the ratio of \Pt{A} to \Pt{D} is compounded of the three ratios just mentioned.}{برهانه نسبة \Over{ا} الى \Over{ج} مؤلفة من نسبة \Over{ا} الى \Over{ب} ومن نسبة \Over{ب} الى \Over{ج} لما مرّ و \Over{ا} \Over{ج} \Over{د} ثلثة مقادير من جنس واحد فنسبة \Over{ا} الى \Over{د} مؤلفة من نسبة \Over{ا} الى \Over{ج} التى هى مؤلفة من النسبتين المذكورتين ومن نسبة \Over{ج} الى \Over{د} \PrAr{6}فاذن نسبة \Over{ا} الى \Over{د} مؤلفة من النسب الثلث المذكورة}
\Row{The same reasoning applies to the converse. The number of ratios is always one less than the number of magnitudes that are their terms, when the magnitudes are shared between successive ratios. When all these ratios are equal, it is customary to say that the ratio of the first to the last is the ratio of the first to the second taken three times, four times, or as many times as the number of ratios requires.}{وهكذا القول فى عكسه ويكون ابدا عدد النسب اقل من عدد المقادير التى هى حدودها بواحد وذلك عند كون المقادير مشتركة وقد جرت العادة عند تساوى جميع هذه النسب ان يقال نسبة الاول الى الاخير كنسبة الاول الى الثانى مثلثة او مربعة بالتكرير او غير ذلك مما يقتضيه عدد تلك النسب}
\HeadD{sec6}{Proposition 4}{Proposition 4}{شكل )\Over{د}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{33}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{33}}}\hfil}\vskip 2pt}}
\Row{If a ratio is compounded of ratios, every ratio equal to it is also compounded of the same number of ratios, equal in size to those ratios. Let the ratio of \Pt{A} to \Pt{B} be compounded of two ratios, the ratio of \Pt{A} to \Pt{G} and the ratio of \Pt{G} to \Pt{B}. Let \Pt{D} be to \Pt{E} as \Pt{A} is to \Pt{B}. I say that the ratio of \Pt{D} to \Pt{E} is also compounded of two ratios equal to the two just mentioned.}{اذا كانت نسبة مؤلفة من نسب فكل نسبة تساويها تكون ايضاً مؤلفة من نسب مساوية لتلك النسب بالعدد والمقدار فليكن نسبة \Over{ا} الى \Over{ب} مؤلفة من نسبتين نسبة \Over{ا} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{ب} وليكن نسبة \Over{د} الى \Over{ه} كنسبة \Over{ا} الى \Over{ب} اقول فنسبة \Over{د} الى \Over{ه} ايضاً مؤلفة من نسبتين مساويتين للنسبتين المذكورتين}
\Row{Proof: Let the ratio of \Pt{A} to \Pt{G} be the ratio of \Pt{D} to \Pt{Z}. Inversely, the ratio of \Pt{G} to \Pt{A} is the ratio of \Pt{Z} to \Pt{D}. The ratio of \Pt{A} to \Pt{B} is the ratio of \Pt{D} to \Pt{E}, so by equality in order the ratio of \Pt{G} to \Pt{B} is the ratio of \Pt{Z} to \Pt{E}. Thus the ratio of \Pt{D} to \Pt{Z} is the ratio of \Pt{A} to \Pt{G}, and the ratio of \Pt{Z} to \Pt{E} is the ratio of \Pt{G} to \Pt{B}. The ratio of \Pt{D} to \Pt{E} is compounded of the ratio of \Pt{D} to \Pt{Z} and the ratio of \Pt{Z} to \Pt{E}, which equal the two just mentioned, and that is what we wanted.}{برهانه ليكن نسبة \Over{ا} الى \Over{ج} كنسبة \Over{د} الى \Over{ز} وبالخلاف نسبة \Over{ج} الى \Over{ا} كنسبة \Over{ز} الى \Over{د} ونسبة \Over{ا} الى \Over{ب} كنسبة \Over{د} الى \Over{ه} وبالمساواة المنتظمة نسبة \Over{ج} الى \Over{ب} كنسبة \Over{ز} الى \Over{ه} فنسبة \Over{د} الى \Over{ز} كنسبة \Over{ا} الى \Over{ج} ونسبة \Over{ز} الى \Over{ه} كنسبة \Over{ج} الى \Over{ب} فنسبة \Over{د} الى \Over{ه} مؤلفة من نسبة \Over{د} الى \Over{ز} ومن نسبة \Over{ز} الى \Over{ه} المساويتين المذكورتين وذلك ما اردناه}
\Row{The same sort of demonstration and figure show that if a ratio equals a ratio compounded of two ratios, and we put a magnitude between its two terms so that the ratio of one of the terms to it is one of those two ratios, then the ratio of that magnitude to the other term is the remaining one of the two ratios. For instance, let the ratio of \Pt{D} to \Pt{E} be the ratio of \Pt{A} to \Pt{B}, compounded of the ratio of \Pt{A} to \Pt{G} and the ratio of \Pt{G} to \Pt{B}. Now insert between \Pt{D} and \Pt{E} a magnitude \Pt{Z}. If the ratio of \Pt{D} to it is the ratio of \Pt{A} to \Pt{G}, the ratio of \Pt{Z} to \Pt{E} is the ratio of \Pt{G} to \Pt{B}. This is what it means to split the ratio of \Pt{D} to \Pt{E} into the two ratios just mentioned.}{ومن مثل هذا البيان والشكل يتبين انه اذا كانت نسبة ما مساوية لنسبة مؤلفة من نسبتين وتوسط بين حديهما مقدار يكون نسبة احد الحدين اليه كاحدى تلك النسبتين كانت نسبة ذلك المقدار الى الحد الاخر كالنسبة الباقية من تلك النسبتين مثلا ليكن نسبة \Over{د} الى \Over{ه} كنسبة \Over{ا} الى \Over{ب} المؤلفة من نسبة \Over{ا} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{ب} ثم توسط بين \Over{د} \Over{ه} مقدار \Over{ز} وكانت نسبة \Over{د} اليه كنسبة \Over{ا} الى \Over{ج} كانت نسبة \Over{ز} الى \Over{ه} كنسبة \Over{ج} الى \Over{ب} وهذا المعنى هو تجزية نسبة \Over{د} \Over{ه} الى النسبتين المذكورتين}
\Row{We can make sense of subtracting one ratio from another only after splitting the ratio we are subtracting from into the one to be subtracted and the one that remains. For example, if we want to subtract the ratio of \Pt{A} to \Pt{G} from the ratio of \Pt{D} to \Pt{E}, first split the ratio of \Pt{D} to \Pt{E} into the ratio of \Pt{D} to \Pt{Z}, equal to the ratio of \Pt{A} to \Pt{G}, and the remaining ratio of \Pt{Z} to \Pt{E}, equal to the ratio of \Pt{G} to \Pt{B}. That way, when we subtract the ratio of \Pt{D} to \Pt{Z} from the ratio of \Pt{D} to \Pt{E}, the ratio of \Pt{Z} to \Pt{E} is left. This is also what it means to take one ratio away from another.}{ونقصان نسبة عن اخرى لا يتصور الا بعد تجزية المنقوص منها بالمنقوصة وبالباقية مثلا اذا اردنا ان تنقص نسبة \Over{ا} \Over{ج} من نسبة \Over{د} \Over{ه} جزينا اولا نسبة \Over{د} \Over{ه} بنسبة \Over{د} \Over{ز} المساوية لنسبة \PrAr{7}\Over{ا} \Over{ج} و بنسبة \Over{ز} \Over{ه} الباقية المساوية لنسبة \Over{ج} \Over{ب} حتى اذا نقصنا نسبة \Over{د} \Over{ز} من نسبة \Over{د} \Over{ه} بقيت نسبة \Over{ز} \Over{ه} وهذا هو ايضاً القآء نسبة من اخرى}
\HeadD{sec7}{Proposition 5}{Proposition 5}{شكل )\Over{ه}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{37}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{37}}}\hfil}\vskip 2pt}}
\Row{If a ratio is compounded of ratios, it is also compounded of any ratios equal to them, even if their terms differ. Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratio of \Pt{A} to \Pt{G} and the ratio of \Pt{G} to \Pt{B}. Let the ratio of \Pt{D} to \Pt{E} be the ratio of \Pt{A} to \Pt{G}, and the ratio of \Pt{Z} to \Pt{H} be the ratio of \Pt{G} to \Pt{B}. I say that the ratio of \Pt{A} to \Pt{B} is compounded of the ratio of \Pt{D} to \Pt{E} and the ratio of \Pt{Z} to \Pt{H}.}{اذا كانت نسبة مؤلفة من نسب فتلك النسبة ايضاً تكون مؤلفة من كل نسب يساوى تلك النسب وان كانت تخالفها فى الحدود فليكن نسبة \Over{ا} الى \Over{ب} مؤلفة من نسبة \Over{ا} الى \Over{ج} ومن نسبة \Over{ج} الى \Over{ب} وليكن نسبة \Over{د} الى \Over{ه} كنسبة \Over{ا} الى \Over{ج} ونسبة \Over{ز} الى \Over{ح} كنسبة \Over{ج} الى \Over{ب} اقول فنسبة \Over{ا} الى \Over{ب} مولفة من نسبة \Over{د} الى \Over{ه} ومن نسبة \Over{ز} الى \Over{ح}}
\Row{Proof: Let \Pt{T} be the rectangle with sides \Pt{D} and \Pt{Z}, \Pt{K} the rectangle with sides \Pt{E} and \Pt{H}, and \Pt{L} the rectangle with sides \Pt{E} and \Pt{Z}. It was shown in the \emph{Elements} that the ratio of rectangle \Pt{T} to rectangle \Pt{K} is compounded of the ratio of \Pt{D} to \Pt{E} and the ratio of \Pt{Z} to \Pt{H}. The ratio of \Pt{T} to \Pt{L} is the ratio of \Pt{D} to \Pt{E}, that is, the ratio of \Pt{A} to \Pt{G}, and the ratio of \Pt{L} to \Pt{K} is the ratio of \Pt{Z} to \Pt{H}, that is, the ratio of \Pt{G} to \Pt{B}. By equality in order, the ratio of \Pt{T} to \Pt{K} is the ratio of \Pt{A} to \Pt{B}. The ratio of \Pt{T} to \Pt{K} is compounded of the ratios of \Pt{D} to \Pt{E} and \Pt{Z} to \Pt{H}, so the ratio of \Pt{A} to \Pt{B} is also compounded of the two, and that is what we wanted.}{برهانه ليكن \Over{ط} هو سطح \Over{د} فى \Over{ز} و \Over{ك} هو سطح \Over{ه} فى \Over{ح} و \Over{ل} هو سطح \Over{ه} فى \Over{ز} وقد تبين فى كتاب الاصول ان نسبة سطح \Over{ط} الى سطح \Over{ك} مؤلفة من نسبة \Over{د} الى \Over{ه} ومن نسبة \Over{ز} الى \Over{ح} ونسبة \Over{ط} \Over{ل} كنسبة \Over{د} \Over{ه} اعنى نسبة \Over{ا} \Over{ج} ونسبة \Over{ل} \Over{ك} كنسبة \Over{ز} \Over{ح} اعنى نسبة \Over{ج} \Over{ب} وبالمساواة المنتظمة نسبة \Over{ط} \Over{ك} كنسبة \Over{ا} \Over{ب} وكانت نسبة \Over{ط} \Over{ك} مؤلفة من نسبتى \Over{د} \Over{ه} و \Over{ز} \Over{ح} فنسبة \Over{ا} \Over{ب} ايضاً مؤلفة منهما وذلك ما اردناه}
\HeadD{sec8}{Proposition 6}{Proposition 6}{شكل )\Over{و}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{41}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{41}}}\hfil}\vskip 2pt}}
\Row{If a ratio is compounded of ratios in a particular order, it is equal to every ratio compounded of them in a different order. Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratios of \Pt{D} to \Pt{E} and \Pt{Z} to \Pt{H}, in that order, and let the ratio of \Pt{T} to \Pt{K} be compounded of the ratios of \Pt{Z} to \Pt{H} and \Pt{D} to \Pt{E}, in that order. I say that the ratios of \Pt{A} to \Pt{B} and \Pt{T} to \Pt{K} are equal.}{اذا تالفت نسبة من نسب على ترتيب ما فهى مساوية لكل نسبة يتالف منها على غير ذلك الترتيب فليكن نسبة \Over{ا} \Over{ب} مؤلفة من نسبتى \Over{د} \Over{ه} \Over{ز} \Over{ح} على هذا الترتيب ونسبة \Over{ط} \Over{ك} مؤلفة من نسبتى \Over{ز} \Over{ح} \Over{د} \Over{ه} على هذا الترتيب اقول فنسبتا \Over{ا} \Over{ب} \Over{ط} \Over{ك} متساويتان}
\Row{\PrEn{8}Proof: Let the ratio of \Pt{A} to \Pt{L} be the ratio of \Pt{D} to \Pt{E}, so the ratio of \Pt{L} to \Pt{B} is the ratio of \Pt{Z} to \Pt{H}. Let the ratio of \Pt{T} to \Pt{M} be the ratio of \Pt{Z} to \Pt{H}, so the ratio of \Pt{M} to \Pt{K} is the ratio of \Pt{D} to \Pt{E}. The ratio of \Pt{A} to \Pt{L} is then the ratio of \Pt{M} to \Pt{K}, and the ratio of \Pt{L} to \Pt{B} is the ratio of \Pt{T} to \Pt{M}. So by disturbed equality, the ratio of \Pt{A} to \Pt{B} is the ratio of \Pt{T} to \Pt{K}, and that is what we wanted.}{\PrAr{8}برهانه ليكن نسبة \Over{ا} \Over{ل} كنسبة \Over{د} \Over{ه} فيكون نسبة \Over{ل} \Over{ب} كنسبة \Over{ز} \Over{ح} وايضاً ليكن نسبة \Over{ط} \Over{م} كنسبة \Over{ز} \Over{ح} ويكون نسبة \Over{م} \Over{ك} كنسبة \Over{د} \Over{ه} فنسبة \Over{ا} \Over{ل} كنسبة \Over{م} \Over{ك} ونسبة \Over{ل} \Over{ب} كنسبة \Over{ط} \Over{م} فبالمساواة المضطربة نسبة \Over{ا} \Over{ب} كنسبة \Over{ط} \Over{ك} وذلك ما اردناه}
\Row{Another way to see it: multiplying the ratio of \Pt{D} to \Pt{E} by the ratio of \Pt{Z} to \Pt{H} gives the same result as multiplying the ratio of \Pt{Z} to \Pt{H} by the ratio of \Pt{D} to \Pt{E}, since the rectangle of the multiplicand and the multiplier equals the rectangle of the multiplier and the multiplicand. So the ratios of \Pt{A} to \Pt{B} and \Pt{T} to \Pt{K} are equal.}{وبوجه آخر تضعيف \Over{د} \Over{ه} بنسبة \Over{ز} \Over{ح} يساوى تضعيف نسبة \Over{ز} \Over{ح} بنسبة \Over{د} \Over{ه} لان سطح المضروب فى المضروب فيه يساوى سطح المضروب فيه فى المضروب فاذن نسبتا \Over{ا} \Over{ب} \Over{ط} \Over{ك} متساويتان}
\HeadD{sec9}{Proposition 7}{Proposition 7}{شكل )\Over{ز}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{45}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{45}}}\hfil}\vskip 2pt}}
\Row{If a ratio is compounded of two ratios, its inverse is compounded of their inverses. Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{Z}. I say that the ratio of \Pt{B} to \Pt{A} is compounded of the ratios of \Pt{Z} to \Pt{E} and \Pt{D} to \Pt{G}.}{اذا تالفت نسبة من نسبتين فخلافها مؤلف من خلافيهما فليكن \Over{ا} \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{ز} اقول فنسبة \Over{ب} \Over{ا} مؤلفة من نسبتى \Over{ز} \Over{ه} \Over{د} \Over{ج}}
\Row{Proof: Let the ratio of \Pt{A} to \Pt{H} be the ratio of \Pt{G} to \Pt{D}. That leaves the ratio of \Pt{H} to \Pt{B} equal to the ratio of \Pt{E} to \Pt{Z}. The ratio of \Pt{B} to \Pt{A} is then compounded of the ratio of \Pt{B} to \Pt{H}, that is, the ratio of \Pt{Z} to \Pt{E}, and the ratio of \Pt{H} to \Pt{A}, that is, the ratio of \Pt{D} to \Pt{G}, and that is what we wanted.}{برهانه ليكن نسبة \Over{ا} \Over{ح} كنسبة \Over{ج} \Over{د} ويبقى نسبة \Over{ح} \Over{ب} كنسبة \Over{ه} \Over{ز} ويكون نسبة \Over{ب} \Over{ا} مؤلفة من نسبة \Over{ب} \Over{ح} اعنى \Over{ز} \Over{ه} ومن نسبة \Over{ح} \Over{ا} اعنى \Over{د} \Over{ج} وذلك ما اردناه}
\HeadD{sec10}{Proposition 8}{Proposition 8}{شكل )\Over{ح}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{49}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{49}}}\hfil}\vskip 2pt}}
\Row{Every ratio compounded of two ratios is also compounded of the ratio of the antecedent of the first to the consequent of the second and of the ratio of the antecedent of the second to the consequent of the first. Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{Z}. I say that it is also compounded of the ratios of \Pt{G} to \Pt{Z} and \Pt{E} to \Pt{D}.}{كل نسبة مؤلفة من نسبتين فهى ايضاً مولفة من نسبة مقدم النسبة الاولى منهما الى تالى النسبة الثانية ومن نسبة مقدم النسبة الثانية الى تالى النسبة الاولى فليكن نسبة \Over{ا} \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{ز} اقول فهى ايضاً مؤلفة من نسبتى \Over{ج} \Over{ز} \Over{ه} \Over{د}}
\Row{Proof: Let \Pt{H} be the rectangle with sides \Pt{G} and \Pt{E}, \Pt{T} the rectangle with sides \Pt{D} and \Pt{Z}, \Pt{K} the rectangle with sides \Pt{D} and \Pt{E}, and \Pt{L} the rectangle with sides \Pt{E} and \Pt{Z}. The ratio of \Pt{H} to \Pt{T} can be compounded in one way of the ratio of \Pt{H} to \Pt{K}, that is, the ratio of \Pt{G} to \Pt{D}, and the ratio of \Pt{K} to \Pt{T}, that is, the ratio of \Pt{E} to \Pt{Z}. It can be compounded in another way of the ratio of \Pt{H} to \Pt{L}, which is the ratio of \Pt{G} to \Pt{Z} since multiplying \Pt{G} and \Pt{Z} each by \Pt{E} gives \Pt{H} and \Pt{L}, and the ratio of \Pt{L} to \Pt{T}, which is the ratio of \Pt{E} to \Pt{D} since multiplying \Pt{E} and \Pt{D} each by \Pt{Z} gives \Pt{L} and \Pt{T}.}{برهانه ليكن \Over{ح} مسطح \Over{ج} فى \Over{ه} و \Over{ط} مسطح \Over{د} فى \Over{ز} و \Over{ك} مسطح \Over{د} فى \Over{ه} و \Over{ل} مسطح \Over{ه} فى \Over{ز} ونسبة \Over{ح} \Over{ط} مؤلفة تارة من نسبة \Over{ح} \Over{ك} اعنى نسبة \Over{ج} \Over{د} ومن نسبة \Over{ك} \Over{ط} اعنى نسبة \Over{ه} \Over{ز} وتارة من نسبة \Over{ح} \Over{ل} اعنى التى هى كنسبة \Over{ج} \Over{ز} لان \Over{ج} \Over{ز} ضربا فى \Over{ه} فحصل \Over{ح} \Over{ل} ومن \PrAr{9}نسبة \Over{ل} \Over{ط} التى هى نسبة \Over{ه} \Over{د} لان \Over{ه} \Over{د} ضربا فى \Over{ز} فحصل \Over{ل} \Over{ط}}
\Row{But the ratio of \Pt{H} to \Pt{T} is the ratio of \Pt{A} to \Pt{B}. So just as the ratio of \Pt{A} to \Pt{B} was compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{Z}, it is also compounded of the ratios of \Pt{G} to \Pt{Z} and \Pt{E} to \Pt{D}, and that is what we wanted.}{ولكن نسبة \Over{ح} \Over{ط} كنسبة \Over{ا} \Over{ب} فنسبة \Over{ا} \Over{ب} كما كانت مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{ز} فهى ايضاً مؤلفة من نسبتى \Over{ج} \Over{ز} \Over{ه} \Over{د} وذلك ما اردناه}
\Row{Let us call this exchanging the terms of the ratio. We can then say that every ratio compounded of two ratios is still compounded of them after their terms have been exchanged.}{ولنسمّ هذه الحالة بتبادل حدود النسبة ونقول كل نسبة مؤلفة من نسبتين فهى مؤلفة منهما بعد تبادل حدودهما}
\HeadD{sec11}{Proposition 9}{Proposition 9}{شكل )\Over{ط}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{53}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{53}}}\hfil}\vskip 2pt}}
\Row{The solid formed by multiplying the antecedent of the compound ratio by the consequents of the two simple ratios it is compounded of is equal to the solid formed from the consequent of the compound ratio and the antecedents of those two simple ratios. Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{Z}. I say that the solid formed from \Pt{A} times \Pt{D} times \Pt{Z} is equal to the solid formed from \Pt{B} times \Pt{G} times \Pt{E}.}{المجسم الحاصل من ضرب مقدم النسبة المؤلفة فى تالى البسيطتين اللتين يتالف منهما تلك المؤلفة مساو للمجسم الحاصل من تالى المؤلفة فى مقدمهما فليكن نسبة \Over{ا} \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{ز} اقول فمجسم \Over{ا} فى \Over{د} فى \Over{ز} مساو لمجسم \Over{ب} فى \Over{ج} فى \Over{ه}}
\Row{Proof: Let the rectangle with sides \Pt{G} and \Pt{E} be \Pt{T} and the rectangle with sides \Pt{D} and \Pt{Z} be \Pt{K}. Then the ratio of \Pt{T} to \Pt{K} is the ratio of \Pt{A} to \Pt{B}. The four magnitudes \Pt{A}, \Pt{B}, \Pt{T}, and \Pt{K} are in proportion, and the rectangle formed by multiplying \Pt{A} by \Pt{K} equals the rectangle formed by multiplying \Pt{B} by \Pt{T}. But \Pt{K} is nothing but the product of \Pt{D} and \Pt{Z}, so \Pt{A} times \Pt{K} is the result of multiplying \Pt{A} by \Pt{D} and by \Pt{Z}. Likewise, \Pt{T} is nothing but the product of \Pt{G} and \Pt{E}, so \Pt{B} times \Pt{T} is the result of multiplying \Pt{B} by \Pt{G} and by \Pt{E}. Thus the two solids are equal, and that is what we wanted.}{برهانه ليكن مسطح \Over{ج} فى \Over{ه} هو \Over{ط} ومسطح \Over{د} فى \Over{ز} هو \Over{ك} فتكون نسبة \Over{ط} \Over{ك} كنسبة \Over{ا} \Over{ب} ويكون \Over{ا} \Over{ب} \Over{ط} \Over{ك} اربعة مقادير متناسبة ومسطح \Over{ا} فى \Over{ك} مساو لمسطح \Over{ب} فى \Over{ط} ولكن \Over{ك} انما حصل من ضرب \Over{د} فى \Over{ز} فـ\Over{ا} فى \Over{ك} هو الحاصل من ضرب \Over{ا} فى \Over{د} فى \Over{ز} وايضاً \Over{ط} انما حصل من ضرب \Over{ج} فى \Over{ه} فـ\Over{ب} فى \Over{ط} هو الحاصل من ضرب \Over{ب} فى \Over{ج} فى \Over{ه} فاذن المجسمان متساويان وذلك ما اردناه}
\Row{It is customary to put the magnitudes and their ratios that occur in every ratio compounded of two ratios on a tablet in the following arrangement. The edges of the first solid, that is, the magnitudes \Pt{A}, \Pt{D}, and \Pt{Z}, are called the first side; they lie on the diagonal. The edges of the second solid, that is, the magnitudes \Pt{B}, \Pt{G}, and \Pt{E}, are called the second side. \Pt{A} is called the antecedent of the compound ratio and \Pt{B} its consequent. \Pt{G} is the antecedent of the first ratio and \Pt{D} its consequent, and \Pt{E} is the antecedent of the second ratio and \Pt{Z} its consequent.}{وقد جرت العادة بان توضع المقادير ونسبها الواقعة فى كل نسبة مؤلفة من نسبتين فى لوح على هذه الصورة وتسمى اضلاع المجسم الاول اعنى مقادير \Over{ا} \Over{د} \Over{ز} بالحيز الاول وهى تقع على القطر واضلاع المجسم الثانى اعنى مقادير \Over{ب} \Over{ج} \Over{ه} بالحيز الثانى ويسمى \Over{ا} مقدم النسبة المؤلفة و \Over{ب} تاليها و \Over{ج} مقدم النسبة الاولى و \Over{د} تاليها و \Over{ه} مقدم النسبة الثانية و \Over{ز} تاليها}
\Row{Just as the unknown among four proportional magnitudes can be found by multiplication and division, or by using ratios, from the other three if they are known, so here it can be found from the other five if they are known. There are two ways of finding it, the composite method and the simple method.}{وكما يستخرج المجهول من المقادير الاربعة المتناسبة بالضرب والقسمة او بالنسبة عن الثلثة الباقية اذا كانت معلومة كذلك يستخرج ههنا من الخمسة الباقية اذا كانت معلومة ولاستخراجه طريقان احدهما على وجه التركيب والثانى على وجه البسيط}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{G}}&\TC{11}{\Pt{D}}&\\
&\TC{11}{\Pt{E}}&\TC{11}{\Pt{Z}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&&\TA{11}{ا}\\
&\TA{11}{د}&\TA{11}{ج}\\
\TA{11}{ز}&\TA{11}{ه}&\\
\end{tabular}}}}}\vskip 3pt}
\Row{\PrEn{10}For the first method, find which side the unknown is on. Divide the solid of the other side by the rectangle of the other two magnitudes on the unknown’s side. The result is the unknown. The proof is clear from the preceding proposition.}{\PrAr{10}اما الاول فهو ان يتعرف ان المجهول من اىّ حيز ويقسم مجسم الحيز الاخر على مسطح الباقيتين من حيز المجهول فما خرج فهو المجهول وبرهانه ظاهر من الشكل الذى مرّ}
\Row{The second method can be used in two ways. For the first, decide which of the two terms of which of the three ratios is unknown. For each of the other two ratios, divide one term by its partner, taking corresponding terms in the two divisions, to get the two sizes. If the unknown belongs to the compound ratio, take the rectangle of the two sizes. The result is the size of the compound ratio. If it belongs to one of the two simple ratios, divide the size of the compound ratio by the known size of the simple ratio. The result is the size of the unknown ratio. Once you have the size of that ratio, the unit is to that size as the term corresponding to the unit in the ratio with the unknown is to the other term. This gives the unknown.}{واما الثانى فيستعمل على وجهين احدهما ان يتعرف ان المجهول هو اىّ حدّ من حدّى احدى النسب الثلثة ويقسم كل واحد من حدى النسبتين الاخريين على قرينه النظير على النظير حتى يتحصل مقداراهما ثم ان كان المجهول من النسبة المؤلفة يؤخذ مسطح المقدارين فما كان فهو مقدار المؤلفة وان كان من احدى البسيطين يقسم مقدار المؤلفة على مقدار البسيطة المعلوم فما خرج فهو مقدار النسبة المجهولة واذا تحصل مقدار تلك النسبة يكون نسبة الواحد الى ذلك المقدار كنسبة نظير الواحد من حدى النسبة التى فيها المجهول الى الحد الاخر ويتحصل المجهول}
\Row{For example, if \Pt{A} is unknown, divide \Pt{D} by \Pt{G} to get \Pt{L}, the size of the first ratio, and \Pt{W} by \Pt{E} to get \Pt{H}, the size of the second ratio. Take their rectangle, \Pt{T}, which is the size of the ratio of \Pt{A} to \Pt{B}. It corresponds to \Pt{B}, and the unit corresponds to \Pt{A}. The ratio of \Pt{A} to \Pt{B} is therefore the ratio of the unit to \Pt{T}. Divide \Pt{B} by \Pt{T} to get the unknown magnitude \Pt{A}.}{مثاله ان كان المجهول \Over{ا} يقسم \Over{د} على \Over{ج} فيحصل \Over{ل} وهو مقدار النسبة الاولى و \Over{و} على \Over{ه} فيحصل \Over{ح} وهو مقدار النسبة الثانية وتأخذ مسطحهما وهو \Over{ط} فيكون مقدار نسبة \Over{ا} \Over{ب} وهو نظير \Over{ب} والواحد نظير \Over{ا} فيكون نسبة \Over{ا} الى \Over{ب} كنسبة الواحد الى \Over{ط} ويقسم \Over{ب} على \Over{ط} فيخرج مقدار \Over{ا} المجهول}
\Row{It is clear that this calculation takes either two divisions and two multiplications or three divisions and one multiplication. It all comes down to finding the unknown among four proportional magnitudes: in multiplication, the unit is to the multiplicand as the multiplier is to the product, and in division, the unit is to the quotient as the divisor is to the dividend.}{ومن البيّن ان الواقع فى هذا العمل اما قسمتان وضربان واما ثلاث قسمات وضرب واحد ويكون مرجع الجميع الى معرفة المجهول من المقادير الاربعة المتناسبة فان فى الضرب نسبة الواحد الى المضروب كنسبة المضروب فيه الى الحاصل وفى القسمة نسبة الواحد الى الحاصل كنسبة المقسوم عليه الى المقسوم}
\Row{If you divide \Pt{G} by \Pt{D} and \Pt{E} by \Pt{W} instead, the unit in the compound ratio corresponds to \Pt{B}. Here are the two figures.}{وان قسمت \Over{ج} على \Over{د} و \Over{ه} على \Over{و} فيصير الواحد فى المؤلفة نظير \Over{ب} والشكلان هكذا}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}cccc@{}}
\multicolumn{2}{c}{\TC{30}{Compound ratio}}&\multicolumn{2}{c}{\TC{30}{Compound ratio}}\\
\TC{15}{\Pt{A}}&\TC{15}{\Pt{B}}&\TC{15}{\Pt{A}}&\TC{15}{\Pt{B}}\\
\TC{15}{unit}&\TC{15}{\Pt{T}}&\TC{15}{\Pt{T}}&\TC{15}{unit}\\
\multicolumn{2}{c}{\TC{30}{First ratio}}&\multicolumn{2}{c}{\TC{30}{First ratio}}\\
\TC{15}{\Pt{G}}&\TC{15}{\Pt{D}}&\TC{15}{\Pt{G}}&\TC{15}{\Pt{D}}\\
\TC{15}{unit}&\TC{15}{\Pt{L}}&\TC{15}{\Pt{L}}&\TC{15}{unit}\\
\multicolumn{2}{c}{\TC{30}{Second ratio}}&\multicolumn{2}{c}{\TC{30}{Second ratio}}\\
\TC{15}{\Pt{E}}&\TC{15}{\Pt{W}}&\TC{15}{\Pt{E}}&\TC{15}{\Pt{W}}\\
\TC{15}{unit}&\TC{15}{\Pt{H}}&\TC{15}{\Pt{H}}&\TC{15}{unit}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}cccc@{}}
\multicolumn{2}{c}{\TA{30}{النسبة المؤلفة}}&\multicolumn{2}{c}{\TA{30}{النسبة المؤلفة}}\\
\TA{15}{ب}&\TA{15}{ا}&\TA{15}{ب}&\TA{15}{ا}\\
\TA{15}{الواحد}&\TA{15}{ط}&\TA{15}{ط}&\TA{15}{الواحد}\\
\multicolumn{2}{c}{\TA{30}{النسبة الاولى}}&\multicolumn{2}{c}{\TA{30}{النسبة الاولى}}\\
\TA{15}{د}&\TA{15}{ج}&\TA{15}{د}&\TA{15}{ج}\\
\TA{15}{الواحد}&\TA{15}{ل}&\TA{15}{ل}&\TA{15}{الواحد}\\
\multicolumn{2}{c}{\TA{30}{النسبة الثانية}}&\multicolumn{2}{c}{\TA{30}{النسبة الثانية}}\\
\TA{15}{و}&\TA{15}{ه}&\TA{15}{و}&\TA{15}{ه}\\
\TA{15}{الواحد}&\TA{15}{ح}&\TA{15}{ح}&\TA{15}{الواحد}\\
\end{tabular}}}}}\vskip 3pt}
\Row{\PrEn{11}The second can be carried out in three ways. First, find a middle term between the two terms of the compound ratio. The ratio of one of the terms to it is to be one of the two simple ratios, and its ratio to the other term is to be the other simple ratio. Use the same procedure as for finding the unknown among four proportional magnitudes: the ratio of the middle term to the known term of the compound ratio is the ratio of one term of the known simple ratio to the other.}{\PrAr{11}وثانيهما على ثلثة وجوه الاول ان يطلب وسط بين حدّى المؤلفة يكون نسبة احد الحدين اليه كاحدى النسبتين البسيطتين ونسبته الى الحد الاخر كالنسبة الاخرى وطريقه هو طريق استخراج المجهول من الاربعة المتناسبة فان نسبة الوسط الى الحد المعلوم من المؤلفة يكون كنسبة احد حدى النسبة المعلومة من البسيطين الى الاخر}
\Row{For example, take the tablet of the six magnitudes again. If the unknown is \Pt{A}, the ratio of \Pt{Z}, the middle term between \Pt{A} and \Pt{B}, to \Pt{B} is the ratio of \Pt{E} to \Pt{W}. So from the magnitudes \Pt{B}, \Pt{E}, and \Pt{W}, find the magnitude \Pt{Z}. If the unknown is, say, \Pt{E}, the ratio of \Pt{A} to \Pt{Z} is the ratio of \Pt{G} to \Pt{D}, and from the magnitudes \Pt{A}, \Pt{G}, and \Pt{D}, find the magnitude \Pt{Z}. Do the same for the others. Each calculation takes two multiplications and two divisions. It can be set out in detail in a table like this:}{مثاله نعيد لوح المقادير الستة فان كان المجهول \Over{ا} كانت نسبة \Over{ز} الوسط بين \Over{ا} و \Over{ب} الى \Over{ب} كنسبة \Over{ه} الى \Over{و} فنعرف من مقادير \Over{ب} \Over{ه} \Over{و} مقدار \Over{ز} وان كان المجهول مثلا \Over{ه} كانت نسبة \Over{ا} الى \Over{ز} كنسبة \Over{ج} الى \Over{د} ويتعرف من مقادير \Over{ا} \Over{ج} \Over{د} مقدار \Over{ز} وهكذا فى الباقية ويقع فى كل عمل ضربان وقسمتان وقد يوضع بالتفصيل فى جدول هكذا}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&\TC{11}{\Pt{Z}}&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{G}}&\TC{11}{\Pt{D}}&\\
&\TC{11}{\Pt{E}}&\TC{11}{\Pt{W}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&\TA{11}{ز}&\TA{11}{ا}\\
&\TA{11}{د}&\TA{11}{ج}\\
\TA{11}{و}&\TA{11}{ه}&\\
\end{tabular}}}}}\vskip 3pt}
\RowC{\vskip 3pt\noindent \FigE{{\TabE
\begin{tabular}{@{}ccccccccc@{}}
\toprule
\TC{11.4}{\fontsize{6.5}{7.67}\selectfont Unknowns}&\TC{10}{\fontsize{6.5}{7.67}\selectfont Multiply this}&\TC{8.1}{\fontsize{6.5}{7.67}\selectfont by this}&\TC{8.2}{\fontsize{6.5}{7.67}\selectfont divide by this}&\TC{8}{\fontsize{6.5}{7.67}\selectfont to get this}&\TC{10}{\fontsize{6.5}{7.67}\selectfont then multiply this}&\TC{8.1}{\fontsize{6.5}{7.67}\selectfont by this}&\TC{8.2}{\fontsize{6.5}{7.67}\selectfont divide by this}&\TC{8}{\fontsize{6.5}{7.67}\selectfont to get this}\\\midrule
\TC{11.4}{\Pt{A}}&\TC{10}{\Pt{B}}&\TC{8.1}{\Pt{E}}&\TC{8.2}{\Pt{W}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{Z}}&\TC{8.1}{\Pt{G}}&\TC{8.2}{\Pt{D}}&\TC{8}{\Pt{A}}\\
\TC{11.4}{\Pt{B}}&\TC{10}{\Pt{A}}&\TC{8.1}{\Pt{D}}&\TC{8.2}{\Pt{G}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{Z}}&\TC{8.1}{\Pt{W}}&\TC{8.2}{\Pt{E}}&\TC{8}{\Pt{B}}\\
\TC{11.4}{\Pt{G}}&\TC{10}{\Pt{B}}&\TC{8.1}{\Pt{E}}&\TC{8.2}{\Pt{W}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{A}}&\TC{8.1}{\Pt{D}}&\TC{8.2}{\Pt{Z}}&\TC{8}{\Pt{G}}\\
\TC{11.4}{\Pt{D}}&\TC{10}{\Pt{B}}&\TC{8.1}{\Pt{E}}&\TC{8.2}{\Pt{W}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{Z}}&\TC{8.1}{\Pt{G}}&\TC{8.2}{\Pt{A}}&\TC{8}{\Pt{D}}\\
\TC{11.4}{\Pt{E}}&\TC{10}{\Pt{A}}&\TC{8.1}{\Pt{D}}&\TC{8.2}{\Pt{G}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{Z}}&\TC{8.1}{\Pt{W}}&\TC{8.2}{\Pt{B}}&\TC{8}{\Pt{E}}\\
\TC{11.4}{\Pt{W}}&\TC{10}{\Pt{A}}&\TC{8.1}{\Pt{D}}&\TC{8.2}{\Pt{G}}&\TC{8}{\Pt{Z}}&\TC{10}{\Pt{B}}&\TC{8.1}{\Pt{E}}&\TC{8.2}{\Pt{Z}}&\TC{8}{\Pt{W}}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\TabA
\begin{tabular}{@{}ccccccccc@{}}
\toprule
\TA{8}{\fontsize{8.8}{11.44}\selectfont فيحصل هذا}&\TA{8.2}{\fontsize{8.8}{11.44}\selectfont ويقسم على هذا}&\TA{8.1}{\fontsize{8.8}{11.44}\selectfont فى هذا}&\TA{10}{\fontsize{8.8}{11.44}\selectfont ثم يضرب هذا}&\TA{8}{\fontsize{8.8}{11.44}\selectfont فيحصل هذا}&\TA{8.2}{\fontsize{8.8}{11.44}\selectfont ويقسم على هذا}&\TA{8.1}{\fontsize{8.8}{11.44}\selectfont فى هذا}&\TA{10}{\fontsize{8.8}{11.44}\selectfont يضرب هذا}&\TA{11.4}{\fontsize{8.8}{11.44}\selectfont المجهولات}\\\midrule
\TA{8}{ا}&\TA{8.2}{د}&\TA{8.1}{ج}&\TA{10}{ز}&\TA{8}{ز}&\TA{8.2}{و}&\TA{8.1}{ه}&\TA{10}{ب}&\TA{11.4}{ا}\\
\TA{8}{ب}&\TA{8.2}{ه}&\TA{8.1}{و}&\TA{10}{ز}&\TA{8}{ز}&\TA{8.2}{ج}&\TA{8.1}{د}&\TA{10}{ا}&\TA{11.4}{ب}\\
\TA{8}{ج}&\TA{8.2}{ز}&\TA{8.1}{د}&\TA{10}{ا}&\TA{8}{ز}&\TA{8.2}{و}&\TA{8.1}{ه}&\TA{10}{ب}&\TA{11.4}{ج}\\
\TA{8}{د}&\TA{8.2}{ا}&\TA{8.1}{ج}&\TA{10}{ز}&\TA{8}{ز}&\TA{8.2}{و}&\TA{8.1}{ه}&\TA{10}{ب}&\TA{11.4}{د}\\
\TA{8}{ه}&\TA{8.2}{ب}&\TA{8.1}{و}&\TA{10}{ز}&\TA{8}{ز}&\TA{8.2}{ج}&\TA{8.1}{د}&\TA{10}{ا}&\TA{11.4}{ه}\\
\TA{8}{و}&\TA{8.2}{ز}&\TA{8.1}{ه}&\TA{10}{ب}&\TA{8}{ز}&\TA{8.2}{ج}&\TA{8.1}{د}&\TA{10}{ا}&\TA{11.4}{و}\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\Row{If the two multiplications and the two divisions are not done in this order, there are many possibilities, depending on how they are combined.}{وان لم يكن الضربان والقسمتان على هذا الترتيب صارت الوجوه بحسب اختلاف التركيب كثيرة}
\Row{The second way is to find a third term for the first ratio, after its two terms. The ratio of its consequent to that term is to be the ratio of the antecedent of the second ratio to its consequent. The rest is as before.}{والثانى ان يطلب للنسبة الاولى ثالث متأخر عن حدّيه يكون نسبة تاليها اليه كنسبة مقدم النسبة الثانية الى تاليها ويكون الحال فيه كما مرّ}
\Row{The third way is to find a magnitude to put before the two terms of the second ratio. The ratio of that magnitude to the antecedent of the second ratio is to be the ratio of the antecedent of the first ratio to its consequent. The rest is as before. The people of the craft give the two tables as follows:}{والثالث ان يطلب للنسبة الثانية مقدار مقدم على حديه تكون نسبة ذلك المقدم الى مقدم النسبة الثانية كنسبة مقدم الاول الى تاليها ويكون الحال كما مر واهل الصناعة يوردون جدولين هكذا}
\RowC{\vskip 3pt\noindent \strut \PrEn{12}\par\nobreak\vskip-\baselineskip \FigE{{\TabE
\begin{tabular}{@{}cccccc@{}}
\toprule
\TC{14.6}{Unknowns}&\TC{12.6}{Multiply this}&\TC{11}{by this}&\TC{13}{divide by this}&\TC{16}{multiply the result by this}&\TC{12.8}{divide by this}\\\midrule
\TC{14.6}{\Pt{A}}&\TC{12.6}{\Pt{B}}&\TC{11}{\Pt{G}}&\TC{13}{\Pt{D}}&\TC{16}{\Pt{E}}&\TC{12.8}{\Pt{W}}\\
\TC{14.6}{\Pt{B}}&\TC{12.6}{\Pt{A}}&\TC{11}{\Pt{D}}&\TC{13}{\Pt{G}}&\TC{16}{\Pt{W}}&\TC{12.8}{\Pt{E}}\\
\TC{14.6}{\Pt{G}}&\TC{12.6}{\Pt{A}}&\TC{11}{\Pt{W}}&\TC{13}{\Pt{E}}&\TC{16}{\Pt{D}}&\TC{12.8}{\Pt{B}}\\
\TC{14.6}{\Pt{D}}&\TC{12.6}{\Pt{B}}&\TC{11}{\Pt{E}}&\TC{13}{\Pt{W}}&\TC{16}{\Pt{G}}&\TC{12.8}{\Pt{A}}\\
\TC{14.6}{\Pt{E}}&\TC{12.6}{\Pt{A}}&\TC{11}{\Pt{D}}&\TC{13}{\Pt{G}}&\TC{16}{\Pt{W}}&\TC{12.8}{\Pt{B}}\\
\TC{14.6}{\Pt{W}}&\TC{12.6}{\Pt{B}}&\TC{11}{\Pt{G}}&\TC{13}{\Pt{D}}&\TC{16}{\Pt{E}}&\TC{12.8}{\Pt{A}}\\\midrule
\TC{14.6}{Unknowns}&\TC{12.6}{Multiply this}&\TC{11}{by this}&\TC{13}{divide by this}&\TC{16}{multiply the result by this}&\TC{12.8}{divide by this}\\\midrule
\TC{14.6}{\Pt{A}}&\TC{12.6}{\Pt{G}}&\TC{11}{\Pt{E}}&\TC{13}{\Pt{W}}&\TC{16}{\Pt{B}}&\TC{12.8}{\Pt{D}}\\
\TC{14.6}{\Pt{B}}&\TC{12.6}{\Pt{D}}&\TC{11}{\Pt{W}}&\TC{13}{\Pt{E}}&\TC{16}{\Pt{A}}&\TC{12.8}{\Pt{G}}\\
\TC{14.6}{\Pt{G}}&\TC{12.6}{\Pt{A}}&\TC{11}{\Pt{W}}&\TC{13}{\Pt{B}}&\TC{16}{\Pt{D}}&\TC{12.8}{\Pt{E}}\\
\TC{14.6}{\Pt{D}}&\TC{12.6}{\Pt{B}}&\TC{11}{\Pt{E}}&\TC{13}{\Pt{A}}&\TC{16}{\Pt{G}}&\TC{12.8}{\Pt{W}}\\
\TC{14.6}{\Pt{E}}&\TC{12.6}{\Pt{A}}&\TC{11}{\Pt{D}}&\TC{13}{\Pt{B}}&\TC{16}{\Pt{W}}&\TC{12.8}{\Pt{G}}\\
\TC{14.6}{\Pt{W}}&\TC{12.6}{\Pt{B}}&\TC{11}{\Pt{G}}&\TC{13}{\Pt{A}}&\TC{16}{\Pt{E}}&\TC{12.8}{\Pt{D}}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{12}\par\nobreak\vskip-\baselineskip \FigA{{\TabA
\begin{tabular}{@{}cccccc@{}}
\toprule
\TA{12.8}{ويقسم على هذا}&\TA{16}{ويضرب الخارج على هذا}&\TA{13}{ويقسم على هذا}&\TA{11}{فى هذا}&\TA{12.6}{يضرب هذا}&\TA{14.6}{المجهولات}\\\midrule
\TA{12.8}{و}&\TA{16}{ه}&\TA{13}{د}&\TA{11}{ج}&\TA{12.6}{ب}&\TA{14.6}{ا}\\
\TA{12.8}{ه}&\TA{16}{و}&\TA{13}{ج}&\TA{11}{د}&\TA{12.6}{ا}&\TA{14.6}{ب}\\
\TA{12.8}{ب}&\TA{16}{د}&\TA{13}{ه}&\TA{11}{و}&\TA{12.6}{ا}&\TA{14.6}{ج}\\
\TA{12.8}{ا}&\TA{16}{ج}&\TA{13}{و}&\TA{11}{ه}&\TA{12.6}{ب}&\TA{14.6}{د}\\
\TA{12.8}{ب}&\TA{16}{و}&\TA{13}{ج}&\TA{11}{د}&\TA{12.6}{ا}&\TA{14.6}{ه}\\
\TA{12.8}{ا}&\TA{16}{ه}&\TA{13}{د}&\TA{11}{ج}&\TA{12.6}{ب}&\TA{14.6}{و}\\\midrule
\TA{12.8}{ويقسم على هذا}&\TA{16}{ويضرب الخارج على هذا}&\TA{13}{ويقسم على هذا}&\TA{11}{فى هذا}&\TA{12.6}{يضرب هذا}&\TA{14.6}{المجهولات}\\\midrule
\TA{12.8}{د}&\TA{16}{ب}&\TA{13}{و}&\TA{11}{ه}&\TA{12.6}{ج}&\TA{14.6}{ا}\\
\TA{12.8}{ج}&\TA{16}{ا}&\TA{13}{ه}&\TA{11}{و}&\TA{12.6}{د}&\TA{14.6}{ب}\\
\TA{12.8}{ه}&\TA{16}{د}&\TA{13}{ب}&\TA{11}{و}&\TA{12.6}{ا}&\TA{14.6}{ج}\\
\TA{12.8}{و}&\TA{16}{ج}&\TA{13}{ا}&\TA{11}{ه}&\TA{12.6}{ب}&\TA{14.6}{د}\\
\TA{12.8}{ج}&\TA{16}{و}&\TA{13}{ب}&\TA{11}{د}&\TA{12.6}{ا}&\TA{14.6}{ه}\\
\TA{12.8}{د}&\TA{16}{ه}&\TA{13}{ا}&\TA{11}{ج}&\TA{12.6}{ب}&\TA{14.6}{و}\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\Row{What we have said is enough for anyone with a head for it.}{ومما ذكرناه كفاية لمن له فطانة}
\HeadD{sec12}{Proposition 10}{Proposition 10}{شكل )\Over{ي}}{}
\Row{If a ratio is compounded of two ratios, the ratio of each magnitude on either side to each magnitude on the other side is compounded of two ratios between the four remaining magnitudes of the six. The condition is that the two antecedents come from the side containing the consequent of the second compound ratio, and the two consequents from the side containing its antecedent.}{اذا تالفت نسبة من نسبتين كانت نسبة كل واحد من مقادير احد الحيزين الى كل واحد من مقادير الحيز الاخر مؤلفة من نسبتين تقعان بين المقادير الاربعة الباقية من الستّة بشرط ان يجعل مقدماهما من الحيز الذى فيه تالى المؤلفة الثانية وتالياهما من الحيز الذى منه مقدمها}
\Row{Let the ratio of \Pt{A} to \Pt{B} be compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{W}. I say that the ratio of each of the magnitudes \Pt{A}, \Pt{D}, and \Pt{W} to each of the magnitudes \Pt{B}, \Pt{G}, and \Pt{E} is compounded of two ratios between the other four magnitudes, subject to the condition just stated.}{فليكن نسبة \Over{ا} الى \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{و} اقول فيكون نسبة كل واحد من مقادير \Over{ا} \Over{د} \Over{و} الى كل واحد من مقادير \Over{ب} \Over{ج} \Over{ه} مؤلفة من نسبتين تقعان بين المقادير الاربعة الباقية بالشرط المذكور}
\Row{For instance, the ratio of \Pt{A} to \Pt{G} is compounded of two ratios between the four magnitudes \Pt{D}, \Pt{W}, \Pt{B}, and \Pt{E}, provided that the two antecedents come from the side containing \Pt{G}, namely the magnitudes \Pt{B} and \Pt{E}, and the two consequents come from the side containing \Pt{A}, namely \Pt{D} and \Pt{W}. The claim then comes to this: the ratio of \Pt{A} to \Pt{G} is compounded either of the ratios of \Pt{B} to \Pt{D} and \Pt{E} to \Pt{W}, or of the ratios of \Pt{B} to \Pt{W} and \Pt{E} to \Pt{D}.}{مثلا تكون نسبة \Over{ا} الى \Over{ج} مؤلفة من نسبتين تقعان بين مقادير \Over{د} \Over{و} \Over{ب} \Over{ه} الاربعة بشرط ان يكون المقدمان من الحيز الذى فيه \Over{ج} وهما مقدار \Over{ب} \Over{ه} والتاليان من الحيز الذى فيه \Over{ا} وهما \Over{د} \Over{و} فتصير الدعوى هكذا نسبة \Over{ا} الى \Over{ج} مؤلفة اما من نسبتى \Over{ب} \Over{د} \Over{ه} \Over{و} او من نسبتى \Over{ب} \Over{و} \Over{ه} \Over{د}}
\Row{Proof: If we take the height of the solid with edges \Pt{A}, \Pt{D}, and \Pt{W} to be the magnitude \Pt{A}, and the height of the solid with edges \Pt{B}, \Pt{G}, and \Pt{E} to be the magnitude \Pt{G}, then the ratio of \Pt{A} to \Pt{G} is, reciprocally, the ratio of the base of the solid with edges \Pt{B}, \Pt{G}, and \Pt{E}, which is the rectangle with sides \Pt{B} and \Pt{E}, to the base of the solid with edges \Pt{A}, \Pt{D}, and \Pt{W}, that is, the rectangle with sides \Pt{D} and \Pt{W}. This is shown in the thirty-fourth and thirty-fifth propositions of Book Eleven of the \emph{Elements}:\EnNote{XI.34 in today’s numbering.} in equal solids the heights are to one another as the bases are to one another, reciprocally.}{برهانه انّا اذا جعلنا ارتفاع مجسم \Over{ا} \Over{د} \Over{و} مقدار \Over{ا} وارتفاع مجسم \Over{ب} \Over{ج} \Over{ه} مقدار \Over{ج} كانت نسبة \Over{ا} الى \Over{ج} كنسبة قاعدة مجسم \Over{ب} \Over{ج} \Over{ه} \PrAr{13}التى هى مسطح \Over{ب} فى \Over{ه} الى قاعدة مجسم \Over{ا} \Over{د} \Over{و} اعنى مسطح \Over{د} فى \Over{و} بالتكافى كما يبين فى الشكلين الرابع والخامس بعد الثلثين من المقالة الحادية عشرة من كتاب الاصول\ArNote{هو الشكل الرابع والثلاثون في الترقيم المتداول اليوم.} وهو ان فى المجسّمات المتساوية نسبة الارتفاعات الى الارتفاعات كنسبة القواعد الى القواعد بالتكافى}
\Row{The ratio of the rectangle with sides \Pt{B} and \Pt{E} to the rectangle with sides \Pt{D} and \Pt{W} is compounded of the ratios of their sides: the ratio of \Pt{B} to \Pt{D} and the ratio of \Pt{E} to \Pt{W}, or the ratio of \Pt{B} to \Pt{W} and the ratio of \Pt{E} to \Pt{D}. So the ratio of height \Pt{A} to height \Pt{G} is compounded of one of the two pairs just mentioned. The same holds in all the other forms, and that is what we wanted.}{وكانت نسبة مسطح \Over{ب} فى \Over{ه} الى مسطح \Over{د} فى \Over{و} مؤلفة من نسب اضلاعهما اعنى من نسبة \Over{ب} الى \Over{د} ومن نسبة \Over{ه} الى \Over{و} او من نسبة \Over{ب} الى \Over{و} ومن \Over{ه} الى \Over{د} فاذن نسبة ارتفاع \Over{ا} الى ارتفاع \Over{ج} مؤلفة من احد الصفين المذكورين وهكذا فى سائر الصور وذلك ما اردناه}
\Row{Now since each side contains three magnitudes, there are nine ratios of magnitudes on one side to magnitudes on the other. Since each ratio can be compounded from ratios of the remaining magnitudes in two ways, there are eighteen forms of compound ratio with antecedents from one side and consequents from the other. If we take the antecedents from each side in turn, the eighteen forms are doubled to thirty-six. Each ratio in the second half is the inverse of one of the ratios in the first half. On this reckoning, every compound ratio goes together with thirty-five other compound ratios. Here is a table setting them out in detail:}{ولكن كل حيز مشتمل على ثلثة مقادير كانت نسب المقادير التى من حيز الى المقادير التى فى الحيز الاخر تسعة ولكون كل نسبة مؤلفة من نسب المقادير الباقية على وجهين من التأليف تصير النسب المؤلفة الواقعة بين مقدمات احد الحيزين وتوالى الاخر على ثمانية عشر وجهاً واذا اخذنا المقدمات من كل واحد من الحيزين تضاعفت الوجوه الثمانية عشر فصارت ستة وثلثين ويكون كل واحد من النصف الاخير خلافا لاحدى النسب من النصف الاول وبهذا الاعتبار يكون كل نسبة مؤلفة ملازمة لخمسة وثلثين نسبة مؤلفة وقد اوردنا تفصيلها فى جدول هو هذا}
\RowC{\vskip 3pt\noindent \strut \PrEn{14}\par\nobreak\vskip-\baselineskip \FigE{\vtop{\hbox{{\TabE
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multirow{3}{*}{\TC{9.6}{No.}}&\multicolumn{2}{c}{\multirow{2}{*}{\TC{23.4}{Compound ratio}}}&\multicolumn{4}{c}{\TC{46.8}{Simple components}}\\\cmidrule(lr){4-7}
&&&\multicolumn{2}{c}{\TC{23.4}{First}}&\multicolumn{2}{c}{\TC{23.4}{Second}}\\\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}\\\midrule
\TC{9.6}{(1)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(2)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}\\
\TC{9.6}{(3)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(4)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}\\
\TC{9.6}{(5)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(6)}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}\\
\TC{9.6}{(7)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(8)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(9)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(10)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(11)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}\\
\TC{9.6}{(12)}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(13)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}\\
\TC{9.6}{(14)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(15)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}\\
\TC{9.6}{(16)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(17)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}\\
\TC{9.6}{(18)}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}\\
\bottomrule
\end{tabular}}}\kern 9pt\hbox{{\TabE
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multirow{3}{*}{\TC{9.6}{No.}}&\multicolumn{2}{c}{\multirow{2}{*}{\TC{23.4}{Compound ratio}}}&\multicolumn{4}{c}{\TC{46.8}{Simple components}}\\\cmidrule(lr){4-7}
&&&\multicolumn{2}{c}{\TC{23.4}{First}}&\multicolumn{2}{c}{\TC{23.4}{Second}}\\\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}&\TC{11.7}{ante-\\cedent}&\TC{11.7}{conse-\\quent}\\\midrule
\TC{9.6}{1}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{2}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}\\
\TC{9.6}{3}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{4}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}\\
\TC{9.6}{5}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{6}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}\\
\TC{9.6}{7}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{8}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{9}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{10}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{11}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{E}}\\
\TC{9.6}{12}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{13}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}\\
\TC{9.6}{14}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{15}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{G}}\\
\TC{9.6}{16}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{17}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{G}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{B}}\\
\TC{9.6}{18}&\TC{11.7}{\Pt{E}}&\TC{11.7}{\Pt{W}}&\TC{11.7}{\Pt{D}}&\TC{11.7}{\Pt{B}}&\TC{11.7}{\Pt{A}}&\TC{11.7}{\Pt{G}}\\
\bottomrule
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{14}\par\nobreak\vskip-\baselineskip \FigA{\vtop{\hbox{{\TabA
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multicolumn{4}{c}{\TA{46.8}{البسيطتين المؤلفة منهما}}&\multicolumn{2}{c}{\multirow{2}{*}{\TA{23.4}{النسبة المؤلفة}}}&\multirow{3}{*}{\TA{9.6}{الاعداد}}\\\cmidrule(lr){1-4}
\multicolumn{2}{c}{\TA{23.4}{الثانية}}&\multicolumn{2}{c}{\TA{23.4}{الاولى}}&&&\\\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\\\midrule
\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{9.6}{)\Over{ا}(}\\
\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{9.6}{)\Over{ب}(}\\
\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{9.6}{)\Over{ج}(}\\
\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{9.6}{)\Over{د}(}\\
\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{9.6}{)\Over{ه}(}\\
\TA{11.7}{د}&\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{9.6}{)\Over{و}(}\\
\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{9.6}{)\Over{ز}(}\\
\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{9.6}{)\Over{ح}(}\\
\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{9.6}{)\Over{ط}(}\\
\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{9.6}{)\Over{ي}(}\\
\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{9.6}{)\Over{يا}(}\\
\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{9.6}{)\Over{يب}(}\\
\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{و}&\TA{9.6}{)\Over{يج}(}\\
\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{11.7}{ب}&\TA{11.7}{و}&\TA{9.6}{)\Over{يد}(}\\
\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{و}&\TA{9.6}{)\Over{يه}(}\\
\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{11.7}{ج}&\TA{11.7}{و}&\TA{9.6}{)\Over{يو}(}\\
\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{9.6}{)\Over{يز}(}\\
\TA{11.7}{د}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{11.7}{ه}&\TA{11.7}{و}&\TA{9.6}{)\Over{يح}(}\\
\bottomrule
\end{tabular}}}\kern 9pt\hbox{{\TabA
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multicolumn{4}{c}{\TA{46.8}{البسيطتين المؤلفة منهما}}&\multicolumn{2}{c}{\multirow{2}{*}{\TA{23.4}{النسبة المؤلفة}}}&\multirow{3}{*}{\TA{9.6}{الاعداد}}\\\cmidrule(lr){1-4}
\multicolumn{2}{c}{\TA{23.4}{الثانية}}&\multicolumn{2}{c}{\TA{23.4}{الاولى}}&&&\\\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\TA{11.7}{التالى}&\TA{11.7}{المقدم}&\\\midrule
\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{9.6}{١}\\
\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{9.6}{٢}\\
\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{9.6}{٣}\\
\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{9.6}{٤}\\
\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{9.6}{٥}\\
\TA{11.7}{ج}&\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{9.6}{٦}\\
\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{9.6}{٧}\\
\TA{11.7}{ب}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{9.6}{٨}\\
\TA{11.7}{ه}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{9.6}{٩}\\
\TA{11.7}{ب}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ج}&\TA{9.6}{١٠}\\
\TA{11.7}{ه}&\TA{11.7}{د}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{9.6}{١١}\\
\TA{11.7}{ب}&\TA{11.7}{د}&\TA{11.7}{ه}&\TA{11.7}{ا}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{9.6}{١٢}\\
\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{9.6}{١٣}\\
\TA{11.7}{ب}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{11.7}{ا}&\TA{11.7}{ه}&\TA{9.6}{١٤}\\
\TA{11.7}{ج}&\TA{11.7}{و}&\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ه}&\TA{9.6}{١٥}\\
\TA{11.7}{ب}&\TA{11.7}{و}&\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{11.7}{د}&\TA{11.7}{ه}&\TA{9.6}{١٦}\\
\TA{11.7}{ب}&\TA{11.7}{ا}&\TA{11.7}{ج}&\TA{11.7}{د}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{9.6}{١٧}\\
\TA{11.7}{ج}&\TA{11.7}{ا}&\TA{11.7}{ب}&\TA{11.7}{د}&\TA{11.7}{و}&\TA{11.7}{ه}&\TA{9.6}{١٨}\\
\bottomrule
\end{tabular}}}}}\vskip 3pt}
\Row{If we also take the order of the two simple ratios into account, the number doubles, since either ratio can be put before the other, and the ratios that go together number seventy-two.}{ثم انا ان اعتبرنا ترتيب النسبتين البسيطتين تضاعف العدد لامكان اختلافهما بالتقديم والتأخير وصارت النسب المتلازمة اثنين وسبعين}
\HeadD{sec13}{Proposition 11}{\PrEn{15}Proposition 11}{\PrAr{15}شكل )\Over{يا}}{}
\Row{If, in any ratio compounded of two ratios, two magnitudes from opposite sides are equal, the four remaining magnitudes are in proportion, provided that each side supplies an antecedent and a consequent. I mean that the proportion is reciprocal.}{اذا تساوى مقداران من حيزين فى اى نسبة مؤلفة من نسبتين فرض كانت الاربعة الباقية متناسبة بشرط ان يكون فيما يبقى من كل حيز مقدما وتاليا اعنى يكون التناسب بالتكافى}
\Row{Suppose, for example, that the ratio of \Pt{A} to \Pt{B} is compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{W}, and that \Pt{A} on the first side equals \Pt{G} on the second side. I say that the four remaining magnitudes, \Pt{B}, \Pt{D}, \Pt{E}, and \Pt{W}, are reciprocally proportional. That is, if one antecedent is one of the two magnitudes \Pt{B} and \Pt{E} on the second side, and its consequent is on the first side, then the other antecedent is one of the two magnitudes \Pt{D} and \Pt{W} on the first side, and its consequent is on the second side. Thus \Pt{B} is to \Pt{D} as \Pt{W} is to \Pt{E}, and \Pt{B} is to \Pt{W} as \Pt{D} is to \Pt{E}, and so on in the same way.}{مثلا ان كانت نسبة \Over{ا} الى \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{و} وكان \Over{ا} من الحيز الاول مساويا لـ\Over{ج} من الحيز الثانى اقول فتكون مقادير \Over{ب} \Over{د} \Over{ه} \Over{و} الاربعة الباقية متناسبة على التكافى اعنى ان كان احد المتقدمين احد مقدارى \Over{ب} \Over{ه} اللذين هما من الحيز الثانى وتاليه من الحيز الاول كان المقدم الاخر احد مقدارى \Over{د} \Over{و} اللذين هما من الحيز الاول وتاليه من الحيز الثانى فيكون نسبة \Over{ب} الى \Over{د} كنسبة \Over{و} الى \Over{ه} ونسبة \Over{ب} الى \Over{و} كنسبة \Over{د} الى \Over{ه} وعلى هذا القياس}
\Row{Proof: It was shown in the thirty-third proposition of the eleventh book of the \emph{Elements}\EnNote{XI.32 in today’s numbering.} that solids of equal height are to one another as their bases are to one another. Here the solids on the two sides are equal, and two magnitudes from the two sides are equal. If we take those magnitudes as the heights of the solids, the solids have equal heights, and the ratio of height to height is the ratio of base to base. So the bases too are equal. The sides of equal plane figures with equal angles are reciprocally proportional. Therefore the four remaining magnitudes, which are the sides of the two plane figures, are reciprocally proportional, and that is what we wanted.}{برهانه وقد تبين فى الشكل الثالث والثلثين من المقالة الحادية عشرة من كتاب الاصول\ArNote{هو الشكل الثاني والثلاثون في الترقيم المتداول اليوم.} ان نسب المجسمات المتساوية الارتفاعات بعضها الى بعض كنسبة قواعدها بعضها الى بعض ولما كان ههنا مجسما الحيزان متساويين وكان مقداران من الحيزين متساويين فاذا فرضنا انهما ارتفاعا المجسمين صارت المجسمان متساوى ارتفاع وتكون نسبة الارتفاع الى الارتفاع كنسبة القاعدة الى القاعدة فيكون القاعدتان ايضاً متساويتين واضلاع السطوح المتساوية المتساوية الزاويتين متناسبة بالتكافى فاذن المقادير الاربعة الباقية التى هى اضلاع السطحين متناسبة بالتكافى وذلك ما اردناه}
\Row{This shows that compound ratios bring with them matching simple ratios between four of their magnitudes in nine cases, arising from pairing each magnitude on one side with each on the other. We have set them out in the following table.}{ويتبين من هذا ان النسب المؤلفة تستلزم نسباً بسيطة متشابهة بين اربعة من مقاديرها فى تسع صور تحدث من ازدواج مقادير الحيزين بالاخر وقد وضعناهما فى جدول هو هذا}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{G}}&\TC{11}{\Pt{D}}&\\
&\TC{11}{\Pt{E}}&\TC{11}{\Pt{W}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&&\TA{11}{ا}\\
&\TA{11}{د}&\TA{11}{ج}\\
\TA{11}{و}&\TA{11}{ه}&\\
\end{tabular}}}}}\vskip 3pt}
\RowC{\vskip 3pt\noindent \strut \PrEn{16}\par\nobreak\vskip-\baselineskip \FigE{{\TabE
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multirow{3}{*}{\TC{9.6}{No.}}&\multicolumn{2}{c}{\multirow{2}{*}{\TC{19.2}{Equal pair on\\the two sides}}}&\multicolumn{4}{c}{\TC{51.2}{Four in proportion}}\\\cmidrule(lr){4-7}
&&&\multicolumn{2}{c}{\TC{25.6}{First}}&\multicolumn{2}{c}{\TC{25.6}{Second}}\\\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
&\TC{9.6}{First}&\TC{9.6}{Second}&\TC{12.8}{ante-\\cedent}&\TC{12.8}{conse-\\quent}&\TC{12.8}{ante-\\cedent}&\TC{12.8}{conse-\\quent}\\\midrule
\TC{9.6}{(1)}&\TC{9.6}{\Pt{A}}&\TC{9.6}{\Pt{B}}&\TC{12.8}{\Pt{G}}&\TC{12.8}{\Pt{D}}&\TC{12.8}{\Pt{W}}&\TC{12.8}{\Pt{E}}\\
\TC{9.6}{(2)}&\TC{9.6}{\Pt{A}}&\TC{9.6}{\Pt{G}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{D}}&\TC{12.8}{\Pt{W}}&\TC{12.8}{\Pt{E}}\\
\TC{9.6}{(3)}&\TC{9.6}{\Pt{A}}&\TC{9.6}{\Pt{E}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{D}}&\TC{12.8}{\Pt{W}}&\TC{12.8}{\Pt{G}}\\
\TC{9.6}{(4)}&\TC{9.6}{\Pt{D}}&\TC{9.6}{\Pt{B}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{G}}&\TC{12.8}{\Pt{E}}&\TC{12.8}{\Pt{W}}\\
\TC{9.6}{(5)}&\TC{9.6}{\Pt{D}}&\TC{9.6}{\Pt{G}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{E}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{W}}\\
\TC{9.6}{(6)}&\TC{9.6}{\Pt{D}}&\TC{9.6}{\Pt{E}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{G}}&\TC{12.8}{\Pt{W}}\\
\TC{9.6}{(7)}&\TC{9.6}{\Pt{W}}&\TC{9.6}{\Pt{B}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{G}}&\TC{12.8}{\Pt{E}}&\TC{12.8}{\Pt{D}}\\
\TC{9.6}{(8)}&\TC{9.6}{\Pt{W}}&\TC{9.6}{\Pt{G}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{E}}&\TC{12.8}{\Pt{D}}\\
\TC{9.6}{(9)}&\TC{9.6}{\Pt{W}}&\TC{9.6}{\Pt{E}}&\TC{12.8}{\Pt{A}}&\TC{12.8}{\Pt{B}}&\TC{12.8}{\Pt{G}}&\TC{12.8}{\Pt{D}}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{16}\par\nobreak\vskip-\baselineskip \FigA{{\TabA
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multicolumn{4}{c}{\TA{51.2}{الاربعة المتناسبة}}&\multicolumn{2}{c}{\multirow{2}{*}{\TA{19.2}{المتساويان فى الحيزين}}}&\multirow{3}{*}{\TA{9.6}{الاعداد}}\\\cmidrule(lr){1-4}
\multicolumn{2}{c}{\TA{25.6}{الثانى}}&\multicolumn{2}{c}{\TA{25.6}{الاول}}&&&\\\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
\TA{12.8}{تالى}&\TA{12.8}{مقدم}&\TA{12.8}{تالى}&\TA{12.8}{مقدم}&\TA{9.6}{ثانى}&\TA{9.6}{اول}&\\\midrule
\TA{12.8}{ه}&\TA{12.8}{و}&\TA{12.8}{د}&\TA{12.8}{ج}&\TA{9.6}{ب}&\TA{9.6}{ا}&\TA{9.6}{)\Over{ا}(}\\
\TA{12.8}{ه}&\TA{12.8}{و}&\TA{12.8}{د}&\TA{12.8}{ب}&\TA{9.6}{ج}&\TA{9.6}{ا}&\TA{9.6}{)\Over{ب}(}\\
\TA{12.8}{ج}&\TA{12.8}{و}&\TA{12.8}{د}&\TA{12.8}{ب}&\TA{9.6}{ه}&\TA{9.6}{ا}&\TA{9.6}{)\Over{ج}(}\\
\TA{12.8}{و}&\TA{12.8}{ه}&\TA{12.8}{ج}&\TA{12.8}{ا}&\TA{9.6}{ب}&\TA{9.6}{د}&\TA{9.6}{)\Over{د}(}\\
\TA{12.8}{و}&\TA{12.8}{ب}&\TA{12.8}{ه}&\TA{12.8}{ا}&\TA{9.6}{ج}&\TA{9.6}{د}&\TA{9.6}{)\Over{ه}(}\\
\TA{12.8}{و}&\TA{12.8}{ج}&\TA{12.8}{ب}&\TA{12.8}{ا}&\TA{9.6}{ه}&\TA{9.6}{د}&\TA{9.6}{)\Over{و}(}\\
\TA{12.8}{د}&\TA{12.8}{ه}&\TA{12.8}{ج}&\TA{12.8}{ا}&\TA{9.6}{ب}&\TA{9.6}{و}&\TA{9.6}{)\Over{ز}(}\\
\TA{12.8}{د}&\TA{12.8}{ه}&\TA{12.8}{ب}&\TA{12.8}{ا}&\TA{9.6}{ج}&\TA{9.6}{و}&\TA{9.6}{)\Over{ح}(}\\
\TA{12.8}{د}&\TA{12.8}{ج}&\TA{12.8}{ب}&\TA{12.8}{ا}&\TA{9.6}{ه}&\TA{9.6}{و}&\TA{9.6}{)\Over{ط}(}\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\HeadD{sec14}{Proposition 12}{Proposition 12}{شكل )\Over{يب}}{}
\Row{If, on the other hand, the two equal magnitudes are on the same side, the compound ratio does not bring with it any simple ratios. The result can also be seen another way. Let us go back to the example and make the ratio of \Pt{D} to \Pt{Z} equal to the ratio of \Pt{E} to \Pt{W}. Then, by equality in order, \Pt{G} is to \Pt{Z} as \Pt{A} is to \Pt{B}. In our hypothesis \Pt{G} was equal to \Pt{A}, so \Pt{Z} is equal to \Pt{B}. And the ratio of \Pt{Z} to \Pt{D} \Sl{}is the ratio of \Pt{B} to \Pt{D}\Sr{}. The ratio of \Pt{Z} to \Pt{D} was equal to the ratio of \Pt{W} to \Pt{E}. So \Pt{B} is to \Pt{D} as \Pt{W} is to \Pt{E}, and that is what we wanted.}{اما اذا كان المقداران المتساويان من حيز واحد فلا تستلزم نسباً بسيطة ويتبين هذا المطلوب ايضاً من وجه اخر فلنعد المثال المذكور ونجعل نسبة \Over{د} الى \Over{ز} كنسبة \Over{ه} الى \Over{و} فيكون بالمساواة المنتظمة نسبة \Over{ج} الى \Over{ز} كنسبة \Over{ا} الى \Over{ب} وكان \Over{ج} مساويا لـ\Over{ا} فى الفرض المذكور فيكون \Over{ز} مساويا لـ\Over{ب} ونسبة \Over{ز} الى \Over{د} \Sr{}كنسبة \Over{ب} الى \Over{د}\Sl{} وكانت نسبة \Over{ز} الى \Over{د} كنسبة \Over{و} الى \Over{ه} فاذن نسبة \Over{ب} الى \Over{د} كنسبة \Over{و} الى \Over{ه} وذلك ما اردناه}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&\TC{11}{\Pt{T}}&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{H}}&\TC{11}{\Sl{}\Pt{G}\Sr{} \Pt{D}}&\TC{11}{\Pt{Z}}\\
&\TC{11}{\Pt{E}}&\TC{11}{\Pt{W}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&\TA{11}{ط}&\TA{11}{ا}\\
\TA{11}{ز}&\TA{11}{\Sr{}\Over{ج}\Sl{} \Over{د}}&\TA{11}{ح}\\
\TA{11}{و}&\TA{11}{ه}&\\
\end{tabular}}}}}\vskip 3pt}
\Row{Again, suppose \Pt{B} equals \Pt{D}. Make the ratio of \Pt{W} to \Pt{E} equal to that of \Pt{G} to \Pt{H}, and the ratio of \Pt{G} to \Pt{D} equal to that of \Pt{A} to \Pt{T}. Then \Pt{A} is to \Pt{T} as \Pt{G} is to \Pt{D}, and \Pt{T} is to \Pt{B} as \Pt{H} is to \Pt{G}, which is the ratio of \Pt{E} to \Pt{W}. By disturbed equality, \Pt{H} is to \Pt{D} as \Pt{A} is to \Pt{B}. Now \Pt{B} was equal to \Pt{D}, so \Pt{A} in turn equals \Pt{H}. But the ratio of \Pt{H} to \Pt{G} is the ratio of \Pt{E} to \Pt{W}, so \Pt{A} is to \Pt{G} as \Pt{E} is to \Pt{W}, and that is what we wanted. Let us prove the other cases in the same way.}{ايضاً ان فرضنا \Over{ب} مساويا لـ\Over{د} نجعل نسبة \Over{و} الى \Over{ه} كنسبة \Over{ج} الى \Over{ح} ونسبة \Over{ج} الى \Over{د} كنسبة \Over{ا} الى \Over{ط} فيكون نسبة \Over{ا} الى \Over{ط} كنسبة \Over{ج} الى \Over{د} ونسبة \Over{ط} الى \Over{ب} كنسبة \Over{ح} الى \Over{ج} المساوية لنسبة \Over{ه} الى \Over{و} فبالمساواة \PrAr{17}المضطربة تكون نسبة \Over{ح} الى \Over{د} كنسبة \Over{ا} الى \Over{ب} وكان \Over{ب} مساويا لـ\Over{د} فيكون ايضاً \Over{ا} مساويا لـ\Over{ح} ولكن نسبة \Over{ح} الى \Over{ج} كنسبة \Over{ه} الى \Over{و} فيكون نسبة \Over{ا} الى \Over{ج} كنسبة \Over{ه} الى \Over{و} وذلك ما اردناه ولنبيّن على قياسه فى غيره من الصور}
\HeadD{sec15}{Proposition 13}{Proposition 13}{شكل )\Over{يج}}{}
\Row{Every simple ratio is compounded of two ratios, one equal to that ratio and the other the ratio of equality. Let the ratio of \Pt{A} to \Pt{B} be a simple ratio. I say that it is compounded of the two ratios just described.}{كل نسبة بسيطة فهى مؤلفة من نسبتين احدهما مثل تلك النسبة والاخرى نسبة المثل فليكن نسبة \Over{ا} الى \Over{ب} نسبة بسيطة اقول فهى مؤلفة من النسبتين المذكورتين}
\Row{Proof: Let \Pt{G} be to \Pt{D} as \Pt{A} is to \Pt{B}, and let \Pt{E} equal \Pt{D}. Then the ratio of \Pt{G} to \Pt{D} is compounded of the ratio of \Pt{G} to \Pt{E}, which equals the ratio of \Pt{G} to \Pt{D}, and the ratio of \Pt{E} to \Pt{D}, two equal magnitudes, which is the ratio of equality. So the ratio of \Pt{A} to \Pt{B} is compounded of them as well, and that is what we wanted. Conversely, every ratio compounded of a given ratio and the ratio of equality amounts to a simple ratio equal to that compound ratio. This is clear from what we have said. It also follows that the ratio of equality is compounded of ratios equal to itself.}{برهانه ليكن نسبة \Over{ج} الى \Over{د} كنسبة \Over{ا} الى \Over{ب} وليكن \Over{ه} مساويا لـ\Over{د} فنسبة \Over{ج} الى \Over{د} مؤلفة من نسبة \Over{ج} \Over{ه} المساوية لنسبة \Over{ج} الى \Over{د} ومن نسبة \Over{ه} الى \Over{د} المتساويتين وهى نسبة المثل فاذن نسبة \Over{ا} الى \Over{ب} ايضاً مؤلفة منها وذلك ما اردناه وبالعكس كل نسبة مؤلفة من نسبة مفروضة ومن نسبة المثل فهى فى قوة نسبة بسيطة مساوية لتلك المؤلفة وبيانه ظاهر ممّا قلنا وقد تبين من هذا ايضاً ان نسبة المثل مؤلفة من نسب مساوية لها}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{G}}&\TC{11}{\Pt{E}}&\TC{11}{\Pt{D}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&&\TA{11}{ا}\\
\TA{11}{د}&\TA{11}{ه}&\TA{11}{ج}\\
\end{tabular}}}}}\vskip 3pt}
\HeadD{sec16}{Proposition 14}{Proposition 14}{شكل )\Over{يد}}{}
\Row{The ratio of equality is compounded of any ratio you like and its inverse. Let \Pt{A} to \Pt{B} be the ratio of equality, let \Pt{G} to \Pt{D} be any ratio, and let the ratio of \Pt{W} to \Pt{E} equal that of \Pt{G} to \Pt{D}. I say that the ratio of \Pt{A} to \Pt{B} is compounded of the two ratios \Pt{G} to \Pt{D} \Sl{}and \Pt{E} to \Pt{W}\Sr{}}{نسبة المثل مؤلفة من اى نسبة اتفقت ومن خلافها فليكن نسبة \Over{ا} الى \Over{ب} نسبة المثل ونسبة \Over{ج} الى \Over{د} نسبة ما ونسبة \Over{و} الى \Over{ه} مثل نسبة \Over{ج} الى \Over{د} اقول فنسبة \Over{ا} الى \Over{ب} مؤلفة من نسبتى \Over{ج} \Over{د} \Sr{}\Over{ه} \Over{و}\Sl{}}
\Row{Proof: Let \Pt{Z} equal \Pt{G}. Since \Pt{G} is to \Pt{D} as \Pt{W} is to \Pt{E}, the ratio of \Pt{D} to \Pt{Z}, that is, to \Pt{G}, equals that of \Pt{E} to \Pt{W}. The ratio of \Pt{G} to \Pt{Z}, which is the ratio of equality, is therefore compounded of the ratios of \Pt{G} to \Pt{D} and \Pt{E} to \Pt{W}. So the ratio of \Pt{A} to \Pt{B} is compounded of them as well. Clearly, they are a given ratio and its inverse. Let this be the end of our discussion of compound ratios.}{وبرهانه ليكن \Over{ز} مساويا لـ\Over{ج} فلكون نسبة \Over{ج} الى \Over{د} كنسبة \Over{و} الى \Over{ه} يكون نسبة \Over{د} الى \Over{ز} اعنى الى \Over{ج} مساوية لنسبة \Over{ه} الى \Over{و} فيكون نسبة \Over{ج} الى \Over{ز} التى نسبة المثل مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{و} فاذن نسبة \Over{ا} الى \Over{ب} ايضاً مؤلفة منهما وظاهر انهما نسبة مفروضة وخلافها وليكن هذا اخر كلامنا فى النسب المؤلفة}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{11}{\Pt{A}}&&\TC{11}{\Pt{B}}\\
\TC{11}{\Pt{G}}&\TC{11}{\Pt{D}}&\TC{11}{\Pt{Z}}\\
&\TC{11}{\Pt{E}}&\TC{11}{\Pt{W}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{11}{ب}&&\TA{11}{ا}\\
\TA{11}{ز}&\TA{11}{د}&\TA{11}{ج}\\
\TA{11}{و}&\TA{11}{ه}&\\
\end{tabular}}}}}\vskip 3pt}
\HeadB{0}{book2}{Book Two: On the plane cutting figure and the ratios that occur in it, in eleven chapters}{\PrEn{18}Book Two}{On the plane cutting figure and the ratios that occur in it, in eleven chapters}{\PrAr{18}المقالة الثانية}{فى الشكل القُطَاع السطحى وما يقع فيه من النسب احد عشر فصلا}
\HeadC{1}{ch2.1}{Chapter One: What the plane cutting figure is, with an overview of its forms and ratios}{Chapter One}{What the plane cutting figure is, with an overview of its forms and ratios}{الفصل الاول}{فى ماهية الشكل القطاع السطحى وذكر صوره ونسبه مجملا}
\Row{Take any four straight lines such that every pair intersects and no more than two intersect at any one point. The figure they make is the plane cutting figure. We qualify it as “plane” only because it can lie only on a single plane surface.}{كل اربعة خطوط مستقيمة يتقاطع كل اثنين منهما ولا يتقاطع اكثر من اثنين على نقطة واحدة فالشكل الحادث منها هو القطاع السطحى وانما قيّدنا بالسطحى لانه لا يمكن ان يقع الا على سطح واحد مستو}
\Row{The people of this science say that this figure has twelve forms, no more and no fewer. They show it this way. Suppose two straight lines, such as \Pt{AB} and \Pt{AG}, meet at a point. Let a third straight line cut them both, meeting line \Pt{AB} first at a point other than \Pt{A}; let that be point \Pt{B}. Extend it until it cuts line \Pt{AG} at a point other than \Pt{G}; let that be point \Pt{D}. Point \Pt{D} must lie either outside the interval between the two points \Pt{A} and \Pt{G}, on the side toward \Pt{A}, or between them, or outside on the side toward point \Pt{G}. This gives three forms, as shown here.}{وذكر اهل هذا العلم ان لهذا الشكل اثنا عشرة صورة لا يمكن ان نزيد عليها او ننقص منها وبينوا ذلك بان قالوا اذا تقاطع خطان مستقيمان مثل خطى \Over{اب} \Over{اج} على نقطة ثم قطعهما خط ثالث مثلهما يقطع اولا خط \Over{اب} على نقطة غير نقطة \Over{ا} ولتكن هى نقطة \Over{ب} ثم يخرج الى ان تقطع خط \Over{اج} على غير نقطة \Over{ج} وليكن على نقطة \Over{د} فلا يخلو اما ان تقع نقطة \Over{د} خارجة عما بين نقطتى \Over{اج} الى ما يلى \Over{ا} واما ان تقع بينهما واما ان تقع خارجة الى ما يلى نقطة \Over{ج} وتصير الصور بحسب هذا الاختلاف ثلثا هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{The first form}{\LatFig{95}}\hfil \CapE{The second form}{\LatFig{96}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الصورة الثانية}{\ArFig{96}}\hfil \CapA{الصورة الاولى}{\ArFig{95}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{The third form}{\LatFig{97}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الصورة الثالثة}{\ArFig{97}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{The first form}{\LatFig{95}}\hfil \CapE{The second form}{\LatFig{96}}\hfil \CapE{The third form}{\LatFig{97}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{19}Now let a fourth straight line, \Pt{EG}, cut the three lines. Let it cut line \Pt{AG} at point \Pt{G} and line \Pt{AB} at point \Pt{E}. Point \Pt{E} must lie outside the interval \Pt{AB} on the \Pt{A} side, \Sl{}or between the two,\Sr{} or outside it on the \Pt{B} side. Each of the three forms thus gives three forms, making nine in all, as shown here.}{\PrAr{19}ثم ليقطع الخطوط الثلثة خط رابع مثلها وهو خط \Over{هج} وليقطع خط \Over{اج} على نقطة \Over{ج} وليقطع خط \Over{اب} على نقطة \Over{ه} ولا يخلو اما ان تقع نقطة \Over{ه} خارجة عما بين \Over{اب} الى ما يلى \Over{ا} \Sr{}او تقع بينهما\Sl{} او تقع خارجة الى ما يلى \Over{ب} فتصير كل واحدة من الصور الثلث على ثلث صور ويصير الجميع تسعة على هذا المثال}
\HeadE{Kinds of the first form}{انواع الصورة الاولى}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{100}}}\hfil \vtop{\kern0pt\hbox{\LatFig{101}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{101}}}\hfil \vtop{\kern0pt\hbox{\ArFig{100}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{102}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{102}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{100}}}\hfil \vtop{\kern0pt\hbox{\LatFig{101}}}\hfil \vtop{\kern0pt\hbox{\LatFig{102}}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the second form}{انواع الصورة الثانية}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{104}}}\hfil \vtop{\kern0pt\hbox{\LatFig{105}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{105}}}\hfil \vtop{\kern0pt\hbox{\ArFig{104}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{106}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{106}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{104}}}\hfil \vtop{\kern0pt\hbox{\LatFig{105}}}\hfil \vtop{\kern0pt\hbox{\LatFig{106}}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the third form}{انواع الصورة الثالثة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{108}}}\hfil \vtop{\kern0pt\hbox{\LatFig{109}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{109}}}\hfil \vtop{\kern0pt\hbox{\ArFig{108}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{110}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{110}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{108}}}\hfil \vtop{\kern0pt\hbox{\LatFig{109}}}\hfil \vtop{\kern0pt\hbox{\LatFig{110}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In these forms we have taken account of the intersections of lines \Pt{AB} and \Pt{AG}, of lines \Pt{AB} and \Pt{BD}, and of lines \Pt{AG} and \Pt{GE}. It remains to consider where lines \Pt{BD} and \Pt{GE} intersect. Let that be at \Pt{Z}.}{وقد اعتبر التقاطع فى هذه الصور بين خطى \Over{اب} \Over{اج} وبين خطى \Over{اب} \Over{بد} وبين خطى \Over{اج} \Over{جه} وبقى اعتباره بين خطى \Over{بد} \Over{جه} وليكن على \Over{ز}}
\Row{In the first kind of the first form, the third kind of the second form, and the second kind of the third form, this intersection can lie on either the \Pt{B} side or the \Pt{D} side, and the figure changes accordingly. In the remaining cases it can occur only one way. In the second kinds of the first and second forms and the first kind of the third, the intersection must lie between \Pt{B} and \Pt{D}. In the third kinds of the first and third forms and the first kind of the second, \Pt{GE} must cut line \Pt{BD} before it cuts line \Pt{AB}, so the position of the intersection does not vary in those cases. Once this intersection is taken into account, we see that there are only twelve figures in all. Here they are.}{وهذا التقاطع فى النوع الاول من الصورة الاولى وفى النوع الثالث من الصورة الثانية وفى النوع الثانى من الصورة الثالثة يمكن ان يقع فى احد جهتى \Over{ب} و \Over{د} ويختلف بحسبه الشكل وفى باقى الوجوه لا يمكن ان يقع الا على واحد فانه فى ثانى الصورتين الاولى والثانية وفى اول الثالثة يجب ان يقع هذا التقاطع فيما بين \Over{ب} و \Over{د} وفى ثالث الاولى والثالثة واول الثانية يجب \PrAr{20}ان يقطع \Over{جه} خط \Over{بد} قبل قطعه لخط \Over{اب} ولذلك لا يختلف فيها وقوع هذا التقاطع وقد تبين ان جميع الاشكال بعد اعتبار هذا التقاطع تنحصر فى اثنتى عشر وهذه صورتها}
\HeadE{Kinds of the first form}{انواع الصورة الاولى}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{113}}\hfil \CapE{Second}{\LatFig{114}}\hfil \CapE{First of the third}{\LatFig{115}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{اول الثالث}{\ArFig{115}}\hfil \CapA{الثانى}{\ArFig{114}}\hfil \CapA{الاول}{\ArFig{113}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Second of the third}{\LatFig{116}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{ثانى الثالث}{\ArFig{116}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{113}}\hfil \CapE{Second}{\LatFig{114}}\hfil \CapE{First of the third}{\LatFig{115}}\hfil \CapE{Second of the third}{\LatFig{116}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the second form}{انواع الصورة الثانية}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First of the first}{\LatFig{118}}\hfil \CapE{Second of the first}{\LatFig{119}}\hfil \CapE{Second}{\LatFig{120}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الثانى}{\ArFig{120}}\hfil \CapA{ثانى الاول}{\ArFig{119}}\hfil \CapA{اول الاول}{\ArFig{118}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Third}{\LatFig{121}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الثالث}{\ArFig{121}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First of the first}{\LatFig{118}}\hfil \CapE{Second of the first}{\LatFig{119}}\hfil \CapE{Second}{\LatFig{120}}\hfil \CapE{Third}{\LatFig{121}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the third form}{انواع الصورة الثالثة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{123}}\hfil \CapE{First of the second}{\LatFig{124}}\hfil \CapE{\Sl{}Second of the\Sr{} second}{\LatFig{125}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{\Sr{}ثانى\Sl{} الثانى}{\ArFig{125}}\hfil \CapA{اول الثانى}{\ArFig{124}}\hfil \CapA{الاول}{\ArFig{123}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Third}{\LatFig{126}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الثالث}{\ArFig{126}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{123}}\hfil \CapE{First of the second}{\LatFig{124}}\hfil \CapE{\Sl{}Second of the\Sr{} second}{\LatFig{125}}\hfil \CapE{Third}{\LatFig{126}}\hfil}\vskip 2pt}}{}
\fi
\Row{Despite his mastery of this science, Ḥusām al-Dīn {\textquoteleft}Alī ibn Faḍl Allāh al-Sālār overlooked this last intersection. He said, “This figure has nine forms, no more and no fewer.” Then he said, “The people of this science say that it has twelve forms, but I don’t see how.”}{وقد غفل حسام الدين على بن فضل الله السالار مع تبريزه فى هذا العلم عن اعتبار هذا التقاطع الاخير فقال لهذا الشكل تسع صور لا تزيد عليها ولا تنقص ثم قال وذكر اهل هذا العلم ان له اثنتى عشرة صورة وانا ما ارى له وجها}
\Row{They sometimes establish the ratio for these twelve forms in a single claim, with a single proof that applies to every one of them. They say that the ratio of line \Pt{AB} to line \Pt{BE} is compounded of the ratio of line \Pt{AD} to line \Pt{DG} and the ratio of line \Pt{GZ} to line \Pt{ZE}.}{ثم انهم ربما بينوا نسبة هذه الصور الاثنتى عشر بدعوى واحدة وبرهان واحد ينطبق على كل واحدة منها فقالوا نسبة خط \Over{اب} الى خط \Over{به} مؤلفة من نسبة خط \Over{اد} الى خط \Over{دج} ومن نسبة خط \Over{جز} الى خط \Over{زه}}
\Row{\PrEn{21}Proof: From point \Pt{A}, draw a line parallel to line \Pt{GE} until it meets line \Pt{BD}. This is line \Pt{AH}. The ratio of line \Pt{AH} to line \Pt{GZ} is the ratio of line \Pt{AD} to line \Pt{DG}, since triangles \Pt{DAH} and \Pt{D} \Pt{G} \Pt{Z} are similar. The ratio of line \Pt{AH} to line \Pt{ZE} is compounded of the ratio of line \Pt{AD} to line \Pt{DG} and the ratio of \Pt{GZ} to line \Pt{EZ}. And because triangles \Pt{ABH} and \Pt{EBZ} are similar, it is also the ratio of line \Pt{AB} to line \Pt{BE}. So the ratio of line \Pt{AB} to line \Pt{BE} is compounded of the ratio of line \Pt{AD} to line \Pt{DG} and the ratio of line \Pt{GZ} to line \Pt{ZE}, and that is what we wanted. With the parallel added, the figures look like this.}{\PrAr{21}برهانه نخرج من نقطة \Over{ا} خطا موازيا لخط \Over{جه} الى ان يصل الى خط \Over{بد} وهو خط \Over{اح} ويكون نسبة خط \Over{اح} الى خط \Over{جز} كنسبة خط \Over{اد} الى خط \Over{دج} من جهة تشابه مثلثى \Over{داح} \Over{د} \Over{ج} \Over{ز} ونسبة خط \Over{اح} الى خط \Over{زه} التى هى مؤلفة من نسبة خط \Over{اد} الى خط \Over{دج} ومن نسبة \Over{جز} الى خط \Over{هز} كنسبة خط \Over{اب} الى خط \Over{به} من تشابه مثلثى \Over{ابح} \Over{هبز} فاذن نسبة خط \Over{اب} الى خط \Over{به} مؤلفة من نسبة خط \Over{اد} الى خط \Over{دج} ومن نسبة خط \Over{جز} الى خط \Over{زه} وذلك ما اردناه وتصير الاشكال بزيادة الخط الموازى هكذا}
\HeadE{Kinds of the first form}{انواع الصورة الاولى}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{1}{\LatFig{131}}\hfil \CapE{2}{\LatFig{132}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{٢}{\ArFig{132}}\hfil \CapA{١}{\ArFig{131}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{3}{\LatFig{133}}\hfil \CapE{4}{\LatFig{134}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{٤}{\ArFig{134}}\hfil \CapA{٣}{\ArFig{133}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{1}{\LatFig{131}}\hfil \CapE{2}{\LatFig{132}}\hfil \CapE{3}{\LatFig{133}}\hfil \CapE{4}{\LatFig{134}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the second form}{انواع الصورة الثانية}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{5}{\LatFig{136}}\hfil \CapE{6}{\LatFig{137}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{٦}{\ArFig{137}}\hfil \CapA{٥}{\ArFig{136}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{7}{\LatFig{138}}\hfil \CapE{8}{\LatFig{139}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{٨}{\ArFig{139}}\hfil \CapA{٧}{\ArFig{138}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{5}{\LatFig{136}}\hfil \CapE{6}{\LatFig{137}}\hfil \CapE{7}{\LatFig{138}}\hfil \CapE{8}{\LatFig{139}}\hfil}\vskip 2pt}}{}
\fi
\HeadE{Kinds of the third form}{انواع الصورة الثالثة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{9}{\LatFig{141}}\hfil \CapE{10}{\LatFig{142}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{١٠}{\ArFig{142}}\hfil \CapA{٩}{\ArFig{141}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{11}{\LatFig{143}}\hfil \CapE{12}{\LatFig{144}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{١٢}{\ArFig{144}}\hfil \CapA{١١}{\ArFig{143}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{9}{\LatFig{141}}\hfil \CapE{10}{\LatFig{142}}\hfil \CapE{11}{\LatFig{143}}\hfil \CapE{12}{\LatFig{144}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{22}Each of the other ratios between the lines of this figure can also be established by an argument that works for all the forms.}{\PrAr{22}وسائر النسب التى تقع بين خطوط هذا الشكل يمكن ان يبين على الوجه المشترك ايضاً}
\Row{They say that if we take these configurations and move what is on the right to the left and vice versa, there are twenty-four figures, and the common claims and proofs apply to them all. That is what they say here.}{قالوا واذا اعتبرنا هذه الاوضاع فحوّلنا ما عن جانب اليمين الى جانب اليسار وبالعكس صارت الاشكال اربعة وعشرين والدعاوى والبراهين المشتركة تنطبق على الجميع فهذا ما قالوه ههنا}
\Row{I say that if directions are to be counted, we ought to count them all. In a single plane there are four, indicated by the ends of two unlimited straight lines that cross at right angles. There are six only when depth is taken into account.}{وانا اقول وان اعتبرت الجهات وجب ان يعتبر جميعها وهى بحسب السطح الواحد المستوى اربع تسامتها اطراف خطين مستقيمين غير محدودين يتقاطعان على زوايا قائمة وانما يصير ستة بحسب اعتبار السَمْك}
\Row{Setting out how to count them here is going on at length to no purpose, but following these people leads us to do it. So suppose two unlimited straight lines meet at a point, say lines \Pt{HT} and \Pt{KL} at point \Pt{A}. This gives the four directions \Pt{H}, \Pt{K}, \Pt{T}, and \Pt{L}. Now suppose a third line, say \Pt{MN}, cuts both, meeting line \Pt{HT} at point \Pt{B} and line \Pt{KL} at point \Pt{G}. That gives four triangles, one in each of the four angles, as shown here.}{وتقرير اعتبارها ههنا وان كان فيه تطويل بغير طائل يجرّ اليه متابعة القوم بان نقول اذا فرضنا خطين مستقيمين غير محدودين يتقاطعان على نقطة كخطى \Over{حط} \Over{كل} على نقطة \Over{ا} وحدثت جهات \Over{ح} \Over{ك} \Over{ط} \Over{ل} الاربعة ثم اذا فرضنا ثالثا كخط \Over{من} يقطعهما اما خط \Over{حط} فعلى نقطة \Over{ب} واما خط \Over{كل} فعلى نقطة \Over{ج} حدثت مثلثات اربعة على الزوايا الاربع هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{147}}\hfil \CapE{Second}{\LatFig{148}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الثانى}{\ArFig{148}}\hfil \CapA{الاول}{\ArFig{147}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Third}{\LatFig{149}}\hfil \CapE{Fourth}{\LatFig{150}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{الرابع}{\ArFig{150}}\hfil \CapA{الثالث}{\ArFig{149}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{First}{\LatFig{147}}\hfil \CapE{Second}{\LatFig{148}}\hfil \CapE{Third}{\LatFig{149}}\hfil \CapE{Fourth}{\LatFig{150}}\hfil}\vskip 2pt}}{}
\fi
\Row{It is clear that each of these three lines is divided into three sections. In the first figure, for example, line \Pt{HT} has sections \Pt{HB}, \Pt{BA}, and \Pt{AT}; line \Pt{KL} has sections \Pt{KG}, \Pt{GA}, and \Pt{AL}; and line \Pt{MN} has sections \Pt{MG}, \Pt{GB}, and \Pt{BN}. The same goes for the other figures.}{وظاهر ان كل واحد من هذه الخطوط الثلثة انقسم بثلثة اقسام مثلا فى الشكل الاول خط \Over{حط} باقسام \Over{حب} \Over{با} \Over{اط} وخط \Over{كل} باقسام \Over{كج} \Over{جا} \Over{ال} وخط \Over{من} باقسام \Over{مج} \Over{جب} \Over{بن} وكذلك فى البواقى}
\Row{Now let a fourth line, \Pt{SO}, cut line \Pt{HT} at point \Pt{D}. The cut at point \Pt{D} must be in one of its three sections. If that point lies in section \Pt{HB} and the line goes on to cut line \Pt{KL} at point \Pt{E}, then point \Pt{E} can likewise lie in any of the three sections of line \Pt{KL}.}{ثم اذا فرضنا خطا رابعا وهو خط \Over{سع} فقطع خط \Over{حط} على نقطة \Over{د} ولا محالة يقطع نقطة \Over{د} فى احد الاقسام الثلثة منه فان وقعت فى قسم \Over{حب} ثم قطع خط \Over{كل} على نقطة \Over{ه} امكن ايضاً ان يقع نقطة \Over{ه} فى احد الاقسام الثلثة من خط \Over{كل}}
\Row{If point \Pt{E} lies in section \Pt{KG} and the fourth line cuts line \Pt{MN} at point \Pt{Z}, then point \Pt{Z} can lie in section \Pt{MG} or in section \Pt{BN}. We call these two figures a double case, because point \Pt{E} lies in section \Pt{KG} in both. But if point \Pt{E} lies in section \Pt{GA} of line \Pt{KL}, the fourth line must cut \Pt{MN} in section \Pt{BG}. If the point lies in section \Pt{AL}, the fourth line cuts \Pt{MN} in section \Pt{BN} only. So when \Pt{D} lies in section \Pt{HB}, we get four figures. Here they are.}{فان وقعت نقطة \Over{ه} فى قسم \Over{كج} ثم قطع الخط الرابع خط \Over{من} على نقطة \Over{ز} امكن ان يقع نقطة \Over{ز} فى قسم \Over{مج} وامكن ان يقع فى قسم \Over{بن} ونحن نسمى \PrAr{23}هذين الشكلين بالمثنى لوقوع نقطة \Over{ه} فى كليهما فى قسم \Over{كج} اما ان وقعت نقطة \Over{ه} فى قسم \Over{جا} من خط \Over{كل} قطع \Over{من} فى قسم \Over{بج} لا محالة وان وقعت فى قسم \Over{ال} قطع \Over{من} فى قسم \Over{بن} لا غير ويحدث من وقوع \Over{د} فى قسم \Over{حب} اربعة اشكال هذه صورها}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Double case, (1)}{\LatFig{152}}\hfil \CapE{(2)}{\LatFig{153}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{ب}(}{\ArFig{153}}\hfil \CapA{مثنى )\Over{ا}(}{\ArFig{152}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(3)}{\LatFig{154}}\hfil \CapE{(4)}{\LatFig{155}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{د}(}{\ArFig{155}}\hfil \CapA{)\Over{ج}(}{\ArFig{154}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Double case, (1)}{\LatFig{152}}\hfil \CapE{(2)}{\LatFig{153}}\hfil \CapE{(3)}{\LatFig{154}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(4)}{\LatFig{155}}\hfil}\vskip 2pt}}{}
\fi
\Row{Suppose instead that point \Pt{D} lies in section \Pt{BA} of line \Pt{HT}. If point \Pt{E} is in section \Pt{KG}, then \Pt{Z} necessarily lies in section \Pt{BG}; if in section \Pt{GA}, then \Pt{Z} lies either in section \Pt{GM} or in section \Pt{BN}, and the two are a double case in our terminology; and if in section \Pt{AL}, point \Pt{Z} lies only in section \Pt{BG}. This gives four more figures. Here they are.}{واما ان وقعت نقطة \Over{د} فى قسم \Over{با} من خط \Over{حط} فنقطة \Over{ه} ان وقعت فى قسم \Over{كج} فحينئذ يقع \Over{ز} لا محالة فى قسم \Over{بج} وان وقعت فى قسم \Over{جا} فحينئذ يقع \Over{ز} اما فى قسم \Over{جم} واما فى قسم \Over{بن} ويكونان مثنى بحسب اصطلاحنا وان وقعت فى قسم \Over{ال} وقعت نقطة \Over{ز} فى قسم \Over{بج} لا غير وحدثت اشكال اربعة اخرى هذه صورها}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(1)}{\LatFig{157}}\hfil \CapE{Double case, (2)}{\LatFig{158}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{مثنى )\Over{ب}(}{\ArFig{158}}\hfil \CapA{)\Over{ا}(}{\ArFig{157}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{24}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapE{(3)}{\LatFig{159}}\hfil \CapE{(4)}{\LatFig{160}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{24}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapA{)\Over{د}(}{\ArFig{160}}\hfil \CapA{)\Over{ج}(}{\ArFig{159}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{24}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapE{(1)}{\LatFig{157}}\hfil \CapE{Double case, (2)}{\LatFig{158}}\hfil \CapE{(3)}{\LatFig{159}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(4)}{\LatFig{160}}\hfil}\vskip 2pt}}{}
\fi
\Row{Now suppose point \Pt{D} lies in section \Pt{TA} of the first line, \Pt{HT}. If point \Pt{E} lies in section \Pt{KG}, point \Pt{Z} necessarily lies in section \Pt{MG}; \Sl{}if in section \Pt{GA}, point \Pt{Z} necessarily lies in section \Pt{BG};\Sr{} if in section \Pt{AL}, point \Pt{Z} can lie in section \Pt{GM} or in section \Pt{BN}, and these two figures make a double case. This gives four more figures, as shown here.}{واما ان وقعت نقطة \Over{د} فى قسم \Over{طا} من خط \Over{حط} الاول فان وقعت نقطة \Over{ه} فى قسم \Over{كج} وقعت نقطة \Over{ز} فى قسم \Over{مج} لا محالة \Sr{}وان وقعت فى قسم \Over{جا} وقعت نقطة \Over{ز} فى قسم \Over{بج} لا محالة\Sl{} وان وقعت فى قسم \Over{ال} فنقطة \Over{ز} يمكن ان تقع فى قسم \Over{جم} ويمكن ان تقع فى قسم \Over{بن} ويكونان الشكلان مثنى ويحدث اربعة اشكال اخرى هذه صورها}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(1)}{\LatFig{162}}\hfil \CapE{(2)}{\LatFig{163}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{ب}(}{\ArFig{163}}\hfil \CapA{)\Over{ا}(}{\ArFig{162}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Double case, (3)}{\LatFig{164}}\hfil \CapE{(4)}{\LatFig{165}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{د}(}{\ArFig{165}}\hfil \CapA{مثنى )\Over{ج}(}{\ArFig{164}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(1)}{\LatFig{162}}\hfil \CapE{(2)}{\LatFig{163}}\hfil \CapE{Double case, (3)}{\LatFig{164}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(4)}{\LatFig{165}}\hfil}\vskip 2pt}}{}
\fi
\Row{These twelve figures came solely from considering how the fourth line can intersect the three lines we drew in the first of the four figures we got when we considered just three lines. If we trim off the ends of the lines and remove the extra letters, the figures look like this.}{هذه الاشكال الاثنى عشر انما حدثت من اعتبار اختلاف وقوع التقاطع بين الخط الرابع مع الخطوط الثلثة التى رسمناها فى الشكل الاول من الاشكال \PrAr{25}الاربعة التى حدثت اولا بحسب اعتبار خطوط ثلثة فقط واذا حذفنا اطراف الخطوط والحروف الزوائد عن هذه الاشكال صارت على هذه الصورة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Double case, (1)}{\LatFig{167}}\hfil \CapE{(2)}{\LatFig{168}}\hfil \CapE{(3)}{\LatFig{169}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{ج}(}{\ArFig{169}}\hfil \CapA{)\Over{ب}(}{\ArFig{168}}\hfil \CapA{مثنى )\Over{ا}(}{\ArFig{167}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(4)}{\LatFig{170}}\hfil \CapE{(5)}{\LatFig{171}}\hfil \CapE{Double case, (6)}{\LatFig{172}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{مثنى )\Over{و}(}{\ArFig{172}}\hfil \CapA{)\Over{ه}(}{\ArFig{171}}\hfil \CapA{)\Over{د}(}{\ArFig{170}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(7)}{\LatFig{173}}\hfil \CapE{(8)}{\LatFig{174}}\hfil \CapE{(9)}{\LatFig{175}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٩}(}{\ArFig{175}}\hfil \CapA{)\Over{٨}(}{\ArFig{174}}\hfil \CapA{)\Over{٧}(}{\ArFig{173}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(10)}{\LatFig{176}}\hfil \CapE{(11)}{\LatFig{177}}\hfil \CapE{(12)}{\LatFig{178}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{١٢}(}{\ArFig{178}}\hfil \CapA{)\Over{١١}(}{\ArFig{177}}\hfil \CapA{)\Over{١٠}(}{\ArFig{176}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{Double case, (1)}{\LatFig{167}}\hfil \CapE{(2)}{\LatFig{168}}\hfil \CapE{(3)}{\LatFig{169}}\hfil \CapE{(4)}{\LatFig{170}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(5)}{\LatFig{171}}\hfil \CapE{Double case, (6)}{\LatFig{172}}\hfil \CapE{(7)}{\LatFig{173}}\hfil \CapE{(8)}{\LatFig{174}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(9)}{\LatFig{175}}\hfil \CapE{(10)}{\LatFig{176}}\hfil \CapE{(11)}{\LatFig{177}}\hfil \CapE{(12)}{\LatFig{178}}\hfil}\vskip 2pt}}{}
\fi
\Row{If, in the second of the first four figures, we take the fourth line to intersect those three as before, we get twelve more figures, each corresponding to one of the first twelve. Here they are.}{واذا اعتبرنا فى الشكل الثانى من الاربعة الاولى الخط الرابع مقاطعا لتلك الثلثة على حسب ما تقدم حدث اثنا عشر شكلا اخرى كل واحد منها نظير لواحد من الاثنى عشر الاولى هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(13) corr.\ to (4)}{\LatFig{180}}\hfil \CapE{(14) corr.\ to (3)}{\LatFig{181}}\hfil \CapE{(15) corr.\ to (2)}{\LatFig{182}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{١٥}( نظير )\Over{ب}(}{\ArFig{182}}\hfil \CapA{)\Over{١٤}( نظير )\Over{ج}(}{\ArFig{181}}\hfil \CapA{)\Over{١٣}( نظير )\Over{د}(}{\ArFig{180}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(16) corr.\ to (1)}{\LatFig{183}}\hfil \CapE{(17) corr.\ to (8)}{\LatFig{184}}\hfil \CapE{(18) corr.\ to (7)}{\LatFig{185}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{١٨}( نظير )\Over{ز}(}{\ArFig{185}}\hfil \CapA{)\Over{١٧}( نظير )\Over{ح}(}{\ArFig{184}}\hfil \CapA{)\Over{١٦}( نظير )\Over{ا}(}{\ArFig{183}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{26}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapE{(19) corr.\ to (6)}{\LatFig{186}}\hfil \CapE{(20) corr.\ to (5)}{\LatFig{187}}\hfil \CapE{(21) corr.\ to (12)}{\LatFig{188}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{26}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapA{)\Over{٢١}( نظير )\Over{يب}(}{\ArFig{188}}\hfil \CapA{)\Over{٢٠}( نظير )\Over{ه}(}{\ArFig{187}}\hfil \CapA{)\Over{١٩}( نظير )\Over{و}(}{\ArFig{186}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(22) corr.\ to (11)}{\LatFig{189}}\hfil \CapE{(23) corr.\ to (10)}{\LatFig{190}}\hfil \CapE{(24) corr.\ to (9)}{\LatFig{191}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٢٤}( نظير )\Over{ط}(}{\ArFig{191}}\hfil \CapA{)\Over{٢٣}( نظير )\Over{ي}(}{\ArFig{190}}\hfil \CapA{)\Over{٢٢}( نظير )\Over{يا}(}{\ArFig{189}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(13) corr.\ to (4)}{\LatFig{180}}\hfil \CapE{(14) corr.\ to (3)}{\LatFig{181}}\hfil \CapE{(15) corr.\ to (2)}{\LatFig{182}}\hfil \CapE{(16) corr.\ to (1)}{\LatFig{183}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(17) corr.\ to (8)}{\LatFig{184}}\hfil \CapE{(18) corr.\ to (7)}{\LatFig{185}}\hfil \CapE{(19) corr.\ to (6)}{\LatFig{186}}\hfil \CapE{(20) corr.\ to (5)}{\LatFig{187}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{26}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \CapE{(21) corr.\ to (12)}{\LatFig{188}}\hfil \CapE{(22) corr.\ to (11)}{\LatFig{189}}\hfil \CapE{(23) corr.\ to (10)}{\LatFig{190}}\hfil \CapE{(24) corr.\ to (9)}{\LatFig{191}}\hfil}\vskip 2pt}}{}
\fi
\Row{If, in the third of the first four figures, we consider how the fourth line intersects the three, we get twelve figures, each corresponding to one of the first twelve, as shown here.}{واذا اعتبرنا فى الشكل الثالث من الاربعة الاولى تقاطع الخط الرابع مع الثلثة حدث اثنا عشر شكلا كل واحد نظير لواحد من الاثنى عشر الاولى هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(25) corr.\ to (9)}{\LatFig{193}}\hfil \CapE{(26) corr.\ to (10)}{\LatFig{194}}\hfil \CapE{(27) corr.\ to (11)}{\LatFig{195}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٢٧}( نظير )\Over{يا}(}{\ArFig{195}}\hfil \CapA{)\Over{٢٦}( نظير )\Over{ي}(}{\ArFig{194}}\hfil \CapA{)\Over{٢٥}( نظير )\Over{ط}(}{\ArFig{193}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(28) corr.\ to (12)}{\LatFig{196}}\hfil \CapE{(29) corr.\ to (5)}{\LatFig{197}}\hfil \CapE{(30) corr.\ to (6)}{\LatFig{198}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٣٠}( نظير )\Over{و}(}{\ArFig{198}}\hfil \CapA{)\Over{٢٩}( نظير )\Over{ه}(}{\ArFig{197}}\hfil \CapA{)\Over{٢٨}( نظير )\Over{يب}(}{\ArFig{196}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(31) corr.\ to (7)}{\LatFig{199}}\hfil \CapE{(32) corr.\ to (8)}{\LatFig{200}}\hfil \CapE{(33) corr.\ to (1)}{\LatFig{201}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٣٣}( نظير )\Over{ا}(}{\ArFig{201}}\hfil \CapA{)\Over{٣٢}( نظير )\Over{ح}(}{\ArFig{200}}\hfil \CapA{)\Over{٣١}( نظير )\Over{ز}(}{\ArFig{199}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(34) corr.\ to (2)}{\LatFig{202}}\hfil \CapE{(35) corr.\ to (3)}{\LatFig{203}}\hfil \CapE{(36) corr.\ to (4)}{\LatFig{204}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٣٦}( نظير )\Over{د}(}{\ArFig{204}}\hfil \CapA{)\Over{٣٥}( نظير )\Over{ج}(}{\ArFig{203}}\hfil \CapA{)\Over{٣٤}( نظير )\Over{ب}(}{\ArFig{202}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(25) corr.\ to (9)}{\LatFig{193}}\hfil \CapE{(26) corr.\ to (10)}{\LatFig{194}}\hfil \CapE{(27) corr.\ to (11)}{\LatFig{195}}\hfil \CapE{(28) corr.\ to (12)}{\LatFig{196}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(29) corr.\ to (5)}{\LatFig{197}}\hfil \CapE{(30) corr.\ to (6)}{\LatFig{198}}\hfil \CapE{(31) corr.\ to (7)}{\LatFig{199}}\hfil \CapE{(32) corr.\ to (8)}{\LatFig{200}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(33) corr.\ to (1)}{\LatFig{201}}\hfil \CapE{(34) corr.\ to (2)}{\LatFig{202}}\hfil \CapE{(35) corr.\ to (3)}{\LatFig{203}}\hfil \CapE{(36) corr.\ to (4)}{\LatFig{204}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{27}If, in the fourth of the first four figures, we consider how the fourth line intersects the three, we get twelve more figures, each corresponding to one of the first twelve. Here they are.}{\PrAr{27}واذا اعتبرنا فى الشكل الرابع من الاربعة الاولى تقاطع الخط الرابع مع الثلثة حدث اثنا عشر شكلا اخرى كل واحد نظير لواحد من الاثنى عشر الاولى هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(37) corr.\ to (12)}{\LatFig{206}}\hfil \CapE{(38) corr.\ to (11)}{\LatFig{207}}\hfil \CapE{(39) corr.\ to (10)}{\LatFig{208}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٣٩}( نظير )\Over{ي}(}{\ArFig{208}}\hfil \CapA{)\Over{٣٨}( نظير )\Over{يا}(}{\ArFig{207}}\hfil \CapA{)\Over{٣٧}( نظير )\Over{يب}(}{\ArFig{206}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(40) corr.\ to (9)}{\LatFig{209}}\hfil \CapE{(41) corr.\ to (8)}{\LatFig{210}}\hfil \CapE{(42) corr.\ to (7)}{\LatFig{211}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٤٢}( نظير )\Over{ز}(}{\ArFig{211}}\hfil \CapA{)\Over{٤١}( نظير )\Over{ح}(}{\ArFig{210}}\hfil \CapA{)\Over{٤٠}( نظير )\Over{ط}(}{\ArFig{209}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(43) corr.\ to (6)}{\LatFig{212}}\hfil \CapE{(44) corr.\ to (5)}{\LatFig{213}}\hfil \CapE{(45) corr.\ to (4)}{\LatFig{214}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٤٥}( نظير )\Over{د}(}{\ArFig{214}}\hfil \CapA{)\Over{٤٤}( نظير )\Over{ه}(}{\ArFig{213}}\hfil \CapA{)\Over{٤٣}( نظير )\Over{و}(}{\ArFig{212}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(46) corr.\ to (3)}{\LatFig{215}}\hfil \CapE{(47) corr.\ to (2)}{\LatFig{216}}\hfil \CapE{(48) corr.\ to (1)}{\LatFig{217}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapA{)\Over{٤٨}( نظير )\Over{ا}(}{\ArFig{217}}\hfil \CapA{)\Over{٤٧}( نظير )\Over{ب}(}{\ArFig{216}}\hfil \CapA{)\Over{٤٦}( نظير )\Over{ج}(}{\ArFig{215}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(37) corr.\ to (12)}{\LatFig{206}}\hfil \CapE{(38) corr.\ to (11)}{\LatFig{207}}\hfil \CapE{(39) corr.\ to (10)}{\LatFig{208}}\hfil \CapE{(40) corr.\ to (9)}{\LatFig{209}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(41) corr.\ to (8)}{\LatFig{210}}\hfil \CapE{(42) corr.\ to (7)}{\LatFig{211}}\hfil \CapE{(43) corr.\ to (6)}{\LatFig{212}}\hfil \CapE{(44) corr.\ to (5)}{\LatFig{213}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \CapE{(45) corr.\ to (4)}{\LatFig{214}}\hfil \CapE{(46) corr.\ to (3)}{\LatFig{215}}\hfil \CapE{(47) corr.\ to (2)}{\LatFig{216}}\hfil \CapE{(48) corr.\ to (1)}{\LatFig{217}}\hfil}\vskip 2pt}}{}
\fi
\Row{So there are forty-eight figures when we take the four directions into account. If we set the directions aside, each group of four corresponding figures counts as one according to the positions of the letters, and the number comes back down to twelve.}{فهذه ثمانية واربعون شكلا تحدث بحسب اعتبار الجهات الاربع ومع قطع النظر عن الجهات يكون كل اربعة متناظرة واحداً بحسب مواقع الحروف ويرجع العدد الى اثنى عشر}
\Row{There are so many ratios between the lines of this figure, and their cases and proofs vary so much, that scholars have taken an interest in the figure and tried every approach to it. Some found themselves unable to sort out its variations; others turned away from it and worked on what could take its place.}{ولكثرة النسب الواقعة من خطوط هذا الشكل واختلاف احوالها واختلاف بياناتها اهتمت العلماء بالكلام فيه وذهبوا كل مذهب فعجز بعضهم عن ضبط اختلافاته واعرض بعضهم عنه واقبل على ما ينوب عنه}
\Row{I have found no account better than that of Ḥusām al-Dīn {\textquoteleft}Alī ibn Faḍl Allāh al-Sālār, whom I mentioned earlier. He set out what there is to say about classifying the claims, but he did not undertake to enumerate all the proofs. In this book I have set out what he said and added what occurred to me on the subject. God is the one who grants success.}{وانا ما وجدت كلاما احسن من كلام حسام الدين على بن فضل الله السالار المذكور فانه اورد ما هو كائن فى ضبط الدعاوى لكنه ما تعرض لحصر البراهين وانا اوردت فى هذا الكتاب ما ذكره واضفت اليه ما سنح لي فيه والله الموفق}
\HeadC{1}{ch2.2}{Chapter Two: An outline of the parts of this figure and of the claims about the ratios that occur in it}{\PrEn{28}Chapter Two}{An outline of the parts of this figure and of the claims about the ratios that occur in it}{\PrAr{28}الفصل الثانى}{فى الاشارة الى اجزآء هذا الشكل والى دعاوى النسب الواقعة فيه}
\Row{However many forms this figure takes depending on how it is considered, they all come down to one arrangement. You can make it with the index and middle fingers of your two hands: put the tips of the index fingers together and place the tip of each middle finger on the middle of the other hand’s index finger. Here is what it looks like. We have marked the intersections with these labels throughout, to make them easier to refer to.}{هذا الشكل وان كان له بالاعتبارات المختلفة صور كثيرة لكن الجميع يرجع الى هيئة واحدة تحصل من سبابتى اليدين ووسطييهما اذا جمعت انملتا السبابتين ووضعت انملة كل وسطى على وسط السبابة الاخرى وهذه صورته وقد رسمنا على تقاطعاتها بهذه الارقام فى جميع المواضع لتسهل العبارة عنها}
\Row{Now this figure is made up of four lines, no two parallel or in one straight line: lines \Pt{AB}, \Pt{AG}, \Pt{DG}, and \Pt{EB}. We call them the pillars of the figure. These pillars intersect at six points, \Pt{A}, \Pt{B}, \Pt{G}, \Pt{D}, \Pt{E}, and \Pt{Z}. On each pillar there are three lines bounded by three points. On pillar \Pt{AB} they are lines \Pt{AB}, \Pt{AD}, and \Pt{DB}; on pillar \Pt{AG}, lines \Pt{AG}, \Pt{AE}, and \Pt{EG}; on pillar \Pt{DG}, lines \Pt{DG}, \Pt{DZ}, and \Pt{ZG}; and on pillar \Pt{EB}, lines \Pt{EB}, \Pt{EZ}, and \Pt{ZB}. There are twelve lines in all. The figure also contains four triangles, \Pt{ABE}, \Pt{ADG}, \Pt{BDZ}, and \Pt{GZE}, whose sides are the twelve lines. There are also six pairings of these pillars: \Pt{AB} and \Pt{BE}, \Pt{AB} and \Pt{AG}, \Pt{AB} and \Pt{GD}, \Pt{BE} and \Pt{AG}, \Pt{BE} and \Pt{GD}, and \Pt{AG} and \Pt{GD}. Two lines lie between the pillars of each pair, and together they make up the twelve lines.}{ثم نقول هذا الشكل مؤلف من اربعة خطوط غير متوازية ولا متسامتة هى خطوط \Over{اب} \Over{اج} \Over{دج} \Over{هب} ونحن سميناها باركان الشكل وهذه الاركان متقاطعة على ست نقط \Over{ا} \Over{ب} \Over{ج} \Over{د} \Over{ه} \Over{ز} ويقع فى كل ركن ثلثة خطوط محدودة بثلث نقط اما فى ركن \Over{اب} فخطوط \Over{اب} \Over{اد} \Over{دب} واما فى ركن \Over{اج} فخطوط \Over{اج} \Over{اه} \Over{هج} واما فى ركن \Over{دج} فخطوط \Over{دج} \Over{دز} \Over{زج} واما فى ركن \Over{هب} فخطوط \Over{هب} \Over{هز} \Over{زب} والجميع اثنا عشر خطا وايضا يقع فى هذا الشكل اربع مثلثات هى مثلثات \Over{ابه} \Over{ادج} \Over{بدز} \Over{جزه} واضلاعها الخطوط الاثنى عشر وايضا يقع بين هذه الاركان ستة ازدواجات هى بين \Over{اب} \Over{به} وبين \Over{اب} \Over{اج} وبين \Over{اب} \Over{جد} وبين \Over{به} \Over{اج} وبين \Over{به} \Over{جد} وبين \Over{اج} \Over{جد} ويقع بين كل زوجين منها خطان وجميعها هى الخطوط الاثنى عشر}
\Row{Each of these lines is a partner of five lines and has nothing to do with six. A partnership is what occurs in a compound ratio or in a simple ratio that is part of one, with one partner as the antecedent and the other as the consequent. Lines that have nothing to do with each other do not occur together in a ratio. Two lines are partners if they have any of three things in common: they lie in one straight line, they are the two sides enclosing an angle of a triangle, or they lie between the same two pillars. Clearly, each line is a partner of two lines in the first way, two in the second, and one in the third. These are its five partners; it has nothing to do with the other six. We call these relationships the first, second, and third partnerships.}{وكل واحد من هذه الخطوط يشارك خمسة خطوط ويباين ستة والمشاركة هى التى تقع فى نسبة مؤلفة او بسيطة هى جزؤ مؤلفة بان يكون احد المتشاركين مقدما لها والاخر تاليا والمتباينة ما لا تقع فى نسبة واما المشاركة فتقع بين كل خطين يشتركان فى احد ثلثة امور هى المسامتة والاحاطة باحدى زوايا مثلث يكون الخطين \PrAr{29}ضلعان والوقوع بين ركنين وظاهر ان كل خط يشارك خطين بالوجه الاول وخطين بالوجه الثانى وخطا واحدا بالوجه الثالث وتلك الخطوط هى الخمسة المشاركة له واما الستة الباقية فتباينه ونحن سمينا هذه الامور بالمشاركة الاولى او الثانية او الثالثة}
\Row{For example, line \Pt{AD} is a partner of lines \Pt{AB} and \Pt{DB} by the first partnership, of lines \Pt{AG} and \Pt{DG} by the second partnership, and of line \Pt{EZ} by the third partnership. It has nothing to do with the six remaining lines, \Pt{AE}, \Pt{EG}, \Pt{DZ}, \Pt{ZG}, \Pt{EB}, and \Pt{ZB}. Although the third partnership is with only one line, it effectively counts as two partnerships, as will be seen later.}{مثاله خط \Over{اد} يشارك خطى \Over{اب} \Over{دب} بالمشاركة الاولى ويشارك خطى \Over{اج} \Over{دج} بالمشاركة الثانية ويشارك خط \Over{هز} بالمشاركة الثالثة ويباين الستة الباقية وهى خطوط \Over{اه} \Over{هج} \Over{دز} \Over{زج} \Over{هب} \Over{زب} والمشاركة الثالثة وان كانت مع خط واحد لكنها بالقوة كمشاركتين على ما يتبين من بعد}
\Row{We saw in Book One that every ratio compounded of two ratios has six terms. When such a ratio occurs in this figure, six of the twelve lines are its terms, and the other six are left idle. Three of the idle lines are always in one straight line, and their pillar is called the idle pillar. The other three enclose a triangle called the idle triangle. Now, of the six lines that are terms of the three ratios, any two that occur together in a ratio must have one of the three partnerships. If the partnerships between the terms of all three ratios are of the same kind, we say the ratios are in order. If the partnerships are of different kinds, we say the ratios are jumbled. The three lines on any one side of these ratios always have nothing to do with one another.}{وقد تبين فى المقالة الاولى ان لكل نسبة مؤلفة من نسبتين ستة حدود واذا وقعت تلك النسبة فى هذا الشكل كانت ستة من الخطوط الاثنى عشر حدودها وبقيت الستة الباقية معطلة وتكون ثلثة منها ابداً متسامتة وركنها يسمى الركن المعطل وثلثة محيطة بمثلث يسمى المثلث المعطل اما الخطوط الستة التى تكون حدود تلك النسب الثلث فلا محالة يكون بين كل اثنين منها يقعان فى نسبة مشاركة من المشاركات الثلثة وان كانت المشاركات التى تكون بين حدود النسب الثلثة جميعها من نوع واحد من المشاركات قلنا ان تلك النسب مرتبة وان كانت من انواع مختلفة قلنا انها مشوشة والخطوط الثلثة الواقعة فى حيز واحد من النسب المذكورة تكون ابداً متباينة}
\Row{With these foundations laid, note that if the terms of the compound ratio are partners of the first kind, its claim is called the first claim. If their partnership is of the second kind, it is called the second claim, and if of the third kind, the third claim. Each of these claims has many moods, some with their ratios in order and some with them jumbled. They all fall into root and branches: the first claim in order is the root, and the rest are branches of it, as we shall show, inshallah—exalted is He.}{واذ مهدنا هذه القواعد فليعلم ان المشاركة الواقعة بين حدى النسبة المؤلفة ان كانت من المشاركة الاولى سميت دعواها بالدعوى الاولى وان كانت من المشاركة الثانية سميت بالدعوى الثانية وان كانت من المشاركة الثالثة سميت بالدعوى الثالثة ولكل دعوى من هذه الدعاوى ضروب كثيرة بعضها مرتبة النسب وبعضها مشوشتها وجميعها ينقسم الى اصل وفرع والاصل هو الدعوى الاولى مرتبة والباقية فروعها على ما نبين ان شآء الله تعالى}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{28}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{222}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{28}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{222}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch2.3}{Chapter Three: Determining the terms of the moods of the first claim}{\PrEn{30}Chapter Three}{Determining the terms of the moods of the first claim}{\PrAr{30}الفصل الثالث}{فى ضبط حدود ضروب الدعوى الاولى}
\Row{As we said, the antecedent and consequent of the compound ratio in the first claim are partners by the first partnership. That is, they lie in one straight line. They must therefore have a common end, which is one of the three points on their pillar. If that common end is an end of the pillar, one line lies on the other, and the ratio is called a ratio by composition. If not, the lines do not overlap but join straight on, and the ratio is called a ratio by separation. Of the two points left on the pillar, one belongs to the antecedent alone and the other to the consequent alone. That is, those points are ends of the two lines, but not shared ends.}{قد ذكرنا ان المشاركة بين مقدم النسبة المؤلفة وتاليها فى الدعوى الاولى تكون من المشاركة الاولى اعنى تكونان متسامتتين واذا كان كذلك كان بينهما حد مشترك لا محالة هى احدى النقط الثلث التى تقع على ذلك الركن الذى هما فيه فان كان ذلك الحد طرفا للركن كان احدهما منطبقا على الاخر ويسمى بالنسبة المركبة وان لم يكن كذلك لم يكن بينهما تطابق بل يكونان متصلين على الاستقامة وتسمى النسبة بالمفصلة والنقطتان الباقيتان على الركن تكون احديهما خاصة بالمقدم والاخرى بالتالى اعنى يكونان حدين لهما بغير اشتراك فيها}
\Row{For example, in the previous figure, if we take the ratio of \Pt{BD} to \Pt{DA}, point \Pt{D} is the common end, point \Pt{B} is the end belonging to the antecedent, and point \Pt{A} is the end belonging to the consequent. The ratio is by separation. If we take the ratio of \Pt{BA} to \Pt{AD}, the common end is \Pt{A}, the end of the antecedent is \Pt{B}, and the end of the consequent is \Pt{D}. And so on in the same way.}{مثاله اذا قلنا فى الشكل الماضى نسبة \Over{بد} الى \Over{دا} تكون نقطة \Over{د} هى الحد المشترك ونقطة \Over{ب} الحد الخاص بالمقدم ونقطة \Over{ا} الحد الخاص بالتالى وتكون النسبة مفصلة واذا قلنا نسبة \Over{با} الى \Over{اد} كان الحد المشترك \Over{ا} وحد المقدم \Over{ب} وحد التالى \Over{د} وعلى هذا القياس}
\Row{The pillar carrying the two terms of the ratio is called the pillar of the compound ratio. The pillar that cuts it at the common end is the idle pillar; the one that cuts it at the end of the antecedent is the pillar of the first ratio; and the one that cuts it at the end of the consequent is the pillar of the second ratio. There are three points on the idle pillar, leaving three other points in the figure that enclose a triangle. That triangle is called the idle triangle.}{ويسمى الركن الذى عليه حدا النسبة بركن النسبة المؤلفة والركن الذى يقاطعه عند الحد المشترك بالركن المعطل والركن الذى يقاطعه عند حد المقدم بركن النسبة الاولى والركن الذى يقاطعه عند حد التالى بركن النسبة الثانية ويكون على الركن المعطل ثلث نقط ويبقى على الشكل ثلث نقط اخرى غيرها تحيط بمثلث ويسمى ذلك المثلث بالمثلث المعطل}
\Row{The idle pillar and triangle contain six lines, all idle in this claim. The other six are the terms of the three ratios. Two are on the pillar of the compound ratio, one its antecedent and the other its consequent. Two are on the pillar of the first ratio. Of these, the antecedent joins the antecedent of the compound ratio at one of the angles of the idle triangle, while the consequent is the other line, which joins its antecedent at a point and lies in one straight line with it. The remaining two are on the pillar of the second ratio. Of these, the consequent joins the consequent of the compound ratio at one of the angles of the idle triangle, and the antecedent lies between the consequent of the first ratio and its own consequent.}{ويشتمل الركن والمثلث المعطلان على ستة من الخطوط جملتها معطلة فى تلك الدعوى وتبقى الستة الاخرى حدود النسب الثلث اثنان منها اللذان على ركن النسبة المؤلفة احدهما مقدمها وثانيهما تاليها واثنان على ركن النسبة الاولى يكون المقدم منهما هو المتصل بمقدم المؤلفة على زاوية من زوايا المثلث المعطل والتالى هو الباقى المتصل مع مقدمه على نقطة مسامتا له والباقى على ركن النسبة الثانية يتصل التالى منهما بتالى المؤلفة عند زاوية من زوايا المثلث المعطل ومقدمه يكون بين تالى النسبة الاولى وبين تاليه}
\Row{Six points mark the ends of these six lines that are the terms of the ratio: they are the points of the idle pillar and the idle triangle. Each line runs between one of the angles of the idle triangle and the idle pillar. We call the angle from which the antecedents of the compound ratio and the first ratio start the angle of the antecedent, or the first angle. We call the angle where the consequents of the compound ratio and the second ratio end the angle of the consequent, or the second angle. The remaining angle, where the consequent of the first ratio ends and the antecedent of the second begins, is the shared angle. All three antecedents end at the idle pillar, and all three consequents start from it.}{ويحيط بهذه الخطوط الستة التى هى حدود النسبة ست نقط هى نقط الركن والمثلث المعطلين يكون \PrAr{31}كل واحد منها بين زاوية من زوايا المثلث المعطل وبين الركن المعطل واما الزاوية التى يبتدئ منها مقدما النسبة المؤلفة والنسبة الاولى فنسميه بزاوية المقدم وبالزاوية الاولى والزاوية التى ينتهى اليها تاليا المؤلفة والنسبة الثانية بزاوية التالى وبالزاوية الثانية والزاوية الباقية التى ينتهى اليها تالى النسبة الاولى ويبتدئ منها مقدم النسبة الثانية بالزاوية المشتركة واما الركن المعطل فتنتهى اليه المقدمات الثلثة وتبتدئ منه التوالى الثلثة}
\Row{When the ratio is set up like this, the first claim is in order. If we put the second ratio before the first, we call it reversed. If we take the first ratio between what were the antecedent of the second ratio and the consequent of the first, whose partnership is of the second kind, and keep as the second ratio the one between what were the antecedent of the first ratio and the consequent of the second, whose partnership is of the third kind—or the other way around, that is, with the two ratios reversed—the first claim is jumbled.}{واذا وقعت النسبة على هذه السياقة كانت الدعوى الاولى مرتبة ثم ان قدمنا النسبة الثانية على الاولى سميناها بالمنعكسة وان جعلنا النسبة الاولى بين مقدم النسبة الثانية وتالى النسبة الاولى اللذين مشاركتهما من المشاركة الثانية ونبقى النسبة الثانية بين مقدم النسبة الاولى وتالى النسبة الثانية اللذين مشاركتهما من المشاركة الثالثة او بعكس ذلك اعنى بالعكس منهما كانت الدعوى الاولى مشوشة}
\Row{Let us draw the figure again to show these examples, and say that on pillar \Pt{AB} the ratio of \Pt{BD} to \Pt{DA} is compounded of the ratio of \Pt{BZ} to \Pt{ZE} and the ratio of \Pt{EG} to \Pt{GA}. Thus pillar \Pt{AB} is the pillar of the compound ratio. Point \Pt{D} on it is the common end, point \Pt{B} is the end of the antecedent, and point \Pt{A} is the end of the consequent. \Pt{DG}, which passes through point \Pt{D}, is the idle pillar, and the points on it are \Pt{Z}, \Pt{D}, and \Pt{G}. The remaining points are \Pt{A}, \Pt{B}, and \Pt{E}. So triangle \Pt{ABE} is the idle triangle, and lines \Pt{AB}, \Pt{BE}, \Pt{AE}, \Pt{DZ}, \Pt{ZG}, and \Pt{DG} are idle. The six remaining lines are the terms of the ratios just stated.}{ونعيد الشكل لبيان هذه الامثلة ونقول اما من ركن \Over{اب} فنسبة \Over{بد} الى \Over{دا} تكون مؤلفة من نسبة \Over{بز} الى \Over{زه} ومن نسبة \Over{هج} الى \Over{جا} فركن \Over{اب} ركن النسبة المؤلفة ونقطة \Over{د} عليه الحد المشترك ونقطة \Over{ب} حد المقدم ونقطة \Over{ا} حد التالى و \Over{دج} المار بنقطة \Over{د} الركن المعطل وعليها نقط \Over{ز} \Over{د} \Over{ج} والنقط الباقية هى \Over{ا} \Over{ب} \Over{ه} فمثلث \Over{ابه} المثلث المعطل وخطوط \Over{اب} \Over{به} \Over{اه} \Over{دز} \Over{زج} \Over{دج} معطلة والستة الباقية حدود النسب المذكورة}
\Row{Pillar \Pt{BE}, through the end of the antecedent, is the pillar of the first ratio, whose two terms come from it. Pillar \Pt{AG}, through the end of the consequent, is the pillar of the second ratio, whose two terms come from it. \Pt{BD} and \Pt{BZ}, the antecedents of the compound ratio and the first ratio, start at \Sl{}point \Pt{B}, the first angle, and end at the two points \Pt{D} and \Pt{Z} on the idle pillar. \Pt{DA} and \Pt{GA}, the consequents of the compound ratio and the second ratio, start at\Sr{} the two points \Pt{D} and \Pt{G} on the idle pillar and end at point \Pt{A}, which is its second angle. \Pt{ZE}, the consequent of the first ratio, starts at the idle pillar and goes to the shared angle of the idle triangle, while \Pt{EG}, the antecedent of the second ratio, runs the other way, starting at the angle and ending at the pillar.}{وركن \Over{به} المار بحد المقدم ركن النسبة الاولى الذى منه حداها وركن \Over{اج} المار بحد التالى ركن النسبة الثانية الذى منه حداها و \Over{بد} \Over{بز} اعنى مقدمى المؤلفة والنسبة الاولى يبتدئان من \Sr{}نقطة \Over{ب} وهى الزاوية الاولى وينتهيان الى نقطتى \Over{د} \Over{ز} من الركن المعطل و \Over{دا} \Over{جا} تاليا المؤلفة والثانية يبتدئان من\Sl{} نقطتى \Over{دج} من الركن المعطل وينتهيان الى نقطة \Over{ا} وهى زاوية الثانى منه و \Over{زه} تالى النسبة الاولى يبتدئ من الركن المعطل الى الزاوية المشتركة من المثلث المعطل و \Over{هج} مقدم النسبة الثانية بعكس ذلك اى يبتدئ من الزاوية وينتهى الى الركن}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{226}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{226}}}\hfil}\vskip 2pt}}
\Row{\PrEn{32}As for reversing the two ratios, that is clear: the things just mentioned go the other way from what we described. For the jumbled form, we say that the ratio of \Pt{BD} to \Pt{DA} is compounded of the ratio of \Pt{EG} to \Pt{EZ} and the ratio of \Pt{BZ} to \Pt{AG}, or with the two ratios reversed. For a ratio by composition, we can say, for example, that the ratio of \Pt{AB} to \Pt{BD} is compounded of the ratio of \Pt{AE} to \Pt{EG} and the ratio of \Pt{GZ} to \Pt{ZD}. Likewise, the ratio of \Pt{BA} to \Pt{AD} is compounded of the ratio of \Pt{BE} to \Pt{EZ} and the ratio of \Pt{ZG} to \Pt{GD}. Consider in each case what we said earlier.}{\PrAr{32}واما عكس النسبتين فظاهر وتصير فيه الامور المذكورة بخلاف ما حكيناه واما التشويش فبأن نقول نسبة \Over{بد} الى \Over{دا} مؤلفة من نسبة \Over{هج} الى \Over{هز} ومن نسبة \Over{بز} الى \Over{اج} وبعكس النسبتين ونسبة التركيب بان نقول نسبة \Over{اب} الى \Over{بد} مثلا مؤلفة من نسبة \Over{اه} الى \Over{هج} ومن نسبة \Over{جز} الى \Over{زد} وكذلك نسبة \Over{با} الى \Over{اد} مؤلفة من نسبة \Over{به} الى \Over{هز} ومن نسبة \Over{زج} الى \Over{جد} وعليك ان تتأمل فى كل واحد منها ما قدمناه}
\HeadC{1}{ch2.4}{Chapter Four: Determining the terms of the moods of the second claim}{Chapter Four}{Determining the terms of the moods of the second claim}{الفصل الرابع}{فى ضبط حدود ضروب الدعوى الثانية}
\Row{As we saw, the partnership in the second claim is of the second kind. That is, the antecedent and consequent in each of the ratios in the compound ratio enclose an angle of a triangle. In the triangle that provides the antecedent and consequent of the compound ratio, the side that subtends that angle is part of the idle pillar. The three points not on that pillar enclose the idle triangle, just as before. These points are at the three angles \Pt{ABE}, \Pt{ADG}, and \Pt{EZG}. The sides that subtend them are all part of the idle pillar, and they give three triangles. The first triangle is the triangle of the compound ratio, the second is the triangle of the first ratio, and the third is the triangle of the second ratio.}{قد مر ان المشاركة فى الدعوى الثانية تكون من جنس المشاركة الثانية اعنى يكون المقدم والتالى فى كل نسبة فى النسبة المؤلفة محيطين بزاوية مثلث اما وتر تلك الزاوية من المثلث الذى يكون منه مقدم المؤلفة وتاليه فيكون من الركن المعطل والنقط الثلث التى هى غير التى على ذلك الركن تحيط بالمثلث المعطل على قياس ما مر وتلك النقط تكون على ثلثة زوايا هى \Over{ابه} \Over{ادج} \Over{هزج} اوتارها جميعا من الركن المعطل وهى ثلث مثلثات فالمثلث الاول هو مثلث المؤلفة والثانى هو مثلث النسبة الاولى والثالث هو مثلث النسبة الثانية}
\Row{The first of these angles, where the antecedent of the compound ratio ends and its consequent begins, is the shared angle. The second, where the antecedent of the first ratio ends and its consequent begins, is the first angle, the angle of the antecedent. The third, where the antecedent of the second ratio ends and its consequent begins, is the second angle, the angle of the consequent. All three antecedents begin at the idle pillar, and all the consequents end there. Here the antecedents of the first ratio and the compound ratio are partners of the first kind, as are the consequents of the second ratio and the compound ratio. All this is when the ratio is in order.}{والزاوية الاولى التى اليها انتهاء مقدم المؤلفة ومنها ابتداء تاليها هى الزاوية المشتركة والثانية اعنى التى اليها انتهاء مقدم النسبة الاولى ومنها ابتداء تاليها هى الزاوية الاولى وزاوية المقدم والثالثة اعنى التى اليها انتهاء مقدم النسبة الثانية ومنها ابتداء تاليها هى الزاوية الثانية وزاوية التالى ومن الركن المعطل تبتدئ المقدمات الثلث واليه تنتهى التوالى جميعا وههنا تكون المشاركة بين مقدم النسبة الاولى ومقدم المؤلفة وبين تالى النسبة الثانية وتاليها من المشاركة الاولى هذا جميعا اذا كانت النسبة على الترتيب}
\Row{But if the ratio is jumbled and we take the first ratio between the antecedent of what was originally the first ratio and the consequent of what was the second, those two terms are partners of the third kind, and the terms of the other ratio are partners of the first kind.}{واما اذا صارت مشوشة وكانت النسبة الاولى بين مقدم النسبة التى كانت فى الاول اولى وتالى التى كانت ثانية كانت المشاركة بينهما من المشاركة الثالثة وفى النسبة الاخرى من \PrAr{33}المشاركة الاولى}
\Row{Let us draw the figure again and take the ratio of \Pt{AB} to \Pt{BE} to be compounded of the ratio of \Pt{AD} to \Pt{DG} and the ratio of \Pt{GZ} to \Pt{ZE}. Then \Pt{AG} is the idle pillar and \Pt{BDZ} is the idle triangle. Check the rest of what we have said against the lines in the figure. We will not repeat it, so as not to go on too long.}{ولنعد الشكل ونقول لتكن نسبة \Over{اب} الى \Over{به} مؤلفة من نسبة \Over{اد} \Over{دج} ومن نسبة \Over{جز} الى \Over{زه} فيكون \Over{اج} الركن المعطل و \Over{بدز} المثلث المعطل واعتبر سائر ما قلنا فى خطوط الشكل ونحن لا نعيده لئلا يطول الكلام}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{231}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{231}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch2.5}{Chapter Five: Determining the terms of the moods of the third claim}{Chapter Five}{Determining the terms of the moods of the third claim}{الفصل الخامس}{فى ضبط حدود ضروب الدعوى الثالثة}
\Row{The partnership in this claim is of the third kind. I mean that the antecedent and consequent of the compound ratio, and of each of the other ratios, lie between two pillars of the figure. Either of those two pillars can be made the idle pillar. The idle triangle is then the triangle formed by the three remaining points, and the six remaining lines are the terms of the three ratios. Of the three angles of the idle triangle, the shared angle is where the consequent of the first ratio and the antecedent of the second ratio start. The angle of the antecedent is where the antecedents of the compound and first ratios start, and the angle of the consequent is where the consequents of the compound and second ratios start. All six lines end at the idle pillar. The antecedents of the compound and first ratios are therefore partners of the second kind, as are the consequents of the compound and second ratios. The antecedents of the compound and second ratios are partners of the first kind, as are the consequents of the compound and first ratios.}{المشاركة فى هذه الدعوى من جنس المشاركة الثالثة اعنى يكون المقدم والتالى فى النسبة المؤلفة وغيرها محصورين بين ركنين من اركان الشكل وكل واحد من ذينك الركنين يصلح لان يجعل ركنا معطلا ويكون المثلث المعطل بحسبه ما يحيط به النقط الثلث الباقية وتبقى الست الباقية من الخطوط حدودا للنسب الثلث والزوايا الثلث من المثلث المعطل تكون المشتركة منها هى التى يكون منها مبدأ تالى النسبة الاولى ومقدم النسبة الثانية وزاوية المقدم التى يكون منها مبدأ مقدمى المؤلفة والنسبة الاولى وزاوية التالى التى يكون منها مبداء تالى المؤلفة والنسبة الثانية ويكون انتهاء جميع الخطوط الستة الى الركن المعطل فتكون المشاركة بين مقدم المؤلفة ومقدم الاولى وبين تالى المؤلفة وتالى الثانية من جنس المشاركة الثانية وبين مقدم المؤلفة ومقدم الثانية وبين تالى المؤلفة وتالى الاولى من جنس المشاركة الاولى}
\Row{That is when the claim is in order. If the two ratios are reversed, the antecedents of the compound and first ratios and the consequents of the compound and second ratios are partners of the first kind, while the antecedents of the compound and second ratios and the consequents of the compound and first ratios are partners of the second kind. If the claim is jumbled, the terms of the first ratio are partners of the first kind and the terms of the second ratio are partners of the second kind.}{هذا اذا كانت الدعوى مرتبة واما اذا انعكس النسبتان فصارت المشاركة بين مقدمى المؤلفة والاولى وتالى المؤلفة والثانية من جنس الاول وبين مقدمى المؤلفة \Sr{}والثانية\Sl{} وتالى المؤلفة والاولى من جنس المشاركة الثانية واذا صارت الدعوى مشوشة صارت المشاركة بين حدى النسبة الاولى من المشاركة الاولى وبين حدى النسبة الثانية من المشاركة الثانية}
\Row{Let us draw the figure again and take the ratio between \Pt{BA} and \Pt{ZG}, which lie between pillars \Pt{AG} and \Pt{BE}. If we make pillar \Pt{AG} idle, triangle \Pt{BDZ} is idle, angle \Pt{B} is the angle of the antecedent, angle \Pt{Z} is the angle of the consequent, and angle \Pt{D} is the shared angle. The ratio of \Pt{BA} to \Pt{ZG} is compounded of the ratio of \Pt{BE} to \Pt{DG}, which lie between \Pt{BA} and \Pt{AG}, and the ratio of \Pt{DA} to \Pt{ZE}, which lie between pillars \Pt{GA} and \Pt{GD}.}{فلنعد الشكل ولتكن النسبة \PrAr{34}بين \Over{با} \Over{زج} المحصورين بين ركنى \Over{اج} \Over{به} فان جعلنا ركن \Over{اج} معطلا كان مثلث \Over{بدز} معطلا وكانت زاوية \Over{ب} زاوية المقدم وزاوية \Over{ز} زاوية التالى وزاوية \Over{د} المشتركة وتكون نسبة \Over{با} الى \Over{زج} مؤلفة من نسبة \Over{به} الى \Over{دج} المحصورين بين \Over{با} \Over{اج} ومن نسبة \Over{دا} \Over{زه} المحصورين بين ركنى \Over{جا} \Over{جد}}
\Row{If we make pillar \Pt{BE} idle, the idle triangle is triangle \Pt{ADG}, angle \Pt{A} is the angle of the antecedent, angle \Pt{G} is the angle of the consequent, and angle \Pt{D} is the shared angle. The ratio of \Pt{AB} to \Pt{GZ}, which lie between the two pillars just mentioned, is compounded of the ratio of \Pt{AE} to \Pt{DZ}, which lie between \Pt{AB} and \Pt{BE}, and the ratio of \Pt{DB} to \Pt{GE}, which lie between \Pt{BE} and \Pt{DG}. Work out the reversed and jumbled cases on the same pattern.}{وان جعلنا ركن \Over{به} معطلا صار المثلث المعطل مثلث \Over{ادج} وكانت زاوية \Over{ا} زاوية المقدم وزاوية \Over{ج} زاوية التالى وزاوية \Over{د} المشتركة وتكون نسبة \Over{اب} الى \Over{جز} المحصورين بين الركنين المذكورين مؤلفة من نسبة \Over{اه} الى \Over{دز} المحصورين بين \Over{اب} \Over{به} ومن نسبة \Over{دب} \Over{جه} المحصورين بين \Over{به} \Over{دج} وقس الانعكاس والتشويش عليه}
\Row{We can now see that, of the four pillars, the idle pillar is one of the two that enclose the terms of each of the three ratios. Together with each of the other pillars, it encloses the two terms of one of those ratios. We can also see that every compound ratio in this claim can be compounded either of two ratios in four terms or of two other ratios in four other terms. That is because the idle pillar can be either of two pillars, with neither singled out. This makes clear what we meant when we said that each line has just one partner of the third kind, but that this partner can count as two lines. This completes our account of how to identify the terms of the claim.}{وقد ظهر ان احد الحاصرين من الاركان الاربعة فى النسب الثلث هو الركن المعطل فانه مع كل ركن من الباقية يحصر حدى نسبة منها وظهر ايضا ان كل نسبة مؤلفة فى هذه الدعوى تتألف تارة من نسبتين فى اربعة حدود وتارة من اخريين فى اربعة اخرى وذلك لكون الركن المعطل احد ركنين لا بعينه ومن هذا المعنى يتبين ما قلناه من كون المشارك لكل خط بالمشاركة الثالثة خطا واحدا هو فى قوة خطين وههنا تمام الكلام فى ضبط الدعوى}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{235}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{235}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch2.6}{Chapter Six: Preliminaries to the proofs of these claims}{Chapter Six}{Preliminaries to the proofs of these claims}{الفصل السادس}{فى ابتدآء الكلام فى براهين هذه الدعاوى}
\Row{To prove these claims, we need to draw a line from a specified intersection parallel to a given line, so as to produce four triangles, similar in pairs. Let us call that line the parallel. A line drawn from the intersection of two lines cannot be parallel to either of them or end on either of them. There are four pillars, so besides the two that intersect there are two others. The parallel is parallel to one of these and ends on the other.}{نحتاج فى اقامة البرهان على هذه الدعاوى الى اخراج خط من نقطة تقاطع معين على موازاة خط معلوم حتى يحدث اربعة مثلثات كل اثنين منها متشابهان ولنسم ذلك الخط بالخط الموازى واذا خرج خط من نقطة تقاطع خطين فذلك \PrAr{35}الخط لا يمكن ان يكون موازيا لاحدهما ولا منتهيا الى احدهما ولَكون الاركان اربعة يكون الباقى بعد المتقاطعين ركنين اخرين ويكون الخط الموازى موازيا لاحدهما ومنتهيا الى الاخر}
\Row{The intersection from which the parallel is drawn is always at one of the angles of the idle triangle. The parallel drawn from it either runs parallel to the idle pillar and ends on the remaining pillar, or the other way around. The parallel can therefore be drawn in six ways for each claim, twice the number of angles of the idle triangle. Each way gives a proof of the claim, so there are six proofs.}{اما التقاطع الذى يخرج منه الخط الموازى فهو احدى زوايا المثلث المعطل ابدا فالخط الموازى الخارج عنه اما ان يكون موازيا للركن المعطل منتهيا الى الركن الباقى واما ان يكون بالعكس واذا كان كذلك امكن ان يقع الخط الموازى فى كل دعوى على ستة اوجه بعدد ضعف زوايا المثلث المعطل وامكن ان يقام بكل وجه منها برهان على تلك الدعوى فتكون البراهين ستة}
\Row{There are six points, and no more than two such lines can be drawn from each point: a parallel can be drawn in only one of two ways. So the figures for all the proofs, however they are used—I mean the proofs—are limited to twelve forms. These make up six pairs, with two figures in each pair and four triangles, similar in pairs, in each figure. Here are the forms.}{ولما كانت النقط ستة ولم يمكن ان يخرج من كل نقطة اكثر من خطين يكون خط مواز الا على احد وجهين فتكون الاشكال لجميع البراهين على اختلاف وجوه استعمالاتها اى البراهين منحصرة فى اثنى عشرة صورة هى ستة ازواج كل زوج يشتمل على شكلين فى كل شكل اربع مثلثات كل مثلثين متشابهان والصور هذه هى}
\RowC{\vbox{\ENcen{First pair: both parallels drawn from point \Pt{A}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BAH} and \Pt{BDZ}, \Pt{AHE} and \Pt{EZG}}\kern 3pt\FigE{\LatFig{240}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{AHD} and \Pt{DZB}, \Pt{GHA} and \Pt{GZE}}\kern 3pt\FigE{\LatFig{241}}}}}}{\vbox{\ARcen{الزوج الاول هو الذى يخرج الخط الموازى فيهما من نقطة \Over{ا}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{احد} \Over{دزب} ومثلثا \Over{جحا} \Over{جزه}}\kern 3pt\FigA{\ArFig{241}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{باح} \Over{بدز} ومثلثا \Over{احه} \Over{هزج}}\kern 3pt\FigA{\ArFig{240}}}}}}
\RowC{\vbox{\ENcen{Second pair: both parallels drawn from point \Pt{B}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BHD} and \Pt{DAG}, \Pt{BHZ} and \Pt{ZEG}}\kern 3pt\FigE{\LatFig{242}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{ABH} and \Pt{ADG}, \Pt{EBH} and \Pt{EZG}}\kern 3pt\FigE{\LatFig{243}}}}}}{\vbox{\ARcen{الزوج الثانى هو الذى يخرج الخط الموازى فيهما من نقطة \Over{ب}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{ابح} \Over{ادج} ومثلثا \Over{هبح} \Over{هزج}}\kern 3pt\FigA{\ArFig{243}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{بحد} \Over{داج} ومثلثا \Over{بحز} \Over{زهج}}\kern 3pt\FigA{\ArFig{242}}}}}}
\RowC{\vbox{\ENcen{\PrEn{36}Third pair: both parallels drawn from point \Pt{G}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BAE} and \Pt{EHG}, \Pt{BDZ} and \Pt{ZHG}}\kern 3pt\FigE{\LatFig{245}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{AHG} and \Pt{ABE}, \Pt{DHG} and \Pt{DBZ}}\kern 3pt\FigE{\LatFig{246}}}}}}{\vbox{\ARcen{\PrAr{36}الزوج الثالث هو الذى يخرج الخط الموازى فيهما من نقطة \Over{ج}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{احج} \Over{ابه} ومثلثا \Over{دحج} \Over{دبز}}\kern 3pt\FigA{\ArFig{246}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{باه} \Over{هحج} ومثلثا \Over{بدز} \Over{زحج}}\kern 3pt\FigA{\ArFig{245}}}}}}
\RowC{\vbox{\ENcen{Fourth pair: both parallels drawn from point \Pt{D}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{ABE} and \Pt{ADH}, \Pt{GDH} and \Pt{GZE}}\kern 3pt\FigE{\LatFig{247}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BAE} and \Pt{BDH}, \Pt{DHZ} and \Pt{ZEG}}\kern 3pt\FigE{\LatFig{248}}}}}}{\vbox{\ARcen{الزوج الرابع هو الذى يخرج الخط الموازى فيهما من نقطة \Over{د}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{باه} \Over{بدح} ومثلثا \Over{دحز} \Over{زهج}}\kern 3pt\FigA{\ArFig{248}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{ابه} \Over{ادح} ومثلثا \Over{جدح} \Over{جزه}}\kern 3pt\FigA{\ArFig{247}}}}}}
\RowC{\vbox{\ENcen{Fifth pair: both parallels drawn from point \Pt{E}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{ADG} and \Pt{AHE}, \Pt{BHE} and \Pt{BDZ}}\kern 3pt\FigE{\LatFig{250}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{ZHE} and \Pt{BDZ}, \Pt{GAD} and \Pt{GEH}}\kern 3pt\FigE{\LatFig{251}}}}}}{\vbox{\ARcen{الزوج الخامس هو الذى يخرج الخط الموازى فيهما من نقطة \Over{ه}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{زحه} \Over{بدز} ومثلثا \Over{جاد} \Over{جهح}}\kern 3pt\FigA{\ArFig{251}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{ادج} \Over{احه} ومثلثا \Over{بحه} \Over{بدز}}\kern 3pt\FigA{\ArFig{250}}}}}}
\RowC{\vbox{\ENcen{Sixth pair: both parallels drawn from point \Pt{Z}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BAE} and \Pt{ZHE}, \Pt{GDA} and \Pt{GZH}}\kern 3pt\FigE{\LatFig{252}}}\hfil\vtop{\hsize=39mm\ENcen{\footnotesize similar triangles: \Pt{BAE} and \Pt{BHZ}, \Pt{DHZ} and \Pt{DAG}}\kern 3pt\FigE{\LatFig{253}}}}}}{\vbox{\ARcen{الزوج السادس هو الذى يخرج الخط الموازى فيهما من نقطة \Over{ز}}\vskip 3pt\hbox to\hsize{\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{باه} \Over{بحز} ومثلثا \Over{دحز} \Over{داج}}\kern 3pt\FigA{\ArFig{253}}}\hfil\vtop{\hsize=39mm\ARcen{\fontsize{11}{15.5}\selectfont المثلثات المتشابهة مثلثا \Over{باه} \Over{زحه} ومثلثا \Over{جدا} \Over{جزح}}\kern 3pt\FigA{\ArFig{252}}}}}}
\Row{\PrEn{37}Notice that each of the four triangles in this figure has six of these twelve figures assigned to it. These are the six used for a claim that has that triangle as its idle triangle. Here is the breakdown.}{\PrAr{37}واعلم ان كل مثلث من المثلثات الاربعة الواقعة فى هذا الشكل يختص بستة من هذه الاشكال الاثنى عشر فان تلك الستة هى المستعملة فى الدعوى التى يكون مثلثها المعطل ذلك المثلث وهذا تفصيل ذلك}
\RowC{\hbox to\hsize{\vtop{\hsize=39mm\ENpar{\footnotesize If the idle triangle is \Pt{ABE}, the six figures used are the first, second, and fifth pairs. We call them the first set of six.}}\hfil\vtop{\hsize=39mm\ENpar{\footnotesize If the idle triangle is \Pt{AGD}, the six figures used are the first, third, and fourth pairs. We call them the second set of six.}}}}{\hbox to\hsize{\vtop{\hsize=38mm\ARpar{\fontsize{11}{16}\selectfont المعطل اذا كان مثلث \Over{اجد} كانت الستة المستعملة فيه الزوج الاول والثالث والرابع ونحن نسميها بالستة الثانية}}\hfil\vtop{\hsize=38mm\ARpar{\fontsize{11}{16}\selectfont المعطل اذا كان مثلث \Over{ابه} كانت الستة المستعملة فيه الزوج الاول والثانى والخامس ونحن نسميها بالستة الاولى}}}}
\RowC{\hbox to\hsize{\vtop{\hsize=39mm\ENpar{\footnotesize If the idle triangle is \Pt{BDZ}, the six figures used are the second, fourth, and sixth pairs. We call them the third set of six.}}\hfil\vtop{\hsize=39mm\ENpar{\footnotesize If the idle triangle is \Pt{GEZ}, the six figures used are the third, fifth, and sixth pairs. We call them the fourth set of six.}}}}{\hbox to\hsize{\vtop{\hsize=38mm\ARpar{\fontsize{11}{16}\selectfont المعطل اذا كان مثلث \Over{جهز} كانت الستة المستعملة فيه الزوج الثالث والخامس والسادس ونحن نسميها بالستة الرابعة}}\hfil\vtop{\hsize=38mm\ARpar{\fontsize{11}{16}\selectfont المعطل اذا كان مثلث \Over{بدز} كانت الستة المستعملة فيه الزوج الثانى والرابع والسادس ونحن نسميها بالستة الثالثة}}}}
\Row{Clearly, each pair occurs with two triangles, and this figure shows exactly where it occurs. When the parallel is drawn from an angle of the idle triangle and ends on a pillar, it makes an intersection there. Let us call it the new intersection. If that pillar is the idle one, we call the parallel the completion of the ratio.\EnNote{Something is missing here in the manuscript, as Carathéodory saw (p. 44 of his French). If the parallel ends on the other pillar, the completing line is the part of that pillar between the new intersection and the idle pillar. So it is in the proofs that follow.} In each proof we add this completing line to the two terms of a ratio, so as to obtain two ratios involving it and those two terms.}{فظاهر ان كل زوج يتكرر فى مثلثين ومن هذا الشكل تعين ذلك التكرار واذا انتهى الخط الموازى بعد ما خرج من زاوية المثلث المعطل الى ركن حدث عنده تقاطع فلنسم ذلك التقاطع بالتقاطع الحادث ثم ان كان ذلك الركن هو المعطل سمينا الخط الموازى تتميم النسبة\ArNote{ههنا سقط في الأصل المخطوط نبّه عليه كاراتيودوري )ص ٤٤ من ترجمته الفرنسية(. فإن انتهى الموازي إلى الركن الآخر كان المتمم ما يقع من ذلك الركن بين التقاطع الحادث والركن المعطل، وعلى ذلك العمل في البراهين الآتية.} ونضيف هذا المتمم فى كل برهان الى حدى نسبة ليحصل بينه وبين ذينك الحدين نسبتان}
\Row{There are three ways to add it. First, put the completing line before both terms. This gives a ratio of the completing line to the antecedent, in addition to the ratio already there between the antecedent and consequent, making two ratios. In this role we call the completing line a preceding term. Second, put the completing line between the antecedent and the consequent. This gives a ratio of the antecedent to the completing line and another of the completing line to the consequent, making two ratios. In this role we call it an intermediate term. Third, put the completing line after both terms, so that the ratio of the consequent to the completing line is added to the existing ratio, making two ratios. In this role we call it a following term. The point of all these steps will become clear, inshallah. This is what you need to know before going into the proofs.}{واضافته اليهما تقع على ثلثة اوجه اولها ان يجعل المتمم متقدما عليهما ليحصل بينه وبين المقدم من تلك النسبة نسبة وينضاف الى النسبة التى كانت بين المقدم والتالى فتصير نسبتين ويسمى المتمم بهذا الاعتبار سابقا عليهما والثانى ان يجعل المتمم واسطة بين المقدم والتالى ليحصل بين المقدم وبينه نسبة وبينه وبين التالى اخرى فتحصل نسبتان ونسميه بهذا الاعتبار متوسطا بينهما والثالث ان يجعل متأخرا عنهما حتى ينضاف الى تلك النسبة النسبة التى تكون بين التالى وبينه وتحصل نسبتان ونسميه بهذا الاعتبار لاحقا بهما وستتضح الفائدة فى جميع هذه الاعمال ان شاء الله تعالى فهذا ما يجب ان يعرف قبل الخوض فى البراهين}
\RowC{\vskip 3pt\noindent \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{23}{Triangle \Pt{ABE}}&\TC{27}{in the first}&\TC{23}{Triangle \Pt{AGD}}\\
\TC{23}{in the second}&\TC{27}{in the fifth, in the fourth}&\TC{23}{in the third}\\
\TC{23}{Triangle \Pt{BDZ}}&\TC{27}{in the sixth}&\TC{23}{Triangle \Pt{GEZ}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{23}{مثلث \Over{اجد}}&\TA{27}{فى الاول}&\TA{23}{مثلث \Over{ابه}}\\
\TA{23}{فى الثالث}&\TA{27}{فى الخامس فى الرابع}&\TA{23}{فى الثانى}\\
\TA{23}{مثلث \Over{جهز}}&\TA{27}{فى السادس}&\TA{23}{مثلث \Over{بدز}}\\
\end{tabular}}}}}\vskip 3pt}
\HeadC{1}{ch2.7}{Chapter Seven: Proofs for the moods of the first claim}{\PrEn{38}Chapter Seven}{Proofs for the moods of the first claim}{\PrAr{38}الفصل السابع}{فى اقامة البراهين على ضروب الدعوى الاولى}
\Row{When the claim is in order, if the parallel is drawn from the first angle—I mean the angle of the antecedent—we put the completing line before both terms of the second ratio. This gives a ratio of the completing line to their antecedent equal to the first ratio, and a ratio of the completing line to their consequent equal to the compound ratio. That completes the proof. If the parallel is drawn from the second angle—I mean the angle of the consequent—we put the completing line after both terms of the first ratio, so that the ratio of its consequent to the completing line is equal to the second ratio, and the ratio of its antecedent to the completing line is equal to the compound ratio. If the parallel is drawn from the shared angle, we put the completing line between the terms of the compound ratio, so that the ratio of its antecedent to the completing line is equal to the first ratio, and the ratio of the completing line to its consequent is equal to the second.}{اذا كانت الدعوى مرتبة وان اخرج الخط الموازى من الزاوية الاولى اعنى زاوية المقدم جعلنا المتمم سابقا على حدى النسبة الثانية ليحصل بينه وبين مقدمهما نسبة مساوية للاولى وبينه وبين تاليها نسبة مساوية للمؤلفة وبذلك يتم البرهان وان اخرج من الزاوية الثانية اعنى زاوية التالى جعلنا المتمم لاحقا بحدى النسبة الاولى حتى تكون النسبة بين تاليها وبينه مساوية للثانية وبين مقدمها وبينه مساوية للمؤلفة وان اخرج من الزاوية المشتركة جعلناه متوسطا بين حدى المؤلفة حتى تكون نسبة مقدمها اليه مساوية للنسبة الاولى ونسبته الى تاليها مساوية للثانية}
\Row{For example, take the claim that the ratio of \Pt{BD} to \Pt{DA} is compounded of the ratio of \Pt{BZ} to \Pt{ZE} and the ratio of \Pt{EG} to \Pt{GA}. This is the claim known as Ptolemy’s separation. Since triangle \Pt{ABE} is the idle triangle, we set out the figures labeled the first set of six. Here they are. In this form, angle \Pt{B} is the first angle, angle \Pt{A} is the second, and angle \Pt{E} is the shared angle.}{مثاله لتكن الدعوى ان نسبة \Over{بد} الى \Over{دا} مؤلفة من نسبة \Over{بز} الى \Over{زه} ومن نسبة \Over{هج} الى \Over{جا} وهذه الدعوى هى المسماة بتفصيل بطلميوس فلكون مثلث \Over{ابه} المثلث المعطل نورد الاشكال الموسومة الستة الاولى وهى هذه ففى هذه الصورة زاوية \Over{ب} هى الزاوية الاولى والزاوية \Over{ا} هى الثانية وزاوية \Over{ه} هى المشتركة}
\Row{In the first pair, the parallel is drawn from angle \Pt{A}. We take the completing line to be \Pt{HZ} in the first figure of the pair and \Pt{AH} in the second, and put it after the two terms of the first ratio. The sequence is then \Pt{BZ}, the antecedent; \Pt{ZE}, the consequent; \Pt{HZ}, the completing line. In the first figure, the ratio of \Pt{ZE} to \Pt{ZH} is the ratio of \Pt{EG} to \Pt{GA}, which is the second ratio, by the similarity of triangles \Pt{EZG} and \Pt{EAH}. And the ratio of \Pt{BZ} to \Pt{HZ}, compounded of the ratios of \Pt{BZ} to \Pt{ZE} and of \Pt{ZE} to \Pt{HZ}, is the ratio of \Pt{BD} to \Pt{DA}, the compound ratio, by the similarity of triangles \Pt{BZD} and \Pt{BHA}. In the second figure, the ratio of \Pt{ZE} to \Pt{AH} is the ratio of \Pt{EG} to \Pt{GA}, the second ratio, and the ratio of \Pt{BZ} to \Pt{AH} is the ratio of \Pt{BD} to \Pt{DA}, the compound ratio. So in both cases the compound ratio is compounded of the first ratio and a ratio equal to the second, and that is what we wanted.}{وفى الزوج الاول خرج الخط الموازى من زاوية \Over{ا} ويجعل متمم النسبة هو \Over{حز} فى الشكل الاول و \Over{اح} فى الشكل الثانى من هذا الزوج لاحقا بحدى النسبة الاولى فيصير هكذا \Over{بز} المقدم \Over{زه} التالى \Over{حز} المتمم ويكون فى الشكل الاول نسبة \Over{زه} الى \Over{زح} كنسبة \Over{هج} الى \Over{جا} وهى النسبة الثانية لتشابه مثلثى \Over{هزج} \Over{هاح} ونسبة \Over{بز} الى \Over{حز} المؤلفة من نسبتى \Over{بز} الى \Over{زه} و \Over{زه} الى \Over{حز} كنسبة \Over{بد} الى \Over{دا} المؤلفة لتشابه مثلثى \Over{بزد} \Over{بحا} وفى الشكل الثانى نسبة \Over{زه} الى \Over{اح} كنسبة \Over{هج} الى \Over{جا} النسبة الثانية ونسبة \Over{بز} الى \Over{اح} كنسبة \Over{بد} الى \Over{دا} المؤلفة فتكون المؤلفة فى الحالتين مؤلفة من النسبة الاولى ومن نسبة مساوية للنسبة الثانية وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{39}}\nobreak\vskip-\baselineskip \ENcen{First pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{261}}}\hfil \vtop{\kern0pt\hbox{\LatFig{262}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{39}}\nobreak\vskip-\baselineskip \ARcen{الزوج الاول}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{262}}}\hfil \vtop{\kern0pt\hbox{\ArFig{261}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENcen{Second pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.879}{\LatFig{263}}}}\hfil \vtop{\kern0pt\hbox{\scalebox{0.879}{\LatFig{264}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARcen{الزوج الثانى}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.879}{\ArFig{264}}}}\hfil \vtop{\kern0pt\hbox{\scalebox{0.879}{\ArFig{263}}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENcen{Fifth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{265}}}\hfil \vtop{\kern0pt\hbox{\LatFig{266}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARcen{الزوج الخامس}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{266}}}\hfil \vtop{\kern0pt\hbox{\ArFig{265}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{39}}\nobreak\vskip-\baselineskip \ENcen{First pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{261}}}\hfil \vtop{\kern0pt\hbox{\LatFig{262}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENcen{Second pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{263}}}\hfil \vtop{\kern0pt\hbox{\LatFig{264}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENcen{Fifth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{265}}}\hfil \vtop{\kern0pt\hbox{\LatFig{266}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In the second pair, the parallel is drawn from the first angle, angle \Pt{B}. The completing line is \Pt{BH} in the first figure and \Pt{HG} in the second. If we put them before the two terms of the second ratio, we get \Pt{BH} or \Pt{HG}, the completing line; \Pt{EG}, the antecedent; \Pt{GA}, the consequent. The ratio of the completing line to the antecedent is the ratio of \Pt{BZ} to \Pt{ZE}, which is the first ratio. In the first figure this follows from the similarity of triangles \Pt{BHZ} and \Pt{ZGE}, and in the second from the similarity of triangles \Sl{}\Pt{EBH} and \Pt{EZG}. The ratio of the completing line to the consequent is the compound ratio: in the first figure by the similarity of triangles \Pt{BDH} and \Pt{ADG}, and in the second by the similarity of triangles\Sr{} \Pt{ABH} and \Pt{ADG}. So the compound ratio is compounded of a ratio equal to the first ratio and of the second ratio itself, and that is what we wanted.}{وايضاً فى الزوج الثانى خرج الموازى من الزاوية الاولى وهى زاوية \Over{ب} والمتمم فى الشكل الاول وهو \Over{بح} وفى الشكل الثانى هو \Over{حج} واذا جعلناهما سابقين على حدى النسبة الثانية صارت هكذا \Over{بح} \Over{حج} المتمم \Over{هج} المقدم \Over{جا} التالى وتكون نسبة المتمم الى المقدم كنسبة \Over{بز} الى \Over{زه} التى هى النسبة الاولى اما فى \PrAr{40}الشكل الاول فلتشابه مثلثى \Over{بحز} \Over{زجه} و اما فى الشكل الثانى فلتشابه مثلثى \Sr{}\Over{هبح} \Over{هزج} ونسبة المتمم الى التالى كالنسبة المؤلفة اما فى الشكل الاول فلتشابه مثلثى \Over{بدح} \Over{ادج} واما فى الشكل الثانى فلتشابه مثلثى\Sl{} \Over{ابح} \Over{ادج} فاذن المؤلفة مؤلفة من نسبة مساوية للاولى ومن الثانية وذلك ما اردناه}
\Row{In the fifth pair, the parallel is drawn from angle \Pt{E}, the shared angle. The completing line is \Pt{EH} in the first figure and \Pt{HD} in the second.\EnNote{The two figures of the fifth pair are counted here, and stand above, the other way round than in the table of Chapter Six and in Chapter Nine.} If we put them between the terms of the compound ratio, we get \Pt{BD}, the antecedent; \Pt{EH} or \Pt{HD}, the completing line; \Pt{DA}, the consequent. The ratio of the antecedent to the completing line is the first ratio: in the first figure by the similarity of triangles \Pt{BDZ} and \Pt{ZHE}, and in the second by the similarity of triangles \Pt{BDZ} and \Pt{BHE}. The ratio of the completing line to the consequent is the second ratio: in the first figure by the similarity of triangles \Pt{GHE} and \Pt{GDA}, and in the second by the similarity of triangles \Pt{ADG} and \Pt{AHE}. So the compound ratio is compounded of two ratios equal to the first and second ratios, respectively, and that is what we wanted. We have now given six proofs of the claim.}{وايضاً فى الزوج الخامس خرج الموازى من زاوية \Over{ه} المشتركة والمتمم خط \Over{هح} فى الشكل الاول وخط \Over{حد} فى الشكل الثانى\ArNote{شكلا الزوج الخامس يُعدّان هنا وفي الصور المتقدمة على عكس ترتيبهما في جدول الفصل السادس وفي الفصل التاسع.} واذا جعلنا هما متوسطين فى المؤلفة صارت هكذا \Over{بد} المقدم \Over{هح} \Over{حد} المتمم \Over{دا} التالى وتكون نسبة المقدم الى المتمم كالنسبة الاولى اما فى الشكل الاول فلتشابه مثلثى \Over{بدز} \Over{زحه} واما فى الشكل الثانى فلتشابه مثلثى \Over{بدز} \Over{بحه} ونسبة المتمم الى التالى كالنسبة الثانية أما فى الشكل الاول فلتشابه مثلثى \Over{جحه} \Over{جدا} واما فى الشكل الثانى فلتشابه مثلثى \Over{ادج} \Over{احه} فاذن النسبة المؤلفة مؤلفة من نسبتين مساويتين للاولى والثانية وذلك ما اردناه وهكذا ستة براهين قامت على هذه الدعوى}
\Row{Now suppose that the first claim is jumbled, so that the ratio of \Pt{BD} to \Pt{DA} is compounded of the ratio of \Pt{BZ} to \Pt{AG} and the ratio of \Pt{GE} to \Pt{EZ}. If the parallel is drawn from the first angle, put the completing line before the first ratio. Its ratio to the antecedent is then the second ratio, and its ratio to the consequent is the compound ratio. The compound ratio is thus compounded of a ratio equal to the second ratio and of the first ratio itself. If the parallel is drawn from the second angle, again use the first ratio, but put the completing line after its two terms. The ratio of the consequent to the completing line is then the second ratio, and the ratio of the antecedent to the completing line is the compound ratio. If the parallel is drawn from the shared angle, put the two terms of the first ratio, in succession, between the terms of the compound ratio, so as to obtain three ratios. Then put the completing line between the terms of the second ratio, so as to obtain two ratios. The first of these two is equal to the last of the three ratios between the terms of the compound ratio, and the last is equal to the first of the three. The first ratio stays as it was, between the other two in the compound ratio, and that completes the proof.}{فان صارت الدعوى الاولى مشوشة هكذا نسبة \Over{بد} الى \Over{دا} مؤلفة من نسبة \Over{بز} الى \Over{اج} ومن نسبة \Over{جه} الى \Over{هز} وكان الخط الموازى خارجا من الزاوية الاولى يجعل المتمم سابقا على النسبة الاولى حتى تصير نسبته الى مقدمها كالنسبة الثانية والى التالى كالمؤلفة وتكون المؤلفة مؤلفة من نسبة مساوية للثانية ومن النسبة الاولى وان كان الخط الموازى خارجا من الزاوية الثانية جعلنا المتمم لاحقا بحدى النسبة الاولى ايضاً حتى تكون نسبة التالى اليه كالنسبة الثانية ونسبة المقدم اليه كالمؤلفة وان كان خارجا من الزاوية المشتركة جعلنا حدى النسبة الاولى متوسطين بين حدى المؤلفة على الولآء حتى يحصل ثلث نسب وجعلنا المتمم متوسطا بين حدى الثانية حتى تحصل نسبتان وتكون الاولى منهما مساوية للاخيرة من الثلثة التى بين حدى المؤلفة والاخيرة مساوية للاولى منها وتبقى النسبة الاولى بينهما فى المؤلفة بحالها ويتم البرهان}
\Row{For example, if the completing line in the second figure of the fifth pair is \Pt{DH}, put it between the two terms of the second ratio. The sequence is then \Pt{GE}, the antecedent; \Pt{DH}, the completing line; \Pt{ZE}, the consequent; \Sl{}\Pt{BD}, the antecedent of the compound ratio; \Pt{BZ}, the antecedent of the first ratio;\Sr{} \Pt{AG}, the consequent of the first ratio; \Pt{DA}, the consequent of the compound ratio. The ratio of \Pt{BD} to \Pt{BZ} is the ratio of \Pt{DH} to \Pt{ZE}, by the similarity of triangles \Pt{BDZ} and \Pt{BHE}. The ratio of \Pt{AG} to \Pt{DA} is the ratio of \Pt{GE} to \Pt{DH}, by the similarity of triangles \Pt{AHE} and \Pt{ADG}. So the compound ratio is compounded of three ratios, two of which together equal the second ratio alone, while the third is just the first ratio, and that is what we wanted. This tells you how to proceed in all the other figures.}{مثاله ان كان المتمم فى الشكل الثانى من الزوج الخامس \Over{دح} فجعلناه متوسطا بين حدى الثانية صار هكذا \Over{جه} المقدم \Over{دح} المتمم \Over{زه} التالى \Sr{}\Over{بد} مقدم المؤلفة \Over{بز} مقدم الاولى\Sl{} \Over{اج} تالى الاولى \Over{دا} تالى المؤلفة وكانت نسبة \Over{بد} الى \Over{بز} كنسبة \Over{دح} الى \Over{زه} لتشابه مثلثى \Over{بدز} \Over{بحه} ونسبة \Over{اج} الى \Over{دا} كنسبة \Over{جه} الى \Over{دح} لتشابه مثلثى \Over{احه} \Over{ادج} فاذن تكون المؤلفة مؤلفة \PrAr{41}من ثلث نسب اثنان منها مساويان للثانية وحدها والثالثة هى الاولى وحدها وذلك ما اردناه وعلى ذلك تعين فى سائر الاشكال}
\Row{If the two ratios—I mean the first and the second—are reversed, the rules are the reverse of what we said for the claim in order. That is, if the parallel is drawn from the first angle, put the completing line before the terms of the first ratio. If it is drawn from the second angle, put the completing line after the terms of the second ratio. If it is drawn from the shared angle, put the completing line between the terms of the compound ratio, as in the first case.}{وان انعكست النسبتان اعنى الاولى والثانية صارت الاحكام بعكس ما قلنا فى المرتبة اعنى ان كان الموازى خارجا عن الزاوية الاولى جعلنا المتمم سابقا على حدى الاولى وان كان خارجا عن الزاوية الثانية جعلناه لاحقا بحدى الثانية وان كان خارجا عن الزاوية المشتركة جعلناه متوسطا بين حدى المؤلفة كما كان فى الأولى}
\Row{If the two ratios are jumbled as well as reversed, put the completing line before the terms of the second ratio when the parallel is drawn from the first angle, and after the terms of the second ratio when it is drawn from the second angle. When it is drawn from the shared angle, put the completing line between the terms of the first ratio and put the terms of the second ratio between the terms of the compound ratio. In short, what applied to the second now applies to the first, and vice versa. It is up to you to supply the examples.}{وان تشوشتا مع الانعكاس فان كان الموازى خارجا عن الزاوية الاولى جعلنا المتمم سابقا على حدى الثانية وان كان خارجا عن الزاوية الثانية جعلناه لاحقا بحدى الثانية وان كان خارجا من الزاوية المشتركة جعلناه متوسطا بين حدى الاولى وجعلنا حدى الثانية متوسطين بين حدى المؤلفة وعلى الجملة يتعلق بالاول ما كان متعلقا بالثانية وبالعكس وعليك ايراد الامثلة}
\HeadC{1}{ch2.8}{Chapter Eight: Proofs for the moods of the second claim}{Chapter Eight}{Proofs for the moods of the second claim}{الفصل الثامن}{فى اقامة البراهين على ضروب الدعوى الثانية}
\Row{When the second claim is in order, put the completing line after the terms of the first ratio if the parallel is drawn from the first angle, and before the terms of the second ratio if it is drawn from the second angle. If it is drawn from the shared angle, put the completing line between the terms of the compound ratio. The proof then goes through on the same pattern as before.}{اذا كانت الدعوى الثانية مرتبة فان كان الخط الموازى خارجا من الزاوية الاولى جعلنا المتمم لاحقا بحدى النسبة الاولى وان كان خارجا من الزاوية الثانية جعلناه سابقا على حدى الثانية وان كان خارجا من الزاوية المشتركة جعلناه متوسطا بين حدى المؤلفة ليتم البرهان على قياس ما تقدم}
\Row{If the claim is jumbled, put the completing line after the terms of the first ratio when the parallel is drawn from the first angle. When the parallel is drawn from the second angle, use the first ratio again, but put the completing line before its terms. When the parallel is drawn from the shared angle, put the completing line between the terms of the second ratio and put the terms of the first ratio between the terms of the compound ratio. The first and third of these three ratios are equal to the second and first of those two, respectively—in disturbed order, I mean. Reversing the ratios, whether in order or jumbled, works much as before. We will not draw this out by giving examples.}{وان كانت الدعوى مشوشة وكان الموازى خارجا من الزاوية الاولى جعلنا المتمم لاحقا بحدى النسبة الاولى وان كان خارجا من الزاوية الثانية جعلناه سابقا على حدى الأولى ايضا وان كان خارجا من الزاوية المشتركة جعلنا المتمم متوسطا بين حدى الثانية وجعلنا حدى الأولى متوسطين بين حدى المؤلفة وتكون الاولى والثالثة من هذه الثلث مساويين للثانى والاول من تينك الاثنين اعنى على الاضطراب وحكم الانعكاس على الترتيب والتشويش يكون مشابها لما تقدم ولا نطول الكلام بايراد الامثلة}
\HeadC{1}{ch2.9}{Chapter Nine: Proofs for the moods of the third claim}{\PrEn{42}Chapter Nine}{Proofs for the moods of the third claim}{\PrAr{42}الفصل التاسع}{فى اقامة البراهين على ضروب الدعوى الثالثة}
\Row{When the third claim is in order, if the parallel is drawn from the first angle, put the terms of the second ratio between the terms of the compound ratio and put the completing line between the terms of the first ratio. The first and last of these two ratios are equal to the last and first, respectively, of the three, in disturbed order. If the parallel is drawn from the second angle, do the reverse: put the terms of the first ratio between the terms of the compound ratio and put the completing line between the terms of the second ratio. The equalities between these two ratios and two of the three are again in disturbed order.}{اذا كانت الدعوى الثالثة مرتبة فان كان الموازى خارجا من الزاوية الاولى جعلنا حدى النسبة الثانية متوسطين بين حدى المؤلفة والمتمم متوسطا بين حدى النسبة الاولى وتكون الاولى والاخيرة من هذين مساويتين للاخيرة والاولى من تلك الثلث على الاضطراب وان كان الموازى خارجا من الزاوية الثانية كان بالعكس يجعل حدى النسبة الاولى متوسطين بين حدى المؤلفة والمتمم متوسطا بين حدى النسبة الثانية وتكون المساواة بين هاتين النسبتين وثنتين من تلك الثلث على الاضطراب}
\Row{If the parallel is drawn from the shared angle, either way is possible. We can put the terms of the first ratio between the terms of the compound ratio and the completing line between the terms of the second ratio. Or we can put the terms of the second ratio between the terms of the compound ratio and the completing line between the terms of the first ratio. Either way, the first and last of the three ratios are equal to the first and last of the two ratios in the same order.}{وان كان خارجا من الزاوية المشتركة امكن كلا الوجهين ان اردنا جعلنا حدى النسبة الاولى بين حدى المؤلفة والمتمم بين النسبة الثانية فان اردنا جعلنا حدى النسبة الثانية بين حدى المؤلفة والمتمم بين حدى الاولى ولكن تكون الاولى والاخيرة من النسب الثلث مساويتين للاولى والاخيرة من النسبتين فى كلى الوجهين على الانتظام}
\Row{Here is an example. Take the claim that the ratio of \Pt{BE} to \Pt{DG} is compounded of the ratios of \Pt{AE} to \Pt{DZ} and of \Pt{BZ} to \Pt{AG} if we make \Pt{AB} the idle pillar, or of the ratios of \Pt{EZ} to \Pt{AD} and of \Pt{AB} to \Pt{ZG} if we make \Pt{AG} the idle pillar.}{ولنورد ههنا مثالا ولتكن الدعوى ان نسبة \Over{به} الى \Over{دج} مؤلفة من نسبتى \Over{اه} \Over{دز} و \Over{بز} \Over{اج} ان جعلنا الركن المعطل \Over{اب} او من نسبتى \Over{هز} \Over{اد} ومن \Over{اب} \Over{زج} ان جعلنا الركن المعطل \Over{اج}}
\Row{Proof: If we make \Pt{AB} the idle pillar, triangle \Pt{EZG} is the idle triangle, angle \Pt{E} is the first angle, angle \Pt{G} is the second, and angle \Pt{Z} is the shared angle. Here is the fourth set of six figures.}{برهانه ان جعلنا الركن المعطل \Over{اب} كان المثلث المعطل \Over{هزج} والزاوية الاولى زاوية \Over{ه} والزاوية الثانية \Over{ج} والزاوية المشتركة زاوية \Over{ز} ولنورد الاشكال الستة الرابعة وهى هذه}
\Row{In the fifth pair, the parallel is drawn from angle \Pt{E}, the first angle. If we put the terms of the second ratio between the terms of the compound ratio, we get \Pt{BE}, \Pt{BZ}, \Pt{AG}, \Pt{DG}. If we put the completing line between the terms of the first ratio, we get \Pt{AE}, \Pt{EH}, \Pt{DZ}. The ratio of \Pt{BE} to \Pt{BZ} is the ratio of \Pt{EH} to \Pt{DZ} in the first figure and the ratio of \Pt{DH} to \Pt{DZ} in the second. And the ratio of \Pt{AG} to \Pt{DG} is the ratio of \Pt{AE} to \Pt{EH} in the first and the ratio of \Pt{AE} to \Pt{DH} in the second.}{اما فى الزوج الخامس الذى خرج فيه الموازى من زاوية \Over{ه} اعنى الأولى فاذا جعلنا حدى الثانية متوسطين بين المؤلفة صارت هكذا \Over{به} \Over{بز} \Over{اج} \Over{دج} واذا جعلنا المتمم بين حدى الاولى صارت هكذا \Over{اه} \Over{هح} \Over{دز} وكانت نسبة \Over{به} الى \Over{بز} كنسبة \Over{هح} الى \Over{دز} فى الشكل الاول وكنسبة \Over{دح} الى \Over{دز} فى الشكل الثانى ونسبة \Over{اج} الى \Over{دج} كنسبة \Over{اه} الى \Over{هح} فى الاول وكنسبة \Over{اه} الى \Over{دح} فى الثانى}
\Row{In the third pair, the parallel is drawn from angle \Pt{G}, the second angle. If we put the terms of the first ratio between the terms of the compound ratio, we get \Pt{BE}, \Pt{AE}, \Pt{DZ}, \Pt{DG}. If we put the completing line between the terms of the second ratio, we get \Pt{BZ}, \Pt{GH} or \Pt{BH}, \Pt{AG}. The ratio of \Pt{BZ} to \Pt{BH} in the first figure, and the ratio of \Pt{BZ} to \Pt{GH} in the second, is the ratio of \Pt{DZ} to \Pt{DG}. The ratio of \Pt{BH} to \Pt{AG} in the first, or of \Pt{GH} to \Pt{AG} in the second, is the ratio of \Pt{BE} to \Pt{AE}.}{واما فى الزوج الثالث الذى خرج فيه الموازى من زاوية \Over{ج} اعنى الثانية فاذا جعلنا حدى الاولى متوسطين بين المؤلفة صارت هكذا \Over{به} \Over{اه} \Over{دز} \Over{دج} فاذا جعلنا المتمم متوسطا بين حدى الثانية صارت هكذا \Over{بز} \Over{جح} \Over{بح} \Over{اج} فكانت نسبة \Over{بز} الى \Over{بح} فى الشكل الاول ونسبة \Over{بز} الى \Over{جح} فى الشكل الثانى كنسبة \Over{دز} الى \Over{دج} ونسبة \Over{بح} الى \Over{اج} فى الاول او نسبة \Over{جح} الى \Over{اج} فى الثانى كنسبة \Over{به} الى \Over{اه}}
\Row{In the sixth pair, the parallel is drawn from angle \Pt{Z}, the shared angle. If we put the terms of the first ratio between the terms of the compound ratio, we get \Pt{BE}, \Pt{AE}, \Pt{DZ}, \Pt{DG}. Put the completing line between the terms of the second ratio, and we get \Pt{BZ}, \Pt{ZH} or \Pt{AH}, \Pt{AG}. The ratio of \Pt{BZ} to \Pt{AH} in the first figure, and to \Pt{ZH} in the second, is the ratio of \Pt{BE} to \Pt{AE}. The ratios of \Pt{AH} in the first and of \Pt{ZH} in the second, both to \Pt{AG}, are equal to the ratio of \Pt{DZ} to \Pt{DG}.}{واما فى الزوج السادس الذى خرج فيه الموازى من زاوية \Over{ز} المشتركة فان جعلنا حدى الاولى بين المؤلفة صارت هكذا \Over{به} \Over{اه} \Over{دز} \Over{دج} وجعلنا المتمم بين حدى الثانية صارت هكذا \Over{بز} \Over{زح} \Over{اح} \Over{اج} وكانت نسبة \Over{بز} الى \Over{اح} فى الشكل الاول والى \Over{زح} فى الشكل الثانى كنسبة \Over{به} الى \Over{اه} ونسبة \Over{اح} فى الاول و \Over{زح} فى الثانى كلتيهما الى \Over{اج} كنسبة \Over{دز} الى \Over{دج}}
\Row{If instead we put the terms of the second ratio between the terms of the compound ratio, we get \Pt{BE}, \Pt{BZ}, \Pt{AG}, \Pt{DG}, with the completing line between the terms of the first ratio as follows: \Pt{AE}, \Pt{ZH}, \Pt{DZ}. The ratio of \Pt{BE} to \Pt{BZ} is the ratio of \Pt{AE} to \Pt{AH} in the first figure, and to \Pt{ZH} in the second. The ratio of \Pt{AG} to \Pt{DG} is the ratio of \Pt{AH} in the first figure and of \Pt{ZH} in the second, both to \Pt{DZ}.}{وان جعلنا حدى الثانية بين المؤلفة صارت هكذا \Over{به} \Over{بز} \Over{اج} \Over{دج} والمتمم بين حدى الاولى هكذا \Over{اه} \Over{زح} \Over{دز} وكانت نسبة \Over{به} الى \Over{بز} كنسبة \Over{اه} الى \Over{اح} فى الشكل الاول والى \Over{زح} فى الشكل الثانى ونسبة \Over{اج} الى \Over{دج} كنسبة \Over{اح} فى الشكل الاول و \Over{زح} فى الثانى كلتيهما الى \Over{دز}}
\Row{We can see that the ratios match in disturbed order at the first and second angles, and in the same order either way at the shared angle. Follow the same pattern if \Pt{AG} is the idle pillar.}{وظهر ان التساوى بين النسب فى الزاويتين الاولى والثانية كانت على الاضطراب وفى المشتركة بالوجهين على الانتظام وقس على ذلك ان كان الركن المعطل \Over{اج}}
\Row{If the two ratios are reversed, we must put the terms of the first ratio between the terms of the compound ratio and the completing line between the terms of the second ratio when the parallel is drawn from the first angle. When it is drawn from the second angle, we must put the terms of the second ratio between the terms of the compound ratio and the completing line between the terms of the first. Everything else stays as it was in the unreversed case.}{فان انعكست النسبتان وجب ان نجعل حدى الاولى متوسطين بين المؤلفة والمتمم بين حدى الثانية عند خروج الموازى \PrAr{44}من الزاوية الأولى وحدا الثانية بين المؤلفة والمتمم بين حدى الاولى عند خروجه من الزاوية الثانية والباقى كما كان حالة الاستوآء}
\Row{If the claim is jumbled and the parallel is drawn from the first or second angle, put the completing line between the terms of the compound ratio. This gives two ratios equal to the first and second ratios, in disturbed order at the first angle and in the same order at the second. If the parallel is drawn from the shared angle, proceed as we did for the claim in order. If the claim is reversed as well as jumbled, the disturbed order and the matching order switch at the two angles just mentioned. We will not draw this out by giving examples. This completes the proofs of all the claims we have stated.}{وان صارت الدعوى مشوشة فان خرج الموازى عن الاولى او الثانية جعلنا المتمم بين حدى المؤلفة حتى تحصل نسبتان مساويتان للاولى والثانية فى الزاوية الاولى على الاضطراب وفى الثانية على الانتظام وان خرج الموازى عن المشتركة كان الحال كمامر فى المرتبة وان كانت مع التشويش منعكسة انعكس الاضطراب والانتظام فى الزاويتين المذكورتين ولا نطول الكلام بايراد الامثلة وههنا قد تم الكلام فى اقامة البراهين على جميع الدعاوى المذكورة}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{42}}\nobreak\vskip-\baselineskip \ENcen{Third pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{277}}}\hfil \vtop{\kern0pt\hbox{\LatFig{278}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{42}}\nobreak\vskip-\baselineskip \ARcen{الزوج الثالث}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{278}}}\hfil \vtop{\kern0pt\hbox{\ArFig{277}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENcen{Fifth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{279}}}\hfil \vtop{\kern0pt\hbox{\LatFig{280}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARcen{الزوج الخامس}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{280}}}\hfil \vtop{\kern0pt\hbox{\ArFig{279}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{43}}\nobreak\vskip-\baselineskip \ENcen{Sixth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{281}}}\hfil \vtop{\kern0pt\hbox{\LatFig{282}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{43}}\nobreak\vskip-\baselineskip \ARcen{الزوج السادس}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{282}}}\hfil \vtop{\kern0pt\hbox{\ArFig{281}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{42}}\nobreak\vskip-\baselineskip \ENcen{Third pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{277}}}\hfil \vtop{\kern0pt\hbox{\LatFig{278}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENcen{Fifth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{279}}}\hfil \vtop{\kern0pt\hbox{\LatFig{280}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{43}}\nobreak\vskip-\baselineskip \ENcen{Sixth pair}\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{281}}}\hfil \vtop{\kern0pt\hbox{\LatFig{282}}}\hfil}\vskip 2pt}}{}
\fi
\HeadC{1}{ch2.10}{Chapter Ten: Counting the claims of this figure, their ratios, and their proofs, and why Ptolemy confined himself to just two moods of the first claim}{\PrEn{44}Chapter Ten}{Counting the claims of this figure, their ratios, and their proofs, and why Ptolemy confined himself to just two moods of the first claim}{\PrAr{44}الفصل العاشر}{فى حصر دعاوى هذا الشكل ونسبها والبراهين عليها وفى علة اقتصار بطلميوس على ضربين من الدعوى الاولى فقط}
\Row{Some of the people of this science drew up a table for every mood of a claim they demonstrated by proof, recording the eighteen ratios that go together, one of which is that mood. There is nothing to be gained by going on at such length, so we have not taken that up.}{وضع بعض اهل هذا العلم لكل ضرب دعوى بينوه بالبرهان جدولا يثبت فيه النسب الثمانية عشر المتلازمة التى يكون ذلك الضرب احديها وليس فى ذلك الاطناب فآئدة ولذلك لم نشتغل بها}
\Row{As for counting the moods, I say that there are twelve lines, and the ratio of each of them to each of five other lines is compounded of two ratios. One of the five can count as two lines, since its compounding admits two kinds of proportion. So the compound ratios themselves number sixty in actuality and seventy-two in potential. The ratios they are compounded of number one hundred forty-four, making two hundred four in all.}{اما فى حصر الضروب فنقول لما كانت الخطوط اثنى عشر وكان لكل واحد منها الى كل واحد من خمسة خطوط نسبة مؤلفة من نسبتين وكان واحد من الخمسة فى قوة خطين لاشتمال تأليفه على نوعين متناسبين كانت النسبة المؤلفة وحدها بالفعل ستين وبالقوة اثنين وسبعين والمؤلفة منها مائة واربعة واربعين والجميع مائتان واربعة}
\Row{As for the seventy-two, the total counting each compound ratio together with its two simple ratios, we double that number twice by taking the ratios in order and jumbled, and reversing each of those. This gives two hundred eighty-eight claims, each containing three ratios and each with six proofs. The number of proofs is one thousand seven hundred twenty-eight.}{اما الاثنتان والسبعون التى عدد المجموع اعنى عدد كل مؤلفة مع بسيطتيها فتتضاعف مرتين بالترتيب والتشويش وعكسيهما وتصير مائتين وثمانية وثمانين كل واحدة منها مشتملة على ثلث نسب وعلى كل واحدة منها ستة براهين ويكون عدد البراهين الفا وسبعمائة وثمانية وعشرين}
\Row{Now if we want these claims and proofs in the twelve forms of the figure—I mean the different positions of the figure that the people of this science have taken into account—we get 3,456 claims, and the number of proofs comes to 3,456 × 6 = 20,736. If we want them in the forty-eight forms we mentioned when taking directions into account, the number of claims comes to 13,824, from multiplying 288 by 48, and the number of proofs comes from multiplying the preceding number by 6, giving 82,944.}{ثم ان اردنا هذه الدعاوى والبراهين فى الاشكال الاثنى عشر يعنى اختلاف اوضاعه التى اعتبرها اهل هذا العلم صارت الدعاوى ٣٤٥٦ والبراهين حصل من ضرب ٣٤٥٦ فى ٦, = ٢٠٧٣٦ \PrAr{45}وان اردنا فى الاشكال الثمانية والاربعين التى ذكرناها بحسب اعتبار الجهات صار عدد الدعاوى ١٣٨٢٤ حصل من ضرب ٢٨٨ فى ٤٨ وعدد البراهين حصل من ضرب ٦ فى العدد المتقدم هكذا ٨٢٩٤٤}
\Row{If we count the thirty-five ratios that each ratio brings with it, as we explained for compound ratios, we get 497,664 claims, each containing three ratios. These ratios do recur many times, but considering a ratio as one that brings another with it is not the same as considering it as one that another brings with it. Look at this little figure and see how it brings all these ratios with it. That is the ordaining of the Almighty, the All-Knowing.}{واذا جعل لكل نسبة لوازم من خمس وثلثين نسبة كما بينا فى النسب المؤلفة صارت الدعاوى ٤٩٧٦٦٤ كل واحدة مشتملة على ثلث نسب وهذه النسب وان كانت متكررة مرات لكن اعتبارها من حيث كونها ملزومة لاخرى غير اعتبارها من حيث كونها لازمة فانظر فى هذا الشكل الصغير كيف استلزم جميع هذه النسب ذلك تقدير العزيز العليم}
\Row{Of all these ratios, Ptolemy demonstrated just two moods of the first claim. One is known as Ptolemy’s composition, and the other as his separation. The reason is that anyone who understands both, and knows what compound ratios bring with them, knows that the other moods hold.}{وقد اقتصر بطلميوس من جميع هذه النسب على بيان ضربين من الدعوى الاولى احدهما يعرف بتركيب بطلميوس والاخر يعرف بتفصيله والسبب فيه ان الواقف عليهما مع وقوفه على لوازم النسب المؤلفة يعرف ثبوت باقى الضروب}
\Row{Let us go back to the figure. His composition is the claim that the ratio of \Pt{BA} to \Pt{AD} is compounded of the ratio of \Pt{BE} to \Pt{EZ} and the ratio of \Pt{ZG} to \Pt{GD}. In this form, line \Pt{AG} is the idle pillar and triangle \Pt{BDZ} is the idle triangle. This leaves the ratio among the six remaining lines. When we take into account what the compound ratio brings with it, we have eighteen known ratios among those lines. If we make line \Pt{AB} the idle pillar and triangle \Pt{EZG} the idle triangle, we have exactly the same form as before, except that the points on the right and left have traded places. The very same demonstration gives us another eighteen known ratios.}{ولنعد لبيان الشكل ونقول دعوى تركيبه هى ان نسبة \Over{با} الى \Over{اد} مؤلفة من نسبتى \Over{به} الى \Over{هز} و \Over{زج} الى \Over{جد} وفى هذه الصورة خط \Over{اج} هو الركن المعطل ومثلث \Over{بدز} هو المثلث المعطل وتبقى النسبة بين الخطوط الستة الباقية وباعتبار لوازم المؤلفة تصير ثمانية عشر منها تقع فيها النسبة بين هذه الخطوط معلومة واذا جعلنا الركن المعطل خط \Over{اب} والمثلث المعطل مثلث \Over{هزج} كانت الصورة مثل الاول بعينه الا ان نقطة اليمين واليسار تبادلت وتصير بعين البيان الاول ثمانية عشر نسبة اخرى معلومة}
\Row{His separation is the claim that the ratio of \Pt{BD} to \Pt{DA} is compounded of the ratio of \Pt{BZ} to \Pt{ZE} and the ratio of \Pt{EG} to \Pt{GA}. In this claim, line \Pt{DG} is the idle pillar and triangle \Pt{AEB} is the idle triangle. His demonstration gives us another eighteen known ratios. If we make line \Pt{EB} the idle pillar and triangle \Pt{ADG} the idle triangle, the form is the same as before, except that the points on either side have traded places. The very same demonstration gives us another eighteen known ratios.}{وايضا دعوى تفصيله هى ان نسبة \Over{بد} الى \Over{دا} مؤلفة من نسبتى \Over{بز} الى \Over{زه} و \Over{هج} الى \Over{جا} وفى هذه الدعوى يكون خط \Over{دج} الركن المعطل ومثلث \Over{اهب} المثلث المعطل ويصير ببيانه الذى ذكر ثمانية عشر نسبة اخرى معلومة وان جعلنا خط \Over{هب} الركن المعطل ومثلث \Over{ادج} المثلث المعطل كانت الصورة مثل الاول الا ان النقط التى فى الجانبين تبادلت وتصير بعين البيان الاول ثمانية عشر نسبة اخرى معلومة}
\Row{This gives us seventy-two known ratios in all. Taking the converse and the inverse into account makes that total four times as large. There are four pillars and four triangles, and the ratios have been demonstrated on the assumption that each pillar and its triangle in turn are idle. What Ptolemy gave, together with a knowledge of how compound ratios work, is therefore enough for this subject.}{وتكون جميع النسب المعلومة اثنتين وسبعين وتصير باعتبار العكس والخلاف اربعة اضعافه ولما كانت الاركان اربعة وكذلك المثلثات وقد تبينت \PrAr{46}النسب فيها على تقدير تعطل كل ركن ومثلث كان ما ذكره مع العلم باحوال النسب المؤلفة كافيا فى هذا الباب}
\Row{Ptolemy confined himself to demonstrating those two ratios because they contain all the others in potential, not because he had no need of any others. In section eleven of Book Two of the \emph{Almagest} he used the fact that the ratio of \Pt{ZE} to \Pt{EB} is compounded of the ratio of \Pt{ZG} to \Pt{GD} and the ratio of \Pt{DA} to \Pt{AB}. And in section six of Book Eight he used the fact that the ratio of \Pt{AB} to \Pt{BD} is compounded of the ratio of \Pt{AE} to \Pt{EG} and the ratio of \Pt{GZ} to \Pt{ZD}, without first demonstrating either of these results. That is what I have to say here.}{ولاشتمال هاتين النسبتين على جميع النسب بالقوة اقتصر بطلميوس على بيانهما لا لعدم احتياجه الى غيرهما من النسب فانه استعمل فى النوع الحادى عشر من المقالة الثانية من كتاب المجسطى كون نسبة \Over{زه} الى \Over{هب} مؤلفة من نسبتى \Over{زج} الى \Over{جد} و \Over{دا} الى \Over{اب} وفى النوع السادس من المقالة الثامنة كون نسبة \Over{اب} الى \Over{بد} من نسبة \Over{اه} الى \Over{هج} ونسبة \Over{جز} الى \Over{زد} من غير تقديم بيانهما فهذا ما عندى فى هذا الموضع}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{45}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{287}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{45}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{287}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch2.11}{Chapter Eleven: The simple ratios in this figure}{\PrEn{46}Chapter Eleven}{The simple ratios in this figure}{\PrAr{46}الفصل الحادى عشر}{فى النسب البسيطة الواقعة فى هذا الشكل}
\Row{Simple ratios occur in this figure when two terms, one from each side of the compound ratio, are equal, as we explained in Book One. Let us draw the cutting figure again to list them. We have already seen that each of the twelve lines in the figure is a partner of five lines in a ratio, and that one of those lines can count as two. That makes six partners for each line, and twelve times six is seventy-two.}{النسب البسيطة تقع فى هذا الشكل بشرط تساوى حدين من حيزين فى النسبة المؤلفة كما قدمنا بيانه فى المقالة الاولى ونعيد القطاع لحصرها ونقول قد تبين مما مر ان كل واحد من الخطوط الاثنى عشر الواقعة فى الشكل يشارك خمسة من الخطوط فى النسبة ويكون احد تلك الخطوط فى القوة كخطين فتكون المشاركة له مع ستة والاثنا عشر فى الستة اثنان وسبعون}
\Row{Simple ratios occur when two of these terms are equal. But a line cannot be equal to its part, and a part cannot be equal to its whole. There are four pillars, with two parts to each. These two impossibilities therefore rule out sixteen from the total, leaving fifty-six. And since equality works the same way on both sides—I mean that for one line to equal another is for the other to equal it—it is enough to consider the equality of twenty-eight terms with their twenty-eight counterparts. So there are twenty-eight forms in which four lines are proportional. We have set them out in the following table.}{والنسب البسيطة تقع عند تساوى حدين منها لكن الخط لايمكن ان يساوى جزؤه والجزء لايمكن ان يساوى كله والاركان اربعة ولكل واحد جزؤان فيسقط للامتناعين المذكورين ستة عشر من جملة ذلك ويبقى ستة وخمسون ولكون حكم المساواة فى الجانبين واحد اعنى كون خط مساويا لاخر وهو كون ذلك الاخر مساويا لهذا يكون اعتبار المساواة بين ثمانية وعشرين لثمانية وعشرين كافيا فاذن فى ثمانية وعشرين صورة تتناسب اربعة خطوط وقد وضعنا فى جدول هكذا}
\Row{If we then take into account the converse of these ratios, their composition, separation, alternation, conversion, and whatever else they bring with them, we get many ratios. Let us end our discussion of the plane cutting figure here. From God come help, protection, and success.}{ثم اذا اعتبر عكس هذه النسب وتركيبها وتفصيلها وابدالها وقلبها وغير ذلك من لوازمها صارت النسب كثيرة ولنختم الكلام فى القطاع السطحى ههنا وبالله العون والعصمة والتوفيق}
\RowC{\vskip 3pt\noindent \strut \PrEn{47}\par\nobreak\vskip-\baselineskip \FigE{{\TabE
\begin{tabular}{@{}ccccccc@{}}
\toprule
&\multicolumn{2}{c}{\TC{23}{Equal lines}}&\multicolumn{4}{c}{\TC{46}{Proportional lines}}\\\midrule
\TC{9}{1}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{BD}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{ZG}}\\
\TC{9}{2}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{BE}}&\TC{11.5}{\Pt{AD}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{ZE}}&\TC{11.5}{\Pt{ZG}}\\
\TC{9}{3}&\multirow{2}{*}{\TC{11.5}{\Pt{AB}}}&\multirow{2}{*}{\TC{11.5}{\Pt{ZG}}}&\TC{11.5}{\Pt{AD}}&\TC{11.5}{\Pt{ZE}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{BE}}\\
\TC{9}{4}&&&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{AE}}\\
\TC{9}{5}&\TC{11.5}{\Pt{AD}}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{GE}}&\TC{11.5}{\Pt{ZB}}&\TC{11.5}{\Pt{EZ}}\\
\TC{9}{6}&\TC{11.5}{\Pt{AD}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{EZ}}\\
\TC{9}{7}&\TC{11.5}{\Pt{AD}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{BE}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{EZ}}\\
\TC{9}{8}&\multirow{2}{*}{\TC{11.5}{\Pt{AD}}}&\multirow{2}{*}{\TC{11.5}{\Pt{EZ}}}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{EB}}&\TC{11.5}{\Pt{DG}}\\
\TC{9}{9}&&&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{AG}}\\
\TC{9}{10}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{BA}}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{EG}}\\
\TC{9}{11}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{DA}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{EZ}}&\TC{11.5}{\Pt{GE}}\\
\TC{9}{12}&\multirow{2}{*}{\TC{11.5}{\Pt{DB}}}&\multirow{2}{*}{\TC{11.5}{\Pt{EG}}}&\TC{11.5}{\Pt{BA}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{DZ}}\\
\TC{9}{13}&&&\TC{11.5}{\Pt{DA}}&\TC{11.5}{\Pt{EZ}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{BZ}}\\
\TC{9}{14}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{EB}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{BZ}}\\
\TC{9}{15}&\multirow{2}{*}{\TC{11.5}{\Pt{AG}}}&\multirow{2}{*}{\TC{11.5}{\Pt{BZ}}}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{BE}}&\TC{11.5}{\Pt{DG}}\\
\TC{9}{16}&&&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{ZE}}&\TC{11.5}{\Pt{DA}}\\
\TC{9}{17}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{BD}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{DZ}}\\
\TC{9}{18}&\TC{11.5}{\Pt{AE}}&\TC{11.5}{\Pt{EB}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{GD}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{DZ}}\\
\TC{9}{19}&\multirow{2}{*}{\TC{11.5}{\Pt{AE}}}&\multirow{2}{*}{\TC{11.5}{\Pt{DZ}}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{BE}}\\
\TC{9}{20}&&&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{AB}}\\
\TC{9}{21}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{EZ}}&\TC{11.5}{\Pt{GA}}&\TC{11.5}{\Pt{DA}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{DB}}\\
\TC{9}{22}&\TC{11.5}{\Pt{EG}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{EA}}&\TC{11.5}{\Pt{AB}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{BD}}\\
\TC{9}{23}&\multirow{2}{*}{\TC{11.5}{\Pt{BE}}}&\multirow{2}{*}{\TC{11.5}{\Pt{DG}}}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{AG}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{AE}}\\
\TC{9}{24}&&&\TC{11.5}{\Pt{EZ}}&\TC{11.5}{\Pt{DA}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{BA}}\\
\TC{9}{25}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{ZE}}&\TC{11.5}{\Pt{BD}}&\TC{11.5}{\Pt{DA}}&\TC{11.5}{\Pt{GE}}&\TC{11.5}{\Pt{GA}}\\
\TC{9}{26}&\TC{11.5}{\Pt{BZ}}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{BE}}&\TC{11.5}{\Pt{EA}}&\TC{11.5}{\Pt{GD}}&\TC{11.5}{\Pt{GA}}\\
\TC{9}{27}&\TC{11.5}{\Pt{ZE}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{EB}}&\TC{11.5}{\Pt{BA}}&\TC{11.5}{\Pt{DG}}&\TC{11.5}{\Pt{DA}}\\
\TC{9}{28}&\TC{11.5}{\Pt{DZ}}&\TC{11.5}{\Pt{ZG}}&\TC{11.5}{\Pt{DB}}&\TC{11.5}{\Pt{BA}}&\TC{11.5}{\Pt{GE}}&\TC{11.5}{\Pt{EA}}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{47}\par\nobreak\vskip-\baselineskip \FigA{{\TabA
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multicolumn{4}{c}{\TA{46}{الخطوط المتناسبة}}&\multicolumn{2}{c}{\TA{23}{الخطوط المتساوية}}&\\\midrule
\TA{11.5}{زج}&\TA{11.5}{هج}&\TA{11.5}{دز}&\TA{11.5}{بد}&\TA{11.5}{اه}&\TA{11.5}{اب}&\TA{9}{١}\\
\TA{11.5}{زج}&\TA{11.5}{زه}&\TA{11.5}{دج}&\TA{11.5}{اد}&\TA{11.5}{به}&\TA{11.5}{اب}&\TA{9}{٢}\\
\TA{11.5}{به}&\TA{11.5}{دج}&\TA{11.5}{زه}&\TA{11.5}{اد}&\multirow{2}{*}{\TA{11.5}{زج}}&\multirow{2}{*}{\TA{11.5}{اب}}&\TA{9}{٣}\\
\TA{11.5}{اه}&\TA{11.5}{دز}&\TA{11.5}{هج}&\TA{11.5}{دب}&&&\TA{9}{٤}\\
\TA{11.5}{هز}&\TA{11.5}{زب}&\TA{11.5}{جه}&\TA{11.5}{اج}&\TA{11.5}{دب}&\TA{11.5}{اد}&\TA{9}{٥}\\
\TA{11.5}{هز}&\TA{11.5}{هج}&\TA{11.5}{بز}&\TA{11.5}{دب}&\TA{11.5}{اج}&\TA{11.5}{اد}&\TA{9}{٦}\\
\TA{11.5}{هز}&\TA{11.5}{زج}&\TA{11.5}{به}&\TA{11.5}{اب}&\TA{11.5}{دج}&\TA{11.5}{اد}&\TA{9}{٧}\\
\TA{11.5}{دج}&\TA{11.5}{هب}&\TA{11.5}{زج}&\TA{11.5}{اب}&\multirow{2}{*}{\TA{11.5}{هز}}&\multirow{2}{*}{\TA{11.5}{اد}}&\TA{9}{٨}\\
\TA{11.5}{اج}&\TA{11.5}{بز}&\TA{11.5}{هج}&\TA{11.5}{دب}&&&\TA{9}{٩}\\
\TA{11.5}{هج}&\TA{11.5}{زج}&\TA{11.5}{اه}&\TA{11.5}{با}&\TA{11.5}{دز}&\TA{11.5}{دب}&\TA{9}{١٠}\\
\TA{11.5}{جه}&\TA{11.5}{هز}&\TA{11.5}{اج}&\TA{11.5}{دا}&\TA{11.5}{بز}&\TA{11.5}{دب}&\TA{9}{١١}\\
\TA{11.5}{دز}&\TA{11.5}{اه}&\TA{11.5}{زج}&\TA{11.5}{با}&\multirow{2}{*}{\TA{11.5}{هج}}&\multirow{2}{*}{\TA{11.5}{دب}}&\TA{9}{١٢}\\
\TA{11.5}{بز}&\TA{11.5}{اج}&\TA{11.5}{هز}&\TA{11.5}{دا}&&&\TA{9}{١٣}\\
\TA{11.5}{بز}&\TA{11.5}{دز}&\TA{11.5}{هب}&\TA{11.5}{اه}&\TA{11.5}{دج}&\TA{11.5}{اج}&\TA{9}{١٤}\\
\TA{11.5}{دج}&\TA{11.5}{به}&\TA{11.5}{دز}&\TA{11.5}{اه}&\multirow{2}{*}{\TA{11.5}{بز}}&\multirow{2}{*}{\TA{11.5}{اج}}&\TA{9}{١٥}\\
\TA{11.5}{دا}&\TA{11.5}{زه}&\TA{11.5}{دب}&\TA{11.5}{هج}&&&\TA{9}{١٦}\\
\TA{11.5}{دز}&\TA{11.5}{زج}&\TA{11.5}{بد}&\TA{11.5}{اب}&\TA{11.5}{هج}&\TA{11.5}{اه}&\TA{9}{١٧}\\
\TA{11.5}{دز}&\TA{11.5}{بز}&\TA{11.5}{جد}&\TA{11.5}{اج}&\TA{11.5}{هب}&\TA{11.5}{اه}&\TA{9}{١٨}\\
\TA{11.5}{به}&\TA{11.5}{دج}&\TA{11.5}{بز}&\TA{11.5}{اج}&\multirow{2}{*}{\TA{11.5}{دز}}&\multirow{2}{*}{\TA{11.5}{اه}}&\TA{9}{١٩}\\
\TA{11.5}{اب}&\TA{11.5}{زج}&\TA{11.5}{دب}&\TA{11.5}{هج}&&&\TA{9}{٢٠}\\
\TA{11.5}{دب}&\TA{11.5}{بز}&\TA{11.5}{دا}&\TA{11.5}{جا}&\TA{11.5}{هز}&\TA{11.5}{هج}&\TA{9}{٢١}\\
\TA{11.5}{بد}&\TA{11.5}{دز}&\TA{11.5}{اب}&\TA{11.5}{ها}&\TA{11.5}{زج}&\TA{11.5}{هج}&\TA{9}{٢٢}\\
\TA{11.5}{اه}&\TA{11.5}{دز}&\TA{11.5}{اج}&\TA{11.5}{بز}&\multirow{2}{*}{\TA{11.5}{دج}}&\multirow{2}{*}{\TA{11.5}{به}}&\TA{9}{٢٣}\\
\TA{11.5}{با}&\TA{11.5}{زج}&\TA{11.5}{دا}&\TA{11.5}{هز}&&&\TA{9}{٢٤}\\
\TA{11.5}{جا}&\TA{11.5}{جه}&\TA{11.5}{دا}&\TA{11.5}{بد}&\TA{11.5}{زه}&\TA{11.5}{بز}&\TA{9}{٢٥}\\
\TA{11.5}{جا}&\TA{11.5}{جد}&\TA{11.5}{ها}&\TA{11.5}{به}&\TA{11.5}{دز}&\TA{11.5}{بز}&\TA{9}{٢٦}\\
\TA{11.5}{دا}&\TA{11.5}{دج}&\TA{11.5}{با}&\TA{11.5}{هب}&\TA{11.5}{زج}&\TA{11.5}{زه}&\TA{9}{٢٧}\\
\TA{11.5}{ها}&\TA{11.5}{جه}&\TA{11.5}{با}&\TA{11.5}{دب}&\TA{11.5}{زج}&\TA{11.5}{دز}&\TA{9}{٢٨}\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\HeadB{0}{book3}{Book Three: Lemmas for the figure known as the spherical cutting figure, and what is needed to make full use of the figure, in three chapters}{\PrEn{48}Book Three}{Lemmas for the figure known as the spherical cutting figure, and what is needed to make full use of the figure, in three chapters}{\PrAr{48}المقالة الثالثة}{فى مقدمات الشكل الموسوم بالقطاع الكرى وفيما لا تتم فوآئد الشكل الاّ به ثلثة فصول}
\HeadC{1}{ch3.1}{Chapter One: Lemmas for the figure known as the spherical cutting figure}{Chapter One}{Lemmas for the figure known as the spherical cutting figure}{الفصل الاول}{فى مقدمات الشكل الموسوم بالقطاع الكرى}
\Row{If two unequal arcs of the same circle are joined at a point and each is less than a semicircle, the diameter through that point divides the chord of their sum into two segments. The ratio of one segment to the other is the ratio of the sine of the arc next to the first segment to the sine of the arc next to the other. Let \Pt{AB} and \Pt{AG} be the two unequal arcs of circle \Pt{ABG}, joined at point \Pt{A}. Let \Pt{BG} be the chord of their sum and \Pt{AD} the diameter through point \Pt{A}. The diameter divides chord \Pt{BG} at \Pt{E} into the two segments \Pt{BE} and \Pt{EG}. I say that the ratio of \Pt{BE} to \Pt{EG} is the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AG}.}{اذا اتصلت قوسان مختلفتان من دائرة واحدة على نقطة وكانت كل واحدة منهما اصغر من نصف الدآئرة فان القطر المار بنقطة الاتصال يقسم وتر مجموع القوسين الى قسمين تكون نسبة احدهما الى الاخر كنسبة جيب القوس التى تليه الى جيب القوس التى تلى الاخر وليكن قوسا \Over{اب} \Over{اج} المختلفتين من دائرة \Over{ابج} متصلتين على نقطة \Over{ا} و\Over{بج} وتر مجموعهما و \Over{اد} القطر المار بنقطة \Over{ا} وقد قسم وتر \Over{بج} على \Over{ه} بقسمى \Over{به} \Over{هج} اقول فنسبة \Over{به} الى \Over{هج} كنسبة جيب قوس \Over{با} الى جيب قوس \Over{اج}}
\Row{Proof: Draw perpendiculars \Pt{BZ} and \Pt{GH} to diameter \Pt{AD}. Clearly, they are the sines of the arcs. The resulting triangles \Pt{BEZ} and \Pt{HGE} are similar: their angles at \Pt{E} are equal because they are vertical angles, and their angles at \Pt{Z} and \Pt{H} are right. So the ratio of \Pt{BZ} to \Pt{GH} is the ratio of \Pt{BE} to \Pt{EG}, and that is what we wanted.}{برهانه يخرج عمودى \Over{بز} \Over{جح} على قطر \Over{اد} ولا شك انهما جيبا القوسين فيكون مثلثا \Over{بهز} \Over{حجه} الحادثان متشابهين لتساوى زاويتى \Over{ه} المتقابلتين وكون زاويتى \Over{ز} \Over{ح} قائمتين فاذن نسبة \Over{بز} الى \Over{جح} كنسبة \Over{به} الى \Over{هج} وذلك ما اردناه}
\Row{Now suppose two unequal arcs, each less than a semicircle, lie one on top of the other in a circle and share one end. Draw the chord of the excess of the longer arc over the shorter. If this chord and the diameter through the shared end meet when both are extended, the ratio of the two distances between the end of each arc and the diameter is the ratio of the sines of the two arcs, each distance corresponding to its own arc. Let \Pt{AB} and \Pt{AG} be the two unequal arcs sharing end \Pt{A} and lying one on top of the other in circle \Pt{ABG}, and let \Pt{BG} be their difference. Extend chord \Pt{BG} and diameter \Pt{AD} until they meet at \Pt{E}. I say that the ratio of \Pt{BE} to \Pt{GE} is the ratio of the sine of arc \Pt{AB} to the sine of arc \Pt{AG}.}{واذا انطبقت احدى قوسين مختلفين كل واحدة منهما اصغر من نصف الدائرة على الاخرى فى دائرة بحيث يتشاركان فى حد واحد واخرج لفضل الاطول منهما على الاقصر وتر فلاقى القطر المار بالحد المشترك بعد اخراجهما كانت نسبة ما يقع بين طرف كل قوس وبين القطر احدهما الى الاخر كنسبة \PrAr{49}جيبى القوسين النظير الى النظير فليكن قوسا \Over{اب} \Over{اج} المختلفين المتشاركين فى حد \Over{ا} المنطبق احديهما على الاخرى فى دآئرة \Over{ابج} والفضل بينهما \Over{بج} وليخرج وتر \Over{بج} وقطر \Over{اد} الى ان يتلاقيا على \Over{ه} اقول نسبة \Over{به} الى \Over{جه} كنسبة جيب قوس \Over{اب} الى جيب قوس \Over{اج}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{48}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{298}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{48}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{298}}}\hfil}\vskip 2pt}}
\Row{\PrEn{49}Proof: Draw the perpendiculars \Pt{BZ} and \Pt{GH} to diameter \Pt{AD}. They are the sines of arcs \Pt{AB} and \Pt{AG}. Triangles \Pt{EHG} and \Pt{EZB} are similar because they share the angle at \Pt{E} and their right angles at \Pt{Z} and \Pt{H} are equal. So the ratio of \Pt{BE} to \Pt{GE} is the ratio of \Pt{BZ} to \Pt{HG}, the two sines, and that is what we wanted.}{\PrAr{49}برهانه يخرج عمودى \Over{بز} \Over{جح} على قطر \Over{اد} فيكونان جيبى قوسى \Over{اب} \Over{اج} ويكون مثلثا \Over{هحج} \Over{هزب} متشابهين لاشتراك زاوية \Over{ه} وتساوى قائمتى \Over{ز} \Over{ح} فاذن نسبة \Over{به} الى \Over{جه} كنسبة \Over{بز} الى \Over{حج} الجيبين وذلك ما اردناه}
\Row{This is what holds if the chord and the diameter meet on the \Pt{A} side, as in this drawing. But if the chord of the difference is parallel to the diameter, the sines of the arcs, that is, the perpendiculars \Pt{BZ} and \Pt{GH}, are equal. For they are parallel and lie between two parallel lines, and opposite sides of parallelograms are equal. Since the sines are equal, each arc is equal to the other's complement to the half circle, so the two arcs count as equal. The corresponding case in the first figure is when the sum of the two adjoining arcs is half the circle. The chord of their sum is then also a diameter and cuts the first diameter at the center, and each arc is the other's complement to the half circle.}{وهذا الحكم ان كانت الملاقاة بين الوتر والقطر فى جهة \Over{ا} على هذه الصورة اما اذا كان وتر الفضل موازيا للقطر كان جيبا القوسين اعنى عمودى \Over{بز} \Over{جح} متساويين لتوازيهما ووقوعهما بين خطين متوازيين وكون الاضلاع المتقابلة من السطوح المتوازية الاضلاع متساويا ولتساوى الجيبين تكون كل واحدة من القوسين مساويا لتمام الاخرى من نصف الدور فيكونان فى حكم المتساويين ونظيره هذه الصورة من الشكل الاول ان يكون مجموع القوسين المتصلين نصف الدور فان وتر المجموع حينئذ يكون ايضا قطرا وتقاطع القطر الاول عند المركز ويكون كل قوس تمام الاخرى من نصف الدور}
\Row{The only reason we required the arcs to be unequal in the claim is that, if they were equal, in the first figure their sines would lie on the chord, and in the second one sine would coincide with the other. The claim would have no content and would need no proof.}{وانما اشرطنا فى الدعوى اختلاف القوسين لانهما اذا تساويا فى الشكل الاول انطبق جيباهما على الوتر وفى الشكل الثانى انطبق الجيب على الجيب ولم تكن الدعوى \PrAr{50}محصلا ولا محتاجا الى البيان}
\Row{The two figures can be covered by a single claim and proof, as follows. The two unequal arcs \Pt{AB} and \Pt{AG} of circle \Pt{ABG} share one end, namely \Pt{A}, and have different other ends, namely \Pt{B} and \Pt{G}. Chord \Pt{BG} meets diameter \Pt{AD} at point \Pt{E}. I say that the ratio of \Pt{BE} to \Pt{EG} is the ratio of the sine of arc \Pt{AB} to the sine of \Sl{}arc \Pt{AG}\Sr{}.}{ويمكن ان يقرر الشكلان بدعوى وبرهان واحد بان يقال قوسا \Over{اب} \Over{اج} المختلفتان من دآئرة \Over{ابج} اشتركتا فى احد حديهما وهو \Over{ا} واختلف حداهما الاخر وهما \Over{بج} وقد التقى وتر \Over{بج} قطر \Over{اد} على نقطة \Over{ه} فاقول نسبة \Over{به} الى \Over{هج} كنسبة جيب قوس \Over{اب} الى جيب \Sr{}قوس \Over{اج}\Sl{}}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{49}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{300}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{49}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{300}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{301}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{301}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{302}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{302}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{49}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{300}}}\hfil \vtop{\kern0pt\hbox{\LatFig{301}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{302}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{50}Proof: Draw perpendiculars \Pt{BZ} and \Pt{GH} to diameter \Pt{AD}. They are the two sines. The resulting triangles \Pt{BZE} and \Pt{EGH} are similar because their angles at \Pt{E} are equal and their angles at \Pt{Z} and \Pt{H} are right. So the ratio of \Pt{BE} to \Pt{EG} is the ratio of \Pt{BZ} to \Pt{GH}, and that is what we wanted.}{\PrAr{50}برهانه يخرج عمودى \Over{بز} \Over{جح} على قطر \Over{اد} فهما الجيبان ويحدث مثلثا \Over{بزه} \Over{هجح} متشابهين لتساوى زاوية \Over{ه} فيهما وكون زاويتى \Over{ز} \Over{ح} قائمتين فاذن نسبة \Over{به} الى \Over{هج} كنسبة \Over{بز} الى \Over{جح} وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{304}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{304}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{305}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{305}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{304}}}\hfil \vtop{\kern0pt\hbox{\LatFig{305}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Clearly, the only difference between the two is one of separation and composition. Now, we do not have to restrict the claim to arcs each smaller than a semicircle. The claim holds without that restriction if the arcs have sines. But if one or both of the arcs have no sine, being a half circle or a full circle, there can be no claim on this basis. There are two reasons for the restriction. First, no other form is needed, since the arcs that occur in the cutting figure are always less than a half circle. Second, the proof varies in the remaining forms.}{وظاهر ان التفاوت بينهما هو التفاوت الراجع الى التفصيل والتركيب واعلم ان تقييد الدعوى بكون كل واحدة من القوسين اصغر من نصف دائرة ليس بواجب فان الدعوى مطلقة صحيحة اذا كان للقوسين جيب اما اذا لم يكن لهما او لاحدهما جيب بان تكون نصف دور او دورا تاما فلا يمكن ان يكون هناك دعوى من هذا الوجه وانما قيدوها به لشيئين احدهما عدم الاحتياج الى غير تلك الصورة فان القسى الواقعة فى القطاع تكون ابدا اصغر من نصف الدور والثانى ان فى بيان سآئر الصور يقع اختلاف}
\Row{The two arcs are either both less than a half circle, both half circles, both greater than a half circle, or one is less than a half circle and the other is a half circle, one is less and the other greater, or one is a half circle and the other is greater. These are six cases. We have already dealt with the first. The claim cannot arise in the second. The third reduces to the first: if in the figures already given we take the first arc to be arc \Pt{ADG} and the last to be arc \Pt{ADB}, the figure and the proof are as before. The fourth is like the second, and so is the sixth.}{وذلك ان هذين القوسين اما ان يكونا اصغر من نصف الدور او يكونا نصفى الدور او يكونا اعظم من نصف الدور او يكون احديهما اصغر والاخرى نصف الدور او يكون احديهما اصغر والاخرى اعظم او يكون احديهما نصف الدور والاخرى اعظم وهذه ستة اقسام اما الاول فقد مر بيانه واما الثانى فلا يمكن وقوع هذه الدعوى فيه واما الثالث فراجع الى القسم الاول لانا اذا فرضنا فى الصور المذكورة القوس الاولى قوس \Over{ادج} والقوس الاخيرة قوس \Over{ادب} كان الشكل والبيان ما تقدم ذكره واما الرابع فحكمه حكم الثانى فكذلك السادس}
\Row{In the fifth case, the figures for separation and composition trade places. In separation, if one arc is \Pt{AB} and the other \Pt{ADG}, the ends \Pt{B} and \Pt{G} necessarily lie on the same side of the diameter. The chord can meet the diameter only outside the circle, so the figure becomes like the one for composition. In composition, if one arc is \Pt{AB} and the other \Pt{ADG}, the ends lie on opposite sides of the diameter and the chord meets the diameter inside the circle. The figure then becomes like the one for separation. That is all there is to say about it.}{واما الخامس فيصير فيه شكلا التفصيل والتركيب متبادلين فان فى التفصيل اذا كان احد القوسين \Over{اب} والاخرى \PrAr{51}\Over{ادج} وقع حدا \Over{ب} و \Over{ج} لا محالة فى احد جانبى القطر ولا يمكن ان يلاقى الوتر القطر الا خارج الدائرة وصار الشكل كشكل التركيب واما فى التركيب اذا كان احديهما \Over{اب} والاخرى \Over{ادج} وقع الحدان فى جانبى القطر ولاقى الوتر القطر فى الداخل وصار الشكل كشكل التفصيل وهذا تمام الكلام فيه}
\HeadC{1}{ch3.2}{Chapter Two: How to find the sides and angles of triangles from one another}{Chapter Two}{How to find the sides and angles of triangles from one another}{الفصل الثانى}{فى معرفة اضلاع المثلثات وزوايا بعضها من بعض}
\Row{Every side of a straight-sided triangle inscribed in a circle is the chord of an arc intercepted by one of the angles of the triangle. That is why they call the side the chord of that angle: they mean the chord of the arc of the angle. Since the angles are in the same ratios as the arcs they intercept, they use the arcs in place of the angles when giving their measures. For each arc they measure, they call it the measure of the angle that intercepts it. The whole circumference gives the measure of the three angles of any triangle inscribed in that circle.}{كل ضلع من مثلث مستقيم الاضلاع تحيط به دائرة يكون وتر القوس يقع زاوية من زوايا المثلث على تلك القوس ولذلك يعبرون عن ذلك الضلع بانها وتر تلك الزاوية والمراد وتر قوس تلك الزاوية ولكون الزوايا فى التناسب كالقسى التى تقع عليها تلك الزوايا اقاموا القسى فى المقادير مقام الزوايا فيقولون لكل قوس مقدرة انها مقدار الزاوية التى تقع عليها ومحيط الدآئرة كله يكون مقدار ثلث زوايا من كل مثلث تحيط به تلك الدآئرة}
\Row{Most astronomers divided each circumference into three hundred and sixty parts and its diameter into one hundred and twenty parts. The exception was Abū al-Rayḥān al-Bīrūnī, a master of this craft, who divided the diameter into two parts, or one hundred and twenty minutes, to match the others' division in number. They made these parts their standard of measurement and used them to show how to find arcs, chords, and sines from one another on geometrical principles, as explained at the beginning of the \emph{Almagest} and in other books.}{والجمهور من المنجمين قسموا كل محيط بثلثمائة وستين جزؤاً والقطر بمائة وعشرين جزؤاً ما خلا ابا الريحان البيرونى المبرّز فى هذه الصناعة فانه قسم القطر لجزؤين هما مائة وعشرون دقيقه موافقة بالعدد لقسمة غيره وجعلوا تلك الاجزآء معيار التقدير وبينوا بذلك طرق معرفة القسى والاوتار والجيوب بعضها من بعض بحسب الاصول الهندسية كما ذكر فى صدر المجسطى وغيره من الكتب}
\Row{With those preliminaries in place, here is what we have to say. In astronomical work, and in the figures we set out to explain, we often need to find the measures of the sides and angles of straight-sided triangles from one another. Some of them have to be known before the others can be found from them. There are rules for this based either on the chords of arcs or on their sines. We will begin with the rules based on chords, and with the right triangle.}{وبعد تقديم هذه المقدمات نقول كثيرا ما يقع فى الاعمال النجومية وفى الاشكال التى يقصد بيانها الاحتياج الى تعرف مقادير اضلاع المثلثات المستقيمة الخطوط وزواياها بعضها من بعض ولا بد فى ذلك من كون البعض معلوما حتى يمكن تعرف البعض الاخر منه ولذلك قوانين مبنية اما على اوتار القسى او على جيوبها ولنبدأ بما يكون مبنيا على الاوتار وبالمثلث القآئم الزاوية}
\Row{\PrEn{52}If only one side of the triangle is known, nothing else can be found from it. So what is known must be either an angle other than the right angle, two sides, or a side and an angle other than the right angle. This gives three problems. In the first, an angle other than the right angle is known. From it we find the remaining angle, since it is the complement of the known angle to the half circle.}{\PrAr{52}فنقول ان كان المعلوم منه ضلعا واحدا فقط لم يمكن ان يعرف منه غيره فاذن يجب ان يكون المعلوم اما زاوية غير القائمة واما ضلعين واما ضلع وزاوية غير القائمة وهذه ثلث مسآئل الاولى ان يكون المعلوم زاوية غير القائمة ومنها تصير الباقية معلومة لانها تكون تمام المعلومة من نصف الدور}
\Row{The right angle, too, measures a half circle. This tells us the form of the triangle: its angles and their ratios to one another are known, and so are the ratios of its sides. For the chords, which are the sides, can be found from the known angles, with the whole diameter taken to be one hundred and twenty. The actual lengths of the sides are not determined.}{واما القائمة فمقدارها نصف الدور ايضا ويصير من ذلك المثلث معلوم الصورة اى معلوم الزوايا ونسبة بعضها الى بعض يعنى ونسبة بعض اضلاعه اذ تصير الاوتار التى هى الاضلاع من الزوايا المعلومة تمام القطر مائة وعشرون ولا تصير مقادير اضلاعها معلومة}
\Row{In the second problem, two sides are known. Find the third by taking the square root of the sum of their squares if the third side subtends the right angle, or the square root of the difference between their squares if it does not. Once the sides are known, the angles can be found from them. Let \Pt{ABG} be the triangle and draw a circle around it. The ratio of \Pt{AG}, the side that subtends the right angle, to \Pt{AB} in the given units is the ratio of one hundred and twenty, the whole diameter, to \Pt{AB} in the units in which the diameter is one hundred and twenty. Once we have \Pt{AB} in those units, we can find arc \Pt{AB} from it. This is the measure of angle \Pt{AGB}. What remains after subtracting it from a half circle is the measure of angle \Pt{BAG}.}{الثانية ان يكون المعلوم منه ضلعين ويعرف منهما الضلع الثالث بان يؤخذ جذر مجموع مربعيهما ان كان الثالث وتر القائمة او جذر فضل مربع احدهما على الاخر ان لم يكن واذا عرفت الاضلاع عرفت الزوايا منها وليكن المثلث \Over{ابج} وليحيط به دائرة فنسبة \Over{اج} وتر القائمة الى \Over{اب} بالمقدار المعلوم كنسبة مائة وعشرين جميع القطر الى \Over{اب} بالمقدار الذى به القطر مائة وعشرين واذا عرفت \Over{اب} بذلك المقدار عرفنا منه قوس \Over{اب} وهى مقدار زاوية \Over{اجب} ويكون ما بقى بعد نقصانها من نصف الدور مقدار زاوية \Over{باج}}
\Row{In the third problem, a side and an angle are known. From that angle we find the remaining angle, and we have the chords of the angles, that is, the sides of the triangle, in the units in which the side that subtends the right angle, namely the diameter, is one hundred and twenty. The ratio of the known side to another side is the ratio of \Sl{}the chord of the angle that the known side subtends to\Sr{} the chord of the angle that the other side subtends, in the units in which the side that subtends the right angle is one hundred and twenty. That gives us the other side, and we find the third side in the same way.}{الثالثة ان يكون المعلوم ضلعا وزاوية ومن الزاوية تصير الزاوية الباقية معلومة وتكون اوتار الزوايا اعنى اضلاع المثلث بالمقدار الذى يكون به وتر القائمة اعنى القطر مائة وعشرين وتكون نسبة الضلع المعلوم الى ضلع اخر كنسبة \Sr{}وتر الزاوية التى يوترها الضلع المعلوم الى\Sl{} وتر الزاوية التى يوترها الضلع الاخر بالمقدار الذى يكون به وتر القائمة مائة وعشرين فبذلك يصير الضلع الاخر معلوماً وكذلك فى الضلع الثالث}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{314}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{314}}}\hfil}\vskip 2pt}}
\Row{For the other triangles, if only one side, two sides, or one angle is known, nothing else about the triangle can be found. So what is known must be either two angles, two angles and a side, an angle and two sides, or three sides. This gives four problems. In the first, two angles are known. We find the remaining angle as the complement of their sum to the full circle. The chords can then be found from the angles in the units in which the diameter is one hundred and twenty. The form of the triangle is now known, but the lengths of its sides cannot be found from this.}{واما فى سائر المثلثات فان كان المعلوم ضلعا واحدا او ضلعين او زاوية واحدة فقط لم يصر شئ غير ذلك منها معلوما فاذن يجب ان يكون المعلوم اما \PrAr{53}زاويتين او زاويتين وضلعا او زاوية وضلعين او ثلثة اضلاع وهذه اربعة مسائل الاولى ان يكون المعلوم زاويتين ويعرف منه الزاوية الباقية لانها يكون تمام مجموعهما من الدور وتصير الاوتار من الزوايا معلومة بالمقدار الذى به القطر مائة وعشرون وحينئذ يصير المثلث معلوم الصورة ولا يعرف منه مقادير الاضلاع}
\Row{In the second problem, two angles and a side are known. The remaining angle is then known, as are the three chords. The ratio of the chord of the angle subtended by the known side to the chord of another angle, in the units in which the diameter is one hundred and twenty, is the ratio of the known side to the side that subtends the other angle. That side is now known, and the remaining side is found in the same way.}{الثانية ان يكون المعلوم زاويتين وضلعاً وتصير الزاوية الباقية معلومة وتصير الاوتار الثلثة معلومة وتكون نسبة وتر الزاوية التى يوترها الضلع المعلوم الى وتر زاوية اخرى بالمقدار الذى به القطر مائة وعشرون كنسبة الضلع المعلوم الى الضلع الذى يوتر الزاوية الاخرى ويصير ذلك الضلع معلوما وبمثله يصير الضلع الباقى معلوما}
\Row{In the third problem, an angle and two sides are known. If one of the sides subtends the known angle, the ratio of the side that subtends the known angle to the other side is the ratio of the chord of the known angle to the chord of the other angle, in the units in which the diameter is one hundred and twenty. This gives us the chord of the other angle, then its arc,\EnNote{The chord belongs to two arcs that together make a circle, so two triangles can have the same two sides and the same angle opposite one of them. The same holds for the second mood of the other triangles in Chapter Seven of Book Five.} then the remaining angle. From that we find the remaining side.}{الثالثة ان يكون المعلوم زاوية وضلعين فان كانت الزاوية موترة باحدهما كانت نسبة الضلع الذى يوتر الزاوية المعلومة الى الضلع الاخر كنسبة وتر الزاوية المعلومة الى وتر الزاوية الاخرى بالمقدار الذى به القطر مائة وعشرون فيصير وتر الزاوية الاخرى ثم قوسها\ArNote{الوتر الواحد لقوسين مجموعهما دائرة تامة، فقد يشترك مثلثان في ضلعين وفي زاوية يقابلها أحدهما. وكذلك الضرب الثاني من سائر المثلثات في الفصل السابع من المقالة الخامسة.} ثم الزاوية الباقية معلومة ومنها يصير الضلع الباقى معلوما}
\Row{If the angle lies between the two sides, like angle \Pt{A} between sides \Pt{AB} and \Pt{AG}, draw from \Pt{B} to \Pt{AG} the perpendicular \Pt{BD}. This gives us the right triangle \Pt{ADB}. In it we find from angle \Pt{A} and side \Pt{AB} the sides \Pt{BD} and \Pt{AD}. This leaves \Pt{DG} known, and from \Pt{BD} and \Pt{DG} we find side \Pt{BG} and angle \Pt{G}, as before.}{وان كانت الزاوية متحللة بين الضلعين كزاوية \Over{ا} بين ضلعى \Over{اب} \Over{اج} اخرجنا من \Over{ب} على \Over{اج} عمود \Over{بد} فيحدث مثلث \Over{ادب} القائم الزاوية وعرفنا فيه من زاوية \Over{ا} وضلع \Over{اب} ضلعى \Over{بد} \Over{اد} ويبقى \Over{دج} معلوما ويعرف من \Over{بد} \Over{دج} ضلع \Over{بج} وزاوية \Over{ج} كمامر}
\Row{In the fourth problem, all three sides of the triangle are known. Let \Pt{ABG} be the triangle. First find its perpendicular by the usual method of calculation. Take, for example, the difference between the sum of the squares of \Pt{BA} and \Pt{BG} and the square of \Pt{AG}, and divide it by twice \Pt{BG}. The quotient is the distance from angle \Pt{B} to the foot of the perpendicular drawn from \Pt{A} to \Pt{BG}. Take the square root of the excess of the square of \Pt{AB} over its square. That is the perpendicular. The perpendicular, sides \Pt{AB} and \Pt{AG}, and the distances from its foot to the angles \Pt{B} and \Pt{G} form two right triangles. We can find their angles and from them the angles of triangle \Pt{ABG}.}{الرابعة ان يكون المعلوم اضلاع المثلث الثلثة وليكن المثلث \Over{ابج} فيستخرج اولا عموده على عادة الحساب بان يؤخذ الفضل بين مربعى \Over{با} \PrAr{54}\Over{بج} مثلا وبين مربع \Over{اج} ويقسم على ضعف \Over{بج} فما خرج فهو ما بين زاوية \Over{ب} وموقع العمود الخارج من \Over{ا} على \Over{بج} لناخذ جذر فضل مربع \Over{اب} على مربعه فهو العمود ويحدث من العمود ومن ضلعى \Over{اب} \Over{اج} ومما يكون بين موقع العمود وبين زاويتى \Over{بج} مثلثان قائما الزوايا فسيعرف زواياهما ويعرف منها زوايا مثلث \Over{ابج}}
\Row{That is the method using arcs and chords. For the method using arcs and sines, let us first give a lemma. The ratio of any side of a triangle to another is the ratio of the sine of the angle subtended by the first side to the sine of the angle subtended by the second. Let \Pt{ABG} be the triangle. We say that the ratio of side \Pt{AB} to side \Pt{AG} is the ratio of \Sl{}the sine of\Sr{} angle \Pt{AGB} to \Sl{}the sine of\Sr{} angle \Pt{ABG}.}{فهذا بطريق القسى والاوتار اما بطريق القسى والجيوب فلنقدم لها مقدمة وهى ان نقول نسبة كل ضلع من مثلث الى ضلع اخر منه كنسبة جيب الزاوية التى يوترها الضلع الاول الى جيب الزاوية التى يوترها الضلع الثانى فليكن المثلث \Over{ابج} نقول فنسبة ضلع \Over{اب} الى ضلع \Over{اج} منه كنسبة \Sr{}جيب\Sl{} زاوية \Over{اجب} الى \Sr{}جيب\Sl{} زاوية \Over{ابج}}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{53}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{319}}}\hfil \vtop{\kern0pt\hbox{\LatFig{320}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{53}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{320}}}\hfil \vtop{\kern0pt\hbox{\ArFig{319}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{321}}}\hfil \vtop{\kern0pt\hbox{\LatFig{322}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{322}}}\hfil \vtop{\kern0pt\hbox{\ArFig{321}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{53}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{319}}}\hfil \vtop{\kern0pt\hbox{\LatFig{320}}}\hfil \vtop{\kern0pt\hbox{\LatFig{321}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{322}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{54}Proof: Extend \Pt{GB} until \Pt{GD} is sixty. With center \Pt{G} and radius \Pt{GD}, draw arc \Pt{DE}. Extend \Pt{GA} to meet it at \Pt{E}, and draw from \Pt{E} the perpendicular \Pt{EZ} to \Pt{GD}. This is the sine of angle \Pt{AGB}. Next extend \Pt{BG} until \Pt{BH} is sixty. With center \Pt{B} and radius \Pt{BH}, draw arc \Pt{TH}. Extend \Pt{BA} to meet it at \Pt{T}, and draw from \Pt{T} the perpendicular \Pt{TK} to \Pt{BH}. This is the sine of angle \Pt{ABG}.}{\PrAr{54}برهانه يخرج \Over{جب} الى ان يصير \Over{جد} ستين وترسم على مركز \Over{ج} وببعد \Over{جد} قوس \Over{ده} ويخرج \Over{جا} الى ان تلقاها على \Over{ه} ويخرج من \Over{ه} عمود \Over{هز} على \Over{جد} فهو جيب زاوية \Over{اجب} وايضا يخرج \Over{بج} الى ان يصير \Over{بح} ستين وترسم على مركز \Over{ب} وببعد \Over{بح} قوس \Over{طح} ويخرج \Over{با} الى ان تلقاها على \Over{ط} ويخرج من \Over{ط} عمود \Over{طك} على \Over{بح} فهو جيب زاوية \Over{ابج}}
\Row{From \Pt{A} to the base \Pt{BG}, draw perpendicular \Pt{AL}. Since triangles \Pt{ABL} and \Pt{TBK} are similar, the ratio of \Pt{AB} to \Pt{AL} is the ratio of \Pt{TB}, the radius, to \Pt{TK}. Since triangles \Pt{ALG} and \Pt{EZG} are similar, the ratio of \Pt{AL} to \Pt{AG} is the ratio of \Pt{EZ} to \Pt{EG}, the radius, or, just as well, to \Pt{TB}. So by disturbed equality, the ratio of \Pt{AB} to \Pt{AG} is the ratio of \Pt{EZ}, the sine of angle \Pt{AGB}, to \Pt{TK}, the sine of angle \Pt{ABG}, and that is what we wanted.}{ويخرج من \Over{ا} على قاعدة \Over{بج} عمود \Over{ال} فلتشابه مثلثى \Over{ابل} \Over{طبك} تكون نسبة \Over{اب} الى \Over{ال} كنسبة \Over{طب} نصف القطر الى \Over{طك} ولتشابه مثلثى \Over{الج} \Over{هزج} تكون نسبة \Over{ال} الى \Over{اج} كنسبة \Over{هز} الى \Over{هج} نصف القطر بل الى \Over{طب} فبالمساواة المضطربة نسبة \Over{اب} الى \Over{اج} كنسبة \Over{هز} جيب زاوية \Over{اجب} الى \Over{طك} جيب زاوية \Over{ابج} وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.984}{\LatFig{324}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.984}{\ArFig{324}}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{325}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{325}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{324}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{325}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Here is another way. Draw perpendicular \Pt{AD} to side \Pt{BG}, and extend \Pt{AB} and \Pt{AG} to points \Pt{E} and \Pt{Z} so that each measures sixty, the radius. Draw arc \Pt{ZEH} and extend perpendicular \Pt{AD} to \Pt{H}. Draw perpendiculars \Pt{ET} and \Pt{ZK} to line \Pt{AH}.}{وبوجه اخر يخرج عمود \Over{اد} على ضلع \Over{بج} ويخرج \Over{اب} \Over{اج} الى ان يصيرا عند نقطتى \Over{هز} ستين ستين اعنى بقدر نصف القطر وترسم قوس \Over{زهح} ويخرج عمود \Over{اد} الى \Over{ح} ويخرج عمودى \Over{هط} \Over{زك} على خط \Over{اح}}
\Row{Now in triangle \Pt{ABD}, since angle \Pt{D} is right, angle \Pt{B} is the complement of angle \Pt{A} to a right angle. Perpendicular \Pt{ET} is the sine of angle \Pt{A}. \Sl{}And\Sr{} since the sine of the complement of arc \Pt{EH} to the quarter circle, that is, of the complement of angle \Pt{A} to a right angle, \Sl{}is line \Pt{TA}\Sr{}, line \Pt{TA} is the sine of angle \Pt{B}. Likewise, in triangle \Pt{ADG}, angle \Pt{G} is the complement of angle \Pt{A} to a right angle, perpendicular \Pt{KZ} is the sine of angle \Pt{A}, and line \Pt{KA} is the sine of angle \Pt{G}.}{ونقول لما كانت فى مثلث \Over{ابد} زاوية \Over{د} قائمة كانت زاوية \Over{ب} تمام زاوية \Over{ا} من \PrAr{55}قائمة وعمود \Over{هط} جيب زاوية \Over{ا} \Sr{}و\Sl{}لان جيب تمام \Over{هح} من الربع اعنى تمام \Over{ا} من قائمة \Sr{}هو خط \Over{طا}\Sl{} فخط \Over{طا} جيب زاوية \Over{ب} وايضا فى مثلث \Over{ادج} تكون زاوية \Over{ج} تمام زاوية \Over{ا} من قائمة وعمود \Over{كز} جيب زاوية \Over{ا} وخط \Over{كا} جيب زاوية \Over{ج}}
\Row{Here too, since triangles \Pt{ABD} and \Pt{AET} are similar, the ratio of \Pt{AB} to \Pt{AD} is the ratio of \Pt{AE}, the radius, to \Pt{AT}. And since triangles \Pt{ADG} and \Pt{AKZ} are similar, the ratio of \Pt{AD} to \Pt{AG} is the ratio of \Pt{AK} to \Pt{AZ}, the radius, or to \Pt{AE}. So by disturbed equality, the ratio of side \Pt{AB} to \Pt{AG} is the ratio of \Pt{KA}, the sine of angle \Pt{G}, to \Pt{AT}, the sine of angle \Pt{B}, and that is what we wanted.}{ولتشابه مثلثى \Over{ابد} \Over{اهط} تكون نسبة \Over{اب} الى \Over{اد} كنسبة \Over{اه} نصف القطر الى \Over{اط} ايضاً ولتشابه مثلثى \Over{ادج} \Over{اكز} تكون نسبة \Over{اد} الى \Over{اج} كنسبة \Over{اك} الى \Over{از} نصف القطر بل \Over{اه} فبالمساواة المضطربة نسبة ضلع \Over{اب} الى \Over{اج} كنسبة \Over{كا} الذى هو جيب زاوية \Over{ج} الى \Over{اط} الذى هو جيب زاوية \Over{ب} وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{327}}}\hfil \vtop{\kern0pt\hbox{\LatFig{328}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{328}}}\hfil \vtop{\kern0pt\hbox{\ArFig{327}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{327}}}\hfil \vtop{\kern0pt\hbox{\LatFig{328}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Now that we have given this lemma, consider what follows. Inscribed angles are half the central angles when they stand on the same arc. So half the measure of an inscribed angle is the measure of a central angle equal to it. That is why a right angle at the center measures a quarter circle. For it is the ratios of their arcs that give the ratios of the angles. Just as the central angle is twice the inscribed angle when their arcs are equal, the arc of the inscribed angle is twice the arc of the central angle when the angles are equal. So the arc of half the inscribed angle, which is what I mean by its measure, is the same as the arc of the equal central angle. The measure of all the angles of a triangle is a half circle, and the sines are half the chords. When we use sines instead of chords to measure angles, we take the angles as central angles.}{وبعد تقديم هذه المقدمة نقول لما كانت الزوايا المحيطية انصاف الزوايا المركزية اذا كانتا على قوس واحدة وكان نصف المحيطية مقدار المركزية المساوية لها ولذلك يكون مقدار القائمة الكائنة على المركز ربع الدور لان الزوايا انما تتناسب بتناسب القسى فكما كانت المركزية ضعف المحيطية عند تساوى قوسهما تكون قوس المحيطية ضعف قوس المركزية عند تساويهما فلذلك يكون قوس نصف المحيطية اعنى مقدارها كقوس المركزية المساوية لها ومقدار جميع زوايا المثلث نصف الدور والجيوب انصاف الاوتار واذا استعملنا الجيوب فى مقادير الزوايا بدل الاوتار تكون الزوايا مركزيات}
\Row{Now when we work out the sides of a right triangle by sines, the ratio of the side that subtends the right angle to another side is the ratio of the radius to the sine of the angle that the other side subtends. Suppose, then, that two sides of the triangle are known. The third is found as before, and the angles can then be found by the rule just given: from the sine we find the angle. If one side and one angle are known, we find the angles. The ratio of the sine of the angle subtended by the known side to the sine of another angle is the ratio of the known side to the side that subtends the other angle. That gives us the lengths of the sides.}{فاذا كان مثلث قائم الزاوية وعرفنا اضلاعه بطريق الجيوب كانت نسبة وتر القائمة الى ضلع آخر كنسبة نصف القطر الى جيب الزاوية التى يوترها ذلك الضلع الاخر اما ان كان المعلوم من المثلث ضلعان فيعلم الثالث كما تقدم ثم ستعلم الزوايا بما ذكر ههنا ومن الجيب تصير الزاوية معلومة وان كان المعلوم منه ضلعا وزاوية عرفنا الزوايا وكانت نسبة جيب الزاوية \PrAr{56}التى يوترها الضلع المعلوم الى جيب زاوية اخرى كنسبة الضلع المعلوم الى الذى هو وتر الزاوية الاخرى فتصير الاضلاع معلومة}
\Row{For the other triangles, if two angles and a side are known, the remaining two sides are found in the way we described for right triangles. If two sides and an angle are known and the angle does not lie between them, the ratio of the side that subtends the known angle to the other side is the ratio of the sine of the known angle to the sine of the angle subtended by the other side. Once the angles are known, we find the remaining side. If the angle lies between the two sides, the rule is as before. If all three sides are known, find the perpendicular in the same way as before, then find the angles as in a right triangle. Let us end our discussion of triangles here.}{واما فى سائر المثلثات فان كان المعلوم زاويتين وضلعا عرف الضلعان الباقيان بما ذكرناه فى القائم الزاوية وان كان ضلعين وزاوية فان لم تكن الزاوية بينهما كانت نسبة الضلع الذى يوتر الزاوية المعلومة الى الضلع الاخر كنسبة جيب الزاوية المعلومة الى جيب الزاوية التى يوترها الضلع الاخر واذا عرفت الزوايا عرفت الضلع الباقى وان كانت الزاوية متحللة كان حكمها كمامر وان كان المعلوم هو الاضلاع الثلثة استخرج العمود بمثل ما مر ثم تعرف الزوايا بمثل ما تعرف به فى القائم ولنختم الكلام فى المثلثات ههنا}
\HeadC{1}{ch3.3}{Chapter Three: Some rules without which we cannot make full use of the cutting figure}{Chapter Three}{Some rules without which we cannot make full use of the cutting figure}{الفصل الثالث}{فى بعض القوانين التى لا تتم فائدة الشكل القطاع الا بمعرفتها}
\Row{If two unequal arcs of a circle are joined at a point, their sum is known and together they are less than half the circumference, and the ratio of the sine of one to the sine of the other is known, then each arc is determined. In circle \Pt{ABG}, let \Pt{AB} and \Pt{AG} be the two arcs joined at \Pt{A}. Let their sum \Pt{BAG} be known and less than a semicircle, and let the ratio of the sine of arc \Pt{AB} to the sine of arc \Pt{AG} be known. I say that each of the arcs \Pt{AB} and \Pt{AG} is determined.}{اذا اتصلت قوسان مختلفتان من دائرة على نقطة مجموعهما معلوم وكانتا معا اقل من نصف محيطها وكانت نسبة جيب احديهما الى جيب الاخرى معلومة كان كل واحدة منهما معلومة فليكونا فى دائرة \Over{ابج} قوسى \Over{اب} \Over{اج} المتصلين على \Over{ا} وليكن مجموع \Over{باج} معلوماً وهو اقل من نصف الدائرة ولتكن نسبة جيب قوس \Over{اب} الى جيب قوس \Over{اج} معلومة اقول فكل واحدة من قوسى \Over{اب} \Over{اج} معلومة}
\Row{Proof: Draw chord \Pt{BG} and diameter \Pt{AD}, which cut each other at \Pt{E}. From the center, point \Pt{Z}, draw perpendicular \Pt{ZH} to \Pt{BG}, and join \Pt{BZ}. Since arc \Pt{BAG} is known, chord \Pt{BG} is known. Since the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AG} is known, the ratio of \Pt{BE} to \Pt{EG} is known. Let it be the ratio of \Pt{TK} to \Pt{KL}. The ratio of \Pt{BG} to \Pt{BE} is then the ratio of \Pt{TL} to \Pt{TK}, so \Pt{BE} and \Pt{EG} are known. Since \Pt{BH}, half of \Pt{BG}, is known, \Pt{EH} is known, and \Pt{ZH}, the sine of the complement of half of arc \Pt{BG}, is known.}{برهانه يخرج وتر \Over{بج} وقطر \Over{اد} فيتقاطعان على \Over{ه} ومن المركز وهو \PrAr{57}نقطة \Over{ز} عمود \Over{زح} على \Over{بج} ويصل \Over{بز} فلكون قوس \Over{باج} معلومة يكون وتر \Over{بج} معلوما ولكون نسبة جيب قوس \Over{با} الى جيب قوس \Over{اج} معلومة تكون نسبة \Over{به} الى \Over{هج} معلومة فليكن كنسبة \Over{طك} الى \Over{كل} ونسبة \Over{بج} الى \Over{به} كنسبة \Over{طل} الى \Over{طك} فـ\Over{به} معلوم و \Over{هج} معلوم وكان \Over{بح} نصف \Over{بج} معلوما فـ\Over{هح} معلوم و \Over{زح} جيب تمام نصف قوس \Over{بج} معلوم}
\Row{In the right triangle \Pt{EZH}, the sides \Pt{EH} and \Pt{HZ} enclosing the right angle are known, so angle \Pt{EZH} is known. Angle \Pt{BZH}, which measures half of arc \Pt{BAG}, is known, so the remaining angle \Pt{BZA} is known. Its measure is arc \Pt{BA}, which is therefore known, and this leaves arc \Pt{AG} known as well. And that is what we wanted.}{وفى مثلث \Over{هزح} القائم الزاوية ضلعا \Over{هح} \Over{حز} المحيطان بالقائمة معلومان فزاوية \Over{هزح} معلومة وزاوية \Over{بزح} التى هى بقدر نصف قوس \Over{باج} معلومة فزاوية \Over{بزا} الباقية معلومة وهى قدر قوس \Over{با} معلومة وتبقى قوس \Over{اج} معلومة ايضاً وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{56}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{335}}}\hfil \vtop{\kern0pt\hbox{\LatFig{336}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{56}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{336}}}\hfil \vtop{\kern0pt\hbox{\ArFig{335}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{56}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{335}}}\hfil \vtop{\kern0pt\hbox{\LatFig{336}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{57}Again, suppose that in a circle one arc lies on top of another unequal to it, that they start at the same point, and that each is less than half the circumference. If the excess of one over the other and the ratio of the sine of one to the sine of the other are known, each arc is determined. In circle \Pt{AGB}, let \Pt{AB} and \Pt{AG} be the arcs starting at \Pt{A}. Let arc \Pt{BG}, the difference between them, be known, and let the ratio of the sine of \Pt{AB} to the sine of \Pt{AG} be known. I say that each of the arcs \Pt{AB} and \Pt{AG} is determined.}{\PrAr{57}وايضاً اذا انطبقت فى دائرة قوس على اخرى غير مساوية لها وكانت مبدأهما نقطة واحدة وكانت كل واحدة منهما اصغر من نصف المحيط وكان فضل احديهما على الاخرى معلومة ونسبة جيب احديهما الى جيب الاخرى معلومة كانت كل واحدة منهما معلومة فليكونا فى دائرة \Over{اجب} قوسى \Over{اب} \Over{اج} اللتين مبداهما \Over{ا} وليكن قوس \Over{بج} الفضل بينهما معلوما ونسبة جيب \Over{اب} الى جيب \Over{اج} معلوم اقول فكل واحدة من قوس \Over{اب} \Over{اج} معلوم}
\Row{Proof: Draw diameter \Pt{AD} and extend it, and extend chord \Pt{BG} until they meet at \Pt{E}. From \Pt{Z}, the center, draw perpendicular \Pt{ZH} to \Pt{BG}, and join \Pt{GZ}. Since \Pt{BG}, the chord of the difference, is known, its half \Pt{HG} is known. Since the ratio of the sine of \Pt{AB} to the sine of \Pt{AG} is known, the ratio of \Pt{BE} to \Pt{GE} is known. Let it be the ratio of \Pt{TL} to \Pt{KL}. The ratio of \Pt{BG} to \Pt{GE} is then the ratio of \Pt{TK} to \Pt{KL}, so \Pt{BE} and \Pt{GE} are known. Since \Pt{HG} is known, \Pt{HE} is known. And \Pt{HZ}, the sine of the complement of half of \Pt{BG}, is known.}{برهانه نصل قطر \Over{اد} ونخرجه ونخرج وتر \Over{بج} الى ان يتلاقيا على \Over{ه} ونخرج من \Over{ز} المركز عمود \Over{زح} على \Over{بج} ونصل \Over{جز} ولكون \Over{بج} وتر الفضل معلوما فنصفه \Over{حج} معلوم ولكون نسبة جيب \Over{اب} الى جيب \Over{اج} معلوماً فنسبة \Over{به} الى \Over{جه} معلومة وليكن كنسبة \Over{طل} الى \Over{كل} ونسبة \Over{بج} الى \Over{جه} كنسبة \Over{طك} الى \Over{كل} فـ\Over{به} معلوم و \Over{جه} معلوم وكان \Over{حج} \PrAr{58}معلوما فـ\Over{حه} معلوم و \Over{حز} جيب تمام نصف \Over{بج} معلوم}
\Row{In the right triangle \Pt{HZE}, the sides \Pt{HZ} and \Pt{HE} are known, so angle \Pt{HZE} is known. Angle \Pt{HZG} is known, since it measures half of arc \Pt{BG}. Thus angle \Pt{GZA} is known. It has the same measure as arc \Pt{AG}, so that arc is known, and arc \Pt{AB} is known. And that is what we wanted.}{ففى مثلث \Over{حزه} القائم الزاوية ضلعا \Over{حز} \Over{حه} معلومان فزاوية \Over{حزه} معلومة وزاوية \Over{حزج} التى هى بقدر نصف قوس \Over{بج} معلوم فزاوية \Over{جزا} معلومة وهى بقدر قوس \Over{اج} فهى معلومة وقوس \Over{اب} معلومة وذلك ما اردناه}
\Row{Clearly, if the sine of \Pt{AB} is greater than the sine of \Pt{AG}, they meet on the \Pt{A} side. If it is smaller, they meet on the \Pt{D} side. If it is equal, the chord is parallel to the diameter.}{فظاهر ان جيب \Over{اب} ان كان اعظم من جيب \Over{اج} كان الالتقآء فى جهة \Over{ا} وان كان اصغر منه كان الالتقآء فى جهة \Over{د} وان كان مساويا له كان الوتر موازيا للقطر}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{57}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{339}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{57}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{339}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.983}{\LatFig{340}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.983}{\ArFig{340}}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{57}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{339}}}\hfil \vtop{\kern0pt\hbox{\LatFig{340}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec17}{Procedure for the first calculation, without the proof}{\PrEn{58}Procedure for the first calculation, without the proof}{\PrAr{58}مؤّامرة العمل الاول مجردة عن البرهان}{}
\Row{Multiply line \Pt{BH}, the sine of half the sum of the arcs, by the antecedent or the consequent of the given ratio, whichever is greater. Divide the product by the sum of the antecedent and the consequent. Double the quotient to get line \Pt{EG}, and subtract from it the sine of half the sum of the arcs. Call what remains the number kept, line \Pt{EH}.}{نضرب خط \Over{بح} جيب نصف مجموع القوسين فى مقدم النسبة المعلومة او فى تاليها ايهما كان اعظم ونقسم الحاصل على مجموع مقدمها وتاليها ونضعف خط \Over{هج} الخارج من القسمة وننقص منه جيب نصف مجموع القوسين فما بقى نسميه المحفوظ خط \Over{هح}}
\Row{Add the square of the number kept to the square of the sine of the complement of half the sum of the arcs to the quarter circle, line \Pt{HZ}. Take the square root. Multiply the number kept by sixty and divide by that root, line \Pt{EZ}. Look up the arc of the quotient in the table of sines. Add that arc, angle \Pt{EZH}, to half the sum of the arcs. The result is the larger arc, arc \Pt{AG}. Subtract the arc from the table from the same half sum. The result is the smaller arc, arc \Pt{BA}, and that is what we wanted.}{ثم نأخذ جذر مجموع مربع المحفوظ ومربع جيب تمام نصف مجموع القوسين خط \Over{حز} من الربع ونضرب المحفوظ فى ستين ونقسمه على ذلك الجذر خط \Over{هز} فما خرج نقوسه فى جدول الجيب ونزيد تلك القوس زاوية \Over{هزح} على نصف مجموع القوسين فما حصل فهو القوس الكبرى قوس \Over{اج} وننقصها منه فما حصل فهو القوس الصغرى قوس \Over{با} وذلك ما اردناه}
\Row{This calculation works only if the sum of the arcs is less than a half circle, and in astronomical work that is the only case that comes up. But if the sum of the arcs, arc \Pt{BDG}, is taken to be greater than a half circle and less than a full circle, with each arc less than a half circle, subtract each of them from a half circle. What remains from the smaller arc, arc \Pt{BA}, is the larger arc, arc \Pt{BD}, and what remains from the larger arc, arc \Pt{AG}, is the smaller arc, arc \Pt{GD}. That gives us what we wanted. If the sum of the two arcs is a half circle or a full circle, the arcs cannot be found in this way.}{وانما يتم هذا العمل اذا كان مجموع القوسين اقل من نصف الدور ولا يقع فى الاعمال النجومية الا كذلك اما ان فرض مجموع القوسين قوس \Over{بدج} اكثر من نصف الدور واقل من الدور وكان كل واحد منهما اقل من نصف الدور نقصنا كل واحدة منهما من نصف الدور فما بقيت من القوس الصغرى قوس \Over{با} كانت هى القوس الكبرى قوس \Over{بد} وما بقيت من الكبرى قوس \Over{اج} كانت هى الصغرى قوس \Over{جد} وحصل المطلوب وان كان مجموع القوسين نصف الدور او الدور كله لم يمكن معرفة القوسين بهذا الوجه}
\HeadD{sec18}{Procedure for the second calculation, without the proof}{Procedure for the second calculation, without the proof}{مؤامرة العمل الثانى مجردة عن البرهان}{}
\Row{Multiply line \Pt{HG}, the sine of \Sl{}half\Sr{} the difference between the arcs, by the antecedent or the consequent of the given ratio, whichever is greater. Divide the product by the difference between the antecedent and the consequent. Double the quotient to get line \Pt{BE}. Subtract from it line \Pt{HG}, the sine of half the difference between the arcs. Call what remains the number kept, line \Pt{HE}.}{يضرب خط \Over{حج} جيب \Sr{}نصف\Sl{} التفاضل بين القوسين فى مقدم النسبة المعلومة او فى تاليها ايهما كان اعظم ويقسم الحاصل على الفضل بين المقدم والتالى \PrAr{59}ويضعف ما خرج من القسمة خط \Over{به} وينقص منه خط \Over{حج} جيب نصف التفاضل بين القوسين منه فما بقى نسميه بالمحفوظ خط \Over{حه}}
\Row{Add the square of the number kept to the square of the sine of the complement of half the difference between the arcs to the quarter circle, line \Pt{HZ}. Take the square root. Multiply the number kept, line \Pt{HE}, by sixty, the radius, and divide by that root, line \Pt{ZE}. Look up the arc of the quotient in the table of sines. This is angle \Pt{HZE}. Add half the difference between the arcs to that result. This gives the larger arc, angle \Pt{BZE}. Subtract the same half difference from the result of the lookup as well. What remains is the smaller arc, arc \Pt{GA}, and that gives us what we wanted.}{ثم نأخذ جذر مجموع مربع المحفوظ ومربع جيب تمام نصف التفاضل بين القوسين خط \Over{حز} من ربع الدور ويضرب المحفوظ خط \Over{حه} فى ستين نصف القطر ونقسمه على ذلك الجذر خط \Over{زه} فما خرج نقوسه فى جدول الجيب زاوية \Over{حزه} ونزيد على ما خرج نصف التفاضل بين القوسين فما بلغ فهى القوس زاوية \Over{بزه} الكبرى وننقصه منه ايضا فما بقى فهى القوس قوس \Over{جا} الصغرى ويحصل المطلوب}
\Row{This calculation works here only if the sine of the larger arc is greater than the sine of the smaller one. But if the sine of the larger arc is smaller and that of the smaller arc is greater, take their complements to the half circle. The complement of the larger, arc \Pt{AB}, is then the smaller arc, and the complement of the smaller, arc \Pt{AG}, is the larger arc. This completes the calculation. If the sines are equal, that is, if the antecedent and consequent of the ratio are equal, none of these calculations is needed. Take half the complement of the difference to the half circle. That is the smaller arc, and its complement to the half circle is the larger one.}{وهذا العمل انما يتم ههنا اذا كان جيب القوس الكبرى اعظم من جيب القوس الصغرى اما ان كان جيب القوس الكبرى اصغر وجيب القوس الصغرى اكبر اخذنا تمامهما من نصف الدور فيكون تمام الكبرى هى القوس قوس \Over{اب} الصغرى وتمام الصغرى هى القوس الكبرى قوس \Over{اج} وتم العمل وان تساوى الجيبان اعنى بكون مقدم النسبة وتاليها متساويين لم نحتج الى هذه الاعمال بل اخذنا نصف تمام التفاضل من نصف الدور فتكون هى القوس الصغرى وتمامها من نصف الدور هى القوس الكبرى}
\HeadD{sec19}{Another method, due to the emir Ab\81\153 Na\9036\143r ibn \82\277Ir\81\001q}{Another method, due to the emir Abū Naṣr ibn {\textquoteleft}Irāq}{وجه اخر للامير ابي نصر بن عراق}{}
\Row{Draw a circle. Take its arcs \Pt{AG} and \Pt{GB} to be twice the two unknown arcs whose sum and ratio of sines are known. Or take arcs \Pt{ABG} and \Pt{BG} to be twice the two arcs whose difference, namely half of arc \Pt{AB}, and whose ratio of sines are known. Draw chords \Pt{AB}, \Pt{BG}, and \Pt{GA}. Chord \Pt{AB}, which is the chord of twice the sum of the arcs or the chord of \Sl{}twice\Sr{} their difference, is known. The two chords \Pt{AG} and \Pt{GB}, which are the chords of twice the two unknown arcs, are unknown.}{ترسم دآئرة وتقدر ان قوس \Over{اج} \Over{جب} منها ضعفا القوسين المجهولتين اللتين مجموعهما ونسبة جيب احديهما الى جيب الاخرى معلومتان او ان قوسى \Over{ابج} \Over{بج} ضعفا القوسين اللتين فضل احديهما على الاخرى فهو نصف قوس \Over{اب} ونسبة جيبيهما معلومتان ونصل اوتار \Over{اب} \Over{بج} \Over{جا} فيكون وتر \Over{اب} الذى هو وتر ضعف مجموع القوسين او وتر \Sr{}ضعف\Sl{} فضل احديهما على الاخرى معلوما ووترا \Over{اج} \Over{جب} اللذان هما وترا ضعف قوسين مجهولين مجهولين}
\Row{Draw from point \Pt{B} to chord \Pt{AG} the perpendicular \Pt{BD}. It must fall in one of five ways: outside the triangle on the \Pt{AE} side, along \Pt{BA}, inside the triangle, along \Pt{BG}, or outside on the \Pt{G} side.}{ويخرج من نقطة \Over{ب} على وتر \Over{اج} عمود \Over{بد} ولا يخلو وقوعه من خمسة اوجه اما ان يقع خارج المثلث من جهة \Over{اه} واما ان ينطبق على \Over{با} واما ان يقع داخل المثلث واما ان ينطبق على \Over{بج} واما ان يقع خارجا من جهة \Over{ج}}
\Row{In all these cases, in the right triangle \Pt{BDG} the sides \Pt{BD} and \Pt{DG} are known on the scale on which \Pt{BG} is sixty. Since the ratio of \Pt{BG} to \Pt{AG} is known, \Pt{AG} is also known on that scale, so \Pt{AD} is known. From \Pt{AD} and \Pt{DB}, the sides enclosing the angle, we find \Pt{AB} on the scale on which \Pt{BG} is sixty, since angle \Pt{BGD}, I mean \Pt{BGA}, is known from arc \Pt{BA}.\EnNote{In the fifth case, where the perpendicular falls outside on the \Pt{G} side, angle \Pt{BGD} is the supplement of \Pt{BGA}. In the fourth case, where it falls along \Pt{BG}, there is no triangle \Pt{BDG}; the procedures below treat that case by itself.} Then \Pt{BG} is known on the scale on which \Pt{AB} is a known chord. Chord \Pt{BG} gives us arc \Pt{BG}, which is what was sought.}{وعلى التقديرات يكون فى مثلث \Over{بدج} القائم الزاوية ضلعا \Over{بد} \Over{دج} بالمقدار الذى به يكون \Over{بج} ستين معلومين ولكون نسبة \Over{بج} الى \Over{اج} معلومة يكون \Over{اج} بذلك المقدار ايضا \PrAr{60}معلوما فيكون \Over{اد} معلوما ومن \Over{اد} \Over{دب} المحيطين بالزاوية يكون \Over{اب} بالمقدار الذى يكون \Over{بج} ستين معلوما لان زاوية \Over{بجد} منه اعنى \Over{بجا} معلومة لكون قوس \Over{با} معلومة\ArNote{في الوجه الخامس، وهو أن يقع العمود خارج المثلث من جهة \Over{ج}، تكون زاوية \Over{بجد} تمام زاوية \Over{بجا} من قائمتين. وفي الوجه الرابع، وهو أن ينطبق العمود على \Over{بج}، لا يحدث مثلث \Over{بدج}، وقد أُفرد هذا الوجه بالذكر في المؤامرتين الآتيتين.} فيصير \Over{بج} بالاعتبار الذى به \Over{اب} وتر معلوم معلومة ويصير من وتر \Over{بج} قوس \Over{بج} معلوما وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{347}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{347}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{348}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{348}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{349}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{349}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{350}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{350}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{351}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{351}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{347}}}\hfil \vtop{\kern0pt\hbox{\LatFig{348}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{349}}}\hfil \vtop{\kern0pt\hbox{\LatFig{350}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{351}}}\hfil}\vskip 2pt}}{}
\fi
\Row{The black lines are not in the original. They were drawn only to show that \Pt{GD} is the sine of the complement of the sum of the two arcs. Take a look.}{الخطوط السود ليست من الاصل وانما رسمت ليتبين ان \Over{جد} جيب تمام مجموع القوسين فلينظر فيه}
\HeadD{sec20}{Procedure for the first calculation by this method}{\PrEn{61}Procedure for the first calculation by this method}{\PrAr{61}مؤامرة العمل الاول لهذا الوجه}{}
\Row{Multiply the consequent of the given ratio (the measure of line \Pt{AG})\EnNote{The words in parentheses here and in the next procedure are notes that name the lines and arcs of the figure. In the Arabic several of them stand a word or two away from what they explain; the English puts them where they belong.} by sixty (the radius, which is \Pt{BG}). Divide by the antecedent (the measure of line \Pt{GB}). Call what comes out (line \Pt{AG} with \Pt{BG} taken as sixty) the scaled consequent.}{يضرب )قدر خط \Over{اج}(\ArNote{ما بين القوسين هنا وفي المؤامرة الآتية حواشٍ تسمّي خطوط الشكل وقسيّه، وبعضها في المطبوع بعيد عن موضعه بكلمة أو كلمتين، وقد وُضع في الترجمة الإنكليزية في موضعه.} تالى النسبة المعلومة فى ستين )نصف القطر وهو \Over{بج}( ونقسمه على المقدم )قدر خط \Over{جب}( فما حصل سميناه )خط \Over{اج} على ان \Over{بج} ستون( حاصل التالى}
\Row{If the sum of the two arcs (half of arc \Pt{AGB}) is less than a quarter circle, as in the fifth case, add the scaled consequent (line \Pt{AG}) to the sine of the complement of the sum of the arcs to the quarter circle (line \Pt{GD}). Call the total the number kept (line \Pt{AD}). If the sum of the two arcs (\Sl{}half of\Sr{} arc \Pt{AGB}) is greater than a quarter circle, as in the first, second, and third cases, take the difference between the scaled consequent and the sine of the complement of the sum of the arcs to the quarter circle (line \Pt{GD}). The result is the number kept (line \Pt{AD}).}{فان كان مجموع القوسين )نصف قوس \Over{اجب}( اصغر من الربع كما فى الوجه الخامس نزيد حاصل التالى )خط \Over{اج}( على )خط \Over{جد}( جيب تمام مجموع القوسين من الربع ويسمى المبلغ بالمحفوظ )خط \Over{اد}( وان كان مجموع القوسين )\Sr{}نصف\Sl{} قوس \Over{اجب}( اكبر من الربع كما فى الوجوه الاول والثانى والثالث ناخذ الفضل بين حاصل التالى وجيب )خط \Over{جد}( تمام مجموع القوسين من الربع فما حصل فهو المحفوظ )خط \Over{اد}(}
\Row{Add the square of the number kept (line \Pt{AD}) to the square of the sine of the sum of the arcs (line \Pt{DB}), and take the square root (line \Pt{BA} with \Pt{BG} taken as sixty). Multiply the sine of the sum of the arcs (line \Pt{DB}) by sixty (\Pt{AB} taken as the radius), and divide the product by that root. Take the quotient (the sine of angle \Pt{A}) and look up its arc in the table of sines.}{ثم نجمع مربع المحفوظ )خط \Over{اد}( ومربع جيب )خط \Over{دب}( مجموع القوسين )خط \Over{با} على ان \Over{بج} ستون( وناخذ جذره ونقسم ما حصل من ضرب جيب )خط \Over{دب}( مجموع القوسين )\Over{اب} على انه نصف القطر( فى ستين عليه فما خرج نقوسه فى جدول الجيب )جيب زاوية \Over{ا}(}
\Row{Now see which is greater. If the scaled consequent has the excess, as in the third case, that arc (half of arc \Pt{BG}) is the one we want, the one corresponding to the antecedent. If the sine of the complement of the sum of the arcs has the excess, as in the first case, that arc (half of arc \Pt{BAG}) is the complement to the half circle of the arc we want. If they are equal, as in the second case, the arc we want, the one corresponding to the antecedent, is a quarter circle.}{وننظر ان كان الفضل لحاصل التالى كما فى الوجه الثالث كان )نصف قوس \Over{بج}( تلك القوس هى المطلوبة وهى التى كانت نظيرة للمقدم وان كان الفضل لجيب تمام مجموع القوسين كما فى الوجه الاول كانت تلك القوس )نصف قوس \Over{باج}( تمام القوس المطلوبة المذكورة من نصف الدور وان تساويا كما فى الوجه الثانى كانت القوس المطلوبة التى هى نظير للمقدم ربعا للدور}
\Row{If the sum of the two arcs (\Sl{}half of\Sr{} arc \Pt{AGB}) is a quarter circle, as in the fourth case, take the square root of the sum of the squares of the antecedent (the measure of \Pt{GB}) and the consequent (the measure of \Pt{AG}). Multiply the antecedent by sixty, the radius, and divide the product by that root (the measure of \Pt{AB}). Look up the arc of the quotient in the table of sines. The resulting arc (half of \Pt{BG}) is the one we want, the one corresponding to the antecedent. This completes the calculation.}{وان كان مجموع القوسين )\Sr{}نصف\Sl{} قوس \Over{اجب}( ربعا للدور كما فى الوجه الرابع ناخذ جذر مجموع مربعى )قدر \Over{جب}( المقدم والتالى )قدر \Over{اج}( ونقسم الحاصل من ضرب المقدم فى ستين نصف القطر على ذلك الجذر )قدر \Over{اب}( فما خرج نقوسه فى جدول الجيب لتكون القوس الخارجة )نصف \Over{بج}( هى المطلوبة التى هى نظيرة للمقدم وذلك تمام العمل}
\HeadD{sec21}{Procedure for the second calculation}{Procedure for the second calculation}{مؤامرة العمل الثانى}{}
\Row{Multiply the consequent of the known ratio (the measure of line \Pt{AG}) by sixty (the radius, which is \Pt{BG}), and divide by the antecedent (the measure of \Pt{GB}). The antecedent must be the term that corresponds to the smaller arc (arc \Pt{GB}). The result (\Pt{AG} with \Pt{BG} taken as sixty) is the scaled consequent.}{نضرب تالى )قدر خط \Over{اج}( النسبة المعلومة فى ستين )نصف القطر وهو \Over{بج}( ونقسمه على المقدم )قدر \Over{جب}( بشرط ان يكون المقدم هو الذى يكون نظيرا للقوس )قوس \Over{جب}( الصغرى فما حصل )\Over{اج} على ان \Over{بج} ستون( فهو حاصل التالى}
\Row{If the difference between the arcs (half of arc \Pt{AB}) is greater than a quarter circle, as in the fifth case, add the scaled consequent (line \Pt{AG}) to the sine of its complement (line \Pt{GD}), measuring the complement from the quarter circle. The result is the number kept (line \Pt{AD}). If the difference (half of arc \Pt{AB}) is less than a quarter circle, as in the first three cases, take the difference between the scaled consequent (line \Pt{AG}) and the sine (line \Pt{GD}) of the complement of the difference. The result is the number kept (line \Pt{AD}).}{ثم \PrAr{62}ان كان تفاضل )نصف قوس \Over{اب}( القوسين اكثر من الربع كما فى الوجه الخامس يجمع )خط \Over{اج}( حاصل التالى وجيب تمام التفاضل )خط \Over{جد}( من الربع فما حصل فهو المحفوظ )خط \Over{اد}( وان \Sr{}كان\Sl{} التفاضل )نصف قوس \Over{اب}( اقل من الربع كما فى الوجوه الثلثة الاولى وجدنا الفضل بين )خط \Over{اج}( حاصل التالى وجيب )خط \Over{جد}( تمام التفاضل فما حصل فهو المحفوظ )خط \Over{اد}(}
\Row{Take the square root of the sum of the square of the number kept (line \Pt{AD}) and the square of the sine of the difference (line \Pt{DB}). Multiply the sine of the difference (line \Pt{DB}) by sixty (\Pt{BA}, taken as sixty) and divide the product by that root. The quotient is a sine (the sine of angle \Pt{A}). Look up its arc in the table of sines. It is either the arc we want (half of arc \Pt{BG}), the one that corresponds to the antecedent, namely the smaller arc, as in the third case, where the scaled consequent was greater; or it is the smaller arc’s complement to the half circle (half of arc \Pt{BAG}), as in the first case, where the sine of the complement of the difference was greater.}{ثم ناخذ جذر مجموع مربع )خط \Over{اد}( المحفوظ ومربع جيب )خط \Over{دب}( التفاضل ونقسم الحاصل من ضرب جيب )خط \Over{دب}( التفاضل فى ستين )\Over{با} على انه ستون( على ذلك الجذر فما خرج فهو جيب )جيب زاوية \Over{ا}( نقوسه فهو اما القوس )نصف قوس \Over{بج}( المطلوبة التى هى نظيرة للمقدم وهى القوس الصغرى وذلك فى الوجه الثالث الذى كان فيه الفضل لحاصل التالى واما تمام )نصف قوس \Over{باج}( القوس الصغرى من نصف الدور وذلك فى الوجه الاول الذى كان فيه الفضل لجيب تمام التفاضل}
\Row{If the scaled consequent and the sine of the complement of the difference are equal, as in the second case, the smaller arc corresponding to the antecedent (half of arc \Pt{BG}) is a quarter of the full circle. If the difference between the two arcs (half of arc \Pt{AB}) is a quarter of the full circle, as in the fourth case, take the square root of the sum of the squares of the antecedent (the measure of \Pt{GB}) and the consequent (the measure of \Pt{AG}). Multiply the antecedent by sixty, the radius, and divide the product by that root (the measure of \Pt{AB}). The result is the sine of the smaller arc (half of \Pt{BG}). This completes the calculation.}{اما ان يساوى حاصل التالى وجيب تمام التفاضل كما فى الوجه الثانى كانت )نصف قوس \Over{بج}( القوس الصغرى النظيرة للمقدم ربعا للدور وان كان )نصف قوس \Over{اب}( تفاضل القوسين ربعا للدور كما فى الوجه الرابع ناخذ جذر مجموع مربعى )قدر \Over{جب}( المقدم )وقدر \Over{اج}( التالى ونقسم على ذلك )قدر \Over{اب}( الجذر الحاصل من ضرب المقدم نصف القطر فى ستين فما حصل فهو )نصف \Over{بج}( جيب القوس الصغرى وههنا تم العمل}
\Row{This configuration, where the sum of the two arcs or the difference between them is a quarter of the full circle, comes up often in astronomical calculations. There is another way to show why the rule works. Since the ratio of an antecedent to a consequent is the ratio of the sine of an arc to the sine of its complement, the ratio of the square of the antecedent to the square of the consequent is the ratio of the square of the sine of the arc to the square of the sine of its complement. By composition, the sum of the squares of the antecedent and consequent is to either of those squares as the sum of the squares of the sine of the arc and the sine of its complement, namely the square of the radius, is to the corresponding square. The square root of the sum of the squares of the antecedent and consequent is to the antecedent or consequent as the radius is to the sine of that arc or to the sine of its complement. The calculation is then as before.}{وهذه الصورة اعنى التى يكون فيها مجموع القوسين او الفضل بينهما ربع دور يقع فى الاعمال النجومية كثيرا ولها بيان اخر وهو ان نقول لما كانت نسبة مقدم الى تال كنسبة جيب قوس الى جيب تمامها كانت نسبة مربع المقدم الى مربع التالى كنسبة مربع جيب قوس الى مربع جيب تمامها وبالتركيب نسبة مجموع مربعى مقدم وتال الى مربع احدهما كنسبة مجموع مربعى جيب قوس وجيب تمامها اعنى مربع نصف القطر الى احد المربعين ونسبة جذر مجموع مربعى مقدم وتال الى المقدم او التالى كنسبة نصف القطر الى جيب تلك القوس او الى جيب تمامها ويكون العمل كما تقدم}
\Row{The use of these calculations becomes clear when we need to find one of two unknown arcs whose sum or difference is known, and the cutting figure gives us the ratio of the sine of one to the sine of the other, as we shall see later. The way to find what we want is exactly the one we have indicated in this chapter. God knows best.}{وفائدة هذه الاعمال تتبين حيث يكون المطلوب معرفة قوس ما من قوسين مجهولين مجموعهما او الفضل بينهما معلوم ويصير من الشكل القطاع كما يتبين فيما بعد نسبة جيب احديهما الى جيب الاخرى معلومة فيكون الطريق الى استخراج المطلوب بعينه هذه التى اومأنا فى هذا الفصل اليه واللّه أعلم}
\HeadB{0}{book4}{Book Four: On the spherical cutting figure and the ratios in it, in five chapters}{\PrEn{63}Book Four}{On the spherical cutting figure and the ratios in it, in five chapters}{\PrAr{63}المقالة الرابعة}{فى الشكل القطاع الكرى والنسب الواقعة فيه وفيه خمسة فصول}
\HeadC{1}{ch4.1}{Chapter One: What the spherical cutting figure is, and an outline of the claims about its ratios}{Chapter One}{What the spherical cutting figure is, and an outline of the claims about its ratios}{الفصل الاول}{فى بيان ماهية الشكل القطاع الكرى والاشارة الى دعاوى النسب الواقعة فيه}
\Row{If four great circles on the surface of a sphere intersect so that no more than two meet at any one point, there are twelve points at which those circles intersect. Each circle is divided into six arcs, each the side of a figure, for a total of twenty-four arcs. The surface of the sphere is divided into fourteen regions, six quadrilaterals and eight triangles. Each of the sides just mentioned lies between a triangle and a quadrilateral, and each angle of a figure is opposite an angle of another figure of the same kind. So the six quadrilaterals meet one another at their vertices and meet the triangles along their sides, and the triangles do the same. Here is the drawing.}{اذا تقاطعت اربع دوآئر من العظام على سطح كرة بحيث لا يتقاطع على نقطة اكثر من ثنتين حدثت بينهما اثنتا عشرة نقطة عليها تتقاطع تلك الدوائر وتنقسم كل واحدة منها بست قسى يكون كل واحد ضلعا لشكل ويكون مجموعها اربعا وعشرين قوسا وينقسم سطح الكرة باربعة عشر قسما ستة منها مربعات وثمانية مثلثات ويكون كل ضلع من الاضلاع المذكورة فيما بين مثلث ومربع وكل زاوية من شكل مقابلة لزاوية من شكل آخر من نوع الشكل الاول فتكون المربعات الستة متلاقية على زواياها وملاقية للمثلثات على اضلاعها وكذلك المثلثات وهذه صورتها}
\Row{The four circles are circle \Pt{ABKZ}, circle \Pt{BGZN}, circle \Pt{AGKN}, and circle \Pt{DETL}. The twelve intersections are points \Pt{A}, \Pt{B}, \Pt{G}, \Pt{D}, \Pt{E}, \Pt{Z}, \Pt{H}, \Pt{T}, \Pt{K}, \Pt{L}, \Pt{M}, and \Pt{N}. Of the twenty-four sides, the six from the first circle are \Pt{AB}, \Pt{BL}, \Pt{LK}, \Pt{KZ}, \Pt{ZE}, and \Pt{EA}; the six from the second are \Pt{ZN}, \Pt{NM}, \Pt{MB}, \Pt{BG}, \Pt{GH}, and \Pt{HZ}; the six from the third are \Pt{AD}, \Pt{DN}, \Pt{NK}, \Pt{KT}, \Pt{TG}, and \Pt{GA}; and the six from the fourth are \Pt{DE}, \Pt{EH}, \Pt{HT}, \Pt{TL}, \Pt{LM}, and \Pt{MD}. The six quadrilaterals are \Pt{ADMB}, \Pt{BLTG}, \Pt{GHEA}, \Pt{EZND}, \Pt{MNKL}, and \Pt{TKZH}. The eight triangles are \Pt{ABG}, \Pt{ADE}, \Pt{DNM}, \Pt{MBL}, \Pt{LKT}, \Pt{TGH}, \Pt{HZE}, and \Pt{ZNK}.}{فالدوآئر الاربع هى دائرة \Over{ابكز} ودائرة \Over{بجزن} ودائرة \Over{اجكن} ودائرة \Over{دهطل} ونقطة التقاطعات الاثنتى عشر نقطة \Over{ابجدهزحطكلمن} واما الاضلاع الاربعة والعشرون فالستة التى من \PrAr{64}الدائرة الاولى هى \Over{اب} \Over{بل} \Over{لك} \Over{كز} \Over{زه} \Over{ها} والستة التى من الدائرة الثانية هى \Over{زن} \Over{نم} \Over{مب} \Over{بج} \Over{جح} \Over{حز} والستة التى من الدائرة الثالثة هى \Over{اد} \Over{دن} \Over{نك} \Over{كط} \Over{طج} \Over{جا} والستة التى من الدائرة الرابعة هى \Over{ده} \Over{هح} \Over{حط} \Over{طل} \Over{لم} \Over{مد} واما المربعات الستة فمربع \Over{ادمب} ومربع \Over{بلطج} ومربع \Over{جحها} ومربع \Over{هزند} ومربع \Over{منكل} ومربع \Over{طكزح} واما المثلثات الثمانية فمثلث \Over{ابج} ومثلث \Over{اده} ومثلث \Over{دنم} ومثلث \Over{مبل} ومثلث \Over{لكط} ومثلث \Over{طجح} ومثلث \Over{حزه} ومثلث \Over{زنك}}
\Row{It is clear that opposite angles occur only in figures of the same kind. For instance, the two opposite angles at \Pt{A} are either in the two triangles \Pt{DAE} and \Pt{ABG}, or in the two quadrilaterals \Pt{DABM} and \Pt{AEHG}. Shared sides, by contrast, occur between figures of different kinds. For instance, side \Pt{AB} is shared by triangle \Pt{AGB} and quadrilateral \Pt{ABMD}.}{وظاهر ان الزوايا المقابلة انما وقعت فى الاشكال المتجانسة مثلا الزاويتان المتقابلتان عند \Over{ا} انما وقعتا اما فى مثلثى \Over{داه} \Over{ابج} واما فى مربعى \Over{دابم} \Over{اهحج} والاضلاع المشتركة وقعت بين الاشكال المخالفة مثلا ضلع \Over{اب} اشترك فيه مثلث \Over{اجب} ومربع \Over{ابمد}}
\Row{With that established, I say that any one of these quadrilaterals, together with the two triangles on any two adjacent sides, has the form of the plane cutting figure. It contains four pillars that intersect at six points, giving twelve arcs, three on each pillar, and four triangles, each bounded by three lines. In short, it has the features we described earlier for that figure. The figure formed by the quadrilateral and the two triangles is the spherical cutting figure.}{واذا تقرر هذا فنقول كل مربع من هذه المربعات مع مثلثين يكونان على ضلعين متجاورين من اضلاع المربع يقع على هيئة القطاع السطحى لاشتماله على اربعة اركان متقاطعة على ست نقط يحدث منها اثنا عشر قوسا كل ثلث منها على ركن واربعة مثلثات محيط بكل واحد ثلثة خطوط وبالجملة على ما قيل فى ذلك الشكل فيما مر فالشكل الحادث من المربع والمثلثين المذكورين هو القطاع الكرى}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{63}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{362}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{63}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{362}}}\hfil}\vskip 2pt}}
\Row{\PrEn{64}For example, take quadrilateral \Pt{AEHG} with triangles \Pt{ABG} and \Pt{GHT} on its adjacent sides \Pt{AG} and \Pt{GH}. It looks like this. It is just like the plane cutting figure except in one respect: there the figure is made up of straight lines on a plane, while here it is made up of arcs of great circles on the surface of a sphere.}{\PrAr{64}مثاله اذا اعتبرنا مربع \Over{اهحج} مع مثلثى \Over{ابج} \Over{جحط} الواقعين على ضلعى \Over{اج} \Over{جح} المتجاورين فيه كانت هكذا وهو مثل القطاع السطحى بعينه الا فى شئ واحد وهو ان الشكل هناك تألف من خطوط مستقيمة على سطح مستو وههنا من قسى دوآئر عظام على سطح كرة}
\Row{Each quadrilateral has four sides, with a triangle on each side, so each quadrilateral can occur in four cutting figures. For example, quadrilateral \Pt{AEHG} forms one cutting figure with the two triangles \Pt{ABG} and \Pt{GHT}, a second with triangles \Pt{ABG} and \Pt{ADE}, a third with triangles \Pt{ADE} and \Pt{EHZ}, and a fourth with triangles \Pt{EHZ} and \Pt{HGT}. Since there are six quadrilaterals, the intersection of the four circles produces twenty-four cutting figures in all on the surface of the sphere.}{ولما كان لكل مربع اضلاع \PrAr{65}اربعة وعلى كل ضلع مثلث لزم امكان وقوع كل مربع فى اربع قطاعات مثلا مربع \Over{اهحج} يكون مع مثلثى \Over{ابج} \Over{جحط} قطاعا ومع مثلثى \Over{ابج} \Over{اده} قطاعا ثانيا ومع مثلثى \Over{اده} \Over{هحز} قطاعا ثالثا ومع مثلثى \Over{هحز} \Over{حجط} قطاعا رابعاً ولكون المربعات ستة تكون جميع القطاعات الحادثة على بسيط الكرة من تقاطع الدوائر الاربعة اربعة وعشرون قطاعا}
\Row{But every cutting figure has an equal counterpart. For instance, cutting figure \Pt{MNZEAD} is the equal counterpart of figure \Pt{BGHT}. Pillar \Pt{MNZ} of the first cutting figure is equal to pillar \Pt{HGB} of the second. For \Pt{MNZH} is a semicircle, since any two great circles on the surface of a sphere necessarily bisect one another, as Theodosius showed in proposition twelve of his first book. And \Pt{ZHGB} is also a semicircle. Subtract the common arc \Pt{ZH}, and the remaining pillar \Pt{MNZ} is equal to pillar \Pt{HGB} in the other cutting figure. The same reasoning shows that pillar \Pt{MDE} equals pillar \Pt{HTL}, pillar \Pt{AEZ} equals pillar \Pt{KLB}, and pillar \Pt{ADN} equals pillar \Pt{KTG}. In the same way, we can show that in every pair of corresponding triangles from the two cutting figures, and in every pair of their quadrilaterals, the corresponding sides are equal, and that every pair of corresponding angles are equal. It follows that twelve of the twenty-four cutting figures are counterparts of the other twelve.}{لكن يكون كل قطاع نظيرا ومساويا لاخر مثلا قطاع \Over{منزهاد} يكون نظيرا ومساويا لشكل \Over{بجحط} لان ركن \Over{منز} من القطاع الاول مساو لركن \Over{حجب} من القطاع الثانى فان \Over{منزح} نصف دائرة لوجوب تناصف كل عظيمتين تقعان على بسيط كرة كما بينه ثاؤذوسيوس فى المقالة الاولى فى الشكل الثانى عشر منه وايضا \Over{زحجب} نصف دائرة واذا القينا \Over{زح} المشترك يبقى ركن \Over{منز} مساو لركن \Over{حجب} فى القطاعين وبمثله تبين ان ركن \Over{مده} مساو لركن \Over{حطل} وركن \Over{اهز} لركن \Over{كلب} وركن \Over{ادن} لركن \Over{كطج} وايضا بمثل ذلك تبين ان ضلعى كل مثلثين نظيرين من مثلثات القطاعين وكل مربعين من مربعيهما متساويان وان كل زاويتين نظيرتين متساويتان وتبين من ذلك ان اثنى عشر قطاعا من الاربعة والعشرين المذكورة تكون نظآئر للاثنى عشر الاخرى}
\Row{The ratios between the lines of the plane cutting figure that are covered by the three claims already stated hold here between the sines of the arcs of this figure, just as they did there, with no difference at all. There is no need to repeat them, so let us turn to their proofs.}{والنسب الواقعة بين خطوط القطاع السطحى التى تشتمل عليها الدعاوى الثلثة المذكورة تقع ههنا بين جيوب قسى هذا القطاع كما كان هناك من غير اختلاف فى شئ ولا حاجة بنا الى اعادتها فلنتكلم فى البراهين عليها}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{64}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{364}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{64}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{364}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch4.2}{Chapter Two: The general plan of the proofs, and a proof of the mood of the first claim known as Ptolemy\9040\031s separation}{\PrEn{65}Chapter Two}{The general plan of the proofs, and a proof of the mood of the first claim known as Ptolemy’s separation}{\PrAr{65}الفصل الثانى}{فى الاشارة الى البراهين على وجه كلى وفى اقامة البرهان على ضرب من الدعوى الاولى المعروف بتفصيل بطلميوس}
\Row{First we take the proof mood by mood for the first claim in order, so that we can go on to establish the other ratios in the three claims. Suppose we want to show that the ratio between the sines of two arcs in the spherical cutting figure is compounded of two ratios between the sines of four arcs, with the six arcs arranged as in the first claim in order. We must first identify the idle pillar and idle triangle in the same way as before. Then join the vertices of the idle triangle by straight lines. These are the chords of the three arcs that bound the idle triangle. Draw three straight lines from the center of the sphere to the three points on the idle pillar. These are radii of the sphere. Let them meet the chords of the arcs of the idle triangle. Each radius that goes to one of the points necessarily meets the chord of an arc that shares a pillar with that point. The three radii and three chords give three points of intersection, all of which lie both in the plane of the triangle formed by the three chords and in the plane of the circle that contains the idle pillar. Those points therefore lie on the line the two planes have in common. Euclid showed in the \emph{Elements} that the line any two planes have in common can only be a straight line. So the line through the three points just mentioned is straight. This line and the three chords of the arcs of the idle triangle form a plane cutting figure. Its compound ratio establishes the compound ratios in the spherical cutting figure, with the help of the lemmas in Book Three.}{نقسم البرهان اولا على ضروب الدعوى الاولى المرتبة حتى يمكن لنا ان نتكلم فى بيان ما عداها من النسب الواقعة فى الدعاوى الثلثة فنقول اذا اردنا ان نبين تأليف النسبة الواقعة بين جيبى قوسين فى القطاع الكرى من نسبتين تقعان بين جيوب اربع قسى تكون القسى الستة واقعة وقوعها فى الدعوى \PrAr{66}الاولى على الترتيب وجب ان نعين اولا الركن والمثلث المعطلين بمثل ما تبين فيما مر ثم نصل بين نقط زوايا المثلث المعطل بخطوط مستقيمة هى اوتار القسى الثلث المحيطة بالمثلث المعطل ويخرج من مركز الكرة ثلثة خطوط مستقيمة الى النقط الثلث الواقعة على الركن المعطل وهى انصاف اقطار الكرة ولتلاقى هذه الخطوط اوتار قسى المثلث المعطل فتلقى كل نصف قطر يصل الى نقطة وتر من قوس يقع من تلك النقطة على ركن واحد لا محالة ويحدث بين انصاف الاقطار الثلثة والاوتار الثلث ثلاث نقط لتقاطعاتها تقع جميعا فى سطح المثلث الحادث من الاوتار الثلثة وفى سطح الدائرة التى يكون الركن المعطل جزؤا منها فتكون تلك النقط واقعة على الفصل المشترك بين السطحين وقد تبين فى كتاب الاصول لاقليدس ان الفصل المشترك بين كل سطحين مستويين انما يكون خطا مستقيما فذلك يكون الخط المار بالنقط الثلث المذكورة خطا مستقيما ويحدث منه ومن الخطوط الثلثة التى هى اوتار قسى المثلث المعطل قطاع سطحى بين النسب المؤلفة الواقعة فى القطاع الكرى بالنسبة المؤلفة الواقعة فيه باستعانة من المقدمات المذكورة فى المقالة الثالثة}
\Row{If one of the three chords is parallel to one of the radii in question, we get either a ratio compounded of a ratio equal to it and a ratio of equality, or a ratio of equality compounded of a ratio and its inverse, as will become clear from the proof I give.}{فان كان احد الاوتار الثلثة موازيا لاحد انصاف الاقطار المعتبرة فيه وقعت فيه نسبة مؤلفة من نسبة مساوية لها ومن نسبة المساواة او نسبة مساواة تتالف من نسبة ومن خلافها كما يتبين فيما بينته}
\Row{Let the spherical cutting figure be marked with points \Pt{A}, \Pt{B}, \Pt{G}, \Pt{D}, \Pt{E}, and \Pt{Z}, just as the plane cutting figure was. Let us first consider the mood of the first claim in order known as Ptolemy’s separation. It says that the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to \Sl{}the sine of\Sr{} arc \Pt{GA}.}{فليكن القطاع الكرى شكلا عليه نقط \Over{ابجدهز} كما كانت على القطاع السطحى ولنتكلم اولا فى الضرب المعروف بتفصيل بطلميوس من الدعوى الاولى على الترتيب وهو ان نقول نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هج} الى \Sr{}جيب\Sl{} قوس \Over{جا} \PrAr{67}}
\Row{Arc \Pt{DZG} is then the idle pillar, and triangle \Pt{ABE} is the idle triangle. Draw the straight lines \Pt{BA}, \Pt{BE}, and \Pt{AE}, the chords of triangle \Pt{ABE}. Let \Pt{H} be the center of the sphere, as shown, and draw radii from it to the three points \Pt{D}, \Pt{Z}, and \Pt{G} on the idle pillar. These are the lines \Pt{HD}, \Pt{HZ}, and \Pt{HG}. Each of them necessarily lies in the plane of one of the circles whose arcs are sides of the idle triangle, and the chord of that side lies in the same plane. Since radius \Pt{HD} and chord \Pt{BA} both lie in the plane of circle \Pt{BDA}, they meet; let them meet at point \Pt{T}. Likewise, radius \Pt{HZ} and chord \Pt{BE}, which lie in the plane of circle \Pt{BZE}, meet at \Pt{K}. Since radius \Pt{HG} and chord \Pt{AE} are in the plane of circle \Pt{AEG}, when extended they either meet or are parallel. If they meet, it is either on the side of \Pt{GE} or on the side of \Pt{HA}.}{فتكون قوس \Over{دزج} الركن المعطل ومثلث \Over{ابه} المثلث المعطل ونصل خطوط \Over{با} \Over{به} \Over{اه} المستقيمة وهى اوتار لمثلث \Over{ابه} وليكن \Over{ح} مركز الكرة على الوجه ويخرج منه انصاف اقطار الى نقط \Over{دزج} الثلث التى هى على الركن المعطل وهى خطوط \Over{حد} \Over{حز} \Over{حج} ويكون لا محالة كل واحد منها فى سطح دائرة من الدوائر التى منها القسى التى هى اضلاع المثلث المعطل ويكون وتر تلك القوس التى هى الضلع ايضا فى ذلك السطح فلكون نصف قطر \Over{حد} ووتر \Over{با} كليهما فى سطح دائرة \Over{بدا} يتلاقيان وليلتقيا على نقطة \Over{ط} وايضا نصف قطر \Over{حز} ووتر \Over{به} الواقعان فى سطح دائرة \Over{بزه} يتلاقيان على \Over{ك} ولكون نصف قطر \Over{حج} ووتر \Over{اه} فى سطح دائرة \Over{اهج} فاذا اخرجا اما ان يتلاقيا او يتوازيا فان تلاقيا فاما ان يتلاقيا فى جهة \Over{جه} او يتلاقيا فى جهة \Over{حا}}
\Row{First let them meet on the side of \Pt{GE} at point \Pt{L}, as in this drawing. The points \Pt{T}, \Pt{K}, and \Pt{L} lie in the plane of triangle \Pt{BAE}, formed by the chords of the idle triangle, because they are all on its sides. They also lie in the plane of circle \Pt{DZG}, which contains the idle pillar, because they are on the radii through points on that circle. So they all lie on the line the two planes have in common. Since both surfaces are planes, the line they have in common is straight. Thus \Pt{TKL} is a straight line. It forms the plane cutting figure \Pt{BTAELK} with the three chords, and in that figure the ratio of \Pt{BT} to \Pt{TA} is compounded of the ratio of \Pt{BK} to \Pt{KE} and the ratio of \Pt{EL} to \Pt{LA}. But \Pt{BT} is to \Pt{TA} as the sine of arc \Pt{BD} is to the sine of arc \Pt{DA}; \Pt{BK} is to \Pt{KE} as the sine of arc \Pt{BZ} is to the sine of arc \Pt{ZE}; and \Pt{EL} is to \Pt{LA} as the sine of arc \Pt{EG} is to the sine of arc \Pt{GA}. All this was shown in Book Three. So the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to the sine of arc \Pt{GA}, which is what was sought.}{وليتلاقيا اولا فى جهة \Over{جه} على نقطة \Over{ل} كما فى هذه الصورة فنقط \Over{طكل} الواقعة فى سطح مثلث \Over{باه} الحادثة من اوتار المثلث المعطل لكونها جميعا على اضلاعه وفى سطح دائرة \Over{دزج} التى منها الركن المعطل لكونها على انصاف الاقطار المارة بنقط عليها يكون جميعا على فصلهما المشترك ولكونهما سطحين مستويين يكون الفصل المشترك بينهما خطا مستقيما فخط \Over{طكل} خط مستقيم وحدث منه ومن الاوتار الثلثة قطاع \Over{بطاهلك} السطحى ويكون منه نسبة \Over{بط} الى \Over{طا} مؤلفة من نسبة \Over{بك} الى \Over{كه} ومن نسبة \Over{هل} الى \Over{لا} لكن نسبة \Over{بط} الى \Over{طا} كنسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} ونسبة \Over{بك} الى \Over{كه} كنسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ونسبة \Over{هل} الى \Over{لا} كنسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} كل ذلك مما تبين فى المقالة الثالثة فاذن نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} وهو المطلوب}
\Row{If chord \Pt{AE} and the radius along \Pt{HG} meet on the side of \Pt{AH}, we need another of the cutting figures on the surface of the sphere. We prove the claim for that figure and get what we want by transferring the proof to the given cutting figure. To do this, extend both arcs \Pt{GEA} and \Pt{GZD} until they meet on the other side at point \Pt{M}. Each of the two arcs \Pt{GEM} and \Pt{GZM} is a semicircle, for, as Theodosius showed in proposition twelve of Book One of the \emph{Spherics}, great circles bisect one another where they intersect. Extend radius \Pt{GH}. It passes through point \Pt{M}; let it meet the chord \Pt{AE} at \Pt{L}. The three points \Pt{K}, \Pt{T}, and \Pt{L} lie on the straight line \Pt{KTL}, since they lie both in the plane of triangle \Pt{ABE}, formed by the chords of the arcs of the idle triangle, and in the plane of the idle circle \Pt{DZG}. This gives the plane cutting figure \Pt{BKEALT}, in which the ratio of \Pt{BT} to \Pt{TA} is compounded of the ratio of \Pt{BK} to \Pt{KE} and the ratio of \Pt{EL} to \Pt{LA}. Now \Pt{BT} is to \Pt{TA} as the sine of arc \Pt{BD} is to the sine of arc \Pt{DA}; \Pt{BK} is to \Pt{KE} as the sine of arc \Pt{BZ} is to the sine of arc \Pt{ZE}; and \Pt{EL} is to \Pt{LA} as the sine of arc \Pt{EM} is to the sine of arc \Pt{MA}.}{وان كان الملاقاة بين وتر \Over{اه} ونصف القطر الذى عليه \Over{حج} فى جهة \Over{اح} احتجنا الى قطاع اخر من القطاعات الواقعة على سطح الكرة ليكون البيان مخصوصا بذلك القطاع ويحصل المطلوب بنقل ذلك البيان الى هذا القطاع المفروض والوجه فيه ان يخرج كل واحدة من قوسى \Over{جها} \Over{جزد} الى ان يلتقيا فى الجهة الاخرى على نقطة \Over{م} ويكون كل واحدة من قوسى \Over{جهم} \Over{جزم} نصف دائرة وذلك \PrAr{68}لما بين فى الشكل الثانى عشر من المقالة الاولى من كتاب الاكر لثاودسيوس الى ان الدوائر العظام تتقاطع متناصفة واذا اخرجنا نصف قطر \Over{جح} مر بنقطة \Over{م} وليلاقى وتر \Over{اه} على \Over{ل} فيكون نقط \Over{كطل} الثلث على خط \Over{كطل} المستقيم لكونها فى سطح مثلث \Over{ابه} اوتار قسى المثلث المعطل وفى سطح دائرة \Over{دزج} المعطلة فيحدث قطاع \Over{بكهالط} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طا} مؤلفة من نسبة \Over{بك} الى \Over{كه} ومن نسبة \Over{هل} الى \Over{لا} ونسبة \Over{بط} الى \Over{طا} كنسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} ونسبة \Over{بك} الى \Over{كه} كنسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ونسبة \Over{هل} الى \Over{لا} كنسبة جيب قوس \Over{هم} الى جيب قوس \Over{ما}}
\Row{So in the cutting figure for which we prove the claim, namely \Pt{MEBD}, the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EM} to the sine of arc \Pt{MA}. But the cutting figure \Sl{}first\Sr{} given is \Pt{BAZG}. The sine of arc \Pt{EM} is the sine of arc \Pt{EG}, its complement to the half circle, and for the same reason the sine of arc \Pt{AM} is the sine of arc \Pt{AG}. So in the given cutting figure the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to the sine of arc \Pt{GA}, which is what was sought.}{ففى القطاع المخصوص بالبيان اعنى قطاع \Over{مهبد} نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هم} الى جيب قوس \Over{ما} لكن القطاع المفروض \Sr{}او\Sl{}لا هو قطاع \Over{بازج} وجيب قوس \Over{هم} هو جيب قوس \Over{هج} وهى التى هى تمامها من نصف الدور وجيب قوس \Over{ام} هو جيب قوس \Over{اج} لمثل ذلك فاذن فى القطاع المفروض نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{66}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.981}{\LatFig{368}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{66}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.981}{\ArFig{368}}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{68}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.984}{\LatFig{369}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{68}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.984}{\ArFig{369}}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{66}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{368}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{68}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{369}}}\hfil}\vskip 2pt}}{}
\fi
\Row{If chord \Pt{AE} is parallel to the radius along \Pt{HG}, again complete the two semicircles \Pt{MAG} and \Pt{MZG} as before, and draw diameter \Pt{MG}. I say that \Pt{TK} and diameter \Pt{MG}, which lie in the plane of circle \Pt{MDG}, are parallel. For if they are not parallel, let them meet at a point, say \Pt{L}. The points \Pt{L}, \Pt{A}, and \Pt{E} then lie in the two planes of triangle \Pt{BAE} and circle \Pt{MAG}, so they lie on the straight line \Pt{LAE}. The two lines \Pt{EA} and \Pt{GM} thus meet at \Pt{L}, but we assumed they were parallel, which is absurd. So \Pt{TK} is parallel to diameter \Pt{MG}. Since \Pt{AE} was parallel to that diameter, \Pt{TK} is parallel to \Pt{AE}.}{اما ان كان وتر \Over{اه} موازيا لنصف القطر الذى عليه \Over{حج} فليتمم نصفى دائرتى \Over{ماج} \Over{مزج} ايضاً كما مر ونصل قطر \Over{مج} ونقول \Over{طك} وقطر \Over{مج} الكائنين فى سطح دائرة \Over{مدج} متوازيان لانهما ان لم يتوازيا فليلتقيا على نقطة وليكن على نقطة \Over{ل} وحينئذ تكون نقط \Over{لاه} فى سطحى مثلث \Over{باه} ودائرة \Over{ماج} فتكون \PrAr{69}على خط \Over{لاه} المستقيم وحينئذ يكون خطا \Over{ها} \Over{جم} متلاقيين على \Over{ل} وقد فرضنا هما متوازيين هذا خلف فاذن \Over{طك} مواز لقطر \Over{مج} وكان \Over{اه} موازيا له فـ\Over{طك} مواز لـ\Over{اه}}
\Row{Here is another way. If \Pt{TK} is not parallel to both chord \Pt{AE} and diameter \Pt{MG}, draw from point \Pt{T}, in the plane of triangle \Pt{ABE}, a line \Pt{TS} parallel to \Pt{AE}, and in the plane of circle \Pt{MZG} a line \Pt{TF} parallel to \Pt{MG}. Since \Pt{TF} and \Pt{AE} are both parallel to \Pt{MG}, they are parallel to each other. And \Pt{TF} and \Pt{TS}, both parallel to \Pt{AE}, are also parallel to each other, yet they meet at \Pt{T}, which is absurd. So \Pt{TK} is parallel to chord \Pt{AE}.}{وبوجه آخر ان لم يكن \Over{طك} موازيا لكل واحد من وتر \Over{اه} وقطر \Over{مج} فليخرج من نقطة \Over{ط} فى سطح مثلث \Over{ابه} خط \Over{طس} موازيا لـ\Over{اه} وفى سطح دائرة \Over{مزج} \Over{طف} موازيا لـ\Over{مج} ولكون \Over{طف} \Over{اه} موازيين لـ\Over{مج} يكونان متوازيين وايضا \Over{طف} \Over{طس} الموازيان لـ\Over{اه} يكونان ايضا متوازيين وليكن تلاقيا على \Over{ط} هذا خلف فاذن \Over{طك} مواز لوتر \Over{اه}}
\Row{In triangle \Pt{BAE}, \Pt{BT} is to \Pt{TA} as \Pt{BK} is to \Pt{KE}. But the sine of arc \Pt{BD} is to the sine of arc \Pt{DA} as \Pt{BT} is to \Pt{TA}, and the sine of arc \Pt{BZ} is to the sine of arc \Pt{ZE} as \Pt{BK} is to \Pt{KE}. So the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is the ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE}.}{وفى مثلث \Over{باه} نسبة \Over{بط} الى \Over{طا} كنسبة \Over{بك} الى \Over{كه} لكن نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} كنسبة \Over{بط} الى \Over{طا} ونسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} كنسبة \Over{بك} الى \Over{كه} ونسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} كنسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه}}
\Row{The sine of arc \Pt{AG} is also equal to the sine of arc \Pt{GE}. For the sine of arc \Pt{AG} is the perpendicular \Pt{AN}, and the sine of arc \Pt{GE} is the perpendicular \Pt{EO}. They are parallel and lie between the parallels \Pt{AE} and \Pt{MG}, so they are equal. Thus the ratio of the sine of arc \Pt{BD} to the sine of arc \Pt{DA} is compounded of the equal ratio of the sine of arc \Pt{BZ} to the sine of arc \Pt{ZE} and the ratio of the sine of arc \Pt{GE} to the sine of arc \Pt{GA}, which is a ratio of equality. That is what we wanted. So in every case the ratio in the claim is compounded of the two ratios stated, and that is what we wanted.}{ثم نقول وجيب قوس \Over{اج} مساو لجيب قوس \Over{جه} لان جيب قوس \Over{اج} هو عمود \Over{ان} وجيب قوس \Over{جه} هو عمود \Over{هع} وهما متوازيان وقد وقعا بين \Over{اه} \Over{مج} المتوازيين فاذن هما متساويان وتكون نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} المساوية لها ومن نسبة جيب قوس \Over{جه} الى جيب قوس \Over{جا} التى هى نسبة المساواة وهو المطلوب فاذن النسبة المدعاة مؤلفة من النسبتين المذكورتين على جميع التقديرات وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{371}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{371}}}\hfil}\vskip 2pt}}
\Row{As for the other moods of the first claim, whenever the idle pillar is arc \Pt{DZG} and the idle triangle is \Pt{BAE}, the figure is as before and the proof runs along the same lines. Whenever the idle pillar is arc \Pt{BZE} and the idle triangle is \Pt{GDA}, the only difference is the direction. The figure and the proof are as before. We had better not go on at length about the details.}{واما فى سائر ضروب الدعوى الاولى فكلما كان الركن المعطل قوس \Over{دزج} والمثلث المعطل \Over{باه} كان الشكل كما مر والبرهان على سياقة مثل هذه السياقة وكلما كان الركن المعطل قوس \Over{بزه} والمثلث المعطل \Over{جدا} كان التفاوت بحسب اختلاف الجهة فقط والشكل والبرهان كما كان والاولى ان لا نطول الكلام بتفاصيلها}
\HeadC{1}{ch4.3}{Chapter Three: Proof of the claim known as Ptolemy\9040\031s composition}{\PrEn{70}Chapter Three}{Proof of the claim known as Ptolemy’s composition}{\PrAr{70}الفصل الثالث}{فى اقامة البرهان على الدعوى المعروفة بتركيب بطلميوس}
\Row{To prove the mood of the first claim known as composition, all Ptolemy did was extend two pillars of the cutting figure given for composition to a half circle, forming another cutting figure. The separation claim in the new figure then establishes the composition claim in the given figure. For example, let the given cutting figure be \Pt{BAGZ}. The composition claim in it is that the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{GD}.}{اقتصر بطلميوس فى اقامة البرهان على الضرب المعروف بالتركيب من الدعوى الاولى على ان اخرج ركنين من القطاع المفروض للتركيب الى نصف الدور حتى حدث قطاع اخر وتبين بدعوى التفصيل فيه دعوى التركيب فى القطاع المفروض مثاله ليكن القطاع المفروض قطاع \Over{باجز} ودعوى التركيب فيه ان يقال نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد}}
\Row{Proof: Extend each of the pillars \Pt{BA} and \Pt{BE} until they meet at \Pt{H} when each reaches a half circle. By what was shown in the preceding chapter, in the resulting cutting figure \Pt{GDHE} the ratio of the sine of arc \Pt{HA} to the sine of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{HE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{GD}. Since the sine of arc \Pt{HA} is exactly the sine of arc \Pt{BA}, and the sine of arc \Pt{HE} is exactly the sine of arc \Pt{BE}, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{GD}. And that is what we wanted.}{برهانه يخرج كل واحد من ركنى \Over{با} \Over{به} الى ان يتلاقيا عند تمام نصف الدور على \Over{ح} فيكون بحكم البيان المذكور فى الفصل المتقدم فى قطاع \Over{جدحه} الحادث نسبة جيب قوس \Over{حا} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{حه} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} ولكون جيب قوس \Over{حا} هو جيب قوس \Over{با} بعينه وجيب قوس \Over{حه} هو جيب قوس \Over{به} بعينه تكون نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وذلك ما اردناه}
\Row{This much is enough here. But the aim of this treatise is to cover all the moods of the claims and proofs about this figure and give a full account of its variations. So we must also give the proof here according to the general rule for proofs about this figure, so that the account is complete and of a piece, inshallah.}{فهذا القدر كاف فى هذا الموضع الا انه لما كان الغرض فى هذه الرسالة استيعاب ضروب الدعاوى والبراهين المتعلقة بهذا الشكل واستيفآء بيان اختلافاته وجب علينا ان نورد البرهان ههنا ايضا بحسب القانون \PrAr{71}الكلى فى اقامة البراهين على هذا الشكل حتى يكون الكلام فيه تاما متناسبا ان شاء اللّه تعالى}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{70}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{377}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{70}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{377}}}\hfil}\vskip 2pt}}
\Row{\PrEn{71}Let us draw the figure again. Since the composition claim compounds the ratio of the sines of arcs \Pt{BA} and \Pt{AD}, the idle pillar is \Pt{AEG} and the idle triangle is \Pt{BDZ}. Draw the chords of the triangle and the radii of the pillar, namely \Pt{HA}, \Pt{HE}, and \Pt{HG}, as usual. The rule for the proof is to look at where chord \Pt{BD} meets radius \Pt{HA}, where chord \Pt{BZ} meets radius \Pt{HE}, and where \Pt{DZ} meets radius \Pt{HG}, so as to complete the plane cutting figure.}{\PrAr{71}فلنعد الشكل ونقول لما كانت دعوى التركيب هى تأليف نسبة جيبى قوسى \Over{با} \Over{اد} كان الركن المعطل \Over{اهج} والمثلث المعطل \Over{بدز} فلنصل اوتار المثلث وانصاف اقطار الركن اعنى \Over{حا} \Over{حه} \Over{حج} كما هى العادة وكان قانون البرهان ان نعتبر تلاقى وتر \Over{بد} ونصف قطر \Over{حا} وتلاقى وتر \Over{بز} ونصف قطر \Over{حه} وتلاقى \Over{دز} ونصف قطر \Over{حج} حتى يتم القطاع السطحى}
\Row{There are just three possibilities for each chord and its paired radius: they meet on the circumference side of the radius, they meet on the center side, or they are parallel. Since there are three chords, the number of ways of taking them all together is three times three times three, or twenty-seven.}{وحالة كل وتر مع نصف القطر الذى قرينه لا يخلو من ثلثة اوجه اما ان يتلاقيا فى جهة المحيط من انصاف الاقطار او فى جهة المركز واما ان يتوازيا ولكون الاوتار ثلثة يكون عدد اعتبار الجميع ما يحصل من ضرب ثلثة فى ثلثة فى ثلثة وهو سبعة وعشرون}
\Row{But not all of these cases can occur. For chord \Pt{BD} and diameter \Pt{HA} meet\EnNote{He calls the lines from the center of the sphere now radii, now diameters, here and in what follows.} on the side of \Pt{A} only when the sine of \Pt{AB} is greater than the sine of \Pt{AD}, and on the side of \Pt{B} when it is smaller. They are parallel when the two sines are equal. The same holds for the others. One of the twenty-seven cases is that \Pt{BD} meets its paired diameter on the side of \Pt{D}, \Pt{DZ} meets its own on the side of \Pt{Z}, and \Pt{ZB} meets its own on the side of \Pt{B}. This is impossible, because it would make the distance of \Pt{B} from the plane of circle \Pt{AEG} greater than something that is already greater than it.}{لكن جميع هذه الوجوه ليس بممكن الوقوع وذلك لان تلاقى وتر \Over{بد} وقطر \Over{حا}\ArNote{يسمّي المصنف الخطوط الخارجة من مركز الكرة تارة أنصاف أقطار وتارة أقطارا، هنا وفيما يأتي.} انما يكون فى جهة \Over{ا} اذا كان جيب \Over{اب} اعظم من جيب \Over{اد} وفى جهة \Over{ب} اذا كان اصغر منه وتوازيهما اذا تساويا وكذلك فى البواقى واحد الوجوه السبعة والعشرين ان يكون التلاقى بين \Over{بد} وقرينه من الاقطار فى جهة \Over{د} وبين \Over{دز} وقرينه فى جهة \Over{ز} وبين \Over{زب} وقرينه فى جهة \Over{ب} وهذا محال لانه يقتضى ان يكون بعد \Over{ب} من سطح دائرة \Over{اهج} اعظم مما هو اعظم منه}
\Row{To see why, let us first give a lemma. Let circle \Pt{ABG} be a great circle on the surface of a sphere, and let \Pt{ADG}, also a great circle, cut it at angles that are not right. Let \Pt{AD} and \Pt{AE} be two arcs with unequal sines; say the sine of \Pt{AD} is greater than the sine of \Pt{AE}. I say that the distance of point \Pt{D} from the plane of circle \Pt{ABG} is greater than the distance of \Pt{E} from it.}{ولنقدم \PrAr{72}لبيان ذلك مقدمة وهى هذه لتكن دائرة \Over{ابج} من العظام فى سطح كرة وليقطعها \Over{ادج} ايضا من العظام على غير زوايا قائمة وليكن \Over{اد} \Over{اه} قوسين مختلفى الجيب مثلا جيب \Over{اد} اعظم من جيب \Over{اه} اقول فبعد نقطة \Over{د} عن سطح دائرة \Over{ابج} يكون اعظم من بعد \Over{ه} عنها}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{71}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{379}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{71}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{379}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{380}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{380}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{71}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{379}}}\hfil \vtop{\kern0pt\hbox{\LatFig{380}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{72}Proof: Draw \Pt{AG}, the line the two circles have in common. From points \Pt{D} and \Pt{E} draw perpendiculars \Pt{DZ} and \Pt{EH} to it. They are parallel. From the same points draw perpendiculars \Pt{DT} and \Pt{EK} to the plane of circle \Pt{ABG}. These too are parallel. Angles \Pt{HEK} and \Pt{ZDT} are equal because the sides that enclose them are parallel. Draw \Pt{TZ} and \Pt{KH}, forming the similar triangles \Pt{DTZ} and \Pt{EKH}. Since \Pt{DZ} is greater than \Pt{EH}, perpendicular \Pt{DT} is greater than perpendicular \Pt{EK}. So the distance of point \Pt{D} from the plane of circle \Pt{ABG} is greater than the distance of point \Pt{E} from it, and that is what we wanted.}{\PrAr{72}برهانه نصل \Over{اج} وهو الفصل المشترك بين الدائرتين ويخرج من نقطتى \Over{ده} عمودى \Over{دز} \Over{هح} عليه فيكونان متوازيين ومنهما ايضا على سطح دائرة \Over{ابج} عمودى \Over{دط} \Over{هك} وهما ايضا متوازيان ويكون زاويتا \Over{حهك} \Over{زدط} متساويتين لتوازى الاضلاع المحيطة بهما ونصل \Over{طز} \Over{كح} فيحدث مثلثا \Over{دطز} \Over{هكح} المتشابهان ولكون \Over{دز} اعظم من \Over{هح} يكون عمود \Over{دط} اعظم من عمود \Over{هك} فاذن بعد نقطة \Over{د} عن سطح دائرة \Over{ابج} اعظم من بعد نقطة \Over{ه} عنها وذلك ما اردناه}
\Row{With that lemma in place, draw the figure again, complete the circle of the idle pillar, and extend the arcs of the idle triangle to it. Let them meet it at points \Pt{N}, \Pt{S}, and \Pt{O}. If chord \Pt{BD} meets its paired diameter on the side of \Pt{D}, then point \Pt{B} is farther from the plane of circle \Pt{AGN} than point \Pt{D} is. If chord \Pt{DZ} then meets its paired diameter on the side of \Pt{Z}, point \Pt{D} is farther away than point \Pt{Z}. So the distance of point \Pt{B} is all the greater than that of point \Pt{Z}. If \Pt{ZB} then meets its paired diameter on the side of \Pt{B}, the distance of point \Pt{Z} is greater than that of point \Pt{B}, which was greater than it. That is absurd.}{وبعد تقديم هذه المقدمة نعيد الشكل ونتمم دائرة الركن المعطل ونخرج قسى المثلث المعطل اليها ولتلاقيها على نقط \Over{نسع} فاذا كان التلاقى بين وتر \Over{بد} وقرينه من الاقطار فى جهة \Over{د} كان بعد نقطة \Over{ب} عن سطح دائرة \Over{اجن} اعظم من بعد نقطة \Over{د} عنها ثم اذا كان التلاقى بين وتر \Over{دز} وقرينه فى جهة \Over{ز} كان بعد نقطة \Over{د} اعظم من بعد نقطة \Over{ز} فبعد نقطة \Over{ب} اعظم كثيرا من بعد نقطة \Over{ز} ثم اذا كان التلاقى بين \Over{زب} وقرينه فى جهة \Over{ب} كان بعد نقطة \Over{ز} اعظم من بعد نقطة \Over{ب} الذى كان اعظم منه هذا خلف}
\Row{With that established, I say that the possible cases out of the twenty-seven amount to just thirteen. The rest cannot occur. For the distances of the three points \Pt{B}, \Pt{D}, and \Pt{Z} from the plane of circle \Pt{AGN} are either all different, or only two are equal, or all are equal. This gives three classes.}{واذا تبين هذا فنقول الوجوه الممكنة من السبعة والعشرين ثلثة عشر وجها فقط والباقى محال الوقوع وذلك ان ابعاد نقط \Over{بدز} الثلث عن سطح دائرة \Over{اجن} اما ان تكون مختلفة واما ان يكون اثنان منها متساويان فقط واما ان تكون جميعها \PrAr{73}متساوية وهذه ثلثة اقسام}
\Row{The first class contains just six kinds. Each point can be farther away than the other two, and, given that it is farther away, either of the other two can be farther away than the one left over. That makes six cases. The chord and radius necessarily meet, when extended, toward the point whose distance is smaller. As the sides on which they meet vary, so do the triangles and quadrilaterals enclosed by circle \Pt{AGN} that make up the cutting figure. All the cutting figures have the idle triangle, namely triangle \Pt{BDZ}, in common, and some share other triangles and quadrilaterals with one another. The angles of the idle triangle change roles too: sometimes this one is first, that one second, and the remaining one shared, and sometimes the other way around. The rule is that the farthest is always the first, the middle one the second, and the nearest the shared one. We have put them all in this table.\EnNote{A footnote of the edition of 1891, from the Persian version: “For instance, if the distance of \Pt{B} is greater than the other two, the distance of \Pt{D} is either greater or smaller than that of \Pt{Z}. Those are two cases. Likewise, if the distance of \Pt{Z} is greater than the other two, there are two cases, and the same holds if the distance of \Pt{D} is greater than the other two. This gives six cases.”}}{اما القسم الاول فينحصر فى ستة انواع وذلك ان كل نقطة منها يمكن ان تكون ابعد من الاخرين وعلى تقدير كونها ابعد فكل واحد من الاخرين يمكن ان يكون ابعد من الباقى فتصير الاقسام ستة ولما وجب ان يقع التلاقى بين الوتر ونصف القطر اذا اخرجا فى جهة النقطة التى يكون بعدها اصغر وبحسب اختلاف جهات التلاقى يختلف وقوع القطاع فى المثلثات والمربعات التى تشملها دائرة \Over{اجن} وان كان للكل مشترك فى المثلث المعطل اعنى مثلث \Over{بدز} ويشارك البعض البعض فى غيره من المثلثات والمربعات والمثلث المعطل ايضا تختلف زواياه فتكون تارة هذه اولى وتلك ثانية والباقية مشتركة وتارة بالعكس والضابط ان الابعد يكون ابدا هو الاول والاوسط هو الثانى والاقرب هو المشترك ونحن وضعناها جميعا فى جدول هى هذه\ArNote{حاشية في طبعة ١٨٩١ منقولة من النسخة الفارسية: »مثلا ان كان بعد \Over{ب} اعظم من البعدين الاخرين فحينئذ بعد \Over{د} اعظم من \Over{ز} او اصغر وهذان اختلافان وهكذا \Sr{}ان\Sl{} كان بعد \Over{ز} اعظم من البعدين الاخرين فيحصل اختلافان وكذا ان كان بعد \Over{د} اعظم من البعدين الاخرين فيحصل ست اختلافات«.}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{72}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{382}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{72}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{382}}}\hfil}\vskip 2pt}}
\RowC{\vskip 3pt\noindent \strut \PrEn{73}\par\nobreak\vskip-\baselineskip \FigE{{\TabE
\begin{tabular}{@{}ccccccc@{}}
\toprule
\TC{18.5}{Possible case no.}&\TC{14}{(1)}&\TC{9.9}{(2)}&\TC{9.9}{(3)}&\TC{9.9}{(4)}&\TC{9.9}{(5)}&\TC{9.9}{(6)}\\\midrule
\TC{18.5}{Farthest point}&\TC{14}{\Pt{B}}&\TC{9.9}{\Pt{B}}&\TC{9.9}{\Pt{Z}}&\TC{9.9}{\Pt{Z}}&\TC{9.9}{\Pt{D}}&\TC{9.9}{\Pt{D}}\\
\TC{18.5}{Middle point}&\TC{14}{\Pt{D}}&\TC{9.9}{\Pt{Z}}&\TC{9.9}{\Pt{B}}&\TC{9.9}{\Pt{D}}&\TC{9.9}{\Pt{B}}&\TC{9.9}{\Pt{Z}}\\
\TC{18.5}{Nearest point}&\TC{14}{\Pt{Z}}&\TC{9.9}{\Pt{D}}&\TC{9.9}{\Pt{D}}&\TC{9.9}{\Pt{B}}&\TC{9.9}{\Pt{Z}}&\TC{9.9}{\Pt{B}}\\
\TC{18.5}{Figure whose proof transfers to the given figure}&\TC{14}{The given figure itself, \Pt{AB}\Sl\Pt{GZ}\Sr{}}&\TC{9.9}{\Pt{ENBD}}&\TC{9.9}{\Pt{SZAD}}&\TC{9.9}{\Pt{NOZB}}&\TC{9.9}{\Pt{OEDZ}}&\TC{9.9}{\Pt{GDSB}}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{73}\par\nobreak\vskip-\baselineskip \FigA{{\TabA
\begin{tabular}{@{}ccccccc@{}}
\toprule
\TA{9.7}{)\Over{و}(}&\TA{9.7}{)\Over{ه}(}&\TA{9.7}{)\Over{د}(}&\TA{9.7}{)\Over{ج}(}&\TA{9.7}{)\Over{ب}(}&\TA{14}{)\Over{ا}(}&\TA{17.6}{عدد الاختلافات الممكنة}\\\midrule
\TA{9.7}{د}&\TA{9.7}{د}&\TA{9.7}{ز}&\TA{9.7}{ز}&\TA{9.7}{ب}&\TA{14}{ب}&\TA{17.6}{ابعد النقط}\\
\TA{9.7}{ز}&\TA{9.7}{ب}&\TA{9.7}{د}&\TA{9.7}{ب}&\TA{9.7}{ز}&\TA{14}{د}&\TA{17.6}{اوسط النقط}\\
\TA{9.7}{ب}&\TA{9.7}{ز}&\TA{9.7}{ب}&\TA{9.7}{د}&\TA{9.7}{د}&\TA{14}{ز}&\TA{17.6}{اقرب النقط}\\
\TA{9.7}{جدسب}&\TA{9.7}{عهدز}&\TA{9.7}{نعزب}&\TA{9.7}{سزاد}&\TA{9.7}{هنبد}&\TA{14}{المخصوص المفروض وهو \Over{اب}\Sr{}\Over{جز}\Sl{}}&\TA{17.6}{القطاع المخصوص بالبيان الذى ينقل منه البيان الى القطاع المفروض}\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\Row{The second class likewise contains just six kinds. The distances of two of the three points can be equal in three ways: either for points \Pt{B} and \Pt{D}, or for points \Pt{B} and \Pt{Z}, or for points \Pt{D} and \Pt{Z}. In each case the distance of the third point, which differs from theirs, is either greater or smaller, which gives six kinds. As for the third point, if its distance is greater, it must be the vertex of the first angle; if its distance is smaller, it must be the vertex of the shared angle. Of the two points at equal distances, on the first assumption one is second and the other shared, or the other way around. On the second assumption one is first and the other second, or the other way around. The cutting figure for which we prove the claim varies with the order of those two points. So in each case there are two cutting figures that share something besides the idle triangle that all of them have in common. On the first assumption they share a quadrilateral and differ in two triangles. On the second they share a triangle and differ in two quadrilaterals. We have put them in this table.}{واما القسم الثانى فينحصر ايضا فى ستة انواع وذلك ان تساوى بعدى نقطتين من النقط الثلث يكون على ثلثة اوجه وانه يقع اما بين نقطتى \Over{ب} \Over{د} واما بين نقطتى \Over{ب} \Over{ز} واما بين نقطتى \Over{د} \Over{ز} وفى كل وجه يكون بعد الثالثة المخالفة بعدها \PrAr{74}اما اعظم واما اصغر فتصير الاقسام ستة واما الثالثة فان كان بعدها اعظم وجب ان تكون هى نقطة الزاوية الاولى وان كان اصغر وجب ان تكون هى الزاوية المشتركة واما المتساويتا البعد فعلى التقدير الاول يكون احديهما ثانية والاخرى مشتركة او على البدل وعلى التقدير الثانى يكون احديهما اولى والاخرى ثانية او على البدل ويختلف القطاع المخصوص بالبيان بحسب اختلافهما فيكون لكل وجه قطاعان مشتركان بعد المثلث المعطل الذى يشترك فيه الجميع اما على التقدير الاول ففى مربع ويختلفان بمثلثين واما على التقدير الثانى ففى مثلث ويختلفان بمربعين ونحن وضعناها فى جدول هى هذه}
\RowC{\vskip 3pt\noindent \FigE{{\TabE
\begin{tabular}{@{}cccccc@{}}
\toprule
\multirow{2}{*}{\TC{12}{Possible case no.}}&\multirow{2}{*}{\TC{19}{Farthest point, at the first angle}}&\multicolumn{2}{c}{\TC{22}{Equally distant points}}&\multirow{2}{*}{\TC{14}{Figure proved first}}&\multirow{2}{*}{\TC{14}{Case that shares this figure}}\rule[-4pt]{0pt}{15pt}\\\cmidrule(lr){3-4}
&&\TC{11}{Second}&\TC{11}{Shared}&&\rule[-4pt]{0pt}{15pt}\\\midrule
\multirow{2}{*}{\TC{12}{(1)}}&\multirow{2}{*}{\TC{19}{\Pt{B}}}&\TC{11}{\Pt{D}}&\TC{11}{\Pt{Z}}&\TC{14}{\Pt{ABGZ}}&\TC{14}{(6)}\\
&&\TC{11}{\Pt{Z}}&\TC{11}{\Pt{D}}&\TC{14}{\Pt{ENBD}}&\TC{14}{(5)}\\
\multirow{2}{*}{\TC{12}{(2)}}&\multirow{2}{*}{\TC{19}{\Pt{D}}}&\TC{11}{\Pt{B}}&\TC{11}{\Pt{Z}}&\TC{14}{\Pt{GDSB}}&\TC{14}{(4)}\\
&&\TC{11}{\Pt{Z}}&\TC{11}{\Pt{B}}&\TC{14}{\Pt{OEDZ}}&\TC{14}{(6)}\\
\multirow{2}{*}{\TC{12}{(3)}}&\multirow{2}{*}{\TC{19}{\Pt{Z}}}&\TC{11}{\Pt{B}}&\TC{11}{\Pt{D}}&\TC{14}{\Pt{SZAD}}&\TC{14}{(5)}\\
&&\TC{11}{\Pt{D}}&\TC{11}{\Pt{B}}&\TC{14}{\Pt{NOZB}}&\TC{14}{(4)}\\\midrule
\multirow{2}{*}{\TC{12}{Possible case no.}}&\multirow{2}{*}{\TC{19}{Nearest point, at the shared angle}}&\multicolumn{2}{c}{\TC{22}{Equally distant points}}&\multirow{2}{*}{\TC{14}{Figure proved first}}&\multirow{2}{*}{\TC{14}{Case that shares this figure}}\rule[-4pt]{0pt}{15pt}\\
&&\TC{11}{First}&\TC{11}{Second}&&\rule[-4pt]{0pt}{15pt}\\\midrule
\multirow{2}{*}{\TC{12}{(4)}}&\multirow{2}{*}{\TC{19}{\Pt{B}}}&\TC{11}{\Pt{D}}&\TC{11}{\Pt{Z}}&\TC{14}{\Pt{GDSB}}&\TC{14}{(2)}\\
&&\TC{11}{\Pt{Z}}&\TC{11}{\Pt{D}}&\TC{14}{\Pt{NOZB}}&\TC{14}{(3)}\\
\multirow{2}{*}{\TC{12}{(5)}}&\multirow{2}{*}{\TC{19}{\Pt{D}}}&\TC{11}{\Pt{Z}}&\TC{11}{\Pt{B}}&\TC{14}{\Pt{SZAD}}&\TC{14}{(3)}\\
&&\TC{11}{\Pt{B}}&\TC{11}{\Pt{Z}}&\TC{14}{\Pt{ENBD}}&\TC{14}{(1)}\\
\multirow{2}{*}{\TC{12}{(6)}}&\multirow{2}{*}{\TC{19}{\Pt{Z}}}&\TC{11}{\Pt{D}}&\TC{11}{\Pt{B}}&\TC{14}{\Pt{OEDZ}}&\TC{14}{(2)}\\
&&\TC{11}{\Pt{B}}&\TC{11}{\Pt{D}}&\TC{14}{\Pt{ABGZ}}&\TC{14}{(1)}\\
\bottomrule
\end{tabular}}}\vskip 3pt}{\vskip 3pt\noindent \FigA{{\TabA
\begin{tabular}{@{}cccccc@{}}
\toprule
\multirow{2}{*}{\TA{13}{\fontsize{9.8}{12.74}\selectfont المشارك فى هذه القطاعات}}&\multirow{2}{*}{\TA{12.5}{\fontsize{9.8}{12.74}\selectfont القطاع المخصوص}}&\multicolumn{2}{c}{\TA{25.5}{\fontsize{9.8}{12.74}\selectfont المتساويتا البعد}}&\multirow{2}{*}{\TA{16}{\fontsize{9.8}{12.74}\selectfont ابعد النقط وهى الزاوية الاولى}}&\multirow{2}{*}{\TA{13}{\fontsize{9.8}{12.74}\selectfont عدد الاختلافات الممكنة}}\rule[-8pt]{0pt}{21pt}\\\cmidrule(lr){3-4}
&&\TA{14}{\fontsize{9.8}{12.74}\selectfont المشتركة}&\TA{11.5}{\fontsize{9.8}{12.74}\selectfont الثانية}&&\rule[-8pt]{0pt}{21pt}\\\midrule
\TA{13}{)\Over{و}(}&\TA{12.5}{ابجز}&\TA{14}{ز}&\TA{11.5}{د}&\multirow{2}{*}{\TA{16}{ب}}&\multirow{2}{*}{\TA{13}{)\Over{ا}(}}\\
\TA{13}{)\Over{ه}(}&\TA{12.5}{هنبد}&\TA{14}{د}&\TA{11.5}{ز}&&\\
\TA{13}{)\Over{د}(}&\TA{12.5}{جدسب}&\TA{14}{ز}&\TA{11.5}{ب}&\multirow{2}{*}{\TA{16}{د}}&\multirow{2}{*}{\TA{13}{)\Over{ب}(}}\\
\TA{13}{)\Over{و}(}&\TA{12.5}{عهدز}&\TA{14}{ب}&\TA{11.5}{ز}&&\\
\TA{13}{)\Over{ه}(}&\TA{12.5}{سزاد}&\TA{14}{د}&\TA{11.5}{ب}&\multirow{2}{*}{\TA{16}{ز}}&\multirow{2}{*}{\TA{13}{)\Over{ج}(}}\\
\TA{13}{)\Over{د}(}&\TA{12.5}{نعزب}&\TA{14}{ب}&\TA{11.5}{د}&&\\\midrule
\multirow{2}{*}{\TA{13}{المشارك فى هذه القطاعات}}&\multirow{2}{*}{\TA{12.5}{القطاع المخصوص}}&\multicolumn{2}{c}{\TA{25.5}{المتساويتا البعد}}&\multirow{2}{*}{\TA{16}{اقرب النقط وهى المشتركة}}&\multirow{2}{*}{\TA{13}{عدد الاختلافات الممكنة}}\rule[-8pt]{0pt}{21pt}\\
&&\TA{14}{الثانية}&\TA{11.5}{الاولى}&&\rule[-8pt]{0pt}{21pt}\\\midrule
\TA{13}{)\Over{ب}(}&\TA{12.5}{جدسب}&\TA{14}{ز}&\TA{11.5}{د}&\multirow{2}{*}{\TA{16}{ب}}&\multirow{2}{*}{\TA{13}{)\Over{د}(}}\\
\TA{13}{)\Over{ج}(}&\TA{12.5}{نعزب}&\TA{14}{د}&\TA{11.5}{ز}&&\\
\TA{13}{)\Over{ج}(}&\TA{12.5}{سزاد}&\TA{14}{ب}&\TA{11.5}{ز}&\multirow{2}{*}{\TA{16}{د}}&\multirow{2}{*}{\TA{13}{)\Over{ه}(}}\\
\TA{13}{)\Over{ا}(}&\TA{12.5}{هنبد}&\TA{14}{ز}&\TA{11.5}{ب}&&\\
\TA{13}{)\Over{ب}(}&\TA{12.5}{عهدز}&\TA{14}{ب}&\TA{11.5}{د}&\multirow{2}{*}{\TA{16}{ز}}&\multirow{2}{*}{\TA{13}{)\Over{و}(}}\\
\TA{13}{)\Over{ا}(}&\TA{12.5}{ابجز}&\TA{14}{د}&\TA{11.5}{ب}&&\\
\bottomrule
\end{tabular}}}\vskip 3pt}
\Row{\PrEn{75}The third class has just one kind: the distances of the three points \Pt{B}, \Pt{D}, and \Pt{Z} from the plane of the idle circle \Pt{AGN} are all equal. Let us now prove these thirteen kinds \Sl{}one by\Sr{} one.}{\PrAr{75}واما القسم الثالث فنوع واحد وهو ان يكون ابعاد نقط \Over{ب} \Over{د} \Over{ز} الثلث عن سطح دائرة \Over{اجن} المعطل متساوية ولنشتغل ببيان واحد \Sr{}واحد\Sl{} من هذه الانواع الثلثة عشر}
\Row{Take the first of the first six kinds. Here the cutting figure for which we prove the claim is the given one, the cutting figure \Pt{ABGZ}. Let us draw it again by itself. The claim in it is that the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of \Pt{GD}.}{فنقول اما النوع الاول من الستة الاولى وهو ان يكون القطاع المخصوص بالبيان هو المفروض وهو قطاع \Over{ابجز} ولنعده وحده والدعوى فيه ان نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن جيب قوس \Over{زج} الى جيب \Over{جد}}
\Row{Proof: We have already seen that the distance of point \Pt{B} from circle \Pt{GEA} of the idle pillar is greater than the distance of \Pt{Z}. Draw the chords of the idle triangle \Pt{BDZ}. Let \Pt{H} be the center and join it to the points \Pt{A}, \Pt{E}, and \Pt{G} on the idle pillar. Extend the radii \Pt{HA}, \Pt{HE}, and \Pt{HG} and the chords until they meet. Then chord \Pt{BD} and radius \Pt{AH} necessarily meet on the side of \Pt{A}, say at \Pt{T}; chord \Pt{BZ} and radius \Pt{EH} meet on the side of \Pt{E}, say at \Pt{K}; and chord \Pt{DZ} and radius \Pt{HG} meet on the side of \Pt{G}, say at \Pt{L}.}{برهانه وقد مر ان \Sr{}بعد\Sl{} نقطة \Over{ب} من دائرة \Over{جها} \Sr{}الركن\Sl{} المعطل اعظم من بعد \Over{ز} فنصل اوتار مثلث \Over{بدز} المعطل وليكن المركز \Over{ح} ونصل بينه وبين نقط \Over{اهج} من الركن المعطل ونخرج انصاف اقطار \Over{حا} \Over{حه} \Over{حج} والاوتار الى ان تتلاقى فيكون بالضرورة يتلاقى وتر \Over{بد} ونصف قطر \Over{اح} فى جهة \Over{ا} وليكن عند \Over{ط} وتلاقى وتر \Over{بز} ونصف قطر \Over{هح} فى جهة \Over{ه} وليكن عند \Over{ك} وتلاقى \PrAr{76}وتر \Over{دز} ونصف قطر \Over{حج} فى جهة \Over{ج} وليكن عند \Over{ل}}
\Row{Since points \Pt{T}, \Pt{K}, and \Pt{L} lie in the plane of the chords of the idle triangle and in the plane of the circle of the idle pillar, they all lie on the line the planes have in common, the straight line \Pt{TKL}. Draw it to complete the plane cutting figure \Pt{BTLZ}. In that figure the ratio of \Pt{BT} to \Pt{TD}, that is, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AD}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ}, and the ratio of \Pt{ZL} to \Pt{LD}, that is, the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{GD}. That is what was sought.}{ولكون نقط \Over{ط} \Over{ك} \Over{ل} فى سطحى اوتار المثلث المعطل ودائرة المعطل وتكون جميعاً على فصلهما المشترك وهو خط \Over{طكل} المستقيم ولنرسمه فيتم به قطاع \Over{بطلز} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة \Over{بك} الى \Over{كز} اعنى جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة \Over{زل} الى \Over{لد} اعنى نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{75}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.982}{\LatFig{389}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{75}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.982}{\ArFig{389}}}}\hfil}\vskip 2pt}}
\Row{\PrEn{76}In the second of these kinds, \Pt{B} is farthest, \Pt{Z} is in the middle, and \Pt{D} is nearest. The cutting figure for which we prove the claim is \Pt{ENBD}. Draw it alongside the given cutting figure and extend the chords and radii as we explained. This gives the plane cutting figure \Pt{KLBD}. In it the ratio of \Pt{BT} to \Pt{TD}, that is, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{DA}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ}, and the ratio of \Pt{ZL} to \Pt{LD}, that is, the ratio of the sine of arc \Pt{ZN} to the sine of arc \Pt{ND}. Since \Pt{ZN} is the complement of \Pt{ZG} to the half circle and \Pt{ND} is the complement of \Pt{DG}, and each has the same sine as its complement, when we transfer the proof to the given cutting figure \Pt{ABGZ}, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{DG}. That is what was sought.}{\PrAr{76}واما النوع الثانى منها وهو ان يكون ابعد النقط \Over{ب} واوسطها \Over{ز} واقربها \Over{د} والقطاع المخصوص بالبيان \Over{هنبد} فلنرسمه مع القطاع المفروض وتخرج الاوتار وانصاف الاقطار كما بينا فيحدث قطاع \Over{كلبد} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{دا} مؤلفة من نسبة \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة \Over{زل} الى \Over{لد} اعنى نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند} ولكون \Over{زن} تمام \Over{زج} من نصف الدور و \Over{ند} تمام \Over{دج} وجيب كل واحدة منهما مساو لجيب تمامه فاذا نقلنا البيان الى قطاع \Over{ابجز} المفروض كانت نسبة جيب قوس \Over{با} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{دج} وهو المطلوب}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{391}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{391}}}\hfil}\vskip 2pt}}
\Row{In the third of these kinds, \Pt{Z} is farthest and \Pt{D} is nearest. Draw the cutting figure \Pt{SZAD}, for which we prove the claim, alongside the given cutting figure, and extend the chords and radii. This gives the plane cutting figure \Pt{KZLD}. In it the ratio of \Pt{BL} to \Pt{LD}, that is, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{AD}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, the ratio of the sine of arc \Pt{BS} to the sine of arc \Pt{SZ}, and the ratio of \Pt{ZT} to \Pt{TD}, that is, the ratio of the sine of arc \Pt{ZN} to the sine of arc \Pt{ND}. But \Pt{BS} is the complement of \Pt{BE}, \Pt{ZS} is the complement of \Pt{ZE}, \Pt{ZN} is the complement of \Pt{ZG}, and \Pt{ND} is the complement of \Pt{DG}. So when we transfer the proof to the given cutting figure, the ratio of the sine of arc \Pt{BA} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to the sine of arc \Pt{GD}. That is what was sought.}{واما فى النوع الثالث منها وهو ان يكون \Over{ز} ابعد النقط و \Over{د} اقربها فلنرسم قطاع \Over{سزاد} المخصوص بالبيان مع القطاع المفروض واخرجنا الاوتار وانصاف الاقطار فيحدث قطاع \Over{كزلد} السطحى وتكون فيه نسبة \Over{بل} الى \Over{لد} \PrAr{77}اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} ومن نسبة \Over{زط} الى \Over{طد} اعنى نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند} ولكن \Over{بس} تمام \Over{به} و \Over{زس} تمام \Over{زه} و \Over{زن} تمام \Over{زج} و \Over{ند} تمام \Over{دج} فاذا نقلنا البيان الى القطاع المفروض كانت نسبة جيب قوس \Over{با} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{393}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{393}}}\hfil}\vskip 2pt}}
\Row{In the fourth kind, \Pt{Z} is the farthest point and \Pt{B} the nearest. Let us draw the cutting figure \Pt{NOZB} chosen for the proof together with the given figure, and draw the chords and radii. This gives the plane cutting figure \Pt{LTZB}. In it the ratio of \Pt{BT} to \Pt{TD}, that is, of the sine of arc \Pt{BO} to that of arc \Pt{OD}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, of the sine of arc \Pt{BS} to that of arc \Pt{SZ}, and the ratio of \Pt{ZL} to \Pt{LD}, that is, of the sine of arc \Pt{ZN} to that of arc \Pt{ND}.}{واما فى النوع الرابع وهو ان يكون \Over{ز} ابعد النقط و \Over{ب} اقربها فلنرسم قطاع \Over{نعزب} المخصوص بالبيان مع القطاع المفروض ويخرج الاوتار وانصاف الاقطار فيحدث قطاع \Over{لطزب} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} مؤلفة من \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} ومن نسبة \Over{زل} الى \Over{لد} اعنى نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند}}
\Row{Since \Pt{BO} is the complement of \Pt{BA} to a half circle, \Pt{OD} of \Pt{DA}, \Pt{BS} of \Pt{BE}, \Pt{SZ} of \Pt{ZE}, \Pt{ZN} of \Pt{ZG}, and \Pt{ND} of \Pt{DG}, when we transfer the proof to the given cutting figure \Pt{ABGZ}, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ولكون \Over{بع} تمام \Over{با} و \Over{عد} تمام \Over{دا} و \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} و \Over{زن} تمام \Over{زج} و \Over{ند} تمام \Over{دج} فاذا نقلنا البيان الى قطاع \Over{ابجز} المفروض كانت نسبة جيب قوس \Over{با} \PrAr{78}الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{77}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{395}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{77}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{395}}}\hfil}\vskip 2pt}}
\Row{\PrEn{78}In the fifth kind, \Pt{D} is the farthest point and \Pt{Z} the nearest. Let us draw the cutting figure \Pt{OEDZ} chosen for the proof together with the given figure, and draw the chords and radii. This gives the plane cutting figure \Pt{TKDZ}. In it the ratio of \Pt{BT} to \Pt{TD}, that is, of the sine of arc \Pt{BO} to that of arc \Pt{OD}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, of the sine of arc \Pt{BE} to that of arc \Pt{EZ}, and the ratio of \Pt{ZL} to \Pt{LD}, \Sl{}that is, of the sine of arc\Sr{} \Pt{ZG} to that of arc \Pt{GD}. Since \Pt{BO} is the complement of \Pt{BA} to a half circle and \Pt{OD} of \Pt{DA}, in the given cutting figure the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to the sine of \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{\PrAr{78}واما فى النوع الخامس وهو ان يكون \Over{د} ابعد النقط و \Over{ز} اقربها فلنرسم قطاع \Over{عهدز} المخصوص بالبيان مع القطاع المفروض ونخرج الاوتار وانصاف الاقطار فيحدث قطاع \Over{طكدز} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} مؤلفة من نسبة \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة \Over{زل} الى \Over{لد} \Sr{}اعنى نسبة جيب قوس\Sl{} \Over{زج} الى جيب قوس \Over{جد} ويكون \Over{بع} تمام \Over{با} و \Over{عد} تمام \Over{دا} كانت فى القطاع المفروض نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{397}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{397}}}\hfil}\vskip 2pt}}
\Row{In the sixth kind, \Pt{D} is the farthest point and \Pt{B} the nearest. Let us draw the cutting figure \Pt{GDSB} chosen for the proof together with the given cutting figure \Pt{ABGZ}, and draw the chords and radii. This gives the plane cutting figure \Pt{DLKB}. In it the ratio of \Pt{BT} to \Pt{TD}, that is, of the sine of arc \Pt{BO} to that of arc \Pt{DO}, is compounded of the ratio of \Pt{BK} to \Pt{KZ}, that is, of the sine of arc \Pt{BS} to that of arc \Pt{SZ}, and the ratio of \Pt{ZL} to \Pt{LD}, that is, of the sine of arc \Pt{ZG}, to the sine of arc \Pt{GD}.}{واما النوع السادس وهو ان يكون \Over{د} ابعد النقط و \Over{ب} اقربها فلنرسم قطاع \Over{جدسب} المخصوص بالبيان مع قطاع \Over{ابجز} المفروض ونخرج الاوتار وانصاف الاقطار فيحدث قطاع \Over{دلكب} السطحى ويكون فيه نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{بع} الى جيب قوس \Over{دع} مؤلفة من نسبة \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} ومن نسبة \Over{زل} الى \Over{لد} اعنى نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد}}
\Row{Since \Pt{BO} is the complement of \Pt{BA} to a half circle, \Pt{OD} of \Pt{DA}, \Pt{BS} of \Pt{BE}, and \Pt{SZ} of \Pt{ZE}, when we transfer the proof to the given cutting figure, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{ZE} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ولكون \Over{بع} تمام \Over{با} و \Over{عد} تمام \Over{دا} و \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} و اذا نقلنا البيان الى القطاع المفروض كانت نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} \PrAr{79}مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\Row{In the first of the six kinds in the second class, point \Pt{B} is farther away than the two equally distant points \Pt{Z} and \Pt{D}. The cutting figure chosen for the proof is either the given cutting figure \Pt{ABGZ} itself or the cutting figure \Pt{ENBD}. In both we draw the chords of the idle triangle and the radii of the idle pillar. In the first cutting figure the chord \Pt{BD} and the radius \Pt{HA} meet at \Pt{T}, and the chord \Pt{BZ} and the radius \Pt{HE} meet at \Pt{K}. Draw \Pt{TK}.}{واما فى النوع الاول من الانواع الستة الواقعة فى القسم الثانى وهو ان تكون نقطة \Over{ب} ابعد من نقطتى \Over{ز} \Over{د} المتساويتى البعد ويكون القطاع المخصوص بالبيان اما قطاع \Over{ابجز} المفروض بعينه واما قطاع \Over{هنبد} ونخرج منهما اوتار المثلث المعطل وانصاف اقطار الركن المعطل فيتلاقى فى القطاع الاول وتر \Over{بد} ونصف قطر \Over{حا} على \Over{ط} ووتر \Over{بز} ونصف قطر \Over{حه} على \Over{ك} ونصل \Over{طك}}
\Row{Since the distances of the two points \Pt{D} and \Pt{Z} from the plane of circle \Pt{AEG}, that is, the perpendiculars dropped from them to that plane, are equal, the chord \Pt{DZ} cannot meet the plane. And since the chord \Pt{DZ} and the radius \Pt{HG} lie in the same plane, the plane of circle \Pt{DZG}, and cannot meet, they are parallel. The two points \Pt{T} and \Pt{K} lie in the planes of both the idle triangle and the idle circle, so the line joining them is the line those planes have in common. It is parallel to \Pt{DZ}, which lies with it in the plane of the idle triangle.}{ولكون بعدى \Over{دز} من سطح دائرة \Over{اهج} اعنى العمودين الواقعين منهما عليه متساويين يمتنع ان يتلاقى وتر \Over{دز} ذلك السطح ولكون وتر \Over{دز} ونصف قطر \Over{حج} معا فى سطح واحد وهو سطح دائرة \Over{دزج} وامتناع ملاقاتهما يكونان متوازيين ولوقوع نقطتى \Over{طك} فى سطحى المثلث والدائرة المعطلين يكون \PrAr{80}الخط الواصل بينهما فصلا مشتركا بينهما ومتوازيا لـ\Over{دز} الكائن معه فى سطح المثلث المعطل}
\Row{First, the line \Pt{DZ} cannot meet the plane of the idle circle. Second, \Pt{TK} is parallel to \Pt{HG}, which lies with it in the plane of circle \Pt{AEG}. Otherwise, let the two meet at \Pt{L}. Then \Pt{DZL} would be a straight line, since the three points \Pt{D}, \Pt{Z}, and \Pt{L} lie in the planes of both the idle triangle and circle \Pt{DZG}. So \Pt{DL}, which is parallel to \Pt{HG}, would meet it, which is absurd. Now that \Pt{TK} and \Pt{HG} have been shown to be parallel, and since \Pt{HG} is parallel to \Pt{DZ}, \Pt{TK} is parallel to \Pt{DZ}. Third, if \Pt{TK} were not parallel to \Pt{DZ}, it would not be parallel to \Pt{HG} either, since \Pt{HG} is parallel to \Pt{DZ}. Draw \Pt{TM} in the plane of triangle \Pt{BDZ} parallel to \Pt{DZ}, and \Pt{TN} in the plane of circle \Pt{AEG} parallel to \Pt{HG}. Then \Pt{TM}, being parallel to \Pt{DZ}, which is parallel to \Pt{HG}, which is parallel to \Pt{TN}, is itself parallel to \Pt{TN}. But the two meet at \Pt{T}, which is absurd.}{اما اولا فلامتناع الملاقاة بين خط \Over{دز} وسطح الدائرة المعطلة واما ثانيا ان \Over{طك} مواز لـ\Over{حج} الكائن معه فى سطح دائرة \Over{اهج} والا فليلقه عند \Over{ل} وحينئذ يكون \Over{دزل} خطا مستقيما لكون نقط \Over{د} \Over{ز} \Over{ل} فى سطحى المثلث المعطل ودائرة \Over{دزج} فيكون \Over{دل} الموازى لـ\Over{حج} ملاقيا له هذا خلف ولما ثبت توازى \Over{طك} \Over{حج} وكان \Over{حج} موازيا لـ\Over{دز} فـ\Over{طك} مواز لـ\Over{دز} واما ثالثا فلان \Over{طك} لو لم يكن موازيا لـ\Over{دز} لم يكن ايضا موازيا لـ\Over{حج} الموازى له وليخرج \Over{طم} فى سطح مثلث \Over{بدز} موازيا لـ\Over{دز} و \Over{طن} فى سطح دائرة \Over{اهج} موازيا لـ\Over{حج} فيكون \Over{طم} لكونه موازيا لـ\Over{دز} الموازى لـ\Over{حج} الموازى لـ\Over{طن} موازيا لـ\Over{طن} لكنه ملاق له على \Over{ط} هذا خلف}
\Row{Once this is proved, the ratio of \Pt{BT} to \Pt{TD}, that is, of the sine of arc \Pt{BA} to that of arc \Pt{AD}, equals the ratio of \Pt{BK} to \Pt{KZ}, that is, of the sine of arc \Pt{BE} to that of arc \Pt{EZ}. Now adjoin to the second ratio either the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which are equal in the given cutting figure, that is, in the first diagram, or the ratio of the sine of arc \Pt{ZN} to that of arc \Pt{ND}, which are also equal in the chosen cutting figure in the second diagram. Then the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ}, which equals it, and either the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is the ratio of equality, in the first diagram, or the ratio of the sine of arc \Pt{ZN} to that of arc \Pt{ND}, which is the very same ratio as that of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, in the second diagram. That is what was sought.}{واذا ثبت هذا كانت نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} كنسبة \Over{بك} الى \Over{كز} اعنى نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} واذا اضفنا الى النسبة الثانية نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} المتساويين فى القطاع المفروض اعنى فى الشكل الاول او نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند} المتساويين ايضا فى القطاع المخصوص من الشكل الثانى كانت نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} التى هى مثلها واما نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} التى هى نسبة المثل وذلك فى الشكل الاول او من نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند} التى هى نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} بعينها وذلك فى الشكل الثانى وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{79}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{400}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{79}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{400}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{401}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{401}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{80}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{402}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{80}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{402}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{79}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{400}}}\hfil \vtop{\kern0pt\hbox{\LatFig{401}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{80}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{402}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{81}In the second kind of the second set of six, point \Pt{D} is farther away than the two equally distant points \Pt{B} and \Pt{Z}. If point \Pt{Z} is at the second angle and point \Pt{B} at the shared angle, the cutting figure chosen for the proof is \Pt{OEDZ}; if their positions are reversed, it is \Pt{GDSB}.\EnNote{The first table (cases 5 and 6) has it the other way round: with \Pt{B} at the second angle and \Pt{Z} at the shared one the figure is \Pt{OEDZ}. The second table (case 2) agrees with the text here. Since \Pt{B} and \Pt{Z} are at the same distance, the proof holds either way.} Let us draw them together with the given cutting figure \Pt{ABGZ}, and extend the two chords \Pt{DB} and \Pt{DZ} and the two radii \Pt{HO} and \Pt{HG} until they meet at the two points \Pt{T} and \Pt{K}. Draw the chord \Pt{BZ} and the radii \Pt{HE} and \Pt{HS}, and show that these two radii, the chord \Pt{BZ}, and the line \Pt{TK} are all parallel.}{\PrAr{81}واما فى النوع الثانى من الانواع الستة الثانية وهو ان تكون نقطة \Over{د} ابعد من نقطتى \Over{ب} \Over{ز} المتساويتى البعد ويكون القطاع المخصوص بالبيان على تقدير كون نقطة \Over{ز} على الزاوية الثانية ونقطة \Over{ب} على الزاوية المشتركة قطاع \Over{عهدز} وعلى تقدير عكسه قطاع \Over{جدسب}\ArNote{الأمر في الجدول الأول )في الاختلافين الخامس والسادس( على العكس من ذلك: إذا كانت \Over{ب} على الزاوية الثانية و\Over{ز} على المشتركة كان القطاع \Over{عهدز}، والجدول الثاني )في الاختلاف الثاني( موافق لما هنا. ولتساوي بعدي \Over{ب} و\Over{ز} يتم البرهان على الوجهين.} فلنرسمها مع قطاع \Over{ابجز} المفروض ونخرج وترى \Over{دب} \Over{دز} ونصفى قطرى \Over{حع} \Over{حج} الى ان يلتقيا على \Over{طك} ونصل وتر \Over{بز} ونصفى قطرى \Over{حه} \Over{حس} ويثبت انهما مع وتر \Over{بز} وخط \Over{طك} متوازية}
\Row{Then in triangle \Pt{DTK} the ratio of \Pt{BT} to \Pt{TD}, that is, of the sine of arc \Pt{BO} to that of arc \Pt{OD}, equals the ratio of \Pt{ZK} to \Pt{KD}, that is, of the sine of \Pt{ZG} to the sine of arc \Pt{GD}. The ratio of the sine of arc \Pt{EZ} to that of arc \Pt{EB} is the ratio of equality, and so is the ratio of the sine of arc \Pt{ZS} to that of arc \Pt{SB}. So in the two cutting figures \Pt{OEDZ} and \Pt{GDSB} the ratio of the sine of arc \Pt{BO} to that of arc \Pt{OD} is compounded of the ratio of equality, which is either that of the sine of arc \Pt{BE} to that of \Pt{EZ} or that of the sine of arc \Pt{BS} to that of \Pt{SZ}, and a ratio equal to the compound ratio itself, namely, that of the sine of arc \Pt{ZG} to that of arc \Pt{DG}.}{فتكون فى مثلث \Over{دطك} نسبة \Over{بط} الى \Over{طد} اعنى نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} كنسبة \Over{زك} الى \Over{كد} اعنى نسبة جيب \Over{زج} الى جيب قوس \Over{جد} وكانت نسبة جيب قوس \Over{هز} الى جيب قوس \Over{هب} نسبة المثل وكذلك نسبة جيب قوس \Over{زس} الى جيب قوس \Over{سب} ففى قطاعى \Over{عهدز} \Over{جدسب} نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} مؤلفة من نسبة المثل التى هى اما جيب قوس \Over{به} الى \Over{هز} واما جيب قوس \Over{بس} الى \Over{سز} ومن نسبة مثلها وهى نسبة جيب قوس \Over{زج} الى جيب قوس \Over{دج}}
\Row{Since \Pt{BO} is the complement of \Pt{BA} to a half circle, \Pt{OD} of \Pt{DA}, \Pt{BS} of \Pt{BE}, and \Pt{SZ} of \Pt{ZE}, when we transfer the proof to the given cutting figure \Pt{ABGZ}, the ratio of the sine of arc \Pt{BA} to that of \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ولكون \Over{بع} تمام \Over{با} و \Over{عد} تمام \Over{دا} و \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} واذا نقلنا البيان الى قطاع \Over{ابجز} المفروض كانت نسبة جيب قوس \Over{با} الى \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{404}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{404}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{405}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{405}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{404}}}\hfil \vtop{\kern0pt\hbox{\LatFig{405}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In the third of these kinds, point \Pt{Z} is farther away than the two equally distant points \Pt{B} and \Pt{D}. The cutting figure chosen is either \Pt{NOZB}, if \Pt{B} is at the shared angle, or \Pt{SZAD}, if \Pt{D} is at the shared angle. Let us draw them together with the given cutting figure, and extend the two chords \Pt{ZB} and \Pt{ZD} and the two radii \Pt{HS} and \Pt{HN} until they meet at points \Pt{T} and \Pt{K}. Draw \Pt{TK} and \Pt{BD}; they are parallel, as before. Draw the radius \Pt{HA} or \Pt{HO}; it is parallel to them. Then in triangle \Pt{ZTK} the ratio of \Pt{BT} to \Pt{TZ}, that is, of the sine of arc \Pt{BS} to that of arc \Pt{SZ}, equals the ratio of \Pt{DK} to \Pt{KZ}, that is, of the sine of arc \Pt{DN} to that of arc \Pt{NZ}.}{واما فى النوع الثالث منها وهو ان تكون نقطة \Over{ز} ابعد من نقطتى \Over{بد} المتساويتى البعد ويكون القطاع المخصوص اما \Over{نعزب} وذلك على تقدير ان \PrAr{82}يكون على الزاوية المشتركة \Over{ب} واما \Over{سزاد} وذلك على تقدير ان يكون على الزاوية المشتركة \Over{د} فلنرسمها مع القطاع المفروض ونخرج وترى \Over{زب} \Over{زد} ونصفى قطرى \Over{حس} \Over{حن} الى ان يلاقياهما عند نقطتى \Over{ط} \Over{ك} ونصل \Over{طك} \Over{بد} فيكونان متوازيين كما مر ونصل نصف قطر \Over{حا} او \Over{حع} ويكون موازيا لهما ويكون فى مثلث \Over{زطك} نسبة \Over{بط} الى \Over{طز} اعنى نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} كنسبة \Over{دك} الى \Over{كز} اعنى نسبة جيب قوس \Over{دن} الى جيب قوس \Over{نز}}
\Row{So in the cutting figure \Pt{NOZB} we have the ratio of the sine of arc \Pt{BO} to that of arc \Pt{OD}, that is, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD}, which is the ratio of equality; and in the cutting figure \Pt{SZAD} we have that very same ratio. Both are compounded of the ratio of the sine of arc \Pt{BS} to that of arc \Pt{SZ} and its inverse, that is, the ratio of the sine of \Pt{ZN} to the sine of arc \Pt{ND}. Since \Pt{BS} is the complement of \Pt{BE} to a half circle, \Pt{SZ} of \Pt{ZE}, \Pt{ZN} of \Pt{ZG}, and \Pt{ND} of \Pt{DG}, when we transfer the proof in both figures to the given cutting figure, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ففى قطاع \Over{نعزب} نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} التى هى نسبة المثل وفى قطاع \Over{سزاد} تلك النسبة بعينها مؤلفتين من نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} ومن خلافها اعنى نسبة جيب \Over{زن} الى جيب قوس \Over{ند} ولكون \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} و \Over{زن} تمام \Over{زج} و \Over{ند} تمام \Over{دج} فاذا نقلنا البيان فيهما الى القطاع المفروض كانت نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{407}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{407}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{408}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{408}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{407}}}\hfil \vtop{\kern0pt\hbox{\LatFig{408}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In the fourth kind, point \Pt{B} is nearer than the two equally distant points \Pt{D} and \Pt{Z}. If \Pt{D} is at the first angle, the cutting figure chosen is \Pt{GDSB}; if \Pt{Z} is at the first angle, it is \Pt{NOZB}. Let us draw both together with the given cutting figure, and extend the chords \Pt{DB} and \Pt{ZB} and the radii \Pt{HS} and \Pt{HO} until they meet at the two points \Pt{T} and \Pt{K}. Draw \Pt{TK} and \Pt{DZ} and the radii \Pt{HG} and \Pt{HN}, and show as before that they are parallel. By the similarity of triangles \Pt{DZB} and \Pt{BTK}, the ratio of \Pt{KB} to \Pt{KD}, that is, of the sine of arc \Pt{OB} to that of arc \Pt{OD}, equals the ratio of \Pt{TB} to \Pt{TZ}, that is, of the sine of arc \Pt{SB} to that of arc \Pt{SZ}.}{واما فى النوع الرابع وهو ان تكون نقطة \Over{ب} اقرب من نقطتى \Over{د} \Over{ز} المتساويتى البعد ويكون القطاع المخصوص على تقدير كون \Over{د} على الزاوية الاولى هو قطاع \Over{جدسب} وعلى تقدير كون \Over{ز} على الزاوية الاولى هو قطاع \Over{نعزب} فلنرسمهما مع القطاع المفروض ونخرج وترى \Over{دب} \PrAr{83}\Over{زب} ونصفى قطرى \Over{حس} \Over{حع} الى ان يلتقيا على \Over{طك} ونصل \Over{طك} \Over{دز} ونصفى قطرى \Over{حج} \Over{حن} ونبين توازيها بمثل ما مر فيكون لتشابه مثلثى \Over{دزب} \Over{بطك} نسبة \Over{كب} الى \Over{كد} اعنى نسبة جيب قوس \Over{عب} الى جيب قوس \Over{عد} كنسبة \Over{طب} الى \Over{طز} اعنى نسبة جيب قوس \Over{سب} الى جيب قوس \Over{سز}}
\Row{So in the cutting figures \Pt{GDSB} and \Pt{NOZB} the ratio of the sine of arc \Pt{BO} to that of arc \Pt{OD} is compounded of the ratio of the sine of \Pt{BS} to the sine of arc \Pt{SZ}, which equals it, and the ratio of equality, which in the first cutting figure is that of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, and in the second is that of the sine of arc \Pt{ZN} to that of arc \Pt{ND}. Since \Pt{BO} is the complement of \Pt{BA} to a half circle, \Pt{OD} of \Pt{DA}, \Pt{BS} of \Pt{BE}, and \Pt{SZ} of \Pt{ZE} in both cutting figures, and \Pt{ZN} of \Pt{ZG} and \Pt{ND} of \Pt{DG} in the second, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ففى قطاعى \Over{جدسب} \Over{نعزب} نسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} مؤلفة من نسبة جيب \Over{بس} الى جيب قوس \Over{سز} التى هى مثلها ومن نسبة المثل التى هى فى القطاع الاول نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وفى القطاع الثانى نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند} ولكون \Over{بع} تمام \Over{با} و \Over{عد} تمام \Over{دا} و \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} فى القطاعين و \Over{زن} تمام \Over{زج} و \Over{ند} تمام \Over{دج} فى الاخير تكون نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{410}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{410}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{411}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{411}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{410}}}\hfil \vtop{\kern0pt\hbox{\LatFig{411}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In the fifth kind, point \Pt{D} is nearer than the two equally distant points \Pt{B} and \Pt{Z}. If \Pt{Z} is at the first angle, the cutting figure chosen is \Pt{SZAD}; if \Pt{B} is there, it is \Pt{ENBD}. Let us draw both together with the given cutting figure, and extend the chords \Pt{BD} and \Pt{DZ} and the radii \Pt{HN} and \Pt{HA} as far as the two points \Pt{K} and \Pt{T}. Draw \Pt{KT}, \Pt{BZ}, and the radii \Pt{HS} and \Pt{HE}, and show that they are parallel. The ratio of \Pt{BT} to \Pt{TD}, then, by similarity of triangles \Pt{BDZ} and \Pt{DKT}—that is, the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD}—equals the ratio of \Pt{ZK} to \Pt{KD}, that is, of the sine of arc \Pt{ZN} to that of arc \Pt{ND}.}{واما فى النوع الخامس وهو ان تكون نقطة \Over{د} اقرب من نقطتى \Over{ب} \Over{ز} المتساويتى البعد يكون القطاع المخصوص على تقدير كون \Over{ز} على الزاوية الاولى هو قطاع \Over{سزاد} وعلى تقدير كون \Over{ب} عليها هو قطاع \Over{هنبد} فلنرسمهما مع القطاع المفروض ونخرج وترى \Over{بد} \Over{دز} ونصفى قطرى \Over{حن} \Over{حا} الى \Over{كط} ونصل \Over{كط} \Over{بز} ونصفى قطرى \Over{حس} \Over{حه} ونبين توازيهما فتكون نسبة \Over{بط} الى \Over{طد} لتشابه مثلثى \Over{بدز} \Over{دكط} اعنى نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} كنسبة \Over{زك} الى \Over{كد} اعنى نسبة جيب قوس \Over{زن} الى جيب قوس \Over{ند}}
\Row{So in both cutting figures the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of equality, which in the first is that of the sine of arc \Pt{BS} to that of arc \Pt{SZ}, and in the second that of the sine of arc \Pt{BE} to that of arc \Pt{EZ}, and a ratio equal to the compound ratio, namely, in both figures, that of the sine of arc \Pt{NZ} to that of arc \Pt{ND}. Since \Pt{BS} is the complement of \Pt{BE} to a half circle, \Pt{SZ} of \Pt{ZE}, \Pt{ZN} of \Pt{ZG}, and \Pt{ND} of \Pt{DG}, in both cutting figures the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ففى القطاعين نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة المثل التى هى فى الاول نسبة جيب قوس \Over{بس} الى جيب قوس \Over{سز} وفى الثانى نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة مثل المؤلفة وهى فيهما نسبة جيب قوس \Over{نز} الى جيب قوس \Over{ند} ولكون \Over{بس} تمام \Over{به} و \Over{سز} تمام \Over{زه} و \Over{زن} تمام \Over{زج} و \Over{ند} تمام \Over{دج} تكون فى القطاعين نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} مؤلفة من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{413}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{413}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{414}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{414}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{413}}}\hfil \vtop{\kern0pt\hbox{\LatFig{414}}}\hfil}\vskip 2pt}}{}
\fi
\Row{In the sixth kind, point \Pt{Z} is nearer than the two equally distant points \Pt{B} and \Pt{D}. If \Pt{D} is at the first angle, the cutting figure chosen is \Pt{OEDZ}; if \Pt{B} is there, it is \Pt{ABGZ}. Let us draw the first together with the given cutting figure, and draw the second, which is the given figure itself. Extend the chords \Pt{BZ} and \Pt{DZ} and the radii \Pt{HE} and \Pt{HG} as far as the two points \Pt{T} and \Pt{K}. Draw \Pt{TK}, \Pt{DB}, and \Pt{HO} or \Pt{HA}, and show that they are parallel. By the similarity of triangles \Pt{BDZ} and \Pt{ZTK}, the ratio of \Pt{BT} to \Pt{TZ}, that is, of the sine of arc \Pt{BE} to that of arc \Pt{EZ}, equals the ratio of \Pt{DK} to \Pt{KZ}, that is, of the sine of arc \Pt{DG} to that of arc \Pt{GZ}.}{واما فى النوع السادس وهو ان تكون نقطة \Over{ز} اقرب من نقطتى \Over{بد} المتساويتى البعد ويكون القطاع المخصوص على تقدير كون \Over{د} على الزاوية الاولى هو قطاع \Over{عهدز} وعلى تقدير كون \Over{ب} عليها هو قطاع \Over{ابجز} فلنرسم الاول مع القطاع المفروض والثاني وهو بعينه المفروض ونخرج وترى \PrAr{85}\Over{بز} \Over{دز} ونصفى قطرى \Over{حه} \Over{حج} الى \Over{طك} ونصل \Over{طك} \Over{دب} \Over{حع} او \Over{حا} ونبين توازيها فتكون لتشابه مثلثى \Over{بدز} \Over{زطك} نسبة \Over{بط} الى \Over{طز} اعنى جيب قوس \Over{به} الى جيب قوس \Over{هز} كنسبة \Over{دك} الى \Over{كز} اعنى نسبة جيب قوس \Over{دج} الى جيب قوس \Over{جز}}
\Row{The ratio of the sine of arc \Pt{BO} to that of arc \Pt{OD} in the first cutting figure is the ratio of equality, and so is the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} in both the first figure and the second. In both, it is compounded of the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and its inverse, that is, the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}, which is what was sought.}{ونسبة جيب قوس \Over{بع} الى جيب قوس \Over{عد} فى القطاع الاول نسبة المثل وكذلك نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} فيه وفى الثانى جميعا وهى مؤلفة فى كليهما من نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ومن خلافها اعنى من نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وهو المطلوب}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{416}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{416}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{417}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{417}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{84}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{416}}}\hfil \vtop{\kern0pt\hbox{\LatFig{417}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{85}In the kind that falls in the third class, the thirteenth of the possible kinds, the points \Pt{B}, \Pt{D}, and \Pt{Z} at the angles of the idle triangle are all at equal distances from the plane of the idle circle. Let us draw the given cutting figure and draw the chords of the idle triangle and the radii to the points on the idle pillar. Each chord is then parallel to the radius of the circle in whose plane it lies: \Pt{BD} to \Pt{HA}, \Pt{BZ} to \Pt{HE}, and \Pt{DZ} to \Pt{HG}. In this figure the ratio of the sine of arc \Pt{BA} to that of arc \Pt{AD} is the ratio of equality, and so are the ratio of the sine of arc \Pt{BE} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{ZG} to that of arc \Pt{GD}. Every ratio of equality is compounded of the two ratios just mentioned, which is what was sought.}{\PrAr{85}واما فى النوع الواقع فى القسم الثالث وهو الثالث عشر من الانواع الممكنة وهو ان تكون ابعاد نقط \Over{ب} \Over{د} \Over{ز} التى على زوايا المثلث المعطل من سطح الدائرة المعطلة متساوية فلنرسم القطاع المفروض ونصل اوتار المثلث المعطل وانصاف الاقطار الخارجة الى نقط الركن المعطل فيكون كل وتر موازيا لنصف قطر الدائرة التى يكون ذلك الوتر فى سطحه \Over{بد} لـ\Over{حا} و \Over{بز} لـ\Over{حه} و \Over{دز} لـ\Over{حج} وتكون فيه نسبة جيب قوس \Over{با} الى جيب قوس \Over{اد} نسبة المثل وكذلك نسبة جيب قوس \Over{به} الى جيب قوس \Over{هز} ونسبة جيب قوس \Over{زج} الى جيب قوس \Over{جد} وتكون كل نسبة مثل مؤلفة من النسبتين المذكورتين وهو المطلوب}
\Row{This completes the proof of the claim known as Ptolemy’s composition.}{وههنا تم البرهان على الدعوى المعروفة بتركيب بطلميوس}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.997}{\LatFig{419}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.997}{\ArFig{419}}}}\hfil}\vskip 2pt}}
\Row{\PrEn{86}A proof can be given on the same lines for every mood of the first claim in which the idle triangle is either triangle \Pt{BDZ} or triangle \Pt{EZG} and the mood is in order. Spelling out the details would make for a long discussion, and anyone who has grasped the rules has no need of it.}{\PrAr{86}وبمثل هذا البيان يمكن ان يقام البرهان علي كل ضرب من ضروب الدعوى الاولى يكون المثلث المعطل فيه اما مثلث \Over{بدز} واما مثلث \Over{هزج} ويكون على الترتيب وتفصيل ذلك يقتضى تطويل الكلام ولا حاجة لمن وقف على القوانين الى ذلك}
\Row{Now that this mood, I mean the one known as Ptolemy’s composition, has been established, we can, if we wish, start with it and use it to prove the mood known as his separation. We reverse what Ptolemy did, so that each mood has two proofs, one starting from scratch and the other built on the proof of the other mood.}{واذا تبين هذا الضرب اعنى المعروف بتركيب بطلميوس فان اردنا بدأنا به وبينا الضرب المعروف بتفصيله بناءً عليه نعكس ما عمله بطلميوس حتى يكون لكل ضرب منهما برهانان احدهما على سبيل الابتداء والآخر مبنى على برهان الضرب الاخر}
\Row{To prove separation on the basis of the proof of composition, let us take the figure we gave and reverse it. I say that what we have shown establishes that, in the cutting figure \Pt{DGHE}, the ratio of \Sl{}the sine of\Sr{} arc \Pt{HD} to the sine of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{HZ} to that of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to that of arc \Pt{GA}. Since arc \Pt{BD} is the complement of arc \Pt{DH} to a half circle, and arc \Pt{BZ} is the complement of arc \Pt{HZ}, the ratio of the sine of arc \Pt{BD} to that of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to that of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to that of arc \Pt{GA}. This is what is known as separation, and that is what we wanted.}{ولبيان التفصيل المبنى على بيان التركيب نعيد الشكل الذى اوردناه على عكسه ونقول لما تبين مما ذكرنا ان فى قطاع \Over{دجحه} نسبة \Sr{}جيب\Sl{} قوس \Over{حد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{حز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} وكانت قوس \Over{بد} تمام قوس \Over{دح} من نصف الدور وقوس \Over{بز} تمام قوس \Over{حز} وكانت نسبة جيب قوس \Over{بد} الى جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ومن نسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} وهو المعروف بالتفصيل وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{421}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{421}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch4.4}{Chapter Four: Establishing the ratios in the remaining moods of the claims for the spherical cutting figure}{Chapter Four}{Establishing the ratios in the remaining moods of the claims for the spherical cutting figure}{الفصل الرابع}{فى بيان النسب الواقعة فى باقى ضروب الدعاوى الواقعة فى القطاع الكرى}
\Row{Now that the moods of the first claim in order have been established in the cutting figure \Pt{ABGZ}, its reversed or jumbled moods and all the moods of the other two claims are established as well. This follows from considering what the compound ratios in them bring with them.}{لما تبين فى قطاع \Over{ابجز} ضروب الدعوى الاولى على الترتيب صارت ضروبها التى تكون بالعكس او التشويش وضروب الدعوتين الباقيتين بتمامها ثابتة وذلك من جهة اعتبار لوازم النسب المؤلفة الواقعة فيها}
\Row{Let us take as known to begin with the mood called Ptolemy’s separation. It says that the ratio of the sine of arc \Pt{BD} to that of arc \Pt{DA} is compounded of the ratio of the sine of arc \Pt{BZ} to that of arc \Pt{ZE} and the ratio of the sine of arc \Pt{EG} to that of arc \Pt{GA}. Here the sines of arcs \Pt{BD}, \Pt{ZE}, and \Pt{GA} belong to the first side, and the sines of arcs \Pt{DA}, \Pt{BZ}, and \Pt{EG} to the second.}{فليكن المعلوم اولا الضرب المعروف بتفصيل بطلميوس وهو ان نسبة جيب قوس \Over{بد} الى \PrAr{87}جيب قوس \Over{دا} مؤلفة من نسبة جيب قوس \Over{بز} الى جيب قوس \Over{زه} ونسبة جيب قوس \Over{هج} الى جيب قوس \Over{جا} فتكون فيه جيوب قسى \Over{بد} \Over{زه} \Over{جا} من الحيز الاول وجيوب قسى \Over{دا} \Over{بز} \Over{هج} من الحيز الثانى}
\Row{If we take the ratio of the sine of arc \Pt{BD} to that of arc \Pt{BZ} as compounded of the ratio of the sine of arc \Pt{DA} to that of arc \Pt{GA} and the ratio of the sine of arc \Pt{GE} to that of arc \Pt{EZ}, we have a mood of the second claim in order. If we take the ratio of the sine of arc \Pt{BD} to that of arc \Pt{EG} as compounded of the ratio of the sine of arc \Pt{DA} to that of arc \Pt{EZ} and the ratio of the sine of arc \Pt{BZ} to that of arc \Pt{GA}, we have the third claim in order.}{فان اعتبرنا تأليف نسبة جيب قوس \Over{بد} الى جيب قوس \Over{بز} من نسبة جيب قوس \Over{دا} الى جيب قوس \Over{جا} ومن نسبة جيب قوس \Over{جه} الى جيب قوس \Over{هز} كانت من الدعوى الثانية على الترتيب وان اعتبرنا تأليف نسبة جيب قوس \Over{بد} الى جيب قوس \Over{هج} من نسبة جيب قوس \Over{دا} الى جيب قوس \Over{هز} ومن نسبة جيب قوس \Over{بز} الى جيب قوس \Over{جا} كانت الدعوى الثالثة على الترتيب}
\Row{In general, if we consider the thirty-five mutually convertible relations that every compound ratio brings with it, as set out in Book One, all the moods of the claims mentioned for the plane cutting figure become known. The difference is that there we did not prove some by means of others, whereas here we prove everything other than the first claim in order by means of that claim. This is why, at the end of the second chapter of Book Two, we called the first claim in order the root and the rest its branches. How like the figures of logic these claims are! The first figure is like the root, and the rest are like its branches. God knows best.}{وبالجملة اعتبار اللوازم المتعاكسة الخمسة والثلثين المذكورة فى المقالة الاولى لكل نسبة مؤلفة تصير جميع ضروب الدعاوى المذكورة فى القطاع السطحى معلومة الا ان بياناتها لم تكن هناك للبعض بتوسط البعض وههنا يكون لما عدا الدعوى الاولى على الترتيب بتوسطها وهذا هو الوجه فيما قلنا فى اخر الفصل الثانى من المقالة الثانية من كون الدعوى الاولى على الترتيب اصلا وما عداها فروعا له وما اشبه هذه الدعاوى باشكال المنطق فان الشكل الاول كالاصل وما عداه كالفروع له والله اعلم}
\HeadC{1}{ch4.5}{Chapter Five: What this figure is for, and the close of our discussion of it}{Chapter Five}{What this figure is for, and the close of our discussion of it}{الفصل الخامس}{فى الاشارة الى فآئدة هذا الشكل واختتام الكلام فيه}
\Row{The use of this figure is that it shows how to find the measures of some of the arcs formed by the intersection of great circles on the surface of the sphere by means of the others. In Book One we explained how to find any one of the six terms of a compound ratio from the other five. These rules, then, give us what we set out to find.}{فآئدة هذا الشكل الوقوف على كيفية معرفة مقادير القسى الحادثة من تقاطع الدوآئر العظام فى سطح الكرة بعضها بتوسط البعض الاخر وقد بينا فى المقالة الاولى الوجه فى تعرف كل حد من الحدود الستة الواقعة فى النسبة المؤلفة بتوسط الحدود الخمسة الباقية فهذه القوانين توصل الى المطالب المذكورة}
\Row{Sometimes, among the six arcs that are terms of the ratio, there are two unknown arcs, one joined to the other by composition or separation. The ratio of the sine of one to the sine of the other becomes known by means of the other two ratios. The rule for finding each arc is then the one we gave in Book Three. That is the use of this figure.}{وربما يقع فى القسى الستة التى هى حدود النسبة قوسان مجهولان يتصل احديهما بالاخرى على وجه التركيب او التفصيل وتصير نسبة جيب احديهما الى جيب الاخرى \PrAr{88}معلومة بتوسط النسبتين الاخريين فيكون القانون فى معرفة كل واحدة منهما هو ما ذكرناه فى المقالة الثالثة فهذه فآئدة هذا الشكل}
\Row{The ancient geometers always used this figure for these problems and relied on it. That is why Menelaus included it in his book on spheres and Ptolemy at the beginning of his book called the \emph{Almagest}. The moderns, though, to spare themselves the trouble of keeping straight its different cases and ratios and the labor of working with a compound ratio, devised figures that do the work of the cutting figure. There is no great variety of cases in them, and there is no compound ratio. They used them in its place. Since I have gone into this figure at length, I thought I would follow it with the moderns’ methods, so that this book will cover everything that has to do with this part of the science, inshallah.}{ولم يزل قدمآء علمآء الهندسة يستعملون هذا الشكل فى هذه المطالب وعليه يعتمدون ولذلك اورده مانالاوس فى كتابه فى الكرات وبطلميوس فى صدر كتابه الموسوم بالمجسطى اما المتأخرون فلتحاشيهم من التعب الذى يقع فى ضبط اختلافاته ونسبه ومن الكلفة التى تكون فى العمل بالنسبة المؤلفة استنبطوا اشكالا تقوم مقام القطاع فى فوآئده ولا يقع فيها اختلاف كثير ولا نسبة مؤلفة واستعملوها بدله وانا لما اشبعت الكلام فى هذا الشكل رأيت ان اذيله بطرق المتأخرين ليكون هذا الكتاب وافيا بجميع ما يتعلق بهذا النمط من العلم ان شآء الله تعالى}
\HeadB{0}{book5}{Book Five: Foundations that take the place of the cutting figure in finding arcs of great circles on the sphere, in seven chapters}{\PrEn{89}Book Five}{Foundations that take the place of the cutting figure in finding arcs of great circles on the sphere, in seven chapters}{\PrAr{89}المقالة الخامسة}{فى بيان اصول تقوم فى معرفة قسى الدوآئر العظام التى على الكرة مقام الشكل القطاع وهى سبعة فصول}
\HeadC{1}{ch5.1}{Chapter One: The properties of angles formed by the intersection of great circles on the surface of the sphere}{Chapter One}{The properties of angles formed by the intersection of great circles on the surface of the sphere}{الفصل الاول}{فى صفة الزوايا الحادثة من تقاطع الدوآئر العظام على سطح الكرة}
\Row{If two great circles intersect on the surface of the sphere at two opposite points, forming four angles around each, and we want to find their measures, we take that point as a pole and imagine a great circle about it on the surface of the sphere, at the distance of the side of a square inscribed in one of those circles. This circle passes midway between the two opposite points and is their belt, as Theodosius showed in the eighteenth proposition of Book One of his \emph{Spherics}.}{اذا تقاطعت دآئرتان عظيمتان فى سطح الكرة على نقطتين متقابلتين وحدثت حول كل نقطة منهما اربع زوايا واردنا ان نعرف مقاديرها جعلنا تلك النقطة قطبا وتوهمنا عليها فى سطح الكرة دآئرة عظيمة ببعد ضلع مربع يقع فى احدى تلك الدوآئر فتمر تلك الدآئرة بمنتصف النقطتين المتقابلتين وتكون منطقة لهما على ما بينه ثاودوسيوس فى الشكل الثامن عشر من المقالة الاولى من كتابه فى الاكر}
\Row{The first two circles divide this belt into four parts. Each part is the side subtending two opposite angles among the eight formed around the two points. Its measure in the three hundred and sixty parts of the whole belt is the measure of each of those two opposite angles. It is at that subtending side that the two sides of each of those angles are farthest apart. Clearly, then, the two angles are equal.}{والدآئرتان الاوليان يقسمان هذه المنطقة باربعة اقسام يكون كل قسم منها وتر الزاويتين المتقابلتين من الزوايا الثمانى الحادثة حول تينك النقطتين ومقداره من الاجزآء الثلثمائة والستين التى تكون اجزآء جميع المنطقة هو مقدار كل واحد من الزاويتين المتقابلتين وعند ذلك الوتر يكون غاية التباعد من ضلعى كل زاوية من المذكورتين فظاهر من ذلك ان تينك الزاويتين تكونان متساويتين}
\Row{If each of the original circles is perpendicular to the other, each of the four parts of the belt is a quarter of the full circle, that is, ninety degrees, the measure of a right angle. If they intersect at angles other than right angles, the side subtending the acute angle is less than a quarter, and the side subtending the obtuse angle is greater. The sum of each adjacent pair, one acute and one obtuse, equals a half circle. Each of the other two angles equals the one opposite it, the acute to the acute and the obtuse to the obtuse.}{ثم ان كانت كل واحدة من الدآئرتين الاوليين قائمة على الاخرى كان كل قسم من الاقسام الاربعة التى للمنطقة ربع الدور اعنى تسعين درجة وهو مقدار الزاوية القائمة وان كان تقاطعهما على غير قوائم كان وتر الحادة اقل من الربع ووتر المنفرجة اكثر منه ومجموع كل حادة ومنفرجة متجاورتين متساو لنصف الدور وتكون كل واحدة من الباقيتين مساوية لما يقابلها الحادة \Sr{}للحادة\Sl{} والمنفرجة للمنفرجة}
\Row{Let the two circles be \Pt{ABGD} and \Pt{AEGZ}, intersecting at the two points \Pt{A} and \Pt{G}. Around \Pt{A} they form the four angles \Pt{BAE}, \Pt{EAD}, \Pt{DAZ}, and \Pt{ZAB}, and around \Pt{G} the four angles \Pt{BGE}, \Pt{EGD}, \Pt{DGZ}, and \Pt{BGZ}. About the two poles \Pt{A} and \Pt{G}, at the distance from them of the side of the square, draw the circle \Pt{BEDZ} through the two circles. It serves as their belt, and the two circles divide it into four parts, \Pt{BE}, \Pt{ED}, \Pt{DZ}, and \Pt{ZB}. These are the sides subtending each set of four angles formed around the poles. Thus \Pt{BE} subtends angles \Pt{BAE} and \Pt{BGE} and gives their measure. It is at the two points \Pt{B} and \Pt{E} that the arcs \Pt{ABG} and \Pt{AEG} are farthest apart. Also, \Pt{ED} is the measure of angles \Pt{EAD} and \Pt{EGD}, \Pt{DZ} of angles \Pt{DAZ} and \Pt{DGZ}, and \Pt{ZB} of angles \Pt{ZAB} and \Pt{ZGB}. Angles \Pt{BAE} and \Pt{BGE} are therefore equal, since their measure is the same, and likewise for the others.}{فلتكن الدآئرتان دآئرتى \Over{ابجد} \Over{اهجز} وقد تقاطعتا على نقطتى \Over{اج} فحدثت حول \Over{ا} زوايا \Over{باه} \Over{هاد} \Over{داز} \Over{زاب} الاربع وحول \Over{ج} زوايا \Over{بجه} \Over{هجد} \Over{دجز} \PrAr{90}\Over{بجز} الاربع ولتمر بها على قطبى \Over{اج} ببعد ضلع المربع بهما دآئرة \Over{بهدز} فهى كالمنطقة لهما وقد انقسمت بهما باقسام \Over{به} \Over{هد} \Over{دز} \Over{زب} الاربعة وهى اوتار لكل اربع زوايا من التى حدثت حول القطبين فـ\Over{به} وتر لزاويتى \Over{باه} \Over{بجه} وهو مقدارهما وعند نقطتى \Over{به} غاية تباعد بين قوسى \Over{ابج} \Over{اهج} وايضاً \Over{هد} مقدار زاويتى \Over{هاد} \Over{هجد} و \Over{دز} مقدار زاويتى \Over{داز} \Over{دجز} و \Over{زب} مقدار زاويتى \Over{زاب} \Over{زجب} وقد ظهر ان زاويتى \Over{باه} \Over{بجه} متساويتان لاتحاد مقداريهما وهكذا فى الباقية}
\Row{If circle \Pt{ABGD} cuts circle \Pt{AEGZ} at right angles, the four parts are equal. Otherwise, if angle \Pt{BAE} is acute, say, angle \Pt{EAD} is obtuse and is its complement to a half circle. Angle \Pt{BAE} equals angle \Pt{DAZ}, because each of the two arcs \Pt{BED} and \Pt{EDZ} is a half circle, so the two are equal. Take away their common part \Pt{ED}, and the remaining arc \Pt{BE} is equal to \Pt{ZD}. In the same way we can show that angle \Pt{EAD} equals angle \Pt{ZAB}. So of the eight angles formed by the intersection of any two circles that are not perpendicular to each other, four are equal acute angles and four are equal obtuse angles, and any acute angle and obtuse angle together equal two right angles.}{فان كانت قطع دآئرة \Over{ابجد} لدآئرة \Over{اهجز} على قوائم كانت الاقسام الاربعة متساوية وان لم تكن كذلك وكانت زاوية \Over{باه} حادة مثلا كانت زاوية \Over{هاد} منفرجة وهى تمامها من نصف الدور وكانت زاوية \Over{باه} متساوية لزاوية \Over{داز} وذلك لان كل واحدة من قوسى \Over{بهد} \Over{هدز} نصف الدور فهما متساويتان وتلقى \Over{هد} المشتركة بقيت \Over{به} مساوية لـ\Over{زد} وبمثله نبين ان زاوية \Over{هاد} مساوية لزاوية \Over{زاب} وقد تبين ان من الزوايا الثمانية الحادثة من تقاطع كل دآئرتين لم يقم احدهما على الاخرى اربعة حادات متساويات واربعة منفرجات متساويات وان كل حادة ومنفرجة معاً متساويتان لقائمتين}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{433}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{433}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch5.2}{Chapter Two: Properties of the triangles formed on the surface of the sphere by intersecting great circles, and an account of their kinds}{Chapter Two}{Properties of the triangles formed on the surface of the sphere by intersecting great circles, and an account of their kinds}{الفصل الثانى}{فى صفات المثلثات الحادثة فى سطح الكرة من تقاطع الدوآئر العظام وذكر انواعها}
\Row{Every triangle formed by great circles on the surface of the sphere necessarily has seven other triangles formed along with it. This is because every triangle is formed only from three arcs that are parts of three intersecting great circles. Just as two intersecting circles divide the surface of the sphere into four parts, the third, which crosses them, divides each part into two, and there are eight triangles in all. So every triangle has seven formed along with it.}{كل مثلث يحدث من العظام فى بسيط الكرة فمن الواجب ان يحدث معه سبع مثلثات وذلك لان كل مثلث انما يحدث من ثلث قسى هى اجزاءً من ثلث \PrAr{91}دوآئر عظام متقاطعة وكما ان الدآئرتين المتقاطعتين يقسمان سطح الكرة باربعة اقسام فالثالثة المقاطعة انما تقسم كل قسم الى قسمين ويصير الجميع ثمانى مثلثات فاذن كل مثلث يحدث معه سبع مثلثات}
\Row{Take triangle \Pt{ABG}. When we complete the circles of its sides, circle \Pt{ABEZ}, circle \Pt{AGED}, and circle \Pt{DBGZ}, seven more triangles are formed: \Pt{ADB}, \Pt{DBE}, \Pt{BEG}, \Pt{GEZ}, \Pt{AGZ}, \Pt{ADZ}, and \Pt{DEZ}. These eight triangles divide the whole surface of the sphere, which now has six intersections, twelve arcs, eight triangles, and twenty-four angles.}{فليكن المثلث \Over{ابج} واذا اتممنا دوآئر اضلاعه وهى دآئرة \Over{ابهز} ودآئرة \Over{اجهد} ودآئرة \Over{دبجز} حدثت سبع مثلثات اخرى هى مثلثات \Over{ادب} \Over{دبه} \Over{بهج} \Over{جهز} \Over{اجز} \Over{ادز} \Over{دهز} وجميع سطح الكرة قد انقسم بهذه المثلثات الثمانية وقد وقع عليها ست تقاطعات واثنى عشر قوسا وثمانية مثلثات واربع وعشرون زاوية}
\Row{As we said when dividing the surface of the sphere by cutting figures, the four triangles lying in one half of the surface are similar and equal to the four lying in the other half, each to its counterpart. For example, triangle \Pt{AGZ} is similar and equal to triangle \Pt{DEB}. Side \Pt{AZ} equals side \Pt{BE}, side \Pt{AG} equals side \Pt{DE}, and side \Pt{ZG} equals side \Pt{DB}. Angle \Pt{ZAG} equals the opposite angle \Pt{DAB}, which equals angle \Pt{DEB}. Angle \Pt{AZG} equals angle \Pt{ABG}, which equals its opposite, angle \Pt{DBE}. Angle \Pt{AGZ} is opposite angle \Pt{BGE}, which equals angle \Pt{BDE}. The same holds for the other triangles.}{وكما ذكرنا فى قسمة سطح الكرة بالقطاعات تكون ههنا ايضا المثلثات الاربعة الواقعة فى نصف من السطح شبيهة ومساوية للاربعة التى تقع فى النصف الاخر كل واحد لنظيره مثلا مثلث \Over{اجز} يشبه ويساوى مثلث \Over{دهب} وذلك لان ضلع \Over{از} يساوى ضلع \Over{به} وضلع \Over{اج} يساوى ضلع \Over{ده} وضلع \Over{زج} يساوى ضلع \Over{دب} وزاوية \Over{زاج} المقابلة لـ\Over{داب} هى مساوية لها وهى مساوية لزاوية \Over{دهب} وزاوية \Over{ازج} مساوية لزاوية \Over{ابج} وهى مساوية لمقابلها اعنى زاوية \Over{دبه} وزاوية \Over{اجز} مقابلة لزاوية \Over{بجه} المساوية لزاوية \Over{بده} وكذلك فى سآئر المثلثات}
\Row{Of the four triangles that lie in one half of the surface, every pair agrees in one angle and one side. Each of the other two sides and each of the other two angles is the complement of its counterpart to a half circle. For example, triangle \Pt{ABG} lies with triangle \Pt{GEZ} in the hemisphere bounded by \Pt{ABEZ}. They agree in the angle at \Pt{G}, since angle \Pt{AGB} equals angle \Pt{ZGE}, and in sides \Pt{AB} and \Pt{EZ}, since these are equal. Also, side \Pt{BG} is the complement of side \Pt{GZ}, and side \Pt{AG} of side \Pt{GE}. Angle \Pt{BAG}, which equals angle \Pt{BEG}, is the complement of angle \Pt{GEZ}; and angle \Pt{ABG}, which equals angle \Pt{AZG}, is the complement of angle \Pt{GZE}. Reason in the same way for the other triangles. So if we know the particulars of one triangle, we know those of all eight.}{والاربعة الواقعة فى نصف السطح من المثلثات موافق كل اثنين منها فى زاوية وضلع وتكون كل واحدة من الضلعين والزاويتين الباقية تماما لنظيره مثلا مثلث \Over{ابج} وقع مع مثلث \Over{جهز} فى النصف الذى عليه \Over{ابهز} وقد توافقا فى زاوية \Over{ج} فان زاوية \Over{اجب} مساوية لزاوية \Over{زجه} وفى ضلعى \Over{اب} \Over{هز} فانهما متساويان وايضا ضلع \Over{بج} تمام ضلع \Over{جز} وضلع \Over{اج} تمام ضلع \Over{جه} وزاوية \Over{باج} المساوية لزاوية \Over{بهج} تمام زاوية \Over{جهز} وزاوية \Over{ابج} المساوية لزاوية \Over{ازج} تمام زاوية \Over{جزه} وقس على \PrAr{92}ذلك فى سآئر المثلثات فاذن اذا عرفنا حال مثلث واحد عرفنا حال المثلثات الثمانية بأسرها}
\Row{Now, the kinds of triangle can be listed either by their sides or by their angles. If we go by the sides, according to whether they are equal to a quarter, less, or greater, there are ten kinds: (1) the sides are full quarters; (2) two sides are quarters and the third is less than a quarter; (3) two sides are quarters and the third is greater; (4) one side is a quarter and the other two are less; (5) one side is a quarter and the other two are greater; (6) one side is a quarter, another is less, and the third is greater; (7) every side is less than a quarter; (8) two sides are greater than a quarter and the third is less; (9) two sides are less than a quarter and the third is greater; (10) every side is greater than a quarter.}{واعلم ان حصر انواع المثلثات يكون اما باعتبار الاضلاع واما باعتبار الزوايا واما باعتبار الاضلاع فى كونها مساوية للربع او اقل او اكثر فتكون عشرة انواع هى هذه )\Over{ا}( الاضلاع ارباع تامة )\Over{ب}( ضلعان ربعان والثالث اصغر من ربع )\Over{ج}( ضلعان ربعان والثالث اعظم )\Over{د}( ضلع ربع والباقيان اصغر )\Over{ه}( ضلع ربع والباقيان اعظم )\Over{و}( ضلع ربع واخر اصغر والثالث اعظم )\Over{ز}( كل واحد منها اصغر من الربع )\Over{ح}( اثنان اعظم منه والثالث اصغر )\Over{ط}( اثنان اصغر منه والثالث اعظم )\Over{ي}( كل واحد منها اعظم من الربع}
\Row{These kinds arise from five kinds of intersection. If the triangle is of the seventh kind, that is, if each side is less than a quarter, then all three triangles in the same hemisphere are of the eighth kind: two sides of each are greater than a quarter and the third is less. This is because the first triangle agrees in one side with each of the other three, so each of them has a side less than a quarter. The two remaining sides of the first triangle are, in each case, the complements of the two remaining sides of the other triangle, so each of those triangles has two sides each greater than a quarter. The same reasoning shows that if the given triangle is of the eighth kind, two of the other three are also of that kind, and one is of the seventh. So these two kinds, the seventh and the eighth, go together and arise from one kind of intersection.}{وهذه الانواع تحصل من خمسة انواع من التقاطع فان المثلث اذا كان من النوع السابع اعنى يكون كل واحد من اضلاعه اصغر من الربع كانت المثلثات الثلثة الواقعة معه فى نصف سطح الكرة جميعا من النوع الثامن اعنى يكون ضلعان منه اعظم من الربع والثالث اصغر وذلك لان المثلث الاول يوافق كل واحد من الثلثة الباقية فى ضلع فيكون فى كل واحد منها ضلع اصغر من الربع ويكون الضلعان الباقيان تماما الباقيين من كل واحد من الثلثة الباقية فيكون فى كل واحد منها ضلعان كل واحد منهما اعظم من الربع وبهذا البيان يتبين انه ان كان المثلث المفروض من النوع الثامن كان اثنان من الثلثة الباقية ايضا من ذلك النوع وواحد من النوع السابع فاذن هذان النوعان اعنى السابع والثامن متلازمان ويحدثان من نوع واحد من التقاطع}
\Row{The fourth, fifth, and sixth kinds also go together. Of the four triangles, one is of the fourth kind, one of the fifth, and two of the sixth. The ninth and the tenth kinds also go together, \Sl{}and three of the four triangles are of the ninth kind and one is of the tenth. The second and the third kinds also go together,\Sr{} and there are two triangles of each kind. The first kind goes with no other, but only with itself, because its four triangles are similar and equal. So there are five kinds of intersection: (1) the one that produces triangles of the first kind; (2) the one that produces triangles of the second and third kinds; (3) the one that produces triangles of the fourth, fifth, and sixth kinds; (4) the one that produces triangles of the seventh and eighth kinds; (5) the one that produces triangles of the ninth and tenth kinds.}{وايضا النوع الرابع والنوع الخامس والنوع السادس متلازمة ويكون من المثلثات الاربعة واحد من الرابع وواحد من الخامس واثنان من السادس وايضا النوع التاسع والنوع العاشر متلازمان \Sr{}ويكون من المثلثات الاربعة ثلثة من التاسع وواحد من العاشر وايضا النوع الثانى والنوع الثالث متلازمان\Sl{} ويكون من المثلثات اثنين من كل نوع منهما والنوع الاول لا يلازم غيره بل ينعكس على نفسه لتشابه المثلثات الاربع وتساويها فيه فاذن انواع التقاطع خمسة )\Over{ا}( الذى يحدث منه مثلثات من النوع الاول )\Over{ب}( الذى يحدث منه مثلثات من النوع الثانى والثالث )\Over{ج}( الذى يحدث منه مثلثات من النوع الرابع والنوع الخامس والنوع السادس )\Over{د}( الذى يحدث منه مثلثات من النوعين السابع والثامن )\Over{ه}( الذى يحدث منه مثلثات من النوعين التاسع والعاشر}
\Row{If we list the triangles by their angles, according to whether they are right or not, there are again ten kinds: (1) all three angles are right; (2) two are right and the third is acute; (3) two are right and the third is obtuse; (4) one is right and the other two are acute; (5) one is right and the other two are obtuse; (6) one is right, another is acute, and the third is obtuse; (7) all are acute; (8) one is acute and the other two are obtuse; (9) all are obtuse; (10) one is obtuse and the other two are acute.}{واما حصر المثلثات باعتبار الزوايا فى كونها قوائم او غير قوائم فعشرة ايضا هى هذه )\Over{ا}( الزوايا الثلث قوائم )\Over{ب}( اثنتان قائمتان \PrAr{93}والثالثة حادة )\Over{ج}( اثنتان قائمتان والثالثة منفرجة )\Over{د}( احديها قائمة والباقيتان حادتان )\Over{ه}( احديها قائمة والباقيتان منفرجتان )\Over{و}( احديها قائمة والاخرى حادة والثالثة منفرجة )\Over{ز}( كلها حادة )\Over{ح}( احديها حادة والباقيتان منفرجتان )\Over{ط}( كلها منفرجة )\Over{ي}( احديها منفرجة والباقيتان حادتان}
\Row{There are also five kinds of intersection that produce these triangles: (1) the one that produces the first kind alone; (2) the one that produces the second and third kinds; (3) the one that produces the fourth, fifth, and sixth kinds; (4) the one that produces the seventh and eighth kinds; (5) the one that produces the ninth and tenth kinds. How these triangles go together and how they arise from these five kinds of intersection is clear from what we have already said.}{وانواع التقاطع المقتضية لحدوث هذه المثلثات ايضا خمسة )\Over{ا}( الذى يحدث منه النوع الاول وحده )\Over{ب}( الذى يحدث منه النوع الثانى والنوع الثالث )\Over{ج}( الذى يحدث منه الرابع والخامس والسادس )\Over{د}( الذى يحدث منه السابع والثامن )\Over{ه}( الذى يحدث منه التاسع والعاشر وكيفية تلازم هذه المثلثات وحدوثها من هذه الانواع الخمسة يتبين بما قدمناه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{91}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{437}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{91}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{437}}}\hfil}\vskip 2pt}}
\HeadC{1}{ch5.3}{Chapter Three: On the properties of the different kinds of triangles, and how to consider them individually and in general}{\PrEn{93}Chapter Three}{On the properties of the different kinds of triangles, and how to consider them individually and in general}{\PrAr{93}الفصل الثالث}{فى احكام انواع المثلثات واعتبارها بالخصوص والعموم}
\Row{Let us begin by going through the first ten kinds. (1) Every triangle whose sides are quarters necessarily has right angles, and the pole of each side is the vertex of the angle that side subtends. Let the triangle be \Pt{ABG}. The distance from point \Pt{A} to each of the two points \Pt{B} and \Pt{G}—I mean the chords of the sides \Pt{AB} and \Pt{AG}—is the length of the side of the square inscribed in a great circle on the surface of the sphere. So if we draw a great circle about pole \Pt{A} at that distance, arc \Pt{BG} will be part of it. This was shown in Propositions Seventeen and Eighteen of Book One of the \emph{Spherics}. The same goes for the other angles and sides. Since each side is a quarter, the angles opposite them are right.}{ولنبدأ بتفصيل انواع العشرة الاولى )\Over{ا}( كل مثلث تكون اضلاعه ارباعا تكون زواياه قوائم بالضرورة وقطب كل ضلع نقطة الزاوية التى يوترها ذلك الضلع وليكن المثلث \Over{ابج} فلكون البعد بين نقطة \Over{ا} وبين كل واحدة من نقطتى \Over{بج} اعنى وترى ضلعى \Over{اب} \Over{اج} بقدر ضلع المربع الواقع فى دآئرة عظيمة يقع فى سطح الكرة فان نحن رسمنا على قطب \Over{ا} بهذا البعد دآئرة عظيمة كان قوس \Over{بج} منها وقد تبين ذلك فى الشكلين السابع عشر والثامن عشر من المقالة الاولى من كتاب الاكر وكذلك القول فى سآئر الزوايا والاضلاع ولكون كل ضلع ربعا كانت الزوايا المتقابلة لها قوائم}
\Row{(2) Every triangle with two sides that are quarters and a third smaller than a quarter has two right angles and one acute angle. The vertex of the acute angle is the pole of the side subtending it. The poles of the two sides subtending the right angles lie along the side subtending the acute angle, outside the triangle. Let the triangle be \Pt{ABG}, with \Pt{AB} and \Pt{AG} quarters and \Pt{BG} smaller than a quarter. Point \Pt{A} is then the pole of circle \Pt{BG}, as before, and angles \Pt{B} and \Pt{G} are right, by what was shown in Proposition Sixteen of Book One of the \emph{Spherics}. Since \Pt{BG} is less than a quarter, angle \Pt{A} is acute. If we extend arc \Pt{BG} in both directions and make \Pt{BD} equal to \Pt{BA}, then \Pt{D} is the pole of circle \Pt{AB}. Likewise, if we make \Pt{GE} equal to \Pt{GA}, then \Pt{E} is the pole of circle \Pt{AG}.}{)\Over{ب}( كل مثلث يكون ضلعاه ربعين والثالث اصغر من الربع يكون زاويتين فيه قائمتين وواحدة حادة وهى تكون قطبا لوترها ويقع قطبا الضلعين اللذين يوتران القائمتين على وتر الحادة خارجين من المثلث فليكن المثلث \Over{ابج} وليكن \Over{اب} \Over{اج} ربعين و \Over{بج} اصغر \PrAr{94}منه فتكون نقطة \Over{ا} قطبا لدآئرة \Over{بج} كما مر وتكون زاويتا \Over{ب} \Over{ج} قائمتين لما تبين فى الشكل السادس عشر من المقالة الاولى من الاكر ولكون \Over{بج} اقل من الربع تكون زاوية \Over{ا} حادة واذا اخرجنا قوس \Over{بج} فى جهتيها وجعلنا \Over{بد} مساوية لـ\Over{با} كان \Over{د} قطب دآئرة \Over{اب} وايضا اذا جعلنا \Over{جه} مساوية لـ\Over{جا} كان \Over{ه} قطب دآئرة \Over{اج}}
\Row{(3) In every triangle with two sides that are quarters and a third greater than a quarter, two angles are right and the remaining angle, namely the one subtended by the side greater than a quarter, is obtuse. The vertex of the obtuse angle is the pole of the side subtending it, and the poles of the other two sides lie on the side subtending the obtuse angle, within the triangle. Let the triangle be \Pt{ABG}, with \Pt{AB} and \Pt{AG} quarters and \Pt{BG} greater than a quarter. Then \Pt{A} is the pole of \Pt{BG}, as before, and angles \Pt{B} and \Pt{G} are right. Since \Pt{BG} is greater than a quarter, angle \Pt{A} is obtuse. Cut off \Pt{BD} equal to a quarter; then \Pt{D} is the pole of side \Pt{AB}. Likewise, cut off \Pt{GE} equal to a quarter; then \Pt{E} is the pole of side \Pt{AG}.}{)\Over{ج}( كل مثلث يكون ضلعاه ربعين والثالث اعظم كانت زاويتان فيها قائمتين وواحدة وهى التى يوترها الضلع الذى هو اعظم من الربع منفرجة ونقطة الزاوية المنفرجة قطبا لوترها وقطبا الضلعين الاخرين على وتر المنفرجة داخل المثلث فليكن المثلث \Over{ابج} وليكن \Over{اب} \Over{اج} ربعين و \Over{بج} اعظم منه فيكون \Over{ا} قطبا لـ\Over{بج} كما مر وزاويتان \Over{ب} \Over{ج} قائمتين ولكون \Over{بج} اعظم من الربع تكون زاوية \Over{ا} منفرجة ونفصل \Over{بد} بقدر الربع فيكون \Over{د} قطبا لضلع \Over{اب} وايضا نفصل \Over{جه} بقدر الربع فيكون \Over{ه} قطبا لضلع \Over{اج}}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{93}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{441}}}\hfil \vtop{\kern0pt\hbox{\LatFig{442}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{93}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{442}}}\hfil \vtop{\kern0pt\hbox{\ArFig{441}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{443}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{443}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{93}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{441}}}\hfil \vtop{\kern0pt\hbox{\LatFig{442}}}\hfil \vtop{\kern0pt\hbox{\LatFig{443}}}\hfil}\vskip 2pt}}{}
\fi
\Row{(4) In every triangle with one side a quarter and the other two smaller, the angle subtended by the quarter is obtuse, the other two angles are acute, and the poles of the sides lie outside the triangle. Before proving this, let us state a lemma: whenever both sides of a right or acute angle are smaller than a quarter, the side subtending it is also smaller than a quarter. Let angle \Pt{ABG} be right and each of \Pt{AB} and \Pt{BG} less than a quarter. Draw the subtending side \Pt{AG}. We say that it too is less than a quarter.}{)\Over{د}( كل مثلث يكون احد اضلاعه ربعا والباقيان اصغر منه كانت الزاوية الموترة بالربع منفرجة والاخريان حادتان واقطاب الاضلاع خارجة من المثلث ولنقدم على بيانه مقدمة هى ان نقول كل زاوية قائمة او حادة كان ضلعاها اصغر من الربع فوترها ايضا اصغر من الربع فلتكن زاوية \Over{ابج} قائمة وكل واحد من \Over{اب} \Over{بج} اقل من الربع ونرسم وتر \Over{اج} فنقول هو ايضا اقل منه}
\Row{Proof: Extend \Pt{BA} and \Pt{BG} until they become quarters at points \Pt{D} and \Pt{E}. Join \Pt{D} to \Pt{E}, and draw \Pt{EA} as an arc of a great circle, as Theodosius shows in Proposition Twenty-One of Book One of his \emph{Spherics}. Since \Pt{E} is the pole of \Pt{BD}, \Pt{EA} is a quarter, as was shown in Proposition Seventeen of the same book. If \Pt{AG} were a quarter, \Pt{A} would be the pole of \Pt{GE}. But the pole of \Pt{GE} is \Pt{D}, which is absurd. If \Pt{AG} were greater than a quarter, we would cut off \Pt{AZ} equal to a quarter and draw, about pole \Pt{A}, the great-circle arc \Pt{EZ}. Angle \Pt{AEZ} would then be right, but angle \Pt{DEB} was right, which is absurd. So \Pt{AG} is smaller than a quarter.}{برهانه نخرج \Over{با} \Over{بج} الى ان يصيرا ربعين عند نقطتى \Over{د} \Over{ه} ونرسم \Over{د} \Over{ه} ونخرج \Over{ها} \PrAr{95}من العظام على ما بين ثاوذوسيوس فى الشكل الحادى والعشرين من المقالة الاولى من كتابه فى الاكر ولكون \Over{ه} قطبا لـ\Over{بد} يكون \Over{ها} ربعا كما تبين فى الشكل السابع عشر من المقالة المذكورة و \Over{اج} ان كان ربعا كان \Over{ا} قطبا لـ\Over{جه} لكن قطب \Over{جه} هو \Over{د} هذا خلف وان كان \Over{اج} اعظم من الربع نفصل منه \Over{از} بقدر الربع وترسم على قطب \Over{ا} قوس \Over{هز} من العظام فتكون زاوية \Over{اهز} قائمة وكانت زاوية \Over{دهب} قائمة هذا خلف فاذن \Over{اج} اصغر من الربع}
\Row{If angle \Pt{ABG} is acute, extend the sides \Pt{BA} and \Pt{BG} to the points \Pt{D} and \Pt{E} so that they are quarters. About pole \Pt{E}, draw the quarter \Pt{BZ} and complete the triangle \Pt{BZE} with quarters for its sides. Then extend \Pt{GA} until it leaves the triangle at \Pt{H}. If point \Pt{H} falls on either side \Pt{BZ} or \Pt{ZE}, \Pt{GH} is smaller than a quarter and \Pt{GA} is smaller still, as we saw. If it falls at vertex \Pt{Z}, \Pt{GH} is a quarter and \Pt{GA} is smaller. And that is what we wanted.}{واما ان كانت زاوية \Over{ابج} حادة اخرجنا ضلعى \Over{با} \Over{بج} الى ان يصيرا عند \Over{ده} ربعين ورسمنا على قطب \Over{ه} ربع \Over{بز} وتممنا مثلث \Over{بزه} من الارباع ثم نخرج \Over{جا} الى ان يخرج من المثلث على \Over{ح} فان وقعت نقطة \Over{ح} على احد ضلعى \Over{بز} \Over{زه} كان \Over{جح} اصغر من الربع و \Over{جا} اصغر كثيرا منه كما مر وان وقعت على زاوية \Over{ز} كان \Over{جح} ربعا و \Over{جا} اصغر منه وذلك ما اردناه}
\Row{With that lemma in place, let the triangle in the statement be \Pt{ABG}, with \Pt{AB} a quarter and each of \Pt{AG} and \Pt{GB} smaller. If angle \Pt{G} were right or acute, \Pt{AB} would be less than a quarter, but we took it to be a quarter. So \Pt{G} is obtuse. Extend \Pt{BG} until \Pt{BD} is a quarter, and about pole \Pt{B}, at the distance of the side of the square, draw \Pt{AD}. Then angle \Pt{BAD} is right and angle \Pt{BAG} is acute. The same argument shows that angle \Pt{B} is acute too.}{وبعد تقديم هذه المقدمة نقول فليكن المثلث الموصوف \Over{ابج} وليكن \Over{اب} ربعا وكل واحد من \Over{اج} \Over{جب} اصغر منه فان كانت زاوية \Over{ج} قائمة او حادة كان \Over{اب} اقل من الربع وقد فرضناه ربعا فاذن \Over{ج} منفرجة ونخرج \Over{بج} الى ان يصير \Over{بد} ربعا \PrAr{96}ونرسم على قطب \Over{ب} ببعد ضلع المربع \Over{اد} فتكون زاوية \Over{باد} قائمة وتكون زاوية \Over{باج} حادة وبمثله تبين ان زاوية \Over{ب} ايضا حادة}
\Row{Since angle \Pt{BAD} is right, \Pt{AD} must pass through the pole of circle \Pt{AB}, so the pole of circle \Pt{AB} is outside the triangle. Again, if an arc of a great circle passes through the pole of circle \Pt{BGD} and through point \Pt{B}, it lies outside the triangle, since angle \Pt{B} is acute. So the pole of circle \Pt{BG} is outside as well. Reason the same way for the pole of \Pt{AG}.}{ولكون زاوية \Over{باد} قائمة يجب ان يمر \Over{اد} بقطب دائرة \Over{اب} فقطب دائرة \Over{اب} يكون خارجا من المثلث وايضا ان مرت قوس من العظام بقطب دائرة \Over{بجد} بنقطة \Over{ب} وقعت خارج المثلث لكون زاوية \Over{ب} حادة فكذلك يكون قطب دائرة \Over{بج} ايضا خارجاً وقس عليه حال قطب \Over{اج}}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{95}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{446}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{95}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{446}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{447}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{447}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{96}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{448}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{96}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{448}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{95}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{446}}}\hfil \vtop{\kern0pt\hbox{\LatFig{447}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{96}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{448}}}\hfil}\vskip 2pt}}{}
\fi
\Row{(5) In every triangle with one side a quarter and the other two greater, all the angles are obtuse and the poles lie inside the triangle. Let the triangle be \Pt{ABG}, with \Pt{AB} a quarter and each of \Pt{AG} and \Pt{BG} greater. Extend \Pt{GB} and \Pt{GA} until they meet at point \Pt{D} and form triangle \Pt{DAB}. Its side \Pt{BA} is a quarter and its sides \Pt{BD} and \Pt{AD} are smaller. So by what we have already shown, angle \Pt{D} is obtuse, and \Pt{G} is equal to it and therefore obtuse too. Angles \Pt{DAB} and \Pt{DBA} are acute, so angles \Pt{GAB} and \Pt{GBA} are obtuse.}{)\Over{ه}( كل مثلث يكون احد اضلاعه ربعا والباقيان اعظم منه كانت الزوايا كلها منفرجة والاقطاب داخل المثلث فليكن المثلث \Over{ابج} وليكن \Over{اب} ربعا وكل واحد من \Over{اج} \Over{بج} اكثر منه فلتخرج \Over{جب} \Over{جا} الى ان يلتقيا عند نقطة \Over{د} ويحدث مثلث \Over{داب} فيكون ضلع \Over{با} منه ربعا وضلعا \Over{بد} \Over{اد} اصغر منه فيكون لما مر زاوية \Over{د} منفرجة و \Over{ج} مساوية لها فهى ايضا منفرجة وزاويتا \Over{داب} \Over{دبا} حادتان فتكون زاويتا \Over{جاب} \Over{جبا} منفرجتين}
\Row{If we imagine two arcs drawn from the points \Pt{A} and \Pt{B} at right angles to \Pt{AB}, they necessarily meet inside the triangle. The pole of \Pt{AB} is at their intersection, so it is inside the triangle. The same goes for the other two poles.}{واذا توهمنا قوسين تخرجان من نقطتى \Over{اب} قائمتين على \Over{اب} على قوائم فلا محالة يتقاطعان داخل المثلث وقطب \Over{اب} يكون عند نقطة تقاطعهما فهو داخل المثلث وكذلك القطبان الاخران}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{450}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{450}}}\hfil}\vskip 2pt}}
\Row{(6) In every triangle with one side a quarter, another greater, and the remaining side smaller, the angle subtended by the side greater than a quarter is obtuse, the other two angles are acute, and the poles lie outside the triangle. Let the triangle be \Pt{ABG}, with \Pt{AB} greater than a quarter, \Pt{AG} a quarter, and \Pt{GB} smaller. Extend \Pt{AG} and \Pt{AB} until they meet at \Pt{D} and form triangle \Pt{GBD}. It has two sides smaller than a quarter and one side that is a quarter. So its angles \Pt{G} and \Pt{D} are acute and angle \Pt{B} is obtuse. It follows that in triangle \Pt{AGB}, angle \Pt{A} and angle \Pt{B} are acute and angle \Pt{G} is obtuse. By the argument given for the fourth kind, the poles lie outside the triangle.}{)\Over{و}( كل مثلث يكون احد اضلاعه ربعا واخر اعظم منه والباقى اصغر كانت الزاوية التي يوترها الضلع الذى هو اعظم من الربع منفرجة والباقيتان حادتين وتقع الاقطاب خارجا من المثلث فليكن المثلث \Over{ابج} وليكن \Over{اب} \PrAr{97}اعظم من الربع و \Over{اج} ربعا و \Over{جب} اصغر ويخرج \Over{اج} \Over{اب} الى ان يتلاقيا عند \Over{د} ويحدث مثلث \Over{جبد} ويكون فيه ضلعان اصغر من الربع وضلع واحد ربعا فتكون زاويتا \Over{ج} \Over{د} فيه حادتين وزاوية \Over{ب} منفرجة ويلزم منه ان يكون فى مثلث \Over{اجب} زاوية \Over{ا} وزاوية \Over{ب} حادتين وزاوية \Over{ج} منفرجة وبالوجه المذكور فى النوع الرابع تكون الاقطاب خارج المثلث}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{452}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{452}}}\hfil}\vskip 2pt}}
\Row{(7) In every triangle with each side smaller than a quarter, two of the angles are acute and the third can be of any of the three kinds. The poles lie outside the triangle. Let the triangle be \Pt{ABG}. If it did not have two acute angles, it would have either two right angles, two obtuse angles, or one right and one obtuse angle. All three are impossible. In the first case, if angles \Pt{B} and \Pt{G}, for example, were right, \Pt{A} would be the pole of \Pt{BG}, and \Pt{AB} and \Pt{AG} would be quarters. But we took them to be smaller, which is absurd.}{)\Over{ز}( كل مثلث يكون كل واحد من اضلاعه اصغر من الربع كانت زاويتان من زواياه حادتين والثالث يمكن ان يكون من كل واحد من الانواع الثلثة وتقع الاقطاب خارج المثلث فليكن المثلث \Over{ابج} فان لم يكن فيه حادتان كان فيه اما قائمتان او منفرجتان واما قائمة ومنفرجة وكلها محال اما الاول فلانه لو كانت زاويتا \Over{ب} \Over{ج} مثلا قائمتين كان \Over{ا} قطب \Over{بج} ويكون \Over{اب} \Over{اج} ربعين وقد فرضناهما اصغر هذا خلف}
\Row{In the second case, if the two angles were obtuse and we erected on the line \Pt{BG} from points \Pt{B} and \Pt{G} the arcs \Pt{BD} and \Pt{DG} at right angles, they would meet at \Pt{D}, the pole of \Pt{BG}. If we took \Pt{B} as pole and drew a circle at distance \Pt{DB}, it would cut either side \Pt{BA} or side \Pt{BG} at point \Pt{E}. Then \Pt{BE} would be a quarter, but we took each of \Pt{BA} and \Pt{BG} to be smaller than a quarter, which is absurd.}{واما الثانى فلانهما لو كانتا منفرجتين واقمنا على خط \Over{بج} من نقطتى \Over{ب} \Over{ج} قوسى \Over{بد} \Over{دج} على زوايا قائمة فيلتقيان عند \Over{د} وهو قطب \Over{بج} واذا جعلنا \Over{ب} قطبا ورسمنا ببعد \Over{دب} دائرة قطعت اما ضلع \Over{با} واما ضلع \Over{بج} على نقطة \Over{ه} ويكون \Over{به} ربعا وقد فرضنا كل واحد من \Over{با} \Over{بج} اصغر من ربع هذا خلف}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{454}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{454}}}\hfil}\vskip 2pt}}
\Row{As for the third case, suppose angle \Pt{B} were right and angle \Pt{G} obtuse, and we drew a circle through the pole of circle \Pt{BG} and through point \Pt{G}. Let \Pt{GD} be an arc of it. It necessarily meets side \Pt{BA}; let it meet it at point \Pt{Z}. Then \Pt{Z} is the pole of circle \Pt{BG}, so \Pt{BZ} is a quarter, whereas \Pt{BA} was smaller, which is absurd.}{واما الثالث فلان زاوية \Over{ب} ان كانت قائمة وزاوية \Over{ج} منفرجة ورسمنا دائرة تمر بقطب دائرة \Over{بج} وبنقطة \Over{ج} وليكن منها \Over{جد} وهى تمر لا محالة بضلع \Over{با} فلتمر بنقطة \Over{ز} ويكون \Over{ز} قطب دائرة \Over{بج} فيكون \Over{بز} ربعا وكانت \Over{با} \PrAr{98}اصغر منه هذا خلف}
\Row{So we have shown that two angles of the triangle in question must be acute. The third can be any of the three kinds of angle, since an obtuse, a right, or an acute angle can each have a subtending side smaller than a quarter. That the pole of each of the three sides must lie outside is clear from what we have said.}{فاذن ثبت ان زاويتين من المثلث المذكور يجب ان تكونا حادتين والثالثة يجوز ان تكون احدى الزوايا الثلث فان المنفرجة والقائمة والحادة يجوز ان يكون لها اوتار اصغر من الربع واما ان قطب الاضلاع الثلثة يجب ان يقع خارجا فظاهر مما قلنا}
\Row{(8) In every triangle with two sides greater than a quarter and the third smaller, the angles take one of five forms.}{)\Over{ح}( كل مثلث يكون ضلعان منه اعظم من الربع والثالث اصغر منه كانت زواياه على احد خمسة اوجه}
\Row{First, one right and two obtuse.}{الاول ان تكون قائمة ومنفرجتين}
\Row{Second, one right, one obtuse, and one acute.}{والثانى ان تكون قائمة ومنفرجة وحادة}
\Row{Third, one acute and two obtuse.}{والثالث ان تكون حادة ومنفرجتين}
\Row{Fourth, one obtuse and two acute.}{والرابع ان تكون منفرجة وحادتين}
\Row{Fifth, all the angles are obtuse. The five remaining forms are impossible. Let the triangle be \Pt{ABG}, with each of \Pt{AB} and \Pt{AG} greater than a quarter and \Pt{BG} smaller. Let the two greater sides meet at \Pt{D}. Then each of the sides of triangle \Pt{BGD} is smaller than a quarter.}{والخامس ان تكون الكل منفرجات والخمسة الاوجه الباقية تكون محالا وليكن المثلث \Over{ابج} وليكن كل واحد من \Over{اب} \Over{اج} اعظم من الربع و \Over{بج} اصغر وليلتق على \Over{د} فيكون كل واحد من اضلاع مثلث \Over{بجد} اصغر من الربع}
\Row{If angle \Pt{D} is right and angles \Pt{B} and \Pt{G} are acute, triangle \Pt{ABG} has the first form. If one of angles \Pt{DBG} and \Pt{DGB} is right and the other two are acute, triangle \Pt{ABG} has the second form. If the angles of triangle \Pt{BGD} are all acute, triangle \Pt{ABG} has the third form. If one of angles \Pt{DBG} and \Pt{DGB} is obtuse and the other two are acute, triangle \Pt{ABG} has the fourth form. If angle \Pt{D} is obtuse, triangle \Pt{ABG} has the fifth form.}{فان كانت زاوية \Over{د} قائمة وزاويتا \Over{ب} \Over{ج} حادتين كان مثلث \Over{ابج} على الوجه الاول وان كانت احدى زاويتى \Over{دبج} \Over{دجب} قائمة والباقيتان حادتان كان مثلث \Over{ابج} على الوجه الثانى وان كانت زوايا مثلث \Over{بجد} كلها حادة كان مثلث \Over{ابج} على الوجه الثالث وان كانت احدى زاويتى \Over{دبج} \Over{دجب} منفرجة والباقيتان حادتان كان مثلث \Over{ابج} على الوجه الرابع وان كانت زاوية \Over{د} منفرجة كان مثلث \Over{ابج} على الوجه الخامس}
\Row{Of the impossible forms, the first has all right angles; the second, two right and one acute; the third, two right and one obtuse; the fourth, all acute; and the fifth, one right and two acute. For in the first three forms all or some of the sides would have to be quarters, and in the fourth all sides would have to be smaller than a quarter.}{واما الوجوه المحالة فاولها ان تكون الزوايا قوائم وثانيها ان تكون قائمتين وحادة وثالثها ان تكون قائمتين ومنفرجة ورابعها ان يكون الكل حادة وخامسها ان تكون قائمة وحادتين وذلك لان على تقدير الاوجه الثلثة الاولى يلزم ان \PrAr{99}تكون جميع الاضلاع او بعضها ارباعا وعلى تقدير الوجه الرابع يلزم ان تكون جميع الاضلاع اصغر من الربع}
\Row{In the fifth form, if the right angle is \Pt{A}, draw from \Pt{B} a perpendicular arc \Pt{BE}. It meets \Pt{AG} at \Pt{E} outside the triangle, and \Pt{AE} is a quarter. But \Pt{AG} was greater than a quarter, which is absurd. If the right angle is \Pt{B}, cut off from \Pt{BA} a quarter \Pt{BZ} and draw the great-circle arc \Pt{ZG}. Then \Pt{Z} is the pole of \Pt{BG} and angle \Pt{ZGB} is right, but angle \Pt{AGB} was acute, which is absurd. So the five forms are impossible.}{وعلى التقدير الخامس فان كانت القائمة \Over{ا} يخرج من \Over{ب} قوس \Over{به} على قوائم فتلقى \Over{اج} على \Over{ه} خارج المثلث ويكون \Over{اه} ربعا وكان \Over{اج} اعظم من الربع هذا خلف وان كانت القائمة \Over{ب} فصلنا من \Over{با} \Over{بز} ربعا ورسمنا من العظام \Over{زج} فيكون \Over{ز} قطب \Over{بج} وزاوية \Over{زجب} قائمة وكانت زاوية \Over{اجب} حادة هذا خلف فاذن الوجوه الخمسة محالة}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{98}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{463}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{98}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{463}}}\hfil}\vskip 2pt}}
\Row{\PrEn{99}As for the poles, if the triangle has one right and two obtuse angles, the pole of each side forming the right angle lies on the other, and the pole of the side subtending the right angle lies inside the triangle. If it has one right, one obtuse, and one acute angle, the pole of the side subtending the acute angle lies on the side subtending the obtuse angle, within the triangle, while the pole of the side subtending the obtuse angle lies along the side subtending the acute angle, outside the triangle. The pole of the remaining side lies outside too. If the triangle has one acute and two obtuse angles, the pole of the side subtending the acute angle lies inside, and the poles of the other two sides lie outside. All this is clear on the slightest reflection.}{\PrAr{99}واما حال الاقطاب فان كانت فى المثلث قائمة ومنفرجتان كان قطب كل ضلع من ضلعى القائمة على الاخر وقطب وتر القائمة داخل المثلث وان كانت فيه قائمة ومنفرجة وحادة كان قطب وتر الحادة على وتر المنفرجة داخل المثلث وقطب وتر المنفرجة على وتر الحادة خارجا منه وقطب الضلع الباقى ايضاً خارجاً وان كانت حادة ومنفرجتان كان قطب وتر الحادة داخلا وقطبا الباقيين خارجان يتبين الجميع بأدنى تأمل}
\Row{(9) In every triangle with one side greater than a quarter and the other two smaller, the angle subtended by the greater side is obtuse, the other two angles are acute, and the poles lie outside. In triangle \Pt{ABG}, let each of the sides \Pt{AB} and \Pt{AG} be smaller than a quarter and side \Pt{BG} greater. I say that angle \Pt{A} must be obtuse. For if it were right or acute, with its two sides smaller than a quarter, the subtending side \Pt{BG} would be smaller as well. But it was greater, which is absurd.}{)\Over{ط}( كل مثلث احد اضلاعه اعظم من الربع والباقيان اصغر كانت الزاوية التى يوتره الضلع الاعظم منفرجة والباقيتان حادتين والاقطاب تقع خارجا فليكن فى مثلث \Over{ابج} كل واحد من ضلعى \Over{اب} \Over{اج} اصغر من الربع وضلع \Over{بج} اعظم اقول لتكن زاوية \Over{ا} منفرجة لانها ان كانت قائمة او حادة وضلعاها اصغر من الربع كان وتر \Over{بج} ايضاً اصغر منه وكانت اعظم هذا خلف}
\Row{Angles \Pt{B} and \Pt{G} are also acute. For if \Pt{B} were not acute, it would be either obtuse or right. If it were right, cut off \Pt{BD} equal to a quarter; then \Pt{D} is the pole of \Pt{AB}. Extend \Pt{AB} until it makes a quarter at \Pt{E}, and draw arcs \Pt{AD} and \Pt{ED}. Both will be quarters. If we extend \Pt{ED} to \Pt{Z}, \Pt{AZ} will be a quarter, but we took \Pt{AG} to be less than a quarter, which is absurd.}{وايضا زاويتا \Over{ب} \Over{ج} تكونان حادتين فان \Over{ب} لو لم تكن حادة لكانت اما منفرجة او قائمة فان كانت قائمة تفصل \Over{بد} بقدر الربع فيكون \Over{د} قطب \Over{اب} ويخرج \Over{اب} الى ان يصير ربعا عند \Over{ه} ونرسم قوسى \Over{اد} \Over{هد} فتكونان ربعين واذا اخرجنا \Over{هد} الى \Over{ز} كانت \Over{از} ربعا وقد فرضنا \Over{اج} اقل من ربع هذا خلف}
\Row{If angle \Pt{B} were obtuse, then, since angle \Pt{A} is obtuse, draw two circles through the pole of \Pt{AB}, one through each of the points \Pt{A} and \Pt{B}. The pole will lie inside the triangle; call it point \Pt{H}. Extend \Pt{AB} to \Pt{E} and draw \Pt{EH} on to \Pt{Z}. Then \Pt{AZ} is a quarter, since \Pt{A} is the pole of \Pt{EHZ}. But \Pt{AG} was less than a quarter, which is absurd. The same argument applies to angle \Pt{G}, and the position of the poles is clear from what we have said.}{وان كانت زاوية \Over{ب} منفرجة وكانت زاوية \Over{ا} منفرجة رسمنا على قطب \Over{اب} دائرتين تمران بنقطتى \Over{ا} \Over{ب} كان القطب داخل المثلث ولتكن نقطة \Over{ح} ويخرج \Over{اب} الى \Over{ه} ونرسم \Over{هح} الى \Over{ز} فيكون \Over{از} ربعا لكون \Over{ا} قطب \Over{هحز} وكانت \Over{اج} اقل من الربع هذا خلف وهكذا حكم زاوية \Over{ج} وقد تبين حال الاقطاب مما ذكرنا}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{100}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{467}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{100}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{467}}}\hfil}\vskip 2pt}}
\Row{(10) Every triangle with each side greater than a quarter has obtuse angles, and its poles lie inside the triangle. Let the triangle be \Pt{ABG}. Extend the sides \Pt{AB} and \Pt{AG} until they meet at \Pt{D}. In triangle \Pt{BGD}, side \Pt{BG} is greater than a quarter and each of the other two sides is smaller. Angle \Pt{D} must therefore be obtuse and the other two acute. So in triangle \Pt{ABG} the angles are obtuse, and the position of the poles is clear.}{)\Over{ي}( كل مثلث كان كل واحد من اضلاعه اعظم من الربع فزواياه منفرجة واقطابه تقع داخل المثلث فليكن المثلث \Over{ابج} ويخرج ضلعى \Over{اب} \Over{اج} الى ان يلتقيا عند \Over{د} ففى مثلث \Over{بجد} ضلع \Over{بج} اعظم من الربع وكل واحد من الباقيين اصغر منه ويلزم ان تكون زاوية \Over{د} منفرجة والباقيتان حادتان فاذن فى مثلث \Over{ابج} الزوايا منفرجة وحال الاقطاب ظاهرة}
\Row{This is the last of the ten kinds distinguished by their sides. Here are the next ten, distinguished by their angles.}{وهذا آخر الانواع العشرة التى تكون بحسب اعتبار الاضلاع واما العشرة الثانية التى يعتبر فيها الزوايا فتفصيلها هذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{469}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{469}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{470}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{470}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{469}}}\hfil \vtop{\kern0pt\hbox{\LatFig{470}}}\hfil}\vskip 2pt}}{}
\fi
\Row{(1) Every triangle whose angles are right has quarters for its sides, and the vertex of each angle is the pole of the side subtending it, as we saw. This triangle is exactly an eighth of the surface of the sphere.}{)\Over{ا}( كل مثلث زواياه قوائم فاضلاعه ارباع وكل زاوية تكون قطبا لوترها كما مر وهذا المثلث يكون ثمن سطح الكرة سوآء}
\Row{(2) In every triangle with one acute and two right angles, the two sides forming the acute angle are quarters and the side subtending it is smaller than a quarter. The vertex of the acute angle is the pole of the side subtending it, and the poles of the two sides forming it lie on the extensions of that subtending side, outside the triangle.}{)\Over{ب}( كل مثلث يكون فيه حادة وقائمتان يكون ضلعا الحادة ربعين ووترها اصغر من الربع والزاوية الحادة تكون قطبا لوترها وقطبا ضلعيها يكونان على وترها خارج المثلث}
\Row{(3) In every triangle with one obtuse and two right angles, the two sides forming the obtuse angle are quarters and the side subtending it is greater than a quarter. The vertex of the obtuse angle is the pole of the side subtending it, and the poles of the two sides forming it lie on that subtending side, within the triangle. The properties of these three kinds are clear from what we have already shown.}{)\Over{ج}( كل مثلث يكون فيه منفرجة وقائمتان يكون ضلعا المنفرجة ربعين ووترها اعظم من الربع والزاوية المنفرجة قطب وترها وقطبا ضلعيها يكونان على وترها داخل المثلث وقد تبين مما مر حال هذه الانواع الثلثة}
\Row{\PrEn{101}(4) Every triangle with one right and two acute angles has \Sl{}every\Sr{} side smaller than a quarter. The poles lie outside the triangle, with the pole of each side forming the right angle lying along the other side. Let angle \Pt{A} in triangle \Pt{ABG} be right and the other two acute. If we draw from \Pt{G} a great-circle arc at right angles to \Pt{AG}, it meets \Pt{AB} at \Pt{D}, which is the pole of \Pt{AG}. So \Pt{AD} is a quarter and \Pt{AB} is smaller. The same argument shows that \Pt{AG} is smaller than a quarter too. Since angle \Pt{A} is right and its two sides \Pt{AB} and \Pt{AG} are smaller than a quarter, \Pt{BG} is smaller than a quarter. The position of the poles needs no explanation.}{\PrAr{101})\Over{د}( كل مثلث يكون فيه قائمة وحادتان يكون \Sr{}كل\Sl{} ضلع منه اصغر من الربع والاقطاب خارج المثلث قطب كل ضلع للقائمة على الضلع الاخر فلتكن زاوية \Over{ا} من مثلث \Over{ابج} قائمة والباقيتان حادتان واذا اخرجنا من \Over{ج} قوسا عظيمة يقوم على \Over{اج} على قوائم لاقت \Over{اب} عند \Over{د} وهى قطب \Over{اج} فيكون \Over{اد} ربعا و \Over{اب} اصغر منه وكذلك تبين ان \Over{اج} اصغر من ربع ولكون زاوية \Over{ا} قائمة وضلعى \Over{اب} \Over{اج} اصغر من الربع يكون \Over{بج} اصغر من الربع وحال الاقطاب مستغنية عن البيان}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{475}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{475}}}\hfil}\vskip 2pt}}
\Row{(5) In every triangle with one right and two obtuse angles, the sides subtending the obtuse angles are greater than a quarter and the side subtending the right angle is smaller. The poles of two of the sides lie on the sides forming the right angle, and the third pole lies inside the triangle. In triangle \Pt{ABG}, let angle \Pt{A} be right and angles \Pt{B} and \Pt{G} obtuse. Extend the two sides \Pt{AB} and \Pt{AG} until they meet at \Pt{D}. Triangle \Pt{BGD} then has one right and two acute angles, so its sides are smaller than a quarter. Thus in triangle \Pt{ABG}, the sides \Pt{AB} and \Pt{AG} are greater than a quarter and side \Pt{BG} is smaller than a quarter. The position of the poles is clear.}{)\Over{ه}( كل مثلث يكون فيه قائمة ومنفرجتان يكون وتر المنفرجتين اعظم من الربع ووتر القائمة اصغر منه وقطبا ضلعين على ضلعى القائمة والثالث داخل المثلث فليكن فى مثلث \Over{ابج} زاوية \Over{ا} قائمة وزاويتا \Over{ب} \Over{ج} منفرجتين ويخرج ضلعى \Over{اب} \Over{اج} الى ان يتلاقيا عند \Over{د} فيكون فى مثلث \Over{بجد} قائمة وحادتين وتكون اضلاعها اصغر من الربع فيكون فى مثلث \Over{ابج} ضلعا \Over{اب} \Over{اج} اعظم من الربع وضلع \Over{بج} اصغر من الربع وحال الاقطاب ظاهر}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{477}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{477}}}\hfil}\vskip 2pt}}
\Row{(6) In every triangle with one right, one acute, and one obtuse angle, the side subtending the acute angle is smaller than a quarter and the other two sides are greater. The pole of the side subtending the acute angle lies on the side subtending the obtuse angle, within the triangle. The pole of the side subtending the obtuse angle lies along the side subtending the acute angle, outside the triangle, and the pole of the side subtending the right angle also lies outside. In triangle \Pt{ABG}, let angle \Pt{A} be acute, angle \Pt{B} right, and angle \Pt{G} obtuse. Extend \Pt{AB} and \Pt{AG} until they meet at \Pt{D}. Triangle \Pt{BGD} has a right angle, namely angle \Pt{B}, and two acute angles. Its sides are smaller than a quarter. So in triangle \Pt{ABG}, sides \Pt{AB} and \Pt{AG} are greater than a quarter and side \Pt{BG} is smaller.}{)\Over{و}( كل مثلث فيه قائمة وحادة ومنفرجة يكون وتر الحادة اصغر من الربع والضلعان الباقيان اعظم من الربع ويكون قطب وتر الحادة على وتر المنفرجة داخلا وقطب وتر المنفرجة على وتر الحادة خارجا وقطب وتر القائمة ايضا خارجا فليكن فى مثلث \Over{ابج} زاوية \Over{ا} حادة وزاوية \Over{ب} قائمة وزاوية \Over{ج} منفرجة \PrAr{102}ويخرج \Over{اب} \Over{اج} الى ان يلتقيا عند \Over{د} ويكون فى مثلث \Over{بجد} قائمة هى زاوية \Over{ب} وحادتان وتكون اضلاعها اصغر من الربع فيكون فى مثلث \Over{ابج} ضلعا \Over{اب} \Over{اج} اعظم من الربع وضلع \Over{بج} اصغر}
\Row{Angle \Pt{B} is right and \Pt{BG} is smaller than a quarter, so the pole of \Pt{AB} lies along \Pt{BG}, outside the triangle. Since \Pt{AB} is greater than a quarter, the pole of \Pt{BG} lies on \Pt{AB}, within the triangle. Since angle \Pt{A} is acute, the pole of \Pt{AG} lies outside.}{وتكون زاوية \Over{ب} قائمة و \Over{بج} اصغر من الربع يكون قطب \Over{اب} على \Over{بج} خارجا ولكون \Over{اب} اعظم من الربع يكون قطب \Over{بج} على \Over{اب} داخلا ولكون زاوية \Over{ا} حادة يكون قطب \Over{اج} خارجا}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{479}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{479}}}\hfil}\vskip 2pt}}
\Row{(7) Every triangle whose angles are all acute has sides smaller than a quarter, and its poles lie outside the triangle. Let the triangle be \Pt{ABG}. Draw from points \Pt{B} and \Pt{G} two arcs at right angles to \Pt{BG}, meeting at \Pt{D}. This is the pole of \Pt{BG}, so \Pt{BD} is a quarter. Draw a great circle through \Pt{DA}, the circle \Pt{DAH}.}{)\Over{ز}( كل مثلث تكون زواياه كلها حادة فاضلاعه اصغر من الربع واقطابه تقع خارجا عن المثلث فليكن المثلث \Over{ابج} وليخرج من نقطتى \Over{ب} \Over{ج} قوسان قائمتان على \Over{بج} متلاقيان عند \Over{د} فهو قطب \Over{بج} فيكون \Over{بد} ربعا ونرسم عظيمة تمر على \Over{دا} دائرة \Over{داح}}
\Row{If \Pt{BA} were a quarter, \Pt{B} would be the pole of \Pt{DH} and angle \Pt{BAH} would be right. But we took \Pt{BAG} to be acute, which is absurd. If \Pt{BA} were greater than a quarter, then in triangle \Pt{BDA}, side \Pt{DB} would be a quarter, side \Pt{BA} greater, and side \Pt{DA} smaller. Angle \Pt{BDA} would be obtuse and angle \Pt{BAD} acute, so \Pt{BAH} would be obtuse. But we took \Pt{BAG} to be acute, which is absurd.}{فلو كان \Over{با} ربعا كان \Over{ب} قطب \Over{دح} وكانت زاوية \Over{باح} قائمة وكنا قد فرضنا \Over{باج} حادة هذا خلف وان كان \Over{با} اعظم من الربع كان فى مثلث \Over{بدا} ضلع \Over{دب} ربعا وضلع \Over{با} اعظم منه وضلع \Over{دا} اصغر فتكون زاوية \Over{بدا} منفرجة وزاوية \Over{باد} حادة فتكون \Over{باح} منفرجة وكنا قد فرضنا \Over{باج} حادة هذا خلف}
\Row{So side \Pt{BA} can only be smaller than a quarter. The same argument shows that side \Pt{AG} is smaller than a quarter too. Since angle \Pt{A} is acute and its sides are smaller than a quarter, the side subtending it, namely \Pt{BG}, is smaller than a quarter. So the sides are smaller than a quarter, and the position of the poles is clear.}{فاذن لا يكون ضلع \Over{با} الا اصغر من الربع وبمثله يتبين ان ضلع \Over{اج} ايضا اصغر من الربع \PrAr{103}ولكون زاوية \Over{ا} حادة وضلعيه اصغر من الربع يكون وتره اعنى \Over{بج} اصغر من الربع فتكون الاضلاع اصغر من الربع وحال الاقطاب ظاهرة}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{102}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{481}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{102}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{481}}}\hfil}\vskip 2pt}}
\Row{\PrEn{103}(8) In every triangle with one acute and two obtuse angles, the sides subtending the obtuse angles are greater than a quarter and the side subtending the acute angle is smaller. The pole of the side subtending the acute angle lies inside the triangle, and the other two poles lie outside. In triangle \Pt{ABG}, let angle \Pt{A} be acute and the other two obtuse. Extend the sides \Pt{AB} and \Pt{AG} until they meet at \Pt{D}. Triangle \Pt{BDG} then has acute angles and sides smaller than a quarter. So in triangle \Pt{ABG}, sides \Pt{AB} and \Pt{AG} are greater than a quarter and side \Pt{BG} is smaller. The position of the poles is clear.}{\PrAr{103})\Over{ح}( كل مثلث تقع فيه حادة ومنفرجتان كان وتر المنفرجتين اعظم من الربع ووتر الحادة اصغر منه وقطب وتر الحادة يقع داخلا والقطبان الاخران يقعان خارجين فليكن فى مثلث \Over{ابج} زاوية \Over{ا} حادة والباقيتان منفرجتين ويخرج ضلعى \Over{اب} \Over{اج} الى ان يلتقيا عند \Over{د} فيكون مثلث \Over{بدج} حادة الزوايا واضلاعها اصغر من الربع ففى مثلث \Over{ابج} يكون ضلعا \Over{اب} \Over{اج} اعظم من الربع وضلع \Over{بج} اصغر وحال الاقطاب ظاهرة}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{483}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{483}}}\hfil}\vskip 2pt}}
\Row{(9) In every triangle with all three angles obtuse, two sides are greater than a quarter and the third can be greater, equal, or smaller. The poles lie inside. Let the triangle be \Pt{ABG}. If all its sides were smaller than a quarter, or if two of its sides were smaller and the third of any kind, or if one side were smaller, one a quarter, and one greater, the triangle would have two acute angles. If two sides were equal to a quarter, it would have two right angles. All these are impossible. So two sides must be greater than a quarter, and the third can be anything. The position of the poles is clear.}{)\Over{ط}( كل مثلث زواياه الثلث منفرجات كان ضلعان منه اعظم من الربع والثالث يجوز ان يكون اعظم وان يكون مساويا وان يكون اصغر والاقطاب تقع داخله وليكن المثلث \Over{ابج} فلو كانت اضلاعه جميعا اصغر من الربع او ضلعان منه اصغر والثالث من اى جنس كان او ضلع اصغر وضلع ربعا وضلع اعظم لوقعت فيه حادتان ولو كان الضلعان متساويين للربع لوقعت فيه قائمتان وكلها محال فبقى ان يكون فيه ضلعان اعظم من الربع والثالث كيف كان جائزا وحال الاقطاب ظاهرة}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{485}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{485}}}\hfil}\vskip 2pt}}
\Row{\PrEn{104}(10) In every triangle with one obtuse angle and the other two acute, the sides take one of five forms.}{\PrAr{104})\Over{ي}( كل مثلث احدى زواياه منفرجة والباقيتان حادتان كانت اضلاعه على احد خمسة اوجه}
\Row{(1) Either each side is smaller than a quarter; (2) or two are smaller and the third is a quarter; (3) or two are smaller and the third is greater; (4) or two are greater and the third is smaller; (5) or one side is a quarter, one greater, and one smaller. The remaining forms are impossible, and the poles lie outside.}{)\Over{ا}( اما كل واحد منها اصغر من الربع )\Over{ب}( او ضلعان اصغر والثالث ربع )\Over{ج}( او ضلعان اصغر والثالث اعظم )\Over{د}( او ضلعان اعظم والثالث اصغر )\Over{ه}( او ضلع ربع وضلع اعظم منه وضلع اصغر والاوجه الباقية محالة وتقع الاقطاب خارجا}
\Row{In triangle \Pt{ABG}, let angle \Pt{A} be obtuse and the other two acute. Extend \Pt{AB} and \Pt{AG} until they meet at \Pt{D}. In triangle \Pt{BGD}, all three angles are then obtuse, so two sides are greater than a quarter and the third can be of any kind. If \Pt{BG} is smaller than a quarter, the sides of \Pt{ABG} fit the first form. If \Pt{BG} is a quarter, they fit the second form. If \Pt{BG} is greater than a quarter, they fit the third form. If one of the sides \Pt{BD} and \Pt{GD} is smaller than a quarter, triangle \Pt{ABG} has the fourth form. If one of the sides \Pt{BD} and \Pt{GD} is a quarter, it has the fifth form.}{فليكن فى مثلث \Over{ابج} زاوية \Over{ا} منفرجة والباقيتان حادتان ويخرج \Over{اب} \Over{اج} الى ان يلتقيا عند \Over{د} فيكون فى مثلث \Over{بجد} منفرجة الزوايا الثلث فيكون فيه ضلعان اعظم من الربع والثالث من اى جنس كان جاز وان كان \Over{بج} اصغر من الربع كانت نسبة \Over{ابج} على الوجه الاول وان كان \Over{بج} ربعا كان على الوجه الثانى وان كان \Over{بج} اعظم من الربع كان على الوجه الثالث وان كان احد ضلعى \Over{بد} \Over{جد} اصغر من الربع كان مثلث \Over{ابج} على الوجه الرابع وان كان احد ضلعى \Over{بد} \Over{جد} ربعا كان على الوجه الخامس}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{488}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{488}}}\hfil}\vskip 2pt}}
\Row{As for the impossible forms: (1) the sides are quarters; (2) or two sides are quarters and the third is smaller; (3) or two sides are quarters and the third is greater. These would require most or all of the angles to be right. (4) Or the sides are greater than a quarter; (5) or two sides are greater and the third is a quarter. These would require the angles to be obtuse. The position of the poles is clear. We have put these rules into a table so that you can see how they relate to one another. Here it is.\EnNote{Each cell holds two judgments: the first goes from the angles to the sides, the second from the sides to the angles. “Necessary, possible” means that such angles always have such sides, while such sides may also go with other angles. In the last two rows the Arabic print puts “necessary” first all the same, although there it is the sides that make the angles necessary; the table in the French part has “possible” first.}}{واما الاوجه المحال )\Over{ا}( فان تكون الاضلاع ارباعا )\Over{ب}( او ضلعان ربعان والثالث اصغر )\Over{ج}( او ضلعان ربعان والثالث اعظم فان ذلك يقتضى كون اكثر الزوايا او كلها قوائم )\Over{د}( او تكون الاضلاع اعظم من الربع )\Over{ه}( او ضلعان اعظم والثالث ربعا فان ذلك يقتضى كون الزوايا منفرجة وحال الاقطاب ظاهر ونحن وضعنا هذه الاحكام فى جدول حتى تعرف احوال بعضها بالقياس الى البعض الاخر وهو هذا\ArNote{في كل بيت حكمان، أولهما من الزوايا إلى الأضلاع وثانيهما من الأضلاع إلى الزوايا. فمعنى »واجب ممكن« أن تلك الزوايا توجب تلك الأضلاع، وأن تلك الأضلاع قد توجد مع زوايا أخرى. وفي السطرين الأخيرين قُدّم الواجب في المطبوع أيضا، مع أن الأضلاع فيهما هي التي توجب الزوايا، والممكن مقدَّم في جدول القسم الفرنسي.}}
\Wide{\centerline{{\def\TabE{\normalfont\fontsize{7.5}{8.9}\selectfont\tabcolsep=0pt\renewcommand{\arraystretch}{1.1}}{\TabE
\begin{tabular}{@{}ccccccccccc@{}}
\toprule
\multirow{2}{*}{\TC{26}{Kinds of triangles by angles}}&\multicolumn{10}{c}{\TC{146}{Kinds of triangles by sides}}\\\cmidrule(lr){2-11}
&\TC{14.6}{All quarters}&\TC{14.6}{Two quarters, third smaller}&\TC{14.6}{Two quarters, third greater}&\TC{14.6}{One quarter, other two smaller}&\TC{14.6}{One quarter, other two greater}&\TC{14.6}{One quarter, one smaller, one greater}&\TC{14.6}{Each side smaller}&\TC{14.6}{Two greater, third smaller}&\TC{14.6}{Two smaller, third greater}&\TC{14.6}{Each side greater}\\\midrule
\TC{26}{All right}&\TC{14.6}{necessary\\necessary}&\multicolumn{9}{c}{\ImpE{131.4}{impossible}}\\
\TC{26}{Two right, one acute}&\ImpE{14.6}{impossible}&\TC{14.6}{necessary\\necessary}&\multicolumn{8}{c}{\ImpE{116.8}{impossible}}\\
\TC{26}{Two right, one obtuse}&\multicolumn{2}{c}{\ImpE{29.2}{impossible}}&\TC{14.6}{necessary\\necessary}&\multicolumn{7}{c}{\ImpE{102.2}{impossible}}\\
\TC{26}{One right, two acute}&\multicolumn{6}{c}{\ImpE{87.6}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{3}{c}{\ImpE{43.8}{impossible}}\\
\TC{26}{One right, two obtuse}&\multicolumn{7}{c}{\ImpE{102.2}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{2}{c}{\ImpE{29.2}{impossible}}\\
\TC{26}{One right, one obtuse, one acute}&\multicolumn{7}{c}{\ImpE{102.2}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{2}{c}{\ImpE{29.2}{impossible}}\\
\TC{26}{All acute}&\multicolumn{6}{c}{\ImpE{87.6}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{3}{c}{\ImpE{43.8}{impossible}}\\
\TC{26}{One acute, two obtuse}&\multicolumn{7}{c}{\ImpE{102.2}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{2}{c}{\ImpE{29.2}{impossible}}\\
\TC{26}{All obtuse}&\multicolumn{4}{c}{\ImpE{58.4}{impossible}}&\TC{14.6}{necessary\\possible}&\multicolumn{2}{c}{\ImpE{29.2}{impossible}}&\TC{14.6}{possible\\possible}&\ImpE{14.6}{impossible}&\TC{14.6}{necessary\\possible}\\
\TC{26}{One obtuse, two acute}&\multicolumn{3}{c}{\ImpE{43.8}{impossible}}&\TC{14.6}{necessary\\possible}&\ImpE{14.6}{impossible}&\TC{14.6}{necessary\\possible}&\TC{14.6}{possible\\possible}&\TC{14.6}{possible\\possible}&\TC{14.6}{necessary\\possible}&\ImpE{14.6}{impossible}\\
\bottomrule
\end{tabular}}}}}{\centerline{{\TabA
\begin{tabular}{@{}ccccccccccc@{}}
\toprule
\multicolumn{10}{c}{\TA{146}{انواع المثلثات باعتبار الاضلاع}}&\multirow{2}{*}{\TA{26}{انواع المثلثات باعتبار الزوايا}}\\\cmidrule(lr){1-10}
\TA{14.6}{كل واحد من الاضلاع اعظم}&\TA{14.6}{ضلعان اصغر والثالث اعظم}&\TA{14.6}{ضلعان اعظم والثالث اصغر}&\TA{14.6}{كل واحد من الاضلاع اصغر}&\TA{14.6}{ضلع ربع وضلع اصغر وضلع اعظم}&\TA{14.6}{ضلع ربع والباقيان اعظم}&\TA{14.6}{ضلع ربع والباقيان اصغر}&\TA{14.6}{ضلعان ربعان والثالث اعظم}&\TA{14.6}{ضلعان ربعان والثالث اصغر}&\TA{14.6}{الاضلاع ارباع}&\\\midrule
\multicolumn{9}{c}{\ImpE{131.4}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}واجب}&\TA{26}{الزوايا كلها قوائم}\\
\multicolumn{8}{c}{\ImpE{116.8}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}واجب}&\ImpE{14.6}{\AR{ممتنع}}&\TA{26}{قائمتان وحادة}\\
\multicolumn{7}{c}{\ImpE{102.2}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}واجب}&\multicolumn{2}{c}{\ImpE{29.2}{\AR{ممتنع}}}&\TA{26}{قائمتان ومنفرجة}\\
\multicolumn{3}{c}{\ImpE{43.8}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{6}{c}{\ImpE{87.6}{\AR{ممتنع}}}&\TA{26}{قائمة وحادتان}\\
\multicolumn{2}{c}{\ImpE{29.2}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{7}{c}{\ImpE{102.2}{\AR{ممتنع}}}&\TA{26}{قائمة ومنفرجتان}\\
\multicolumn{2}{c}{\ImpE{29.2}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{7}{c}{\ImpE{102.2}{\AR{ممتنع}}}&\TA{26}{قائمة ومنفرجة وحادة}\\
\multicolumn{3}{c}{\ImpE{43.8}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{6}{c}{\ImpE{87.6}{\AR{ممتنع}}}&\TA{26}{الزوايا كلها حادة}\\
\multicolumn{2}{c}{\ImpE{29.2}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{7}{c}{\ImpE{102.2}{\AR{ممتنع}}}&\TA{26}{حادة ومنفرجتان}\\
\TA{14.6}{واجب\break{}ممكن}&\ImpE{14.6}{\AR{ممتنع}}&\TA{14.6}{ممكن\break{}ممكن}&\multicolumn{2}{c}{\ImpE{29.2}{\AR{ممتنع}}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{4}{c}{\ImpE{58.4}{\AR{ممتنع}}}&\TA{26}{الزوايا كلها منفرجة}\\
\ImpE{14.6}{\AR{ممتنع}}&\TA{14.6}{واجب\break{}ممكن}&\TA{14.6}{ممكن\break{}ممكن}&\TA{14.6}{ممكن\break{}ممكن}&\TA{14.6}{واجب\break{}ممكن}&\ImpE{14.6}{\AR{ممتنع}}&\TA{14.6}{واجب\break{}ممكن}&\multicolumn{3}{c}{\ImpE{43.8}{\AR{ممتنع}}}&\TA{26}{منفرجة وحادتان}\\
\bottomrule
\end{tabular}}}}
\Row{\PrEn{106}Here are the rules for the poles in brief. If the side whose pole we want lies between two right angles, the pole is at the vertex of the angle subtended by that side. If there is a right angle at one end of the side, its pole lies along the other side of the right angle, within the triangle if that other side is greater than a quarter, outside if it is smaller. If the side lies between two obtuse angles, its pole is inside the triangle. If it lies between two acute angles, or between an acute angle and another kind of angle, its pole lies outside.}{\PrAr{106}واحكام الاقطاب اجمالا ان الضلع المطلوب قطبه ان كان بين قائمتين فقطبه على نقطة الزاوية الموترة به وان كان على احد حدّيه قائمة كان قطبه على الضلع الآخر للقائمة داخلا ان كان الضلع اعظم من الربع او خارجا ان كان اصغر وان كان الضلع بين منفرجتين كان القطب داخل المثلث وان كان بين حادتين او بين حادة وغيرها كان القطب خارجا}
\HeadC{1}{ch5.4}{Chapter Four: An outline of how to find the unknown quantities from the known ones in these triangles}{Chapter Four}{An outline of how to find the unknown quantities from the known ones in these triangles}{الفصل الرابع}{فى الاشارة الى كيفية التوصل من المعلومات الى المجهولات فى هذه المثلثات}
\Row{We have already seen that knowing one of the eight triangles formed on the surface of the sphere by the intersection of three great circles gives us the other seven. We have also seen that there are only five kinds of intersection.}{قد تبيّن فيما مرّ ان العلم بمثلث من المثلثات الثمانية الحادثة فى سطح الكرة من تقاطع ثلث دوائر عظام يستلزم العلم بالمثلثات السبعة الباقية وتبين ايضا ان انواع التقاطعات خمسة فقط}
\Row{Now, in the first kind of intersection, where the angles are right and the sides are quarters, none of the sides or angles is unknown. So there can be no question of finding an unknown from a known quantity.}{فنقول الآن اما النوع الاول من التقاطعات وهو ان تكون الزوايا قوائم والاضلاع ارباعا فلا يكون فيه شئ من الاضلاع والزوايا مجهولة فلا يتصور فيه توصل من معلوم الى مجهول}
\Row{The second kind gives four triangles, each with two sides that are quarters and one smaller, and two right angles and one acute. It also gives four other triangles, each with two sides that are quarters and one greater, and two right angles and one obtuse.}{واما النوع الثانى وهو الذى يحدث منه اربع مثلثات يكون لكل واحد ضلعان ربعين وواحد اصغر وزاويتان قائمتان وواحدة حادة واربع مثلثات اخر يكون لكل واحد ضلعان ربعين وواحد اعظم وزاويتان قائمتان وواحدة منفرجة}
\Row{In each of these triangles, then, the two sides that are quarters and the two angles that are right are known. That leaves a side and an angle whose measures are one and the same quantity, which has no connection with what is known. If that quantity is known, nothing in the triangle remains unknown. If it is unknown, it cannot be found from what is known in the triangle. So in this kind too there is no finding an unknown from a known quantity.}{فيكون فى كل مثلث منها ضلعان هما ربعان وزاويتان هما قائمتان معلومة ويبقى ضلع وزاوية مقدارهما شئ واحد لا يكون لها تعلق بما هو معلوم فان كان ذلك الشئ معلوما لم يبق فيها مجهول وان كان مجهولا لم يمكن ان يصير بما هو فيها معلوم معلوما فلا يقع فى هذا النوع ايضا توصل من معلوم الى مجهول}
\Row{For the three remaining kinds, knowing the particulars of one triangle of each kind gives us those of the other triangles. Let us first discuss, for each kind, a triangle with most of its sides smaller than a quarter and most of its angles acute. Looked at by its sides, it has two sides smaller than a quarter, and the third is either smaller than, greater than, or equal to a quarter. These are three cases. Looked at by its angles, it has two acute angles, and the third is either acute, right, or obtuse. These too are three cases.}{واما الانواع الثلثة الباقية فهى التى اذا عرف فيها حال مثلث واحد من كل نوع عرف به حال باقى المثلثات ولنتكلم اولا من كل نوع فى مثلث يكون اكثر \PrAr{107}اضلاعه اصغر من الربع واكثر زواياه حادة وذلك اما باعتبار الاضلاع فيكون مثلثا ضلعان منه اصغر من الربع والثالث اما اصغر او اعظم او مساو للربع وهذه ثلثة واما باعتبار الزوايا فيكون مثلثا زاويتان منه حادتان والثالثة اما حادة واما قائمة واما منفرجة وهذه ايضا ثلثة}
\Row{From the first three cases we get the last three, but not the other way around. For a triangle with two sides smaller than a quarter and the third equal to a quarter, and a triangle with two sides smaller and the third greater, must each have two acute angles and one obtuse. A triangle with each side smaller than a quarter has two acute angles, and the third can be acute, right, or obtuse.}{والثلثة الاولى تستلزم الثلثة الاخيرة من غير عكس فان المثلث الذى يكون ضلعان منه اصغر من الربع والثالث مساويا للربع والذى يكون ضلعان منه اصغر والثالث اعظم يكون فيهما بالضرورة حادتان ومنفرجة والذى يكون كل ضلع منها اصغر من الربع يكون فيه حادتان وثالثه يجوز ان تكون حادة او قائمة او منفرجة}
\Row{Moreover, a triangle whose angles are acute, or which has two acute angles and one right angle, necessarily has each side smaller than a quarter. A triangle with two acute angles and one obtuse angle can fall, as far as its sides are concerned, into any of the first three cases. It can also take two other forms: either two sides greater than a quarter and the remaining side smaller, or one side a quarter, one smaller, and one greater. So it is enough for us to discuss an acute triangle, a right triangle, and an obtuse triangle. We need not discuss any others.}{وايضا المثلث الذى تكون زواياه حادات او يكون فيه حادتان وقائمة يكون بالضرورة كل ضلع منه اصغر من الربع والذى يكون فيه حادتان ومنفرجة يمكن ان يكون بحسب الاضلاع احد الثلثة الاولى ويمكن ان يكون على وجهين غيرهما اما ان يكون ضلعان منه اعظم من الربع والباقى اصغر منه وان يكون ضلعه ربعا وضلع اصغر وضلع اعظم واذا كان كذلك كفانا الكلام فى مثلث حاد الزوايا ومثلث قائم الزاوية ومثلث منفرج الزاوية ولم نحتج الى ما عداها}
\Row{With that established, you know that every triangle has six things to consider: its sides and its angles. If you know the measures of three of the six, whichever three they are, you know the rest by the familiar method for four proportional magnitudes. In a right triangle, the right angle is one of the three known quantities, so we need to know only two things besides it. In the other two cases we have to know three things.}{واذ تقدم ذلك نقول قد علمت ان فى كل مثلث ستة اشيآء هى اضلاعه وزواياه واذا عرفت مقادير ثلثة من هذه الستة أىّ ثلثة كانت عرفت الباقية بالطريق المعروف فى المقادير الاربعة المتناسبة وفى المثلث القائم الزاوية تكون الزاوية القائمة احدى الثلثة المعلومة ولذلك لا نحتاج منها الا الى معرفة شيئين غيرها اما فى المسئلتين الاخريين فلا بد من معرفة ثلثة اشيآء}
\Row{Now we must show what proportions to use. The moderns have two general rules for this. One is known as the figure that suffices in place of the cutting figure. It takes the place of the cutting figure in finding all the unknown arcs and dispenses with its different claims and the forms of compound ratio in them. The other is known as the shadow figure. It too takes the place of the cutting figure in most problems and dispenses with the same things as the figure that suffices. In some places it is easier to work with than the figure that suffices, and in others it is the other way around. When we look closely at these two figures, we find that they go back to the composition and the separation that occur there. I will set them out as the foremost people of this science have established them, inshallah—exalted is He.}{فالآن وجب علينا ان نبين وجوه التناسب وللمتأخرين فى ذلك قانونان كليان يعرف احدهما بالشكل المغنى عن القطاع فانه يقوم فى معرفة جميع القسى المجهولة مقام الشكل القطاع ويغنى عن اختلاف دعاويها وعن وجوه النسبة المؤلفة فيها والثانى يعرف بالشكل الظلى وهو ايضا فى معظم المطالب يقوم مقام القطاع ويغنى عما يغنى المغنى عنه ويكون العمل به فى بعض المواضع اسهل من العمل بالمغنى وفى بعضها بالضد واذا حقق امر هذين الشكلين وجدا راجعين الى التركيب والتفصيل الواقعين وانا اوردهما على ما قرره افاضل هذا العلم ان شآء الله تعالى}
\HeadC{1}{ch5.5}{Chapter Five: The figure that suffices, with an explanation of its branches and kinds}{\PrEn{108}Chapter Five}{The figure that suffices, with an explanation of its branches and kinds}{\PrAr{108}الفصل الخامس}{فى الشكل المغني وشرح فروعه وانواعه}
\Row{The root of its claims is that, in triangles formed by arcs of great circles cutting one another on the surface of the sphere, the ratios of the sines of the sides are the same as the ratios of the sines of the angles those sides subtend. The custom is to establish this claim first for a right triangle. There are several ways to prove it. The master Abū al-Rayḥān al-Bīrūnī collected them in a book of his that he called \emph{Keys to the Science of the Shapes That Arise on the Surface of the Sphere},\EnNote{Al-Bīrūnī’s \emph{Maqālīd {\textquoteleft}ilm al-hay{\textquoteright}a}, the “Keys to Astronomy”, edited and translated into French by Marie-Thérèse Debarnot, Damascus 1985.} and elsewhere. Some of these methods differ from one another, so I have chosen the ones that differ most, to make this book comprehensive while keeping to the requirement of brevity.}{اصل دعاويه ان نسب جيوب اضلاع المثلثات الحادثة من تقاطع القسى العظام فى سطح الكرة كنسب جيوب الزوايا الموترة بها وقد جرت العادة ببيان هذه الدعوى اولا فى مثلث القائم الزاوية وقد ذهبوا فى اقامة البرهان عليها مذاهب جمعها الاستاذ ابو الريحان البيرونى فى كتاب له سماه بمقاليد علم هيئات ما يحدث فى بسيط الكرة وغيره\ArNote{هو كتاب مقاليد علم الهيئة للبيروني، نشرته ماري تيريز دبارنو ونقلته إلى الفرنسية، دمشق ١٩٨٥.} ويوجد فى بعض تلك الطرق تفاوت فاخترت منها ما كان اشد مباينة ليكون هذا الكتاب جامعا مع رعاية شرط الايجاز}
\Row{I have started with the methods of the emir Abū Naṣr {\textquoteleft}Alī ibn {\textquoteleft}Irāq.\EnNote{Abū Naṣr Manṣūr ibn {\textquoteleft}Alī ibn {\textquoteleft}Irāq, of the princely house of Khwārizm, al-Bīrūnī’s teacher.} Abū al-Rayḥān thinks it most likely that he was the first to find how to use this rule in all cases, although each of the two distinguished men, Abū al-Wafā{\textquoteright} Muḥammad ibn Muḥammad al-Būzjānī and Abū Maḥmūd Ḥāmid ibn al-Khiḍr al-Khujandī, also claimed priority. In one of his books the emir Abū Naṣr put a lemma before his demonstration. It is not essential to this figure, but it is useful, and here it is.}{وابتدأت بطرق الأمير أبى نصر على بن عراق\ArNote{هو أبو نصر منصور بن علي بن عراق، من بيت أمراء خوارزم، أستاذ البيروني.} فان الغالب على ظن أبى الريحان انه السابق الى الظفر باستعمال هذا القانون فى جميع المواضع وان كان كل واحد من الفاضلين ابى الوفآء محمد بن محمد البوزجانى وابى محمود حامد بن الخضر الخجندى ادعيا السبق ايضا فيه والامير ابو نصر قدّم على بيانه فى بعض كتبه مقدمة ليست بضرورية فى هذا الشكل وان كانت مفيدة وهى هذه}
\HeadD{sec22}{Lemma}{Lemma}{مقدمة}{}
\Row{Suppose two planes intersect, but not at right angles. Take a point in one of them and draw two perpendiculars from it, one to the other plane and one in the plane containing the point to the line the two planes have in common. If you join the feet of the perpendiculars by a straight line, that line too will be perpendicular to the line the planes have in common. Let the two planes intersect along \Pt{AB}, the line they have in common, and let the point in one of them be \Pt{G}. Draw \Pt{GD} perpendicular to the other plane and \Pt{GE} perpendicular to the line the planes have in common, and join their feet by \Pt{DE}. I say that it is perpendicular to \Pt{AB}.}{اذا تقاطع سطحان مستويان على غير قوائم وفرضت نقطة على احدهما واخرج منها عمودان احدهما على السطح الآخر والآخر فى ذلك السطح على الفصل المشترك بين السطحين وواصل بين موقعى العمودين بخط مستقيم كان ذلك الخط ايضا عمودا على الفصل المشترك فليتقاطع السطحان على \Over{اب} وهو الفصل المشترك بينهما ولتكن النقطة المفروضة فى احدهما \Over{ج} وليخرج منها عمود \Over{جد} على السطح الآخر وعمود \Over{جه} على الفصل المشترك وليوصل \Over{ده} فاقول انه عمود على \Over{اب}}
\Row{Proof: On the line \Pt{AB} take any point \Pt{Z} and draw \Pt{GZ} and \Pt{DZ}. Since \Pt{GD} is perpendicular to the plane containing \Pt{D}, and both lines \Pt{D}–\Pt{Z} and \Pt{D}–\Pt{E} lie in that plane, angles \Pt{GDE} and \Pt{GDZ} are right, and so is angle \Pt{GEZ}. Since \Pt{GZ} subtends both right angles \Pt{GDZ} and \Pt{GEZ}, its square is equal both to the sum of the squares on \Pt{GD} and \Pt{DZ} and to the sum of the squares on \Pt{GE} and \Pt{EZ}. The square on \Pt{GE} equals the sum of the squares on \Pt{GD} and \Pt{DE}. So the sum of the squares on \Pt{GD} and \Pt{DZ} equals the sum of the squares on \Pt{GD}, \Pt{DE}, and \Pt{EZ}. Subtract the common square on \Pt{GD}, and the square on \Pt{DZ} is left equal to the sum of the squares on \Pt{DE} and \Pt{EZ}. So \Pt{DE} is perpendicular to \Pt{AB}, and that is what we wanted.}{برهانه يفرض على خط \Over{اب} نقطة \Over{ز} كيف اتفقت ونصل \Over{جز} \Over{دز} فلكون \Over{جد} عمودا على السطح الذى فيه \Over{د} وكل واحد من \Over{د} \Over{ز} \Over{د} \Over{ه} فى ذلك السطح فزاويتا \Over{جده} \Over{جدز} قائمتان وكذلك زاوية \Over{جهز} ولكون \Over{جز} وترا لقائمتى \Over{جدز} \Over{جهز} يكون مربعه مساويا تارة لمربعى \Over{جد} \Over{دز} وتارة لمربعى \Over{جه} \Over{هز} ومربع \Over{جه} مساو لمربعى \Over{جد} \Over{ده} فمربعا \Over{جد} \Over{دز} مساويان لمربعات \Over{جد} \Over{ده} \Over{هز} وتلقى مربع \Over{جد} المشترك يبقى مربع \Over{دز} مساويا لمربعى \Over{ده} \Over{هز} فاذن \Over{ده} عمود على \Over{اب} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{109}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{506}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{109}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{506}}}\hfil}\vskip 2pt}}
\Row{Here is another proof, by Abū al-Rayḥān. Draw the figure again. On \Pt{EB} cut off \Pt{EH} equal to \Pt{EZ}, and draw \Pt{GH} and \Pt{HD}. In triangles \Pt{GEZ} and \Pt{GEH}, the sides \Pt{GE} and \Pt{EZ} equal \Pt{GE} and \Pt{EH}, respectively, and both angles at \Pt{E} are right. So \Pt{GZ} equals \Pt{GH}. In triangles \Pt{GDZ} and \Pt{GDH}, the hypotenuses \Pt{GZ} and \Pt{GH} are equal and the perpendicular \Pt{GD} is shared, so \Pt{DZ} and \Pt{DH} are equal. In triangles \Pt{ZDE} and \Pt{HDE}, the sides \Pt{DZ} and \Pt{DH} are equal, as are \Pt{EZ} and \Pt{EH}, and the side \Pt{DE} is shared. So angle \Pt{DEZ} equals angle \Pt{DEH}. They are therefore both right, and that is what we wanted. Now let us turn to the claim we set out to prove.}{برهان آخر عليه لابى الريحان نعيد الشكل ونفصل من \Over{هب} \Over{هح} مساويا لـ\Over{هز} ونصل \Over{جح} \Over{حد} فيكون فى مثلثى \Over{جهز} \Over{جهح} ضلعا \Over{جه} \Over{هز} مساويان لضلعى \Over{جه} \Over{هح} وزاويتا \Over{ه} قائمتان فـ\Over{جز} مساو لـ\Over{جح} وفى مثلثى \Over{جدز} \Over{جدح} وترا \Over{جز} \Over{جح} متساويان وعمود \Over{جد} مشترك فـ\Over{دز} \Over{دح} متساويان وفى مثلثى \Over{زده} \Over{حده} ضلعا \Over{دز} \Over{دح} متساويان وكذلك ضلعا \Over{هز} \Over{هح} وضلع \Over{ده} مشترك فزاوية \Over{دهز} مساوية لزاوية \Over{دهح} فاذن هما قائمتان وذلك ما اردناه ولنشتغل ببيان المطلوب}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{508}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{508}}}\hfil}\vskip 2pt}}
\Row{The figure that suffices. Let \Pt{ABG} be a triangle made of arcs of great circles, with a right angle at \Pt{B}. We say that the sine of side \Pt{AG}, which subtends the right angle, is to the sine of \Pt{GB}, which subtends angle \Pt{A}, as the greatest sine—that is, the radius, which is the sine of the right angle—is to the sine of angle \Pt{A}.}{الشكل المغنى ليكن مثلث \Over{ابج} من القسى العظام وفيه زاوية \Over{ب} قائمة فنقول نسبة جيب ضلع \Over{اج} وتر القائمة الى جيب \Over{جب} وتر زاوية \Over{ا} كنسبة الجيب الاعظم اعنى نصف القطر وهو جيب القائمة الى جيب زاوية \Over{ا}}
\Row{\PrEn{110}Proof: Extend arcs \Pt{AB} and \Pt{AG} to make up quarters at the points \Pt{D} and \Pt{E}, and draw the great-circle arc \Pt{DE}. It measures angle \Pt{A}. Let \Pt{Z} be the center of the sphere, and draw from it the radii \Pt{ZA}, \Pt{ZB}, \Pt{ZD}, and \Pt{ZE}. Now \Pt{ZE} is perpendicular to \Pt{ZA} because \Pt{AE} is a quarter, and \Pt{ZA} is the line circles \Pt{AD} and \Pt{AE} have in common. From point \Pt{G} draw \Pt{GH} perpendicular to \Pt{AZ}. It lies in the plane of circle \Pt{AGE} and is the sine of arc \Pt{AG}. Since \Pt{EZ} and \Pt{GH} lie in the same plane and are perpendicular to \Pt{AZ}, they are parallel.}{\PrAr{110}برهانه نخرج قوسى \Over{اب} \Over{اج} الى ان يتم الربعان عند نقطتى \Over{د} \Over{ه} ونرسم \Over{ده} من العظام فهو مقدار زاوية \Over{ا} وليكن \Over{ز} مركز الكرة فيخرج منه انصاف اقطار هى \Over{زا} \Over{زب} \Over{زد} \Over{زه} ويكون \Over{زه} عموداً على \Over{زا} لكون \Over{اه} ربعا و \Over{زا} فصل مشترك لدآئرتى \Over{اد} \Over{اه} ونخرج من نقطة \Over{ج} عمود \Over{جح} على \Over{از} ويكون فى سطح دآئرة \Over{اجه} وهو جيب قوس \Over{اج} ولكون \Over{هز} \Over{جح} عمودين فى سطح واحد على \Over{از} يكونان متوازيين}
\Row{From points \Pt{E} and \Pt{G} draw the perpendiculars \Pt{ET} and \Pt{GK} in the planes of circles \Pt{ED} and \Pt{GB} to the radii \Pt{DZ} and \Pt{BZ}, one of which is the line circles \Sl{}\Pt{ED} and \Pt{AD} have in common, and the other the line circles\Sr{} \Pt{GB} and \Pt{AD} have in common. These perpendiculars are perpendicular to the plane of circle \Pt{AD}, since the planes of \Pt{ED} and \Pt{BG} are at right angles to the plane of \Pt{AD}, by the result shown in Euclid’s \emph{Elements}. Clearly the perpendicular \Pt{ET} is the sine of arc \Pt{ED}, which measures angle \Pt{A}, and the perpendicular \Pt{GK} is the sine of arc \Pt{GB}.}{ويخرج من نقطتى \Over{ه} \Over{ج} عمودى \Over{هط} \Over{جك} فى سطح دائرتى \Over{هد} \Over{جب} على نصف قطرى \Over{دز} \Over{بز} اللذين احدهما فصل مشترك لدائرتى \Sr{}\Over{هد} \Over{اد} والآخر فصل مشترك لدائرتى\Sl{} \Over{جب} \Over{اد} فيكونان عمودين على سطح دائرة \Over{اد} لكون سطحى \Over{هد} \Over{بج} قائمتين على سطح \Over{اد} على ما تبين فى كتاب الاصول لاقليدس وظاهر ان عمود \Over{هط} هو جيب قوس \Over{هد} التى هى قدر زاوية \Over{ا} وعمود \Over{جك} جيب قوس \Over{جب}}
\Row{If we join the feet of the perpendiculars \Pt{GK} and \Pt{GH} by the line \Pt{KH}, this line will be perpendicular to \Pt{AZ} by the lemma. Now in triangles \Pt{GKH} and \Pt{ETZ}, \Pt{ET} and \Pt{GK} are parallel because they are perpendicular to the same plane, and \Pt{EZ} and \Pt{GH} are parallel, as we have seen. So angles \Pt{TEZ} and \Pt{KGH} are equal, by what is shown in the \emph{Elements}, and angles \Pt{ETZ} and \Pt{GKH} are right. The triangles are therefore similar. Or, if we prefer, we can say that \Pt{KH} and \Pt{TZ} are parallel by the lemma, so triangles \Pt{ETZ} and \Pt{GKH} are similar because each side is parallel to its corresponding side. Thus \Pt{GH}, the sine of arc \Pt{AG}, is to \Pt{EZ}, the radius and sine of the right angle at \Pt{B}, as \Pt{GK}, the sine of arc \Pt{BG}, is to \Pt{ET}, the sine of \Pt{ED}, that is, the sine of angle \Pt{A}. Taking the ratios alternately, the sine of arc \Pt{AG} is to the sine of arc \Pt{BG} as the sine of the right angle is to the sine of angle \Pt{A}, and that is what we wanted.}{واذا وصلنا بين موقعى عمودى \Over{جك} \Over{جح} بخط \Over{كح} كان عموداً على \Over{از} بحكم المقدمة فيكون فى مثلثى \Over{جكح} \Over{هطز} \Over{هط} \Over{جك} متوازيين لكونهما عمودين على سطح واحد و \Over{هز} \Over{جح} متوازيين لما مر فزاويتا \Over{طهز} \Over{كجح} متساويتين لما بين فى كتاب الاصول وزاويتا \Over{هطز} \Over{جكح} قائمتان ولذلك يكون المثلثان متشابهين وان نشآء قلنا و \Over{كح} \Over{طز} متوازيان بحكم المقدمة فمثلثا \Over{هطز} \Over{جكح} متشابهان لتوازى اضلاعهما كل لنظيره فتكون نسبة \Over{جح} جيب قوس \Over{اج} الى \Over{هز} نصف القطر وهو جيب زاوية \Over{ب} القائمة كنسبة \Over{جك} جيب قوس \Over{بج} الى \Over{هط} جيب \Over{هد} اعنى جيب زاوية \Over{ا} وبالابدال جيب قوس \Over{اج} الى جيب قوس \Over{بج} كجيب القائمة الى جيب زاوية \Over{ا} وذلك ما اردناه}
\Row{It follows at once that if we draw another great-circle arc from a point other than \Pt{G}, say from point \Pt{L}, to meet circle \Pt{AD} at right angles, the sine of arc \Pt{LM} is to the sine of arc \Pt{LA} as the sine of arc \Pt{BG} is to the sine of arc \Pt{GA}. In triangles like these, it is customary to call arc \Pt{BG} the declination of arc \Pt{AG}. It is the share that arc \Pt{AG} has in the greatest declination of circle \Pt{AE} from circle \Pt{AD}, which is measured by angle \Pt{A}. If arc \Pt{BG} is referred to arc \Pt{BA}, it is called its second declination in that relation. Abū al-Rayḥān calls it its latitude. So arc \Pt{BG} is the first declination of arc \Pt{AG} and the second declination of arc \Pt{AB}, or the declination of the former and the latitude of the latter. The sines of the declinations are in the same ratios to one another as the sines of their arcs. So the sine of each declination is to the sine of its arc as the sine of another declination is to the sine of its arc.}{وظاهر منه انا ان فرضنا قوسا اخرى من العظام تخرج من نقطة اخرى غير \Over{ج} كنقطة \Over{ل} بحيث تقوم على دائرة \Over{اد} على قوائم كانت \PrAr{111}نسبة جيب قوس \Over{لم} الى جيب قوس \Over{لا} كنسبة جيب قوس \Over{بج} الى جيب قوس \Over{جا} وقد جرت العادة فى امثال هذه المثلثات بان تسمى قوس \Over{بج} ميل قوس \Over{اج} وهو حصّة قوس \Over{اج} من غاية ميل دائرة \Over{اه} عن دائرة \Over{اد} الذى يكون بقدر زاوية \Over{ا} وان قيس قوس \Over{بج} الى قوس \Over{با} سميت بذلك الاعتبار ميلا ثانيا لها وابو الريحان يسميها عرضا لها فقوس \Over{بج} ميل اول لقوس \Over{اج} وميل ثان لقوس \Over{اب} او ميل لتلك وعرض لهذه ونسبة جيوب الميول بعضها الى بعض كنسبة جيوب قسيها بعضها الى بعض فنسبة جيب كل ميل الى جيب قوسه كنسبة جيب ميل آخر الى جيب قوسه}
\Row{The rule still holds if triangle \Pt{ABG} does not lie on top of triangle \Pt{AED}, as long as their angles at \Pt{A} are equal and the angles at \Pt{B} and \Pt{D} are right. Here is the drawing for that case. So in all triangles formed by arcs of great circles that have one angle equal and a right angle in each, the ratio of the sine of the side subtending the equal angle to the sine of the side subtending the right angle is one and the same. All these ratios equal the ratio of the sine of the equal angle to the sine of the right angle. This proof follows the method of Abū Naṣr and Abū al-Wafā{\textquoteright}, though they put it in different words.}{وان لم ينطبق مثلث \Over{ابج} على مثلث \Over{اهد} وتساوت زاوية \Over{ا} فيهما وكانت زاويتا \Over{ب} \Over{د} قائمتين كان الحكم ثابتا وهذه صورة الشكل على ذلك التقدير فقد بان من ذلك ان نسبة جيب وتر الزاوية المتساوية الى جيب وتر القائمة فى جميع المثلثات الحادثة من القسى العظام التى تتساوى احدى زواياها ويكون فى كل واحدة زاوية قائمة نسبة واحدة لكونها جميعا كنسبة جيب الزاوية المتساوية الى جيب القائمة وهذا البرهان على طريقة ابى نصر وابى الوفآء وان كانت العبارات مختلفة}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{110}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{511}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{110}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{511}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{512}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{512}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{111}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{513}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{111}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{513}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{514}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{514}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{110}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{511}}}\hfil \vtop{\kern0pt\hbox{\LatFig{512}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{111}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{513}}}\hfil \vtop{\kern0pt\hbox{\LatFig{514}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec23}{Another method, by the emir Ab\81\153 Na\9036\143r}{Another method, by the emir Abū Naṣr}{طريق اخر للأمير ابى نصر}{}
\Row{There is another way to lay out the proof of this claim. He arranges the two triangles so that one does not lie on top of the other, with their right angles on the same side and their equal angles opposite each other. Let triangles \Pt{ABG} and \Pt{AED} meet at the angle at \Pt{A}, the point where arcs \Pt{BE} and \Pt{GD} cross, and let the angles at \Pt{B} and \Pt{D} be right. I say that the sine of arc \Pt{BG} is to the sine of arc \Pt{GA} as the sine of arc \Pt{DE} is to the sine of arc \Pt{EA}.}{فى تقرير البرهان على هذا المطلوب طريق آخر وهو انه جعل المثلثين غير منطبق احدهما على الآخر على وجه تكون القائمتان فى جهة واحدة والمتساويتان على التقابل فليتصل مثلثا \Over{ابج} \Over{اهد} على زاوية \Over{ا} وهى نقطة التقاطع بين قوس \Over{به} \Over{جد} ولتكن زاويتا \Over{ب} \Over{د} قائمتين اقول فنسبة \PrAr{112}جيب قوس \Over{بج} الى جيب قوس \Over{جا} كنسبة جيب قوس \Over{ده} الى جيب قوس \Over{ها}}
\Row{Proof: From the center of the sphere, the point \Pt{Z}, draw the radii \Pt{ZB}, \Pt{ZA}, and \Pt{ZD}. Each is the line two of these circles have in common, as we know. From point \Pt{G}, in the plane of circle \Pt{GB}, draw \Pt{GK} perpendicular to \Pt{BZ}, the line the great circles \Pt{GB} and \Pt{BE} have in common. Since the plane of circle \Pt{BG} is at right angles to that of \Pt{BE}, \Pt{GK} is perpendicular to the plane of circle \Pt{BE}. From \Pt{E} likewise draw in the plane of circle \Pt{ED} the perpendicular \Pt{ET} to \Pt{DZ}. It is perpendicular to the plane of circle \Pt{DG}, as before.}{برهانه نخرج من مركز الكرة وهو نقطة \Over{ز} انصاف اقطار عليها \Over{زب} \Over{زا} \Over{زد} وكل واحد منها فصل مشترك بين دائرتين من هذه الدوائر كما هو معلوم ونخرج من نقطة \Over{ج} فى سطح دائرة \Over{جب} عمود \Over{جك} على \Over{بز} الذى هو الفصل المشترك بين عظيمتى \Over{جب} \Over{به} ولكون سطح دائرة \Over{بج} على سطح \Over{به} على قوائم يكون \Over{جك} عمودا على سطح دائرة \Over{به} وايضا نخرج من \Over{ه} فى سطح دائرة \Over{هد} عمود \Over{هط} على \Over{دز} ويكون عمودا على سطح دائرة \Over{دج} كما مر}
\Row{Again, from point \Pt{G}, in the plane of circle \Pt{AG}, draw to \Pt{AZ}, the line the planes have in common, the perpendicular \Pt{GH}. Draw \Pt{KH} in the plane of circle \Pt{BE}. This gives triangle \Pt{GKH}, with a right angle at \Pt{K}. From point \Pt{E} likewise, in the plane of circle \Pt{AE}, draw to \Pt{AZ} the perpendicular \Pt{EL}. Draw \Pt{TL}. This gives triangle \Pt{ETL}, with a right angle at \Pt{T}. Now in triangles \Pt{GKH} and \Pt{ETL}, the sides \Pt{GH} and \Pt{TL} lie in the same plane, that of circle \Pt{GD}, and both are perpendicular to \Pt{AZ}.}{ونخرج من نقطة \Over{ج} ايضا فى سطح دائرة \Over{اج} على \Over{از} الفصل المشترك عمود \Over{جح} ونصل \Over{كح} فى سطح دائرة \Over{به} فيحدث مثلث \Over{جكح} وتكون زاوية \Over{ك} منه قائمة ونخرج ايضا من نقطة \Over{ه} فى سطح دائرة \Over{اه} على \Over{از} عمود \Over{هل} ونصل \Over{طل} فيحدث مثلث \Over{هطل} وتكون زاوية \Over{ط} منه قائمة ففى مثلثى \Over{جكح} \Over{هطل} ضلعا \Over{جح} \Over{طل} فى سطح دائرة واحدة هى دائرة \Over{جد} عمودان على \Over{از}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{518}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{518}}}\hfil}\vskip 2pt}}
\Row{We drew \Pt{GH} perpendicular to it, and \Pt{TL} is perpendicular to it by the lemma. The sides \Pt{HK} and \Pt{EL} are also perpendicular to \Pt{AZ}, and both lie in the plane of circle \Pt{BE}. So the angles at \Pt{H} and \Pt{L} are equal. Since the angles at \Pt{K} and \Pt{T} are right, triangles \Pt{GKH} and \Pt{ETL} are similar. Thus \Pt{GK}, the sine of arc \Pt{GB}, is to \Pt{GH}, the sine of arc \Pt{GA}, as \Pt{ET}, the sine of arc \Pt{ED}, is to \Pt{EL}, the sine of arc \Pt{EA}, and that is what we wanted. If we lay one triangle over the other, the figure looks like this.}{اما \Over{جح} فلانا فرضناه عمودا واما \Over{طل} فبحكم المقدمة المذكورة وايضا ضلعا \Over{حك} \Over{هل} عمودان على \Over{از} وهما فى سطح دائرة \Over{به} فلذلك تكون زاويتا \Over{ح} \Over{ل} متساويتين وكانت زاويتا \Over{كط} قائمتين فمثلثا \Over{جكح} \Over{هطل} متشابهان ونسبة \Over{جك} جيب قوس \Over{جب} الى \Over{جح} جيب قوس \Over{جا} كنسبة \Over{هط} جيب قوس \Over{هد} الى \Over{هل} جيب قوس \Over{ها} وذلك ما اردناه وان جعلنا المثلثين متطابقين يصير الشكل هكذا}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{113}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{520}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{113}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{520}}}\hfil}\vskip 2pt}}
\Row{The proof goes as before. If in this drawing we make \Pt{AE} and \Pt{AD} quarters, point \Pt{L} falls on point \Pt{Z}, that is, on the center. Then the sine of arc \Pt{BG} is to the sine of arc \Pt{GA} as the sine of angle \Pt{A} is to the sine of the right angle.}{وتقرير البرهان يكون كما مر وان فرضنا فى هذه الصورة \Over{اه} \Over{اد} ربعين وقعت نقطة \Over{ل} على نقطة \Over{ز} اعنى المركز فتكون نسبة جيب قوس \Over{بج} الى جيب قوس \Over{جا} كنسبة جيب زاوية \Over{ا} الى جيب الزاوية القائمة}
\HeadD{sec24}{Another proof, also by the emir Ab\81\153 Na\9036\143r}{Another proof, also by the emir Abū Naṣr}{برهان آخر ايضاً للأمير ابى نصر}{}
\Row{Take the triangles \Pt{AGB} and \Pt{AED} made of arcs of great circles again, with angle \Pt{A} shared and the angles at \Pt{B} and \Pt{D} right. About the pole \Pt{A}, at the distance of arc \Pt{AG}, draw arc \Pt{GN}, and at the distance of arc \Pt{AE} draw arc \Pt{EM}. They belong to two parallel circles because they have the same pole. Since they lie between the two great circles \Pt{AE} and \Pt{AD} that pass through their poles, the arcs are similar, as is shown in Theodosius’s \emph{Spherics}. Their planes are at right angles to the planes of the great circles that pass through their poles, and the centers of the two parallel circles lie on the axis \Pt{AZ}. From points \Pt{G} and \Pt{N}, in the plane of the parallel circle \Pt{NG}, draw lines \Pt{GH} and \Pt{NH} to the center of the circle, point \Pt{H}. These are two of its radii. Since \Pt{AH} is perpendicular to the plane of the parallel circle, angles \Pt{NHA} and \Pt{GHA} are right. Also draw from points \Pt{E} and \Pt{M} the two radii \Pt{EL} and \Pt{ML} of the parallel circle \Pt{EM}, for \Pt{L} is its center.}{نعيد مثلثى \Over{اجب} \Over{اهد} من القسى العظام ونجعل زاوية \Over{ا} مشتركة وزاويتا \Over{ب} \Over{د} قائمتين ونرسم على قطب \Over{ا} ببعد قوس \Over{اج} قوس \Over{جن} وببعد قوس \Over{اه} قوس \Over{هم} فيكونان من مدارين متوازيين لكونهما على قطب واحد ولكونهما بين عظيمتى \Over{اه} \Over{اد} المارتين بقطبيهما تكونان متشابهتين كما تبين فى كتاب الاكر لثاؤذوسيوس ويقوم سطحاهما على سطوح العظام المارة بقطبيهما على قوائم ويكون مركز المدارين على محور \Over{از} ويخرج من نقطتى \Over{ج} \Over{ن} فى سطح مدار \Over{نج} خطى \Over{جح} \Over{نح} الى مركز المدار وهو نقطة \Over{ح} فيكونان نصفى قطرين له ولكون \Over{اح} عمودا على سطح المدار تكون زاويتا \Over{نحا} \Over{جحا} قائمتين وايضا نخرج من نقطتى \Over{ه} \Over{م} نصفى قطرى \Over{هل} \Over{مل} لمدار \Over{هم} فان \Over{ل} مركز المدار}
\Row{From points \Pt{E} and \Pt{G} draw the perpendiculars \Pt{ET} and \Pt{GK} in the planes of their parallel circles to the lines those circles have in common with circle \Pt{AD}, namely \Pt{ML} and \Pt{NH}. The perpendiculars will be perpendicular to the plane of circle \Pt{AD}, since the planes of the parallel circles are at right angles to it. Each perpendicular is the line the plane of its parallel circle has in common with the plane of its great circle: \Pt{ET} is the line common to parallel circle \Pt{EM} and circle \Pt{ED}, and \Pt{GK} the line common to parallel circle \Pt{GN} and circle \Pt{GB}. Since points \Pt{D}, \Pt{T}, and \Pt{Z} lie in the planes of circles \Pt{DE} and \Pt{AD}, the line \Pt{DTZ} is straight, and it is a radius of the sphere. Likewise, the points \Pt{B}, \Pt{K}, and \Pt{Z} lie on the straight line \Pt{BZ}, which is a radius of the sphere. So each perpendicular is the sine both of the arc of the parallel circle and of the arc of the great circle: \Pt{ET} is the sine of arc \Pt{EM} and the sine of arc \Pt{ED}, and \Pt{GK} is the sine of arc \Pt{GN} and the sine of arc \Pt{GB}.}{ويخرج من نقطتى \Over{ه} \Over{ج} عمودى \Over{هط} \Over{جك} فى سطحى مداريهما على الفصل المشترك بين المدارين ودائرة \Over{اد} وهما خطا \Over{مل} \Over{نح} فيكونان عمودين على سطح دائرة \Over{اد} لكون سطحى \PrAr{114}المدارين قائمتين عليه على قوائم ويكون كل واحد منهما فصلا مشتركا بين سطحى مداريهما وبين سطحى دائرتيهما العظيمتين اعنى \Over{هط} فصل مشترك بين مدار \Over{هم} ودائرة \Over{هد} و \Over{جك} فصل مشترك بين مدار \Over{جن} ودائرة \Over{جب} ولكون نقط \Over{د} \Over{ط} \Over{ز} فى سطحى دائرة \Over{ده} \Over{اد} يكون خط \Over{دطز} مستقيما وهو نصف قطر الكرة وكذلك نقط \Over{بكز} تقع على خط \Over{بز} المستقيم وهو نصف قطر الكرة فيكون كل واحد من العمودين جيب القوس من المدار وللقوس من العظيمة اعنى \Over{هط} جيب قوس \Over{هم} وجيب قوس \Over{هد} و \Over{جك} جيب قوس \Over{جن} وجيب قوس \Over{جب}}
\Row{The sines of similar arcs of different circles stand in equal ratios to their respective radii. So \Pt{ET}, the sine of arc \Pt{EM}, is to \Pt{EL}, the radius of its parallel circle, as \Pt{GK}, the sine of arc \Pt{GN}, is to \Pt{GH}, the radius of its parallel circle. Since \Pt{ET} is the sine of arc \Pt{ED}, \Pt{EL} is the sine of arc \Pt{EA}, \Pt{GK} is the sine of arc \Pt{GB}, and \Pt{GH} is the sine of arc \Pt{GA}, the sine of arc \Pt{ED} is to the sine of arc \Pt{EA} as the sine of arc \Pt{GB} is to the sine of arc \Pt{GA}. In other words, the sine of each declination is to the sine of its arc as the sine of another declination is to the sine of its arc, and as the sine of angle \Pt{A} is to the sine of the right angle, that is, the radius. We get that last ratio when \Pt{AD} and \Pt{AE} are quarters, and that is what we wanted.}{ولكون نسب جيوب القسى المتشابهة من الدوائر المختلفة الى انصاف اقطارها متساوية تكون نسبة \Over{هط} جيب قوس \Over{هم} الى \Over{هل} نصف قطر المدار كنسبة \Over{جك} جيب قوس \Over{جن} الى \Over{جح} نصف قطره ولان \Over{هط} جيب قوس \Over{هد} و \Over{هل} جيب قوس \Over{ها} و \Over{جك} جيب قوس \Over{جب} و \Over{جح} جيب قوس \Over{جا} تكون نسبة جيب قوس \Over{هد} الى جيب قوس \Over{ها} كنسبة جيب قوس \Over{جب} الى جيب قوس \Over{جا} اعنى نسبة جيب كل ميل الى جيب قوسه كنسبة جيب ميل آخر الى جيب قوسه وكنسبة جيب زاوية \Over{ا} الى جيب القائمة اعنى نصف القطر وذلك اذا كانا \Over{اد} \Over{اه} ربعين وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{113}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{524}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{113}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{524}}}\hfil}\vskip 2pt}}
\HeadD{sec25}{Another proof, by Ab\81\153 al-Waf\81\001\82\276 al-B\81\153zj\81\001n\81\053}{\PrEn{114}Another proof, by Abū al-Wafā{\textquoteright} al-Būzjānī}{\PrAr{114}برهان اخر وهو لأبى الوفآء البوزجانى}{}
\Row{Take triangles \Pt{ABG} and \Pt{ADE} again, with equal angles at \Pt{A} and right angles at \Pt{B} and \Pt{D}. Let them either meet or lie one over the other at \Pt{A}. From the larger arc \Pt{ED} cut off an arc \Pt{DH} equal to the smaller arc \Pt{BG}, and draw the straight line \Pt{HG}. Since the planes of circles \Pt{HD} and \Pt{GB} are at right angles to the plane of circle \Pt{BD}, \Pt{HG} is parallel to the plane of circle \Pt{BD}. The perpendiculars drawn to it from points \Pt{H} and \Pt{G}—that is, the sines of the two equal arcs whose ends are joined by \Pt{HG}—are equal.}{نعيد مثلثى \Over{ابج} \Over{اده} على ان زاوية \Over{ا} فيهما متساوية وزاويتى \Over{ب} \Over{د} قائمتان اما على الاتصال او على الانطباق عند \Over{ا} ونفصل من قوس \Over{هد} العظمى \Over{دح} مساوية لـ\Over{بج} الصغرى ونرسم \Over{حج} على الاستقامة ولكون سطحى \PrAr{115}دائرتى \Over{حد} \Over{جب} قائمتان على دائرة \Over{بد} على قوائم يكون \Over{حج} موازيا لسطح دائرة \Over{بد} ويكون العمودان الخارجان من نقطتى \Over{ح} \Over{ج} عليه اعنى جيبى قوسين متساويين اللذين بطرفيهما \Over{حج} متساويين}
\Row{Draw the chords \Pt{EH} and \Pt{EG} and the radii \Pt{ZD} and \Pt{ZA}. Since chord \Pt{EH} and radius \Pt{ZD} lie in the plane of circle \Pt{ED}, and \Pt{ED} is no greater than a quarter, they meet \Sl{}at \Pt{T}\Sr{}. For the same reason, let chord \Pt{EG} and radius \Pt{ZA}, which lie in the plane of \Pt{GE}, meet at \Pt{K}. Then \Pt{TK} lies on the line the plane of triangle \Pt{EHG} and the plane of circle \Pt{DB} have in common. Draw \Pt{TK}. The two lines \Pt{HG} and \Pt{TK} lie in the same plane and do not meet, so they are parallel.}{ونخرج وترى \Over{هح} \Over{هج} ونصفى قطرى \Over{زد} \Over{زا} ولكون وتر \Over{هح} ونصف قطر \Over{زد} فى سطح دائرة \Over{هد} وليس \Over{هد} اعظم من الربع فهما يتلاقيان \Sr{}على \Over{ط}\Sl{} وليتلاق لمثله وتر \Over{هج} ونصف قطر \Over{زا} الكائنين فى سطح \Over{جه} على \Over{ك} ويكون \Over{طك} على الفصل المشترك بين سطح مثلث \Over{هحج} وسطح دائرة \Over{دب} ونصل \Over{طك} وخطا \Over{حج} \Over{طك} الكائنين فى سطح واحد لا يتلاقيان فهما متوازيان}
\Row{Now \Pt{ET} is to \Pt{TH} as \Pt{EK} is to \Pt{KG}. As we showed in the lemmas for the spherical cutting figure, the ratio of \Pt{ET} to \Pt{TH} is the ratio of the sine of arc \Pt{ED} to the sine of arc \Pt{DH}, which is equal to \Pt{BG}. The ratio of \Pt{EK} to \Pt{KG} is the ratio of the sine of arc \Pt{EA} to the sine of arc \Pt{AG}. So the sine of arc \Pt{ED} is to the sine of arc \Pt{BG} as the sine of arc \Pt{EA} is to the sine of arc \Pt{GA}. That is, the sines of the declinations are in the same ratio as the sines of their arcs. If \Pt{AD} and \Pt{AE} are quarters, the sine of each declination is to the sine of its arc as the sine of the angle is to the sine of the right angle, and that is what we wanted.}{ونسبة \Over{هط} الى \Over{طح} كنسبة \Over{هك} الى \Over{كج} وكما بينا فى مقدمات القطاع الكرى تكون نسبة \Over{هط} الى \Over{طح} كنسبة جيب قوس \Over{هد} الى جيب قوس \Over{دح} المساوية لـ\Over{بج} ونسبة \Over{هك} الى \Over{كج} كنسبة جيب قوس \Over{ها} الى جيب قوس \Over{اج} فنسبة جيب قوس \Over{هد} الى جيب قوس \Over{بج} كنسبة جيب قوس \Over{ها} الى جيب قوس \Over{جا} اعنى نسبة جيوب الميول كنسبة جيوب قسيها وان كان \Over{اد} \Over{اه} ربعين تكون نسبة جيب كل ميل الى جيب قوسها كنسبة جيب زاوية الى جيب القائمة وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{114}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{527}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{114}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{527}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{528}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{528}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{114}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{527}}}\hfil \vtop{\kern0pt\hbox{\LatFig{528}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec26}{Another proof}{\PrEn{115}Another proof}{\PrAr{115}برهان اخر}{}
\Row{Abū al-Faḍl al-Tabrīzī\EnNote{Probably Abū al-{\textquoteleft}Abbās al-Faḍl ibn Ḥātim al-Nayrīzī, who wrote a commentary on the \emph{Almagest} about 900. In Arabic the two names differ in a few dots and strokes, and the French part of the edition of 1891 reads al-Nayrīzī here.} used this proof in his commentary on the \emph{Almagest}, and Abū Ja{\textquoteleft}far al-Khāzin also used it for specific problems such as finding particular declinations and ascensions on the right sphere. This was before these distinguished men put the figure in place of the cutting figure. Here is the proof as the two of them gave it.}{استعمله ابو الفضل التبريزى\ArNote{لعله أبو العباس الفضل بن حاتم النيريزي، صاحب شرح المجسطي، وكان نحو سنة ٩٠٠ للميلاد. والاسمان متقاربان في الخط، والقسم الفرنسي من طبعة ١٨٩١ يقرأ ههنا النيريزي.} فى شرح المجسطى وابو جعفر الخازن ايضا فى مطالب جزؤية مثل الميول الجزؤية والمطالع فى الكرة المستقيمة قبل ان اقامه هولآء الفضلآء مقام الشكل القطاع وتقريره على ما اورداه هكذا}
\Row{Let \Pt{ABG} be a triangle made of arcs of great circles, with a right angle at \Pt{B}. Extend sides \Pt{AB} and \Pt{AG} to make up quarters at points \Pt{D} and \Pt{E}. About pole \Pt{A} draw arc \Pt{DE}, and extend it and \Pt{BG} until they meet at \Pt{T}. Then \Pt{T} is the pole of circle \Pt{AD}. From the center of the sphere, which is \Pt{Z}, draw the radii \Pt{ZT}, \Pt{ZB}, \Pt{ZE}, and \Pt{ZD}. Since \Pt{TD} and \Pt{TB} are quarters, angles \Pt{TZD} and \Pt{TZB} are right, and \Pt{TZ} is perpendicular to the plane of circle \Pt{AD}.}{فليكن مثلث \Over{ابج} من القسى العظام وفيه زاوية \Over{ب} قائمة ويخرج ضلعى \Over{اب} \Over{اج} الى ان يتم الربعان عند نقطتى \Over{د} \Over{ه} ونرسم على قطب \Over{ا} قوس \Over{ده} ونخرجه ونخرج \Over{بج} الى ان يتلاقيا عند \Over{ط} فيكون \Over{ط} قطب دائرة \Over{اد} ونخرج من مركز الكرة وهو \Over{ز} انصاف اقطار عليها \Over{زط} \Over{زب} \Over{زه} \Over{زد} ولكون \Over{طد} \Over{طب} ربعين تكون زاويتا \Over{طزد} \Over{طزب} قائمتين و \Over{طز} عمودا على سطح دائرة \Over{اد}}
\Row{From point \Pt{G} draw \Pt{GH} perpendicular to the radius \Pt{EZ}, which is the line circles \Pt{AE} and \Pt{ED} have in common, where they meet at right angles. It will therefore be perpendicular to the plane of circle \Pt{ED}. From \Pt{G} draw \Pt{GS} perpendicular to \Pt{BZ}, the line circles \Pt{GB} and \Pt{AB} have in common. From \Pt{H} draw the perpendicular \Pt{HN}, in the plane of circle \Pt{ED}, to the line the planes have in common, which is \Pt{DZ}. The perpendiculars \Pt{GS} and \Pt{HN} lie in two circle planes that cut the plane of circle \Pt{ABD} at right angles along the lines they have in common with it. So they are perpendicular to the plane of circle \Pt{ABD}, and hence parallel to one another.}{ويخرج من نقطة \PrAr{116}\Over{ج} عمود \Over{جح} على نصف قطر \Over{هز} الذى هو الفصل المشترك بين دائرتى \Over{اه} \Over{هد} المتقاطعتين على قوائم فيكون عمودا على سطح دائرة \Over{هد} ومن \Over{ج} عمود \Over{جس} على \Over{بز} الذى هو الفصل المشترك بين دائرتى \Over{جب} \Over{اب} ومن \Over{ح} عمود \Over{حن} فى سطح دائرة \Over{هد} على الفصل المشترك الذى هو \Over{دز} فلكون عمودى \Over{جس} \Over{حن} فى سطح دائرتين قطعتا سطح دائرة \Over{ابد} على قوائم على فصلهما المشترك فهما عمودان على سطح دائرة \Over{ابد} فيكونان متوازيين}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{531}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{531}}}\hfil}\vskip 2pt}}
\Row{Another way to see it is this: \Pt{GS} and \Pt{TZ} lie in the plane of the same circle and are perpendicular to the same line of intersection, so they are parallel. The same goes for \Pt{HN} and \Pt{TZ}. Therefore \Pt{GS} and \Pt{HN} are parallel. Draw \Pt{NS}. Angles \Pt{HNS} and \Pt{GSN} are necessarily right. Since \Pt{HG} is perpendicular to the plane of circle \Pt{ED} and \Pt{HN} lies in that plane, angle \Pt{GHN} is also right. So the figure \Pt{GHNS} is a parallelogram.}{وبوجه آخر نقول لكون \Over{جس} \Over{طز} فى سطح دائرة واحدة عمودين على فصل مشترك يكونان متوازيين وكذلك \Over{حن} \Over{طز} فاذن \Over{جس} \Over{حن} متوازيان ونصل \Over{نس} ولا محالة تكون زاويتا \Over{حنس} \Over{جسن} قائمتين ولكون \Over{حج} عمودا على سطح دائرة \Over{هد} و \Over{حن} فى سطحها تكون زاوية \Over{جحن} ايضاً قائمة فيكون سطح \Over{جحنس} متوازى الاضلاع}
\Row{From \Pt{E} draw \Pt{EL} perpendicular to \Pt{DZ}. Then \Pt{EL} and \Pt{HN} are parallel, and triangles \Pt{ELZ} and \Pt{HNZ} are similar. Hence \Pt{LE} is to \Pt{EZ} as \Pt{NH} is to \Pt{HZ}. Now \Pt{LE} is the sine of arc \Pt{ED}, which measures angle \Pt{A}, and \Pt{EZ} is the sine of the right angle. \Pt{NH}, which equals \Pt{GS}, is equal to the sine of \Pt{BG}, and \Pt{HZ} equals the sine of \Pt{GA}, because \Pt{GH} is perpendicular to the radius \Pt{EZ} and \Pt{AG} is the complement of \Pt{EG} to a quarter. So the sine of angle \Pt{A} is to the sine of the right angle at \Pt{B} as the sine of side \Pt{BG} is to \Sl{}the sine of\Sr{} side \Pt{AG}, and that is what we wanted.}{ويخرج من \Over{ه} عمود \Over{هل} على \Over{دز} فيكون \Over{هل} \Over{حن} متوازيين ومثلثا \Over{هلز} \Over{حنز} متشابهين فتكون نسبة \Over{له} الى \Over{هز} كنسبة \Over{نح} الى \Over{حز} و \Over{له} جيب قوس \Over{هد} التى هى قدر زاوية \Over{ا} و \Over{هز} جيب الزاوية القائمة و \Over{نح} المساوى لـ\Over{جس} يساوى جيب \Over{بج} و \Over{حز} يساوى جيب \Over{جا} لان \Over{جح} عمود على نصف قطر \Over{هز} و \Over{اج} تمام \Over{هج} من الربع فاذن نسبة جيب زاوية \Over{ا} الى جيب زاوية \Over{ب} القائمة كنسبة جيب ضلع \Over{بج} الى \Sr{}جيب\Sl{} ضلع \Over{اج} وذلك ما اردناه}
\HeadD{sec27}{Another method}{\PrEn{117}Another method}{\PrAr{117}طريق اخرى}{}
\Row{The proof Abū Maḥmūd al-Khujandī gave is very close to this one. In fact, it is the same proof. Take triangle \Pt{ABG} again, complete the quarters \Pt{AE} and \Pt{AD}, and from \Pt{Z}, the center, draw the radii \Pt{ZA}, \Pt{ZD}, \Pt{ZE}, and \Pt{ZB}. Show that \Pt{AZ} is perpendicular to the plane of circle \Pt{ED}, and hence to the radii \Pt{EZ} and \Pt{DZ}. Draw \Pt{GH} perpendicular to the plane of circle \Pt{ED}, and \Pt{GS} and \Pt{HN} perpendicular to the plane of circle \Pt{ABD}. Draw \Pt{NS} and show that the figure with sides \Pt{GH} and \Pt{NS} is a parallelogram with right angles. Draw the perpendicular \Pt{EL} and show that it is parallel to the perpendicular \Pt{HN} and that triangles \Pt{ELZ} and \Pt{HNZ} are similar.}{والبرهان الذى اورده ابو محمود الخجندى قريب من هذا البرهان جداً بل هو هو وذلك ان نعيد مثلث \Over{ابج} ونتمم \Over{اه} \Over{اد} ربعين ونخرج من \Over{ز} المركز انصاف اقطار عليها \Over{زا} \Over{زد} \Over{زه} \Over{زب} ونبين ان \Over{از} عمود على سطح دائرة \Over{هد} فيكون عمودا على انصاف اقطار \Over{هز} \Over{دز} ونخرج عمود \Over{جح} على سطح دائرة \Over{هد} وعمودى \Over{جس} \Over{حن} على سطح دائرة \Over{ابد} ونصل \Over{نس} ونبين ان \Over{جح} \Over{نس} متوازيا الاضلاع قائم الزوايا ونخرج عمود \Over{هل} ونبين انه مواز لعمود \Over{حن} وان مثلثى \Over{هلز} \Over{حنز} متشابهان}
\Row{Draw the perpendicular \Pt{GT} in the plane of circle \Pt{AE} to the line the planes have in common, along which \Pt{AZ} lies. It will be parallel to \Pt{H}–\Pt{Z}, and the angles at \Pt{Z} and \Pt{T} will be right. Since \Pt{GH} is perpendicular to \Pt{EZ}, angle \Pt{GHZ} is right too. So the figure with sides \Pt{GH} and \Pt{ZT} is also a parallelogram with right angles. Thus \Pt{ZH}, that is, \Pt{GT}, the sine of arc \Pt{AG}, is to \Pt{HN}, that is, \Pt{GS}, the sine of arc \Pt{GB}, as \Pt{ZE}, the radius, or rather the sine of the right angle, is to \Pt{EL}, the sine of angle \Pt{A}. If we take another point on arc \Pt{AE}, the same holds for it. So all the ratios of the sines of the arcs to the sines of their declinations are equal, and that is what we wanted.}{ونخرج عمود \Over{جط} فى سطح دائرة \Over{اه} على الفصل المشترك الذى عليه \Over{از} ويكون موازيا لـ\Over{ح} \Over{ز} وتكون زوايا \Over{ز} \Over{ط} قوائم ولكون \Over{جح} عمودا على \Over{هز} تكون زاوية \Over{جحز} ايضا قائمة فيكون سطح \Over{جح} \Over{زط} ايضاً متوازى الاضلاع قائم الزوايا ونسبة \Over{زح} اعنى \Over{جط} جيب قوس \Over{اج} الى \Over{حن} اعنى \Over{جس} جيب قوس \Over{جب} كنسبة \Over{زه} نصف القطر بل جيب القائمة الى \Over{هل} جيب زاوية \Over{ا} وان فرضت على قوس \Over{اه} نقطة اخرى كان حكمها هذا الحكم فاذن نسب جيوب القسى الى جيوب الميول متساوية وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{535}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{535}}}\hfil}\vskip 2pt}}
\HeadD{sec28}{Another proof, by Ab\81\153 al-Ray\9036\045\81\001n}{Another proof, by Abū al-Rayḥān}{برهان آخر لأبى ريحان}{}
\Row{Take triangle \Pt{ABG} again and complete the quarters \Pt{AE} and \Pt{AD}. Mark a point \Pt{H} on arc \Pt{AE} distinct from \Pt{G}, and draw the great-circle arc \Pt{HN} cutting \Pt{AD} at right angles. The angles at \Pt{B} and \Pt{N} are then right. About the pole of circle \Pt{AD} draw two arcs \Pt{GL} and \Pt{HK} from two parallel circles, one passing through point \Pt{G} and the other through point \Pt{H}. Thus they are parallel to the quarter \Pt{AD}. Draw the perpendiculars \Pt{GM} and \Pt{HT} to the radius \Pt{ZE}. Clearly \Pt{ZM} equals the sine of arc \Pt{AG} and \Pt{ZT} equals the sine of arc \Pt{AH}, since \Pt{GM} is the sine of arc \Pt{GE}, the complement of \Pt{GA}, and \Pt{HT} is the sine of arc \Pt{EH}, the complement of arc \Pt{AH}.}{نعيد مثلث \Over{ابج} ونتمم ربعى \Over{اه} \Over{اد} ونعلم على قوس \Over{اه} نقطة \Over{ح} فى غير موضع \Over{ج} ونرسم \Over{حن} من العظام قاطعة لـ\Over{اد} على قوائم فتكون \PrAr{118}زاويتا \Over{ب} \Over{ن} قائمتين ونرسم على قطب دائرة \Over{اد} قوسين عليها \Over{جل} \Over{حك} من مدارين احدهما يمر بنقطة \Over{ج} والآخر بنقطة \Over{ح} فيكونان متوازيين لربع \Over{اد} ونخرج عمودى \Over{جم} \Over{حط} على نصف قطر \Over{زه} وظاهر ان \Over{زم} يساوى جيب قوس \Over{اج} و \Over{زط} يساوى جيب قوس \Over{اح} وذلك لكون \Over{جم} جيب قوس \Over{جه} تمام \Over{جا} و \Over{حط} جيب قوس \Over{هح} تمام قوس \Over{اح}}
\Row{From points \Pt{M} and \Pt{T}, the feet of the two perpendiculars, draw \Pt{MO} and \Pt{TS} perpendicular to the radius \Pt{ZD}. Since the plane of circle \Pt{ED} cuts the plane of circle \Pt{AD} at right angles, it cuts the planes of both parallel circles at right angles as well, for it passes through their common pole. The perpendicular \Pt{GM} lies in the plane of circle \Pt{AE} and is perpendicular to the line the planes have in common, along which \Pt{ZE} lies. So it is perpendicular to the plane of circle \Pt{ED}. Since it meets the circumference of the parallel circle and that circle’s plane is at right angles to this plane, this very perpendicular lies in the plane of parallel circle \Pt{GL}.}{ونخرج من نقطتى \Over{م} \Over{ط} موقعى العمودين عمودى \Over{مع} \Over{طس} على نصف قطر \Over{زد} ولأنّ سطح دآئرة \Over{هد} تقطع سطح دآئرة \Over{اد} على قوآئم فهو يقطع سطح هذين المدارين على قوائم اذ مر بقطب الجميع وعمود \Over{جم} لكونه فى سطح دائرة \Over{اه} قائما على الفصل المشترك الذى عليه \Over{زه} فيكون عمودا على سطح دائرة \Over{هد} ولكونه مارا بمحيط المدار وكون المدار قائما على هذا السطح يكون هذا العمود بعينه فى سطح مدار \Over{جل}}
\Row{Draw the line \Pt{LM}, the line the plane of circle \Pt{DE} and that of parallel circle \Pt{GL} have in common. Since the plane of circle \Pt{DA} is parallel to the plane of parallel circle \Pt{GL}, and the plane of circle \Pt{DE} cuts both, the two lines it has in common with them, along which \Pt{DZ} and \Pt{LM} lie, are parallel. And \Pt{OM} is perpendicular to both, so the sine of arc \Pt{DL} is equal and parallel to \Pt{OM}. In the same way we show that \Pt{ST} is equal to the sine of \Pt{DK}.}{ونخرج خط \Over{لم} وهو الفصل المشترك بين سطح دائرة \Over{ده} ومدار \Over{جل} ولتوازى سطح دائرة \Over{دا} وسطح مدار \Over{جل} ووقوع سطح دائرة \Over{ده} عليهما يكون الفصلان المشتركان اللذان عليهما \Over{دز} \Over{لم} متوازيين و \Over{عم} عمود عليهما فيكون جيب قوس \Over{دل} مساويا وموازيا لـ\Over{عم} ونبين بمثل هذا البيان ان \Over{سط} مساو لجيب \Over{دك}}
\Row{Now \Pt{DL} and \Pt{BG} are arcs of two great circles that pass through the pole of the parallel circles, and they lie between parallel circles. So they are equal, as shown in the \emph{Spherics}. The same holds for \Pt{KD} and \Pt{HN}. Thus \Pt{OM} equals the sine of \Pt{BG}, and \Pt{ST} equals the sine of \Pt{HN}. Since \Pt{ZM} is to \Pt{MO} as \Pt{ZT} is to \Pt{TS}, the sine of arc \Pt{AG} is to the sine of arc \Pt{GB} as the sine of arc \Pt{AH} is to the sine of arc \Pt{HN}. That is, the ratios of the sines of the arcs to the sines of their declinations are equal, and that is what we wanted. This is what those distinguished scholars have said on the subject.}{ثم نقول \Over{دل} \Over{بج} قوسان من عظيمتين مارتان بقطب المتوازية وقد وقعا بين دوائر متوازية فهى متساوية لما تبين فى كتاب الاكر وكذلك \Over{كد} و \Over{حن} فيكون \Over{عم} مساويا لجيب \Over{بج} و \Over{سط} مساويا لجيب \Over{حن} ولما كانت نسبة \Over{زم} الى \Over{مع} كنسبة \Over{زط} الى \Over{طس} تكون نسبة جيب قوس \Over{اج} الى جيب قوس \Over{جب} كنسبة جيب \PrAr{119}قوس \Over{اح} الى جيب قوس \Over{حن} اعنى نسب جيوب القسى الى جيوب ميولها متساوية وذلك ما اردناه فهذا ما ذكره هؤلآء الافاضل فى هذا الباب}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{118}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{538}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{118}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{538}}}\hfil}\vskip 2pt}}
\HeadD{sec29}{Another proof, derived from the cutting figure}{\PrEn{119}Another proof, derived from the cutting figure}{\PrAr{119}برهان اخر مستنبط من الشكل القطاع}{}
\Row{Take the triangle again, with a right angle at \Pt{B}. Complete the quarters \Pt{AD} and \Pt{AE}, draw arc \Pt{DE}, and extend it and the subtending side \Pt{BG} until they meet at \Pt{Z}. By composition, the ratio of the sine of arc \Pt{ZD} to the sine of arc \Pt{ED} is compounded of the ratio of the sine of arc \Pt{ZB} to the sine of arc \Pt{BG} and the ratio of the sine of arc \Pt{GA} to the sine of arc \Pt{AE}. Since \Pt{ZD} and \Pt{ZB} are quarters, the angles at \Pt{D} and \Pt{B} being right, we have among the four remaining magnitudes the sine of arc \Pt{AG} to the sine of arc \Pt{GB} as the sine of arc \Pt{AE}, that is, the sine of the right angle, to the sine of arc \Pt{DE}, the sine of angle \Pt{A}. And that is what we wanted.}{نعيد المثلث وفيه زاوية \Over{ب} قائمة ونتمم ربعى \Over{اد} \Over{اه} ونرسم قوس \Over{ده} ونخرجه ونخرج وتر \Over{بج} الى ان يلتقيا عند \Over{ز} فبالتركيب نسبة جيب قوس \Over{زد} الى جيب قوس \Over{هد} مؤلفة من نسبة جيب قوس \Over{زب} الى جيب قوس \Over{بج} ومن نسبة جيب قوس \Over{جا} الى جيب قوس \Over{اه} ولان \Over{زد} \Over{زب} ربعان لكون زاويتى \Over{د} \Over{ب} قائمتين تكون فى الاربعة الباقية نسبة جيب قوس \Over{اج} الى جيب قوس \Over{جب} كنسبة جيب قوس \Over{اه} اعنى جيب الزاوية القائمة الى جيب قوس \Over{ده} جيب زاوية \Over{ا} وذلك ما اردناه}
\Row{Or put it this way. By composition, the ratio of the sine of arc \Pt{GB} to the sine of arc \Pt{BZ} is compounded of the ratio of the sine of arc \Pt{GA} to the sine of arc \Pt{AE} and the ratio of the sine of arc \Pt{ED} to the sine of arc \Pt{DZ}. Of these six magnitudes, \Pt{ZB}, \Pt{EA}, and \Pt{ZD} are quarters, and their sines are equal to the radii. If we take the radius as the unit, as Abū al-Rayḥān does, then the size of the compound ratio of the sine of arc \Pt{GB} to the sine of arc \Pt{BZ} is the sine of arc \Pt{GB} itself. The size of the first ratio, that of the sine of arc \Pt{GA} to the sine of arc \Pt{AE}, is the sine of arc \Pt{GA} itself. The size of the second ratio, that of the sine of arc \Pt{ED} to the sine of arc \Pt{DZ}, is the sine of arc \Pt{ED} itself.}{وبوجه آخر نسبة جيب قوس \Over{جب} الى جيب قوس \Over{بز} بالتركيب مؤلفة من نسبة جيب قوس \Over{جا} الى جيب قوس \Over{اه} ومن نسبة جيب قوس \Over{هد} الى جيب قوس \Over{دز} ففى هذه المقادير الستة \Over{زب} \Over{ها} \Over{زد} ارباع وجيوبها بقدر انصاف الاقطار واذا جعلناه احادا كما يجعله ابو الريحان كان قدر نسبة جيب قوس \Over{جب} الى جيب قوس \Over{بز} المؤلفة هو جيب قوس \Over{جب} بعينه وقدر نسبة جيب قوس \Over{جا} الى جيب قوس \Over{اه} الاولى هو جيب قوس \Over{جا} بعينه وقدر نسبة جيب قوس \Over{هد} الى جيب قوس \Over{دز} الثانية هو جيب قوس \Over{هد} بعينه}
\Row{So multiply the sine of arc \Pt{GA} by the sine of arc \Pt{ED}, and you get the sine of arc \Pt{GB}. Multiply the sine of arc \Pt{GB} by one, and the result is \Sl{}the sine of\Sr{} \Pt{GB} itself. Thus the sine of arc \Pt{GA} times the sine of arc \Pt{ED} equals the sine of arc \Pt{GB} times one. It follows that the sine of arc \Pt{GA} is to the sine of arc \Pt{GB} as one, the radius and the sine of the right angle, is to the sine of arc \Pt{ED}, that is, the sine of angle \Pt{A}, and that is what we wanted. If we put another arc in place of arc \Pt{AG}, the same rule applies to it as to arc \Pt{AG}. So the ratios of the sines of the arcs to the sines of their declinations all equal the ratio of the whole sine to the sine of angle \Pt{A}. This completes our discussion of the proof of this figure.}{واذن اذا ضرب جيب قوس \Over{جا} فى جيب قوس \Over{هد} حصل جيب قوس \Over{جب} وجيب قوس \Over{جب} اذا ضرب فى الواحد كان الحاصل هو نفس \Sr{}جيب\Sl{} \Over{جب} فجيب قوس \Over{جا} فى جيب قوس \Over{هد} كجيب قوس \Over{جب} فى الواحد ولذلك \PrAr{120}تكون نسبة جيب قوس \Over{جا} الى جيب قوس \Over{جب} كنسبة الواحد الذى هو نصف القطر وجيب القائمة الى جيب قوس \Over{هد} اعنى جيب زاوية \Over{ا} وذلك ما اردناه واذا كان بدل قوس \Over{اج} قوسا آخر كان حكمها حكم قوس \Over{اج} فاذن نسبة جيوب القسى الى جيوب ميولها كنسبة الجيب كله الى جيب زاوية \Over{ا} وههنا تمام الكلام فى البرهان على هذا الشكل}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{119}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{542}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{119}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{542}}}\hfil}\vskip 2pt}}
\HeadD{sec30}{How the figure that suffices applies to the remaining triangles}{\PrEn{120}How the figure that suffices applies to the remaining triangles}{\PrAr{120}اعتبار حكم الشكل المغنى فى سآئر المثلثات}{}
\Row{For acute and obtuse triangles, the claim is the one we stated at the beginning of the chapter: the sines of the sides are in the same ratios to one another as the sines of the angles subtended by those sides. Let \Pt{ABG} be a triangle made of arcs of great circles, with no right angle. I say that the sine of side \Pt{AB} is to the sine of side \Pt{AG} as the sine of angle \Pt{G}, which side \Pt{AB} subtends, is to the sine of angle \Pt{B}, which side \Pt{AG} subtends.}{واما فى المثلثات الحاد الزوايا والمنفرج الزاوية فالدعوى ما ذكرناه فى صدر الفصل وهو ان نسبة جيوب الاضلاع بعضها الى بعض كنسبة جيوب الزوايا الموترة بتلك الاضلاع بعضها الى بعض فليكن مثلث \Over{ابج} من القسى العظام غير قائم الزاوية اقول فنسبة جيب ضلع \Over{اب} الى جيب ضلع \Over{اج} كنسبة جيب زاوية \Over{ج} الموترة بضلع \Over{اب} الى جيب زاوية \Over{ب} الموترة بضلع \Over{اج}}
\Row{Proof: Draw an arc of a great circle through the pole of circle \Pt{BG} and through point \Pt{A}, and let it meet circle \Pt{BG} at \Pt{D} at right angles. If the angles at \Pt{B} and \Pt{G} are both acute, point \Pt{D} lies inside the triangle. If one of them is obtuse, it lies outside the triangle on the side of the obtuse angle.\EnNote{If both are obtuse, the arc again meets \Pt{BG} inside the triangle, and the proof is the same.} In one of these two drawings, let the angle at \Pt{B} be obtuse.}{برهانه نرسم قوسا من عظيمة تمر بقطب دائرة \Over{بج} وبنقطة \Over{ا} ولتلق دائرة \Over{بج} على \Over{د} على قوائم فان كانت زاويتا \Over{ب} و \Over{ج} حادتين وقعت نقطة \Over{د} داخل المثلث وان كانت احديهما منفرجة وقعت خارج المثلث مما يلى الزاوية المنفرجة\ArNote{فإن كانتا منفرجتين لقيت القوس \Over{بج} داخل المثلث أيضا، والبرهان واحد.} ولتكن فى احدى هاتين الصورتين زاوية \Over{ب} منفرجة}
\Row{In either case we get two right triangles, the first \Pt{ABD} and the second \Pt{AGD}. In the first triangle, the sine of arc \Pt{AB} is to the sine of arc \Pt{AD} as the sine of the right angle, that is, of angle \Pt{D}, is to the sine of angle \Pt{B}. In the second triangle, the sine of arc \Pt{AD} is to the sine of arc \Pt{AG} as the sine of angle \Pt{G} is to the sine of the right angle, that is, of angle \Pt{D}. By disturbed equality, the sine of arc \Pt{AB} is to the sine of arc \Pt{AG} as the sine of angle \Pt{G} is to the sine of angle \Pt{B}, and that is what we wanted.}{وعلى التقديرين يحدث مثلثان قائما الزاوية احدهما \Over{ابد} والثانى \Over{اجد} ففى المثلث الاول تكون نسبة جيب قوس \Over{اب} الى جيب قوس \Over{اد} كنسبة جيب الزاوية القائمة اعنى زاوية \Over{د} الى جيب زاوية \Over{ب} وفى المثلث الثانى نسبة جيب قوس \Over{اد} الى جيب قوس \Over{اج} كنسبة جيب زاوية \Over{ج} الى جيب الزاوية القائمة اعنى زاوية \PrAr{121}\Over{د} فبالمساواة المضطربة نسبة جيب قوس \Over{اب} الى جيب قوس \Over{اج} كنسبة جيب زاوية \Over{ج} الى جيب زاوية \Over{ب} وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{120}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{546}}}\hfil \vtop{\kern0pt\hbox{\LatFig{547}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{120}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{547}}}\hfil \vtop{\kern0pt\hbox{\ArFig{546}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{120}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{546}}}\hfil \vtop{\kern0pt\hbox{\LatFig{547}}}\hfil}\vskip 2pt}}{}
\fi
\Row{\PrEn{121}Or, to put it another way, we have four further magnitudes in proportion in the first triangle, and another four in proportion in the second triangle. The second and third of the first four are equal, respectively, to the first and fourth of the second four. So the rectangle formed by the second and third of the first four equals the rectangle formed by the first and fourth of the second four. It follows that the rectangle formed by the first and fourth of the first four equals the rectangle formed by the second and third of the second four. So the first of the first four, that is, the sine of arc \Pt{AB}, is to the second of the second four, that is, the sine of arc \Pt{AG}, as the third of the second four, that is, the sine of angle \Pt{G}, is to the fourth of the first magnitudes, that is, the sine of angle \Pt{B}, and that is what we wanted.}{\PrAr{121}وبوجه آخر لنا اربعة مقادير اخرى متناسبة فى المثلث الاول واربعة مقادير اخرى متناسبة فى المثلث الثانى وكان الثانى والثالث من الاربعة الاولى مساويين للاول والرابع من الاربعة الثانية فسطح الثانى فى الثالث من الاربعة الاولى مساو لسطح الاول فى الرابع فى الاربعة الثانية ويلزم منه ان يكون سطح الاول فى الرابع فى الاربعة الاولى مساويا لسطح الثانى فى الثالث من الاربعة الثانية ونسبة الاول من الاربعة الاولى اعنى جيب قوس \Over{اب} الى الثانى من الاربعة الثانية اعنى جيب قوس \Over{اج} كنسبة الثالث من الاربعة الثانية اعنى جيب زاوية \Over{ج} الى الرابع من المقادير الاولى اعنى جيب زاوية \Over{ب} وذلك ما اردناه}
\HeadD{sec31}{Another proof, by the emir Ab\81\153 Na\9036\143r}{Another proof, by the emir Abū Naṣr}{برهان اخر للأمير ابى نصر}{}
\Row{Take triangle \Pt{ABG} again, in one form with all its angles acute and in another with angle \Pt{B} obtuse. Extend \Pt{BA} and \Pt{BG} so that each of the arcs \Pt{BD} and \Pt{BK} is a quarter, and likewise arcs \Pt{GE} and \Pt{GT}. Draw the great-circle arcs \Pt{TE} and \Pt{KD}. They measure angles \Pt{G} and \Pt{B} if both are acute; if \Pt{B} is obtuse, the second arc measures the complement of the obtuse angle to the half circle. In either case the sines of the two arcs are the sines of angles \Pt{G} and \Pt{B}.}{نعيد مثلث \Over{ابج} فى صورة حادّ الزوايا وفى صورة منفرج زاوية \Over{ب} ونخرج \Over{با} \Over{بج} الى ان تصير كل واحدة من قوسى \Over{بد} \Over{بك} ربعا وكذلك قوسا \Over{جه} \Over{جط} ونرسم قوسى \Over{طه} \Over{كد} من العظام وهما قدرا زاويتى \Over{ج} \Over{ب} ان كانتا حادتين وتمام قدر \Over{ب} المنفرجة من نصف الدور ان كانت منفرجة وعلى التقديرين يكون جيباهما جيبى زاويتى \Over{ج} \Over{ب}}
\Row{Let the center of the sphere be \Pt{Z}, and draw from it the radii \Pt{ZB}, \Pt{ZG}, \Pt{ZD}, \Sl{}\Pt{ZE},\Sr{} \Pt{ZT}, and \Pt{ZK}. Each is clearly the line two circles have in common. From point \Pt{A} draw three perpendiculars. The first lies in the plane of circle \Pt{AB} and meets the line the planes have in common, along which \Pt{BZ} lies. This is \Pt{AM}, and it is necessarily parallel to the diameter \Pt{DZ}. The second is the perpendicular \Pt{AL} in the plane of circle \Pt{GA}, drawn to the line the planes have in common, along which \Pt{GZ} lies. It is parallel to the diameter \Pt{EZ}. The third is the perpendicular \Pt{AN} to the plane of circle \Pt{TBG}. Draw \Pt{NM} and \Pt{NL}. Each is perpendicular to the line its planes have in common, as was shown in the lemma.}{وليكن مركز الكرة \Over{ز} ونخرج منه انصاف اقطار \Over{زب} \Over{زج} \Over{زد} \Sr{}\Over{زه}\Sl{} \Over{زط} \Over{زك} ويكون كل واحد منها فصل مشترك بين دائرتين وذلك ظاهر ونخرج من نقطة \Over{ا} ثلثة اعمدة احدها فى سطح دائرة \Over{اب} على الفصل المشترك الذى عليه \Over{بز} وهو \Over{ام} ويكون لا محالة موازيا لقطر \Over{دز} والثانى عمود \Over{ال} فى سطح دائرة \Over{جا} على الفصل المشترك الذى عليه \Over{جز} ويكون موازيا لقطر \Over{هز} والثالث عمود \Over{ان} على سطح دائرة \Over{طبج} ونصل \Over{نم} \Over{نل} فيكونان عمودين على الفصل المشترك كما بين فى المقدمة}
\Row{From \Pt{E} draw the perpendicular \Pt{EH} to the line the planes have in common, along which \Pt{TZ} lies. It is in the plane of circle \Pt{ET}. Since circle \Pt{TBG} passes through the pole of that circle, which is point \Pt{G}, the plane of circle \Pt{TE} cuts the plane of circle \Pt{TBG} at right angles. Draw the perpendicular \Pt{DS} as well, and show that it is perpendicular to the plane of circle \Pt{TBG}.}{ويخرج من \Over{ه} عمود \Over{هح} على الفصل المشترك الذى عليه \Over{طز} ويكون فى سطح دائرة \Over{هط} ولكون دائرة \PrAr{122}\Over{طبج} مارة بقطبها الذى هو نقطة \Over{ج} يكون سطح دائرة \Over{طه} قاطعا لسطح دائرة \Over{طبج} على قوائم ونخرج ايضا عمود \Over{دس} ونبين انه عمود على سطح دائرة \Over{طبج}}
\Row{With that established, we show that triangles \Pt{ANL} and \Pt{EHZ} are similar because the sides \Pt{AL} and \Pt{EZ} are parallel, as are the sides \Pt{AN} and \Pt{EH}, and the sides \Pt{NL} and \Pt{HZ}. We show in the same way that triangles \Pt{ANM} and \Pt{DSZ} are similar. So the ratio of side \Pt{AM} to side \Pt{AN} in triangle \Pt{AMN} is the ratio of side \Pt{ZD}, the radius, to side \Pt{DS} in triangle \Pt{DZS}. The ratio of side \Pt{AN} to side \Pt{AL} in triangle \Pt{ANL} is the ratio of side \Pt{EH} to side \Pt{EZ}, the radius, in triangle \Pt{EHZ}.}{واذا تقرر ذلك نبين تشابه مثلثى \Over{انل} \Over{هحز} لتوازى ضلعى \Over{ال} \Over{هز} وضلعى \Over{ان} \Over{هح} وضلعى \Over{نل} \Over{حز} وتشابه مثلثى \Over{انم} \Over{دسز} بمثل ذلك فتكون نسبة ضلع \Over{ام} الى ضلع \Over{ان} من مثلث \Over{امن} كنسبة ضلع \Over{زد} نصف القطر الى ضلع \Over{دس} من مثلث \Over{دزس} ونسبة ضلع \Over{ان} الى ضلع \Over{ال} من مثلث \Over{انل} كنسبة ضلع \Over{هح} الى ضلع \Over{هز} نصف القطر من مثلث \Over{هحز}}
\Row{Since \Pt{ZD} and \Pt{ZE} are equal, we can treat them alike. By disturbed equality, \Pt{AM} is to \Pt{AL} as \Pt{EH} is to \Pt{DS}. Now \Pt{AM} is the sine of side \Pt{BA}, \Pt{AL} is the sine of side \Pt{AG}, \Pt{EH} is the sine of \Pt{TE}, that is, the sine of angle \Pt{G}, and \Pt{DS} is the sine of \Pt{DK}, that is, the sine of angle \Pt{B}. So the sine of arc \Pt{AB} is to the sine of arc \Pt{AG} as the sine of angle \Pt{G} is to the sine of angle \Pt{B}, and that is what we wanted.}{وحكم \Over{زد} \Over{زه} لتساويهما واحد فبالمساواة المضطربة نسبة \Over{ام} الى \Over{ال} كنسبة \Over{هح} الى \Over{دس} و \Over{ام} هو جيب ضلع \Over{با} و \Over{ال} هو جيب ضلع \Over{اج} و \Over{هح} هو جيب \Over{طه} اعنى جيب زاوية \Over{ج} و \Over{دس} جيب \Over{دك} اعنى جيب زاوية \Over{ب} فنسبة جيب قوس \Over{اب} الى جيب قوس \Over{اج} كنسبة جيب زاوية \Over{ج} الى جيب زاوية \Over{ب} وذلك ما اردناه}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{551}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{551}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.989}{\LatFig{552}}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\scalebox{0.989}{\ArFig{552}}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{551}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{552}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec32}{On the branches of the figure that suffices and what follows from them}{On the branches of the figure that suffices and what follows from them}{الكلام فى فروع المغنى ولواحقها}{}
\Row{The first branch. In every right-angled triangle formed by arcs of great circles, the sine of the complement of one of the two sides enclosing the right angle is to the sine of the complement of the side that subtends the right angle as the sine of the right angle is to the sine of the complement of the third side. Let the triangle be \Pt{ABG} and the right angle be \Pt{B}. I say that the sine of the complement of side \Pt{BG} is to the sine of the complement of side \Pt{AG} as the whole sine is to the sine of the complement of side \Pt{AB}.}{الفرع الاول كل مثلث قائم الزاوية من القسى العظام فنسبة جيب تمام احد ضلعى القائمة الى جيب تمام وترها كنسبة جيب القائمة الى جيب تمام الضلع الثالث فليكن المثلث \Over{ابج} والقائمة زاوية \Over{ب} نقول فنسبة جيب تمام ضلع \Over{بج} الى جيب تمام ضلع \Over{اج} كنسبة الجيب كله الى جيب تمام ضلع \Over{اب}}
\Row{\PrEn{123}Proof: Extend \Pt{AG} and \Pt{AB} to complete the quarters \Pt{AE} and \Pt{AD}, and extend \Pt{DE} and \Pt{BG} to \Pt{Z}, the pole of \Pt{AD}. The cutting figure \Pt{DZAG} is formed from full quarters, and its angles \Pt{E}, \Pt{D}, and \Pt{B} are right. By what we established in the figure that suffices, the sine of arc \Pt{ZG} is to the sine of arc \Pt{GE} as the sine of arc \Pt{ZB} is to the sine of arc \Pt{BD}. Now \Pt{ZG} is the complement of \Pt{GB}, \Pt{GE} is the complement of \Pt{GA}, \Sl{}the sine of\Sr{} \Pt{ZB} is the greatest sine, and \Pt{BD} is the complement of \Pt{AB}. So the sine of the complement of \Pt{BG} is to the sine of the complement of \Pt{GA} as the greatest sine is to the sine of the complement of \Pt{AB}, and that is what we wanted.}{\PrAr{123}برهانه نخرج \Over{اج} \Over{اب} الى تمام ربعى \Over{اه} \Over{اد} ونخرج \Over{ده} \Over{بج} الى \Over{ز} وهو قطب \Over{اد} فقطاع \Over{دزاج} من ارباع تامة وفيه زوايا \Over{ه} \Over{د} \Over{ب} قوائم ولما مر فى الشكل المغنى تكون نسبة جيب قوس \Over{زج} الى جيب قوس \Over{جه} كنسبة جيب قوس \Over{زب} الى جيب قوس \Over{بد} و \Over{زج} هو تمام \Over{جب} و \Over{جه} هو تمام \Over{جا} و \Sr{}جيب\Sl{} \Over{زب} الجيب الاعظم و \Over{بد} تمام \Over{اب} فاذن نسبة جيب تمام \Over{بج} الى جيب تمام \Over{جا} كنسبة الجيب الاعظم الى جيب تمام \Over{اب} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{556}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{556}}}\hfil}\vskip 2pt}}
\Row{Here is another way. Abū al-Faḍl al-Tabrīzī and Abū Ja{\textquoteleft}far al-Khāzin each gave, in his commentary on the \emph{Almagest}, a figure for finding ascensions from which this proof can be seen.}{وبوجه آخر قد اورده ابو الفضل التبريزى وابو جعفر الخازن كل واحد منهما فى تفسيره للمجسطى شكلا لمعرفة المطالع يتبين هذا البرهان منه}
\Row{To set out the proof, take the figure we gave on their authority in proving the figure that suffices. Show by the argument given there that \Pt{GHNS} is a right-angled parallelogram and that the perpendicular \Pt{GH} is perpendicular to the plane of circle \Pt{ED}. Then \Pt{SN}, which is parallel to it, is perpendicular to that plane as well, and triangle \Pt{SNZ} is right-angled, since its angle \Pt{N} is right. From \Pt{B} draw the perpendicular \Pt{BO} to \Pt{DZ} in the plane of circle \Pt{AB}. Since \Pt{SN} lies in that same plane, triangles \Pt{ZBO} and \Pt{ZSN} are similar, and \Pt{ZS}, the sine of the complement of \Pt{BG}, is to \Pt{SN}, which equals \Pt{GH}, namely the sine of the complement of \Pt{AG}, as \Pt{ZB}, the radius, namely the greatest sine, is to \Pt{BO}, the sine of the complement of \Pt{AB}. And that is what we wanted.}{وتقريره بان نعيد الشكل الذى اوردناه رواية عنهما للبرهان على المغنى ونبين بالبيان المذكور هناك ان سطح \Over{جحنس} متوازى الاضلاع قائم الزوايا وان عمود \Over{جح} عمود على سطح دائرة \Over{هد} فيكون \Over{سن} الموازى له ايضا عمودا على ذلك السطح ويكون مثلث \Over{سنز} قائم الزاوية فان زاوية \Over{ن} فيه قائمة ونخرج من \Over{ب} عمود \Over{بع} على \Over{دز} فى سطح دائرة \Over{اب} و \Over{سن} فى ذلك السطح فيكون مثلثا \Over{زبع} \Over{زسن} متشابهين ونسبة \Over{زس} جيب تمام \Over{بج} الى \Over{سن} المساوى لـ\Over{جح} اعنى جيب \PrAr{124}تمام \Over{اج} كنسبة \Over{زب} نصف القطر اعنى الجيب الاعظم الى \Over{بع} جيب تمام \Over{اب} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{123}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{558}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{123}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{558}}}\hfil}\vskip 2pt}}
\Row{\PrEn{124}The second branch. In every right-angled triangle formed by arcs of great circles, the sine of the complement of a non-right angle is to the sine of the complement of the side that subtends it as the sine of the other non-right angle is to the sine of the right angle. Take triangle \Pt{ABG} again, with angle \Pt{B} right. I say that the sine of the complement of angle \Pt{A} is to the sine of the complement of side \Pt{BG} as the sine of angle \Pt{G} is to the sine of the right angle \Pt{B}.}{\PrAr{124}الفرع الثانى كل مثلث قائم الزاوية من القسى العظام فنسبة جيب تمام زاوية منه غير القائمة الى جيب تمام وترها كنسبة جيب الزاوية الاخرى غير القائمة الى جيب الزاوية القائمة ونعيد مثلث \Over{ابج} وفيه زاوية \Over{ب} قائمة نقول فنسبة جيب تمام زاوية \Over{ا} الى جيب تمام ضلع \Over{بج} كنسبة جيب زاوية \Over{ج} الى جيب زاوية \Over{ب} القائمة}
\Row{Proof: Complete the cutting figure \Pt{DAZE} with full quarters, so that in triangle \Pt{GEZ} angle \Pt{E} is also right. By the figure that suffices, the sine of \Pt{EZ} is to the sine of \Pt{ZG} as the sine of angle \Pt{G} is to \Sl{}the sine of\Sr{} the right angle \Pt{E}. Now \Pt{EZ} is the complement of \Pt{DE}, which is the measure of angle \Pt{A}, and \Pt{GZ} is the complement of \Pt{BG}, the side that subtends angle \Pt{A}. So in triangle \Pt{ABG} the sine of the complement of angle \Pt{A} is to the sine of the complement of side \Pt{BG} as the sine of angle \Pt{G} is to the sine of the right angle. That is what we wanted. All the problems based on the branches of the figure that suffices turn on these two branches.}{برهانه نتمم قطاع \Over{دازه} من الارباع التامة فيكون فى مثلث \Over{جهز} ايضا زاوية \Over{ه} فيه قائمة وفيه بحكم الشكل المغنى تكون نسبة جيب \Over{هز} الى جيب \Over{زج} كنسبة جيب زاوية \Over{ج} الى \Sr{}جيب\Sl{} زاوية \Over{ه} القائمة ولكون \Over{هز} تمام \Over{ده} التى هى قدر زاوية \Over{ا} و \Over{جز} تمام \Over{بج} التى هى وتر زاوية \Over{ا} يكون فى مثلث \Over{ابج} نسبة جيب تمام زاوية \Over{ا} الى جيب تمام ضلع \Over{بج} كنسبة جيب زاوية \Over{ج} الى جيب الزاوية القائمة وذلك ما اردناه وعلى هذين الفرعين تدور جميع المسآئل المبنية على فروع الشكل المغنى}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{561}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{561}}}\hfil}\vskip 2pt}}
\Row{The emir Abū Naṣr said: In a right-angled triangle formed by arcs of great circles, every non-right angle equals the complement of the declination of the complement of the side that subtends it, when the greatest declination equals the other non-right angle of the triangle. Conversely, the side that subtends the angle is the complement of an arc whose declination has as its complement the measure of the angle subtended by that side, the greatest declination being as we have just described. For the measure of angle \Pt{A} in triangle \Pt{ABG} in the cutting figure we gave in the second branch is \Pt{DE}, the complement of \Pt{EZ}. Now \Pt{EZ} is the declination of arc \Pt{GZ} when the greatest declination equals angle \Pt{G}, and arc \Pt{GZ} is the complement of arc \Pt{BG}. So \Pt{DE} is the complement of the declination of the complement of \Pt{BG}, with the declination reckoned as described.}{قال الأمير أبو نصر كل زاوية غير القائمة فى مثلث قائم الزاوية الكائن من القسى العظام يكون بقدر تمام ميل تمام وترها من الميل الذى يكون اعظمه بقدر الزاوية الاخرى غير القائمة من ذلك المثلث وبالعكس يكون وترها تمام قوس يكون تمام ميلها هو قدر الزاوية الموترة بهذا الوتر والميل من الذى وصفنا اعظمه وذلك ان قدر زاوية \Over{ا} من مثلث \Over{ابج} من القطاع الذى اوردناه فى الفرع الثانى هو \Over{ده} التى هى تمام \Over{هز} و \Over{هز} ميل قوس \Over{جز} من الميل الذى يكون اعظمه بقدر زاوية \Over{ج} وقوس \Over{جز} تمام قوس \Over{بج} فاذن \Over{ده} تمام ميل تمام \Over{بج} من الميل الموصوف}
\Row{\PrEn{125}And side \Pt{BG} is the complement of \Pt{GZ}, the arc whose declination, reckoned according to angle \Pt{G}, is arc \Pt{ZE}, the complement of angle \Pt{A}. This gives the relationship between the angle and the side that subtends it. In calculation, though, its use comes down to the second branch.}{\PrAr{125}وايضا ضلع \Over{بج} تمام \Over{جز} التى هى قوس ميلها بحسب زاوية \Over{ج} هو قوس \Over{زه} الذى هو تمام زاوية \Over{ا} وهذا المعنى يفيد النسبة التى بين الزاوية والوتر اما فى العمل ففائدته راجعة الى الفرع الثانى}
\Row{Here is another branch. I say that the sine of the complement of the non-right angle is to the sine of the complement of the side that subtends it as the sine of the side that subtends the other non-right angle is to \Sl{}the sine of\Sr{} the side that subtends the right angle. That is, the sine of the complement of angle \Pt{A} is to the sine of the complement of arc \Pt{BG} as the sine of arc \Pt{BA}, the side that subtends angle \Pt{G}, is to the sine of arc \Pt{AG}, the side that subtends the right angle. The reason is that the sine of arc \Pt{EZ} is to the sine of arc \Pt{ZG} as the sine of arc \Pt{BA} is to the sine of arc \Pt{AG}, as was shown in the figure that suffices.}{وههنا فرع آخر وهو ان نقول نسبة جيب تمام الزاوية غير القائمة الى جيب تمام وترها كنسبة جيب وتر الزاوية الاخرى غير القائمة الى \Sr{}جيب\Sl{} وتر الزاوية القائمة اعنى نسبة جيب تمام زاوية \Over{ا} الى جيب تمام قوس \Over{بج} كنسبة جيب قوس \Over{با} التى هى وتر زاوية \Over{ج} الى جيب قوس \Over{اج} التى هى وتر القائمة والعلة فيه ان نسبة جيب قوس \Over{هز} الى جيب قوس \Over{زج} كنسبة جيب قوس \Over{با} الى جيب قوس \Over{اج} كما بين فى المغنى}
\Row{This branch is not much use for finding unknowns, because with it the unknown can be found only when three things besides the right angle are known. With the figure that suffices and its last two branches it can be found from only two known things. People have given other branches of this figure and other things that follow from it, but what we have given is enough for our present purpose.}{وهذا الفرع ليس فى استخراج المجهولات بكثير النفع لان المجهول فيه لا يتبين الا بمعرفة ثلثة معلومات غير القائمة وبالمغنى وفرعيه الاخيرين يتبين بمعلومين فقط وقد ذكروا لهذا الشكل فروعا ولواحق غير ما قلناه وفيما ذكرناه كفاية بحسب ما نقصده الآن}
\Row{Abū Maḥmūd al-Khujandī called this figure “the rule of astronomy,” and others called it “the figure that suffices in place of the cutting figure.” Abū al-Rayḥān says in the \emph{Keys to the Science of the Shapes That Arise on the Surface of the Sphere} that the emir Abū Naṣr was the first to put this figure in place of the cutting figure. As for the name “the figure that suffices,” it was Kiyā Kūshyār ibn Labbān al-Jīlī who gave it that name.}{وقد لقب ابو محمود الخجندى هذا الشكل بقانون الهيئة وغيره لقبوه بالمغنى عن القطاع وذكر ابو الريحان فى كتاب مقاليد علم ما يحدث فى بسيط الكرة ان السبق فى اقامة هذا الشكل مقام الشكل القطاع كان للامير ابى نصر واما لقب المغنى فوسمه الكيا كوشيار بن لبان الجيلى به}
\Row{I say that this is open to question. In the second section of the first book of his work entitled the \emph{Royal Almagest}, at the head of chapter three, where he explains this figure, the emir Abū Naṣr uses these very words: “Chapter three: On what suffices in place of the cutting figure.” In that chapter, after mentioning the treatise Thābit ibn Qurra wrote on the different configurations of the cutting figure, he says: “He also wrote a fine treatise on what suffices in its place (meaning in place of the cutting figure), but anyone working with it still has to use the compound ratio.”}{اقول وفيه نظر لان الامير ابا نصر قال فى الجملة الثانية من المقالة الاولى من كتابه الموسوم بالمجسطى الشاهى فى صدر الباب الثالث المشتمل على بيان هذا الشكل بهذه العبارة » الباب الثالث فيما يغنى عن الشكل القطاع « وذكر فى هذا الباب بعد ان ذكر الرسالة التى عملها ثابت بن قرّة فى اختلاف وقوعات الشكل القطاع فقال » وعمل ايضا رسالة فيما يغنى عنه حسنة )يعنى عن الشكل القطاع( الا انه لابد لمن عمل بذلك من استعمال النسبة المؤلفة «}
\Row{I say that the emir Abū Naṣr mentioned it in his commentary on Menelaus, and I mentioned this in my account of the figure that suffices in place of the cutting figure. “As for me, I set out here what suffices\EnNote{The sentence before this one is a note in the margin of the manuscript, as the French part of the edition says (p. 163); the Arabic print has taken it into the text. Here the words of Abū Naṣr go on.} in place of the cutting figure and the compound ratio.” This shows that the emir Abū Naṣr either gave it the name as well or took the name from Thābit ibn Qurra. God knows best.}{اقول وقد ذكره الامير ابو نصر فى شرح مانالاؤس وقد ذكرت هذا فى الشكل المغنى عن القطاع واما انا فاذكر ههنا\ArNote{الجملة السابقة حاشية على هامش الأصل المخطوط كما ذُكر في القسم الفرنسي من الطبعة )ص ١٦٣(، وقد أُدخلت في المتن في المطبوع. ومن هنا يستأنف كلام أبي نصر.} ما يغنى عن الشكل القطاع والنسبة المؤلفة وهذا يدل ان اللقب ايضا وضعه الامير ابو نصر او اخذه من ثابت ابن قرّة واللّه اعلم}
\HeadC{1}{ch5.6}{Chapter Six: On the shadow figure, with an explanation of its branches and what follows from it}{\PrEn{126}Chapter Six}{On the shadow figure, with an explanation of its branches and what follows from it}{\PrAr{126}الفصل السادس}{فى الشكل الظلى وشرح فروعه ولواحقه}
\Row{According to Abū al-Rayḥān, no one disputes that Abū al-Wafā{\textquoteright} al-Būzjānī was the first to discover this figure. Its claim is that in a right-angled triangle formed by arcs of great circles, the sine of one of the two sides enclosing the right angle is to the sine of the right angle as the shadow of the other of those sides is to the shadow of the angle it subtends.}{السبق فى استنباط هذا الشكل لأبى الوفآء البوزجانى بلا تنازع من غيره على ما ذكره ابو الريحان والدعوى فيه ان فى مثلث القائم الزاوية الذى يكون من القسى العظام تكون نسبة جيب احد ضلعى القائمة الى جيب الزاوية القائمة كنسبة ظل الضلع الآخر من ضلعى القائمة الى ظل الزاوية الموترة به}
\Row{Before getting into the proof, I will say what I mean here by the shadow of an arc. At one end of the arc, draw a perpendicular to the diameter through that end. The shadow is the part of this perpendicular cut off by the two diameters through the ends of the arc. This perpendicular is parallel to the sine of the arc when the sine is drawn perpendicular to that diameter.}{وقبل الخوض فى البرهان عليها اقول المراد ههنا من ظل القوس هو ما يفصله قطران يمران بطرفى تلك القوس من العمود الخارج من احد طرفيها على القطر المار بذلك الطرف ويكون ذلك العمود موازيا لجيب تلك القوس اذا كان عمودا على ذلك القطر}
\Row{Let us draw a circle marked \Pt{ABGD} with center \Pt{E}, and mark off any arc on it, say arc \Pt{AB}. Draw the two diameters through points \Pt{A} and \Pt{B}, namely \Pt{AG} and \Pt{BD}. At \Pt{A} on \Pt{AG}, draw the perpendicular \Pt{AZ} until it meets diameter \Pt{DB} at \Pt{Z}. Then \Pt{AZ} is the shadow of arc \Pt{AB} and is parallel to \Pt{BH}, its sine. Also draw the perpendicular \Pt{ET} from the center to \Pt{AG}, and the perpendicular \Pt{TK} from point \Pt{T}. Then \Pt{TK} is the shadow of arc \Pt{TB} and \Pt{BL} is its sine, and these are the shadow and sine of \Sl{}the complement of\Sr{} arc \Pt{AB}.}{فلنرسم دائرة عليها \Over{ابجد} ومركزها \Over{ه} ونفصل منها قوسا ما هى قوس \Over{اب} ونخرج قطرين يمران بنقطتى \Over{ا} \Over{ب} هى قطرا \Over{اج} \Over{بد} ونخرج من \Over{ا} على \Over{اج} عمود \Over{از} الى ان تلاقى قطر \Over{دب} على \Over{ز} فـ\Over{از} هو ظل قوس \Over{اب} وهو مواز لـ\Over{بح} جيبها وايضا نخرج عمود \Over{هط} من المركز على \Over{اج} وعمود \Over{طك} من نقطة \Over{ط} فتكون \Over{طك} ظل قوس \Over{طب} و \Over{بل} جيبها وهما ظل \Sr{}تمام\Sl{} قوس \Over{اب} وجيبه}
\Row{When they speak of shadows, the astronomers call what we have called the shadow the first shadow, or reversed shadow, of arc \Pt{AB}, which in relation to the shadow is the arc of altitude. In relation to arc \Pt{AB} they call \Pt{TK} the second shadow, or level shadow. They call \Pt{ZE} the hypotenuse of the first shadow and \Pt{KE} the hypotenuse of the second shadow. For measuring the first shadow, they reckon the diameter in the same parts they use for sines and chords. For measuring the second shadow, they sometimes reckon it in twelve parts, which they call fingers, and sometimes in seven parts or six and a half, which they call feet.}{والمنجمون يسمون ما سميناه ظلا على الاظلال بالظل الاول والظل المعكوس لقوس \Over{اب} التى هى بالقياس الى الظل قوس الارتفاع ويسمون \Over{طك} بالقياس الى قوس \Over{اب} ظلا ثانيا وظلا مستويا ويسمون \Over{زه} بقطر الظل الاول و \Over{كه} بقطر الظل الثانى ويقدرون القطر لتقدير \PrAr{127}الظل الاول بالاجزآء التى يقدرونها للجيوب والاوتار ولتقدير الظل الثانى تارة باثنى عشر جزؤا يسمونها اصابع وتارة سبعة اجزآء او ستة اجزآء ونصف يسمونها اقداما}
\Row{So the first shadow of every arc is the second shadow of its complement, and vice versa. The shadow is to the radius as the sine of the arc is to the sine of its complement, and the shadow is to the hypotenuse of the shadow as the sine is to the radius. That follows from the similarity of triangles \Pt{ZAE} and \Pt{BHE}.}{فالظل الاول لكل قوس هو الظل الثانى لتمامها وبالعكس ونسبة الظل الى نصف القطر كنسبة جيب القوس الى جيب تمامها ونسبة الظل الى قطر الظل كنسبة الجيب الى نصف القطر وذلك لتشابه مثلثى \Over{زاه} \Over{بحه}}
\Row{Moreover, triangles \Pt{AZE} and \Pt{KTE} are similar: \Pt{AZ} and \Pt{ET} are parallel, and \Pt{AE} and \Pt{KT} are parallel, so that when \Pt{ZE} crosses the latter pair the alternate angles are equal, while angles \Pt{A} and \Pt{T} are right. Thus \Pt{ZA} is to \Pt{AE} as \Pt{ET}, that is, \Pt{AE}, is to \Pt{TK}. So the radius is a mean proportional between the shadow of an arc and the shadow of its complement. It follows that the ratio of the shadow of any arc to the shadow of another arc is the ratio of the shadows of their complements taken reciprocally. Also, the shadow of any arc is to the shadow of the complement of another arc as the shadow of the other arc is to the shadow of the complement of the first.}{وايضا لتشابه مثلثى \Over{ازه} \Over{كطه} لتوازى \Over{از} \Over{هط} وتوازى \Over{اه} \Over{كط} ووقوع \Over{زه} عليهما فتساوى المتبادلتان وزاويتا \Over{ا} و \Over{ط} قائمتان تكون نسبة \Over{زا} الى \Over{اه} كنسبة \Over{هط} اعنى \Over{اه} الى \Over{طك} فيكون نصف القطر فى النسبة وسطا بين ظل القوس وظل تمامها ويلزم منه ان تكون نسبة ظل كل قوس الى ظل قوس اخرى كنسبة ظلى تماميهما على التكافى وايضا تكون نسبة ظل كل قوس الى ظل تمام قوس آخر كنسبة ظل القوس الآخر الى ظل تمام القوس الاول}
\Row{If any number is multiplied by one number and divided by another, and one is a mean proportional between the multiplier and the divisor, the product and the quotient are the same number. For one is to the multiplier as the multiplicand is to the product, and one is to the divisor as the quotient is to the dividend. Inversely, the divisor is to one as the dividend is to the quotient. In the case we are considering, the ratio of the divisor to one is the ratio of one to the multiplier. So the dividend is to the quotient as the multiplicand is to the product. Alternately, the dividend is to the multiplicand as the quotient is to the product. By hypothesis, the multiplicand and the dividend are the same number. So the product and the quotient are the same number. Once that is established, if we take the radius to be one part, as Abū Rayḥān did, then multiplying any given number by the shadow of an arc gives the same result as dividing it by the shadow of the complement of that arc.}{وكل عدد ضرب فى عدد وقسم على عدد آخر وكان الواحد وسطا فى النسبة بين المضروب فيه والمقسوم عليه كان الحاصل من الضرب والخارج من القسمة عددا واحدا وذلك لان نسبة الواحد الى المضروب فيه يكون كنسبة المضروب الى الحاصل من الضرب ونسبة الواحد الى المقسوم عليه كنسبة الخارج من القسمة الى المقسوم وبالخلاف نسبة المقسوم عليه الى الواحد كنسبة المقسوم الى الخارج من القسمة ولما كانت فى الصورة المفروضة نسبة المقسوم عليه الى الواحد نسبة الواحد الى المضروب فيه تكون نسبة المقسوم الى الخارج من القسمة كنسبة المضروب الى حاصل الضرب وبالابدال نسبة المقسوم الى المضروب كنسبة الخارج من القسمة الى حاصل الضرب وكان المضروب والمقسوم فى الفرض عددا واحدا فاذن حاصل الضرب والخارج من القسمة يكون عددا واحدا واذا تقرر ذلك فانا اذا قدرنا نصف القطر بجزؤ واحد كما قدره ابو ريحان كان الحاصل من ضرب كل عدد فرض فى ظل قوس هو الخارج من قسمته على ظل تمام ذلك القوس}
\Row{Again, take any two numbers between which one is a mean proportional. Multiply one of them by a third number and divide the other by that third number. One is still a mean proportional between the product and the quotient. For one is to the third number, the multiplier, as the first number, the multiplicand, is to the product. And one is to the third number, the divisor, as the quotient is to the dividend. The rectangle of the multiplicand and the dividend, which equals the square of one, is equal to the rectangle of the product and the quotient. So the product times the quotient also equals the square of one, and one is a mean proportional between them. That being so, take any number, multiply the shadow of an arc by it, and divide the shadow of the complement of that arc by it. The product and the quotient are shadows with the radius as the mean proportional between them, and their arcs together make a quarter of the full circle.}{وايضا كل عددين كان الواحد وسطا بينهما فى النسبة ضرب احدهما فى عدد ثالث وقسم الآخر على ذلك العدد الثالث كان الواحد ايضا وسطا بين حاصل الضرب والخارج من القسمة وذلك لان نسبة الواحد الى العدد الثالث المضروب فيه كنسبة العدد الاول الذى هو المضروب الى حاصل \PrAr{128}الضرب ونسبة الواحد الى العدد الثالث المقسوم عليه ايضا كنسبة الخارج من القسمة الى المقسوم وسطح المضروب فى المقسوم المساوى لمربع الواحد مساو لسطح حاصل الضرب فى الخارج من القسمة فضرب حاصل الضرب فى الخارج من القسمة ايضا مساو لمربع الواحد والواحد وسط فى النسبة بينهما واذا كان ذلك كذلك فكل عدد ضرب فيه ظل قوس وقسم عليه ظل تمام ذلك القوس كان الحاصل من الضرب والخارج من القسمة ظلين بتوسط نصف القطر بينهما ويكون قوساهما معا مثل ربع الدور}
\Row{Again, suppose one is a mean proportional between \Pt{A} and \Pt{B}, and also between \Pt{G} and \Pt{D}. Multiply \Pt{A} by \Pt{G} to get \Pt{E}, and \Pt{B} by \Pt{D} to get \Pt{Z}. One is a mean proportional between \Pt{E} and \Pt{Z}. For one is to \Pt{G} as \Pt{A} is to \Pt{E}. Inversely, \Pt{G} is to one as \Pt{E} is to \Pt{A}. And one is to \Pt{D} as \Pt{B} is to \Pt{Z}. But \Pt{G} is to one as one is to \Pt{D}. So \Pt{E} is to \Pt{A} as \Pt{B} is to \Pt{Z}, and \Pt{E} times \Pt{Z} equals \Pt{A} times \Pt{B}, which equals the square of one. Thus \Pt{E} times \Pt{Z} equals the square of one, and one is a mean proportional between them. Again, divide \Pt{A} by \Pt{G} to get \Pt{E}, and \Pt{B} by \Pt{D} to get \Pt{Z}. One is a mean proportional between \Pt{E} and \Pt{Z}. For one is to \Pt{G} as \Pt{E} is to \Pt{A}. Inversely, \Pt{G} is to one as \Pt{A} is to \Pt{E}. And one is to \Pt{D} as \Pt{Z} is to \Pt{B}. So \Pt{A} is to \Pt{E} as \Pt{Z} is to \Pt{B}, and the rectangle of \Pt{A} and \Pt{B} is equal to the rectangle of \Pt{E} and \Pt{Z}. Thus one is a mean proportional between \Pt{E} and \Pt{Z}.}{وايضا اذا كان الواحد وسطا فى النسبة تارة بين \Over{ا} و \Over{ب} وتارة بين \Over{ج} و \Over{د} وضرب \Over{ا} فى \Over{ج} فحصل \Over{ه} و \Over{ب} فى \Over{د} فحصل \Over{ز} كان الواحد وسطا فى النسبة بين \Over{ه} و \Over{ز} وذلك لان نسبة الواحد الى \Over{ج} كنسبة \Over{ا} الى \Over{ه} وبالخلاف نسبة \Over{ج} الى الواحد كنسبة \Over{ه} الى \Over{ا} ونسبة الواحد الى \Over{د} كنسبة \Over{ب} الى \Over{ز} لكن نسبة \Over{ج} الى الواحد كنسبة الواحد الى \Over{د} فنسبة \Over{ه} الى \Over{ا} كنسبة \Over{ب} الى \Over{ز} و \Over{ه} فى \Over{ز} كـ\Over{ا} فى \Over{ب} الذى هو كمربع الواحد فـ\Over{ه} فى \Over{ز} مساو لمربع الواحد فالواحد وسط بينهما فى النسبة وايضا ان قسم \Over{ا} على \Over{ج} فحصل \Over{ه} وقسم \Over{ب} على \Over{د} فحصل \Over{ز} كان الواحد وسطا بين \Over{ه} و \Over{ز} وذلك لان نسبة الواحد الى \Over{ج} كنسبة \Over{ه} الى \Over{ا} وبالخلاف نسبة \Over{ج} الى الواحد كنسبة \Over{ا} الى \Over{ه} ونسبة الواحد الى \Over{د} كنسبة \Over{ز} الى \Over{ب} فنسبة \Over{ا} الى \Over{ه} كنسبة \Over{ز} الى \Over{ب} وسطح \Over{ا} فى \Over{ب} \Sr{}مساو\Sl{} لسطح \Over{ه} فى \Over{ز} فالواحد وسط فى النسبة بين \Over{ه} و \Over{ز}}
\Row{It follows that if we multiply the shadow of one arc by the shadow of another, and multiply the shadow of the complement of one of those arcs by the shadow of the complement of the other, the two products are the shadows of arcs that are complements of one another. Likewise in division: if we divide the shadow of one arc by the shadow of another and divide the shadow of the complement of the first by the shadow of the complement of the second, the two quotients are the shadows of arcs that are complements of one another.}{وتبين منه انا اذا ضربنا ظل قوس فى ظل قوس وضربنا ظل تمام احد القوسين فى ظل تمام الاخرى كان الحاصلان من الضربين ظلى قوسين احديهما تمام الاخرى وكذلك فى القسمة اذا قسمنا ظل قوس على ظل قوس وقسمنا ظل تمام الاولى على ظل تمام الثانى كان الخارجان من القسمة ظلى قوسين احديهما تمام الاخرى}
\Row{Again, take two numbers such as \Pt{A} and \Pt{B}. Divide \Pt{A} by \Pt{B} to get \Pt{G}, and \Pt{B} by \Pt{A} to get \Pt{D}. One is a mean proportional between \Pt{G} and \Pt{D}. In the first division, one is to \Pt{B} as \Pt{G} is to \Pt{A}. Alternately and inversely, \Pt{G} is to one as \Pt{A} is to \Pt{B}. In the second division, one is to \Pt{A} as \Pt{D} is to \Pt{B}. Alternately, one is to \Pt{D} as \Pt{A} is to \Pt{B}. So \Pt{G} is to one as one is to \Pt{D}. It follows that if dividing one number by another gives the shadow of an arc, dividing the second number by the first gives the shadow of the complement of that arc.}{وايضا اذا كان عددان كـ\Over{اب} فقسم \Over{ا} على \Over{ب} فحصل \Over{ج} و \Over{ب} على \Over{ا} فحصل \Over{د} كان الواحد وسطا فى النسبة بين \Over{ج} و \Over{د} وذلك لان \Sr{}فى\Sl{} القسمة الاولى نسبة الواحد الى \Over{ب} كنسبة \Over{ج} الى \Over{ا} وبالابدال والخلاف نسبة \Over{ج} الى الواحد كنسبة \Over{ا} الى \Over{ب} وفى القسمة الثانية نسبة الواحد الى \Over{ا} كنسبة \Over{د} الى \Over{ب} وبالابدال نسبة الواحد الى \Over{د} كنسبة \Over{ا} الى \Over{ب} فاذن نسبة \Over{ج} الى الواحد كنسبة الواحد الى \Over{د} وتبين منه انا اذا قسمنا عددا على عدد فحصل ظل قوس كان الحاصل من قسمة العدد الثانى على العدد الاول ظل تمام ذلك القوس}
\Row{These and others like them are properties of the shadow, and knowing them is a great help in this subject. Let us return to what we set out to do. We will make most of the proofs of this figure run parallel to those of the figure that suffices, starting with a lemma like the one Abū Naṣr gave there. Here it is.}{فهذه وامثالها من خواص الظل وفى معرفتها غنآء عظيم فى هذا الباب ونرجع الى المقصود ونجعل اكثر بيانات هذا الشكل محاذيا لبيانات الشكل المغنى ونبدأ بالمقدمة التى تشبه المقدمة التى اوردها ابو نصر هناك وهى هذه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{126}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{571}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{126}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{571}}}\hfil}\vskip 2pt}}
\RowC{\vskip 3pt\noindent \strut \PrEn{128}\par\nobreak\vskip-\baselineskip \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{13}{\Pt{A}}&\TC{13}{\Pt{E}}&\TC{13}{\Pt{G}}\\
&\TC{13}{one}&\\
\TC{13}{\Pt{B}}&\TC{13}{\Pt{Z}}&\TC{13}{\Pt{D}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{128}\par\nobreak\vskip-\baselineskip \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{13}{ج}&\TA{13}{ه}&\TA{13}{ا}\\
&\TA{13}{الواحد}&\\
\TA{13}{د}&\TA{13}{ز}&\TA{13}{ب}\\
\end{tabular}}}}}\vskip 3pt}
\RowC{\vskip 3pt\noindent \strut \PrEn{129}\par\nobreak\vskip-\baselineskip \FigE{{\fboxsep=3pt\fbox{{\TabE
\begin{tabular}{@{}ccc@{}}
\TC{13}{\Pt{A}}&&\TC{13}{\Pt{B}}\\
&\TC{13}{one}&\\
\TC{13}{\Pt{D}}&&\TC{13}{\Pt{G}}\\
\end{tabular}}}}}\vskip 3pt}{\vskip 3pt\noindent \strut \PrAr{129}\par\nobreak\vskip-\baselineskip \FigA{{\fboxsep=3pt\fbox{{\TabA
\begin{tabular}{@{}ccc@{}}
\TA{13}{ب}&&\TA{13}{ا}\\
&\TA{13}{الواحد}&\\
\TA{13}{ج}&&\TA{13}{د}\\
\end{tabular}}}}}\vskip 3pt}
\HeadD{sec33}{Lemma}{Lemma}{مقدمة}{}
\Row{Suppose two planes intersect, but not at right angles. Take a point on one of them and draw two perpendiculars from it. Let one be perpendicular to the plane it starts from and end in the other plane, \Sl{}and let the other be perpendicular to the line the planes have in common. Join the foot of the perpendicular on the other plane\Sr{} and the foot of the perpendicular on that line by a straight line. This joining line is perpendicular to the line the planes have in common. Let \Pt{AB} be the line the two planes have in common and \Pt{G} the chosen point in the first plane. Draw \Pt{GD} perpendicular to that plane, with its endpoint \Pt{D} on the second plane. From \Pt{G} in the first plane draw the perpendicular \Pt{GE} to \Pt{AB}, and join \Pt{DE}. I say that it too is perpendicular to \Pt{AB}.}{اذا تقاطع سطحان مستويان على غير قوائم وفرض على احدهما نقطة واخرج منها عمودان احدهما قائم على السطح الذى خرج منه ومنته الى السطح الآخر \Sr{}والآخر قائم على الفصل المشترك ووصل بين موقع العمود من السطح الآخر\Sl{} وبين موقع العمود من الفصل المشترك بخط مستقيم كان الخط الواصل عمودا على الفصل المشترك فليكن الفصل المشترك بين السطحين \Over{اب} والنقطة المفروضة على السطح الاول \Over{ج} وليقم عليه عمود \Over{جد} ونقطة المنتهى على السطح الثانى \Over{د} وليقم من \Over{ج} فى السطح الاول عمود \Over{جه} على \Over{اب} ويصل \Over{ده} ونقول انه ايضا عمود على \Over{اب}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{576}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{576}}}\hfil}\vskip 2pt}}
\Row{Proof: Take another point on \Pt{AB}, say \Pt{Z}, and join \Pt{GZ} and \Pt{ZD}. Since angle \Pt{DGZ} is right, the square on \Pt{DZ} equals the sum of the squares on \Pt{DG} and \Pt{GZ}. The square on \Pt{GZ} was equal to the sum of the squares on \Pt{GE} and \Pt{EZ}, so the square on \Pt{DZ} equals the sum of the squares on \Pt{GD}, \Pt{GE}, and \Pt{EZ}. The square on \Pt{DE} equals the sum of the squares on \Pt{GD} and \Pt{GE}. So the square on \Pt{DZ} equals the sum of the squares on \Pt{DE} and \Pt{EZ}, and angle \Pt{DEZ} is therefore right. That is what we wanted.}{برهانه فرض على \Over{اب} نقطة اخرى وليكن \Over{ز} ونصل \Over{جز} \Over{زد} فلكون زاوية \Over{دجز} قائمة يكون مربع \Over{دز} مساويا لمربعى \Over{دج} \Over{جز} ومربع \Over{جز} كان \PrAr{130}مساويا لمربعى \Over{جه} \Over{هز} فمربع \Over{دز} مساو لمربعات \Over{جد} \Over{جه} \Over{هز} ومربع \Over{ده} مساو لمربعى \Over{جد} \Over{جه} فمربع \Over{دز} مساو لمربعى \Over{ده} \Over{هز} فاذن زاوية \Over{دهز} قائمة وذلك ما اردناه}
\Row{Another proof: Mark off \Pt{EH} equal to \Pt{EZ}, and join \Pt{GH} and \Pt{DH}. In triangles \Pt{GHE} and \Pt{GEZ}, sides \Pt{GE} and \Pt{EH} are equal to sides \Pt{GE} and \Pt{EZ}, respectively, and both angles at \Pt{E} are right. So \Pt{GH} is equal to \Pt{GZ}. Since \Pt{DG} and \Pt{GH} are equal to \Pt{DG} and \Pt{GZ}, respectively, and both angles \Pt{DGH} and \Pt{DGZ} are right, \Pt{DH} is equal to \Pt{DZ}. And because triangles \Pt{DHE} and \Pt{DEZ} have equal sides, their angles at \Pt{E} are equal. So \Pt{DE} is perpendicular to \Pt{AB}, and that is what we wanted.}{برهان آخر نفصل \Over{هح} مساويا لـ\Over{هز} ونصل \Over{جح} \Over{دح} ففى مثلثى \Over{جحه} \Over{جهز} ضلعا \Over{جه} \Over{هح} مساويان لضلعى \Over{جه} \Over{هز} وزاويتا \Over{ه} قائمتين فلذلك يكون \Over{جح} مساويا لـ\Over{جز} ولكون \Over{دج} \Over{جح} مساويين لـ\Over{دج} \Over{جز} وزاويتا \Over{دجح} \Over{دجز} قائمتان يكون \Over{دح} مساويا \Over{دز} ولتساوى اضلاع مثلثى \Over{دحه} \Over{دهز} تكون زاويتا \Over{ه} متساويتين فاذن \Over{ده} عمود على \Over{اب} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{579}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{579}}}\hfil}\vskip 2pt}}
\HeadD{sec34}{The shadow figure}{The shadow figure}{الشكل الظلى}{}
\Row{Let \Pt{ABG} be a triangle formed by arcs of great circles, with angle \Pt{B} right and angle \Pt{A} acute. I say that the sine of arc \Pt{AB} is to the whole sine, which is the sine of angle \Pt{B}, as the shadow of \Pt{BG} is to the shadow of angle \Pt{A}.}{ليكن مثلث \Over{ابج} من القسى العظام وزاوية \Over{ب} منه قائمة وزاوية \Over{ا} حادة فنقول نسبة جيب قوس \Over{اب} الى الجيب كله الذى هو جيب زاوية \Over{ب} كنسبة ظل \Over{بج} الى ظل زاوية \Over{ا}}
\Row{Proof: Extend sides \Pt{AB} and \Pt{AG} until \Pt{AD} and \Pt{AE} are full quarters. Draw the great-circle arc \Pt{DE} between their ends. This is the measure of angle \Pt{A}. From points \Pt{B} and \Pt{D} draw perpendiculars \Pt{BT} and \Pt{DK} to the plane of circle \Pt{ABD}, until they meet the plane of circle \Pt{AGE} at points \Pt{T} and \Pt{K}. They must lie in the planes of circles \Pt{BG} and \Pt{DE}, each in the plane of its own circle. For these two circles are perpendicular to the plane of circle \Pt{ABD}, and the two perpendiculars start on the respective lines the planes have in common. From the center of the sphere, \Pt{Z}, draw radii \Pt{ZE} and \Pt{ZG}, and extend them to points \Pt{K} and \Pt{T}. Draw radius \Pt{AZ} as well, which is the line circles \Pt{AD} and \Pt{AE} have in common. From \Pt{B} draw the perpendicular \Pt{BH} to \Pt{AZ}, and join the diameter \Pt{ZD}, which is also perpendicular to \Pt{AZ} because \Pt{AD} is a quarter. Draw \Pt{TH}.}{برهانه يخرج ضلعى \Over{اب} \Over{اج} الى ان يصير \Over{اد} \Over{اه} ربعين تامين وليمر من العظام قوس \Over{ده} منها بينهما فهى مقدار زاوية \Over{ا} ويخرج من نقطتى \Over{ب} \Over{د} عمودى \Over{بط} \Over{دك} على سطح دائرة \Over{ابد} الى ان ينتهيا الى سطح دائرة \Over{اجه} عند نقطتى \Over{ط} \Over{ك} فيكونان لا محالة فى سطحى دائرتى \Over{بج} \Over{ده} كل فى سطح دائرته وذلك لقيام هاتين الدائرتين على سطح دائرة \Over{ابد} وخروج العمودين من فصلهما المشتركين ونخرج من مركز الكرة وهو \Over{ز} نصفى قطرى \Over{زه} \Over{زج} ونجرهما الى نقطتى \Over{ك} \Over{ط} ونخرج ايضا نصف قطر \Over{از} وهو الفصل المشترك بين دائرتى \Over{اد} \Over{اه} ونخرج من \Over{ب} عمود \Over{بح} على \Over{از} ونصل قطر \Over{زد} وهو ايضا عمود على \Over{از} \PrAr{131}لكون \Over{اد} ربعا ونخرج \Over{طح}}
\Row{Triangles \Pt{TBH} and \Pt{KDZ} are similar. For \Pt{BH} and \Pt{DZ} are parallel, since both lie in the plane of circle \Pt{ABD} and both are perpendicular to \Pt{AZ}. And \Pt{DK} and \Pt{BT} are parallel, since both are perpendicular to the same plane, the plane of circle \Pt{ABD}. By the lemma we gave here, \Pt{TH} and \Pt{KZ} are parallel as well.}{فيكون مثلثا \Over{طبح} \Over{كدز} متشابهين لتوازى \Over{بح} \Over{دز} الكائنين معا فى سطح دائرة \Over{ابد} وعمودين على \Over{از} وتوازى \Over{دك} \Over{بط} العمودين على سطح واحد وهو سطح دائرة \Over{ابد} ويكون \Over{طح} \Over{كز} ايضا متوازيين بحكم المقدمة التى ذكرناها ههنا}
\Row{Or, if we like, we can first draw the perpendiculars \Pt{TH} and \Pt{KZ} from points \Pt{T} and \Pt{K} to \Pt{AZ} in the plane of circle \Pt{AGE}. Then join \Pt{BH} and \Pt{DZ} and show that they are parallel by the lemma at the beginning of the figure that suffices, so that this one lemma will serve for both figures. Once it is clear that the corresponding sides of triangles \Pt{TBH} and \Pt{KDZ} are parallel, \Pt{BH}, the sine of arc \Pt{AB}, is to \Pt{DZ}, the radius, that is, the sine of the right angle, as \Pt{BT}, the shadow of arc \Pt{BG}, is to \Pt{DK}, the shadow of arc \Pt{DE}, that is, the shadow of angle \Pt{A}. And that is what we wanted.}{وان اردنا اخرجنا اولا من نقطتى \Over{ط} \Over{ك} عمودى \Over{طح} \Over{كز} على \Over{از} فى سطح دائرة \Over{اجه} ونصل \Over{بح} \Over{دز} ونبين توازيهما بحكم المقدمة المذكورة فى اول الشكل المغنى لتكون تلك المقدمة وحدها كافية فى الشكلين واذا تبين توازى اضلاع مثلثى \Over{طبح} \Over{كدز} النظائر كانت نسبة \Over{بح} الذى هو جيب قوس \Over{اب} الى \Over{دز} الذى هو نصف القطر اعنى جيب الزاوية القائمة كنسبة \Over{بط} الذى هو ظل قوس \Over{بج} الى \Over{دك} الذى هو ظل قوس \Over{ده} اعنى ظل زاوية \Over{ا} وذلك ما اردناه}
\Row{It follows that if we take another arc, say arc \Pt{LM}, perpendicular to the plane of circle \Pt{AD}, the sine of \Pt{AL} is likewise to the sine of \Pt{AD} as the shadow of \Pt{LM} is to the shadow of \Pt{DE}. Hence the sine of \Pt{AB} is to the sine of \Pt{AL} as the shadow of \Pt{BG} is to the shadow of \Pt{LM}. So the sines of the arcs are to one another as the shadows of their latitudes are to one another. Alternately, the sine of each arc is to the shadow of its latitude as the greatest sine is to the shadow of angle \Pt{A}. For any two right-angled triangles with an acute angle in one equal to an acute angle in the other, even if one triangle does not lie on top of the other, the same relation can be established in the same way. This is the case with triangles \Pt{ABG} and \Pt{ADE} in these two drawings, where the acute angles at \Pt{A} are equal and the angles at \Pt{B} and \Pt{D} are right.}{وتبين من ذلك انا ان فرضنا قوسا اخرى مثل قوس \Over{لم} القائمة على سطح دائرة \Over{اد} كانت نسبة جيب \Over{ال} \Sr{}الى\Sl{} جيب \Over{اد} ايضا كنسبة ظل \Over{لم} الى ظل \Over{ده} فنسبة جيب \Over{اب} الى جيب \Over{ال} كنسبة ظل \Over{بج} الى ظل \Over{لم} فتكون نسبة جيوب بعضها الى بعض كنسب اظلال عروض تلك القسى بعضها الى بعض وبالابدال نسبة جيب كل قوس الى ظل عرضها كنسبة الجيب الاعظم الى ظل زاوية \Over{ا} وفى كل مثلثين قائمى الزاوية بتساوى حادتين منهما وان لم تنطبق احدهما على الآخر كمثلثى \Over{ابج} \Over{اده} فى هاتين الصورتين اللتين يتساوى منهما زاويتا \Over{ا} الحادتين وتكون زاويتا \Over{ب} \Over{د} قائمتين يكون الحكم على الوجه المذكور ثابتا بمثل ما مر}
\Row{The people of the craft have contented themselves with this proof. I have added several more on the pattern of some of the proofs of the figure that suffices, so that the treatment will be of a piece, inshallah. Here they are.}{واهل الصناعة اقتصروا على هذا البرهان وانا اضفت اليه براهين عدة على منوال بعض البراهين المذكورة فى الشكل المغنى ليكون الكلام متناسبا ان شآء اللّه تعالى وهى هذه}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{583}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{583}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{132}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{584}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{132}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{584}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{585}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{585}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{583}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{132}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{584}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{585}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec35}{Another way}{Another way}{طريق اخرى}{}
\Row{Let triangles \Pt{ABG} and \Pt{ADE} be formed by arcs of great circles, with their vertically opposite angles at \Pt{A} equal and their angles at \Pt{B} and \Pt{D} right. From the center of the sphere, \Pt{Z}, draw radii \Pt{ZG}, \Pt{ZB}, \Pt{ZA}, \Pt{ZD}, and \Pt{ZE}. From points \Pt{B} and \Pt{D} draw perpendiculars \Pt{BH} and \Pt{DL} to their common line \Pt{AZ}, and perpendiculars \Pt{BT} and \Pt{DK} to the planes of circles \Pt{AB} and \Pt{AD}, until the latter meet radii \Pt{ZG} and \Pt{ZE} at points \Pt{T} and \Pt{K}. Join \Pt{TH} and \Pt{KL}.}{ليكن فى مثلثى \Over{ابج} \Over{اده} الكائنين من القسى العظام زاويتا \Over{ا} المتقابلتان متساويتين وزاويتا \Over{ب} \Over{د} قائمتين وتخرج من مركز الكرة وهو \Over{ز} انصاف اقطار \Over{زج} \Over{زب} \Over{زا} \Over{زد} \Over{زه} ومن نقطتى \Over{ب} \Over{د} عمودى \Over{بح} \Over{دل} على فصل \Over{از} المشترك وعمودى \Over{بط} \Over{دك} على سطحى دائرتى \Over{اب} \Over{اد} الى ان تلاقيا نصفى قطرى \Over{زج} \Over{زه} على نقطتى \Over{ط} \Over{ك} ونصل \Over{طح} \Over{كل}}
\Row{Since \Pt{HZ} and \Pt{TZ} lie in the plane of circle \Pt{AG}, \Pt{TH} lies in that plane and is perpendicular to \Pt{AZ} by the lemma. Since \Pt{DL} is also perpendicular to \Pt{AZ} in that plane, \Pt{TH} and \Pt{DL} are parallel. In the same way we can show that \Pt{BH} and \Pt{LK} are parallel, since they both lie in the plane of circle \Pt{BE} and are perpendicular to \Pt{AZ}. So angle \Pt{BHT} equals angle \Pt{DLK}. Since these two angles are equal and angles \Pt{B} and \Pt{D} are right, triangles \Pt{BHT} and \Pt{DLK} are similar. Hence \Pt{HB}, the sine of arc \Pt{AB}, is to \Pt{LD}, the sine of arc \Pt{AD}, as \Pt{BT}, the shadow of arc \Pt{BG}, is to \Pt{DK}, the shadow of arc \Pt{DE}. And that is what we wanted. If one triangle does lie on top of the other, the proof can be adapted to that case in the same way.}{فلكون \Over{حز} \Over{طز} فى سطح دائرة \Over{اج} يكون \Over{طح} فى ذلك السطح ويكون عمودا على \Over{از} بحكم المقدمة و \Over{دل} فى ذلك السطح ايضا عمود على \Over{از} و \Over{طح} \Over{دل} متوازيان وبمثل ذلك نبين توازى \Over{بح} \Over{لك} الكائنين فى سطح دائرة \Over{به} العمودين على \Over{از} فزاوية \Over{بحط} مساوية لزاوية \Over{دلك} ولكون هاتين الزاويتين متساويتين وزاويتى \Over{ب} \Over{د} قائمتين يكون مثلثا \Over{بحط} \Over{دلك} متشابهين ونسبة \Over{حب} \PrAr{133}جيب قوس \Over{اب} الى \Over{لد} جيب قوس \Over{اد} كنسبة \Over{بط} ظل قوس \Over{بج} الى \Over{دك} ظل قوس \Over{ده} وذلك ما اردناه وان انطبق احد المثلثين على الآخر كان البيان بحسبه على قياس ذلك}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{132}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{588}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{132}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{588}}}\hfil}\vskip 2pt}}
\HeadD{sec36}{Another proof}{\PrEn{133}Another proof}{\PrAr{133}برهان اخر}{}
\Row{Let triangles \Pt{ABG} and \Pt{ADE} be formed by arcs of great circles, with a common angle \Pt{A} and right angles \Pt{B} and \Pt{D}. Let \Pt{Z} be the center of the sphere and \Pt{ZA}, \Pt{ZG}, and \Pt{ZE} its radii. Take \Pt{A} as pole and draw arcs \Pt{BN} and \Pt{DM} on the parallel circles through points \Pt{B} and \Pt{D}. From those points draw perpendiculars \Pt{BH} and \Pt{DL} to \Pt{AZ}. These are the radii of the two parallel circles, as we showed before. Also draw perpendiculars from points \Pt{B} and \Pt{D}, \Pt{BT} and \Pt{DK}, to the plane of circle \Pt{AD}. These are the lines the parallel circles have in common with circles \Pt{BG} and \Pt{DE}. For the parallel circles and the two great circles are all perpendicular to the plane of circle \Pt{AD}, so the lines they have in common through points \Pt{B} and \Pt{D} must be perpendicular to that plane, and no more than one perpendicular can be drawn from any point to the plane containing it. Let the two perpendiculars meet the plane of circle \Pt{AE} at points \Pt{T} and \Pt{K}.}{ليكن مثلثا \Over{ابج} \Over{اده} من القسى العظام وزاوية \Over{ا} فيهما مشتركة وزاويتا \Over{ب} \Over{د} قائمتين و \Over{ز} مركز الكرة و \Over{زا} \Over{زج} \Over{زه} انصاف اقطارها ونجعل \Over{ا} قطبا ونرسم من مدارى نقطتى \Over{بد} قوسى \Over{بن} \Over{دم} ونخرج منهما عمودى \Over{بح} \Over{دل} على \Over{از} فيكونان نصفى قطرى المدارين كما مر بيانه ونخرج من نقطتى \Over{ب} \Over{د} ايضا عمودى \Over{بط} \Over{دك} على سطح دائرة \Over{اد} وهما الفصلان المشتركان بين المدارين وبين دائرتى \Over{بج} \Over{ده} وذلك لكون المدارين والدائرتين جميعا قائمة على سطح دائرة \Over{اد} ووجوب كون فصليهما المشتركين المارين بنقطتى \Over{ب} \Over{د} عمودين وامتناع خروج اكثر من عمود واحد من كل نقطة على السطح الذى منه تلك النقطة ولينتهيا الى سطح دائرة \Over{اه} عند نقطتى \Over{ط} \Over{ك}}
\Row{Since points \Pt{T}, \Pt{N}, and \Pt{H} lie in both the plane of parallel circle \Pt{BN} and the plane of circle \Pt{AGE}, they lie on the straight line \Pt{TH}, the line the two planes have in common. The same goes for points \Pt{K}, \Pt{M}, and \Pt{L}. Arcs \Pt{BN} and \Pt{DM}, which lie between the two great circles \Pt{AD} and \Pt{AE} through the pole \Pt{A}, are similar. And the shadows of similar arcs in different circles bear equal ratios to their respective radii. So \Pt{BH}, the sine of arc \Pt{AB}, is to \Pt{BT}, the shadow of arc \Pt{BG}, as \Pt{DL}, the sine of arc \Pt{AD}, is to \Pt{DK}, the shadow of arc \Pt{DE}. Hence the sine of each arc is to the shadow of its latitude as the sine of another arc is to the shadow of its latitude. If arcs \Pt{AD} and \Pt{AE} are quarters, the ratio is that of the whole sine to the shadow of angle \Pt{A}.}{ولكون نقط \Over{ط} \Over{ن} \Over{ح} فى سطحى مدار \Over{بن} ودائرة \Over{اجه} يكون على خط \Over{طح} المستقيم الذى هو الفصل المشترك بينهما وكذلك نقط \Over{ك} \Over{م} \Over{ل} ولتشابه قوسى \Over{بن} \Over{دم} الواقعة بين عظيمتى \Over{اد} \Over{اه} المارتين بقطب \Over{ا} ولتساوى نسب اظلال القسى المتشابهة من الدوائر المختلفة الى انصاف اقطارها تكون نسبة \Over{بح} جيب قوس \Over{اب} الى \Over{بط} ظل قوس \Over{بج} كنسبة \Over{دل} جيب قوس \Over{اد} الى \Over{دك} ظل قوس \Over{ده} فنسبة جيب كل قوس الى ظل عرضها كنسبة \PrAr{134}جيب قوس اخرى الى ظل عرضها وان كانت قوسا \Over{اد} \Over{اه} ربعين كانت كنسبة الجيب كله الى ظل زاوية \Over{ا}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{133}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{591}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{133}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{591}}}\hfil}\vskip 2pt}}
\HeadD{sec37}{Another proof}{\PrEn{134}Another proof}{\PrAr{134}برهان اخر}{}
\Row{Take triangles \Pt{ABG} and \Pt{ADE} again as we described them. Draw perpendiculars \Pt{BH} and \Pt{DT} to the plane of circle \Pt{ABD}. Draw radii \Pt{ZG} and \Pt{ZE} and extend them to meet the perpendiculars at points \Pt{H} and \Pt{T}. Draw chord \Pt{DB} and radius \Pt{ZA}, and extend them until they meet at \Pt{K}. Now points \Pt{T}, \Pt{H}, and \Pt{K} lie both in the plane of the parallel perpendiculars \Pt{BH} and \Pt{DT} and in the plane of circle \Pt{AE}. So they lie on one straight line, the line \Pt{THK} that the planes have in common. Triangles \Pt{KBH} and \Pt{KDT} are similar because they share angle \Pt{K} and their angles at \Pt{B} and \Pt{D} are right. Hence the ratio of \Pt{KB} to \Pt{KD}, that is, the ratio of the sine of arc \Pt{AB} to the sine of arc \Pt{AD}, is the ratio of \Pt{BH} to \Pt{TD}, that is, the ratio of the shadow of arc \Pt{BG} to the shadow of arc \Pt{DE}. So the sines of the arcs are to one another as the shadows of their latitudes are to one another. If \Pt{AD} and \Pt{AE} are quarters, those ratios are the ratios of the shadows of the latitudes to the shadow of angle \Pt{A}. And that is what we wanted.}{نعيد مثلثى \Over{ابج} \Over{اده} كما وصفناهما ونخرج عمودى \Over{بح} \Over{دط} على سطح دائرة \Over{ابد} ونصل نصفى قطرى \Over{زج} \Over{زه} ونخرجهما الى ان تلاقيا العمودين على نقطتى \Over{ح} \Over{ط} ونصل وتر \Over{دب} ونصف قطر \Over{زا} ونخرجهما الى ان يتلاقيا على \Over{ك} فلكون نقط \Over{ط} \Over{ح} \Over{ك} فى سطح عمودى \Over{بح} \Over{دط} المتوازيين وفى سطح دائرة \Over{اه} تكون على خط مستقيم هو الفصل المشترك وهو خط \Over{طحك} ويكون مثلثا \Over{كبح} \Over{كدط} متشابهين لاشتراكهما فى زاوية \Over{ك} وكون زاويتى \Over{ب} \Over{د} قائمتين فنسبة \Over{كب} الى \Over{كد} اعنى نسبة جيب قوس \Over{اب} الى جيب قوس \Over{اد} كنسبة \Over{بح} الى \Over{طد} اعنى نسبة ظل قوس \Over{بج} الى ظل قوس \Over{ده} فاذن نسبة بعض جيوب القسى الى بعض كنسبة بعض اظلال عرضها الى بعض وان كانت \Over{اد} \Over{اه} ربعين كانت كنسبة اظلال العروض الى ظل زاوية \Over{ا} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{594}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{594}}}\hfil}\vskip 2pt}}
\HeadD{sec38}{Another proof}{Another proof}{برهان آخر}{}
\Row{Take triangle \Pt{ABG} again. Extend arcs \Pt{AB} and \Pt{AG} until they make full quarters at points \Pt{D} and \Pt{E}. Draw arc \Pt{DE}, draw radii \Pt{ZA}, \Pt{ZG}, \Pt{ZD}, and \Pt{ZE}, and draw perpendiculars \Pt{BT} and \Pt{DK} to the plane of circle \Pt{AD}. Extend \Pt{ZG} and \Pt{ZE} to meet them at points \Pt{T} and \Pt{K}. Then from \Pt{B} draw \Pt{BH} perpendicular to the common line \Pt{DZ} in the plane of circle \Pt{AB}. It will be perpendicular to the plane of circle \Pt{DE}. From \Pt{T} draw \Pt{TL} perpendicular to the common line \Pt{ZK} in the plane of circle \Pt{AE}. It too will be perpendicular to the plane of circle \Pt{DE}. Join \Pt{HL}.}{نعيد مثلث \Over{ابج} ونخرج قوسى \Over{اب} \Over{اج} الى ان يتما ربعين عند نقطتى \Over{د} \Over{ه} ونرسم قوس \Over{ده} ونصل انصاف اقطار \Over{زا} \Over{زج} \Over{زد} \Over{زه} ونخرج عمودى \Over{بط} \Over{دك} على سطح دائرة \Over{اد} ونخرج \Over{زج} \Over{زه} الى ان يلقياهما عند \PrAr{135}نقطتى \Over{ط} \Over{ك} ثم نخرج من \Over{ب} عمود \Over{بح} على فصل مشترك عليه \Over{دز} فى سطح دائرة \Over{اب} ويكون عمودا على سطح دائرة \Over{ده} ومن \Over{ط} عمود \Over{طل} على فصل مشترك عليه \Over{زك} فى سطح دائرة \Over{اه} فيكون عمودا ايضاً على سطح دائرة \Over{ده} ونصل \Over{حل}}
\Row{Then \Pt{TL} and \Pt{BH} are parallel, since they are perpendicular to the same plane. Angles \Pt{BHL} and \Pt{TLH} are right, and so is angle \Pt{HBT}. So \Pt{BHLT} is a right-angled parallelogram. Since \Pt{HL} is parallel to \Pt{BT}, which is parallel to \Pt{KD}, \Pt{HL} and \Pt{KD} are parallel. Thus triangles \Pt{ZHL} and \Pt{ZKD} are similar, and \Pt{ZH}, the sine of the complement of \Pt{BD}, that is, the sine of \Pt{AB}, is to \Pt{HL}, that is, \Pt{BT}, the shadow of arc \Pt{BG}, as \Pt{ZD}, the whole sine, is to \Pt{DK}, the shadow of angle \Pt{A}. If we like, we can draw \Pt{BM} perpendicular to \Pt{AZ} and show that \Pt{BHZM} is a right-angled parallelogram, making it clear that \Pt{ZH} and \Pt{BM} are equal. And that is what we wanted.}{فـ\Over{طل} \Over{بح} متوازيان لكونهما عمودين على سطح واحد وزاويتا \Over{بحل} \Over{طلح} قائمتان وزاوية \Over{حبط} قائمة فسطح \Over{بحلط} متوازى الاضلاع قائم الزوايا ولكون \Over{حل} موازيا لـ\Over{بط} الموازى لـ\Over{كد} يكون \Over{حل} \Over{كد} متوازيين فيكون مثلثا \Over{زحل} \Over{زكد} متشابهين ونسبة \Over{زح} جيب تمام \Over{بد} اعنى جيب \Over{اب} الى \Over{حل} اعنى \Over{بط} ظل قوس \Over{بج} كنسبة \Over{زد} الجيب كله الى \Over{دك} ظل زاوية \Over{ا} وان اردنا اقمنا عمود \Over{بم} على \Over{از} ونبين كون سطح \Over{بحزم} متوازى الاضلاع قائم الزوايا ليظهر تساوى \Over{زح} \Over{بم} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{597}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{597}}}\hfil}\vskip 2pt}}
\HeadD{sec39}{Another proof}{Another proof}{برهان اخر}{}
\Row{This proof is drawn from the cutting figure. Take triangle \Pt{ABG} again, formed by arcs of great circles, with angle \Pt{B} right. Extend \Pt{AB} and \Pt{AG} to make \Pt{AD} and \Pt{AE} full quarters, and complete the cutting figure \Pt{DZAG} from the quarters. By the cutting figure, the ratio of the sine of arc \Pt{BG} to the sine of arc \Pt{GZ}, its complement, is compounded of the ratio of the sine of arc \Pt{AB} to the sine of arc \Pt{AD} and the ratio of the sine of arc \Pt{DE} to the sine of arc \Pt{EZ}, its complement. The sine of every arc is to the sine of its complement as its shadow is to the radius. So the ratio of the shadow of arc \Pt{BG} to the radius is compounded of the ratio of the sine of arc \Pt{AB} to the radius and the ratio of the shadow of arc \Pt{DE} to the radius. Drop the second and sixth of these six magnitudes, since they are equal, and those left stand in proportion: the shadow of \Pt{BG} is to the sine of \Pt{AB} as the shadow of \Pt{DE} is to the radius.}{مستنبط من الشكل القطاع نعيد مثلث \Over{ابج} من القسى العظام وفيه زاوية \Over{ب} قائمة ونخرج \Over{اب} \Over{اج} الى ان يتم \Over{اد} \Over{اه} ربعين ويتمم قطاع \Over{دزاج} من الارباع فبحكم الشكل القطاع نسبة جيب قوس \Over{بج} الى جيب قوس \Over{جز} تمامها مؤلفة من نسبة جيب قوس \Over{اب} الى جيب قوس \Over{اد} ومن نسبة جيب قوس \Over{ده} الى جيب قوس \Over{هز} تمامها ونسبة كل جيب قوس الى جيب تمامها كنسبة ظلها الى نصف القطر فلذلك نسبة ظل قوس \Over{بج} الى نصف القطر مؤلفة من نسبة جيب قوس \Over{اب} الى نصف القطر ومن نسبة ظل قوس \Over{ده} الى نصف القطر واذا القينا الثانى والسادس من هذه المقادير الستة لتساويهما بقيت متناسبة \PrAr{136}نسبة ظل \Over{بج} الى جيب \Over{اب} كنسبة ظل \Over{ده} الى نصف القطر}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{600}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{600}}}\hfil}\vskip 2pt}}
\Row{Or, to put it another way, if we take the radius as one, as Abū al-Rayḥān did, the size of the ratio of the shadow of arc \Pt{BG} to the radius is the shadow of arc \Pt{BG}; the ratio of the sine of arc \Pt{AB} to the radius is the sine of arc \Pt{AB} itself; and the size of the ratio of the shadow of arc \Pt{DE} to the radius is the shadow of arc \Pt{DE} itself. So the shadow of arc \Pt{BG} is compounded of the sine of arc \Pt{BA} and the shadow of arc \Pt{DE}. That is, the shadow of arc \Pt{BG} equals the product of the sine of arc \Pt{BA} and the shadow of arc \Pt{DE}. Or rather, the shadow of arc \Pt{BG} multiplied by one equals the sine of arc \Pt{BA} multiplied by the shadow of arc \Pt{DE}.}{وبوجه آخر اذا اخذنا نصف القطر واحدا حسب ما اخذه ابو الريحان كان قدر نسبة ظل قوس \Over{بج} الى نصف القطر هو ظل قوس \Over{بج} ونسبة جيب قوس \Over{اب} الى نصف القطر هو جيب قوس \Over{اب} نفسه وقدر نسبة ظل قوس \Over{ده} الى نصف القطر هو ظل قوس \Over{ده} نفسه فيكون ظل قوس \Over{بج} مؤلفا من جيب قوس \Over{با} وظل قوس \Over{ده} اعنى يكون ظل قوس \Over{بج} مساويا لضرب جيب قوس \Over{با} فى ظل قوس \Over{ده} بل ضرب ظل قوس \Over{بج} فى الواحد كضرب جيب قوس \Over{با} فى ظل قوس \Over{ده}}
\Row{Thus the sine of arc \Pt{BA} is to one, that is, the radius, as the shadow of arc \Pt{BG} is to the shadow of arc \Pt{DE}, which is the shadow of angle \Pt{A}. The same holds if we take another arc in place of arc \Pt{BG}. So the sines of the arcs are to one another as the shadows of their latitudes are to one another. That is what we wanted. It is now clear that this figure goes back to Ptolemy’s separation of the cutting figure, just as the figure that suffices goes back to his composition.}{فتكون نسبة جيب قوس \Over{با} الى الواحد اعنى نصف القطر كنسبة ظل قوس \Over{بج} الى ظل قوس \Over{ده} الذى هو ظل زاوية \Over{ا} وهكذا ان كان بدل قوس \Over{بج} قوسا اخرى فاذن نسبة جيوب القسى بعضها الى بعض كنسبة اظلال عروضها بعضها الى بعض وذلك ما اردناه وقد تبين ههنا ان مرجع هذا الشكل الى تفصيل بطلميوس من الشكل القطاع كما كان مرجع المغنى الى تركيبه}
\HeadD{sec40}{Applying the rule of this figure to the other triangles}{Applying the rule of this figure to the other triangles}{اعتبار حكم هذا الشكل فى سائر المثلثات}{}
\Row{Bear in mind that the rule established for this figure has a special tie to the right angle that the figure that suffices does not have. That is why we cannot apply the rule of this figure to acute or obtuse triangles without making use of a right angle in them. This is why it falls short of the figure that suffices in merit, though the two are like twins suckled on the same milk. There is also the unevenness that this figure, unlike the figure that suffices, brings with it through the excessively rapid increase in certain magnitudes of some of the sides, as we shall discuss.}{وليعلم ان للحكم المبين لهذا الشكل نوعاً من الاختصاص والتشبث بالزاوية القائمة ليس للشكل المغنى ذلك ولذلك لم يمكن اعتبار حكم هذا الشكل فى المثلثات الحادة الزوايا والمنفرجة الزاوية من غير اعتبار زاوية قائمة فيها وهذا هو علة تخلف هذا الشكل عن الشكل المغنى فى الفضيلة مع كونهما كتوأمين تراضعا بلبان واحد بعد استلزامه دون المغنى به لتفاوت يقتضيه فرط التزايد فى بعض مقادير بعض الاضلاع على ما سيأتى الكلام فيه}
\Row{So when we want to apply this figure to the triangles just mentioned, we draw an arc of a great circle through one of their vertices, at right angles to the circle on which the side subtending that angle lies. Take a triangle \Pt{ABG} whose angles \Pt{A} and \Pt{G} are acute and whose angle \Pt{B} is acute in one case and obtuse in the other. Through \Pt{A} draw the arc \Pt{AD}, cutting the base \Pt{BG} at \Pt{D} at right angles. We say that the shadow of angle \Pt{B} is to the shadow of angle \Pt{G} as the sine of arc \Pt{GD} is to the sine of arc \Pt{BD}. For in the right triangle \Pt{ABD}, the shadow of angle \Pt{B} is to the shadow of arc \Pt{AD} as the greatest sine is to the sine of arc \Pt{BD}. And in the right triangle \Pt{ADG}, the shadow of arc \Pt{AD} is to the shadow of angle \Pt{G} as the sine of arc \Pt{DG} is to the greatest sine. So by disturbed equality, the shadow of angle \Pt{B} is to the shadow of angle \Pt{G} as the sine of arc \Pt{GD} is to the sine of arc \Pt{BD}. And that is what we wanted.}{فاذا اردنا اعتبار هذا الشكل فى المثلثات \PrAr{137}المذكورة رسمنا قوسا من دائرة عظيمة تمر باحدى زواياها وتقوم على الدائرة التى منها وتر تلك الزاوية على قوائم فليكن فى مثلث \Over{ابج} زاويتا \Over{ا} \Over{ج} حادتين وزاوية \Over{ب} تارة حادة وتارة منفرجة ولتمر بـ\Over{ا} قوس \Over{اد} القاطعة لقاعدة \Over{بج} عند \Over{د} على قوائم ونقول نسبة ظل زاوية \Over{ب} الى ظل زاوية \Over{ج} كنسبة جيب قوس \Over{جد} الى جيب قوس \Over{بد} وذلك لان فى مثلث \Over{ابد} القائم الزاوية نسبة ظل زاوية \Over{ب} الى ظل قوس \Over{اد} كنسبة الجيب الاعظم الى جيب قوس \Over{بد} وفى مثلث \Over{ادج} القائم الزاوية نسبة ظل قوس \Over{اد} الى ظل زاوية \Over{ج} كنسبة جيب قوس \Over{دج} الى الجيب الاعظم فبالمساواة المضطربة نسبة ظل زاوية \Over{ب} الى ظل زاوية \Over{ج} كنسبة جيب قوس \Over{جد} الى جيب قوس \Over{بد} وذلك ما اردناه}
\Row{Also, the shadow of angle \Pt{BAD} is to the shadow of \Pt{BD} as the shadow of angle \Pt{GAD} is to the shadow of \Pt{GD}, since each ratio is that of the greatest sine to the sine of \Pt{AD}. Alternately, the shadow of angle \Pt{BAD} is to the shadow of angle \Pt{GAD} as the shadow of \Pt{BD} is to the shadow of \Pt{GD}.}{وايضاً تكون نسبة ظل زاوية \Over{باد} الى ظل \Over{بد} كنسبة ظل زاوية \Over{جاد} الى ظل \Over{جد} لان كل واحدة منهما كنسبة الجيب الاعظم الى جيب \Over{اد} وبالابدال نسبة ظل زاوية \Over{باد} الى ظل زاوية \Over{جاد} كنسبة ظل \Over{بد} الى ظل \Over{جد}}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{604}}}\hfil \vtop{\kern0pt\hbox{\LatFig{605}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{605}}}\hfil \vtop{\kern0pt\hbox{\ArFig{604}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{604}}}\hfil \vtop{\kern0pt\hbox{\LatFig{605}}}\hfil}\vskip 2pt}}{}
\fi
\HeadD{sec41}{On the branches of the shadow figure and what follows from them}{On the branches of the shadow figure and what follows from them}{الكلام فى فروع الشكل الظلى ولواحقها}{}
\Row{First branch. In every right triangle, the sine of the complement of any chosen acute angle is to the sine of the right angle as the shadow of the complement of the side subtending the right angle is to the shadow of the complement of the side between the right angle and the chosen acute angle \Pt{A}. It is also as the shadow of the side between the two angles is to the shadow of the side subtending the right angle. Take triangle \Pt{ABG}, with \Pt{B} as the right angle and \Pt{A} as the chosen acute angle. I say that the sine of the complement of angle \Pt{A} is to the greatest sine, which is the sine of angle \Pt{B}, as the shadow of the complement of arc \Pt{AG} is to the shadow of the complement of arc \Pt{AB}.}{الفرع الاول كل مثلث قائم الزاوية فنسبة جيب تمام زاوية حادة يفرض فيه الى جيب الزاوية القائمة كنسبة ظل تمام وتر القائمة الى ظل تمام الضلع الواقع بين القائمة والحادة المفروضة \Over{ا} وكنسبة ظل الضلع الواقع بين الزاويتين الى ظل وتر القائمة فليكن المثلث \Over{ابج} والقائمة زاوية \Over{ب} والزاوية الحادة المفروضة زاوية \Over{ا} نقول فنسبة جيب تمام زاوية \Over{ا} الى الجيب الاعظم الذى هو جيب زاوية \Over{ب} كنسبة ظل تمام قوس \Over{اج} الى ظل تمام قوس \Over{اب}}
\Row{Proof: Complete the cutting figure \Pt{ADZG} with quarter arcs. In it, by the shadow figure, the sine of arc \Pt{ZE} is to the sine of arc \Pt{ZD} as the shadow of arc \Pt{EG} is to the shadow of arc \Pt{DB}. Arc \Pt{ZE} is the complement of arc \Pt{ED}, which is the measure of angle \Pt{A}. Arc \Pt{ZD} is a quarter, the measure of the right angle, and its sine is the greatest sine. Arc \Pt{EG} is the complement of arc \Pt{GA}, and arc \Pt{DB} is the complement of arc \Pt{BA}. So the sine of the complement of angle \Pt{A} is to the sine of angle \Pt{B} as the shadow of the complement of arc \Pt{GA} is to the shadow of the complement of arc \Pt{BA}. And that is what we wanted.}{برهانه يتمم قطاع \Over{ادزج} من الارباع ويكون فيه بحكم الشكل الظلى نسبة \PrAr{138}جيب قوس \Over{زه} الى جيب قوس \Over{زد} كنسبة ظل قوس \Over{هج} الى ظل قوس \Over{دب} وقوس \Over{زه} تمام قوس \Over{هد} التى هى قدر زاوية \Over{ا} وقوس \Over{زد} الربع وهى قدر القائمة وجيبها الجيب الاعظم وقوس \Over{هج} تمام قوس \Over{جا} وقوس \Over{دب} هى تمام قوس \Over{با} فاذن نسبة جيب تمام زاوية \Over{ا} الى جيب زاوية \Over{ب} كنسبة ظل تمام قوس \Over{جا} الى ظل تمام قوس \Over{با} وذلك ما اردناه}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{609}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{609}}}\hfil}\vskip 2pt}}
\HeadD{sec42}{Another proof}{Another proof}{برهان آخر}{}
\Row{By separation in the cutting figure \Pt{DZAG}, the ratio of the sine of arc \Pt{AB} to the sine of arc \Pt{BD}, which gives the shadow of \Pt{AB}, is compounded of the ratio of the sine of arc \Pt{AG} to the sine of arc \Pt{GE}, which gives the shadow of \Pt{AG}, and the ratio of the sine of arc \Pt{EZ} to the sine of arc \Pt{ZD}, the radius, which gives the sine of the complement of angle \Pt{A}. So multiplying the shadow of \Pt{AG} by the sine of the complement of angle \Pt{A} gives the same result as multiplying the shadow of \Pt{AB} by one, which we have taken as the radius. It follows that the shadow of \Pt{AB} is to the shadow of \Pt{AG} as the sine of the complement of angle \Pt{A} is to the radius. Now the shadow of \Pt{AB} is to the shadow of \Pt{AG} as the shadow of the complement of \Pt{AG} is to the shadow of the complement of \Pt{AB}. So the sine of the complement of angle \Pt{A} is to the sine of angle \Pt{B} as the shadow of the complement of \Pt{AG} is to the shadow of the complement of \Pt{AB}. And that is what we wanted.}{نسبة جيب قوس \Over{اب} الى جيب قوس \Over{بد} بالتفصيل فى قطاع \Over{دزاج} التى هى ظل \Over{اب} مؤلفة من نسبة جيب قوس \Over{اج} الى جيب قوس \Over{جه} اعنى ظل \Over{اج} ومن نسبة جيب قوس \Over{هز} الى جيب قوس \Over{زد} الذى هو نصف القطر اعنى جيب تمام زاوية \Over{ا} فضرب ظل \Over{اج} فى جيب تمام زاوية \Over{ا} كضرب ظل \Over{اب} فى الواحد وهو بالفرض نصف القطر فاذن نسبة ظل \Over{اب} الى ظل \Over{اج} كنسبة جيب تمام زاوية \Over{ا} الى نصف القطر وكانت نسبة ظل \Over{اب} الى ظل \Over{اج} كنسبة ظل تمام \Over{اج} الى ظل تمام \Over{اب} فاذن نسبة جيب تمام زاوية \Over{ا} الى جيب زاوية \Over{ب} كنسبة ظل تمام \Over{اج} الى ظل تمام \Over{اب} وذلك ما اردناه}
\HeadD{sec43}{Second branch}{Second branch}{الفرع الثانى}{}
\Row{The sine of the complement of the side subtending the right angle is to the sine of the right angle as the shadow of the complement of either of the remaining angles is to the shadow of the other. Redraw the figure. I say that in triangle \Pt{ABG}, the sine of the complement of \Pt{AG}, the side subtending angle \Pt{B}, is to the greatest sine, which is the sine of angle \Pt{B}, as the shadow of the complement of angle \Pt{A} is to the shadow of angle \Pt{G}.}{نسبة جيب تمام وتر الزاوية القائمة الى جيب الزاوية القائمة كنسبة ظل تمام احدى الزاويتين الباقيتين الى ظل الزاوية الاخرى ونعيد الشكل ونقول فى مثلث \Over{ابج} نسبة جيب تمام \Over{اج} وهو وتر زاوية \Over{ب} الى الجيب الاعظم وهو جيب زاوية \Over{ب} كنسبة ظل تمام زاوية \Over{ا} الى ظل زاوية \Over{ج}}
\Row{\PrEn{139}Proof: Since angle \Pt{E} in triangle \Pt{ZGE} in the cutting figure just mentioned is right, the sine of arc \Pt{GE} is to the greatest sine as the shadow of side \Pt{EZ} is to the shadow of angle \Pt{G}. Arc \Pt{GE} is the complement of \Pt{AG}, and \Pt{EZ} is the complement of \Pt{ED}, which is the measure of angle \Pt{A}. So in triangle \Pt{ABG}, the sine of the complement of \Pt{AG} is to the greatest sine as the shadow of \Sl{}the complement of\Sr{} angle \Pt{A} is to the shadow of angle \Pt{G}. And that is what we wanted. Most problems that use the branches of this figure turn on these two branches.}{\PrAr{139}برهانه لما كانت زاوية \Over{ه} فى مثلث \Over{زجه} فى القطاع المذكور قائمة كانت نسبة جيب قوس \Over{جه} الى الجيب الاعظم كنسبة ظل ضلع \Over{هز} الى ظل زاوية \Over{ج} وقوس \Over{جه} هى تمام \Over{اج} و \Over{هز} هى تمام \Over{هد} التى هى قدر زاوية \Over{ا} فاذن فى مثلث \Over{ابج} نسبة جيب تمام \Over{اج} الى الجيب الاعظم كنسبة ظل \Sr{}تمام\Sl{} زاوية \Over{ا} الى ظل زاوية \Over{ج} وذلك ما اردناه وعلى هذين الفرعين مدار اكثر المسآئل المبنية على فروع هذا الشكل}
\HeadD{sec44}{Another branch}{Another branch}{فرع آخر}{}
\Row{The shadow of the complement of an angle other than the right angle is to the shadow of the side between it and the right angle as the sine of the complement of the side subtending the right angle is to the sine of the third side. Redraw the figure. I say that in triangle \Pt{ABG}, the shadow of the complement of angle \Pt{A} is to the shadow of \Pt{AB} as the sine of the complement of \Pt{AG} is to the sine of \Pt{BG}. For in the cutting figure just mentioned, the shadow of \Pt{ZE}, that is, of the complement of angle \Pt{A}, is to the shadow of \Pt{AB} as the sine of \Pt{EG}, that is, of the complement of side \Pt{AG}, is to the sine of \Pt{BG}. This is because the angles at \Pt{G} in the two triangles are equal and the angles at \Pt{E} and \Pt{B} are right. And that is what we wanted. This branch is not of much use: with it the unknown can be found only from three known quantities, whereas by other means it can be found from two.}{نسبة ظل تمام زاوية غير قائمة الى ظل يقع بينها وبين القائمة كنسبة جيب تمام وتر القائمة الى جيب الضلع الثالث ونعيد الشكل ونقول فى مثلث \Over{ابج} نسبة ظل تمام زاوية \Over{ا} الى ظل \Over{اب} كنسبة جيب تمام \Over{اج} الى جيب \Over{بج} لان فى القطاع المذكور نسبة ظل \Over{زه} اعنى تمام زاوية \Over{ا} الى ظل \Over{اب} كنسبة جيب \Over{هج} اعنى تمام ضلع \Over{اج} الى جيب \Over{بج} وذلك لتساوى زاويتى \Over{ج} فى المثلثين وكون زاويتى \Over{ه} \Over{ب} قائمتين وذلك ما اردناه وهذا الفرع لا يجدى كثيرا لان المجهول به انما يتعرف بثلثة معلومات ويتعرف بغيره بمعلومين}
\HeadD{sec45}{Another branch}{Another branch}{فرع اخر}{}
\Row{In every right triangle, each angle other than the right angle equals the complement of the latitude of the complement of the side subtending the right angle, taking the greatest latitude to equal the other angle that is not right. Conversely, the side subtending the right angle equals the complement of the arc whose latitude is the complement of an angle that is not right, taking the greatest latitude to equal the other angle that is not right.}{كل زاوية غير قائمة فى مثلث قائم الزاوية تكون بقدر تمام عرض تمام وتر الزاوية القائمة من العرض الذى يكون اعظمه بقدر الزاوية الاخرى غير القائمة وبالعكس وتر الزاوية القائمة فيه يكون بقدر تمام قوس عرضها تمام زاوية غير القائمة من العرض الذى يكون اعظمه بقدر الزاوية الاخرى غير القائمة}
\Row{To see why, redraw the cutting figure. In it, angle \Pt{A} of triangle \Pt{ABG} has the measure of \Pt{DE}; \Pt{DE} is the complement of \Pt{EZ}; \Pt{EZ} is the latitude of \Pt{EG}, with its greatest value set by angle \Pt{G}; and \Pt{EG} is the complement of \Pt{GA}. So angle \Pt{A} equals the complement of the latitude of the complement of \Pt{AG}, taking the greatest latitude to equal angle \Pt{G}. Also, the subtending side \Pt{GA} is the complement of \Pt{GE}, which is the arc whose latitude is \Pt{ZE}, and \Pt{ZE} is the complement of angle \Pt{A}. So \Pt{AG} is the complement of the arc whose latitude is the complement of angle \Pt{A}, taking the greatest latitude to equal angle \Pt{G}. What holds for its counterpart in the figure that suffices holds for this branch as well.}{ونعيد لبيانه القطاع المذكور فيكون فيه زاوية \Over{ا} من مثلث \Over{ابج} بقدر \Over{ده} \PrAr{140}و \Over{ده} تمام \Over{هز} و \Over{هز} عرض \Over{هج} واعظمه بحسب زاوية \Over{ج} و \Over{هج} تمام \Over{جا} فزاوية \Over{ا} بقدر تمام عرض تمام \Over{اج} من العرض الذى يكون اعظمه بقدر زاوية \Over{ج} وايضاً وتر \Over{جا} تمام \Over{جه} وهى قوس عرضها \Over{زه} و \Over{زه} تمام زاوية \Over{ا} فـ\Over{اج} تمام قوس عرضه تمام زاوية \Over{ا} من العرض الذى اعظمه بقدر زاوية \Over{ج} وحكم هذا الفرع حكم نظيره فى المغنى}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{139}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{619}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{139}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{619}}}\hfil}\vskip 2pt}}
\HeadD{sec46}{Conclusion of this chapter}{\PrEn{140}Conclusion of this chapter}{\PrAr{140}خاتمة هذا الفصل}{}
\Row{Some distinguished scholars, you should know, have objected to this figure because the shadows of arcs greater than an eighth of the circle increase too rapidly. Those shadows are necessarily greater than the radius, since the shadow of an eighth of the circle equals the radius. When the shadows are put into tables in which the arcs increase by equal amounts, the differences between successive rows of shadows beyond the eighth increase at an excessive rate. So we can no longer count on getting the shadows by interpolating between the two rows in the usual way, as in other tables.}{اعلم ان جماعة من الافاضل طعنوا فى هذا الشكل بسبب فرط تزايد اظلال قسى تزيد على ثمن الدور وتزيد تلك الاظلال ضرورة على نصف القطر لان ظل ثمن الدور يساوى نصف القطر واذا وضعت الاظلال فى جداول تتزايد قسيها بمقادير متساوية صارت مقادير ما بين سطورها من الاظلال بعد الثمن متزايدة تزايدا فاحشا ولذلك لم يبق ثقة باخذ الاظلال فيها بتعديل ما بين السطرين المعهود فى سائر الجداول}
\Row{But if we are fair, we need not count this against the figure, since shadows do not have to be taken from tables. What is more, we say that the figure can be used with all shadows even if we know only the shadows for an eighth of the circle. Shadows have properties that sines do not, and these allow some shadows to stand in for others. We mentioned some of this at the beginning of the chapter. Now we will show how to work with all shadows while knowing only the shadows of arcs shorter than an eighth of the circle.}{واذا انصفنا من انفسنا لم يجب ان نحكم بالقدح فى هذا الشكل من هذه الجهة لان اخذ الاظلال ليس بواجب ان يكون من الجداول ومع هذا قلنا ان يعمل بهذا الشكل فى جميع الاظلال مع الاقتصار على معرفة اظلال ثمن الدور فقط فان للاظلال خواص دون الجيوب من جهتها يقوم البعض منها مقام البعض الآخر وقد ذكرنا طرفا من ذلك فى صدر هذا الفصل والآن نبين كيف يعمل بجميع الاظلال مع الاختصار على معرفة اظلال ما ينقص عن ثمن الدور}
\Row{What we have shown in this chapter is that, in every form of this figure, the four proportional magnitudes include two sines, one of them the greatest sine in most cases, and two shadows. The unknown among them can be found only by multiplication and division. Take the radius to be one. The unknown is either a sine or a shadow. If it is a sine, there is no doubt that it can only be obtained by multiplying a shadow by a shadow \Sl{}or by dividing a shadow by a shadow\Sr{}. If it is a shadow, it can only be obtained by multiplying a shadow by a sine, dividing a shadow by a sine, or dividing a sine by a shadow. There are five forms.}{فنقول قد تبين من هذا الفصل ان المقادير الاربعة المتناسبة الواقعة فى كل صورة من صور هذا الشكل مشتملة على جيبين احدهما الجيب الاعظم فى اكثر الاحوال وعلى ظلين وتعرف المجهول منها انما يكون بضرب وقسمة واذا فرضنا مقدار نصف القطر واحدا والمجهول يكون اما جيبا او ظلا فان كان جيبا فلا شك انه انما يحصل اما من ضرب ظل فى ظل \Sr{}او من قسمة ظل على ظل\Sl{} وان كان ظلا فهو انما يحصل اما من ضرب ظل فى جيب او من قسمة ظل على جيب او من قسمة جيب على ظل وهذه خمس صور}
\Row{In the first form, the unknown is a sine obtained by multiplying a shadow by a shadow. The two shadows cannot both be greater than the radius, since one is to one of the shadows as the other shadow is to the sine sought. If one of the shadows is greater than one, the sine sought is greater than the other shadow. No sine is greater than the radius, so the other shadow is smaller than the radius.}{اما الصورة الاولى وهى ان يكون المجهول جيبا ويحصل من ضرب ظل فى ظل \PrAr{141}ولا يمكن ان يكون الظلان كلاهما اعظم من نصف القطر لان نسبة الواحد الى احدهما تكون كنسبة الآخر الى الجيب المطلوب فان كان احد الظلين اعظم من الواحد كان الجيب المطلوب اعظم من الظل الآخر ولا يكون جيب اعظم من نصف القطر فاذن الظل الآخر يكون اصغر من نصف القطر}
\Row{So either both shadows are smaller than the radius, or one is greater and the other smaller. The first case needs no discussion here. In the second case, divide the shadow that is smaller than the radius by the shadow of the complement of the arc whose shadow is greater than the radius. This gives the same result as multiplying the two shadows, as was shown at the beginning of the chapter.}{فاذن اما ان يكون الظلان كلاهما اصغر من نصف القطر او يكون احدهما اعظم والآخر اصغر اما الاول فلا كلام فيه ههنا واما الثانى فاذا قسمنا الظل الذى هو اصغر من نصف القطر على ظل تمام القوس التى ظلها اعظم من نصف القطر كان الحاصل هو الذى يحصل من ضرب احد ذينك الظلين فى الآخر على ما تبين فى صدر الفصل}
\Row{If in a case other than these we have two shadows both greater than the radius, and we want to multiply one by the other to get another shadow, multiply the shadow of the complement of the arc for the multiplicand by the shadow of the complement of the arc for the multiplier. What we get is the shadow of the complement of the arc sought, as was shown.}{وان وقع فى غير هذه الصور ظلان كلاهما اعظم من نصف القطر فاردنا ضرب احدهما فى الآخر حتى يحصل ظل آخر ضربنا ظل تمام المضروب فى ظل تمام المضروب فيه فما يحصل فهو ظل تمام القوس المطلوبة على ما تبين}
\Row{In the second form, what we are looking for is a sine obtained by dividing a shadow by a shadow. Here the dividend is smaller than the divisor, since the quotient must be smaller than one. If both shadows are greater than the radius, divide the shadow of the complement of the divisor’s arc by the shadow of the complement of the dividend’s arc. The result is the sine sought, since the ratio of one shadow to the other is the ratio of the shadows of their complements taken reciprocally, as we have seen. If one is greater than the radius and the other smaller, and it is the divisor that is greater, multiply the dividend by the shadow of the complement of the divisor’s arc. The result is the sine sought. The reverse is impossible, for the reason just given.}{واما الصورة الثانية وهى ان يكون المطلوب من قسمة ظل على ظل جيبا وفى هذه الصورة يكون المقسوم اقل من المقسوم عليه لان الخارج من القسمة يجب ان يكون اصغر من الواحد فالظلان ان كانا اعظم من نصف القطر قسمنا ظل تمام قوس المقسوم عليه على ظل تمام قوس المقسوم فما حصل فهو الجيب المطلوب وذلك لان نسبة الظل الى الظل كنسبة ظلى تمامى قوسيهما على التكافى كما مر وان كان احدهما اعظم والآخر اصغر فان كان المقسوم عليه اعظم ضربنا المقسوم فى ظل تمام قوس المقسوم عليه فما خرج فهو الجيب المطلوب وبالعكس محال لما مر}
\Row{In the third form, what we are looking for is a shadow obtained by multiplying a sine by a shadow. If the shadow we are multiplying by is greater than the radius, divide the sine by the shadow of the complement of its arc. The result is the shadow sought. If that result is greater than the radius, divide one by it. The result is the shadow of the complement of the arc sought, so we can look up its arc in the table for the first eighth of the circle. Do the same whenever a shadow is greater than the radius and we want to find its arc in the table. If the shadow we are multiplying by is \Sl{}smaller\Sr{} than the radius, the shadow sought is smaller too, as we have seen.}{واما الصورة الثالثة وهو ان يكون المطلوب من ضرب جيب فى ظل ظلا فان كان الظل المضروب فيه اعظم من نصف القطر قسمنا الجيب على ظل تمام قوسه فما حصل فهو الظل المطلوب فان كان اعظم من نصف القطر قسمنا الواحد عليه فما حصل فهو ظل تمام قوس المطلوب فيمكن ان نقوس فى الجدول من الثمن الاول وهكذا فى كل ظل يكون اعظم من نصف القطر واردنا معرفة قوسه من الجدول واما ان كان الظل المضروب فيه \Sr{}اصغر\Sl{} من نصف القطر كان الظل المطلوب ايضا اصغر كما مر}
\Row{\PrEn{142}In the fourth form, what we are looking for is a shadow obtained by dividing a sine by a shadow. If the divisor is greater than the radius, multiply the sine by the shadow of the complement of the divisor’s arc. The result is the shadow sought.}{\PrAr{142}واما الصورة الرابعة وهى ان يكون المطلوب من قسمة جيب على ظل ظلا فان كان المقسوم عليه اعظم من نصف القطر ضربنا الجيب فى ظل تمام قوس المقسوم عليه فما حصل فهو الظل المطلوب}
\Row{In the fifth form, what we are looking for is a shadow obtained by dividing a shadow by a sine. If the dividend is greater than the radius, divide the shadow of the complement of the dividend’s arc by the sine. The result is the shadow of the complement of the arc sought.\EnNote{The shadow of the complement has to be multiplied by the sine, not divided by it: the two results are shadows of complementary arcs when one of the shadows is divided and the other multiplied by the same number, as he showed at the beginning of Chapter Six.} This follows from what we showed: if the shadow of an arc and the shadow of its complement are divided by one and the same magnitude, the two quotients are the shadows of arcs that are complements of each other.}{واما الصورة الخامسة وهى ان يكون المطلوب من قسمة ظل على جيب ظلا فان كان المقسوم اعظم من نصف القطر قسمنا ظل تمام قوس المقسوم على الجيب فما حصل فهو ظل تمام قوس المطلوب\ArNote{الصواب أن يُضرب ظل التمام في الجيب، لا أن يُقسم عليه. فإنما يكون الحاصلان ظلّي قوسين إحداهما تمام الأخرى إذا قُسم أحد الظلين على عدد وضُرب الآخر في ذلك العدد، كما بيّنه في أول الفصل السادس.} وذلك لما بينا ان الخارج من قسمة ظل قوس والخارج من قسمته ظل تمامها على مقدار واحد ظلا قوسين احديهما تمام الاخرى}
\Row{These rules apply specifically to four magnitudes of which one is the radius. If none is the radius, and we have two sines and two shadows in any arrangement, add a multiplication or a division to the calculation. How to do this is clear by analogy with what went before. So we can now see that the calculation can be done in every case even if we know only how to find arcs shorter than an eighth of the circle from their shadows, which are smaller than the radius, and conversely. And that disposes of the objection this has put into the heads of ordinary people about the figure.}{وهذه القوانين مختصة بمقادير اربعة يكون احدهما نصف القطر فان لم يكن كذلك وكانت جيبين وظلين كيف اتفق زاد فى العمل ضرب او قسمة والوجه فيه على قياس ما تقدم ظاهر فاذن قد ظهر ان العمل فى جميع الابواب مع الاقتصار على معرفة القسى التى هى اقل من ثمن من اظلالها التى هى اقل من نصف القطر وبالعكس ممكن وزال به القدح الواقع فى الاوهام العامية فى هذا الشكل بسببه}
\HeadC{1}{ch5.7}{Chapter Seven: How to find unknown quantities from known ones in spherical triangles, continued}{Chapter Seven}{How to find unknown quantities from known ones in spherical triangles, continued}{الفصل السابع}{فى تمام الكلام فى كيفية التوصل من المعلومات الى المجهولات فى المثلثات القوسيّة}
\Row{As we saw in chapter four, simple ratios involve four terms. To get from known quantities to unknown ones by means of a ratio, we must know three of those terms so that we can find the fourth, the unknown, from them. Every triangle has three sides and three angles. So unless three of those six quantities in a triangle are known, the rest cannot be found. In a right triangle, though, one angle, the right angle, is always known, and two known quantities besides the right angle are enough to find the unknowns.}{قد مرّ فى الفصل الرابع ان النسب البسيطة تشتمل على اربعة حدود ولا بد فى التوصل من المعلومات الى المجهولات بطريق النسبة من العلم بثلثة منها حتى يتوصل منها الى الرابع المجهول وكل مثلث مشتمل على ثلثة اضلاع وثلاث زوايا فاذن ما لم يكن ثلثة اشيآء من هذه الستة فى كل مثلث معلوما لم يمكن ان يعرف باقيها اما المثلثات القائمة الزاوية ففيها احدى الزوايا اعنى القائمة معلومة ابداً ويكفى فى تعرف مجهولاتها معلومان غير القائمة}
\Row{The two known quantities are either two sides, a side and an angle, or two angles. If they are two sides, either they enclose the right angle or one of them subtends it. If they are a side and an angle, the side either subtends the right angle, subtends the known angle, or is the remaining side. There are six moods. The rule for each comes either from the figure that suffices or from the shadow figure. We will give them all, setting out only the procedures without the proofs, since the proofs are clear from what went before.}{فذانك المعلومان اما ان يكونا ضلعين او ضلعا وزاوية او زاويتين فان كانا ضلعين فاما ان يكونا المحيطين بالقائمة او يكون احدهما وترها وان كانا ضلعا وزاوية فاما ان يكون الضلع وتر القائمة او وتر المعلومة او الضلع الباقى وهذه ستة ضروب والقانون فى كل ضرب اما ان \PrAr{143}يكون من الشكل المغنى او من الشكل الظلى ونحن نوردها جميعا ونقتصر على مؤامرات الاعمال مجردة عن البراهين فان البراهين قد تتبين فيما مر}
\HeadD{sec47}{Finding the unknown quantities from the known ones in right triangles by the rule of the figure that suffices}{Finding the unknown quantities from the known ones in right triangles by the rule of the figure that suffices}{استخراج المجهولات من المعلومات فى المثلثات القائمة الزاوية على قانون المغنى}{}
\Row{First mood. Let the known quantities be the side subtending the right angle and one other side. As was shown in the first branch of the figure that suffices, multiply the sine of the complement of the side subtending the right angle by the radius. Divide by the sine of the complement of the known side to get the sine of the complement of the unknown side. For the unknown angles, use the root of the figure that suffices. Multiply the sine of the side subtending the unknown angle by the radius and divide by the sine of the side subtending the right angle. The result is the sine of the unknown angle.}{الضرب الاول وليكن المعلوم وتر القائمة وضلعا آخر ولما ظهر فى الفرع الاول للمغنى نضرب جيب تمام وتر القائمة فى نصف القطر ونقسمه على جيب تمام الضلع المعلوم حتى يحصل جيب تمام الضلع المجهول وللزوايا المجهولة نضرب بحكم اصل المغنى جيب وتر الزاوية المجهولة فى نصف القطر ونقسمه على جيب وتر الزاوية القائمة فما حصل فهو جيب الزاوية المجهولة}
\Row{Second mood. Let the two sides enclosing the right angle be known. By the first branch, multiply the sine of the complement of either side by the sine of the complement of the other. Divide by the radius to get the sine of the complement of the side subtending the right angle. Find the angles from the sides exactly as in the first mood.}{الضرب الثانى وليكن المعلوم المحيطين بالقائمة فبحكم الفرع الاول يضرب جيب تمام احدهما فى جيب تمام الآخر ونقسمه على نصف القطر يحصل جيب تمام وتر القائمة ونستخرج الزوايا من الاضلاع كما مر فى ضرب الاول بعينه}
\Row{Third mood. Let the known quantities be an angle other than the right angle and the side subtending it. By the root of the figure that suffices, multiply the sine of the known side by the radius and divide the result by the sine of the known angle. The result is the sine of the side subtending the right angle. Find the remaining side and angle as in the first mood.}{الضرب الثالث وليكن المعلوم زاوية غير القائمة ووترها فلاصل المغنى يضرب جيب الضلع المعلوم فى نصف القطر ويقسم الحاصل على جيب الزاوية المعلومة فما يحصل فهو جيب وتر القائمة ويتعرف بمثل ما مر فى الضرب الاول الضلع والزاوية الباقيين}
\Row{Fourth mood. Let the known quantities be an angle other than the right angle and the side subtending the right angle. By the root of the figure that suffices, multiply the sine of the known angle by the sine of the side subtending the right angle. Divide the result by the radius to get the sine of the side subtending the known angle. Find the remaining side and angle as in the first mood.}{الضرب الرابع وليكن المعلوم زاوية غير القائمة ووتر القائمة فلاصل المغنى يضرب جيب الزاوية المعلومة فى جيب وتر القائمة ونقسم الحاصل على نصف القطر فيحصل جيب وتر الزاوية المعلومة ويعرف الضلع والزاوية الباقيين بمثل ما مر فى الضرب الاول}
\Row{Fifth mood. Let the known quantities be an angle other than the right angle and the side between it and the right angle. By the second branch, multiply the sine of the known angle by the sine of the complement of the known side and divide by the radius. The result is the sine of the complement of the angle subtended by the known side. Find the two remaining sides as in the third mood.}{الضرب الخامس وليكن المعلوم زاوية غير القائمة والضلع الذى بينها وبين القائمة فللفرع الثانى يضرب جيب الزاوية المعلومة فى جيب تمام الضلع المعلوم ونقسمه على نصف القطر فما حصل فهو جيب تمام الزاوية الموترة بالضلع المعلوم ويعرف الضلعين الباقيين بمثل ما مر فى الضرب الثالث}
\Row{\PrEn{144}Sixth mood. Let the two angles other than the right angle be known. By the second branch, multiply the sine of the complement of one of the angles by the radius and divide by the sine of the other. The result is the sine of the complement of the side subtending the first angle. Find the two remaining sides as in the third mood.}{\PrAr{144}الضرب السادس وليكن المعلوم الزاويتين غيرى القائمة فللفرع الثانى نضرب جيب تمام احدى الزاويتين فى نصف القطر ونقسمه على جيب الزاوية الاخرى فما حصل فهو جيب تمام وتر الزاوية الاولى ويعرف الضلعين الباقيين بمثل ما مر فى الضرب الثالث}
\HeadD{sec48}{Now by the rule of the shadow figure}{Now by the rule of the shadow figure}{واما على قانون الظلى}{}
\Row{First mood, in which two sides are known, one of them the side subtending the right angle. By the first branch of the shadow figure, multiply the shadow of the complement of the side subtending the right angle by the radius and divide by the shadow of the complement of the other side. The result is the sine of the complement of the angle between the two known sides. By the root of the shadow figure, multiply the shadow of the angle just found by the sine of the side between it and the right angle, and divide by the radius. The result is the shadow of the side subtending that angle.}{فالضرب الاول والمعلوم فيه ضلعان احدهما وتر القائمة فللفرع الاول للظل تضرب ظل تمام وتر القائمة فى نصف القطر ونقسمه على ظل تمام الضلع الآخر فما حصل فهو جيب تمام الزاوية الواقعة بين الضلعين المعلومين ولاصل الظلى يضرب ظل هذه الزاوية التى صارت معلومة فى جيب الضلع الواقع بينها وبين القائمة ونقسمه على نصف القطر فما حصل فهو ظل وتر تلك الزاوية}
\Row{By the second branch, multiply the shadow of the known angle by the sine of the complement of the side subtending the right angle and divide by the radius. The result is the shadow of \Sl{}the complement of\Sr{} the remaining angle. Or, by the first branch, multiply the shadow of the complement of the side subtending the right angle by the radius and divide by the shadow of the complement of the side between the unknown angle and the right angle. The result is the sine of the complement of the unknown angle.}{وللفرع الثانى نضرب ظل الزاوية المعلومة فى جيب تمام وتر القائمة ونقسمه على نصف القطر فيحصل ظل \Sr{}تمام\Sl{} الزاوية الباقية او للفرع الاول نضرب ظل تمام وتر القائمة فى نصف القطر ونقسمه على ظل تمام الضلع الواقع بين الزاوية المجهولة والقائمة فما حصل فهو جيب تمام الزاوية المجهولة}
\Row{Second mood, in which the two sides enclosing the right angle are known. By the root of the shadow figure, multiply the shadow of one of them by the radius and divide by the sine of the other side. The result is the shadow of the angle subtended by the first side. Find the other angle in the same way.}{الضرب الثانى والمعلوم فيه ضلعا القائمة فلاصل الظلى نضرب ظل احد هما فى نصف القطر ونقسمه على جيب الضلع الآخر فما حصل فهو ظل الزاوية الموترة بالضلع الاول وبمثل ذلك نعرف الزاوية الاخرى}
\Row{To find the side subtending the right angle, use the first branch: multiply the sine of the complement of either angle by the shadow of the complement of the side between it and the right angle, and divide by the radius. The result is the shadow of the complement of the side subtending the right angle. Or, by the second branch, multiply the shadow of the complement of one angle by the radius and divide by the shadow of the other. The result is the sine of the complement of the side subtending the right angle.}{واما لمعرفة وتر القائمة فللفرع الاول يضرب جيب تمام احدى الزاويتين فى ظل تمام الضلع الواقع بينها وبين القائمة ونقسمه على نصف القطر فما حصل فهو ظل تمام وتر القائمة او للفرع الثانى نضرب ظل تمام احدى الزاويتين فى نصف القطر ونقسمه على ظل الزاوية الاخرى فما حصل فهو جيب تمام وتر القائمة}
\Row{Third mood, in which an angle other than the right angle and the side subtending it are known. By the root of the shadow figure, multiply the shadow of the known side by the radius and divide by the shadow of that angle. The result is the sine of the side between the known angle and the right angle. Find the remaining unknowns as in the second mood.}{الضرب الثالث والمعلوم فيه زاوية غير القائمة ووترها فلاصل الظلى نضرب ظل الضلع المعلوم فى نصف القطر ونقسمه على ظل تلك الزاوية فما حصل فهو جيب الضلع الواقع بين الزاوية المعلومة والقائمة ويعرف باقى المجهولات بمثل ما مر فى الضرب الثانى}
\Row{\PrEn{145}Fourth mood, in which an angle other than the right angle and the side subtending the right angle are known. By the first branch, multiply the shadow of the complement of the side subtending the right angle by the radius and divide by the sine of the complement of the known angle. The result is the shadow of the complement of the side between the known angle and the right angle. Find the remaining unknowns as in the first mood.}{\PrAr{145}الضرب الرابع والمعلوم فيه زاوية غير القائمة ووتر القائمة فللفرع الاول نضرب ظل تمام وتر القائمة فى نصف القطر ونقسمه على جيب تمام الزاوية المعلومة فما حصل فهو ظل تمام الضلع الواقع بين الزاوية المعلومة والقائمة ويعرف باقى المجهولات بمثل ما مر فى الضرب الاول}
\Row{Fifth mood, in which an angle other than the right angle and a side between the two angles are known. By the root of the shadow figure, multiply the shadow of that angle by the sine of that side and divide by the radius. The result is the shadow of the side subtending that angle. Find the remaining quantities as in the second or third mood.}{الضرب الخامس والمعلوم فيه زاوية غير القائمة وضلع يقع بينهما فلاصل الظلى نضرب ظل تلك الزاوية فى جيب ذلك الضلع ونقسمه على نصف القطر فما حصل فهو ظل وتر تلك الزاوية وتعرف باقى المطالب بمثل ما مر فى الضرب الثانى او الثالث}
\Row{Sixth mood, in which all the angles are known. By the second branch, multiply the shadow of the complement of one of the two angles by the radius and divide by the shadow of the other. The result is the sine of \Sl{}the complement of\Sr{} the side subtending the right angle. Find the remaining quantities as in the fourth mood.}{الضرب السادس والمعلوم فيه الزوايا كلها فللفرع الثانى نضرب ظل تمام احدى الزاويتين فى نصف القطر ونقسمه على ظل الزاوية الاخرى فما حصل فهو جيب \Sr{}تمام\Sl{} وتر القائمة وتعرف باقى المطالب بمثل ما مر فى الضرب الرابع}
\Row{Bear in mind that the point of setting out these procedures is not to list every way of finding the unknowns. It is to show that each unknown in right triangles, on which most of the craft rests, can be found by either figure. For an alert reader who has grasped the principles, it is easier to work out the procedures from the proofs than to learn and retain them by rote. And if we take account of the properties of shadows already mentioned in the methods specific to the shadow figure, a single proof will give us many procedures for finding the same quantity.}{واعلم ان الغرض من ايراد هذه المؤامرات ليس هو حصر طرق استخراج المجهولات بل الغرض هو بيان ان استخراج كل واحد من المجهولات فى المثلثات القائمة الزاوية التى عليه بنآء معظم الصناعة بكل واحد من الشكلين ممكن فان استخراج المؤامرات من البراهين على الفطن الواقف على اصولها اسهل من حفظها وضبطها بالتقليد واذا روعى ما ذكر من خواص الظل فى الطرق المخصوصة بالشكل الظلى صارت المؤامرات فى استخراج مطلوب واحد ببرهان واحد كثيرة}
\Row{For example, draw a right spherical triangle \Pt{ABG}. Suppose side \Pt{AB} and angle \Pt{A} are known, angle \Pt{B} is right, the radius is one, and we want to find side \Pt{BG}. By the root of the shadow figure, multiplying the shadow of angle \Pt{A} by the sine of side \Pt{AB} gives the shadow of \Pt{BG}. In the same way, dividing the shadow of the complement of angle \Pt{A} by the sine of \Pt{AB} gives the shadow of the complement of \Pt{BG}, and dividing the sine of side \Pt{AB} by the shadow of the complement of angle \Pt{A} gives the shadow of \Pt{BG}.}{مثاله نرسم مثلث \Over{ابج} القوسى القائم الزاوية فبحكم اصل الظلى ان كان ضلع \Over{اب} وزاوية \Over{ا} معلومين وزاوية \Over{ب} قائمة وجعلنا نصف القطر واحدا واردنا ان نعرف ضلع \Over{بج} فكما يحصل من ضرب ظل زاوية \Over{ا} فى \PrAr{146}جيب ضلع \Over{اب} ظل \Over{بج} يحصل من قسمة ظل تمام زاوية \Over{ا} على جيب \Over{اب} ظل تمام \Over{بج} ومن قسمة جيب ضلع \Over{اب} على ظل تمام زاوية \Over{ا} ظل \Over{بج}}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{145}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{646}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{145}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{646}}}\hfil}\vskip 2pt}}
\Row{\PrEn{146}Again, suppose side \Pt{BG} and angle \Pt{A} are known and side \Pt{AB} is sought. Just as we get the sine of side \Pt{AB} by dividing the shadow of \Pt{BG} by the shadow of angle \Pt{A}, we get it by multiplying the shadow of \Pt{BG} by the shadow of the complement of angle \Pt{A}, or by dividing the shadow of the complement of angle \Pt{A} by the shadow of the complement of \Pt{BG}. Or multiply the shadow of the complement of \Pt{BG} by the shadow of angle \Pt{A}, or divide the shadow of the complement of \Pt{BG} by the shadow of the complement of angle \Pt{A}; dividing one by what comes out gives the same result.}{\PrAr{146}وايضا ان كان المعلوم ضلع \Over{بج} وزاوية \Over{ا} والمطلوب ضلع \Over{اب} فكما يحصل من قسمة ظل \Over{بج} على ظل زاوية \Over{ا} جيب ضلع \Over{اب} يحصل من ضرب ظل \Over{بج} فى ظل تمام زاوية \Over{ا} او من قسمة ظل تمام زاوية \Over{ا} على ظل تمام \Over{بج} او نضرب ظل تمام \Over{بج} فى ظل زاوية \Over{ا} او نقسم ظل تمام \Over{بج} على ظل تمام زاوية \Over{ا} وقسمة الواحد على خارج القسمة ذلك}
\Row{By the first branch, just as multiplying the sine of the complement of angle \Pt{A} by the shadow of the complement of \Pt{AB} gives the shadow of the complement of \Pt{AG}, so does dividing the sine of the complement of angle \Pt{A} by the shadow of \Pt{AB}. Or divide the shadow of \Pt{AB} by the sine of the complement of angle \Pt{A} to get the shadow of \Pt{AG}.}{وللفرع الاول كما يحصل من ضرب جيب تمام زاوية \Over{ا} فى ظل تمام \Over{اب} ظل تمام \Over{اج} يحصل من قسمة جيب تمام زاوية \Over{ا} على ظل \Over{اب} ذلك او من قسمة ظل \Over{اب} الى جيب تمام زاوية \Over{ا} ظل \Over{اج}}
\Row{Just as dividing the shadow of the complement of \Sl{}\Pt{AG} by the shadow of the complement of\Sr{} \Pt{AB} gives the sine of the complement of angle \Pt{A}, so does dividing the shadow of \Pt{AB} by the shadow of \Pt{AG}, or multiplying \Sl{}the shadow of\Sr{} \Pt{AB} by the shadow of the complement of \Pt{AG}. Or multiply the shadow of \Pt{AG} by the shadow of the complement of \Pt{AB}, or divide the shadow of \Pt{AG} by the shadow of \Pt{AB} \Sl{}or the shadow of the complement of \Pt{AB}\Sr{} by the shadow of the complement of \Pt{AG}, and divide one by what comes out.}{وكما يحصل من قسمة ظل تمام \Sr{}\Over{اج} على ظل تمام\Sl{} \Over{اب} جيب تمام زاوية \Over{ا} يحصل من قسمة ظل \Over{اب} على ظل \Over{اج} او من ضرب \Sr{}ظل\Sl{} \Over{اب} فى ظل تمام \Over{اج} او من ضرب ظل \Over{اج} فى ظل تمام \Over{اب} او من قسمة ظل \Over{اج} على ظل \Over{اب} \Sr{}او ظل تمام \Over{اب}\Sl{} على ظل تمام \Over{اج} وقسمة الواحد على خارج القسمة ذلك}
\Row{By the second branch, just as multiplying the shadow of angle \Pt{A} by the sine of the complement of \Pt{AG} gives the shadow of the complement of angle \Pt{G}, so does dividing the sine of the complement of \Pt{AG} by the shadow of the complement of angle \Pt{A}. And dividing the shadow of the complement of angle \Pt{A} by the sine of the complement of \Pt{AG} gives the shadow of angle \Pt{G}.}{وللفرع الثانى كما يحصل من ضرب ظل زاوية \Over{ا} فى جيب تمام \Over{اج} ظل تمام زاوية \Over{ج} يحصل من قسمة جيب تمام \Over{اج} على ظل تمام زاوية \Over{ا} ذلك ومن قسمة ظل تمام زاوية \Over{ا} على جيب تمام \Over{اج} ظل زاوية \Over{ج}}
\Row{So we see that just as the figure that suffices has the advantage over the shadow figure in the uniform application of its rule, the shadow figure has an advantage of its own in the range of calculations it allows. That completes our account of right triangles. Let us deal more briefly with the other triangles, since we have less need of them.}{فظهر من هذا انه كما كان للمغنى فى اطراد الحكم على الظلى فضيلة كان للظلى فى اتساع الاعمال عليه ايضا فضيلة من وجه آخر وهذا تمام الكلام فى المثلثات القائمة الزاوية ولنتكلم على سآئر المثلثات كلاما اوجز فان الحاجة اليها اقل}
\HeadD{sec49}{On the other triangles}{On the other triangles}{الكلام فى سآئر المثلثات}{}
\Row{In each acute or obtuse triangle, three quantities must be known before we can use a ratio to make another quantity known from them, as we mentioned earlier. The three known quantities can be two sides and an angle, two angles and a side, all three sides, or all three angles. Those are four moods, but the first and second each split into two. In the first, the known angle is either between the two known sides or subtended by one of them. \Sl{}In the second, the known side is either between the two known angles or subtends one of them.\Sr{} So there are six moods for these triangles too.}{اما المثلثات الحادة الزوايا والمنفرجة الزاوية فيجب ان يكون فى كل واحد منها ثلثة معلومات حتى يمكن ان يعرف بها معلوم آخر بطريق النسبة كما ذكرنا فيما تقدم والمعلومات الثلثة اما ان تكون ضلعين وزاوية او زاويتين وضلعا او الاضلاع الثلثة او الزوايا الثلث وهذه ضروب اربعة لكن الاول والثانى ينقسمان الى قسمين فان فى الاول الزاوية المعلومة اما ان تكون بين الضلعين \PrAr{147}المعلومين او تكون وترا لاحديهما \Sr{}وفى الثانى الضلع المعلوم اما ان يكون بين الزاويتين المعلومتين او يكون وترا لاحديهما\Sl{} فاذن ضروب هذه المثلثات ايضا تصير ستة}
\Row{First mood. Let the known quantities be two sides and the angle between them, say sides \Pt{AB} and \Pt{AG} and angle \Pt{A} of triangle \Pt{ABG}. Draw an arc of a great circle through one of the unknown angles and the pole of the side that subtends it. Let the arc be \Pt{BD}. The angles at \Pt{D} are then right. The point \Pt{D} lies inside the triangle when it is acute, or when it is obtuse and \Pt{B} is the obtuse angle. It lies outside in an obtuse triangle whose obtuse angle is one of angles \Pt{A} and \Pt{G}, on the side of that angle. In triangle \Pt{ABD}, side \Pt{AB} and angle \Pt{A} are known, so the remaining sides and angles become known, as in the fourth mood for right triangles. Then in triangle \Pt{BDG}, sides \Pt{BD} and \Pt{DG} are known, and the remaining sides and angles become known, as in the second mood for right triangles. Thus angles \Pt{B} and \Pt{G} and side \Pt{BG} become known by both figures, the figure that suffices and the shadow figure.}{الضرب الاول وليكن المعلوم فيه ضلعين وزاوية بينهما كضلعى \Over{اب} \Over{اج} وزاوية \Over{ا} من مثلث \Over{ابج} ولنرسم قوسا من عظيمة يمر باحدى الزاويتين المجهولتين وبقطب وترها ولتكن هى \Over{بد} فتكون زوايا \Over{د} قائمة وتقع \Over{د} داخل المثلث فى حاد الزوايا وفى منفرج الزاوية الذى يكون \Over{ب} فيه منفرجة وخارجة فى منفرج الزاوية الذى يكون منفرجته احدى زاويتى \Over{ا} \Over{ج} فيقع فى جهة المنفرجة ويكون فى مثلث \Over{ابد} ضلع \Over{اب} وزاوية \Over{ا} معلومين فيصر باقى اضلاعه وزواياه معلومة كما مر فى الضرب الرابع من المثلثات القائمة الزاوية فيكون فى مثلث \Over{بدج} ضلعا \Over{بد} \Over{دج} معلومين وتصير باقى اضلاعه وزواياه معلومة كما مر فى الضرب الثانى منها فتصير زاويتا \Over{ب} \Over{ج} وضلع \Over{بج} بحكم الشكلين اعنى المغنى والظلى معلومة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{650}}}\hfil \vtop{\kern0pt\hbox{\LatFig{651}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{651}}}\hfil \vtop{\kern0pt\hbox{\ArFig{650}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{652}}}\hfil \vtop{\kern0pt\hbox{\LatFig{653}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{653}}}\hfil \vtop{\kern0pt\hbox{\ArFig{652}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{650}}}\hfil \vtop{\kern0pt\hbox{\LatFig{651}}}\hfil \vtop{\kern0pt\hbox{\LatFig{652}}}\hfil \vtop{\kern0pt\hbox{\LatFig{653}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Another way. Extend sides \Pt{GA} and \Pt{GB} until \Pt{GE} and \Pt{GD} are full quarters. Extend \Pt{DE} until it meets \Pt{BA} at \Pt{Z}, completing the cutting figure \Pt{DZGA}. In triangle \Pt{AZE}, angle \Pt{A} and side \Pt{AE}, the complement of side \Pt{AG}, are known, and angle \Pt{E} is right. The remaining sides and angles can then be found by both methods, as in the fifth of the moods given above. In triangle \Pt{ZDB}, side \Pt{ZB}, the sum of the known sides \Pt{ZA} and \Pt{AB}, and angle \Pt{Z} are known, and angle \Pt{D} is right. The remaining sides and angles can then be found by both methods, as in the fourth mood.}{وجه آخر نخرج ضلعى \Over{جا} \Over{جب} الى ان يصير \Over{جه} \Over{جد} ربعين تامين ونخرج \Over{ده} الى ان يلقى \Over{با} على \Over{ز} ويتم قطاع \Over{دزجا} ففى مثلث \Over{ازه} تكون زاوية \Over{ا} وضلع \Over{اه} تمام ضلع \Over{اج} معلومين وزاوية \Over{ه} قائمة فتصير باقى اضلاعه وزواياه معلومة بالوجهين على ما بين فى الضرب الخامس \PrAr{148}من الضروب المذكورة وفى مثلث \Over{زدب} يكون ضلع \Over{زب} الذى هو مجموع \Over{زا} \Over{اب} المعلومين وزاوية \Over{ز} معلومين وزاوية \Over{د} قائمة فتصير باقى الاضلاع والزوايا معلومة كما مر فى الضرب الرابع بالوجهين}
\Row{We can also use the figure that suffices: the ratio of the sine of \Pt{ZA} to the sine of \Pt{AE} is known and is equal to the ratio of the sine of \Pt{ZB} to the sine of \Pt{BD}. So in any event \Pt{GB}, the complement of \Pt{BD}, becomes known. From angle \Pt{ZBD} we get angle \Pt{ABG}, and from \Pt{ED} we get angle \Pt{G}.}{وايضا بالمغنى لكون نسبة جيب \Over{زا} الى جيب \Over{اه} كنسبة جيب \Over{زب} الى جيب \Over{بد} معلومة فبالجملة تصير \Over{جب} تمام \Over{بد} معلومة ومن معرفة زاوية \Over{زبد} تصير زاوية \Over{ابج} معلومة ومن معرفة \Over{هد} تصير زاوية \Over{ج} معلومة}
\Row{Another way is to extend sides \Pt{AB} and \Pt{AG} to make the two quarters \Pt{AD} and \Pt{AE}, and complete the cutting figure \Pt{EZAB}. Since \Pt{BD} and \Pt{GE}, the complements of \Pt{AB} and \Pt{AG}, are known, and by the shadow figure the ratio of their shadows is the ratio of the sines of \Pt{ZD} and \Pt{ZE}, the ratio of the sine of \Pt{ZD} to the sine of \Pt{ZE} is known. The measure of \Pt{DE}, which is the measure of angle \Pt{A}, is known as well. It follows from what was shown in book three that each of arcs \Pt{ZD} and \Pt{ZE} becomes known. In triangle \Pt{ZBD}, sides \Pt{DZ} and \Pt{DB} are known and angle \Pt{D} is right, so angle \Pt{B} and side \Pt{ZB} become known. In triangle \Pt{ZGE}, sides \Pt{ZE} and \Pt{EG} are known and angle \Pt{E} is right, so angle \Pt{G} and side \Pt{ZG} become known. That leaves \Pt{BG} known as well.}{وبوجه آخر نخرج ضلعى \Over{اب} \Over{اج} الى ان يتم ربعى \Over{اد} \Over{اه} ويتمم قطاع \Over{هزاب} فلكون \Over{بد} \Over{جه} تمامى \Over{اب} \Over{اج} معلومين وبحكم الشكل الظلى نسبة ظليهما كنسبة جيبى \Over{زد} \Over{زه} فنسبة جيب \Over{زد} الى جيب \Over{زه} تكون معلومة وقدر \Over{ده} الذى هو قدر زاوية \Over{ا} معلومة فعلى ما تبين فى المقالة الثالثة تصير كل واحدة من قوسى \Over{زد} \Over{زه} معلومة فيكون فى مثلث \Over{زبد} ضلعا \Over{دز} \Over{دب} معلومين وزاوية \Over{د} قائمة فتصير زاوية \Over{ب} معلومة وضلع \Over{زب} معلوما وفى مثلث \Over{زجه} ضلعا \Over{زه} \Over{هج} معلومان وزاوية \Over{ه} قائمة فتصير زاوية \Over{ج} معلومة وضلع \Over{زج} معلوما ويبقى \Over{بج} معلوما}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{657}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{657}}}\hfil}\vskip 2pt}}
\Row{Second mood. Let the known quantities be two sides and an angle not between them, say sides \Pt{AB} and \Pt{BG} and angle \Pt{A} of triangle \Pt{ABG}. By the figure that suffices, the sine of either angle is to the sine of the other as the sine of the side subtending the first is to the sine of the side subtending the other. So angle \Pt{G} becomes known.}{الضرب الثانى وليكن المعلوم فيه ضلعين وزاوية ليست بينهما كضلعى \Over{اب} \Over{بج} وزاوية \Over{ا} من مثلث \Over{ابج} فبالشكل المغنى لكون نسبة جيب كل زاوية الى جيب اخرى كنسبة جيب وتر الاول الى جيب وتر الاخرى تصير زاوية \Over{ج} معلومة}
\Row{In the general method, draw arc \Pt{BD} perpendicular to side \Pt{AG}. In triangle \Pt{ABD}, side \Pt{AB} and angle \Pt{A} are known and angle \Pt{D} is right, so the remaining sides and angles become known, as in the fourth mood. In triangle \Pt{BDG}, sides \Pt{BD} and \Pt{BG} become known, and from them the remaining sides and angles become known, as in the first of the moods given above. So in triangle \Pt{ABG}, side \Pt{AG} and angles \Pt{B} and \Pt{G} become known by both methods.}{وعلى الوجه العام نرسم قوس \Over{بد} القائمة على ضلع \Over{اج} فيكون فى مثلث \Over{ابد} ضلع \Over{اب} وزاوية \Over{ا} معلومين وزاوية \Over{د} قائمة فتصير \PrAr{149}باقى اضلاعه وزواياه معلومة كما مر فى الضرب الرابع وفى مثلث \Over{بدج} يصير ضلعى \Over{بد} \Over{بج} معلومين ومنهما تصير باقى الاضلاع والزوايا معلومة كما مر فى الضرب الاول من الضروب المذكورة فيصير فى مثلث \Over{ابج} ضلع \Over{اج} وزاويتا \Over{ب} \Over{ج} بالوجهين معلومة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{659}}}\hfil \vtop{\kern0pt\hbox{\LatFig{660}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{660}}}\hfil \vtop{\kern0pt\hbox{\ArFig{659}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{661}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{661}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{659}}}\hfil \vtop{\kern0pt\hbox{\LatFig{660}}}\hfil \vtop{\kern0pt\hbox{\LatFig{661}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Another way is to extend \Pt{BA} and \Pt{BG} until the two quarters \Pt{BD} and \Pt{BE} are complete, and then complete the cutting figure \Pt{BEZA}. In triangle \Pt{ZAD}, angle \Pt{A} and side \Pt{AD}, the complement of \Pt{BA}, are known, and the remaining sides and angles are found as in the fifth mood. Since \Pt{AD} and \Pt{GE} are the declinations of \Pt{ZA} and \Pt{ZG} and the latitudes of \Pt{ZD} and \Pt{ZE}, arcs \Pt{ZG} and \Pt{ZE} become known by both rules. Then side \Pt{AG}, what remains of \Pt{ZG} after taking away the known amount \Pt{ZA}, and angle \Pt{B}, which has the measure of \Pt{DE}, become known. Angle \Pt{G} then becomes known in the same way as before.}{وبوجه آخر نخرج \Over{با} \Over{بج} الى ان يتم ربعى \Over{بد} \Over{به} ونتمم قطاع \Over{بهزا} فيكون فى مثلث \Over{زاد} زاوية \Over{ا} وضلع \Over{اد} الذى هو تمام \Over{با} معلومين وتصير باقى الاضلاع والزوايا معلومة لما مر فى الضرب الخامس ولكون \Over{اد} \Over{جه} ميلى \Over{زا} \Over{زج} وعرضى \Over{زد} \Over{زه} يصير قوسا \Over{زج} \Over{زه} بالقانونين معلومين فيصير ضلع \Over{اج} الباقى من \Over{زج} بقدر \Over{زا} المعلوم وزاوية \Over{ب} التى هى بقدر \Over{ده} معلومين ثم تصير زاوية \Over{ج} ايضا معلومة بمثل ما مر}
\Row{Or, if we like, we can use the known ratio of the sine of \Pt{AD} to the sine of \Pt{GE}, which is the ratio of the sine of \Pt{ZA} to the sine of \Pt{ZG}, and the known ratio of the shadow of \Pt{AD} to the shadow of \Pt{GE}, which is the ratio of the sine of \Pt{ZD} to the sine of \Pt{ZE}. From these ratios and the two known arcs \Pt{ZA} and \Pt{ZD}, find each of arcs \Pt{ZG} and \Pt{ZE}. That leaves side \Pt{AG} and arc \Pt{DE}, which has the measure of angle \Pt{B}, known.}{وان اردنا اخرجنا من نسبة جيب \Over{اد} الى جيب \Over{جه} المعلومة التى هى كنسبة جيب \Over{زا} الى جيب \Over{زج} ومن نسبة ظل \Over{اد} الى ظل \Over{جه} المعلومة التى هى كنسبة جيب \Over{زد} الى جيب \Over{زه} ومن قوس \Over{زا} \Over{زد} المعلومتين كل واحدة من قوس \Over{زج} \Over{زه} يبقى ضلع \Over{اج} قوس \Over{ده} التى بقدر زاوية \Over{ب} معلومين}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{663}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{663}}}\hfil}\vskip 2pt}}
\Row{\PrEn{150}Third mood. Let the known quantities be two angles and the side between them, say angles \Pt{B} and \Pt{G} and side \Pt{BG} of triangle \Pt{ABG}. Draw an arc of a great circle through one of the known angles perpendicular to the side subtending it, so that we have the same configuration as before. Let this be arc \Pt{BD}. In triangle \Pt{BDG}, side \Pt{BG} and angle \Pt{G} are known and angle \Pt{D} is right, so the remaining sides and angles become known, as in the fourth mood. In triangle \Pt{ABG}, angle \Pt{A} and sides \Pt{AB} and \Pt{AG} become known by both methods. The figure is the same as in the two preceding moods.}{\PrAr{150}الضرب الثالث وليكن المعلوم زاويتين وضلعا بينهما كزاويتى \Over{ب} \Over{ج} وضلع \Over{بج} من مثلث \Over{ابج} ونرسم قوسا من العظام تمر باحدى الزاويتين المعلومتين وتقوم على وترها ويكون على صورة الشكل المتقدم فلتكن قوس \Over{بد} ويكون فى مثلث \Over{بدج} ضلع \Over{بج} وزاوية \Over{ج} معلومتين وزاوية \Over{د} قائمة فتصير باقى الاضلاع والزوايا معلومة كما مر فى الضرب الرابع ففى مثلث \Over{ابج} تصير زاوية \Over{ا} وضلعا \Over{اب} \Over{اج} بالوجهين معلومة والشكل كما مر فى الضربين الذين قبل هذا الضرب}
\Row{Another way is to extend sides \Pt{GB} and \Pt{GA} to make the quarters \Pt{GD} and \Pt{GE}, and complete the cutting figure \Pt{EGZB}. In triangle \Pt{BZD}, angle \Pt{B} and side \Pt{BD} are known, so the remaining sides and angles become known. Since \Pt{DE} is known, being the measure of angle \Pt{G}, in triangle \Pt{ZEA} side \Pt{ZE} and angle \Pt{Z} become known, and the remaining sides and angles can be found. In triangle \Pt{ABG}, angle \Pt{A}, side \Pt{AB}, and side \Pt{AG} become known, as we have explained several times.}{وبوجه آخر نخرج ضلعى \Over{جب} \Over{جا} الى ان يتم ربعا \Over{جد} \Over{جه} ونتمم قطاع \Over{هجزب} ففى مثلث \Over{بزد} تكون زاوية \Over{ب} وضلع \Over{بد} معلومين وتصير باقى الاضلاع والزوايا معلومة ولكون \Over{ده} معلوما اعنى زاوية \Over{ج} يصير فى مثلث \Over{زها} ضلع \Over{زه} وزاوية \Over{ز} معلومين فتصير باقى الاضلاع والزوايا معلومة وفى مثلث \Over{ابج} تصير زاوية \Over{ا} وضلع \Over{اب} وضلع \Over{اج} معلومة كما مر البيان مرارا}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{666}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{666}}}\hfil}\vskip 2pt}}
\Row{Another way is to draw an arc through \Pt{A} perpendicular to \Pt{BG}. By the shadow figure, the shadow of the known angle \Pt{B} is to the shadow of the known angle \Pt{G} as the sine of arc \Pt{GD} is to the sine of arc \Pt{BD}. So that ratio is known, and arc \Pt{BG} is known. Each of arcs \Pt{BD} and \Pt{GD} thus becomes known, as we saw in book three. In triangle \Pt{ABD}, from sides \Pt{AD} and \Pt{BD}, and in triangle \Pt{ADG}, from side \Pt{DG} and angle \Pt{G}, the remaining sides and angles become known, and from them the remaining quantities sought.}{وبوجه آخر نرسم قوسا تمر بـ\Over{ا} وتقوم على \Over{بج} فبالظلى تكون نسبة ظل زاوية \Over{ب} الى ظل زاوية \Over{ج} المعلومين كنسبة جيب قوس \Over{جد} الى جيب قوس \Over{بد} فهى معلومة وقوس \Over{بج} معلومة فتصير كل واحدة من قوس \Over{بد} \Over{جد} معلوما لما مر فى المقالة الثالثة وتصير فى مثلث \Over{ابد} من معرفة ضلعى \Over{اد} \Over{بد} وفى مثلث \Over{ادج} من ضلع \Over{دج} وزاوية \Over{ج} باقى الاضلاع والزوايا ومنها باقى المطالب معلوما}
\Row{Fourth mood. Let the known quantities be two angles and a side not between them, say angles \Pt{A} and \Pt{B} and side \Pt{BG} in triangle \Pt{ABG}. By the figure that suffices, the sine of angle \Pt{A} is to the sine of angle \Pt{B} as the sine of side \Pt{BG} is to \Sl{}the sine of\Sr{} side \Pt{AG}, so side \Pt{AG} becomes known. In the general method, draw from \Pt{G} the arc \Pt{GD} perpendicular to \Pt{AB}. In triangle \Pt{GBD}, the remaining sides and angles become known from \Pt{BG} and angle \Pt{B}, as explained in the moods above, and in triangle \Pt{AGD} from angle \Pt{A} and side \Pt{DG}, as explained in the third mood. Thus we get the quantities sought, as before.}{الضرب الرابع وليكن المعلوم زاويتين وضلعا ليس بينهما كزاويتى \Over{ا} \Over{ب} وضلع \Over{بج} فى مثلث \Over{ابج} فيصير بحكم المغنى من كون نسبة جيب زاوية \Over{ا} \PrAr{151}الى جيب زاوية \Over{ب} كنسبة جيب ضلع \Over{بج} الى \Sr{}جيب\Sl{} ضلع \Over{اج} ضلع \Over{اج} معلوما وعلى الوجه العام نخرج من \Over{ج} قوس \Over{جد} القائمة على \Over{اب} فى مثلث \Over{جبد} من معرفة \Over{بج} وزاوية \Over{ب} كما بين فى الضروب المذكورة وفى مثلث \Over{اجد} من معرفة زاوية \Over{ا} وضلع \Over{دج} كما بين فى الضرب الثالث باقى الاضلاع والزوايا معلومة فتصير المطالب حاصلة كما مر}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{669}}}\hfil \vtop{\kern0pt\hbox{\LatFig{670}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{670}}}\hfil \vtop{\kern0pt\hbox{\ArFig{669}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{671}}}\hfil \vtop{\kern0pt\hbox{\LatFig{672}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{672}}}\hfil \vtop{\kern0pt\hbox{\ArFig{671}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{673}}}\hfil \vtop{\kern0pt\hbox{\LatFig{674}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{674}}}\hfil \vtop{\kern0pt\hbox{\ArFig{673}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{669}}}\hfil \vtop{\kern0pt\hbox{\LatFig{670}}}\hfil \vtop{\kern0pt\hbox{\LatFig{671}}}\hfil \vtop{\kern0pt\hbox{\LatFig{672}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{673}}}\hfil \vtop{\kern0pt\hbox{\LatFig{674}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Another way is to extend \Pt{GA} and \Pt{GB} until they make two quarters at \Pt{D} and \Pt{E}, and complete the cutting figure \Pt{EGZB}. Find side \Pt{AG} as before. Then find angle \Pt{G} and side \Pt{AB} as explained in the second of these moods. We will not draw things out by repeating it.}{وبوجه آخر نخرج \Over{جا} \Over{جب} الى ان يصيرا عند \Over{د} \Over{ه} ربعين ونتمم قطاع \Over{هجزب} ونتعرف ضلع \Over{اج} بمثل ما مر ثم زاوية \Over{ج} وضلع \Over{اب} كما بين فى الضرب الثانى من هذه الضروب فلا نطول الكلام باعادته}
\Row{In these cutting figures, if both sides that we extend to a quarter, or either one of them, are greater than a quarter, cut off a quarter from whichever side is greater than a quarter. Draw an arc through the two endpoints at which the quarters are reached, meeting the third side. This completes the cutting figure, in which we work out what we are looking for. We have not set out the different positions, since they are clear from what went before.}{وفى هذه القطاعات ان كان الضلعان اللذان نخرجهما الى الربع او احدهما اعظم من الربع نفصل مما هو اعظم من الربع ربعا ونرسم قوسا تمر بالطرفين الذين عندهما يتم \PrAr{152}الربع وتلاقى الضلع الثالث فيتم القطاع ونبين المطلوب فيه ونحن لم نورد اختلافات الوقوع لوضوحها مما مر}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{151}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{676}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{151}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{676}}}\hfil}\vskip 2pt}}
\Row{\PrEn{152}Fifth mood. Let all the sides be known and none of the angles, and let the triangle be \Pt{ABG}. Make \Pt{AB} and \Pt{AG} up to quarters at the two points \Pt{D} and \Pt{E}, extend \Pt{DE}, and complete the cutting figure. I say that since \Pt{AB} and \Pt{AG} are known, \Pt{BD} and \Pt{GE} are known. These are the declinations of arcs \Pt{ZB} and \Pt{ZG}, since angles \Pt{D} and \Pt{E} are right. So the ratio of their sines is the ratio of the sines of their arcs, \Pt{ZB} and \Pt{ZG}, and is known. And \Pt{BG} is known, so each of arcs \Pt{ZG} and \Pt{ZB} becomes known in the same way as in book three. Each of the two right triangles \Pt{ZBD} and \Pt{ZGE} now has two known sides. So arcs \Pt{ZD} and \Pt{ZE} become known, and so does \Pt{DE}, which is the measure of angle \Pt{A}. Do the same for the other two angles.}{\PrAr{152}الضرب الخامس وليكن المعلوم جميع الاضلاع دون الزوايا والمثلث \Over{ابج} فلنجعل \Over{اب} \Over{اج} عند نقطتى \Over{ده} ربعين ونخرج \Over{ده} ونتمم القطاع ونقول لما كان \Over{اب} \Over{اج} معلومين يكون \Over{بد} \Over{جه} معلومين وهما ميلا قوسى \Over{زب} \Over{زج} لكون زاويتى \Over{د} \Over{ه} قائمتين فتكون نسبة جيبيهما كنسبة جيبى قوسيهما وهما \Over{زب} \Over{زج} فهى معلوم و \Over{بج} معلوم فيكون بمثل ما مر فى المقالة الثالثة كل واحدة من قوسى \Over{زج} \Over{زب} معلومين ويصير فى مثلثى \Over{زبد} \Over{زجه} القائمى الزاوية ضلعان معلومين فيصير قوسا \Over{زد} \Over{زه} معلومين وتصير \Over{ده} اعنى زاوية \Over{ا} معلومة وكذلك فى الزاويتين الباقيتين}
\Row{If one of the two sides is a quarter, say \Pt{AG}, make \Pt{AB} up to a quarter as well and draw arc \Pt{DG}. Since \Pt{AB} is known and \Pt{AD} is a quarter, \Pt{BD} is known. In triangle \Pt{BDG}, sides \Pt{BD} and \Pt{BG} are known, and in triangle \Pt{ADG}, sides \Pt{DG} and \Pt{AG} become known. So the angles of triangle \Pt{ABG} become known.}{فان كان احد الضلعين ربعا وليكن \Over{اج} جعلنا \Over{اب} ايضا ربعا ونرسم قوس \Over{دج} فلكون \Over{اب} معلومة و \Over{اد} ربعا يكون \Over{بد} معلوما وفى مثلث \Over{بدج} ضلعا \Over{بد} \Over{بج} معلومين ويصير فى مثلث \Over{ادج} ضلعا \Over{دج} \Over{اج} معلومين وتصير زوايا مثلث \Over{ابج} معلومة}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{678}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{678}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{679}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{679}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{680}}}\hfil \vtop{\kern0pt\hbox{\LatFig{681}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{681}}}\hfil \vtop{\kern0pt\hbox{\ArFig{680}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{682}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{682}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{678}}}\hfil \vtop{\kern0pt\hbox{\LatFig{679}}}\hfil \vtop{\kern0pt\hbox{\LatFig{680}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{681}}}\hfil \vtop{\kern0pt\hbox{\LatFig{682}}}\hfil}\vskip 2pt}}{}
\fi
\Row{Sixth mood. Let all the angles be known but none of the sides, and let the triangle be \Pt{ABG}. Extend \Pt{AB} and \Pt{AG} until \Pt{AD} and \Pt{AE} are each a quarter, \Pt{BA} and \Pt{BG} until \Pt{BZ} and \Pt{BH} are each a quarter, and \Pt{GA} and \Pt{GB} until \Pt{GT} and \Pt{GK} are each a quarter. Draw the great-circle arcs \Pt{DE}, \Pt{ZH}, and \Pt{TK}, and let them meet at points \Pt{L}, \Pt{M}, and \Pt{N}, forming the great-circle triangle \Pt{LMN}.}{الضرب السادس وليكن المعلوم جميع الزوايا دون الاضلاع والمثلث \Over{ابج} ونخرج \Over{اب} \Over{اج} الى ان يصير \Over{اد} \Over{اه} ربعين و \Over{با} \Over{بج} الى ان يصير \Over{بز} \PrAr{153}\Over{بح} ربعين و \Over{جا} \Over{جب} الى ان يصير \Over{جط} \Over{جك} ربعين ونرسم قسى \Over{ده} \Over{زح} \Over{طك} من العظام وليتلاق عند نقط \Over{ل} \Over{م} \Over{ن} فيحدث مثلث \Over{لمن} من القسى العظام}
\Row{Since the three angles \Pt{A}, \Pt{B}, and \Pt{G} are known, the three arcs \Pt{DE}, \Pt{ZH}, and \Pt{TK} are known. Because angles \Pt{K} and \Pt{H} are right, \Pt{L} is a pole of arc \Pt{KH}. For the same reason, \Pt{M} is a pole of \Pt{TE} and \Pt{N} is a pole of \Pt{DZ}. So each of arcs \Pt{TL} and \Pt{KM} is the complement of arc \Pt{TK}, and \Pt{LM} is therefore known. The same goes for \Pt{LN} and \Pt{MN}. Thus all three sides of triangle \Pt{LMN} are known.}{فلكون زوايا \Over{ا} \Over{ب} \Over{ج} الثلث معلومة تكون قسى \Over{ده} \Over{زح} \Over{طك} الثلث معلومة ولكون زاويتى \Over{ك} \Over{ح} قائمتين يكون \Over{ل} قطبا لقوس \Over{كح} ولمثله يكون \Over{م} قطبا لـ\Over{طه} و \Over{ن} قطبا لـ\Over{دز} فتكون كل واحدة من قوسى \Over{طل} \Over{كم} تماما لقوس \Over{طك} فيكون \Over{لم} معلوما وكذلك القول فى \Over{لن} \Over{من} فاضلاع مثلث \Over{لمن} الثلثة معلومة}
\Row{By the fifth of these moods, its angles are then known, so arcs \Pt{KH}, \Pt{DZ}, and \Pt{ET} are known. Since each of arcs \Pt{KG} and \Pt{BH} is a quarter, the known complement of \Pt{KH} to the half circle is equal to \Pt{BG}. So \Pt{BG} is known, and likewise \Pt{AB} and \Pt{AG}. Thus the sides of triangle \Pt{ABG} are known.}{وتصير بحكم الضرب الخامس من هذه الضروب زواياه معلومة فتكون قسى \Over{كح} \Over{دز} \Over{هط} معلومة ولكون كل واحدة من قوسى \Over{كج} \Over{بح} ربعا يكون تمام \Over{كح} من نصف الدور المعلوم مساويا لـ\Over{بج} فـ\Over{بج} معلوم وكذلك \Over{اب} و \Over{اج} فاذن اضلاع مثلث \Over{ابج} معلومة}
\Row{If a side is a quarter or greater than a quarter, the figure looks like this.}{فان كان ضلع ربعا او اعظم من الربع كان الشكل هكذا}
\ifBoth
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{684}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{684}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{685}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{685}}}\hfil}\vskip 2pt}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{686}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{686}}}\hfil}\vskip 2pt}}
\else
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{684}}}\hfil \vtop{\kern0pt\hbox{\LatFig{685}}}\hfil}\vskip 2pt}}{}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{686}}}\hfil}\vskip 2pt}}{}
\fi
\Row{The proof is clear from what has gone before. Reason in the same way for all the other possible configurations.}{والبيان معلوم ممّا مرّ وقس على ذلك سآئر الاختلافات الممكنة}
\Row{If it is possible to find the unknowns from the known quantities in these two moods, I mean the fifth and sixth, by the rule of the shadow figure, I do not know how. If I happen to find out, I will add it to this treatise. I have not set out the procedures for the calculations in the last six moods, for fear of going on too long and because they seldom come up in most of the work of the craft. Anyone who understands what we have laid down so far will have no trouble extracting the calculations from the proofs.}{واستخراج المجهولات من المعلومات فى هذين الضربين اعنى الخامس والسادس بقانون الشكل الظلى ان كان ممكنا وانا لا اعرفه وان سنح لى معرفته الحقته بهذه الرسالة وما ذكرت مؤامرة الاعمال فى الضروب الستة الاخيرة مخافة من التطويل ولقلة \PrAr{154}وقوعها فى اكثر الصناعة ومن عرف ما مهدنا الى ههنا لم يتعذر عليه تجريد الاعمال من البراهين}
\Row{We have now seen how to find the measures of the sides and angles of the right, acute, and obtuse triangles formed by the intersection of great-circle arcs on the surface of the sphere. We have also shown that knowing those measures brings with it knowledge of the measures of the sides and angles of the seven triangles formed alongside each triangle on the surface of the sphere. So we can now see how to get from the known quantities to the unknown ones in all triangles formed by great-circle arcs on the surface of the sphere, without exception.}{ولما تبين لنا الطريق الى تعرف مقادير الاضلاع والزوايا من المثلثات القائمة الزاوية والحادة الزوايا والمنفرجة الزاوية الحادثة عن تقاطع القسى العظام فى سطح الكرة وقد بينا ان العلم بذلك يستلزم العلم بمقادير الاضلاع والزوايا من المثلثات السبعة التى تحدث مع كل مثلث فى سطح الكرة فقد تبين لنا كيفية التوصل من المعلومات الى المجهولات فى جميع المثلثات الحادثة من القسى العظام فى سطح الكرة على الاطلاق}
\Row{What has gone before also makes it clear how these rules reduce to the cutting figure. For whenever some of a triangle’s angles are taken into account, we have to picture a cutting figure some of whose pillars are quarters. The only difference is that in the cutting figure the ratios are treated as compound, whereas here they are treated as simple. That is why we have added this book to the first four.}{ولاح مما مر كيفية رجوع هذه القوانين الى الشكل القطاع فان الحاجة فى كل مثلث تعتبر بعض زواياه الى تخيل قطاع يكون بعض اركانه ارباعا ضرورة الا ان النسب تعتبر فى القطاع من حيث هى مؤلفة وههنا من حيث هى بسيطة وهذا هو الغرض من الحاقنا هذه المقالة بالاربع الاول}
\Row{Let us end here, praising God for His blessings and asking Him to bless the Seal of His prophets. God knows best what is right, and to Him we return and come home.}{ولنقطع الكلام ههنا حامدين لله على الآئه ومصلين على خاتم انبيآئه والله اعلم بالصواب واليه المرجع والمآب}
\HeadE{Finished.}{م}
\Row{The author, may God have mercy on him, finished writing this book on the twenty-first of Jumādā al-Ūlā in the year six hundred fifty-eight. Its owner, God’s servant who stands in need of Him, {\textquoteleft}Abd al-Kāfī ibn {\textquoteleft}Abd al-Majīd ibn {\textquoteleft}Ubayd Allāh, copied it on Thursday, the fifteenth of Jumādā al-Ākhira in the year six hundred seventy-seven, in Shīrwān, one of the villages of Zankībābādh, praising God Most High and asking Him to bless those upheld by divine power and holy souls, especially the noblest of His creatures, Muḥammad, and his family, the pure and the good.}{فرغ المصنف رحمة الله عليه من تأليف هذا الكتاب فى الحادى والعشرين من جمادى الاولى سنة ثمان وخمسين وستمائة وصاحبه من كتبه عبدالله الفقير اليه عبد الكافى بن عبد المجيد بن عبيد الله يوم الخميس الخامس عشر من جمادى الآخرة سنة سبع وسبعين وستمائة بقرية شيروان من قرى زنكيباباذ حامدا الله تعالى ومصليا على المؤيدين بالقوة الآلهية والانفس القدسية خصوصا على اشرف خلقه محمد وعلى آله الطاهرين الطيبين}
\Wide{\centerline{\LatFig{690}}}{\centerline{\ArFig{690}}}
\HeadC{0}{thabit}{From a book by Th\81\001bit ibn Qurra on the cutting figure and the compound ratio}{\PrEn{155}From a book by Thābit ibn Qurra on the cutting figure and the compound ratio}{}{\PrAr{155}من مقالة لثابت بن قرّة فى الشكل القطاع والنسبة المؤلفة}{}
\Row{If we are free to prove by any method what Ptolemy set out to prove about the cutting figure, we have worked out a proof that is more direct and more general than Ptolemy’s. It requires neither his proofs of the figure nor any of the four lemmas he set out for it. It covers all the cases in just one section for composition and one for separation.}{فان اطلق لنا ان نأتى ببرهان لما اراد بطلميوس ان يبرهنه من الشكل القطاع من حيث شآء فقد استخرجنا له برهانا اقرب واشمل من برهان بطلميوس لا يحوج الى براهينه له ولا الى شى من الاربع المقدمات التى قدمها من اجله ويعم جميع اقسامه فى باب واحد على جهة التركيب وباب على جهة التفصيل فقط}
\Row{First we set out this lemma. Let \Pt{ABGD} and \Pt{AEGW} be great circles of the sphere meeting at \Pt{A} and \Pt{G}. Mark off two arcs on circle \Pt{AEGW}, each shorter than a semicircle, namely \Pt{AE} and \Pt{AZ}. Draw two perpendiculars from points \Pt{E} and \Pt{Z} to the plane of circle \Pt{ABGD}.}{ونقدم لذلك اولا هذه المقدمة دآئرتا \Over{ابجد} \Over{اهجو} من العظام التى فى الكرة وقد تقاطعا على \Over{ا} \Over{ج} وفصل من دائرة \Over{اهجو} قوسان كل واحدة منهما اقل من نصف دائرة وهما \Over{اه} \Over{از} واخرج من نقطتى \Over{ه} \Over{ز} عمودان على سطح دائرة \Over{ابجد}}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{693}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{693}}}\hfil}\vskip 2pt}}
\Row{I say that the ratio of the sine of arc \Pt{AE} to the sine of arc \Pt{AZ} is the ratio of the perpendicular from \Pt{E} to the perpendicular from \Pt{Z}.}{فاقول ان نسبة جيب قوس \Over{اه} الى جيب قوس \Over{از} كنسبة العمود الخارج من \Over{ه} الى العمود الخارج من \Over{ز}}
\Row{Proof: The line the two planes have in common is a diameter of both circles. Draw perpendiculars from points \Pt{E} and \Pt{Z} to \Pt{AG}, namely \Pt{EH} and \Pt{ZT}. If these are also perpendicular to the plane of circle \Pt{ABGD}, we have what we wanted, since they are the sines of arcs \Pt{AE} and \Pt{AZ}.}{برهانه ان الفصل المشترك للدائرتين قطر لهما ونخرج من نقطتى \Over{ه} \Over{ز} عمودين على \Over{اج} وهما \Over{هح} \Over{زط} فان كانا عمودين ايضا على سطح دائرة \Over{ابجد} فقد تبين ما اردنا لانهما جيبا قوس \Over{اه} \Over{از}}
\Row{If they are not, draw perpendiculars from points \Pt{E} and \Pt{Z} to the plane of circle \Pt{ABGD}, namely \Pt{EK} and \Pt{ZL}. These are parallel, and \Pt{EH} and \Pt{ZT} are parallel too. So angles \Pt{HEK} and \Pt{TZL} are equal, and angles \Pt{EKH} and \Pt{ZLT} are right. The triangles \Pt{EHK} and \Pt{ZTL} are therefore similar. So the ratio of \Pt{EH} to \Pt{ZT}, that is, the ratio of the sine of \Pt{AE} to the sine of \Pt{AZ}, is the ratio of the perpendicular \Pt{EK} to the perpendicular \Pt{ZL}. The same proof works if one of the two arcs lies on the side toward \Pt{G} or toward \Pt{W}. That is what we wanted.}{وان لم يكونا كذلك اخرجنا من نقطتى \Over{ه} \Over{ز} عمودين على سطح دائرة \Over{ابجد} وهما \Over{هك} \Over{زل} فيكونان متوازيين و \Over{هح} \Over{زط} ايضا متوازيان فزاويتا \Over{حهك} \Over{طزل} متساويتان وزاويتا \Over{هكح} \Over{زلط} قائمتان فمثلثا \Over{هحك} \Over{زطل} متشابهان فنسبة \Over{هح} الى \Over{زط} اعنى نسبة جيب \Over{اه} الى جيب \Over{از} كنسبة عمود \Over{هك} \PrAr{156}الى عمود \Over{زل} وبمثله نبين ان كان احد القوسين من جهة \Over{ج} او الى جهة \Over{و} وذلك ما اردناه}
\Row{Now that we have proved this lemma, let arcs \Pt{AD} and \Pt{GE} cut one another at \Pt{W} between arcs \Pt{AB} and \Pt{BG}. I say that the ratio of the sine of \Pt{AB} to the sine of \Pt{BE} is compounded of the ratio of the sine of \Pt{AD} to \Sl{}the sine of\Sr{} \Pt{DW} and the ratio of the sine of \Pt{GW} to the sine of \Pt{GE}.}{واذ بينا هذه المقدمة فليتقاطع فيما بين قوسى \Over{اب} \Over{بج} قوسا \Over{اد} \Over{جه} على \Over{و} اقول فنسبة جيب \Over{اب} الى جيب \Over{به} مؤلفة من نسبة جيب \Over{اد} الى \Sr{}جيب\Sl{} \Over{دو} ومن نسبة جيب \Over{جو} الى جيب \Over{جه}}
\Row{Proof: From points \Pt{A}, \Pt{E}, and \Pt{W}, draw perpendiculars \Pt{AZ}, \Pt{EH}, and \Pt{WT} to the plane of circle \Pt{BG}. Take the perpendicular \Pt{WT} as the middle term between the perpendiculars \Pt{AZ} and \Pt{EH}. The ratio of \Pt{AZ} to \Pt{EH} is then compounded of the ratio of \Pt{AZ} to \Pt{WT} and the ratio of \Pt{WT} to \Pt{EH}.}{برهانه نخرج من نقط \Over{ا} \Over{ه} \Over{و} اعمدة \Over{از} \Over{هح} \Over{وط} على سطح دائرة \Over{بج} ونجعل عمود \Over{وط} وسطا فى النسبة بين عمودى \Over{از} \Over{هح} وتكون نسبة \Over{از} الى \Over{هح} مؤلفة من نسبة \Over{از} الى \Over{وط} ومن نسبة \Over{وط} الى \Over{هح}}
\Row{The perpendicular \Pt{AZ} is to the perpendicular \Pt{EH} as the sine of \Pt{BA} is to the sine of \Pt{BE}. The perpendicular \Pt{AZ} is to the perpendicular \Pt{WT} as the sine of \Pt{DA} is to the sine of \Pt{DW}. The perpendicular \Pt{WT} is to the perpendicular \Pt{EH} as the sine of \Pt{GW} is to the sine of \Pt{GE}. Thus the ratio of the sines is as we claimed.}{اما نسبة عمود \Over{از} الى عمود \Over{هح} فكنسبة جيب \Over{با} الى جيب \Over{به} واما نسبة عمود \Over{از} الى عمود \Over{وط} فكنسبة جيب \Over{دا} الى جيب \Over{دو} واما نسبة عمود \Over{وط} الى عمود \Over{هح} فكنسبة جيب \Over{جو} الى جيب \Over{جه} فاذن النسبة بين الجيوب كما ادعينا}
\RowC{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{696}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{696}}}\hfil}\vskip 2pt}}
\Row{For separation, the ratio of the sine of \Pt{AE} to the sine of \Pt{EB} is compounded of the ratio of the sine of \Pt{AW} to the sine of \Pt{WD} and the ratio of the sine of \Pt{DG} to the sine of \Pt{GB}.}{وعلى جهة التفصيل نسبة جيب \Over{اه} الى جيب \Over{هب} مؤلفة من نسبة جيب \Over{او} الى جيب \Over{ود} ومن نسبة جيب \Over{دج} الى جيب \Over{جب}}
\Row{The proof follows much the same route as before. Draw perpendiculars from points \Pt{A}, \Pt{B}, and \Pt{D} to the plane of circle \Pt{GE}, namely \Pt{AZ}, \Pt{BH}, and \Pt{DT}. Take the perpendicular \Pt{TD} as the middle term between the other two. Then the ratio of the perpendicular \Pt{AZ} to the perpendicular \Pt{BH}, that is, the ratio of the sine of \Pt{AE} to the sine of \Pt{EB}, is compounded of the ratio of the perpendicular \Pt{AZ} to the perpendicular \Pt{DT}, that is, the ratio of the sine of \Pt{AW} to the sine of \Pt{WD}, and the ratio of the perpendicular \Pt{DT} to the perpendicular \Pt{BH}, that is, the ratio of the sine of \Pt{GD} to the sine of \Pt{GB}. That is what we wanted. The same reasoning applies in all the other proofs of the figure. God knows best.}{والمسلك فى برهانه شبيه \PrAr{157}بما تقدم وذلك بانا نخرج من نقط \Over{ا} \Over{ب} \Over{د} اعمدة الى سطح دائرة \Over{جه} وهى اعمدة \Over{از} \Over{بح} \Over{دط} وجعلنا عمود \Over{طد} وسطا فى النسبة بين الآخرين فتكون نسبة عمود \Over{از} الى عمود \Over{بح} اعنى نسبة جيب \Over{اه} الى جيب \Over{هب} مؤلفة من نسبة عمود \Over{از} الى عمود \Over{دط} اعنى من نسبة جيب \Over{او} الى جيب \Over{ود} ومن نسبة عمود \Over{دط} الى عمود \Over{بح} اعنى من نسبة جيب \Over{جد} الى جيب \Over{جب} وذلك ما اردناه وعلى هذا القياس فى سآئر براهينه واللّه اعلم}
\Row{Copied from the author’s own handwriting, may God have mercy on him.}{نقل من خط المصنف رحمة اللّه عليه}
\RowC{\vbox{\vskip 2pt \ENpar{\PrEn{156}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\LatFig{698}}}\hfil}\vskip 2pt}}{\vbox{\vskip 2pt \ARpar{\PrAr{156}}\nobreak\vskip-\baselineskip \hbox to\hsize{\hfil \vtop{\kern0pt\hbox{\ArFig{698}}}\hfil}\vskip 2pt}}

%% file: backmatter.tex
\Ptitle{words}{Glossary}{EDITORIAL APPENDIX\quad /\quad 1}{Glossary}{ملحق ١}{ألفاظ الكتاب}\Twin\Row{The words of al-Ṭūsī with the English of this edition, in the order in which one meets them. The spelling is that of the print. The number at the end of the line is the page of the print where the word, or the first of several, first stands.}{ألفاظ الطوسي وما يقابلها في الترجمة الإنكليزية، على رسم المطبوع. والرقم في طرف السطر صفحة المطبوع التي ورد فيها اللفظ، أو أول الألفاظ المذكورة، أول مرة.}\EndTwin
\WideSub{The book}{الكتاب وأجزاؤه}
\GRow{الشكل القطاع}{al-shakl al-qaṭṭā{\textquoteleft}}{the cutting figure}{Four straight lines, or four arcs of great circles, of which every two cut each other. Today: the complete quadrilateral.}{\ToPage{2}{2}{2}}
\GRow{القطاع السطحى؛ القطاع الكرى}{al-qaṭṭā{\textquoteleft} al-saṭḥī; al-qaṭṭā{\textquoteleft} al-kurī}{the plane cutting figure; the spherical cutting figure}{}{\ToPage{2}{2}{2}}
\GRow{مقالة؛ فصل؛ شكل}{maqāla; faṣl; shakl}{book; chapter; proposition}{With a number, \emph{shakl} is a proposition; otherwise it is a figure.}{\ToPage{2}{2}{2}}
\GRow{قاعدة؛ تذكرة؛ مقدمة؛ خاتمة}{qā{\textquoteleft}ida; tadhkira; muqaddima; khātima}{foundation; reminder; lemma; conclusion}{}{\ToPage{3}{3}{3}}
\GRow{صورة؛ نوع}{ṣūra; naw{\textquoteleft}}{form; kind}{\emph{Ṣūra} is also the drawing.}{\ToPage{18}{18}{18}}
\GRow{دعوى؛ اصل؛ فرع؛ لواحق}{da{\textquoteleft}wā; aṣl; far{\textquoteleft}; lawāḥiq}{claim; root; branch; what follows from it}{We would call a branch a corollary.}{\ToPage{2}{2}{2}}
\GRow{ضرب}{ḍarb}{mood}{As in logic, where every figure of the syllogism has its moods. With numbers it is multiplication.}{\ToPage{29}{28}{29}}
\GRow{برهانه؛ اقول؛ وذلك ما اردناه}{burhānuh; aqūl; wa-dhālika mā aradnāh}{proof; I say that; and that is what we wanted}{}{\ToPage{4}{3}{4}}
\GRow{هذا خلف}{hādhā khalf}{which is absurd}{}{\ToPage{69}{68}{69}}
\GRow{مؤامرة}{mu{\textquoteright}āmara}{procedure}{The steps of a calculation, without the proof.}{\ToPage{58}{58}{58}}
\GRow{قانون}{qānūn}{rule}{}{\ToPage{51}{50}{51}}
\GRow{اهل هذا العلم؛ اهل الصناعة؛ القدماء؛ المتأخرون}{ahl hādhā l-{\textquoteleft}ilm; ahl al-ṣinā{\textquoteleft}a; al-qudamā{\textquoteright}; al-muta{\textquoteright}akhkhirūn}{the people of this science; the people of the craft; the ancients; the moderns}{}{\ToPage{18}{18}{18}}
\GRow{المنجمون}{al-munajjimūn}{the astronomers}{}{\ToPage{51}{50}{51}}
\WideSub{Ratios}{النسب}
\GRow{نسبة \Over{ا} الى \Over{ب} كنسبة \Over{ج} الى \Over{د}}{nisbat A ilā B ka-nisbat G ilā D}{the ratio of \Pt{A} to \Pt{B} is the ratio of \Pt{G} to \Pt{D}}{}{}
\GRow{النسبة المؤلفة؛ النسبة البسيطة}{al-nisba al-mu{\textquoteright}allafa; al-nisba al-basīṭa}{the compound ratio; a simple ratio}{The size of the compound ratio is the product of the sizes of the others.}{\ToPage{2}{2}{2}}
\GRow{تجزية}{tajziya}{splitting}{The opposite of compounding: one ratio is divided by another.}{\ToPage{3}{3}{3}}
\GRow{مقدم؛ تالى}{muqaddam; tālī}{antecedent; consequent}{}{\ToPage{8}{8}{8}}
\GRow{حد}{ḥadd}{term; end}{The term of a ratio, the end of a line or an arc.}{\ToPage{4}{3}{4}}
\GRow{مقدار النسبة}{miqdār al-nisba}{the size of the ratio}{The number that gives it.}{\ToPage{4}{3}{4}}
\GRow{الواحد}{al-wāḥid}{the unit; one}{}{\ToPage{3}{3}{3}}
\GRow{لوح؛ حيز}{lawḥ; ḥayyiz}{tablet; side}{The six magnitudes of a compound ratio stand on a tablet, three on each side. Three multiplied together are as much as the other three.}{\ToPage{9}{8}{9}}
\GRow{مسطح؛ مجسم}{musaṭṭaḥ; mujassam}{rectangle; solid}{The product of two magnitudes, and of three.}{\ToPage{8}{8}{8}}
\GRow{مثناة، مثلثة، مربعة بالتكرير}{muthannāt, muthallatha, murabba{\textquoteleft}a bi-l-takrīr}{taken twice, three times, four times}{}{\ToPage{4}{3}{4}}
\GRow{بالمساواة المنتظمة؛ بالمساواة المضطربة}{bi-l-musāwāt al-muntaẓima; bi-l-musāwāt al-muḍṭariba}{by equality in order; by disturbed equality}{Euclid, \emph{Elements} V.22 and V.23.}{\ToPage{4}{3}{4}}
\GRow{بالخلاف؛ بالابدال؛ عكس؛ قلب}{bi-l-khilāf; bi-l-ibdāl; {\textquoteleft}aks; qalb}{inversely; alternately; converse; conversion}{}{\ToPage{4}{3}{4}}
\GRow{بالتكافى}{bi-l-takāfī}{reciprocally}{}{\ToPage{13}{12}{13}}
\GRow{تركيب؛ تفصيل}{tarkīb; tafṣīl}{composition; separation}{The two claims that Ptolemy proves. In the first, one term of the compound ratio lies upon the other; in the second they lie side by side.}{\ToPage{32}{32}{32}}
\GRow{لوازم؛ متلازمة}{lawāzim; mutalāzima}{what it brings with it; that go together}{}{\ToPage{3}{3}{3}}
\GRow{مرتبة؛ مشوشة؛ منعكسة}{murattaba; mushawwasha; mun{\textquoteleft}akisa}{in order; jumbled; reversed}{Of the ratios in a claim.}{\ToPage{29}{28}{29}}
\WideSub{The figure}{الشكل}
\GRow{خط}{khaṭṭ}{line}{Also where we would say segment.}{}
\GRow{ركن}{rukn}{pillar}{Each of the four lines of the figure.}{\ToPage{28}{28}{28}}
\GRow{الركن المعطل؛ المثلث المعطل}{al-rukn al-mu{\textquoteleft}aṭṭal; al-muthallath al-mu{\textquoteleft}aṭṭal}{the idle pillar; the idle triangle}{The pillar and the triangle whose lines take no part in the compound ratio.}{\ToPage{29}{28}{29}}
\GRow{مشاركة؛ مباينة}{mushāraka; mubāyana}{partnership; having nothing to do with each other}{Two of the twelve lines are partners when they lie on one pillar, enclose an angle of a triangle, or lie between the same two pillars. Only partners stand together in a ratio.}{\ToPage{28}{28}{28}}
\GRow{متسامت}{mutasāmit}{in one straight line}{}{\ToPage{28}{28}{28}}
\GRow{الزاوية المشتركة؛ زاوية المقدم؛ زاوية التالى}{al-zāwiya al-mushtaraka; zāwiyat al-muqaddam; zāwiyat al-tālī}{the shared angle; the angle of the antecedent; the angle of the consequent}{}{\ToPage{31}{30}{31}}
\GRow{الموازى؛ المتمم}{al-muwāzī; al-mutammim}{the parallel; the completing line}{What he draws for the proofs of Book Two. With the completing line one ratio is made into two.}{\ToPage{21}{21}{21}}
\GRow{الفصل المشترك}{al-faṣl al-mushtarak}{the line they have in common}{Of two planes.}{\ToPage{66}{66}{66}}
\GRow{موقع العمود}{mawqi{\textquoteleft} al-{\textquoteleft}amūd}{the foot of the perpendicular}{}{\ToPage{54}{54}{54}}
\GRow{جهة}{jiha}{side, direction}{}{\ToPage{22}{22}{22}}
\GRow{على استقامة}{{\textquoteleft}alā istiqāma}{straight on}{}{\ToPage{30}{30}{30}}
\WideSub{Arcs, sines, and shadows}{القسي والجيوب والأظلال}
\GRow{قوس؛ وتر}{qaws; watar}{arc; chord}{}{\ToPage{2}{2}{2}}
\GRow{وتر الزاوية؛ وتر القائمة}{watar al-zāwiya; watar al-qā{\textquoteright}ima}{the side that subtends the angle; the side that subtends the right angle}{The second is the hypotenuse.}{\ToPage{32}{32}{32}}
\GRow{جيب}{jayb}{sine}{Half the chord of twice the arc: a line, not a number.}{\ToPage{48}{48}{48}}
\GRow{الجيب الاعظم؛ الجيب كله}{al-jayb al-a{\textquoteleft}ẓam; al-jayb kulluh}{the greatest sine; the whole sine}{The sine of a quarter circle, that is, the radius.}{\ToPage{109}{109}{109}}
\GRow{جيب التمام}{jayb al-tamām}{the sine of the complement}{Today the cosine.}{\ToPage{55}{54}{55}}
\GRow{تمام؛ تمام من نصف الدور}{tamām; tamām min niṣf al-dawr}{complement; complement to the half circle}{}{\ToPage{49}{49}{49}}
\GRow{ظل}{ẓill}{shadow}{Today the tangent.}{\ToPage{126}{126}{126}}
\GRow{قطر الظل}{quṭr al-ẓill}{the hypotenuse of the shadow}{Today the secant.}{\ToPage{126}{126}{126}}
\GRow{الظل الاول، المعكوس؛ الظل الثانى، المستوى}{al-ẓill al-awwal, al-ma{\textquoteleft}kūs; al-ẓill al-thānī, al-mustawī}{the first, reversed shadow; the second, level shadow}{Today tangent and cotangent.}{\ToPage{126}{126}{126}}
\GRow{اصابع؛ اقدام}{aṣābi{\textquoteleft}; aqdām}{fingers; feet}{Parts in which the astronomers measure the second shadow.}{\ToPage{127}{126}{127}}
\GRow{الشكل المغنى}{al-shakl al-mughnī}{the figure that suffices}{The sine theorem. With it one no longer needs the cutting figure.}{\ToPage{107}{106}{107}}
\GRow{الشكل الظلى}{al-shakl al-ẓillī}{the shadow figure}{The rule of tangents.}{\ToPage{107}{106}{107}}
\GRow{نقوّسه فى جدول الجيب}{nuqawwisuh fī jadwal al-jayb}{look up its arc in the table of sines}{}{\ToPage{58}{58}{58}}
\GRow{المحفوظ}{al-maḥfūẓ}{the number kept}{It is set aside for a later step.}{\ToPage{58}{58}{58}}
\GRow{ميل؛ ميل ثانى؛ عرض}{mayl; mayl thānī; {\textquoteleft}arḍ}{declination; second declination; latitude}{}{\ToPage{111}{111}{111}}
\GRow{الدور؛ ثمن الدور}{al-dawr; thumn al-dawr}{the full circle; an eighth of the circle}{}{\ToPage{49}{49}{49}}
\GRow{جزء؛ دقيقة}{juz{\textquoteright}; daqīqa}{part; minute}{The circle has 360 parts, the diameter 120.}{\ToPage{51}{50}{51}}
\WideSub{The sphere}{الكرة}
\GRow{الدوائر العظام؛ القسى العظام}{al-dawā{\textquoteright}ir al-{\textquoteleft}iẓām; al-qisī al-{\textquoteleft}iẓām}{great circles; arcs of great circles}{}{\ToPage{2}{2}{2}}
\GRow{قطب؛ منطقة؛ مدار}{quṭb; minṭaqa; madār}{pole; belt; parallel circle}{The belt of a pole is the great circle halfway between it and the opposite pole.}{\ToPage{89}{89}{89}}
\GRow{ربع}{rub{\textquoteleft}}{quarter}{Of a great circle.}{\ToPage{55}{54}{55}}
\GRow{سطح الكرة؛ بسيط الكرة}{saṭḥ al-kura; basīṭ al-kura}{the surface of the sphere}{}{\ToPage{63}{63}{63}}
\GRow{ببعد ضلع المربع}{bi-bu{\textquoteleft}d ḍil{\textquoteleft} al-murabba{\textquoteleft}}{at the distance of the side of the square}{The side of the square in a great circle is the chord of a quarter.}{\ToPage{90}{89}{90}}
\GRow{حادة؛ قائمة؛ منفرجة}{ḥādda; qā{\textquoteright}ima; munfarija}{acute; right; obtuse}{}{\ToPage{89}{89}{89}}
\GRow{نصف قطر الكرة}{niṣf quṭr al-kura}{the radius of the sphere}{}{\ToPage{66}{66}{66}}
\WideSub{Books he names}{الكتب المذكورة}
\GRow{كتاب الاصول}{Kitāb al-uṣūl}{\emph{Elements}}{Euclid}{\ToPage{3}{3}{3}}
\GRow{كتاب الاكر}{Kitāb al-ukar}{\emph{Spherics}}{Theodosius}{\ToPage{68}{68}{68}}
\GRow{كتاب مانالاوس فى الكرات}{Kitāb Mānālāwus fī l-kurāt}{Menelaus’s book on spheres}{}{\ToPage{88}{86}{88}}
\GRow{المجسطى}{al-Majisṭī}{\emph{Almagest}}{Ptolemy}{\ToPage{46}{46}{46}}
\GRow{المجسطى الشاهى}{al-Majisṭī al-shāhī}{\emph{Royal Almagest}}{Abū Naṣr ibn {\textquoteleft}Irāq}{\ToPage{125}{125}{125}}
\GRow{مقاليد علم هيئات ما يحدث فى بسيط الكرة}{Maqālīd {\textquoteleft}ilm hay{\textquoteright}āt mā yaḥduth fī basīṭ al-kura}{\emph{Keys to the Science of the Shapes That Arise on the Surface of the Sphere}}{al-Bīrūnī}{\ToPage{108}{108}{108}}
\WideSub{What the old books say about some of these words}{ما قاله القدماء في بعض هذه الألفاظ}\Twin
\Row{The translator had these sentences in Arabic beside the text: from the books that al-Ṭūsī knew, from the dictionaries, and from his own book. The English is ours.}{كانت هذه الأقوال بالعربية بين يدي المترجم مع النص، وهي من الكتب التي عرفها الطوسي ومن المعاجم ومن كتابه نفسه. ونقلها إلى الإنكليزية لنا.}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}the cutting figure\normalfont\itshape\enspace al-qaṭṭā{\textquoteleft}}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}القَطّاع}\nobreak}
\Row{The cutting figure, with an \emph{a} after the \emph{q} and a doubled \emph{ṭ}, is a piece of a circle whose tip lies either at its center or on its circumference. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 230}}{»الشكل القطاع بفتح القاف وتشديد الطاء: قطعة من دائرة رأسها إما على مركزها وإما على محيطها« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ٢٣٠}}
\Row{Take any four straight lines such that every pair intersects and no more than two intersect at any one point. The figure they make is the plane cutting figure. \Src{al-Ṭūsī, p. 18}}{»كل اربعة خطوط مستقيمة يتقاطع كل اثنين منهما ولا يتقاطع اكثر من اثنين على نقطة واحدة فالشكل الحادث منها هو القطاع السطحى« \SrcA{الطوسي، ص ١٨}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}My success comes from God alone\normalfont\itshape\enspace wa-mā tawfīqī illā bi-llāh}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}وما توفيقى الا بالله}\nobreak}
\Row{My success comes from God alone. In Him I put my trust, and to Him I turn. \Src{Qur{\textquoteright}ān 11:88}}{﴿وما توفيقي إلا بالله عليه توكلت وإليه أنيب﴾ \SrcA{القرآن ١١:٨٨}}
\Row{To put one’s trust in another is to show that one cannot do it alone, and to rely on somebody else. \Src{al-Jawharī, \emph{al-Ṣiḥāḥ}, about 1000, vol. 5, p. 1845}}{»والتوكل: إظهار العجز والاعتماد على غيرك« \SrcA{الجوهري، الصحاح ٥، ١٨٤٥}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}who brings into being\normalfont\itshape\enspace mubdi{\textquoteleft}}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}مبدع}\nobreak}
\Row{\emph{Ibdā{\textquoteleft}} is to make a work without a model and without following anybody ... Said of God Most High, it is to bring a thing into being without tool, matter, time, or place. \Src{al-Rāghib al-Iṣfahānī, \emph{al-Mufradāt}, 11th century, vol. 1, p. 110}}{»الإبداع: إنشاء صنعة بلا احتذاء واقتداء ... وإذا استعمل في الله تعالى فهو إيجاد الشيء بغير آلة ولا مادة ولا زمان ولا مكان« \SrcA{الراغب الأصفهاني، المفردات ١، ١١٠}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}That is the ordaining of the Almighty, the All-Knowing\normalfont\itshape\enspace dhālika taqdīr al-{\textquoteleft}azīz al-{\textquoteleft}alīm}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}ذلك تقدير العزيز العليم}\nobreak}
\Row{And the sun runs to its resting place. That is the ordaining of the Almighty, the All-Knowing. \Src{Qur{\textquoteright}ān 36:38}}{﴿والشمس تجري لمستقر لها ذلك تقدير العزيز العليم﴾ \SrcA{القرآن ٣٦:٣٨}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}pillar\normalfont\itshape\enspace rukn}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}ركن}\nobreak}
\Row{A \emph{rukn} is a strong side of a mountain or a house ... The \emph{arkān} of a camel are the strength in its limbs; some say, its legs. \Src{al-Khalīl, \emph{Kitāb al-{\textquoteleft}Ayn}, 8th century, vol. 5, p. 354}}{»والركن: ناحية قوية من جبل أو دار، والجمع: أركان ... وأركان الجمل: قواه في أعضائه، ويقال: قوائمه« \SrcA{الخليل، العين ٥، ٣٥٤}}
\Row{This figure is made up of four lines, no two parallel or in one straight line ... We call them the pillars of the figure. \Src{al-Ṭūsī, p. 28}}{»هذا الشكل مؤلف من اربعة خطوط غير متوازية ولا متسامتة ... ونحن سميناها باركان الشكل« \SrcA{الطوسي، ص ٢٨}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}idle\normalfont\itshape\enspace mu{\textquoteleft}aṭṭal}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}معطل}\nobreak}
\Row{\emph{Ta{\textquoteleft}ṭīl} is to stand empty, like a deserted house. A well is \emph{mu{\textquoteleft}aṭṭala} when nobody comes to it for water and nobody draws from it. Whatever is left to go to waste is \emph{mu{\textquoteleft}aṭṭal}. \Src{al-Khalīl, \emph{Kitāb al-{\textquoteleft}Ayn}, 8th century, vol. 2, p. 9}}{»والتعطيل: الفراغ، ودار معطلة. وبئر معطلة، أي: لا تورد ولا يستقى منها. وكل شيء ترك ضائعا فهو معطل« \SrcA{الخليل، العين ٢، ٩}}
\Row{Six of the twelve lines are its terms, and the other six are left idle. \Src{al-Ṭūsī, p. 29}}{»كانت ستة من الخطوط الاثنى عشر حدودها وبقيت الستة الباقية معطلة« \SrcA{الطوسي، ص ٢٩}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}mood, figure, root, branch\normalfont\itshape\enspace ḍarb, shakl, aṣl, far{\textquoteleft}}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}ضرب، شكل، أصل، فرع}\nobreak}
\Row{This order is called the first of the figures of the syllogism. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 171}}{»سمي هذا الترتيب: الشكل الأول من أشكال القياس« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ١٧١}}
\Row{How like the figures of logic these claims are! The first figure is like the root, and the rest are like its branches. \Src{al-Ṭūsī, p. 87}}{»وما اشبه هذه الدعاوى باشكال المنطق فان الشكل الاول كالاصل وما عداه كالفروع له« \SrcA{الطوسي، ص ٨٧}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}jumbled\normalfont\itshape\enspace mushawwash}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}مشوش}\nobreak}
\Row{\emph{Washwasha} is talk that is all mixed up, and so is \emph{tashwīsh}. \Src{al-Khalīl, \emph{Kitāb al-{\textquoteleft}Ayn}, 8th century, vol. 6, p. 299}}{»والوشوشة: كلام في اختلاط، وكذلك التشويش« \SrcA{الخليل، العين ٦، ٢٩٩}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}the figure that suffices\normalfont\itshape\enspace al-mughnī}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المغنى}\nobreak}
\Row{Chapter three: On what suffices in place of the cutting figure. \Src{Abū Naṣr ibn {\textquoteleft}Irāq, \emph{Royal Almagest}, in al-Ṭūsī, p. 125}}{»الباب الثالث فيما يغنى عن الشكل القطاع« \SrcA{أبو نصر بن عراق، المجسطي الشاهي، عند الطوسي، ص ١٢٥}}
\Row{It takes the place of the cutting figure in finding all the unknown arcs and dispenses with its different claims. \Src{al-Ṭūsī, p. 107}}{»يقوم فى معرفة جميع القسى المجهولة مقام الشكل القطاع ويغنى عن اختلاف دعاويها« \SrcA{الطوسي، ص ١٠٧}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}sine\normalfont\itshape\enspace jayb}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}الجيب}\nobreak}
\Row{The level sine is half the chord of twice the arc whose sine it is. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 228}}{»الجيب المستوى هو نصف وتر ضعف القوس التي هو جيبها« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ٢٢٨}}
\Row{Since the Indians use nothing but half chords, they gave the half the name of the whole, to make it easier to say. \Src{al-Bīrūnī, \emph{al-Qānūn al-Mas{\textquoteleft}ūdī}, 1030, p. 271}}{»الهند اذا لم يستعملوا غير انصاف الاوتار اوقعوا اسم الكل على النصف تخفيفا فى اللفظ« \SrcA{البيروني، القانون المسعودي، ص ٢٧١}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}chord\normalfont\itshape\enspace watar}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}الوتر}\nobreak}
\Row{\emph{Watar}, with a vowel on the \emph{t}, is the string of a bow. \Src{al-Jawharī, \emph{al-Ṣiḥāḥ}, about 1000, vol. 2, p. 842}}{»والوتر بالتحريك: واحد أوتار القوس« \SrcA{الجوهري، الصحاح ٢، ٨٤٢}}
\Row{Every side of a straight-sided triangle inscribed in a circle is the chord of an arc ... That is why they call the side the chord of that angle. \Src{al-Ṭūsī, p. 51}}{»كل ضلع من مثلث مستقيم الاضلاع تحيط به دائرة يكون وتر القوس ... ولذلك يعبرون عن ذلك الضلع بانها وتر تلك الزاوية« \SrcA{الطوسي، ص ٥١}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}shadow\normalfont\itshape\enspace ẓill}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}الظل}\nobreak}
\Row{It is called the first shadow because it begins as soon as the sun or a star rises, and also the reversed or upturned shadow because it lies the wrong way round, with its tip at the bottom. \Src{al-Tahānawī, \emph{Kashshāf iṣṭilāḥāt al-funūn}, 18th century, vol. 2, p. 1149}}{»ويسمى بالظل الأول لابتدائه في أول طلوع النير وبالظل المعكوس والمنكوس أيضا لكونه معكوسا في الوضع رأسه إلى تحت« \SrcA{التهانوي، الكشاف ٢، ١١٤٩}}
\Row{The hypotenuse of the shadow is for them the line of the ray from the tip of the gnomon to the tip of the shadow. \Src{al-Tahānawī, \emph{Kashshāf iṣṭilāḥāt al-funūn}, 18th century, vol. 2, p. 1332}}{»وقطر الظل عندهم هو الخط الشعاعي الواقع بين رأس المقياس ورأس الظل« \SrcA{التهانوي، الكشاف ٢، ١٣٣٢}}
\Row{I will say what I mean here by the shadow of an arc. At one end of the arc, draw a perpendicular to the diameter through that end. The shadow is the part of this perpendicular cut off by the two diameters through the ends of the arc. \Src{al-Ṭūsī, p. 126}}{»المراد ههنا من ظل القوس هو ما يفصله قطران يمران بطرفى تلك القوس من العمود الخارج من احد طرفيها على القطر المار بذلك الطرف« \SrcA{الطوسي، ص ١٢٦}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}complement\normalfont\itshape\enspace tamām}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}تمام}\nobreak}
\Row{Let us call what an arc lacks to a quarter circle its complement, and what it lacks to a half circle its supplement. \Src{al-Bīrūnī, \emph{al-Qānūn al-Mas{\textquoteleft}ūdī}, 1030, p. 326}}{»فلنسم قصور القوس عن ربع الدور تماما لها وقصورها عن نصف الدور تتمة لها« \SrcA{البيروني، القانون المسعودي، ص ٣٢٦}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}pole\normalfont\itshape\enspace quṭb}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}قطب}\nobreak}
\Row{The \emph{quṭb} is the pin of the hand mill ... The \emph{quṭb} is also a star between the Kid and the two Calves, around which the sky turns. \Src{al-Jawharī, \emph{al-Ṣiḥāḥ}, about 1000, vol. 1, p. 204}}{»قطب الرحى ... والقطب: كوكب بين الجدي والفرقدين يدور عليه الفلك« \SrcA{الجوهري، الصحاح ١، ٢٠٤}}
\Row{What we call the pole of a circle is the point from which all lines to the circumference of that circle are equal. \Src{Ibn al-Haytham, \emph{On the Configuration of the World}, 11th century}}{»والذي نسميه قطب الدائرة هي النقطة التي تكون كل الخطوط الخارجة منها إلى محيط تلك الدائرة متساوية« \SrcA{ابن الهيثم، مقالة في هيئة العالم}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}belt\normalfont\itshape\enspace minṭaqa}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}منطقة}\nobreak}
\Row{The belt of the signs is the girdle of the zodiac, the middle of the signs. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 243}}{»منطقة البروج هي نطاق البروج ووسط البروج« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ٢٤٣}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}compound ratio\normalfont\itshape\enspace al-nisba al-mu{\textquoteright}allafa}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}النسبة المؤلفة}\nobreak}
\Row{For the geometers, to compound ratios is to multiply the size of one ratio by the size of another, so that the compound ratio comes out. \Src{al-Tahānawī, \emph{Kashshāf iṣṭilāḥāt al-funūn}, 18th century, vol. 1, p. 376}}{»وتأليف النسبة عند المهندسين عبارة عن ضرب قدر نسبة في قدر نسبة أخرى لتحصل النسبة المؤلفة« \SrcA{التهانوي، الكشاف ١، ٣٧٦}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}taken twice\normalfont\itshape\enspace muthannāt bi-l-takrīr}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}مثناة بالتكرير}\nobreak}
\Row{The ratio taken twice is what comes out when it is multiplied by itself, like half of a half. \Src{al-Tahānawī, \emph{Kashshāf iṣṭilāḥāt al-funūn}, 18th century, vol. 2, p. 1688}}{»والنسبة المثناة هي الحاصلة بضربها في نفسها كنصف النصف« \SrcA{التهانوي، الكشاف ٢، ١٦٨٨}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}procedure\normalfont\itshape\enspace mu{\textquoteright}āmara}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}مؤامرة}\nobreak}
\Row{The \emph{mu{\textquoteright}āmara} is a paper in which the orders of a whole pay period are gathered, and at its end the ruler signs to approve them. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 83}}{»والمؤامرة: عمل تجمع فيه الأوامر الخارجة في مدة أيام الطمع ويوقع السلطان في آخره بإجازة ذلك« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ٨٣}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}which is absurd\normalfont\itshape\enspace hādhā khalf}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}هذا خلف}\nobreak}
\Row{\emph{Khalf} is bad talk. One says “this is \emph{khalf}” of a saying that is no good. And there is the proverb: He kept silent about a thousand things, and then he talked nonsense. \Src{Ibn Manẓūr, \emph{Lisān al-{\textquoteleft}Arab}, about 1300, vol. 9, p. 85}}{»والخلف الرديء من القول؛ يقال: هذا خلف من القول أي رديء. ويقال في مثل: سكت ألفا ونطق خلفا« \SrcA{ابن منظور، لسان العرب ٩، ٨٥}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}perpendicular\normalfont\itshape\enspace {\textquoteleft}amūd}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}عمود}\nobreak}
\Row{The perpendicular is the line that, standing on another line, encloses a right angle with it. \Src{al-Khwārizmī the scribe, \emph{Keys to the Sciences}, 10th century, p. 227}}{»العمود: الخط الذي إذا قام على خط آخر أحاط معه بزاوية قائمة« \SrcA{الخوارزمي الكاتب، مفاتيح العلوم، ص ٢٢٧}}
\Row{The \emph{{\textquoteleft}amūd} of a tent is of wood and stands upright in the middle. \Src{al-Khalīl, \emph{Kitāb al-{\textquoteleft}Ayn}, 8th century, vol. 2, p. 56}}{»وعمود الخباء من خشب قائم في الوسط« \SrcA{الخليل، العين ٢، ٥٦}}
\HeadGap{5}{5}\RowC{\ENhead{\bfseries\color{Ink}proof\normalfont\itshape\enspace burhān}\nobreak}{\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}برهان}\nobreak}
\Row{\emph{Burhān} is to make an argument clear and plain. \Src{al-Khalīl, \emph{Kitāb al-{\textquoteleft}Ayn}, 8th century, vol. 4, p. 49}}{»البرهان: بيان الحجة وإيضاحها« \SrcA{الخليل، العين ٤، ٤٩}}
\EndTwin
\Ptitle{corrections}{Corrections}{EDITORIAL APPENDIX\quad /\quad 2}{Corrections}{ملحق ٢}{التصويبات}\Twin\Row{The print of 1891 has very many misprints. Of those that change a word or a letter, 406 are corrected in the Arabic text. Every one of these places was looked up in the scan, and it counts as a mistake only where the sentence, the figure, or the calculation shows it. \ifBoth The list below gives them all: in color the page of the print, small the line, then what the print has, and after the arrow what stands here.\else The list is in the edition in both languages.\fi{} Four spellings that come back again and again are corrected everywhere and stand only here: \AR{الزاويا} (23 times) and \AR{زاويا} (9) for \AR{الزوايا} and \AR{زوايا}, \AR{الاؤلى} (4) and \AR{للاؤلى} (2) for \AR{الاولى} and \AR{للاولى}.}{في طبعة سنة ١٨٩١ أخطاء مطبعية كثيرة جدا. صُحّح منها في النص العربي ٤٠٦ موضعا مما يغيّر كلمة أو حرفا. وقد رُوجع كل موضع منها في صورة المطبوع، ولم يُعدّ خطأ إلا ما دلّت العبارة أو الشكل أو الحساب على أنه خطأ. وهذه قائمتها كلها: الرقم الملوّن صفحة المطبوع، والرقم الصغير سطره، ثم ما في المطبوع، وبعد السهم ما أُثبت هنا. وأربع كلمات تكرّر الخطأ فيها فصُحّحت حيث وقعت، ولم تُذكر إلا هنا: الزاويا )٢٣ مرة( وزاويا )٩(، والصواب الزوايا وزوايا، والاؤلى )٤( وللاؤلى )٢(، والصواب الاولى وللاولى.}\EndTwin
\ifBoth
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المقالة الأولى}\ARlist{\ArTint{Ochre}{\ToPage{2}{2}{\textcolor{Ochre}{\AN{2}}}}~\ArLine{8}فساً لنى\ArrowL{}فسألنى\ArSep{}
\ArLine{13}يشتمل\ArrowL{}تشتمل\ArSep{}
\ArTint{Ochre}{\ToPage{3}{3}{\textcolor{Ochre}{\AN{3}}}}~\ArLine{4}لا تتم\ArrowL{}لا يتم\ArSep{}
\ArLine{4}بعص\ArrowL{}بعض\ArSep{}
\ArLine{7}فمّا يتعلق\ArrowL{}فممّا يتعلق\ArSep{}
\ArLine{11}لا وقليدس\ArrowL{}لأوقليدس\ArSep{}
\ArTint{Ochre}{\ToPage{4}{3}{\textcolor{Ochre}{\AN{4}}}}~\ArLine{8}نلك\ArrowL{}تلك\ArSep{}
\ArLine{13}فبالمساوات المنتظمة\ArrowL{}فبالمساواة المنتظمة\ArSep{}
\ArTint{Ochre}{\ToPage{5}{3}{\textcolor{Ochre}{\AN{5}}}}~\ArLine{3}ق\Over{ح}\ArrowL{}فـ\Over{ح}\ArSep{}
\ArLine{13}فنسبته\ArrowL{}فنسبة\ArSep{}
\ArLine{15}كنسة\ArrowL{}كنسبة\ArSep{}
\ArLine{15}فقدار\ArrowL{}فمقدار\ArSep{}
\ArLine{20}لحكم\ArrowL{}الحكم\ArSep{}
\ArLine{21}فنسبته\ArrowL{}فنسبة\ArSep{}
\ArTint{Ochre}{\ToPage{7}{3}{\textcolor{Ochre}{\AN{7}}}}~\ArLine{2}القا\ArrowL{}القآء\ArSep{}
\ArLine{5}يكون مؤلفة\ArrowL{}تكون مؤلفة\ArSep{}
\ArLine{5}كانت نسبهٔ مؤلفة\ArrowL{}كانت نسبة مؤلفة\ArSep{}
\ArLine{6}كانت يخالفها\ArrowL{}كانت تخالفها\ArSep{}
\ArLine{7}وليكن نسبهٔ\ArrowL{}وليكن نسبة\ArSep{}
\ArLine{19}على هذا لترتيب\ArrowL{}على هذا الترتيب\ArSep{}
\ArLine{20}على هذا لترتيب\ArrowL{}على هذا الترتيب\ArSep{}
\ArTint{Ochre}{\ToPage{8}{8}{\textcolor{Ochre}{\AN{8}}}}~\ArLine{1}نسبة \Over{ل} \Over{ز}\ArrowL{}نسبة \Over{ل} \Over{ب}\ArSep{}
\ArLine{3}نسبة \Over{ل} \Over{ز}\ArrowL{}نسبة \Over{ل} \Over{ب}\ArSep{}
\ArLine{3}نسبة \Over{ا} \Over{ز}\ArrowL{}نسبة \Over{ا} \Over{ب}\ArSep{}
\ArLine{10}خلا فيهما\ArrowL{}خلافيهما\ArSep{}
\ArLine{11}اقول فنسبة \Over{ا} \Over{ب}\ArrowL{}اقول فنسبة \Over{ب} \Over{ا}\ArSep{}
\ArLine{12}كنسبة \Over{ح} \Over{د}\ArrowL{}كنسبة \Over{ج} \Over{د}\ArSep{}
\ArLine{18}تآلى\ArrowL{}تالى\ArSep{}
\ArLine{21}و \Over{ط} مسطح \Over{د} فى \Over{ل}\ArrowL{}و \Over{ط} مسطح \Over{د} فى \Over{ز}\ArSep{}
\ArLine{23}ومن نسبة \Over{ط} \Over{ك}\ArrowL{}ومن نسبة \Over{ك} \Over{ط}\ArSep{}
\ArTint{Ochre}{\ToPage{9}{8}{\textcolor{Ochre}{\AN{9}}}}~\ArLine{2}كما كانت مؤلفة من نسبتى \Over{ج} \Over{ز} \Over{ه} \Over{د}\ArrowL{}كما كانت مؤلفة من نسبتى \Over{ج} \Over{د} \Over{ه} \Over{ز}\ArSep{}
\ArLine{18}ونسبه\ArrowL{}ونسبها\ArSep{}
\ArLine{26}القادير\ArrowL{}المقادير\ArSep{}
\ArTint{Ochre}{\ToPage{10}{10}{\textcolor{Ochre}{\AN{10}}}}~\ArLine{5}مقدار اها\ArrowL{}مقداراهما\ArSep{}
\ArLine{10}الجذر الاخر\ArrowL{}الحد الاخر\ArSep{}
\ArLine{18}وان قسمتا \Over{ج}\ArrowL{}وان قسمت \Over{ج}\ArSep{}
\ArTint{Ochre}{\ToPage{11}{11}{\textcolor{Ochre}{\AN{11}}}}~\ArLine{7}من مقادير \Over{ب} \Over{ه} \Over{ز}\ArrowL{}من مقادير \Over{ب} \Over{ه} \Over{و}\ArSep{}
\ArLine{21}الضربان القسمتان\ArrowL{}الضربان والقسمتان\ArSep{}
\ArTint{Ochre}{\ToPage{12}{12}{\textcolor{Ochre}{\AN{12}}}}~\ArLine{8}يضرب هذ،\ArrowL{}يضرب هذا،\ArSep{}
\ArLine{19}مقدما هما\ArrowL{}مقدماهما\ArSep{}
\ArLine{20}تاليا هما\ArrowL{}تالياهما\ArSep{}
\ArLine{21}كل واحد مقادير\ArrowL{}كل واحد من مقادير\ArSep{}
\ArTint{Ochre}{\ToPage{13}{12}{\textcolor{Ochre}{\AN{13}}}}~\ArLine{5}تسبة\ArrowL{}نسبة\ArSep{}
\ArLine{7}الصفين المذكورتين\ArrowL{}الصفين المذكورين\ArSep{}
\ArLine{9}نسبة مقادير التى\ArrowL{}نسب المقادير التى\ArSep{}
\ArTint{Ochre}{\ToPage{14}{14}{\textcolor{Ochre}{\AN{14}}}}~\ArLine{23}النسبة المتلازمة\ArrowL{}النسب المتلازمة\ArSep{}
\ArTint{Ochre}{\ToPage{15}{15}{\textcolor{Ochre}{\AN{15}}}}~\ArLine{2}اذا تساوى مقدران من\ArrowL{}اذا تساوى مقداران من\ArSep{}
\ArLine{5}من لحيز الثانى\ArrowL{}من الحيز الثانى\ArSep{}
\ArLine{7}الحيز لاول\ArrowL{}الحيز الاول\ArSep{}
\ArTint{Ochre}{\ToPage{16}{16}{\textcolor{Ochre}{\AN{16}}}}~\ArLine{18}مساويا لث\ArrowL{}مساويا لـ\Over{ب}\ArSep{}
\ArLine{18}ونسبة \Over{ز} الى \Over{د} وكانت نسبة\ArrowL{}ونسبة \Over{ز} الى \Over{د} \Sr{}كنسبة \Over{ب} الى \Over{د}\Sl{} وكانت نسبة\ArSep{}
\ArLine{19}كسبة\ArrowL{}كنسبة\ArSep{}
\ArLine{21}\Over{ح}، \Over{د}، \Over{ز}\ArrowL{}\Over{ح}، \Sr{}\Over{ج}\Sl{} \Over{د}، \Over{ز}\ArSep{}
\ArTint{Ochre}{\ToPage{17}{16}{\textcolor{Ochre}{\AN{17}}}}~\ArLine{20}نسبتى \Over{ج} \Over{د} ....\ArrowL{}نسبتى \Over{ج} \Over{د} \Sr{}\Over{ه} \Over{و}\Sl{}}
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المقالة الثانية}\ARlist{\ArTint{Ochre}{\ToPage{18}{18}{\textcolor{Ochre}{\AN{18}}}}~\ArLine{2}اجد عشر\ArrowL{}احد عشر\ArSep{}
\ArLine{6}قيدّ نا\ArrowL{}قيّدنا\ArSep{}
\ArLine{12}نقتطى\ArrowL{}نقطتى\ArSep{}
\ArTint{Ochre}{\ToPage{19}{19}{\textcolor{Ochre}{\AN{19}}}}~\ArLine{3}الى ما يلى \Over{ا} او تقع خارجة\ArrowL{}الى ما يلى \Over{ا} \Sr{}او تقع بينهما\Sl{} او تقع خارجة\ArSep{}
\ArLine{13}الصورت\ArrowL{}الصورة\ArSep{}
\ArLine{20}ففى النوع الثانى من الصورة الثانية\ArrowL{}وفى النوع الثانى من الصورة الثالثة\ArSep{}
\ArTint{Ochre}{\ToPage{20}{19}{\textcolor{Ochre}{\AN{20}}}}~\ArLine{21}ضورة\ArrowL{}صورة\ArSep{}
\ArLine{23}فقالو\ArrowL{}فقالوا\ArSep{}
\ArTint{Ochre}{\ToPage{21}{21}{\textcolor{Ochre}{\AN{21}}}}~\ArLine{5}مثلى\ArrowL{}مثلثى\ArSep{}
\ArLine{7}وحسن\ArrowL{}ومن\ArSep{}
\ArTint{Ochre}{\ToPage{22}{22}{\textcolor{Ochre}{\AN{22}}}}~\ArLine{6}اربع نسبا منها\ArrowL{}اربع تسامتها\ArSep{}
\ArLine{12}واما خط \Over{كل} فعلى نقطة \Over{ح}\ArrowL{}واما خط \Over{كل} فعلى نقطة \Over{ج}\ArSep{}
\ArTint{Ochre}{\ToPage{23}{22}{\textcolor{Ochre}{\AN{23}}}}~\ArLine{2}نفطة\ArrowL{}نقطة\ArSep{}
\ArLine{2}من خط \Over{كن}\ArrowL{}من خط \Over{كل}\ArSep{}
\ArLine{3}وقوع \Over{د} فى قسم \Over{جب}\ArrowL{}وقوع \Over{د} فى قسم \Over{حب}\ArSep{}
\ArTint{Ochre}{\ToPage{24}{24}{\textcolor{Ochre}{\AN{24}}}}~\ArLine{4}فى قسم \Over{مج} لا محالة وان وقعت\ArrowL{}فى قسم \Over{مج} لا محالة \Sr{}وان وقعت فى قسم \Over{جا} وقعت نقطة \Over{ز} فى قسم \Over{بج} لا محالة\Sl{} وان وقعت\ArSep{}
\ArTint{Ochre}{\ToPage{28}{28}{\textcolor{Ochre}{\AN{28}}}}~\ArLine{4}ووسطيه\ArrowL{}ووسطييهما\ArSep{}
\ArTint{Ochre}{\ToPage{29}{28}{\textcolor{Ochre}{\AN{29}}}}~\ArLine{16}بين حد النسبة المؤلفة\ArrowL{}بين حدى النسبة المؤلفة\ArSep{}
\ArTint{Ochre}{\ToPage{30}{30}{\textcolor{Ochre}{\AN{30}}}}~\ArLine{19}اللنسب\ArrowL{}النسب\ArSep{}
\ArLine{21}زاوية المثلث من زوايا المعطل\ArrowL{}زاوية من زوايا المثلث المعطل\ArSep{}
\ArLine{21}على نقطه مسامتا\ArrowL{}على نقطة مسامتا\ArSep{}
\ArLine{24}الحطوط\ArrowL{}الخطوط\ArSep{}
\ArTint{Ochre}{\ToPage{31}{30}{\textcolor{Ochre}{\AN{31}}}}~\ArLine{16}وعليها نقطة \Over{ز} \Over{د} \Over{ج}\ArrowL{}وعليها نقط \Over{ز} \Over{د} \Over{ج}\ArSep{}
\ArLine{18}الذى منه حدها\ArrowL{}الذى منه حداها\ArSep{}
\ArLine{20}يبتدئان من نقطتى \Over{دج}\ArrowL{}يبتدئان من \Sr{}نقطة \Over{ب} وهى الزاوية الاولى وينتهيان الى نقطتى \Over{د} \Over{ز} من الركن المعطل و \Over{دا} \Over{جا} تاليا المؤلفة والثانية يبتدئان من\Sl{} نقطتى \Over{دج}\ArSep{}
\ArLine{23}وينهى الى الركن\ArrowL{}وينتهى الى الركن\ArSep{}
\ArTint{Ochre}{\ToPage{32}{32}{\textcolor{Ochre}{\AN{32}}}}~\ArLine{23}بنيهما\ArrowL{}بينهما\ArSep{}
\ArTint{Ochre}{\ToPage{33}{32}{\textcolor{Ochre}{\AN{33}}}}~\ArLine{19}وبين مقدمى المؤلفة وتالى المؤلفة والاؤلى\ArrowL{}وبين مقدمى المؤلفة \Sr{}والثانية\Sl{} وتالى المؤلفة والاولى\ArSep{}
\ArLine{20}المشاركة من حدى النسبة الاولى\ArrowL{}المشاركة بين حدى النسبة الاولى\ArSep{}
\ArTint{Ochre}{\ToPage{34}{32}{\textcolor{Ochre}{\AN{34}}}}~\ArLine{5}ركنى \Over{به}\ArrowL{}ركن \Over{به}\ArSep{}
\ArLine{5}من نسبة \Over{دا} \Over{ده}\ArrowL{}من نسبة \Over{دا} \Over{زه}\ArSep{}
\ArLine{13}هذا لمعنى\ArrowL{}هذا المعنى\ArSep{}
\ArLine{13}لكون ركن المعطل\ArrowL{}لكون الركن المعطل\ArSep{}
\ArLine{13}لا يعيّنه\ArrowL{}لا بعينه\ArSep{}
\ArTint{Ochre}{\ToPage{35}{32}{\textcolor{Ochre}{\AN{35}}}}~\ArLine{10}منحصرة قى اثنى عشرة صورة\ArrowL{}منحصرة فى اثنى عشرة صورة\ArSep{}
\ArTint{Ochre}{\ToPage{37}{37}{\textcolor{Ochre}{\AN{37}}}}~\ArLine{8}المثلث، المثلت\ArrowL{}المثلث، المثلث\ArSep{}
\ArLine{9}كان مثلت \Over{بدز}\ArrowL{}كان مثلث \Over{بدز}\ArSep{}
\ArTint{Ochre}{\ToPage{38}{38}{\textcolor{Ochre}{\AN{38}}}}~\ArLine{3}بهذا لاعتبار\ArrowL{}بهذا الاعتبار\ArSep{}
\ArLine{4}بهذا لاعتبار\ArrowL{}بهذا الاعتبار\ArSep{}
\ArLine{5}متأخرا بينهما\ArrowL{}متأخرا عنهما\ArSep{}
\ArLine{12}وبينه بين تاليها\ArrowL{}وبينه وبين تاليها\ArSep{}
\ArTint{Ochre}{\ToPage{39}{39}{\textcolor{Ochre}{\AN{39}}}}~\ArLine{7}هى الثانيه\ArrowL{}هى الثانية\ArSep{}
\ArLine{15}مختلفة من\ArrowL{}مؤلفة من\ArSep{}
\ArTint{Ochre}{\ToPage{40}{39}{\textcolor{Ochre}{\AN{40}}}}~\ArLine{1}فلتشابه مثلثى \Over{ابح} \Over{ادج}\ArrowL{}فلتشابه مثلثى \Sr{}\Over{هبح} \Over{هزج} ونسبة المتمم الى التالى كالنسبة المؤلفة اما فى الشكل الاول فلتشابه مثلثى \Over{بدح} \Over{ادج} واما فى الشكل الثانى فلتشابه مثلثى\Sl{} \Over{ابح} \Over{ادج}\ArSep{}
\ArLine{9}نسبتين متساويتين للاولى\ArrowL{}نسبتين مساويتين للاولى\ArSep{}
\ArLine{16}كالنسبة الاولى الثانية\ArrowL{}كالنسبة الثانية\ArSep{}
\ArLine{22}بين حدى الثانى صار\ArrowL{}بين حدى الثانية صار\ArSep{}
\ArLine{23}\Over{زه} التالى \Over{اج} تالى الاولى\ArrowL{}\Over{زه} التالى \Sr{}\Over{بد} مقدم المؤلفة \Over{بز} مقدم الاولى\Sl{} \Over{اج} تالى الاولى\ArSep{}
\ArLine{24}ونسبة \Over{اج} الى \Over{دا} كنسبة \Over{جه} الى \Over{دح} لتشابه مثلثى \Over{بدز} \Over{بحه} ونسبة\ArrowL{}ونسبة\ArSep{}
\ArTint{Ochre}{\ToPage{41}{39}{\textcolor{Ochre}{\AN{41}}}}~\ArLine{1}متساويان الثانية وحدها\ArrowL{}مساويان للثانية وحدها\ArSep{}
\ArLine{6}كما كان فى الأولى الثانية\ArrowL{}كما كان فى الأولى\ArSep{}
\ArLine{8}لاحقا بحدى الاولى الثانية\ArrowL{}لاحقا بحدى الثانية\ArSep{}
\ArLine{21}الاولى والثانية من هذه الثلث\ArrowL{}الاولى والثالثة من هذه الثلث\ArSep{}
\ArTint{Ochre}{\ToPage{42}{42}{\textcolor{Ochre}{\AN{42}}}}~\ArLine{4}جلعنا\ArrowL{}جعلنا\ArSep{}
\ArLine{5}مساويتين للاخير والاولى\ArrowL{}مساويتين للاخيرة والاولى\ArSep{}
\ArLine{8}هاتين النستين وتبين\ArrowL{}هاتين النسبتين وثنتين\ArSep{}
\ArLine{14}نسبة \Over{به} الى \Over{هج}\ArrowL{}نسبة \Over{به} الى \Over{دج}\ArSep{}
\ArLine{15}جلعنا\ArrowL{}جعلنا\ArSep{}
\ArLine{15}\Over{اد} \Over{هز}\ArrowL{}\Over{هز} \Over{اد}\ArSep{}
\ArTint{Ochre}{\ToPage{44}{44}{\textcolor{Ochre}{\AN{44}}}}~\ArLine{10}ونسبتها\ArrowL{}ونسبها\ArSep{}
\ArLine{12}جد ولا يثبت فيه\ArrowL{}جدولا يثبت فيه\ArSep{}
\ArLine{19}جمع بسيطتها\ArrowL{}مع بسيطتيها\ArSep{}
\ArTint{Ochre}{\ToPage{46}{46}{\textcolor{Ochre}{\AN{46}}}}~\ArLine{5}\Over{دب} الى \Over{اب}\ArrowL{}\Over{دا} الى \Over{اب}}
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المقالة الثالثة}\ARlist{\ArTint{Ochre}{\ToPage{48}{48}{\textcolor{Ochre}{\AN{48}}}}~\ArLine{2}بالقظاع\ArrowL{}بالقطاع\ArSep{}
\ArLine{11}انهما عمودا القوس\ArrowL{}انهما جيبا القوسين\ArSep{}
\ArLine{18}وبين الوتر\ArrowL{}وبين القطر\ArSep{}
\ArTint{Ochre}{\ToPage{49}{49}{\textcolor{Ochre}{\AN{49}}}}~\ArLine{16}نصف الوتر\ArrowL{}نصف الدور\ArSep{}
\ArTint{Ochre}{\ToPage{50}{50}{\textcolor{Ochre}{\AN{50}}}}~\ArLine{2}من دآئرة \Over{ابج} \Over{بج} اشتركتا\ArrowL{}من دآئرة \Over{ابج} اشتركتا\ArSep{}
\ArLine{4}الى جيب ..........\ArrowL{}الى جيب \Sr{}قوس \Over{اج}\Sl{}\ArSep{}
\ArTint{Ochre}{\ToPage{51}{50}{\textcolor{Ochre}{\AN{51}}}}~\ArLine{2}او كان\ArrowL{}اذا كان\ArSep{}
\ArLine{15}نقسمة\ArrowL{}لقسمة\ArSep{}
\ArTint{Ochre}{\ToPage{52}{52}{\textcolor{Ochre}{\AN{52}}}}~\ArLine{20}كنسبة وتر الزاوية التى يوترها الضلع الاخر\ArrowL{}كنسبة \Sr{}وتر الزاوية التى يوترها الضلع المعلوم الى\Sl{} وتر الزاوية التى يوترها الضلع الاخر\ArSep{}
\ArTint{Ochre}{\ToPage{53}{53}{\textcolor{Ochre}{\AN{53}}}}~\ArLine{9}الزواية الاخرى\ArrowL{}الزاوية الاخرى\ArSep{}
\ArLine{19}المثلت\ArrowL{}المثلث\ArSep{}
\ArTint{Ochre}{\ToPage{54}{54}{\textcolor{Ochre}{\AN{54}}}}~\ArLine{2}لاخذ\ArrowL{}لناخذ\ArSep{}
\ArLine{2}فضل مربع \Over{اب} عليه\ArrowL{}فضل مربع \Over{اب} على مربعه\ArSep{}
\ArLine{8}كنسبة زاوية \Over{اجب} الى زاوية \Over{ابج}\ArrowL{}كنسبة \Sr{}جيب\Sl{} زاوية \Over{اجب} الى \Sr{}جيب\Sl{} زاوية \Over{ابج}\ArSep{}
\ArTint{Ochre}{\ToPage{55}{54}{\textcolor{Ochre}{\AN{55}}}}~\ArLine{1}زاوية \Over{ا} لان جيب تمام\ArrowL{}زاوية \Over{ا} \Sr{}و\Sl{}لان جيب تمام\ArSep{}
\ArLine{1}تمام \Over{ا} من قائمة فخط \Over{طا}\ArrowL{}تمام \Over{ا} من قائمة \Sr{}هو خط \Over{طا}\Sl{} فخط \Over{طا}\ArSep{}
\ArLine{20}الا على ان المعلوم\ArrowL{}اما ان كان المعلوم\ArSep{}
\ArTint{Ochre}{\ToPage{58}{58}{\textcolor{Ochre}{\AN{58}}}}~\ArLine{10}ممابقى\ArrowL{}فما بقى\ArSep{}
\ArLine{14}قوس \Over{اح}\ArrowL{}قوس \Over{اج}\ArSep{}
\ArLine{16}النجوميه\ArrowL{}النجومية\ArSep{}
\ArLine{19}القوس الكبرى قوس \Over{بج}\ArrowL{}القوس الكبرى قوس \Over{بد}\ArSep{}
\ArLine{23}جيب التفاضل بين القوسين\ArrowL{}جيب \Sr{}نصف\Sl{} التفاضل بين القوسين\ArSep{}
\ArTint{Ochre}{\ToPage{59}{58}{\textcolor{Ochre}{\AN{59}}}}~\ArLine{4}ستين نصف الخط\ArrowL{}ستين نصف القطر\ArSep{}
\ArLine{6}قوس \Over{بهز}\ArrowL{}زاوية \Over{بزه}\ArSep{}
\ArLine{19}او وتر فضل احديهما على الاخرى\ArrowL{}او وتر \Sr{}ضعف\Sl{} فضل احديهما على الاخرى\ArSep{}
\ArLine{23}التقديران\ArrowL{}التقديرات\ArSep{}
\ArTint{Ochre}{\ToPage{61}{61}{\textcolor{Ochre}{\AN{61}}}}~\ArLine{2})قطر خط \Over{اج}( تالى\ArrowL{})قدر خط \Over{اج}( تالى\ArSep{}
\ArLine{3})قطر خط \Over{جز}(\ArrowL{})قدر خط \Over{جب}(\ArSep{}
\ArLine{3})خط \Over{اج} على \Over{اب} \Over{ح} ستون(\ArrowL{})خط \Over{اج} على ان \Over{بج} ستون(\ArSep{}
\ArLine{4}مجموع القوسين )نصف قوس \Over{اجز}(\ArrowL{}مجموع القوسين )نصف قوس \Over{اجب}(\ArSep{}
\ArLine{6}مجموع )قوس \Over{اجز} القوسين(\ArrowL{}مجموع القوسين )\Sr{}نصف\Sl{} قوس \Over{اجب}(\ArSep{}
\ArLine{7}بين حاصل الثانى على جيب\ArrowL{}بين حاصل التالى وجيب\ArSep{}
\ArLine{9}ومربع جيب )خط \Over{اب}(\ArrowL{}ومربع جيب )خط \Over{دب}(\ArSep{}
\ArLine{10})خط \Over{با} على ا \Over{بج} ستون(\ArrowL{})خط \Over{با} على ان \Over{بج} ستون(\ArSep{}
\ArLine{11})\Over{اب} على \Over{از} نصف القطر(\ArrowL{})\Over{اب} على انه نصف القطر(\ArSep{}
\ArLine{12}ان كان الفضل الحاصل التالى\ArrowL{}ان كان الفضل لحاصل التالى\ArSep{}
\ArLine{13}كان )نصف قوس \Over{باج}( تلك القوس هى\ArrowL{}كان )نصف قوس \Over{بج}( تلك القوس هى\ArSep{}
\ArLine{17}مجموع القوسين )قوس \Over{اجب}( ربعا\ArrowL{}مجموع القوسين )\Sr{}نصف\Sl{} قوس \Over{اجب}( ربعا\ArSep{}
\ArLine{18})قطر \Over{جب}(\ArrowL{})قدر \Over{جب}(\ArSep{}
\ArLine{19})قطر \Over{اج}(\ArrowL{})قدر \Over{اج}(\ArSep{}
\ArLine{20})قطر \Over{اب}(\ArrowL{})قدر \Over{اب}(\ArSep{}
\ArLine{23}نضرب تالى قطر خط \Over{اج} النسبة\ArrowL{}نضرب تالى )قدر خط \Over{اج}( النسبة\ArSep{}
\ArLine{23}فى ستين بعد )القطر وهو \Over{بج}(\ArrowL{}فى ستين )نصف القطر وهو \Over{بج}(\ArSep{}
\ArLine{24}على المقدم )قطر \Over{جب}(\ArrowL{}على المقدم )قدر \Over{جب}(\ArSep{}
\ArLine{25})\Over{اج} على \Over{ازبج} ستون(\ArrowL{})\Over{اج} على ان \Over{بج} ستون(\ArSep{}
\ArTint{Ochre}{\ToPage{62}{61}{\textcolor{Ochre}{\AN{62}}}}~\ArLine{1})نصف قوس \Over{اب}( القوس اكثر\ArrowL{})نصف قوس \Over{اب}( القوسين اكثر\ArSep{}
\ArLine{3}وان التفاضل )نصف\ArrowL{}وان \Sr{}كان\Sl{} التفاضل )نصف\ArSep{}
\ArLine{8}جيب زاية \Over{ا}\ArrowL{}جيب زاوية \Over{ا}\ArSep{}
\ArLine{8})نصف قوس \Over{بد}( المعلومة\ArrowL{})نصف قوس \Over{بج}( المطلوبة\ArSep{}
\ArLine{15}مربعى )قطر \Over{جز}(\ArrowL{}مربعى )قدر \Over{جب}(\ArSep{}
\ArLine{15})وقطر \Over{اج}( التالى\ArrowL{})وقدر \Over{اج}( التالى\ArSep{}
\ArLine{15})قطر \Over{اب}( الجذر\ArrowL{})قدر \Over{اب}( الجذر\ArSep{}
\ArLine{25}تبيين جيب يكون\ArrowL{}تتبين حيث يكون}
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المقالة الرابعة}\ARlist{\ArTint{Ochre}{\ToPage{63}{63}{\textcolor{Ochre}{\AN{63}}}}~\ArLine{4}ماهيه\ArrowL{}ماهية\ArSep{}
\ArLine{7}نسب قسى\ArrowL{}بست قسى\ArSep{}
\ArTint{Ochre}{\ToPage{64}{64}{\textcolor{Ochre}{\AN{64}}}}~\ArLine{7}مثلث \Over{لنك}\ArrowL{}مثلث \Over{زنك}\ArSep{}
\ArLine{10}مربع \Over{ابدم}\ArrowL{}مربع \Over{ابمد}\ArSep{}
\ArTint{Ochre}{\ToPage{65}{65}{\textcolor{Ochre}{\AN{65}}}}~\ArLine{2}\Over{جحط} مطلقا ومع\ArrowL{}\Over{جحط} قطاعا ومع\ArSep{}
\ArLine{7}ركن \Over{حجز} من القطاع الثانى\ArrowL{}ركن \Over{حجب} من القطاع الثانى\ArSep{}
\ArLine{10}يبقى ركن \Over{مده}\ArrowL{}يبقى ركن \Over{منز}\ArSep{}
\ArTint{Ochre}{\ToPage{66}{66}{\textcolor{Ochre}{\AN{66}}}}~\ArLine{11}المذكوة\ArrowL{}المذكورة\ArSep{}
\ArLine{21}من نسبة جيب قوس \Over{هج} الى قوس \Over{جا}\ArrowL{}من نسبة جيب قوس \Over{هج} الى \Sr{}جيب\Sl{} قوس \Over{جا}\ArSep{}
\ArTint{Ochre}{\ToPage{67}{66}{\textcolor{Ochre}{\AN{67}}}}~\ArLine{11}على نقط ل\ArrowL{}على نقطة \Over{ل}\ArSep{}
\ArLine{14}جمعيا\ArrowL{}جميعا\ArSep{}
\ArLine{20}جيب قوس \Over{حا}\ArrowL{}جيب قوس \Over{جا}\ArSep{}
\ArLine{24}القظاعات\ArrowL{}القطاعات\ArSep{}
\ArTint{Ochre}{\ToPage{68}{68}{\textcolor{Ochre}{\AN{68}}}}~\ArLine{3}وتره \Over{ا}\ArrowL{}وتر \Over{اه}\ArSep{}
\ArLine{5}قطاع \Over{بلهالط} السطحى\ArrowL{}قطاع \Over{بكهالط} السطحى\ArSep{}
\ArLine{5}نسبة \Over{زط} الى \Over{طا}\ArrowL{}نسبة \Over{بط} الى \Over{طا}\ArSep{}
\ArLine{6}نسبة \Over{بل} الى \Over{له}\ArrowL{}نسبة \Over{بك} الى \Over{كه}\ArSep{}
\ArLine{13}المفروض لاَ هو\ArrowL{}المفروض \Sr{}او\Sl{}لا هو\ArSep{}
\ArLine{14}وهو التى\ArrowL{}وهى التى\ArSep{}
\ArLine{21}وحنيئذ\ArrowL{}وحينئذ\ArSep{}
\ArTint{Ochre}{\ToPage{69}{68}{\textcolor{Ochre}{\AN{69}}}}~\ArLine{9}كنسبة \Over{بط} الى \Over{كه}\ArrowL{}كنسبة \Over{بك} الى \Over{كه}\ArSep{}
\ArLine{13}عمود و \Over{ان} جيب\ArrowL{}عمود \Over{ان} وجيب\ArSep{}
\ArTint{Ochre}{\ToPage{72}{72}{\textcolor{Ochre}{\AN{72}}}}~\ArLine{1}مقدمة فى هذه لتكن دائرة \Over{اب} من\ArrowL{}مقدمة وهى هذه لتكن دائرة \Over{ابج} من\ArSep{}
\ArLine{19}الوجوه الثلثة من السبعة والعشرين\ArrowL{}الوجوه الممكنة من السبعة والعشرين\ArSep{}
\ArTint{Ochre}{\ToPage{73}{73}{\textcolor{Ochre}{\AN{73}}}}~\ArLine{18}الثلثة المخالفة\ArrowL{}الثالثة المخالفة\ArSep{}
\ArLine{15}\Over{اب}....\ArrowL{}\Over{اب}\Sr{}\Over{جز}\Sl{}\ArSep{}
\ArLine{20}وهكذا كان بعد \Over{ز}\ArrowL{}وهكذا \Sr{}ان\Sl{} كان بعد \Over{ز}\ArSep{}
\ArTint{Ochre}{\ToPage{74}{73}{\textcolor{Ochre}{\AN{74}}}}~\ArLine{8}\Over{جطسب}\ArrowL{}\Over{جدسب}\ArSep{}
\ArTint{Ochre}{\ToPage{75}{75}{\textcolor{Ochre}{\AN{75}}}}~\ArLine{7}وليشغل ثنتان واحد\ArrowL{}ولنشتغل ببيان واحد \Sr{}واحد\Sl{}\ArSep{}
\ArLine{13}ان نقطة \Over{ب} من دائرة \Over{جها} المعطل اعظم\ArrowL{}ان \Sr{}بعد\Sl{} نقطة \Over{ب} من دائرة \Over{جها} \Sr{}الركن\Sl{} المعطل اعظم\ArSep{}
\ArLine{14}نقطة \Over{اهج}\ArrowL{}نقط \Over{اهج}\ArSep{}
\ArLine{15}انصاف اقطار \Over{حل} \Over{جه} \Over{حج}\ArrowL{}انصاف اقطار \Over{حا} \Over{حه} \Over{حج}\ArSep{}
\ArTint{Ochre}{\ToPage{76}{76}{\textcolor{Ochre}{\AN{76}}}}~\ArLine{6}جيب قوس \Over{لج}\ArrowL{}جيب قوس \Over{زج}\ArSep{}
\ArLine{8}واوسطها \Over{ل}\ArrowL{}واوسطها \Over{ز}\ArSep{}
\ArLine{16}قطاع \Over{ابج} المفروض\ArrowL{}قطاع \Over{ابجز} المفروض\ArSep{}
\ArTint{Ochre}{\ToPage{77}{77}{\textcolor{Ochre}{\AN{77}}}}~\ArLine{2}جيب قوس \Over{زس} الى جيب قوس \Over{سز}\ArrowL{}جيب قوس \Over{بس} الى جيب قوس \Over{سز}\ArSep{}
\ArLine{4}\Over{لس} تمام \Over{زه}\ArrowL{}\Over{زس} تمام \Over{زه}\ArSep{}
\ArLine{15}\Over{سد} تمام \Over{زه}\ArrowL{}\Over{سز} تمام \Over{زه}\ArSep{}
\ArTint{Ochre}{\ToPage{78}{78}{\textcolor{Ochre}{\AN{78}}}}~\ArLine{1}جيب قوس \Over{هل}\ArrowL{}جيب قوس \Over{هز}\ArSep{}
\ArLine{7}\Over{لد} \Over{زج}\ArrowL{}\Over{لد} \Sr{}اعنى نسبة جيب قوس\Sl{} \Over{زج}\ArSep{}
\ArLine{14}\Over{جدسز}\ArrowL{}\Over{جدسب}\ArSep{}
\ArLine{18}نسبة \Over{لج} جيب قوس \Over{زج}\ArrowL{}نسبة جيب قوس \Over{زج}\ArSep{}
\ArTint{Ochre}{\ToPage{79}{79}{\textcolor{Ochre}{\AN{79}}}}~\ArLine{4}نقطتى \Over{ز} \Over{ن}\ArrowL{}نقطتى \Over{ز} \Over{د}\ArSep{}
\ArTint{Ochre}{\ToPage{80}{80}{\textcolor{Ochre}{\AN{80}}}}~\ArLine{4}نقط \Over{د} \Over{ز} \Over{ل} فى سطحى المثلث والدائرة المعطلين\ArrowL{}نقط \Over{د} \Over{ز} \Over{ل} فى سطحى المثلث المعطل ودائرة \Over{دزج}\ArSep{}
\ArLine{5}فكون \Over{دل}\ArrowL{}فيكون \Over{دل}\ArSep{}
\ArLine{9}الموازى لـ\Over{طد}\ArrowL{}الموازى لـ\Over{طن}\ArSep{}
\ArTint{Ochre}{\ToPage{81}{81}{\textcolor{Ochre}{\AN{81}}}}~\ArLine{2}المتساوتى البعد\ArrowL{}المتساويتى البعد\ArSep{}
\ArLine{3}وقطاع \Over{عهدز}\ArrowL{}قطاع \Over{عهدز}\ArSep{}
\ArLine{4}\Over{ابجل}\ArrowL{}\Over{ابجز}\ArSep{}
\ArLine{5}وتر \Over{بل}\ArrowL{}وتر \Over{بز}\ArSep{}
\ArLine{6}وتر \Over{بل}\ArrowL{}وتر \Over{بز}\ArSep{}
\ArLine{8}جيب \Over{لج}\ArrowL{}جيب \Over{زج}\ArSep{}
\ArLine{9}جيب قوس \Over{هلا}\ArrowL{}جيب قوس \Over{هز}\ArSep{}
\ArLine{10}\Over{عهدل}\ArrowL{}\Over{عهدز}\ArSep{}
\ArLine{12}الى \Over{هل}\ArrowL{}الى \Over{هز}\ArSep{}
\ArLine{13}جيب قوس \Over{لج}\ArrowL{}جيب قوس \Over{زج}\ArSep{}
\ArLine{16}\Over{سز} تمام \Over{لد}\ArrowL{}\Over{سز} تمام \Over{زه}\ArSep{}
\ArTint{Ochre}{\ToPage{82}{81}{\textcolor{Ochre}{\AN{82}}}}~\ArLine{3}نصفى قطرى \Over{حس} \Over{جن}\ArrowL{}نصفى قطرى \Over{حس} \Over{حن}\ArSep{}
\ArLine{11}قطاع \Over{ساد}\ArrowL{}قطاع \Over{سزاد}\ArSep{}
\ArLine{13}\Over{سز} تمام \Over{زك}\ArrowL{}\Over{سز} تمام \Over{زه}\ArSep{}
\ArLine{16}جيب قوس \Over{به} الى جيب قوس \Over{بز}\ArrowL{}جيب قوس \Over{به} الى جيب قوس \Over{هز}\ArSep{}
\ArTint{Ochre}{\ToPage{83}{81}{\textcolor{Ochre}{\AN{83}}}}~\ArLine{2}فيكون لتشابه مثلثى \Over{دزب} \Over{بطك} يكون\ArrowL{}فيكون لتشابه مثلثى \Over{دزب} \Over{بطك}\ArSep{}
\ArLine{8}جيب قوس \Over{سل}\ArrowL{}جيب قوس \Over{سز}\ArSep{}
\ArLine{17}الزوايا الاولى\ArrowL{}الزاوية الاولى\ArSep{}
\ArLine{19}وترى \Over{بد} \Over{بز}\ArrowL{}وترى \Over{بد} \Over{دز}\ArSep{}
\ArLine{21}لتشابه مثلثى \Over{بدز} \Over{بكط}\ArrowL{}لتشابه مثلثى \Over{بدز} \Over{دكط}\ArSep{}
\ArTint{Ochre}{\ToPage{84}{84}{\textcolor{Ochre}{\AN{84}}}}~\ArLine{4}جيب قوس \Over{س}\ArrowL{}جيب قوس \Over{بس}\ArSep{}
\ArLine{6}ولكون نسبة \Over{بس}\ArrowL{}ولكون \Over{بس}\ArSep{}
\ArTint{Ochre}{\ToPage{85}{85}{\textcolor{Ochre}{\AN{85}}}}~\ArLine{4}جيب قوس \Over{دج} الى جيب قوس \Over{جد}\ArrowL{}جيب قوس \Over{دج} الى جيب قوس \Over{جز}\ArSep{}
\ArLine{6}وفيه وفى الثانى جميعا\ArrowL{}فيه وفى الثانى جميعا\ArSep{}
\ArLine{12}نقطة الركن المعطل\ArrowL{}نقط الركن المعطل\ArSep{}
\ArLine{13}\Over{بد} لـ\Over{حه}\ArrowL{}\Over{بز} لـ\Over{حه}\ArSep{}
\ArTint{Ochre}{\ToPage{86}{86}{\textcolor{Ochre}{\AN{86}}}}~\ArLine{1}الاول يكون المثلث\ArrowL{}الاولى يكون المثلث\ArSep{}
\ArLine{4}حتى يكون كل ضرب منهما برهانين\ArrowL{}حتى يكون لكل ضرب منهما برهانان\ArSep{}
\ArLine{7}نسبة قوس \Over{حد} الى جيب قوس \Over{دا}\ArrowL{}نسبة \Sr{}جيب\Sl{} قوس \Over{حد} الى جيب قوس \Over{دا}\ArSep{}
\ArLine{7}قطاع \Over{اجحه}\ArrowL{}قطاع \Over{دجحه}\ArSep{}
\ArLine{9}ومن نصف الدور\ArrowL{}من نصف الدور\ArSep{}
\ArLine{16}ضروب الدعاوى الاولى\ArrowL{}ضروب الدعوى الاولى\ArSep{}
\ArTint{Ochre}{\ToPage{87}{86}{\textcolor{Ochre}{\AN{87}}}}~\ArLine{4}جيب قوس \Over{دب} الى جيب قوس \Over{جا}\ArrowL{}جيب قوس \Over{دا} الى جيب قوس \Over{جا}\ArSep{}
\ArLine{6}جيب قوس \Over{دا} الى جيب قوس \Over{هج}\ArrowL{}جيب قوس \Over{بد} الى جيب قوس \Over{هج}\ArSep{}
\ArLine{8}وبالجمله\ArrowL{}وبالجملة\ArSep{}
\ArLine{19}بعضها يتوسط البعض الاخر\ArrowL{}بعضها بتوسط البعض الاخر\ArSep{}
\ArTint{Ochre}{\ToPage{88}{86}{\textcolor{Ochre}{\AN{88}}}}~\ArLine{5}فلنحاشيهم\ArrowL{}فلتحاشيهم\ArSep{}
\ArLine{5}الكافة\ArrowL{}الكلفة}
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}المقالة الخامسة}\ARlist{\ArTint{Ochre}{\ToPage{89}{89}{\textcolor{Ochre}{\AN{89}}}}~\ArLine{20}الحادة والمنفرجة للمنفرجة\ArrowL{}الحادة \Sr{}للحادة\Sl{} والمنفرجة للمنفرجة\ArSep{}
\ArLine{22}\Over{دزا}\ArrowL{}\Over{داز}\ArSep{}
\ArTint{Ochre}{\ToPage{90}{89}{\textcolor{Ochre}{\AN{90}}}}~\ArLine{8}لدآئرة \Over{اهجد}\ArrowL{}لدآئرة \Over{اهجز}\ArSep{}
\ArLine{11}نصف الدور منهما متساويتان\ArrowL{}نصف الدور فهما متساويتان\ArSep{}
\ArTint{Ochre}{\ToPage{91}{91}{\textcolor{Ochre}{\AN{91}}}}~\ArLine{12}صلع \Over{دب}\ArrowL{}ضلع \Over{دب}\ArSep{}
\ArLine{13}المقابلة لـ\Over{زاب}\ArrowL{}المقابلة لـ\Over{داب}\ArSep{}
\ArTint{Ochre}{\ToPage{92}{91}{\textcolor{Ochre}{\AN{92}}}}~\ArLine{20}متلازمان ويكون من المثلثات اثنين\ArrowL{}متلازمان \Sr{}ويكون من المثلثات الاربعة ثلثة من التاسع وواحد من العاشر وايضا النوع الثانى والنوع الثالث متلازمان\Sl{} ويكون من المثلثات اثنين\ArSep{}
\ArTint{Ochre}{\ToPage{93}{93}{\textcolor{Ochre}{\AN{93}}}}~\ArLine{14}يقدر ضلع المربع\ArrowL{}بقدر ضلع المربع\ArSep{}
\ArLine{19}كانت الزاوية المتقابلة لها قوائم\ArrowL{}كانت الزوايا المتقابلة لها قوائم\ArSep{}
\ArTint{Ochre}{\ToPage{94}{93}{\textcolor{Ochre}{\AN{94}}}}~\ArLine{4}زاوية \Over{ا} حاده\ArrowL{}زاوية \Over{ا} حادة\ArSep{}
\ArLine{20}الى ان يصير عند نقطتى \Over{د} \Over{ه}\ArrowL{}الى ان يصيرا ربعين عند نقطتى \Over{د} \Over{ه}\ArSep{}
\ArTint{Ochre}{\ToPage{95}{95}{\textcolor{Ochre}{\AN{95}}}}~\ArLine{12}كان \Over{جه} اصغر من الربع\ArrowL{}كان \Over{جح} اصغر من الربع\ArSep{}
\ArTint{Ochre}{\ToPage{96}{96}{\textcolor{Ochre}{\AN{96}}}}~\ArLine{6}بنقطه\ArrowL{}بنقطة\ArSep{}
\ArTint{Ochre}{\ToPage{97}{96}{\textcolor{Ochre}{\AN{97}}}}~\ArLine{12}واقنا\ArrowL{}واقمنا\ArSep{}
\ArTint{Ochre}{\ToPage{98}{98}{\textcolor{Ochre}{\AN{98}}}}~\ArLine{13}من الاضلاع مثلث\ArrowL{}من اضلاع مثلث\ArSep{}
\ArLine{16}زوايا مثلت \Over{بجد}\ArrowL{}زوايا مثلث \Over{بجد}\ArSep{}
\ArTint{Ochre}{\ToPage{101}{101}{\textcolor{Ochre}{\AN{101}}}}~\ArLine{1}يكون ضلع منه اصغر من الربع\ArrowL{}يكون \Sr{}كل\Sl{} ضلع منه اصغر من الربع\ArSep{}
\ArTint{Ochre}{\ToPage{103}{103}{\textcolor{Ochre}{\AN{103}}}}~\ArLine{13}وضلعان منه اصغر\ArrowL{}او ضلعان منه اصغر\ArSep{}
\ArLine{16}كيف كان خارجا\ArrowL{}كيف كان جائزا\ArSep{}
\ArTint{Ochre}{\ToPage{104}{104}{\textcolor{Ochre}{\AN{104}}}}~\ArLine{6}فى مثلت \Over{بجد}\ArrowL{}فى مثلث \Over{بجد}\ArSep{}
\ArTint{Ochre}{\ToPage{106}{106}{\textcolor{Ochre}{\AN{106}}}}~\ArLine{18}وزواية\ArrowL{}وزاوية\ArSep{}
\ArTint{Ochre}{\ToPage{107}{106}{\textcolor{Ochre}{\AN{107}}}}~\ArLine{8}وتاليه\ArrowL{}وثالثه\ArSep{}
\ArLine{10}يكون فيه حادات ومنفرجة\ArrowL{}يكون فيه حادتان ومنفرجة\ArSep{}
\ArLine{17}المثلث القائم الزوايا تكون الزوايا القائمة\ArrowL{}المثلث القائم الزاوية تكون الزاوية القائمة\ArSep{}
\ArTint{Ochre}{\ToPage{108}{108}{\textcolor{Ochre}{\AN{108}}}}~\ArLine{7}بعض تلك الطريق\ArrowL{}بعض تلك الطرق\ArSep{}
\ArLine{7}فاخرت منها\ArrowL{}فاخترت منها\ArSep{}
\ArTint{Ochre}{\ToPage{109}{109}{\textcolor{Ochre}{\AN{109}}}}~\ArLine{4}ومربع \Over{جه} مساو لمربعى \Over{جه} \Over{ده}\ArrowL{}ومربع \Over{جه} مساو لمربعى \Over{جد} \Over{ده}\ArSep{}
\ArLine{4}لمربعات \Over{جد} \Over{ده} \Over{دز}\ArrowL{}لمربعات \Over{جد} \Over{ده} \Over{هز}\ArSep{}
\ArTint{Ochre}{\ToPage{110}{110}{\textcolor{Ochre}{\AN{110}}}}~\ArLine{8}من نقطتى \Over{ج} \Over{ه} عمودى \Over{هط} \Over{جك}\ArrowL{}من نقطتى \Over{ه} \Over{ج} عمودى \Over{هط} \Over{جك}\ArSep{}
\ArLine{10}فصل مشترك لدائرتى \Over{جب} \Over{اد} فيكونان\ArrowL{}فصل مشترك لدائرتى \Sr{}\Over{هد} \Over{اد} والآخر فصل مشترك لدائرتى\Sl{} \Over{جب} \Over{اد} فيكونان\ArSep{}
\ArLine{13}لخط\ArrowL{}بخط\ArSep{}
\ArLine{20}جيب \Over{هز}\ArrowL{}جيب \Over{هد}\ArSep{}
\ArLine{23}لجيب يقوم\ArrowL{}بحيث تقوم\ArSep{}
\ArTint{Ochre}{\ToPage{112}{111}{\textcolor{Ochre}{\AN{112}}}}~\ArLine{12}فى سطح دائرة \Over{ا}\ArrowL{}فى سطح دائرة \Over{اه}\ArSep{}
\ArTint{Ochre}{\ToPage{115}{115}{\textcolor{Ochre}{\AN{115}}}}~\ArLine{1}دائرتى \Over{حد} \Over{حب}\ArrowL{}دائرتى \Over{حد} \Over{جب}\ArSep{}
\ArLine{5}فهما يتلاقيان\ArrowL{}فهما يتلاقيان \Sr{}على \Over{ط}\Sl{}\ArSep{}
\ArLine{7}وخطا \Over{حج} \Over{طك} الكائنين فى سطح \Over{هج} على \Over{ك} ويكون \Over{طك} على الفصل المشترك من سطح مثلث \Over{هحج} وسطح دائرة \Over{دب} ونصل \Over{طك} وخطا\ArrowL{}وخطا\ArSep{}
\ArLine{20}ميل\ArrowL{}مثل\ArSep{}
\ArTint{Ochre}{\ToPage{116}{115}{\textcolor{Ochre}{\AN{116}}}}~\ArLine{5}قطعنا\ArrowL{}قطعتا\ArSep{}
\ArLine{9}فاذن \Over{جس} \Over{طز} متوازيان\ArrowL{}فاذن \Over{جس} \Over{حن} متوازيان\ArSep{}
\ArLine{14}\Over{نه}\ArrowL{}\Over{له}\ArSep{}
\ArLine{18}الى ضلع \Over{اج}\ArrowL{}الى \Sr{}جيب\Sl{} ضلع \Over{اج}\ArSep{}
\ArTint{Ochre}{\ToPage{117}{117}{\textcolor{Ochre}{\AN{117}}}}~\ArLine{8}قائم الزاويا\ArrowL{}قائم الزوايا\ArSep{}
\ArLine{9}\Over{حنه}\ArrowL{}\Over{حنز}\ArSep{}
\ArLine{12}قائم الزاويا\ArrowL{}قائم الزوايا\ArSep{}
\ArLine{18}نعيد مثلث \Over{ابح}\ArrowL{}نعيد مثلث \Over{ابج}\ArSep{}
\ArTint{Ochre}{\ToPage{118}{118}{\textcolor{Ochre}{\AN{118}}}}~\ArLine{3}عمودى \Over{حم} \Over{حط}\ArrowL{}عمودى \Over{جم} \Over{حط}\ArSep{}
\ArLine{12}بين دائرة بين سطح دائرة\ArrowL{}بين سطح دائرة\ArSep{}
\ArLine{14}سطح دائرة \Over{زه}\ArrowL{}سطح دائرة \Over{ده}\ArSep{}
\ArTint{Ochre}{\ToPage{119}{119}{\textcolor{Ochre}{\AN{119}}}}~\ArLine{20}نفس \Over{جب}\ArrowL{}نفس \Sr{}جيب\Sl{} \Over{جب}\ArSep{}
\ArTint{Ochre}{\ToPage{120}{120}{\textcolor{Ochre}{\AN{120}}}}~\ArLine{12}ولتكن دائرة \Over{بج} على \Over{د} على قوائم\ArrowL{}ولتلق دائرة \Over{بج} على \Over{د} على قوائم\ArSep{}
\ArLine{20}جيب قوس \Over{اجب}\ArrowL{}جيب قوس \Over{اج}\ArSep{}
\ArTint{Ochre}{\ToPage{121}{121}{\textcolor{Ochre}{\AN{121}}}}~\ArLine{12}حادّ الزاويا\ArrowL{}حادّ الزوايا\ArSep{}
\ArLine{13}ونخرج \Over{بج}\ArrowL{}ونخرج \Over{با} \Over{بج}\ArSep{}
\ArLine{17}\Over{زب} \Over{زج} \Over{زد} \Over{زط} \Over{زك}\ArrowL{}\Over{زب} \Over{زج} \Over{زد} \Sr{}\Over{زه}\Sl{} \Over{زط} \Over{زك}\ArSep{}
\ArLine{18}كل واحد منهما\ArrowL{}كل واحد منها\ArSep{}
\ArLine{21}لقطر \Over{هل}\ArrowL{}لقطر \Over{هز}\ArSep{}
\ArLine{22}عمود \Over{ان} فى سطح دائرة \Over{طبج}\ArrowL{}عمود \Over{ان} على سطح دائرة \Over{طبج}\ArSep{}
\ArTint{Ochre}{\ToPage{122}{121}{\textcolor{Ochre}{\AN{122}}}}~\ArLine{5}ضلغى\ArrowL{}ضلعى\ArSep{}
\ArTint{Ochre}{\ToPage{123}{123}{\textcolor{Ochre}{\AN{123}}}}~\ArLine{6}\Over{زب} الجيب الاعظم\ArrowL{}\Sr{}جيب\Sl{} \Over{زب} الجيب الاعظم\ArSep{}
\ArLine{11}قائم الزاويا\ArrowL{}قائم الزوايا\ArSep{}
\ArLine{13}زاوية \Over{ل}\ArrowL{}زاوية \Over{ن}\ArSep{}
\ArTint{Ochre}{\ToPage{124}{124}{\textcolor{Ochre}{\AN{124}}}}~\ArLine{10}الى زاوية \Over{ه} القائمة\ArrowL{}الى \Sr{}جيب\Sl{} زاوية \Over{ه} القائمة\ArSep{}
\ArTint{Ochre}{\ToPage{125}{125}{\textcolor{Ochre}{\AN{125}}}}~\ArLine{1}ميلها لجيب زاوية \Over{ج}\ArrowL{}ميلها بحسب زاوية \Over{ج}\ArSep{}
\ArLine{2}وهذا المغنى يفيد\ArrowL{}وهذا المعنى يفيد\ArSep{}
\ArLine{5}الى وتر الزاوية القائمة\ArrowL{}الى \Sr{}جيب\Sl{} وتر الزاوية القائمة\ArSep{}
\ArLine{21}فيما يغنى عنه جنسه\ArrowL{}فيما يغنى عنه حسنة\ArSep{}
\ArTint{Ochre}{\ToPage{126}{126}{\textcolor{Ochre}{\AN{126}}}}~\ArLine{11}ونخرح قطرين\ArrowL{}ونخرج قطرين\ArSep{}
\ArLine{16}وهما ظل قوس \Over{اب} وجيبه\ArrowL{}وهما ظل \Sr{}تمام\Sl{} قوس \Over{اب} وجيبه\ArSep{}
\ArTint{Ochre}{\ToPage{127}{126}{\textcolor{Ochre}{\AN{127}}}}~\ArLine{2}تارة تسعة اجزآء\ArrowL{}تارة سبعة اجزآء\ArSep{}
\ArLine{6}لتوازى \Over{اه} \Over{هط}\ArrowL{}لتوازى \Over{از} \Over{هط}\ArSep{}
\ArLine{13}المضروب منه\ArrowL{}المضروب فيه\ArSep{}
\ArLine{17}الخارجه من القسمة\ArrowL{}الخارج من القسمة\ArSep{}
\ArTint{Ochre}{\ToPage{128}{128}{\textcolor{Ochre}{\AN{128}}}}~\ArLine{15}فنسبة \Over{ز} الى \Over{ا}\ArrowL{}فنسبة \Over{ه} الى \Over{ا}\ArSep{}
\ArLine{20}لسطح \Over{ه} فى \Over{ز}\ArrowL{}\Sr{}مساو\Sl{} لسطح \Over{ه} فى \Over{ز}\ArSep{}
\ArLine{25}عدد ان\ArrowL{}عددان\ArSep{}
\ArLine{26}فحصل \Over{ح}\ArrowL{}فحصل \Over{ج}\ArSep{}
\ArLine{27}لان النسبة الاولى نسبة\ArrowL{}لان \Sr{}فى\Sl{} القسمة الاولى نسبة\ArSep{}
\ArTint{Ochre}{\ToPage{129}{129}{\textcolor{Ochre}{\AN{129}}}}~\ArLine{14}الى السطح الآخر وبين موقع العمود من الفصل المشترك لخط\ArrowL{}الى السطح الآخر \Sr{}والآخر قائم على الفصل المشترك ووصل بين موقع العمود من السطح الآخر\Sl{} وبين موقع العمود من الفصل المشترك بخط\ArSep{}
\ArTint{Ochre}{\ToPage{130}{129}{\textcolor{Ochre}{\AN{130}}}}~\ArLine{1}مربعات \Over{جد} \Over{ده} \Over{هز}\ArrowL{}مربعات \Over{جد} \Over{جه} \Over{هز}\ArSep{}
\ArLine{5}زاويتا \Over{دجح}\ArrowL{}زاويتا \Over{دجح} \Over{دجز}\ArSep{}
\ArLine{15}عمودى \Over{بط} \Over{بك}\ArrowL{}عمودى \Over{بط} \Over{دك}\ArSep{}
\ArLine{20}ونخرح من \Over{ب}\ArrowL{}ونخرج من \Over{ب}\ArSep{}
\ArTint{Ochre}{\ToPage{131}{129}{\textcolor{Ochre}{\AN{131}}}}~\ArLine{2}وتوازى \Over{زك} \Over{زط}\ArrowL{}وتوازى \Over{دك} \Over{بط}\ArSep{}
\ArLine{13}نسبة جيب \Over{ال} جيب \Over{اد}\ArrowL{}نسبة جيب \Over{ال} \Sr{}الى\Sl{} جيب \Over{اد}\ArSep{}
\ArTint{Ochre}{\ToPage{132}{132}{\textcolor{Ochre}{\AN{132}}}}~\ArLine{8}\Over{زد} \Over{زه} الجيب ومن\ArrowL{}\Over{زد} \Over{زه} ومن\ArSep{}
\ArLine{10}فلكون \Over{بح} \Over{طز}\ArrowL{}فلكون \Over{حز} \Over{طز}\ArSep{}
\ArTint{Ochre}{\ToPage{133}{133}{\textcolor{Ochre}{\AN{133}}}}~\ArLine{13}دائرة \Over{به}\ArrowL{}دائرة \Over{اه}\ArSep{}
\ArLine{20}ظل قوس \Over{دز}\ArrowL{}ظل قوس \Over{ده}\ArSep{}
\ArTint{Ochre}{\ToPage{134}{134}{\textcolor{Ochre}{\AN{134}}}}~\ArLine{5}نصفى قطرى \Over{زه} \Over{زج} ونخرجهما الى ان تلاقيا العمودين على نقطتى \Over{ح} \Over{ط}\ArrowL{}نصفى قطرى \Over{زج} \Over{زه} ونخرجهما الى ان تلاقيا العمودين على نقطتى \Over{ح} \Over{ط}\ArSep{}
\ArLine{19}ونخرح \Over{زج} \Over{زه}\ArrowL{}ونخرج \Over{زج} \Over{زه}\ArSep{}
\ArTint{Ochre}{\ToPage{135}{134}{\textcolor{Ochre}{\AN{135}}}}~\ArLine{7}الموازى لـ\Over{زك}\ArrowL{}الموازى لـ\Over{كد}\ArSep{}
\ArLine{11}قائم الزاويا\ArrowL{}قائم الزوايا\ArSep{}
\ArTint{Ochre}{\ToPage{136}{134}{\textcolor{Ochre}{\AN{136}}}}~\ArLine{14}كما كان مرجع المغنى الى تفصيله\ArrowL{}كما كان مرجع المغنى الى تركيبه\ArSep{}
\ArLine{16}ان الحكم المبين لهذا الشكل نوعاً\ArrowL{}ان للحكم المبين لهذا الشكل نوعاً\ArSep{}
\ArTint{Ochre}{\ToPage{137}{134}{\textcolor{Ochre}{\AN{137}}}}~\ArLine{3}ولتمر بـ\Over{ا} قوسا \Over{ا} \Over{د}\ArrowL{}ولتمر بـ\Over{ا} قوس \Over{اد}\ArSep{}
\ArLine{18}الظل وتر القائمة\ArrowL{}الى ظل وتر القائمة\ArSep{}
\ArLine{19}المفروصة\ArrowL{}المفروضة\ArSep{}
\ArLine{20}زأوية\ArrowL{}زاوية\ArSep{}
\ArTint{Ochre}{\ToPage{139}{139}{\textcolor{Ochre}{\AN{139}}}}~\ArLine{4}كنسبة ظل زاوية \Over{ا} الى ظل زاوية \Over{ج}\ArrowL{}كنسبة ظل \Sr{}تمام\Sl{} زاوية \Over{ا} الى ظل زاوية \Over{ج}\ArSep{}
\ArLine{16}قائم الزاويا\ArrowL{}قائم الزاوية\ArSep{}
\ArTint{Ochre}{\ToPage{140}{140}{\textcolor{Ochre}{\AN{140}}}}~\ArLine{3}وهى عرض قوس \Over{زه}\ArrowL{}وهى قوس عرضها \Over{زه}\ArSep{}
\ArLine{15}من جهتيها\ArrowL{}من جهتها\ArSep{}
\ArLine{22}اما من ضرب ظل فى ظل\ArrowL{}اما من ضرب ظل فى ظل \Sr{}او من قسمة ظل على ظل\Sl{}\ArSep{}
\ArLine{23}او من قسمة ظل على جيب او من قسمة ظل على جيب\ArrowL{}او من قسمة ظل على جيب\ArSep{}
\ArTint{Ochre}{\ToPage{141}{140}{\textcolor{Ochre}{\AN{141}}}}~\ArLine{6}اما الاول فالكلام فيه ههنا\ArrowL{}اما الاول فلا كلام فيه ههنا\ArSep{}
\ArLine{23}نقوس فى الجدول الاول من الثمن\ArrowL{}نقوس فى الجدول من الثمن الاول\ArSep{}
\ArLine{25}كان الظل المضروب فيه من نصف القطر\ArrowL{}كان الظل المضروب فيه \Sr{}اصغر\Sl{} من نصف القطر\ArSep{}
\ArTint{Ochre}{\ToPage{143}{142}{\textcolor{Ochre}{\AN{143}}}}~\ArLine{19}وتر الزوايا المعلومة\ArrowL{}وتر الزاوية المعلومة\ArSep{}
\ArTint{Ochre}{\ToPage{144}{144}{\textcolor{Ochre}{\AN{144}}}}~\ArLine{10}وتر ظل تلك الزاوية\ArrowL{}ظل وتر تلك الزاوية\ArSep{}
\ArLine{11}الظل الزاوية\ArrowL{}ظل الزاوية\ArSep{}
\ArLine{12}ظل الزاوية الباقية\ArrowL{}ظل \Sr{}تمام\Sl{} الزاوية الباقية\ArSep{}
\ArLine{23}نصرب\ArrowL{}نضرب\ArSep{}
\ArTint{Ochre}{\ToPage{145}{145}{\textcolor{Ochre}{\AN{145}}}}~\ArLine{11}جيب وتر القائمة\ArrowL{}جيب \Sr{}تمام\Sl{} وتر القائمة\ArSep{}
\ArTint{Ochre}{\ToPage{146}{146}{\textcolor{Ochre}{\AN{146}}}}~\ArLine{10}من قسمة ظل تمام \Over{اب} جيب تمام\ArrowL{}من قسمة ظل تمام \Sr{}\Over{اج} على ظل تمام\Sl{} \Over{اب} جيب تمام\ArSep{}
\ArLine{11}من ضرب \Over{اب} فى ظل تمام \Over{اج}\ArrowL{}من ضرب \Sr{}ظل\Sl{} \Over{اب} فى ظل تمام \Over{اج}\ArSep{}
\ArLine{12}من جيب ظل \Over{اج} فى ظل تمام \Over{اب}\ArrowL{}من ضرب ظل \Over{اج} فى ظل تمام \Over{اب}\ArSep{}
\ArLine{12}على ظل \Over{اب} \Over{اج} على ظل تمام وقسمة\ArrowL{}على ظل \Over{اب} \Sr{}او ظل تمام \Over{اب}\Sl{} على ظل تمام \Over{اج} وقسمة\ArSep{}
\ArLine{16}على جيب تمام \Over{اج} ظل زاوية \Over{ا}\ArrowL{}على جيب تمام \Over{اج} ظل زاوية \Over{ج}\ArSep{}
\ArLine{20}المثلثاث\ArrowL{}المثلثات\ArSep{}
\ArLine{23}او زوايتين وضلعا\ArrowL{}او زاويتين وضلعا\ArSep{}
\ArTint{Ochre}{\ToPage{147}{146}{\textcolor{Ochre}{\AN{147}}}}~\ArLine{1}او تكون وترا لاحديهما فاذن\ArrowL{}او تكون وترا لاحديهما \Sr{}وفى الثانى الضلع المعلوم اما ان يكون بين الزاويتين المعلومتين او يكون وترا لاحديهما\Sl{} فاذن\ArSep{}
\ArLine{9}منفرجيه\ArrowL{}منفرجته\ArSep{}
\ArLine{16}وجه أخرى\ArrowL{}وجه آخر\ArSep{}
\ArLine{17}يلقى \Over{بد} على \Over{ز}\ArrowL{}يلقى \Over{با} على \Over{ز}\ArSep{}
\ArTint{Ochre}{\ToPage{148}{146}{\textcolor{Ochre}{\AN{148}}}}~\ArLine{2}بافى\ArrowL{}باقى\ArSep{}
\ArLine{11}نعلى ما تبين\ArrowL{}فعلى ما تبين\ArSep{}
\ArTint{Ochre}{\ToPage{149}{146}{\textcolor{Ochre}{\AN{149}}}}~\ArLine{5}ضلعى \Over{بد} \Over{بد}\ArrowL{}ضلعى \Over{بد} \Over{بج}\ArSep{}
\ArLine{8}ربعى \Over{به} \Over{بد}\ArrowL{}ربعى \Over{بد} \Over{به}\ArSep{}
\ArLine{11}لما مر فى الضرب الرابع\ArrowL{}لما مر فى الضرب الخامس\ArSep{}
\ArLine{12}مثلى\ArrowL{}ميلى\ArSep{}
\ArLine{13}الباقى من \Over{زج} بقدر \Over{ا} المعلوم\ArrowL{}الباقى من \Over{زج} بقدر \Over{زا} المعلوم\ArSep{}
\ArTint{Ochre}{\ToPage{150}{150}{\textcolor{Ochre}{\AN{150}}}}~\ArLine{5}كما مر فى الضرب الخامس\ArrowL{}كما مر فى الضرب الرابع\ArSep{}
\ArLine{12}زاوية \Over{د}\ArrowL{}زاوية \Over{ا}\ArSep{}
\ArLine{19}ضلعى \Over{اب} \Over{بد}\ArrowL{}ضلعى \Over{اد} \Over{بد}\ArSep{}
\ArTint{Ochre}{\ToPage{151}{151}{\textcolor{Ochre}{\AN{151}}}}~\ArLine{1}الى ضلع \Over{اج}\ArrowL{}الى \Sr{}جيب\Sl{} ضلع \Over{اج}\ArSep{}
\ArTint{Ochre}{\ToPage{152}{152}{\textcolor{Ochre}{\AN{152}}}}~\ArLine{1}ويتم لافى الضلع الثالث\ArrowL{}وتلاقى الضلع الثالث\ArSep{}
\ArLine{6}نسبة نسبتهما\ArrowL{}نسبة جيبيهما\ArSep{}
\ArLine{14}لكون \Over{اد} معلومة و \Over{اب} ربعا\ArrowL{}لكون \Over{اب} معلومة و \Over{اد} ربعا\ArSep{}
\ArTint{Ochre}{\ToPage{153}{152}{\textcolor{Ochre}{\AN{153}}}}~\ArLine{1}\Over{جك} \Over{جط}\ArrowL{}\Over{جط} \Over{جك}\ArSep{}
\ArLine{4}لقوسى \Over{كح}\ArrowL{}لقوس \Over{كح}\ArSep{}
\ArTint{Ochre}{\ToPage{154}{152}{\textcolor{Ochre}{\AN{154}}}}~\ArLine{4}سطح الدائرة\ArrowL{}سطح الكرة\ArSep{}
\ArLine{6}من المجهولات الى المعلومات\ArrowL{}من المعلومات الى المجهولات\ArSep{}
\ArLine{8}تغير بعض زواياه\ArrowL{}تعتبر بعض زواياه\ArSep{}
\ArLine{9}النسب تغير\ArrowL{}النسب تعتبر}
\par\addvspace{5pt}\needspace{4\baselineskip}\ARhead{\fontsize{14.5}{21}\selectfont\color{Ink}من مقالة ثابت بن قرة}\ARlist{\ArTint{Ochre}{\ToPage{155}{155}{\textcolor{Ochre}{\AN{155}}}}~\ArLine{3}لا تحوج براهينه له\ArrowL{}لا يحوج الى براهينه له\ArSep{}
\ArLine{12}فاما كانا\ArrowL{}فان كانا\ArSep{}
\ArLine{16}\Over{هجك}\ArrowL{}\Over{هحك}\ArSep{}
\ArLine{16}وزاويتا \Over{هحك} \Over{زطل} قائمتان\ArrowL{}وزاويتا \Over{هكح} \Over{زلط} قائمتان\ArSep{}
\ArTint{Ochre}{\ToPage{156}{156}{\textcolor{Ochre}{\AN{156}}}}~\ArLine{2}فليقطع فيما بين قوسى \Over{اب} \Over{بج} قوسى \Over{اج} \Over{جه} على \Over{و}\ArrowL{}فليتقاطع فيما بين قوسى \Over{اب} \Over{بج} قوسا \Over{اد} \Over{جه} على \Over{و}\ArSep{}
\ArLine{4}الى \Over{دو}\ArrowL{}الى \Sr{}جيب\Sl{} \Over{دو}\ArSep{}
\ArLine{10}واما نسبة عمود \Over{از} الى عمود \Over{وح} فكنسبة جيب \Over{با} الى جيب \Over{به} واما نسبة عمود \Over{از} الى عمود \Over{هح} فكنسبة جيب \Over{با} الى جيب \Over{به}\ArrowL{})مكرر، حُذف(}
\fi
\par\vskip 3pt\begingroup\setlength{\RowGap}{2pt}\Twin\Sub{The figures}{الأشكال}
\Row{All 280 drawings were made anew after those of the print and keep their form. Where a drawing of the print contradicts the text, ours follows the text. Here are the places. The first number is the page of the print, the number in brackets the figure on it; they are counted row by row from the right.}{رُسمت الأشكال كلها، وعددها ٢٨٠، من جديد على هيئة أشكال المطبوع. وحيث خالف الشكلُ فيه نصَّ الكتاب رُسم هنا على ما يقتضيه النص، وهذه مواضعه. الرقم الأول صفحة المطبوع، والرقم بين القوسين رقم الشكل فيها، معدودا سطرا سطرا من اليمين.}
\Row{\textbf{Letters that are missing in the print:} 20 (4): \Pt{D}; 21 (3): \Pt{D}; 23 (2): \Pt{G}; 23 (3): \Pt{B}, \Pt{E}; 23 (4): \Pt{E}, \Pt{Z}; 23 (5): \Pt{B}; 24 (5): \Pt{N}; 25 (17): \Pt{G}; 26 (2): \Pt{A}; 26 (9): \Pt{B}; 48 (1): \Pt{A}; 49 (1): \Pt{A}; 49 (3): \Pt{D}; 60 (1): \Pt{T}; 69 (1): \Pt{Z}; 76 (1): \Pt{A}; 78 (1): \Pt{A}; 79 (1): \Pt{G}; 81 (1): \Pt{D}, \Pt{G}; 83 (2): \Pt{E}, \Pt{G}; 84 (1): \Pt{N}; 84 (3): \Pt{E}; 95 (1): \Pt{Z}; 111 (1): \Pt{G}; 114 (2): \Pt{A}, \Pt{T}; 117 (1): \Pt{S}, \Pt{B}; 126 (1): \Pt{Z}; 131 (1): \Pt{Z}; 153 (1): \Pt{H}.}{\ArLead{حروف ساقطة:} ٢٠ )٤(: \Over{د}؛ ٢١ )٣(: \Over{د}؛ ٢٣ )٢(: \Over{ج}؛ ٢٣ )٣(: \Over{ب}، \Over{ه}؛ ٢٣ )٤(: \Over{ه}، \Over{ز}؛ ٢٣ )٥(: \Over{ب}؛ ٢٤ )٥(: \Over{ن}؛ ٢٥ )١٧(: \Over{ج}؛ ٢٦ )٢(: \Over{ا}؛ ٢٦ )٩(: \Over{ب}؛ ٤٨ )١(: \Over{ا}؛ ٤٩ )١(: \Over{ا}؛ ٤٩ )٣(: \Over{د}؛ ٦٠ )١(: \Over{ط}؛ ٦٩ )١(: \Over{ز}؛ ٧٦ )١(: \Over{ا}؛ ٧٨ )١(: \Over{ا}؛ ٧٩ )١(: \Over{ج}؛ ٨١ )١(: \Over{د}، \Over{ج}؛ ٨٣ )٢(: \Over{ه}، \Over{ج}؛ ٨٤ )١(: \Over{ن}؛ ٨٤ )٣(: \Over{ه}؛ ٩٥ )١(: \Over{ز}؛ ١١١ )١(: \Over{ج}؛ ١١٤ )٢(: \Over{ا}، \Over{ط}؛ ١١٧ )١(: \Over{س}، \Over{ب}؛ ١٢٦ )١(: \Over{ز}؛ ١٣١ )١(: \Over{ز}؛ ١٥٣ )١(: \Over{ح}.}
\Row{\textbf{Wrong letters in the print:} 22 (2): \Pt{E} for \Pt{G}; 22 (4): \Pt{E} for \Pt{G}; 23 (1): \Pt{E} for \Pt{G}; 54 (2): \Pt{Z} for \Pt{H}; 71 (1): \Pt{L} for \Pt{Z}; 71 (2): \Pt{H} for \Pt{G}; 71 (2): \Pt{D} for \Pt{Z}; 84 (1): \Pt{L} for \Pt{Z}; 84 (4): \Pt{O} for \Pt{H}; 113 (2): \Pt{N} for \Pt{L}; 132 (2): \Pt{A} for \Pt{Z}; 132 (3): \Pt{N} for \Pt{L}.}{\ArLead{حروف وُضعت خطأ في المطبوع:} ٢٢ )٢(: \Over{ه} مكان \Over{ج}؛ ٢٢ )٤(: \Over{ه} مكان \Over{ج}؛ ٢٣ )١(: \Over{ه} مكان \Over{ج}؛ ٥٤ )٢(: \Over{ز} مكان \Over{ح}؛ ٧١ )١(: \Over{ل} مكان \Over{ز}؛ ٧١ )٢(: \Over{ح} مكان \Over{ج}؛ ٧١ )٢(: \Over{د} مكان \Over{ز}؛ ٨٤ )١(: \Over{ل} مكان \Over{ز}؛ ٨٤ )٤(: \Over{ع} مكان \Over{ح}؛ ١١٣ )٢(: \Over{ن} مكان \Over{ل}؛ ١٣٢ )٢(: \Over{ا} مكان \Over{ز}؛ ١٣٢ )٣(: \Over{ن} مكان \Over{ل}.}
\Row{\textbf{Letters that stand exchanged:} 20 (6): \Pt{B} and \Pt{Z}; 21 (12): \Pt{E} and \Pt{G}; 26 (9): \Pt{D} and \Pt{Z}; 60 (5): \Pt{A} and \Pt{B}; 136 (1): \Pt{A} and \Pt{Z}.}{\ArLead{حرفان وُضع كل منهما موضع الآخر:} ٢٠ )٦(: \Over{ب} و\Over{ز}؛ ٢١ )١٢(: \Over{ه} و\Over{ج}؛ ٢٦ )٩(: \Over{د} و\Over{ز}؛ ٦٠ )٥(: \Over{ا} و\Over{ب}؛ ١٣٦ )١(: \Over{ا} و\Over{ز}.}
\Row{\textbf{Lines and places:} 21 (10): \Pt{AH} is not parallel to \Pt{GE}. 23 (5) and 23 (6): Each stands in the place of the other. 25 (1): The end of a line with the letter \Pt{K} stands there without need. 39 (5): The parallel \Pt{EH} and its letter are missing. 42 (3) and 43 (2): Each stands under the heading of the other. 54 (2): \Pt{Z}, \Pt{K} and \Pt{D} nearly fall together in the print; the angles are drawn larger here. 66 (1): \Pt{T}, \Pt{K} and \Pt{L} do not lie on one line. 77 (2): The lines of the chords miss the points. 83 (1): \Pt{B} stands at a wrong crossing. 84 (3): There is a second \Pt{B} too many. 126 (1): \Pt{AZ} and \Pt{TK} do not end at the right points of \Pt{EB}. 132 (1): \Pt{G} and \Pt{E} do not lie on \Pt{ZT} and \Pt{ZK}.}{\ArLead{الخطوط والمواضع:} ٢١ )١٠(: \Over{اح} غير مواز لخط \Over{جه}. ٢٣ )٥( و٢٣ )٦(: كل منهما في موضع الآخر. ٢٥ )١(: طرف خط زائد عليه حرف \Over{ك}. ٣٩ )٥(: سقط الموازي \Over{هح} مع حرفه. ٤٢ )٣( و٤٣ )٢(: كل منهما تحت عنوان الآخر. ٥٤ )٢(: تكاد نقط \Over{ز} و\Over{ك} و\Over{د} تجتمع في المطبوع، فرُسمت الزوايا هنا أوسع. ٦٦ )١(: ليست نقط \Over{ط} و\Over{ك} و\Over{ل} على استقامة. ٧٧ )٢(: خطوط الأوتار لا تمر بالنقط. ٨٣ )١(: \Over{ب} على تقاطع غير تقاطعها. ٨٤ )٣(: \Over{ب} ثانية زائدة. ١٢٦ )١(: لا ينتهي \Over{از} و\Over{طك} إلى موضعيهما من \Over{هب}. ١٣٢ )١(: ليست \Over{ج} و\Over{ه} على \Over{زط} و\Over{زك}.}
\Row{\textbf{Headings:} Every figure on pages 25 to 27 has its own number over it and the number of the one among the first twelve that it matches. The print has some of them wrong: figure 6 is headed 7, 32 is headed 31, and 46 is headed 36; and it says that figure 14 matches 6 instead of 3, 17 matches 3 instead of 8, 25 matches 5 instead of 9, 28 matches 2 instead of 12, 35 matches 5 instead of 3, 38 matches 1 instead of 11, 39 matches 9 instead of 10, and 40 matches 11 instead of 9. In the last row of page 20 the third figure is headed “second” instead of “second of the second”.}{\ArLead{العناوين:} فوق كل شكل في الصفحات ٢٥ إلى ٢٧ رقمه ورقم نظيره من الاثني عشر الأولى. وأخطأ المطبوع في بعضها: فعلى الشكل ٦ رقم ٧، وعلى ٣٢ رقم ٣١، وعلى ٤٦ رقم ٣٦. وجُعل نظير ١٤ الشكل ٦ وهو ٣، ونظير ١٧ الشكل ٣ وهو ٨، ونظير ٢٥ الشكل ٥ وهو ٩، ونظير ٢٨ الشكل ٢ وهو ١٢، ونظير ٣٥ الشكل ٥ وهو ٣، ونظير ٣٨ الشكل ١ وهو ١١، ونظير ٣٩ الشكل ٩ وهو ١٠، ونظير ٤٠ الشكل ١١ وهو ٩. وفي السطر الأخير من الصفحة ٢٠ عنوان الشكل الثالث »الثاني«، وصوابه »ثاني الثاني«.}
\EndTwin\endgroup
\Ptitle{english}{How the English was made}{EDITORIAL APPENDIX\quad /\quad 3}{How the English Was Made}{ملحق ٣}{كيف صُنعت الترجمة الإنكليزية}\Twin\Row{We know of no older English translation of the whole book. There are the French of Carathéodory, printed with the Arabic in 1891, and a Russian translation by G. D. Mamedbeili and B. A. Rozenfeld (Baku 1952), which we have not seen. The French is free: it writes the ratios as fractions, draws steps of the proofs together, and gives the figures letters of its own. Three passages of it stand below, beside ours.}{لا نعرف لهذا الكتاب ترجمة إنكليزية كاملة أقدم من هذه. وله ترجمة فرنسية لكاراتيودوري طُبعت مع النص العربي سنة ١٨٩١، وترجمة روسية لمامدبيلي وروزنفلد )باكو ١٩٥٢( لم نقف عليها. وفي الفرنسية تصرّف: تُكتب النسب كسورا، وتُجمع خطوات من البراهين، وللأشكال حروف أخرى. وثلاث قطع منها مثبتة في آخر هذا القسم بإزاء ترجمتنا.}
\Row{The English was made from the Arabic in December 2026 by an AI model, GPT-6.2 Sol of OpenAI, at its highest effort. It had the Arabic before it in whole paragraphs, together with the glossary, the quotations above, and rules. After that another AI model, Claude Opus 5.6, read the English beside the Arabic from beginning to end. To find out how well such a reading catches mistakes, 64 of them had been put into its copy. It found 62. The other places it named were gone through one by one.}{نُقل الكتاب من العربية إلى الإنكليزية في ديسمبر/كانون الأول ٢٠٢٦، نقله نموذج من نماذج الذكاء الاصطناعي هو \InL{GPT-6.2 Sol} من \InL{OpenAI} على أعلى درجات جهده، وبين يديه النص العربي في فقراته كاملة، ومعه ألفاظ الكتاب والشواهد المتقدمة وقواعد العمل. ثم قرأ نموذج آخر، هو \InL{Claude Opus 5.6}، الترجمة بإزاء الأصل من أولها إلى آخرها. ودُسّت في نسخته ٦٤ غلطة ليُعرف مقدار ما تكشفه مثل هذه القراءة من الأخطاء، فكشف منها ٦٢. وما سوى ذلك من المواضع التي ذكرها نُظر فيه موضعا موضعا.}\EndTwin
\WideSub{What the translator was asked}{ما طُلب من المترجم}\Full{It was first told this:}\Said{Translate these passages from an old Arabic book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.}\Said{Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.}\Full{And about exactness:}\Said{The readers rely on every sentence of yours as if it were the author's. Every sentence is translated in full: nothing left out, nothing shortened, nothing added, no explanation, no bracket of yours; what needs explaining goes into the notes. Quantifiers, conditions, negations and comparisons keep their exact force (\AR{كل} every, \AR{جميع} all, \AR{بعض} some, \AR{احد} one of, \AR{لا محالة} necessarily, \AR{لا يمكن} cannot, \AR{انما} only, \AR{فقط} only, \AR{اما ... واما} either ... or, \AR{اعظم} greater, \AR{اصغر} smaller, \AR{مساو} equal). A word that the printer of 1891 has plainly garbled (\AR{وحسن} for \AR{ومن}, \AR{مثلى} for \AR{مثلثى}, \AR{الكافة} for \AR{الكلفة}) is translated as it was meant and entered in the notes as slip, with the right word. A wrong statement, a wrong number or a wrong letter in brackets is translated as it stands and entered in the notes as slip. Where he says nothing but how to calculate, it is a plain rule in English too, with short imperatives. A proof keeps its pace: where he goes step by step, so does your English, and “and” need not stand where he has \AR{و} only to join his sentences.}\Full{The whole instruction is in the project’s repository.}
\needspace{16\baselineskip}\WideSub{Three passages beside the French of 1891}{ثلاث قطع بإزاء الترجمة الفرنسية لسنة ١٨٩١}
\Pair{Carathéodory 1891, p. 1}{J’avais composé, il y a quelques années, un traité comprenant toute la discussion de la figure connue sous le nom de \emph{quadrilatère complet} avec les démonstrations, et j’y avais annexé ce \emph{qui en tient lieu} et s’y rapporte. Mais comme ce traité avait été écrit en Persan et que quelques amis qui s’intéressent à la science ont demandé qu’il fût traduit en Arabe, je me suis rendu à leur désir et après en avoir supprimé quelques parties qui ne présentaient rien d’essentiel, je me mis à l’œuvre en implorant le secours du Très-Haut le meilleur des auxiliaires.}{This edition, from p. 2 of the Arabic}{Now, some time ago I wrote a book bringing together and setting in order the claims and proofs of the figure known as the cutting figure, with a supplement on what can take its place and what bears on it. I wrote it in Persian. One of my friends among the students of the subject asked me to put it into Arabic. I agreed to his request, left out some of the extra material, and asked God Most High for help. He is the best to grant success and give aid.}
\Pair{Carathéodory 1891, p. 56}{Que si maintenant nous considérons, que, conformément à ce qui a été exposé au sujet du rapport composé, chaque rapport de ce genre implique 35 autres on a 13824\,$\times$\,36 = 497664 expressions, chacune comprenant trois rapports. — Il est vrai que dans ce nombre il y aura bien des rapports qui seront répétés. Mais on peut envisager ces rapports comme dérivés d’autres rapports sans que, (ou bien que) on ne les considère pas tous comme également nécessaires et indépendants. Et voyez donc à quel nombre de rapports donne lieu une si petite figure! C’est là un effet de la volonté omnisciente de l’Etre Suprême!}{This edition, from p.~45 of the Arabic}{If we count the thirty-five ratios that each ratio brings with it, as we explained for compound ratios, we get 497,664 claims, each containing three ratios. These ratios do recur many times, but considering a ratio as one that brings another with it is not the same as considering it as one that another brings with it. Look at this little figure and see how it brings all these ratios with it. That is the ordaining of the Almighty, the All-Knowing.}
\Pair{Carathéodory 1891, p. 162}{Abou Mahmoud Alhodjeudy a donné à cette figure (la figure supplémentaire) la dénomination de «\emph{Règle de l’astronomie.}» D’autres l’ont appelée \emph{la figure qui dispense du quadrilatère.} Dans son livre intitulé «\emph{Les clefs de la connaissance de ce qui se produit sur la surface de la sphère.}» Abou Rihan affirme que c’est bien l’Emir Abou Nasr qui a le premier fait usage de la figure supplémentaire en lieu et place du quadrilatère, mais que le nom qu’elle porte lui vient d’Elkia Kouschyar Ben Lebban Eldjébely(?)}{This edition, from p. 125 of the Arabic}{Abū Maḥmūd al-Khujandī called this figure “the rule of astronomy,” and others called it “the figure that suffices in place of the cutting figure.” Abū al-Rayḥān says in the \emph{Keys to the Science of the Shapes That Arise on the Surface of the Sphere} that the emir Abū Naṣr was the first to put this figure in place of the cutting figure. As for the name “the figure that suffices,” it was Kiyā Kūshyār ibn Labbān al-Jīlī who gave it that name.}
\Ptitle{edition}{Text, sources, and credits}{EDITORIAL APPENDIX\quad /\quad 4}{Text, Sources, and Credits}{ملحق ٤}{النص والمصادر والعمل}\Twin
\Sub{The manuscript and the print}{المخطوط والمطبوع}
\Row{The manuscript lay in the library of Edhem Pasha, a former grand vizier. It names neither the book nor its author; Carathéodory recognized al-Ṭūsī in it. At its end it says that {\textquoteleft}Abd al-Kāfī ibn {\textquoteleft}Abd al-Majīd ibn {\textquoteleft}Ubayd Allāh copied it on Thursday, 15 Jumādā II 677, which was 3 November 1278. The print came out at Constantinople in 1891 (1309 of the hijra), with the Arabic in one half of the volume and the French in the other. The book is also known as \emph{Kashf al-qinā{\textquoteleft} {\textquoteleft}an asrār al-shakl al-qaṭṭā{\textquoteleft}}, “Lifting the Veil from the Secrets of the Cutting Figure”.}{كان المخطوط في خزانة أدهم باشا، الصدر الأعظم الأسبق، وليس فيه اسم الكتاب ولا اسم مؤلفه، فعرف كاراتيودوري أنه للطوسي. وفي آخره أن عبد الكافي بن عبد المجيد بن عبيد الله نسخه يوم الخميس الخامس عشر من جمادى الآخرة سنة ٦٧٧، وهو ٣ نوفمبر/تشرين الثاني ١٢٧٨. وطُبع الكتاب في القسطنطينية سنة ١٨٩١ )١٣٠٩ للهجرة(، العربي في نصف المجلد والفرنسي في نصفه الآخر. ويُعرف الكتاب أيضا باسم »كشف القناع عن أسرار الشكل القطاع«.}
\Row{After the end of the book the manuscript has a drawing of five arcs with words along them, and an extract from a book by Thābit ibn Qurra (826–901) on the same figure. Both are in this edition.}{وفي المخطوط بعد آخر الكتاب شكل من خمس قسي كُتبت عليها أسماؤها، وقطعة من مقالة لثابت بن قرة )٨٢٦–٩٠١ للميلاد( في الشكل نفسه. وكلاهما مثبت هنا.}
\Sub{The Arabic text}{النص العربي}
\Row{The text was typed from the scan of the copy of the University of Toronto (\href{https://archive.org/details/kitbshaklalqi00snaruoft}{Internet Archive}). Two AI models read every page separately. The 304 places where they differed were looked up in the scan. The spelling of the print is kept, also where it differs from today’s, apart from the corrections named above. The Turkish preface of the print is left out.}{نُقل النص عن صورة نسخة جامعة تورنتو في أرشيف الإنترنت. قرأ كل صفحة نموذجان من نماذج الذكاء الاصطناعي، كل منهما على حدة، وما اختلفا فيه، وهو ٣٠٤ مواضع، رُوجع في الصورة. وتُرك رسم المطبوع كما هو وإن خالف رسم اليوم، ما خلا التصويبات المذكورة. ولم تُنقل مقدمة الطبعة، وهي بالتركية.}
\EndTwin\WideSub{Books and papers}{كتب ومقالات}
\Lit{Nassiruddin-el-Toussy, \emph{Traité du quadrilatère}, traduit par Alexandre Pacha Carathéodory, Constantinople: Typographie et Lithographie Osmanié, 1891.}
\Lit{Mukhammed Nasireddin Tusi, \emph{Traktat o polnom chetyrekhstoronnike}, translated into Russian by G. D. Mamedbeili and B. A. Rozenfeld, Baku: Izdatelstvo AN AzSSR, 1952: known to us from bibliographies only.}
\Lit{Anton von Braunmühl, \emph{Nassîr Eddîn Tûsi und Regiomontan}, Nova Acta, Abhandlungen der Kaiserlichen Leopoldinisch-Carolinischen Deutschen Akademie der Naturforscher 71, Halle 1897.}
\Lit{Seyyed Hossein Nasr, \emph{al-Ṭūsī, Muḥammad ibn Muḥammad ibn al-Ḥasan}, Dictionary of Scientific Biography 13, New York 1976: his life and works.}
\Lit{Marie-Thérèse Debarnot, \emph{Al-Bīrūnī, Kitāb Maqālīd {\textquoteleft}ilm al-hay{\textquoteright}a: La trigonométrie sphérique chez les Arabes de l’Est à la fin du Xe siècle}, Damascus 1985: the book of al-Bīrūnī from which al-Ṭūsī takes many of the proofs in Book Five.}
\Lit{Marie-Thérèse Debarnot, \emph{Trigonometry}, in Encyclopedia of the History of Arabic Science, edited by Roshdi Rashed, vol. 2, London 1996.}
\Lit{Hélène Bellosta, \emph{Le traité de Thābit ibn Qurra sur la figure secteur}, Arabic Sciences and Philosophy 14 (2004), 145–168, \href{https://doi.org/10.1017/S0957423904000037}{doi:10.1017/S0957423904000037}.}
\Lit{Glen Van Brummelen, \emph{The Mathematics of the Heavens and the Earth: The Early History of Trigonometry}, Princeton 2009.}
\Lit{Roshdi Rashed and Athanase Papadopoulos, \emph{Menelaus’ }Spherics\emph{: Early Translation and al-Māhānī/al-Harawī’s Version}, Berlin 2017, \href{https://doi.org/10.1515/9783110571424}{doi:10.1515/9783110571424}.}
\Lit{Athanase Papadopoulos, \emph{Spherical Trigonometry Before the Modern Era: The Treatise of Naṣīr al-Dīn al-Ṭūsī}, 2026, \href{https://doi.org/10.1007/978-3-032-12466-1\_9}{doi:10.1007/978-3-032-12466-1\_9}, \href{https://arxiv.org/abs/2605.03516}{arXiv:2605.03516}: an overview of the book, with an English account of parts of Book Five.}
\Twin
\Sub{Work on this edition}{العمل في هذه النشرة}
\RowR{Anthropic Claude Opus 5.6 (effort low) and Claude Sonnet 5.6 (effort low) typed the pages of the print. Claude Opus 5.6 (effort medium) looked up the places where they differed. OpenAI GPT-6.2 Sol (reasoning effort max) translated the whole book from the Arabic. Claude Opus 5.6 (effort medium) read the English beside the Arabic. Claude Opus 5.6 (effort max) corrected the text and the translation, drew the figures, chose the technical words, wrote the notes, the glossary, and the pages before and after the text in both languages, and made this book. All of this was done in December 2026, under the coordination of Floris Alderliefste.}{نسخ صفحات المطبوع \InL{Claude Opus 5.6} و\InL{Claude Sonnet 5.6} من \InL{Anthropic} )الجهد: \InL{low}(، وراجع \InL{Claude Opus 5.6} )\InL{medium}( ما اختلفا فيه. ونقل \InL{GPT-6.2 Sol} من \InL{OpenAI} )\InL{max}( الكتاب كله من العربية إلى الإنكليزية، وقرأ \InL{Claude Opus 5.6} )\InL{medium}( الترجمة بإزاء الأصل. وتولّى \InL{Claude Opus 5.6} )\InL{max}( تصويب النص والترجمة، ورسم الأشكال، واختيار المصطلحات، وكتابة الحواشي والألفاظ وما قبل النص وما بعده باللغتين، وإخراج الكتاب. وتم ذلك كله في ديسمبر/كانون الأول ٢٠٢٦ بتنسيق \InL{Floris Alderliefste}.}
\Sub{Rights}{الحقوق}
\RowR{Al-Ṭūsī’s book and the edition of 1891 are in the public domain. Where we hold rights in the AI-produced transcription, translation, corrections, drawings, and typesetting, they are dedicated to the public domain under CC0 1.0. This edition is published for educational, non-profit purposes, and we claim no rights we do not hold. If you hold rights in this work and object to its publication here, please open an issue on GitHub and we will take it down. The sentences of the old authors in the glossary are in the public domain. They were looked up in the digital texts of OpenITI, those of al-Bīrūnī in the print of Hyderabad (1954–1956). The Arabic letters are those of the font Amiri. Their outlines in the LaTeX source stay under the SIL Open Font License 1.1; the CC0 dedication does not cover them. The data files, the whole instruction for the translation, and the records of the reading are on GitHub in \href{https://github.com/KokunoYumeto/arabic-mathematical-classics}{arabic-mathematical-classics}, where corrections and better words are welcome.}{كتاب الطوسي وطبعة سنة ١٨٩١ من الملك العام. وما كان لنا من حق فيما صنعه الذكاء الاصطناعي من نقل النص وترجمته وتصويبه ورسم أشكاله وإخراجه فقد جُعل ملكا عاما بموجب \InL{CC0 1.0}. وتُنشر هذه النشرة لأغراض تعليمية لا للربح، ولا ندّعي حقا ليس لنا. ومن كان له حق فيه واعترض على نشره هنا فليكتب إلينا في \InL{GitHub} فنرفعه. وأقوال القدماء في الألفاظ من الملك العام، وقد روجعت في نصوص \InL{OpenITI} الرقمية، وأقوال البيروني في طبعة حيدر آباد )١٩٥٤–١٩٥٦(. والحروف العربية من الخط الأميري، ورسومها في ملفات \InL{LaTeX} باقية على رخصته )\InL{SIL OFL 1.1}( ولا يشملها ما تقدم. وملفات البيانات والتعليمات وسجل المراجعة في \InL{GitHub}، ونرحب بكل تصويب.}
\EndTwin